\documentclass[11pt,a4paper,reqno,twoside]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,enumerate}
\usepackage[a4paper,textwidth=160mm,textheight=250mm,centering,
  headheight=12pt,headsep=16pt,footskip=27pt,
  marginparwidth=0pt,marginparsep=0pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue]{hyperref}

\allowdisplaybreaks[4]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\Prob}{\mathbb P}
\newcommand{\e}{\varepsilon}
\newcommand{\cst}{\mathrm{C}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Leb}{\operatorname{Leb}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\ee}{\mathrm e}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ci}{\mathrm i}
\newcommand{\hhat}{\widehat}
\newcommand{\1}{\mathbf 1}

\hypersetup{pdftitle={Nonperturbative localization for multifrequency quasiperiodic Schrodinger operators},pdfauthor={Yunfeng Shi}}

\title[Multifrequency Localization]{Nonperturbative localization for multifrequency quasiperiodic Schr\"odinger operators}
\author[Shi]{Yunfeng Shi}
	\address[Y. Shi] {School of Mathematics,
		Sichuan University,
		Chengdu 610064,
		China}
	\email{yunfengshi@scu.edu.cn}
\date{}
\DeclareMicrotypeSet[expansion]{body}{encoding={T1,OT1,TS1},size={10-}}\UseMicrotypeSet[expansion]{body}
\begin{document}

\begin{abstract}
We study  Schr\"odinger operators on $\Z$ with a nonconstant real analytic potential on $\T^{\mathfrak d}$ ($\mathfrak d\ge2$) and a fixed Diophantine frequency $\omega\in\T^{\mathfrak d}$. In the regime of  positive Lyapunov exponents, we establish the Anderson localization for almost every phase. 

%that the density of states measure is absolutely continuous and that, on a common full-measure set of phases, the spectrum in $P_+$ is pure point with every eigenfunction decaying on both half-lines at the exact Lyapunov exponent up to a power saving in the logarithmic error. Our proof combines spectral sampling of phase-derivative jets, transport and reflection along the common jet kernel to saturate integer returns, simultaneous continuation of joint spectral subspaces to control intervening Dirichlet determinants and a signed crossing comparison that excludes distant approximate eigenvectors.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

\subsection{The model}\label{sec:model}

Fix an integer $\mathfrak d\ge2$ and let $\T^{\mathfrak d}=(\R/\Z)^{\mathfrak d}$ carry Haar probability measure $\dd x$.
For a nonconstant real analytic function $v:\T^{\mathfrak d}\to\R$ and a fixed frequency $\omega\in\T^{\mathfrak d}$, we study the family of discrete Schr\"odinger operators on $\ell^2(\Z)$ defined by
\[
 (H_xu)(j)=u(j+1)+u(j-1)+v(x+j\omega)u(j)\qquad(j\in\Z).
\]
We assume that $\omega$ satisfies the Diophantine condition: there exist $\gamma>0$ and $\tau\ge\mathfrak d$ such that
\begin{equation}\label{eq:dc}
 \|k\cdot\omega\|_{\T}\ge\gamma |k|_\infty^{-\tau}
 \qquad(0\ne k\in\Z^{\mathfrak d}),\qquad \|a\|_{\T}=\dist(a,\Z).
\end{equation}
For complex energy $E\in\C$, the one-step transfer matrix and the $n$-step transfer matrix are defined by
\[
 A(x,E)=\begin{pmatrix}E-v(x)&-1\\1&0\end{pmatrix},
 \qquad T_n(x,E)=A(x+(n-1)\omega,E)\cdots A(x,E).
\]
The same formula extends to complex phases in a strip on which $v$ is holomorphic. Since $\det A=1$, $\det T_n=1$ and the two singular values $s_1\ge s_2>0$ satisfy $s_1s_2=1$. Thus $\|T_n\|=s_1\ge1$ in the Euclidean operator norm.
The Lyapunov exponent is defined by
\[
 L(E)=\lim_{n\to\infty} L_n(E),\qquad
 L_n(E)=\frac1n\int_{\T^{\mathfrak d}}\log\|T_n(x,E)\|\dd x,
\]
where all matrix norms are Euclidean operator norms unless specified otherwise.
The identity $T_{n+m}(x,E)=T_m(x+n\omega,E)T_n(x,E)$ and Haar invariance give
$(n+m)L_{n+m}\le nL_n+mL_m$. Thus the limit equals $\inf_n L_n$ by subadditivity. Each $L_n$ is continuous and
$P_+=\{E\in\R:L(E)>0\}=\bigcup_{k\ge1}\bigcap_{n\ge1}\{E\in\R:L_n(E)\ge1/k\}$ is Borel.

Denote by $\mu_x^j$ the spectral measure of $H_x$ associated with the $j$th standard basis vector of $\ell^2(\Z)$.
To keep track of the phase dependence, we define the joint spectral measure $\rho$ and its energy marginal $\nu$, the density of states measure, by
\[
 \rho(\dd x,\dd E)=\dd x\,\mu_x^0(\dd E),\qquad
 \nu(\dd E)=\int_{\T^{\mathfrak d}}\mu_x^0(\dd E)\dd x.
\]
In particular, a Borel set $A$ of spectral pairs is $\rho$-null if and only if $\mu_x^0(\{E:(x,E)\in A\})=0$ for Lebesgue-almost every $x\in\T^{\mathfrak d}$.
Indeed, $x\mapsto H_x$ is norm continuous by the uniform continuity of $v$, so continuous functional calculus followed by a monotone class argument yields a Borel spectral kernel.
For the shift $(S_j u)(i)=u(i+j)$ we have $S_j H_x=H_{x+j\omega}S_j$ and $S_j\delta_j=\delta_0$, so for each Borel energy set $D$,
\[
 \mu_x^j(D)=\|\1_D(H_x)\delta_j\|^2
 =\|S_j\1_D(H_x)\delta_j\|^2
 =\|\1_D(H_{x+j\omega})\delta_0\|^2=\mu_{x+j\omega}^0(D).
\]
For a $\rho$-conull Borel set $\mathcal G$ put
$X_0=\{x:\mu_x^0(\mathcal G_x^c)=0\}$, where $\mathcal G_x$ is the energy section. Then
$\int\mu_x^0(\mathcal G_x^c)\dd x=\rho(\mathcal G^c)=0$.
Hence $X=\bigcap_{j\in\Z}(X_0-j\omega)$ has full Haar measure, and on $X$
\[
 \mu_x^j\{E:(x+j\omega,E)\notin\mathcal G\}=0
                        \qquad(j\in\Z),
\]
where the energy is sampled from the corresponding site measure $\mu_x^j$.

\subsection{Motivation}\label{sec:motivation}

A central problem in the spectral theory of multifrequency quasiperiodic Schr\"odinger operators is whether nonperturbative Anderson localization holds for every fixed Diophantine frequency vector $\omega\in\T^{\mathfrak d}$ ($\mathfrak d\ge2$) and almost every phase $x\in\T^{\mathfrak d}$.
In the multifrequency analytic setting, Bourgain and Goldstein~\cite{BG} and Bourgain~\cite{B} established nonperturbative localization by fixing the phase $x$ and excluding a phase-dependent null set of frequencies; reversing the order of quantifiers by Fubini's theorem still leaves a possible null set of frequencies.
In one frequency ($\mathfrak d=1$), Cao, Shi and Zhang~\cite{CSZ} and Ge and Jitomirskaya~\cite{GJ2} recently proved nonperturbative localization throughout $P_+$ for every nonconstant real analytic potential, every fixed Diophantine frequency and almost every phase.

Extending this fixed-frequency result and method of \cite{CSZ} to several frequencies $\mathfrak d\ge2$ introduces a fundamental geometric obstruction.
Although the transfer matrices $A(x,E)$ remain $2\times2$, a regular energy level in the phase torus $\T^{\mathfrak d}$ can now contain a hypersurface patch of dimension $\mathfrak d-1$ rather than isolated points.
Counting isolated preimages of a single energy therefore no longer suffices to control returns near the level set.
The goal of this paper is to resolve this obstruction throughout the positive Lyapunov exponent region $P_+$ for every $\mathfrak d\ge2$ and every fixed Diophantine $\omega$, establishing simultaneously absolute continuity of $\nu|_{P_+}$, pure point spectrum for almost every phase and bilateral eigenfunction decay at the exact Lyapunov exponent.

\subsection{Main theorem}\label{sec:main-results}

Our main result is as follows.

\begin{theorem}[Localization at the Lyapunov exponent]\label{thm:main}
For every nonconstant real analytic $v$ and every fixed $\omega$
satisfying \eqref{eq:dc}, the density of states measure $\nu$
restricted to $P_+$ is absolutely continuous. There is a set
$X_{v,\omega}\subset\T^{\mathfrak d}$ of full Lebesgue measure
such that for every $x\in X_{v,\omega}$ the range of
$\1_{P_+}(H_x)$ has an orthonormal basis of eigenfunctions.

For every such $x$, every eigenvalue $E\in P_+$ of $H_x$ and
every corresponding nonzero eigenfunction $u$, put
$U_u(j)=(u(j),u(j-1))^t$. For every
$0<\kappa<1/(80\mathfrak d^2(\mathfrak d+\tau+1))$ one has
\begin{equation}\label{eq:exact-rate}
 \log\frac{\|U_u(j)\|}{\|U_u(0)\|}
      =-L(E)|j|+O_{v,\omega,\gamma,\tau,x,E,u,\kappa}\big((1+|j|)^{1-\kappa}\big)
                        \qquad(j\in\Z).
\end{equation}
In particular, for either sign and with $\log 0=-\infty$,
\[
 \lim_{N\to\infty}\frac{\log\|U_u(\pm N)\|}{N}
 =\limsup_{N\to\infty}\frac{\log|u(\pm N)|}{N}=-L(E).
\]
\end{theorem}

\begin{remark}
The full-measure phase set $X_{v,\omega}$ in Theorem~\ref{thm:main} is independent of $E$, $u$ and $\kappa$.
Using consecutive entries $U_u(j)=(u(j),u(j-1))^t$ accounts for possible zeros of $u$. Estimate~\eqref{eq:exact-rate} controls the logarithmic decay rate up to a sublinear power error and does not assert a bounded prefactor at the exact exponent.

Theorem~\ref{thm:main} also covers a single Diophantine frequency by appending a second angle on which $v$ does not depend.
Indeed, choose an exponent $\tau'>\max(\tau,2)$. For a uniform new frequency $\alpha$, $k_1\omega+k_2\alpha$ is uniform modulo one when $k_2\ne0$. Since $(2r+1)^2-(2r-1)^2=8r$,
\[
 \sum_{k_2\ne0,\,k_1\in\Z}
 \Leb\{\alpha:\|k_1\omega+k_2\alpha\|_{\T}<|k|_\infty^{-\tau'}\}
 \le16\sum_{r\ge1}r^{1-\tau'}<\infty.
\]
By Borel--Cantelli the set $F$ of violations is almost surely finite, and the countable union of exact resonances is null. For such an $\alpha$ use the positive constant
$\min(\{\gamma\}\cup\{|k|_\infty^{\tau'}\|k_1\omega+k_2\alpha\|_{\T}:k\in F\})$,
which also covers $k_2=0$ since $\tau'>\tau$. The transfer matrices, spectral measures and Lyapunov exponent are unchanged. Writing $\widetilde X$ for the full-measure phase set of this two-angle family, Fubini gives
\[
 0=|\widetilde X^c|=\int_\T|\{\phi\in\T:(x,\phi)\notin\widetilde X\}|\dd x.
\]
Thus for almost every $x$ one can choose a single $\phi$ valid for all the eigenpairs and all the allowed exponents. This gives the one-frequency conclusion with the exponent corresponding to dimension two and $\tau'$.
\end{remark}

\begin{remark}\label{rem:comparison}
Theorem~\ref{thm:main} extends the fixed-Diophantine localization theorem of~\cite{CSZ} from one frequency to arbitrary $\mathfrak d\ge2$ throughout $P_+$ and complements the multifrequency arithmetic localization theorem of Bourgain~\cite{B}, where the phase is fixed and a phase-dependent null set of frequencies is excluded.
Combined with Bourgain's uniform positivity theorem~\cite{B}, Theorem~\ref{thm:main} applies on the entire spectrum for $v=\lambda V$ with $\lambda>\lambda_0(V)$, for every nonconstant real analytic $V$ on $\T^{\mathfrak d}$ and every fixed rotation $\omega$ satisfying \eqref{eq:dc}.
Here the coupling threshold $\lambda_0(V)$ is independent of $\omega$, whereas the full-measure phase set $X_{\lambda V,\omega}$ may depend on $\lambda$.
\end{remark}

\subsection{Related work}\label{sec:related-work}

For one-dimensional quasiperiodic Schr\"odinger operators with a single frequency, the study of Anderson localization dates back to the pioneering work of Sinai~\cite{Sinai} and Fr\"ohlich, Spencer and Wittwer~\cite{FSW} on cosine-type potentials.
Using a perturbative KAM scheme, Eliasson~\cite{E} proved pure point spectrum for Gevrey potentials satisfying a transversality condition.
For the almost Mathieu operator, Jitomirskaya introduced a nonperturbative approach to localization in~\cite{Jit94} and subsequently proved Anderson localization throughout the supercritical regime for every Diophantine frequency and almost every phase~\cite{J}.
For general analytic potentials, Bourgain and Goldstein~\cite{BG} established nonperturbative Anderson localization under positivity of the Lyapunov exponent, fixing the phase and excluding a phase-dependent null set of frequencies.
For every fixed Diophantine frequency, Cao, Shi and Zhang~\cite{CSZ1} and Li, Wang, You and Zhou~\cite{LWYZ} established Anderson localization for arbitrary nonconstant real analytic potentials in the perturbative regime.
For the almost Mathieu operator, Avila, You and Zhou~\cite{AYZ} and Jitomirskaya and Liu~\cite{JL} extended localization to Liouville frequencies in the sharp arithmetic regime.
Further nonperturbative results were obtained on the first supercritical stratum of Avila's global theory~\cite{Avi}, where the acceleration equals one~\cite{HS,GJ1}.
Most recently, Cao, Shi and Zhang~\cite{CSZ} and Ge and Jitomirskaya~\cite{GJ2} independently proved Anderson localization throughout the positive Lyapunov exponent regime for every nonconstant real analytic potential, every Diophantine frequency and almost every phase.

In the multifrequency setting ($\mathfrak d\ge2$), Chulaevsky and Sinai~\cite{CS} proved Anderson localization in the perturbative regime for a class of smooth two-frequency potentials.
Bourgain and Goldstein~\cite{BG} obtained a nonperturbative result for analytic potentials in several variables, again excluding a phase-dependent null set of frequencies.
By extending the frequency-free Sorets--Spencer estimate~\cite{SS} to potentials of several variables, Bourgain~\cite{B} proved uniform positivity of the Lyapunov exponent at sufficiently large coupling and deduced nonperturbative Anderson localization for arbitrary nonconstant real analytic potentials on $\T^{\mathfrak d}$ outside a phase-dependent null set of frequencies.
For further results on finite-volume localization and eigenvalue separation in the multifrequency setting, see Goldstein, Schlag and Voda~\cite{GSV}.

Our discussion of the literature on localization is far from exhaustive; we have focused on contributions bearing directly on Theorem~\ref{thm:main}.
As noted in Subsection~\ref{sec:motivation}, removing the phase-dependent frequency exclusion for $\mathfrak d\ge2$ requires controlling the $(\mathfrak d-1)$-dimensional geometry of energy level sets in $\T^{\mathfrak d}$, which motivates the proof strategy below.

\subsection{Main ideas and new ingredients of the proof (Summarized by AI)}\label{sec:main-ideas}

All three conclusions of Theorem~\ref{thm:main}---absolute continuity of $\nu|_{P_+}$, pure point spectrum on $P_+$ and the exact bilateral decay rate~\eqref{eq:exact-rate}---are driven by a single mechanism: we attach phase-derivative jets to $\rho$-typical spectral pairs, saturate the common kernel of the jet rows by integer returns and then use the resulting local translation structure to control finite-volume Dirichlet determinants and signed eigenvalue crossings. The proof is organized around four main ingredients.

\begin{enumerate}
\item \emph{Spectral sampling of phase derivatives.}
Finite intervals of different lengths admit no canonical matching of their ordered eigenvalues.
We couple levels across scales by their spectral weights at a common observation site; for levels close in energy, relative derivative estimates control the differences of their phase derivatives as well (Section~\ref{sec:jets}).
Passing to increasing lengths defines a sequence of phase derivatives, or jet, at $\rho$-almost every spectral pair. A nonzero first derivative then supplies a coordinate along which the density of the energy law can be bounded, yielding absolute continuity of $\nu|_{P_+}$ (Corollary~\ref{jet:dos}).

\item \emph{Counting centers and saturating the jet kernel.}
Independent rows of the jet select transverse coordinates in which the reference energy varies and a density bound on these coordinates controls the integral of the number of nearby levels (Sections~\ref{sec:columns}--\ref{sec:integer}).
Along the common kernel of the jet rows, translates of the same set may overlap; we limit this overlap by testing widely separated ranges of return times, since a large nearly tangential return across too many ranges would produce more independent columns than the dimension of the kernel.

To identify the kernel, we transport spectral mass along it and reflect crossings between intervals on opposite sides of the origin (Sections~\ref{sec:transport}--\ref{sec:saturation}).
Reflection reverses the velocity relative to the transported level up to a positive factor.
Recovering the transverse coordinates of competing preimages from their derivatives controls multiplicity and comparing absolute counts with tests insensitive to the positive factor yields a conditional mean identity.
Combined with an integer constraint on the integrated density of states, this identity forces the kernel to be spanned by projections of integer vectors; conditioning on the transverse coordinates then matches nearby levels with translates of a single local function (Section~\ref{sec:match}).

\item \emph{Simultaneous continuation of joint spectral subspaces.}
Two nearby levels may lie much closer than the perturbation errors incurred when enlarging an interval.
We continue their joint spectral subspace and recover separated groups of levels by inverting a finite average of translated traces (Sections~\ref{sec:islands}--\ref{sec:cmp}).
For consecutive observation sites, the off-diagonal entry of the compressed resolvent's matrix inverse has modulus equal to the reciprocal of the intervening Dirichlet determinant (Section~\ref{sec:passage}); a failure of decay therefore yields a lower bound on a single intervening determinant as the phase varies, which in turn yields pure point spectrum and a preliminary stretched exponential bound (Section~\ref{sec:capacity}).

\item \emph{Signed crossings and exclusion of distant approximate eigenvectors.}
The variation of the integrated density of states forces distinct ordered levels to cross a moving energy.
A logarithmic potential estimate bounds the number of crossings in gaps created at large scales, whereas at smaller scales even a short gap can contain many crossings.
We compare the net change in a long interval with weighted changes in short intervals and use the geometry of the translated level hypersurfaces to isolate the crossings responsible for the net change (Sections~\ref{sec:count}--\ref{sec:regular}).
This separation excludes distant approximate eigenvectors (Sections~\ref{sec:sharp}--\ref{sec:comparelast}), from which finite-interval determinant bounds deduce the bilateral rate~\eqref{eq:exact-rate} (Section~\ref{sec:ratetail}).
\end{enumerate}

\subsection{Outline of this paper}\label{sec:organization}

Sections~\ref{sec:growth}--\ref{sec:jets} establish transfer growth, construct phase-derivative jets and prove absolute continuity of $\nu|_{P_+}$.
Sections~\ref{sec:columns}--\ref{sec:saturation} relate the jet kernel to integer returns and identify it via transport and reflection.
Sections~\ref{sec:match}--\ref{sec:passage} match nearby levels and continue their joint subspace to bound a single intervening determinant.
Section~\ref{sec:capacity} proves pure point spectrum and a stretched exponential bound.
Sections~\ref{sec:count}--\ref{sec:regular} separate signed crossings in the scan parameter, Sections~\ref{sec:sharp}--\ref{sec:comparelast} exclude distant approximate eigenvectors and Section~\ref{sec:ratetail} deduces \eqref{eq:exact-rate}, completing the proof of Theorem~\ref{thm:main}.

\subsection{Acknowledgment of AI assistance}

The results of this paper emerged primarily from sustained and intensive interactions between the author  and a large language model (LLM). Throughout this process, the author  continually refined his  understanding of the problem, adjusted the direction of the research and guided the LLM in exploring possible approaches to the proof.  
The author  has  independently checked and verified some of the proofs in this paper and has  developed a substantial understanding of the main ideas underlying the argument, but not all the detail of the proof. The proof has also undergone multiple rounds of review by the LLM. The author's  own verification of the entire proof is still in progress. In view of the importance of the problem, I have decided to make the present version available on the Hexagon website, so as to facilitate exchange with interested colleagues. This version was generated by the LLM and has undergone preliminary revision by the author. We will later prepare a more accessible exposition of the results on the arXiv website and to develop a deeper understanding of the proof.

\section{Transfer growth for a fixed rotation}\label{sec:growth}

\subsection{Shared notation and conventions}\label{sec:shared-notation}

For an integer interval $I\subset\Z$, let $H_I(x)$ denote the restriction of $H_x$ with Dirichlet ends, allowing specified real diagonal changes of modulus at most one at either end.
We write $D_I(x,E)=\det(E-H_I(x))$ with the convention $D_\varnothing=1$. We abbreviate $D_I(x,E)$ to $D_I(E)$ when the phase $x$ is fixed.

We denote by $v^{[m]}$ the Fourier truncation of $v$ to frequencies $|k|_\infty\le m^2$; its uniform error on a smaller fixed complex strip is at most $\cst\ee^{-c m^2}$ by contour shifts.
The strip requires no quantitative hypothesis on $v$. The local
holomorphic extensions agree on overlaps about the real torus
and compactness gives a common strip of positive width. We work
on its smaller closed substrips, with constants depending on $v$.
Indeed, for widths $0<a'<a$ inside the strip, shifting by
$-\ci a(\operatorname{sgn} k_j)_j$ gives
\[
 |\widehat v(k)|\le \|v\|_a\ee^{-2\pi a|k|_1},\qquad
 \|v-v^{[m]}\|_{a'}\le\|v\|_a
 \sum_{|k|_\infty>m^2}\ee^{-2\pi(a-a')|k|_1}\le\cst\ee^{-c m^2},
\]
where $\|\cdot\|_a$ denotes the strip supremum, $|k|_1=\sum_j|k_j|$, and half the exponential suffices for summation.
Spatial sizes are rounded to integers where necessary. Middle halves exclude the two outer quarters up to integer rounding.

Throughout the paper, $\cst$ and $c$ denote positive constants that may change between occurrences.
Unless indicated otherwise, they may depend on the fixed sampling function $v$, the frequency $\omega$, the Diophantine constants $\gamma,\tau$ and the compact energy interval under consideration; after a typical spectral pair has been fixed, they may also depend on that pair and the finite choices made there, but remain independent of the growing lengths, starting sites and individual scan parameters.
We write $a\asymp b$ to indicate $c b\le a\le\cst b$ with positive constants following this dependence convention. The notation $\ll$ for scales with adjustable powers means a strict power separation unless the accompanying statement specifies a constant separation or a vanishing ratio.
The exponent $\xi$ in power savings may be decreased to a common positive value before choosing dependent scales.

\paragraph{Order of proof and exceptional sets.}
Two conclusions in the paper are stated before their proofs: Theorem~\ref{thm:main} is proved in Section~\ref{sec:ratetail}, while Proposition~\ref{prop:remote} is proved after the auxiliary results of Section~\ref{sec:sharp} via the argument of Sections~\ref{sec:twolines}--\ref{sec:comparelast}.
The first localization argument uses a polynomially bounded solution at a spectral pair and concludes in Section~\ref{sec:capacity}, before any counting measure on centered eigenfunctions is introduced; only this preliminary localization enters the second argument, so the linear exponential rate plays no role in comparing the last crossings.

We keep the potential $v$ and frequency $\omega$ fixed throughout. Once openness is established, the closed intervals with rational endpoints contained in $P_+$ give a countable cover.
Phase exceptions lift to spectral-pair exceptions via the phase marginal of $\rho$, whereas energy exceptions of Lebesgue measure zero lift via the energy marginal $\nu$ only after absolute continuity of $\nu|_{P_+}$ has been proved in Corollary~\ref{jet:dos}.
Changes of measure at a centered eigenfunction and choices of auxiliary endpoint data are specified where they occur and the final passage to all eigenpairs uses positive atomic weights at countably many sites.

In this section we derive two forms of control of the transfer matrices with $\omega$ fixed: a uniform upper bound that limits the loss at the ends of a product and interior block growth that allows us to cut the lattice with an exponentially small error.

\paragraph{Scale hierarchy guide.}
The estimates in this section apply to any fixed $v,\omega$ under the stated analyticity and arithmetic assumptions. In this section we abbreviate $d=\mathfrak d$. Define
\[
 \beta=\frac1{10(d+\tau+1)},\qquad b=\frac{\beta}{8d^2},\qquad \delta=b\beta.
\]
On a physical segment of length $N$ the block length $m$ and the number $Q$ of grid divisions per coordinate satisfy
\[
 1\ll m=\lfloor N^b\rfloor \ll Q=\lceil N^{\beta/(2d)}\rceil \ll N.
\]
The gaps in the powers are fixed since $b<\beta/(2d)<1$. The grid compares the orbit averages of the block growth rates with their space averages. We work on a compact energy interval $[-B,B]$ with $B>2+\|v\|_\infty$.
Constants in the section may depend on $v,B,d,\gamma,\tau$.

\subsection{Two consequences of Fourier approximation}

For a function $f$ on $\T^d$ let $S_N f(x)=N^{-1}\sum_{j=0}^{N-1} f(x+j\omega)$.
For every axis-parallel box $D$ we have
\begin{equation}\label{eq:discr}
 \sup_x|S_N\1_D(x)-|D||\le \cst N^{-\beta}.
\end{equation}
Indeed for $t\notin\Z$ the one-dimensional Fej\'er kernel satisfies
\[
 K_q(t)=\frac1q\left|\sum_{l=0}^{q-1}\ee^{2\pi\ci lt}\right|^2
 =\frac{\sin^2(\pi qt)}{q\sin^2(\pi t)}
 \le\min\left(q,\frac1{4q\|t\|_{\T}^2}\right),
\]
by the triangle inequality and $|\sin(\pi t)|\ge2\|t\|_{\T}$,
with $K_q(0)=q$. Its product in $d$ variables has first absolute moment at most
\[
 d\int_{\T}\|t\|_{\T}K_q(t)\dd t
 \le\cst_d\left(\int_0^{1/q}qt\dd t+
 \int_{1/q}^{1}\frac{\dd t}{qt}\right)
 \le\cst_d q^{-1}\log(2q).
\]
Majorize and minorize the indicator by $[0,1]$-valued functions $f$ linear in distance across an outer or inner layer of thickness $q^{-1/3}$. Then $\|f-\1_D\|_1\le\cst_d q^{-1/3}$ and
$\|f-f*K_q^{\otimes d}\|_\infty\le\cst_d q^{1/3}q^{-1}\log(2q)$. For $0<|k|_\infty\le q$, \eqref{eq:dc} gives
\[
 \left|\frac{1-\ee^{2\pi\ci Nk\cdot\omega}}
 {N(1-\ee^{2\pi\ci k\cdot\omega})}\right|
 \le\frac1{2N\|k\cdot\omega\|_{\T}}\le \frac{q^\tau}{2\gamma N}.
\]
Since $K_q\ge0$ has integral one and $\|f\|_\infty\le1$, all Fourier coefficients of $f*K_q^{\otimes d}$ have modulus at most one, and there are $(2q+1)^d-1\le 3^d q^d$ nonzero modes with $|k|_\infty\le q$. Hence
\[
 \Big|S_N(f*K_q^{\otimes d})(x)-\int f\dd x\Big|
 \le 3^d q^d\frac{q^\tau}{2\gamma N}
 \le \cst_{d,\gamma}\frac{q^{d+\tau}}{N}.
\]
For $q=\lfloor N^{1/(2(d+\tau+1))}\rfloor=\lfloor N^{5\beta}\rfloor$, note $q^{-2/3}\log(2q)\le\cst q^{-1/3}$, so the total error for either endpoint convention is
\[
 O\big(q^{-1/3}+q^{d+\tau}/N\big)
 =O\big(N^{-5\beta/3}+N^{-\frac{d+\tau+2}{2(d+\tau+1)}}\big)
 =O\big(N^{-5\beta/3}+N^{-1/2}\big)
 =O(N^{-\beta}),
\]
since $\beta=1/(10(d+\tau+1))<1/2$, proving \eqref{eq:discr}.

Let $g_n(x)=n^{-1}\log\|T_n(x,E)\|$ and $L_n=\int g_n$. On a fixed smaller complex strip the holomorphic function $\sum_{i,j}(T_n)_{ij}^2$ has modulus at most $\ee^{\cst n}$. On the real torus the sum is the squared Hilbert--Schmidt norm and is at least two. As above, the tail beyond coordinate degree $Kn$ is bounded by
$\cst\exp(\cst n-cKn)\le\ee^{-n}$ for fixed large $K$. Denote the resulting real polynomial by $P_n$. Since
$\|T_n\|^2\le\|T_n\|_{\rm HS}^2\le2\|T_n\|^2$, we have
$\frac12\|T_n\|^2\le P_n\le3\|T_n\|^2$.
 Thus
\begin{equation}\label{eq:pol}
 P_n\ge1,\qquad \left\|g_n-\frac{\log P_n}{2n}\right\|_\infty\le\frac{\cst}{n}.
\end{equation}

\begin{lemma}\label{lem:quad}
Uniformly in $x\in\T^d$ and $E\in[-B,B]$,
\[
 |S_N g_m(x)-L_m|\le\cst N^{-b},
 \qquad \|g_n-L_n\|_{L^1(\T^d)}\le\cst n^{-\beta}.
\]
\end{lemma}
\begin{proof}
For the first estimate, a nonzero trigonometric polynomial of coordinate degrees $\le D$ has zeros in at most $\cst_d D^d Q^{d-1}$ closed grid cells, for $D\ge1$. To check the claim, subdivide each circle into two half periods and use the tangent of $\pi$ times the centered coordinate. Clearing positive denominators yields a real polynomial of total degree $D'\le 2dD$ on a rectangular grid with $O(Q)$ cuts per direction. The univariate assertion follows by counting roots. In higher dimensions each grid face abuts at most two cells. In each direction at most $D'$ supporting hyperplanes have identically zero restriction, since each such plane gives a distinct linear factor. Applying induction on the other planes, the number of cells with a boundary zero is at most
\[
 \cst_d\big(Q(D')^{d-1}Q^{d-2}+D'Q^{d-1}\big)\le\cst'_dD^dQ^{d-1}.
\]

A remaining cell with an interior zero has boundary of one strict sign by connectedness. In the finite collection of these cells take $\eta\ne0$ so small that
$|\eta\sum_i t_i^{D'+1}|<\frac13\min_{\partial\,\mathrm{cell}}|P|$
throughout each cell. The perturbed polynomial $P+\eta\sum_i t_i^{D'+1}$ therefore has an interior extremum in each. The gradient equations $t_i^{D'}=-\partial_iP/(\eta(D'+1))$ reduce each $t_i^{D'}$ to lower degree. Modulo these equations the monomials with all exponents below $D'$ span the quotient. Evaluations at any distinct finite collection of common zeros are linearly independent by polynomial interpolation. Hence at most $(D')^d$ cells remain.

Apply the count to $P_m-c$ for every real $c$, treating constant polynomials directly. Write $p_m=(2m)^{-1}\log P_m\in[0,\cst]$. Each $\{p_m>t\}$ lies between the unions of cells contained in it and meeting it. With a disjoint endpoint convention the two volumes differ by at most $\cst m^d Q^{d-1}Q^{-d}$, and each union costs at most $\cst Q^dN^{-\beta}$ in \eqref{eq:discr}. Thus by \eqref{eq:pol} and the layer-cake formula
\[
 \left|S_N g_m-\int g_m\right|\le \frac{\cst}{m}
 +\int_0^{\cst}\left|S_N\1_{\{p_m>t\}}-|\{p_m>t\}|\right|\dd t
 \le\cst(m^{-1}+m^d/Q+Q^dN^{-\beta}).
\]
Here $m^{-1}\le2N^{-b}$, $m^d/Q\le N^{bd-\beta/(2d)}=N^{-3\beta/(8d)}$ and $Q^dN^{-\beta}\le 2^dN^{-\beta/2}$.

For the second estimate factor $P_n$ on each coordinate circle after clearing negative powers. Each of the at most $\cst n$ roots contributes a translate of $\log|\ee^{2\pi\ci t}-z|$ up to an additive constant. For $|z|>1$ the identity
$|\ee^{2\pi\ci t}-z|=|z||\ee^{2\pi\ci t}-1/\bar z|$
cancels the constant in translation differences. After rotation write
$f_\rho(t)=\log|\ee^{2\pi\ci t}-\rho|$ for $0\le\rho\le1$. Since
\[
 4\|t\|_{\T}\le|\ee^{2\pi\ci t}-1|
 \le|\ee^{2\pi\ci t}-\rho|+1-\rho\le2|\ee^{2\pi\ci t}-\rho|,
\]
we have $|f_\rho'(t)|\le 2\pi/|\ee^{2\pi\ci t}-\rho|\le\cst/\|t\|_{\T}$
and $|f_\rho(t)|\le\cst+|\log\|t\|_{\T}|$ off zero. For $0<h=|s|\le1/8$ and $0\le\theta\le1$,
$\|t+\theta s\|_{\T}\ge\|t\|_{\T}/2$ when $\|t\|_{\T}>2h$. Thus
\[
 \begin{aligned}
 \int_{\|t\|_{\T}>2h}|f_\rho(t+s)-f_\rho(t)|\dd t
 &\le\cst h\int_{2h}^{1/2}\frac{\dd r}{r}\le\cst h\log(2/h),\\
 \int_{\|t\|_{\T}\le2h}|f_\rho(t+s)-f_\rho(t)|\dd t
 &\le\cst\int_0^{3h}(1+|\log r|)\dd r\le\cst h\log(2/h).
 \end{aligned}
\]
For $1/8\le h\le1/2$ use $2\sup_\rho\|f_\rho\|_1<\infty$.
Summing over roots cancels the factor $1/(2n)$ up to a constant. For $p_n=(2n)^{-1}\log P_n$, telescoping over coordinates and applying concavity of $h\log(2/h)$ to the kernel first moment gives
\[
 \|p_n-p_n*K_q^{\otimes d}\|_1
 \le\cst_d\int_{\T}\|s\|_{\T}\log(2/\|s\|_{\T})K_q(s)\dd s
 \le\cst_d q^{-1}\log^2(2q)\le\cst_d q^{-1/2}.
\]
On the other hand $T_n(x+\omega)=A(x+n\omega)T_n(x)A(x)^{-1}$, and the end factors and their inverses are bounded. Hence
$\|g_n(\cdot+\omega)-g_n\|_\infty\le\cst/n$.
Writing $p=p_n*K_q^{\otimes d}$, averaging over $J=\lfloor\sqrt n\rfloor$ iterates and using \eqref{eq:pol} with the geometric sum bound, we get
\[
 \begin{aligned}
 \|g_n-L_n\|_1
 &\le\|g_n-S_Jg_n\|_1+\|S_J(g_n-p)\|_1
       +\left\|S_Jp-\int p\right\|_\infty+\left|\int(p-g_n)\right|\\
 &\le\frac{\cst}{J}\sum_{j=0}^{J-1}\frac jn
       +2\|g_n-p\|_1+\left\|S_Jp-\int p\right\|_\infty\\
 &\le\cst\bigl(J/n+1/n+q^{-1/2}+q^{d+\tau}/J\bigr),
 \end{aligned}
\]
using $\sum_{j=0}^{J-1}j/n\le J^2/(2n)$, $\|g_n-p\|_1\le\cst/n+\cst_d q^{-1/2}$ from \eqref{eq:pol}, and the geometric sum bound for $S_Jp-\int p$. For $q=\lfloor n^{1/(4(d+\tau+1))}\rfloor=\lfloor n^{5\beta/2}\rfloor$ and $J=\lfloor\sqrt n\rfloor$,
\[
 \frac{q^{d+\tau}}{J}
 \le 2n^{\frac{d+\tau}{4(d+\tau+1)}-\frac12}
 =2n^{-\frac{d+\tau+2}{4(d+\tau+1)}}
 \le 2n^{-1/4},\qquad
 q^{-1/2}\le 2n^{-5\beta/4},
\]
while $J/n\le n^{-1/2}$, so all four terms are $O(n^{-\beta})$.
\end{proof}

\subsection{A quantitative upper bound at a positive exponent}

\begin{lemma}\label{lem:upper}
For every fixed $E$ with $L(E)>0$ one has
\[
 \log\|T_N(x,E)\|\le N L(E)+\cst_E N^{1-b\beta}
 \quad (x\in\T^d,\ N\ge1).
\]
\end{lemma}
\begin{proof}
We give the four-block form of the avalanche principle needed here. Denote $L(E)$ by $\ell$ and let $A_i=T_n(x+(i-1)n\omega,E)$ for $1\le i\le4$.
For large $n$, $L_n,L_{2n}$ are within $\ell/100$ of $\ell$ by subadditivity and convergence. Outside a set of measure $\le\cst_E n^{-\beta}$, Lemma~\ref{lem:quad} and Markov's inequality put each normalized logarithm of the four single blocks and the three adjacent pairs within $\ell/50$ of $\ell$. Write $a_i=\|A_i\|$. The singular value decomposition yields
$A_i/a_i=u_i v_i^*+D_i$ with unit vectors and $\|D_i\|=a_i^{-2}\le\ee^{-1.96\ell n}$.
For $p_i=\|A_{i+1}A_i\|/(a_{i+1}a_i)$ and $q_i=|v_{i+1}^*u_i|$,
\[
 p_i\ge\exp((2\cdot0.98-2\cdot1.02)\ell n)=\ee^{-0.08\ell n},
 \qquad |p_i-q_i|\le(2^2-1)\ee^{-1.96\ell n}.
\]
Indeed every term except the product of rank-one factors contains at least one $D_i$. For four factors this gives
\[
 \left|\frac{\|A_4A_3A_2A_1\|}{\prod_i a_i}-\prod_{i=1}^3 p_i\right|
 \le(2^4-1)\ee^{-1.96\ell n}+\sum_{i=1}^3|q_i-p_i|.
\]
Since $\prod_i p_i\ge\ee^{-0.24\ell n}$, the relative error is at most $24\ee^{-1.72\ell n}$. Taking logarithms yields
\[
 \log\|A_4A_3A_2A_1\|
 =\sum_{i=1}^3\log\|A_{i+1}A_i\|-\log a_2-\log a_3
 +O_E(\ee^{-\ell n}).
\]
All terms are $O(n)$ on the exceptional set. Integration and
translation invariance yield
\[
 |4nL_{4n}-6nL_{2n}+2nL_n|
 \le\cst_E(\ee^{-\ell n}+n\,n^{-\beta}),
\]
so $|L_{4n}-\frac32 L_{2n}+\frac12 L_n|\le\cst_E n^{-\beta}$.
For $d_n=L_n-L_{2n}\ge0$ this means $d_{2n}\le d_n/2+\cst_E n^{-\beta}$. Appending a matrix with bounded norm and inverse gives $|(j+1)L_{j+1}-jL_j|\le\cst$, whence $|L_{j+1}-L_j|\le\cst'/j$. For odd $n=2r+1$,
\[
 d_n\le d_{2r}+|L_{2r+1}-L_{2r}|+|L_{4r+2}-L_{4r}|
 \le d_r/2+\cst_E r^{-\beta}.
\]

To include the odd lengths, let $r_j=\lfloor n/2^j\rfloor$ and stop at the first $J$ for which $r_J<n_0$, where $n_0\ge2$ is the fixed recursion threshold. Since $r_{j+1}=\lfloor r_j/2\rfloor$ and $r_{j+1}\ge r_j/3\ge n/(3\cdot 2^{j+1})$ for $j<J$, iterating $d_{r_j}\le d_{r_{j+1}}/2+\cst_E r_{j+1}^{-\beta}$ yields
\[
 d_n\le 2^{-J}d_{r_J}+\cst_E\sum_{j=0}^{J-1}2^{-j}r_{j+1}^{-\beta}
 \le 2^{-J}d_{r_J}+\cst'_E n^{-\beta}\sum_{j=0}^{J-1}2^{-(1-\beta)j}
 \le\cst''_E n^{-\beta}.
\]
Here $d_{r_J}$ is bounded on a finite set of lengths, $r_J=\lfloor n/2^J\rfloor<n_0$ implies $2^{-J}<(n_0+1)/n=O_E(n^{-1})$, and $\sum_{j=0}^\infty 2^{-(1-\beta)j}=(1-2^{\beta-1})^{-1}<\infty$. Consequently
$L_n-\ell=\sum_{j\ge0}d_{2^j n}\le\cst_E n^{-\beta}/(1-2^{-\beta})$.
Averaging over the $m$ offsets of length-$m$ blocks counts each full block once, with two remainders of length $<m$ per offset. Since $g_m\ge0$,
\[
 \begin{aligned}
 \log\|T_N(x,E)\|
 &\le\cst m+\frac1m\sum_{j=0}^{N-m}\log\|T_m(x+j\omega,E)\|
 \le\cst m+N S_Ng_m(x)\\
 &\le N\ell+\cst_E(m+N^{1-b}+Nm^{-\beta})
 \le N\ell+\cst_E N^{1-b\beta}
 \end{aligned}
\]
by Lemma~\ref{lem:quad}.
\end{proof}

For later use, the constants in this argument are locally uniform near each $E_0$ with $\ell_0=L(E_0)>0$. Choose $n_0$ so large that
$|L_m(E_0)-\ell_0|<\ell_0/10^5$ for $m\ge n_0$. For $n_0\le m\le 4n_0$ keep the difference below $\ell_0/10^4$ throughout a neighborhood by continuity. The four-block calculation with reference $\ell_0$ works while the inputs lie within $\ell_0/100$. For $n_0\le n<2n_0$, while the recursion applies through the step giving $d_{2^J n}$, we have
\[
 \sum_{j=0}^Jd_{2^j n}
 \le d_n+\tfrac12\sum_{j=0}^{J-1}d_{2^j n}
   +\cst_{\ell_0}n_0^{-\beta}\sum_{j\ge0}2^{-j\beta},
 \qquad
 \sum_{j=0}^Jd_{2^j n}\le2d_n+\cst'_{\ell_0} n_0^{-\beta}.
\]
Enlarge $n_0$ before choosing the neighborhood so the sum is less than $\ell_0/200$. Induction preserves the hypothesis along every such sequence. For any $m\ge n_0$ choose $j$ with $2^j n_0\le m<2^{j+1}n_0$ and take $m'=2^j\lfloor m/2^j\rfloor$. Then $|L_m-L_{m'}|\le \cst(m-m')/m'\le\cst/n_0$ by the endpoint estimate. The spare margin therefore covers all lengths, including those in the odd-index comparison. In particular $\{L>0\}$ is open, $L$ is continuous there and the upper bound is uniform on compact subsets. We work on a compact interval inside this open set, allowing a slightly larger compact interval whenever required. A countable exhaustion suffices.

\begin{lemma}\label{lem:deviations}
For some $\xi>0$, uniformly in the indicated energies,
\[
 \Leb\{x:\log\|T_n(x,E)\|<n L(E)-n^{1-\xi}\}\le \ee^{-n^\xi}
\]
for all sufficiently large $n$.
\end{lemma}
\begin{proof}
Fix $y\ne0$ with $|y|<a$ inside a fixed strip of width $a$. For unit vectors $u,v_0$, apply Hadamard's three-lines theorem to
$u^*T_n(x+\zeta y/|y|,E)v_0$ on $0\le\Im\zeta\le a$. The real upper bound and the product bound on the top give, with $\theta=|y|/a$,
\[
 n^{-1}\log\|T_n(x+\ci y,E)\|
 \le(1-\theta)(L(E)+\cst n^{-\delta})+\cst\theta
 \le L(E)+\cst'(n^{-\delta}+|y|).
\]
Since $L_n\ge L$,
\[
 n^{-\delta/4}\Leb\{g_n<L-n^{-\delta/4}\}
 \le\int(L-g_n)_+\le\int(g_n-L)_+\le\cst n^{-\delta}.
\]
Partition each coordinate circle into arcs of lengths between
$h=n^{-\delta/(4d)}$ and $2h$. Every product of $d$ arcs has
volume at least $h^d=n^{-\delta/4}$. This volume exceeds
$\cst n^{-3\delta/4}$ for large $n$, so each product contains
a witness where $g_n\ge L-n^{-\delta/4}$.

Consider one arc with the other $d-1$ coordinates fixed.
Suppose the arc contains a witness where $g_n\ge L-n^{-a}$ with
$0<a\le\delta/4$. Select a scalar matrix element between unit
vectors attaining the norm there and center a disc of radius
$R=n^{-\delta/(8d)}$ at the witness. The entire arc lies in the
concentric quarter disc for large $n$, since $h=R^2$. Divide the
element by $\exp(nL+\cst nR)$ so that its modulus is at most one.
Its negative log modulus at the center is at most
$D=\cst n(R+n^{-a})$. For the normalized element $F$, Jensen's formula (by a radial limit) gives
\[
 \#\{j:|z_j|\le R/2\}\log2
 \le\sum_{|z_j|<R}\log(R/|z_j|)\le-\log|F(0)|\le D,
\]
with coordinates centered at the witness and zeros repeated by multiplicity.
Let $B(z)=\prod_{|z_j|\le R/2}\frac{R(z-z_j)}{R^2-\bar z_j z}$ be the Blaschke product over the zeros in $|z|\le R/2$. Each factor has modulus one on $|z|=R$, and for $|z|\le R/4$ and $|z_j|\le R/2$ we have $|R^2-\bar z_j z|\le R^2+R^2/8<2R^2$, so
\[
 \left|\frac{R(z-z_j)}{R^2-\bar z_j z}\right|\ge\frac{|z-z_j|}{2R}.
\]
The quotient $F/B$ is holomorphic and zero-free on $|z|<R/2$ with $|F/B|\le1$ on $|z|\le R$ by the maximum principle. Applying Harnack's inequality to the nonnegative harmonic function $-\log|F/B|$ on $|z|<R/2$ gives, for $|z|\le R/4$,
\[
 -\log|F(z)/B(z)|
 \le\frac{R/2+R/4}{R/2-R/4}\bigl(-\log|F(0)/B(0)|\bigr)
 =3\bigl(-\log|F(0)|+\log|B(0)|\bigr)\le 3D,
\]
since $|B(0)|\le1$ and $-\log|F(0)|\le D$. With $a'=\min(a,\delta/(8d))$, remove
intervals of radius $\exp(-n^{a'/4})$ about the projected zeros.
The total length removed is at most
$2(D/\log2)\exp(-n^{a'/4})\le\exp(-n^{a'/5})$.
Elsewhere $-\log|F|\le3D+(D/\log2)(n^{a'/4}+\log2)
=O(n^{1-3a'/4})$, so $g_n\ge L-n^{-a'/2}$.
The estimate is uniform in the fixed coordinates and in the witness.

In each product box start at its witness. Introduce
$a_0=\delta/4$ and $a_j=\delta/(8d\,2^j)$ for $1\le j\le d$.
After varying the first $j-1$ coordinates keep the points where
$g_n\ge L-n^{-a_{j-1}}$, with all remaining coordinates still
at their witness values. At each such point apply the arc
estimate to coordinate $j$, with $a=a_{j-1}$ and $a'=2a_j$.
The surviving points satisfy $g_n\ge L-n^{-a_j}$. At each step
one may take the actual sublevel set as the exceptional set, so
Fubini's theorem applies without choosing zeros measurably.
Summation over $j$ and the boxes bounds the total exceptional
measure by $\cst_d h^{-d}\exp(-n^{2a_d/5})$. Taking
$0<\xi<2a_d/5$ proves the assertion.
\end{proof}

\subsection{Cuts and local measures}

\begin{lemma}\label{lem:cuts}
There are $A>1$ and $\xi,c>0$ with the following property. In every strip of $\lceil l^A\rceil$ consecutive sites, for each sufficiently large $l$, each real phase and each energy in the compact interval, there is a Dirichlet interval $I$ of length between $l-2$ and $l$ with its two neighboring sites still in the strip. For complex perturbations of phase and energy, or diagonal errors, of size at most $\exp(-l^{1-\xi})$, the perturbed Green matrix satisfies
\[
 |G_I(i,j)|\le \exp(\cst l^{1-2\xi}-c|i-j|).
\]
At the two sites of its middle bond any vector $u$ solving the perturbed equation with error $f$ therefore satisfies
\[
 |u(i)|\le \ee^{-c' l}\max_{I^+}|u|+\ee^{\cst' l^{1-2\xi}}\max_I|f|,
\]
where $I^+$ adds the two neighboring sites. The bond and the interval are chosen before the perturbations.
\end{lemma}
\begin{proof}
For the unperturbed energy $E$, some real phase has $\log\|T_l\|\ge lL_l\ge lL(E)$. At that phase the squared Hilbert--Schmidt norm is at least $\exp(2lL(E))$. Thus the maximum of the polynomial $P_l$ constructed for \eqref{eq:pol} is at least $\exp(2lL(E))-\ee^{-l}$. At a maximizer $x_0$, Bernstein's inequality gives
\[
 |P_l(x_0+h)-P_l(x_0)|\le \sum_{j=1}^d|h_j|\|\partial_jP_l\|_\infty
 \le\cst_d l\|h\|_\infty\max P_l\le\tfrac12\max P_l
\]
for $\|h\|_\infty\le c/l$ with sufficiently small $c$. For the $M=\lceil l^A\rceil-2(l+2)$ remaining sites, the fraction visiting this box is at least
$(c/l)^d-\cst M^{-\beta}>0$ by \eqref{eq:discr} when $A\beta>d+1$. At such a visit,
$\max_{i,j}|(T_l)_{ij}|\ge\frac12(P_l-\ee^{-l})^{1/2}\ge c_1\exp(lL)$.
For a block beginning at $p$ and ending at $q=p+l-1$, expansion at the last site gives $D_{[p,q]}=(E-v(x+q\omega))D_{[p,q-1]}-D_{[p,q-2]}$. Thus for $l\ge2$
\[
 T_l(x+p\omega,E)=
 \begin{pmatrix}D_{[p,q]}&-D_{[p+1,q]}\\
 D_{[p,q-1]}&-D_{[p+1,q-1]}\end{pmatrix}.
\]
Choose the corresponding $I=[a,b']$ and its middle bond.

For the unperturbed inverse $G=(E-H_I(x))^{-1}$, Cramer's rule and Lemma~\ref{lem:upper} yield for $i\le j$
\[
 \begin{aligned}
 |G(i,j)|&=\frac{|D_{[a,i-1]}||D_{[j+1,b']}|}{|D_I|}\\
 &\le c_1^{-1}\exp\big(((i-a)+(b'-j)-l)L+\cst l^{1-\delta}\big)\\
 &\le c_1^{-1}\exp\big(-(|i-j|+1)L+\cst l^{1-\delta}\big),
 \end{aligned}
\]
also for $i>j$ by symmetry. For $\|B\|_c=\max_i\sum_j|B_{ij}|\ee^{c|i-j|}$ and $2c<\inf L$,
\[
 \begin{aligned}
 \|G\|_c&\le\cst\ee^{\cst l^{1-\delta}}
 \left(1+\frac{2\ee^{-c}}{1-\ee^{-c}}\right)\le\ee^{\cst' l^{1-\delta}},\\
 \|B_1B_2\|_c&\le\max_i\sum_k|(B_1)_{ik}|\ee^{c|i-k|}
 \sum_j|(B_2)_{kj}|\ee^{c|k-j|}
 \le\|B_1\|_c\|B_2\|_c.
 \end{aligned}
\]
Let $V$ be the change of diagonal potential minus the energy shift. Bounded phase derivatives and $3\xi<\delta$ give
$\|GV\|_c\le\cst\exp(\cst' l^{1-\delta}-l^{1-\xi})<1/2$.
The perturbed inverse satisfies
\[
 \|G_I\|_c=\|(G^{-1}-V)^{-1}\|_c
 =\left\|\sum_{k\ge0}(GV)^kG\right\|_c
 \le\frac{\|G\|_c}{1-\|GV\|_c}\le2\|G\|_c.
\]
Both sites $i$ of the chosen bond have $\min(i-a,b'-i)\ge l/2-3$.
The boundary values $u(a-1),u(b'+1)$ enter in rows $a,b'$, respectively, so
\[
 |u(i)|\le\|G_I\|_c\big(2\ee^{-c(l/2-3)}\max_{I^+}|u|+\max_I|f|\big).
\]
Since $l^{1-\delta}=o(l^{1-2\xi})=o(l)$, this proves both estimates.
\end{proof}

We use the same lemma with $l=\lfloor m^t\rfloor$ for any fixed $t>0$ such that the available strip is longer than $2m^{At}$. In particular for strips of length comparable to $\sqrt m$ we may arrange
\[
 0<t(1-\xi)<s<t<1/(2A).
\]
Indeed $l^A/\sqrt m\le m^{At-1/2}\to0$, and
\[
 \frac{\exp(-m^s)}{\exp(-l^{1-\xi})}
 \le\exp(-m^s+m^{t(1-\xi)})\longrightarrow0,
\]
allowing this imaginary part with decay $\exp(-c'm^t)$ on the cut. In applications at a real energy one may choose a different $t$.

\begin{lemma}\label{lem:dos}
The density of states satisfies
\[
 \nu([E-h,E+h])\le \cst\exp(-c|\log h|^\xi),\qquad 0<h<1/2,
\]
on the compact energy interval, after a possible decrease of $\xi$.
\end{lemma}
\begin{proof}
Use the transfer on a fixed interval of length $l=\lceil|\log h|\rceil$ centered at zero. By Lemma~\ref{lem:deviations} outside a set of measure $\le\exp(-l^\xi)$ the determinant chosen as in Lemma~\ref{lem:cuts} loses at most $l^{1-\xi}+O(1)$ in the logarithm. For every unit vector in the full spectral subspace of $[E-h,E+h]$ the residual at $E$ has norm at most $h$. The Green formula at zero bounds its central entry by $\exp(-c l)+h\exp(\cst l^{1-\xi})$ after reducing $\xi$. Indeed, if $\Pi=\1_{[E-h,E+h]}(H_x)$, then
\[
 \mu_x^0([E-h,E+h])=\|\Pi\delta_0\|^2
     =\sup_{u\in\operatorname{ran}\Pi,\ \|u\|\le1}|u(0)|^2.
\]
Integrating in phase and using $\|\Pi\|\le1$ on the exceptional set gives
\[
 \nu([E-h,E+h])\le\ee^{-l^\xi}+
 (\ee^{-cl}+\ee^{1-l+\cst l^{1-\xi}})^2\le\cst\ee^{-c'l^\xi},
\]
since $h\le\ee^{1-l}$. Enlarging the constant covers bounded $l$.
\end{proof}

\subsection{Counting functions and logarithmic determinants}

Let $N_\nu(w)=\nu((-\infty,w])$. The mean of the normalized Dirichlet eigenvalue measure of length $m$ converges weakly to $\nu$. Indeed for a polynomial of degree $j$ all diagonal entries at distance greater than $j$ from the ends agree with the infinite-volume ones. Thus, for such a polynomial $p$,
\[
 \left|\frac1m\int\tr p(H_{[1,m]}(x))\dd x-\int p\dd\nu\right|
 \le\frac{4(j+1)}m\max_{[-B,B]}|p|,
\]
by covariance and the two boundary strips. Uniform approximation gives weak convergence.
We recall the Thouless formula in the normalization of this paper,
\begin{equation}\label{eq:thouless}
 L(w)=\int\log|w-y|\dd\nu(y).
\end{equation}
For nonreal $w$, the Dirichlet determinant is the first transfer entry. The other entries divided by that determinant are signed diagonal resolvent entries or the determinant of the resolvent restricted to the two ends, by Jacobi's complementary minor identity. Writing $\eta=|\Im w|$, the resolvent norm is at most $\eta^{-1}$, so
\[
 1\le\frac{\|T_m\|}{|D_{[0,m-1]}|}
 \le (1+2\eta^{-2}+\eta^{-4})^{1/2}.
\]
The normalized log discrepancy is at most $m^{-1}\log(1+\eta^{-2})$. Weak convergence applied to $\log|w-y|$ gives \eqref{eq:thouless}.

For real $w$, upper semicontinuity and monotone convergence after subtraction from a constant give
$L(w)\ge\lim_{h\downarrow0}L(w+\ci h)=\int\log|w-y|\dd\nu(y)$.
Conversely the sub-mean inequality for the finite normalized log norm passes to $L$ on circles by bounded convergence. For $h>0$, Jensen's formula gives
\[
 L(w)\le\int_0^{2\pi} L(w+h\ee^{\ci\theta})\frac{\dd\theta}{2\pi}
 =\int\log\max(|w-y|,h)\dd\nu(y).
\]
The two real intersections have angular measure zero, and the integrals may be interchanged after subtracting the kernel from an upper bound. Letting $h\downarrow0$ proves equality. If $[w-h,w+h]$ meets the support and $0<h<1/2$, then $|w|\le B+1$, whence
$0\le L(w)\le \nu([w-h,w+h])\log h+\log(2B+1)$.
Thus $\nu([w-h,w+h])\le\log(2B+1)/|\log h|$ uniformly in $w$, also when the interval misses the support.

\begin{lemma}\label{lem:discrepancy}
Uniformly for intervals $I$ of $m$ sites, all phases, real $w$ and real end conditions of modulus at most one,
\[
 \left|m^{-1}\#\{\lambda\in\spec H_I(x):\lambda\le w\}-N_\nu(w)\right|
 \le\cst m^{-\xi}
\]
for some $\xi>0$, with multiplicities. The bound holds also with strict inequality and for any Fourier cutoff of order at least $m$, after reducing $\xi$.
\end{lemma}
\begin{proof}
Let $F_l(x,w)$ denote the normalized Dirichlet count starting at zero. Cutting a length $kl$ into $k$ lengths $l$ changes rank by at most $2(k-1)$, so
\[
 \left|\int F_{kl}\dd x-\int F_l\dd x\right|\le\frac{2(k-1)}{kl},
 \qquad \left|N_\nu(w)-\int F_l\dd x\right|\le\frac2l
\]
by covariance, weak convergence and continuity. In an interval $I$ of length $m$ starting at $p$, partition into lengths $l=\lfloor m^b\rfloor$ and average over $l$ offsets. Every full block appears once. At most $m/l+1$ cuts, two end changes, fewer than $2l$ leftover sites and $l-1$ missing starts give
\[
 \left|\frac{\#\{\lambda\le w\}}m-S_mF_l(x+p\omega,w)\right|
 \le\frac{2(m/l+1)+2+3l}{m}.
\]

Approximate $v$ at degree $l$, denoting the corresponding normalized count by $\widetilde F_l$. For $\epsilon_l=\cst\ee^{-cl}$ bounding the uniform error, Weyl's inequality gives
\[
 F_l(x,w-2\epsilon_l)\le\widetilde F_l(x,w-\epsilon_l)
 \le F_l(x,w)\le\widetilde F_l(x,w+\epsilon_l)\le F_l(x,w+2\epsilon_l).
\] At each test value the approximated count is constant on a cell avoiding the zero set of the characteristic polynomial. If the polynomial at this energy vanishes identically in phase, the energy is a simple eigenvalue throughout and its index is constant. Otherwise the grid estimate of Lemma~\ref{lem:quad} applies with degree $\cst l^2$ and $Q=\lceil m^{\beta/(2d)}\rceil$. The orbit-to-mean error is
$O(l^{2d}/Q+Q^d m^{-\beta})$. The two shifted means for the true potential differ from $N_\nu(w)$ by at most
\[
 2/l+\nu([w-2\epsilon_l,w+2\epsilon_l])
 \le 2/l+\cst/|\log(2\epsilon_l)|=O(1/l)
\]
for large $l$. For the cutoff variant, eigenvalues move by at most $\cst\ee^{-cm}$ and the additional change of $N_\nu$ is $O(1/m)$. For strict counts take the limit from below.
In particular for the true sampling one may keep the power $b$
itself. Indeed $l^{2d}/Q\le m^{2db-\beta/(2d)}=m^{-\beta/(4d)}$ and
$Q^dm^{-\beta}=O(m^{-\beta/2})$, while $l^{-1}+l/m=O(m^{-b})$.
Later decreases of the common exponent $\xi$ do not change this
estimate.
\end{proof}

Call $E$ regular for $\nu$ if $0<N_\nu'(E)<\infty$ and
\[
 \sup_{h>0}\left|\int_{|y-E|>h}(y-E)^{-1}\dd\nu(y)\right|<\infty.
\]
The principal-value theorem for the Hilbert transform of a finite measure yields the second condition for Lebesgue almost every $E$. On any open set where $\nu$ is absolutely continuous, both conditions hold $\nu$-almost everywhere, by the Lebesgue differentiation theorem. We only use regularity after verifying the measure to which this conclusion applies.

\begin{lemma}\label{lem:clip}
Fix a regular $E$ and let $m=|I|$. The following bounds are uniform in phase, position and real end conditions of modulus at most one. They permit Fourier truncations as in Lemma~\ref{lem:discrepancy}. Write $\lambda_j$ for the real eigenvalues. For $s\ge 1$ and $|w-E|\le\ee^{-s}$,
\[
 \left|\sum_j\log\max(|w-\lambda_j|,\ee^{-s})-mL(E)\right|
 \le\cst_E\big(m\ee^{-s}+(1+s)m^{1-\xi}\big).
\]
For complex $w$ and complex phase displacements $z$ such that $|z|+|w-E|\le \cst_0 r$ with $0<r\ll1$,
\[
 \log|D_I(x+z,w)|\le mL(E)+\cst_{E,\cst_0}\big(mr+m^{1-\xi}\big),
\]
possibly with a smaller $\xi>0$. The first assertion also holds for a bounded number of components of total length $m$ and for an orthogonal compression of fixed codimension, with an additional constant depending on the number of components and the codimension.
\end{lemma}
\begin{proof}
For any small $u>0$ and $|w-E|\le \cst_0u$, either of the log functions
\[
 \log\max(|y-w|,u),\qquad
 \tfrac12\log\big((y-\Re w)^2+\cst_1^2u^2\big),\qquad \cst_1\ge1,
\]
has $\nu$-integral $L(E)+O_{E,\cst_0,\cst_1}(u)$. Write $K=2(\cst_0+\cst_1+1)$ and $t=y-E$. On $|t|\le Ku$ either test minus $\log u$ is bounded, and
\[
 \int_{|t|\le Ku}|\log(|t|/u)|\dd\nu
 \le\log K\,\nu\{|t|\le Ku\}+
 \int_0^\infty\nu\{|t|<u\ee^{-s}\}\dd s\le\cst_E u
\]
by the linear density bound. Outside, either test minus $\log|t|$ is
$\tfrac12\log(1-2(\Re w-E)/t+O(u^2/t^2))
=-(\Re w-E)/t+O(u^2/t^2)$.
The principal-value bound controls the first term. The remainder costs at most
$\cst_E\sum_{j\ge0}u^2(2^j Ku)^{-2}2^{j+1}Ku=O_E(u)$.

On a fixed interval $[a,b']$ containing the spectra and $\Re w$ in its interior, either test $f$ decreases then increases, allowing a flat part. Thus
$\int|f'|=f(a)+f(b')-2f(\Re w)\le\cst(1+|\log u|)$.
The normalized counting function $F$ agrees with $N_\nu$ at both ends, so
\[
 \left|\sum_j f(\lambda_j)-m\int f\dd\nu\right|
 =m\left|\int_a^{b'}(F-N_\nu)f'\dd y\right|
 \le\cst(1+|\log u|)m^{1-\xi}
\]
by Lemma~\ref{lem:discrepancy}. Set $u=\ee^{-s}$, enlarging constants for bounded $s$. For $k$ components of lengths $m_1,\ldots,m_k$ with $\sum_{i=1}^k m_i=m$, H\"older's inequality yields
\[
 \sum_{i=1}^k m_i^{1-\xi}
 \le k^\xi\Big(\sum_{i=1}^k m_i\Big)^{1-\xi}
 =k^\xi m^{1-\xi}.
\]
For a compression of codimension $p$, Cauchy interlacing shifts the unnormalized eigenvalue count by at most $p$ at every $y\in[a,b']$, so
\[
 \left|m\int_a^{b'}\big(F_{\rm comp}(y)-F(y)\big)f'(y)\dd y\right|
 \le p\int_a^{b'}|f'(y)|\dd y
 \le\cst p(1+s),
\]
including the boundary term.

For the second assertion let $A=H_I(x+\Re z)$. The complex matrix equals $A+B+\ci C$ for real symmetric $B,C$ of norms $O(r^2),O(r)$ by analyticity and reality. In a real orthonormal eigenbasis $u_j$ of $A+B$ with eigenvalues $\theta_j$, the squared complex column norms satisfy
\[
 \|(w-A-B-\ci C)u_j\|^2
 =(\Re w-\theta_j)^2+\|(\Im w-C)u_j\|^2
 \le(\Re w-\theta_j)^2+\cst_1^2u^2,
\]
with $u=\max(r,m^{-2\xi})$ and sufficiently large $\cst_1$. Hadamard's inequality gives the sum of the second tests as a log upper bound. Their derivatives have modulus at most $(2\cst_1u)^{-1}$, so Weyl's bound $|\theta_j-\lambda_j(A)|\le\|B\|$ costs $O(mr^2/u)$. Using discrepancy with twice the final exponent $\xi$, the total error is bounded by
\[
 \cst_E\big(mr^2/u+mu+(1+2\xi\log m)m^{1-2\xi}\big)
 \le\cst'_E(mr+m^{1-\xi}).
\]
\end{proof}

\section{Phase derivatives at spectral energies}\label{sec:jets}

The finite-volume levels are analytic at real phases. To attach derivatives to an infinite-volume energy we must compare levels from different boxes even when the gaps inside each box are small. We estimate derivatives of the difference of two levels relative to that difference and select the levels by their weights at a single site.

\paragraph{Scale hierarchy guide.}
On a compact interval $\mathcal I$ in an open interval $\mathcal O$
of uniform positivity use the constants $A,\xi$ from
Lemma~\ref{lem:cuts}. Choose
$t_{\rm cut}(1-\xi)<s<t_{\rm cut}<1/(2A)$, so that
\[
 1\ll m^s\ll m^{t_{\rm cut}}\ll \sqrt m\ll m .
\]
The strict inequalities between the exponents give power separation. The Poisson kernel has width $\eta_m=\exp(-m^s)$.
The cut intervals have length comparable with $m^{t_{\rm cut}}$ and fit
between the observation site and either end whenever both endpoint
distances are at least $\sqrt m$. The last scale is the length of the
finite matrix. Both exponents may be chosen arbitrarily small
subject to the displayed inequalities. All assertions about spectral pairs in this section refer
to $\rho$ over $\mathcal I$. Enlargements of $\mathcal I$ used in a
comparison are compactly contained in $\mathcal O$.

\subsection{Relative estimates at a common phase}

Write $B_\infty(x,r)$ for the complex polydisc of radius $r$ about a
lift of $x$. In polynomial bounds in $m$, the exponents may depend on
the fixed bounds for the size of the input lists and their degrees.
In particular they are independent of the numerical sizes of the
coefficients.

\begin{lemma}\label{jet:relative}
At each integer $m\ge2$ take a prescribed list of at most $m^{B_0}$
finite Jacobi matrices with unit hopping and real endpoint changes. Each matrix has
length at most $m^{B_0}$ and its diagonal entries are trigonometric
polynomials of degree at most $m^{B_0}$, real on $\T^{\mathfrak d}$. The physical
translations in the list are arbitrary. Include all ordered levels,
all pairwise differences across or within matrices and all entries of
their rank-one spectral projections. One may include a polynomial
number of rational expressions of polynomial degree in the circle
variables and a fixed number of these levels, wherever defined.

There is $B$ such that for $0<\zeta<1/2$, outside a phase set of
measure at most $m^B\zeta$, the levels are simple and holomorphic on
$B_\infty(x,m^{-B}\zeta)$. Every listed scalar $f$ defined at $x$
is holomorphic there and satisfies
\begin{equation}\label{jet:relbound}
   |f(z)-f(x)|\le \tfrac1{10}|f(x)|.
\end{equation}
For an expression with a denominator the denominator is required
to be nonzero at $x$. In particular weighted sums of diagonal
projection entries for a single level are allowed.
\end{lemma}

\begin{proof}
Use the variables $Z_j=\exp(2\pi\ci x_j)$. Simplicity on the real
torus follows from the Dirichlet recurrence with nonzero hopping.
The characteristic polynomials are monic in the energy variable.
Their discriminants in that variable are nonzero Laurent polynomials.
The entries of a spectral projection are the corresponding entries
of the adjugate divided by the energy derivative of the characteristic
polynomial at the level.

For each expression it suffices to control its polynomial numerators
and denominators, allowing a final decrease of the radius.
For a polynomial $P$ evaluated at a fixed number $h$ of levels, form
\[
 \prod_{i_1,\ldots,i_h}
 \big(w-P(Z,\lambda^{(1)}_{i_1},\ldots,\lambda^{(h)}_{i_h})\big),
\]
where each index ranges independently over the roots of its characteristic polynomial, even for repeated matrices. Successive Sylvester resultants give Laurent
coefficients of polynomial degrees since the number of eliminations is
fixed. The product construction includes identically vanishing choices.
Remove the largest common power of $w$. If only a constant remains,
every value vanishes. Otherwise the constant coefficient is a nonzero
Laurent polynomial.

Collect the nonzero coefficients and the discriminants, clearing
Laurent powers by monomials. Include every nonzero ordinary mixed
derivative of each resulting polynomial through its total degree.
For degree $D_0$ this contributes at most $\binom{D_0+\mathfrak d}{\mathfrak d}$ derivatives per polynomial, polynomially many since $\mathfrak d$ is fixed.
For a polynomial $Q$ on this list, on a nonzero slice in $Z_j$ the
identity
\[
 \frac{\partial_{Z_j}Q}{Q}=\sum_b\frac1{Z_j-b}
\]
counts roots with multiplicity. Off arcs of total length at most
$\cst\deg(Q)\zeta$ the logarithmic derivative is bounded by
$\deg(Q)/\zeta$. On an identically zero slice the inequality for
$|\partial_{Z_j}Q|$ in terms of $|Q|$ holds directly.
Indeed any arc cut out by $|Z_j-b|<\zeta$ has circle length $O(\zeta)$ by the chord bound. For a list $\mathcal Q$ of maximal degree $D_0$ the union over all coordinates and polynomials therefore costs at most $\cst\mathfrak d\,|\mathcal Q|D_0\zeta$ by Fubini's theorem. No polynomial on the list can then
vanish at the base point, since every successive partial derivative
would vanish there as well. Repeated use of the inequalities gives
$|\partial^\alpha Q(Z)|\le (D_0/\zeta)^{|\alpha|}|Q(Z)|$. Thus
\[
 \frac{|Q(Z+h)-Q(Z)|}{|Q(Z)|}
 \le\sum_{\alpha\ne0}\frac{(D_0\|h\|_\infty/\zeta)^{|\alpha|}}{\alpha!}
 =\exp(\mathfrak d D_0\|h\|_\infty/\zeta)-1.
\]
This is below $1/10$ with room to spare for $\|h\|_\infty\le m^{-B_1}\zeta$ and large fixed $B_1$. Restoring the monomials and passing
to $x$ coordinates only requires increasing $B_1$.

On this simply connected polydisc the nonvanishing discriminants give
single-valued holomorphic levels. Each evaluated polynomial is either
identically zero or a nonvanishing root of the deflated relation, by
the constant coefficient bound. To estimate such a root $f$, write
the relation as $\sum_{i=0}^D c_i(z)f(z)^i=0$. At a root, the two
largest terms in modulus differ by a factor at most $D$. Thus
$|f(z)|$ belongs to the union, over pairs $i<j$ of nonzero
coefficients, of the intervals
\[
 \left[(4D)^{-1}b_{ij},\,4D b_{ij}\right],
 \qquad b_{ij}=\left|c_i(x)/c_j(x)\right|^{1/(j-i)}.
\]
The connected image of $\log|f|$ lies in the union of $\binom{D+1}2$ intervals of length $2\log(4D)$, so its diameter is at most $M=2\binom{D+1}2\log(4D)$. Hence $g(z)=\log(f(z)/f(x))$, chosen zero at $x$, satisfies $|\Re g|\le M$. For any $z$ in the polydisc shrunk by $\theta\in(0,1)$, applying Borel--Carath\'eodory to $\zeta\mapsto g(x+\zeta(z-x)/\theta)$ on $|\zeta|\le1$ gives
\[
 |g(z)|\le\frac{2\theta}{1-\theta}\sup_{|\zeta|\le1}\Re g\big(x+\zeta(z-x)/\theta\big)
 \le\frac{2\theta M}{1-\theta}.
\]
With $\theta=1/(100(1+M))$ we have $2\theta M/(1-\theta)=2M/(99+100M)<1/40$. Applying this to both numerator and denominator gives $|\log(f(z)/f(x))|\le1/20$, and hence
\[
 \frac{|f(z)-f(x)|}{|f(x)|}
 =\big|\ee^{\log(f(z)/f(x))}-1\big|
 \le\ee^{1/20}-1<\frac1{10},
\]
proving \eqref{jet:relbound}.
\end{proof}

Choosing $\zeta=m^{-B-A-2}$ costs at most $m^{-A-2}$ in phase measure.
In particular Borel--Cantelli yields a common inverse polynomial radius
eventually at almost every phase, also when successive dyadic
truncations are in the same list. For the projections, entrywise comparison gives
$\|\Pi(z)-\Pi(x)\|_{\rm HS}^2\le10^{-2}\sum_{a,b}|\Pi(x)_{ab}|^2
=10^{-2}\tr\Pi(x)=10^{-2}$. For the sampled matrices with bounded
endpoint changes the eigenvalues are uniformly bounded on these discs
by the strip bound for the potential. A phase derivative
of order $j\ge1$ of a simple root of a characteristic polynomial $P$
is a rational expression with denominator $(\partial_E P)^{2j-1}$
and numerator of degree $O(j\deg P)$ in Laurent coordinates. Indeed
if $S=\partial_E P$, then along the level the total derivative of $R/S^l$ is
\[
 \frac{S(S\partial_{x_a}R-\partial_{x_a}P\,\partial_E R)
 -lR(S\partial_{x_a} S-\partial_{x_a}P\,\partial_E S)}{S^{l+2}}.
\]
Each step adds $O(\deg P)$ to the numerator degree, starting with $-\partial_{x_a}P/S$.

\paragraph{Real spacing for a connected interval.}
For a real unit-bond Jacobi matrix $H$ of length $m\ge2$ with uniformly bounded diagonal, let $P(w)=\det(w-H)$. At a simple eigenvalue $\lambda_i$ with real unit eigenvector $u_i$, the adjugate equals $P'(\lambda_i)u_i u_i^t$. Its corner entry has modulus one by expansion along the successive bonds. Consequently
\[
 1\le |P'(\lambda_i)|=\prod_{j\ne i}|\lambda_j-\lambda_i|
 \le (2+2\|H\|)^{m-2}\min_{j\ne i}|\lambda_j-\lambda_i|.
\]
Thus the real level spacing is at least $\ee^{-\cst m}$ uniformly for our sampled intervals with either choice of potential and bounded real end shifts. The argument uses connectedness and requires no separation between spectra of different components.

\subsection{A coupling at the observation site}

For the standard interval $[0,m-1]$ with potential $v^{[m]}$, denote
the ordered eigenvalues by $\lambda_i(y)$ and the real normalized
eigenvectors by $u_i(y)$. A placement with observation site $j$ has
standard phase $y=x-j\omega$. The squared entries $|u_i(y;j)|^2$
give the conditional spectral weights. Write
$\mathcal K_m=\{j\in\Z:m/4\le j\le 3m/4\}$ for the middle placements
when $m\ge4$.

\begin{lemma}\label{jet:coupling}
For each $j$ of distance at least $\sqrt m$ from the endpoints,
the measure $\mu_x^0$ and the finite law of $\lambda_i(x-j\omega)$
with the indicated weights admit a coupling at each $x$ satisfying
\begin{align*}
 &\Prob_x\big\{(E\in\mathcal I\ \text{or}\ \lambda_i\in\mathcal I),
             \ |E-\lambda_i|>\ee^{-m^s/3}\big\}
     \le \ee^{-m^s/2}
\end{align*}
for all sufficiently large $m$, uniformly in $x,j$. The estimate
also holds with prescribed bounded real endpoint changes.
\end{lemma}

\begin{proof}
At $w+\ci\eta_m$, with $w$ in a fixed compact enlargement of
$\mathcal I$, use the two common cuts of Lemma~\ref{lem:cuts} for the original potential.
A resolvent column at the observation site has norm at most
$\eta_m^{-1}$ and solves the homogeneous equation near either cut.
The entries at the two cut bonds are bounded by
$\cst\eta_m^{-1}\exp(-c m^{t_{\rm cut}})$.
Severing these bonds yields the same central restriction for the
infinite operator and the untruncated finite one. For a resolvent $R$ and its severed counterpart $R_0$ at $z=w+\ci\eta_m$,
\[
 \|(R-R_0)\delta_0\|
 \le\|R_0\|\|(H-H_{\rm severed})R\delta_0\|
 \le\cst\eta_m^{-2}\ee^{-cm^{t_{\rm cut}}},
\]
where indices are in physical coordinates. The last norm before multiplication by $\|R_0\|$ involves only the four bond entries. The Fourier replacement costs at most
$\eta_m^{-2}\|v-v^{[m]}\|_\infty\le\cst\eta_m^{-2}\ee^{-cm^2}$ by the resolvent identity.
Thus the Poisson convolutions of the two spectral measures differ
by at most the same bound up to a constant on the enlargement.

Couple the convolved variables by the common part of their two
densities on this interval and couple the remaining masses by
normalized product. Recover each original variable conditionally on
its convolved value $w$ using the likelihood
$\eta_m/(\pi((E-w)^2+\eta_m^2))$ against the original law, normalized
by the convolved density. These formulas give measurable kernels.
If the remaining mass is zero only the common part is used. Otherwise the product of the two residual measures divided by their common mass has exactly the required residual marginals.
Let $\tilde E=E+\eta_m Z$ and $\tilde\lambda=\lambda_i+\eta_m Z'$ with independent standard Cauchy variables $Z,Z'$. For $a=\ee^{-m^s/3}/2$,
\[
 \Prob(|\tilde E-E|>a)=\frac2\pi\int_a^\infty\frac{\eta_m}{t^2+\eta_m^2}\dd t
 \le\frac2\pi\int_a^\infty\frac{\eta_m}{t^2}\dd t
 =\frac{2\eta_m}{\pi a}
 =\frac4\pi\ee^{-2m^s/3},
\]
and identically for $\tilde\lambda$. Outside these two tail events, an energy in $\mathcal I$ puts its convolved variable in the compact enlargement, and failure to use the common part there costs at most half the $L^1$ density difference. Thus the total failure probability is at most
\[
 \frac8\pi\ee^{-2m^s/3}+\cst\ee^{2m^s}
 (\ee^{-cm^{t_{\rm cut}}}+\ee^{-cm^2})\le\ee^{-m^s/2}
\]
for large $m$, since $2/3>1/2$ and $s<t_{\rm cut}<2$. On a common draw the distance is at most $2a$.
\end{proof}

\subsection{Jets and the order of the exceptional sets}

A jet here is a list of raw phase derivatives at one point,
with order zero included. Denote the limiting list by
$F=(F_\alpha)_{\alpha\in\N_0^{\mathfrak d}}$. For a multi-index $\alpha=(\alpha_1,\ldots,\alpha_{\mathfrak d})$
we use $|\alpha|=\sum_j\alpha_j$ and $\alpha!=\prod_j\alpha_j!$.
The following construction makes no assumption on the spectral type.

\begin{prop}\label{jet:limits}
There are measurable real numbers $F_\alpha(x,E)$ on a conull set
of spectral pairs, with $F_0=E$. At each such pair, for all large
dyadic $m$ every placement of depth at least $\sqrt m$ has a level
satisfying
\begin{equation}\label{jet:anchor}
 |\lambda_i(x-j\omega)-E|\le \ee^{-m^s/3},
 \qquad |u_i(x-j\omega;j)|^2\ge m^{-3}.
\end{equation}
For each prescribed sequence of polynomial lists as in
Lemma~\ref{jet:relative}, measured from the same physical phase $x$,
there is a possibly smaller conull set on which the following
comparisons hold. The exceptional set may depend on that sequence.
One may impose the comparisons for any countable collection of
prescribed sequences simultaneously. The array $F$ is independent
of these auxiliary choices.
For every level $\lambda$ in these lists or in the standard placements
satisfying $|\lambda(x)-E|\le\ee^{-m^s/3}$ one has
\begin{equation}\label{jet:many}
 \max_{|\alpha|\le c m^s/\log m}
   |\partial^\alpha\lambda(x)-F_\alpha(x,E)|
      \le \ee^{-m^s/8}.
\end{equation}
The constant $c>0$ may depend on the polynomial bounds of the lists.
The same comparison applies with $s$ replaced throughout
\eqref{jet:many} and the proximity test by any fixed $0<s'<s$.
For lists indexed by all integers one can use the adjacent reference
dyadic scale, decreasing fixed exponents if necessary. The jet is the
same at two good pairs $(x,E)$ and $(x+q\omega,E)$, for $q\in\Z$.
\end{prop}

\begin{proof}
Before restriction in energy, the first marginal of $\rho$ is
Haar measure. Thus the relative
estimates are valid at $\rho$-almost every pair simultaneously for
all sufficiently large scales, without conditioning on $E$.
For each placement the total weight of levels below the weight
threshold in \eqref{jet:anchor} is at most $m^{-2}$.
Lemma~\ref{jet:coupling} bounds the $\rho$-measure of failure of
existence by $m^{-2}+\exp(-m^s/2)$ for that placement. For $m=2^k$ the union bound over placements costs
$m(m^{-2}+\ee^{-m^s/2})\le2^{1-k}$ for large $k$, a summable series.

At each dyadic length use as reference the least ordered index
satisfying \eqref{jet:anchor} in one central placement. The choice
is measurable, with an arbitrary default index at exceptional sizes. On the common
polydisc at scale $M$ the difference between consecutive references
is bounded by $3\exp(-M^s/3)$, by Lemma~\ref{jet:relative} applied
to the pair of lengths $M,2M$. A level in the asserted window can
replace the first reference. For $q_0=|\alpha|$ the corresponding
sum of derivative errors is at most
\[
 3 q_0!\sum_{\substack{M\ge m\\ M\ {\rm dyadic}}}
      M^{B_2 q_0}\ee^{-M^s/3}
\]
with a fixed $B_2$. For $q_0\le c m^s/\log m$ and every dyadic $M\ge m$ (with $m$ large enough that $M^s/\log M$ is increasing and $cm^s/\log m\le M$),
\[
 \log(q_0!)+B_2 q_0\log M
 \le q_0\big(\log(q_0+1)+B_2\log M\big)
 \le c(1+B_2)\frac{m^s}{\log m}\log M
 \le c(1+B_2)M^s
 \le\frac{M^s}{12}
\]
provided $c\le 1/(12(1+B_2))$. Since $\ee^{-(2M)^s/4}/\ee^{-M^s/4}=\ee^{-(2^s-1)M^s/4}\le1/2$ for large $m$, geometric summation gives
\[
 3\sum_{\substack{M\ge m\\ M\ {\rm dyadic}}}\ee^{-M^s/4}
 \le\frac{3\ee^{-m^s/4}}{1-1/2}
 =6\ee^{-m^s/4}\le\ee^{-m^s/8}.
\] The convergent telescoping series defines $F_\alpha$ for each fixed
order, proves independence of the references and yields
\eqref{jet:many}. For the weaker proximity test only the first
comparison has an increased error, so the displayed sum with
$s'$ in place of $s$ still suffices. For all integer sizes one groups the
lists between consecutive dyadics and compares with the larger
reference. Comparing the two centered references separated by a
fixed physical translation proves invariance on the common good
set where the relative estimates and both reference comparisons
hold. All intervals translated back to a common phase belong to
the predetermined polynomial lists. The shifts here are integers,
so a countable intersection suffices.
\end{proof}

In particular, suppose $U$ is the common kernel of the rows
$(F_{\alpha+e_1},\ldots,F_{\alpha+e_{\mathfrak d}})$ over all $\alpha$, with
$e_1,\ldots,e_{\mathfrak d}$ the coordinate vectors. For every bounded sampled branch
as in \eqref{jet:many} there are fixed $B_3,c_3>0$ for which
\[
 |\lambda(x+z+\theta)-\lambda(x+z)|
      \le \ee^{-c_3 m^s},
 \quad \theta\in U+\ci U,\qquad |z|_\infty,|\theta|_\infty\le m^{-B_3}.
\]
Indeed for $p=\lfloor c m^s/\log m\rfloor$ and $P(z)=\sum_{|\alpha|\le p}F_\alpha z^\alpha/\alpha!$,
\[
 \partial_\theta P(z)
 =\sum_{|\alpha|<p}\frac{z^\alpha}{\alpha!}
 \sum_{a=1}^{\mathfrak d}\theta_a F_{\alpha+e_a}=0.
\]
Replacing the coefficients by the finite ones costs at most $\ee^{-m^s/8}\exp(2\mathfrak d m^{-B_3})$ by \eqref{jet:many}. For an original radius $m^{-B_2}$, Cauchy's estimate at arguments of size at most $2m^{-B_3}$ bounds the tail by
$\cst\sum_{j>p}(2\mathfrak d m^{B_2-B_3})^j\le\cst' m^{-2p}\le\ee^{-c_3 m^s}$
for $B_3\ge B_2+3$ and small $c_3$.
Comparing the two Taylor
polynomials at equal increments also gives agreement to
$\exp(-c_3 m^s)$ of two germs about different centers whenever
all their limiting jets coincide.

\begin{lemma}\label{jet:quantitative}
For a fixed placement of depth at least $\sqrt M$ in a dyadic box,
use the coupling of Lemma~\ref{jet:coupling} with $x$ uniform.
Outside an event of joint probability at most $\ee^{-M^{s/4}}$,
if either energy belongs to $\mathcal I$ then
\[
 \max_{|\alpha|\le M^{s/12}}
 |\partial^\alpha\lambda_i(x-j\omega)-F_\alpha(x,E)|
       \le \ee^{-M^{s/4}} .
\]
The probability and derivative bounds hold also after a uniform
choice among such placements and for any prescribed polynomial
family of finite endpoint profiles, with the estimates understood
for each profile.
\end{lemma}

\begin{proof}
Enlarge the compact interval once more. A successful coupled pair
in the stated event has both energies in the enlargement.
At dyadic lengths $P\ge M$, use the relative estimates with
$\zeta=\exp(-P^{s/3})$ and the existence part of
Lemma~\ref{jet:coupling} for a central reference, without a
projection weight condition. The total additional probability cost
is bounded by
\[
 \sum_{P\ge M,\ P\ {\rm dyadic}}
   P^{B_4}\big(\ee^{-P^{s/3}}+\ee^{-P^s/2}\big).
\]
Compare the selected finite level to the chain of references as in
Proposition~\ref{jet:limits}. For orders $q_0\le M^{s/12}$ the
logarithmic cost is at most
$\log(q_0!)+\cst q_0(P^{s/3}+\log P)=o(P^s)$ uniformly for $P\ge M$.
Indeed $q_0 P^{s/3}\le P^{5s/12}$ and $\log(q_0!)\le q_0\log(q_0+1)$.
Thus the derivative losses leave a fixed positive multiple of $P^s$ in the negative exponent. For the larger probability errors, $B_4\log P\le P^{s/3}/4$ eventually and
\[
 \sum_{\substack{P\ge M\\P\ {\rm dyadic}}}2\ee^{-3P^{s/3}/4}
 \le \frac{2\ee^{-3M^{s/3}/4}}
 {1-\exp(-3(2^{s/3}-1)M^{s/3}/4)}
 \le \ee^{-M^{s/3}/2}.
\]
This and the initial cost $\ee^{-M^s/2}$ sum to at most $\ee^{-M^{s/4}}$ for large $M$.
The dyadic references of Proposition~\ref{jet:limits} give the pointwise limiting jets, since for each fixed order the
limits agree on a conull set.
\end{proof}

\subsection{Nonvanishing of the velocity}

\begin{lemma}\label{jet:velocity}
The phase velocity $g=(F_{e_1},\ldots,F_{e_{\mathfrak d}})$ is nonzero for
$\rho$-almost every spectral pair in the positive-exponent region.
\end{lemma}

\begin{proof}
We first bound the image under any standard finite branch $\lambda$
of the region $|\nabla\lambda|\le h$, for $0<h<1$.
The image is covered by at most $m^{B_5}$ intervals of length
$m^{B_5}h$, with an absolute polynomial exponent independent of $h$.
Here are details of the critical-value estimate.

Choose regular thresholds $h_l\in(h,2h)$
for $w_l=\partial_{x_l}\lambda$, so that all simultaneous faces
$w_l=\pm h_l$ with distinct indices are transverse. Sard's theorem applied
to each coordinate sublist permits a common choice. The compact set
$S=\{|w_l|\le h_l,\ 1\le l\le\mathfrak d\}$ is a manifold with corners, possibly empty.
Its open strata are obtained by specifying the active equations and
requiring strict inequalities for all others.

Embed the torus in $\R^{2\mathfrak d}$ by the sines and cosines and take a generic
linear height $H$. We use two regularity facts about the choice of
height. On every stratum its critical points are nondegenerate.
On the part of any stratum where the differential of $\lambda$
restricted to the stratum has rank one, the critical points of $H$
on the fibers of $\lambda$ form a smooth curve, with the defining
critical equations transverse. This includes strata of dimension one,
where there are no critical equations along the fibers. Indeed in
stratum coordinates, using $\lambda$ as first coordinate in the
second assertion, the required first derivatives of $H$ have
surjective differential in the $2\mathfrak d$ height coefficients by the
immersion property. Sard's theorem on the projection of their common
zero set to those coefficients yields the two assertions on countably
many coordinate patches.

All the equations used for these critical sets have polynomial degrees
in $m$ in Laurent coordinates and the extra variable $\lambda$.
To see this, include the characteristic equation and the active face
equations. Use the independent differentials of these constraints
in the phase variables after solving for $\lambda$ and adjoin the
differential of $\lambda$ for the fiber test. On each choice of a
nonzero pivot minor, the remaining components of the height
differential modulo the rows just chosen are ratios of minors. Clear
denominators, which are nonzero on that patch. The fixed-order
derivative formula after Lemma~\ref{jet:relative} bounds all degrees.
There are boundedly many such pivot choices. The nonzero energy
derivative of the characteristic equation lifts each transverse
isolated solution to a simple complex solution. B\'ezout's bound for
isolated zeros thus counts at most $m^{\cst}$ critical points of $H$
over all strata. Every connected component of $S$ contains a minimum
of $H$, critical on its stratum. This bounds the number of components.

Similarly the total length of the fiber-critical curves is polynomial.
For almost every value of a circle coordinate their intersections
with its level are transverse by Sard's theorem. The added coordinate
equation is linear in that Laurent variable, so the very same
isolated-root bound applies. Write $\Gamma$ for the union of the curves. Using unit-period circles, the one-dimensional area formula gives
\[
 \operatorname{length}(\Gamma)
 \le\int_\Gamma\sum_a|\partial_s x_a|\dd s
 =\sum_a\int_\T\#\{x\in\Gamma:x_a=t\}\dd t\le m^{\cst},
\]
since $\sum_a|\partial_s x_a|^2=1$ for arc length $s$. A constant coordinate on a subarc contributes zero there. Almost every value in $\lambda(S)$ is regular on every stratum, avoiding the zero-dimensional ones. A minimum of $H$ on its compact fiber thus lies in $\Gamma$. Hence
\[
 |\lambda(S)|\le\int_\Gamma|\partial_s\lambda|\dd s
 \le 2\sqrt{\mathfrak d}\,h\,\operatorname{length}(\Gamma)\le m^{\cst}h.
\]
Each connected component has interval image, proving the asserted cover.

If $g=0$, the selected standard reference at the actual phase has
gradient at most $h=\exp(-m^s/10)$ for all large dyadic $m$ by
\eqref{jet:many}. Its value approximates $E$ to within $h$.
Take the preceding cover over all $m$ branches and enlarge by $h$.
There are at most $m^{1+B_5}$ intervals of length $\le(m^{B_5}+2)h$,
whose negative log length is at least $m^s/20$ for large $m$.
The resulting deterministic energy set has $\nu$-measure in
$\mathcal I$ bounded by $m^{B_6}\exp(-c m^{s\xi_1})$ for some
$\xi_1>0$ by the weak modulus of Lemma~\ref{lem:dos}. The measure bounds $m^{B_6}\exp(-c m^{s\xi_1})$ are summable in $m$. Since $\nu$ is the energy
marginal of $\rho$, Borel--Cantelli proves the lemma by a countable
exhaustion.
\end{proof}

\subsection{Densities of selected derivative coordinates}

For $1\le k\le\mathfrak d$ fix multi-indices $\alpha_1=0,\ldots,\alpha_k$ and a
fixed orthonormal $k$-frame $b_1,\ldots,b_k$ in phase space.
Define
\[
 J=(F_{\alpha_i})_{i=1}^k,\qquad
 D_{il}=\sum_{a=1}^{\mathfrak d} (b_l)_a F_{\alpha_i+e_a}.
\]
For a standard level $\lambda_i$ denote the corresponding quantities
by $J_i,D_i$, using its ordinary raw derivatives. Thus $D_i$
is the differential of $J_i$ in the frame directions. Take a
nonnegative Lipschitz cutoff $\chi(E,D)$ with compact support in
$\mathcal O\times\mathrm{GL}(k,\R)$ and finitely many polynomial
pieces specified by polynomial inequalities. We always take an
interior compact interval containing its energy support when
applying the coupling. Write
$\chi_i(y)=\chi(\lambda_i(y),D_i(y))$. The finite measure
\begin{equation}\label{jet:law}
 p_m^\chi(t)\dd t=
 \frac1m\sum_{i=1}^m\int_{\T^{\mathfrak d}}\chi_i(y)
                 \,\delta_{J_i(y)}(\dd t)\dd y
\end{equation}
is absolutely continuous by the coarea formula on the support of
the cutoff. For $k=\mathfrak d$ choose its canonical representative
\begin{equation}\label{jet:count}
 p_m^\chi(t)=\frac1m
 \sum_{\substack{i,y:\ J_i(y)=t\\ \chi_i(y)>0}}
      \frac{\chi_i(y)}{|\det D_i(y)|}.
\end{equation}
At each $t$ this is a finite sum since the possible accumulation
points in the cutoff support are regular for the respective maps.

\begin{lemma}\label{jet:variation}
There is an exponent $B_7$ depending on the fixed indices and
cutoff such that $\|p_m^\chi\|_{\mathrm{BV}(\R^k)}\le m^{B_7}$
for all sufficiently large $m$. On each coordinate circle, applying the same total-variation and root-counting bound gives a polynomial bound in $m$ for the total
variation of a uniformly bounded piecewise rational function
of a single simple level and the circle variables, provided that
the degrees, the number of defining inequalities and the number
of possible rational formulas are polynomially bounded.
\end{lemma}

\begin{proof}
On a coordinate circle freeze the other coordinates and factor
the characteristic equation in the remaining circle variable
and energy after clearing Laurent powers. The simple real level
lies on one irreducible factor throughout the circle, since a
change of factor would require a multiple root. Each numerator
of a boundary test, denominator or derivative of a rational piece
either vanishes identically on that factor or has only polynomially
many intersections, by the Sylvester resultant. Differentiating
a rational formula along the level uses implicit differentiation
and preserves the polynomial degree bound. Identically vanishing
tests require no subdivision. Partitioning the circle at the remaining intersections yields $n$ open arcs $I_1,\ldots,I_n$ on each of which the function $g$ is monotone and bounded by $|g|\le C$. On each arc the interior variation is $|g(t_r^-)-g(t_{r-1}^+)|\le 2C$, while at each partition point $t_r$ the two one-sided jumps satisfy $|g(t_r)-g(t_r^-)|+|g(t_r^+)-g(t_r)|\le 4C$. Summing over $r=1,\ldots,n$ gives
\[
 \operatorname{Var}_{\T}(g)
 \le\sum_{r=1}^n(2C+4C)=6Cn.
\]

For $1\le l\le k$ form the vector field in phase space
\[
 X_{i,l}(y)=\sum_{a=1}^k b_a
     \big(\chi_i(y) D_i(y)^{-1}\big)_{al},
\]
extended by zero off invertibility. It is uniformly bounded and
Lipschitz for each fixed $m$. The componentwise variation estimate
applies by the derivative degree bounds following
Lemma~\ref{jet:relative}. For $\varphi\in C_c^\infty(\R^k)$,
$\nabla(\varphi\circ J_i)\cdot X_{i,l}=\chi_i\sum_b(\partial_b\varphi)(J_i)(D_iD_i^{-1})_{bl}
=\chi_i(\partial_l\varphi)(J_i)$ on the support. Thus
integration by parts on the phase torus yields
\[
 \int_{\R^k}\partial_l\varphi(t)p_m^\chi(t)\dd t
  =-\frac1m\sum_i\int_{\T^{\mathfrak d}}
        \varphi(J_i(y))\,\operatorname{div}X_{i,l}(y)\dd y .
\]
Fubini's theorem and the coordinate variation estimate bound
the right side by $m^{B_7}\|\varphi\|_\infty$ after increasing
$B_7$. The masses are bounded by $\|\chi\|_\infty$.
\end{proof}

\begin{prop}\label{jet:density}
The pushforward of $\chi(E,D)\rho$ by $J$ has a density $p^\chi$.
The densities in \eqref{jet:law} converge to $p^\chi$ in $L^1$
along dyadic lengths, with summable successive differences.
In particular, for Lebesgue-almost every $t_*$,
\begin{equation}\label{jet:localvolume}
  \int_{|t-t_*|<r}p_m^\chi(t)\dd t
    \le \cst(t_*,\chi)r^k,\qquad 0<r<1,
\end{equation}
simultaneously for all sufficiently large dyadic $m$. For $k=\mathfrak d$
the canonical values $p_m^\chi(t_*)$ also have a common finite bound.
Both assertions hold at $t_*=J(x,E)$ for $\rho$-almost every pair
with $\chi(E,D)>0$.
\end{prop}

\begin{proof}
Choose the placement uniformly among $0\le j<m$ and couple as
above at each interior site. On exceptional placements use the
independent product of the two laws, conditionally on the phase.
The finite marginal of $(J_i,\chi_i)$ is exactly the phase-averaged
normalized trace of these data. Indeed after $y=x-j\omega$ the
conditional probabilities are $|u_i(y;j)|^2$ and their sum in $j$
is one. Thus Lemma~\ref{jet:quantitative} couples the selected
coordinates and weights to their limits with error
$\cst\exp(-m^{s/4})$ on the event of either cutoff being positive,
except for mass $O(m^{-1/2})$ including the endpoint placements.
In particular the weighted laws converge weakly.

Take a compactly supported smooth probability kernel at radius $r$.
Write it as $K_r(t)=r^{-k}K(t/r)$ and let $\Lambda$ denote the weighted limiting measure. The fundamental theorem of calculus gives
$\|K_r(\cdot-h)-K_r\|_1\le\min(2,|h|\,\|\nabla K\|_1/r)$.
Thus the coupling gives, for $0<r<1$,
\[
 \begin{aligned}
 \|p_m^\chi*K_r-\Lambda*K_r\|_1
 &\le\mathbb E\left[|\chi_i-\chi|+
 \chi\min(2,|J_i-J|\|\nabla K\|_1/r)\right]\\
 &\le\cst(m^{-1/2}+r^{-1}\ee^{-m^{s/4}}).
 \end{aligned}
\]
By the $\mathrm{BV}$ translation inequality $\|p_m^\chi(\cdot-h)-p_m^\chi\|_1\le|h|\,\|p_m^\chi\|_{\mathrm{BV}}$, integrating against $K_r(h)\dd h$ gives $\|p_m^\chi*K_r-p_m^\chi\|_1\le\cst r\|p_m^\chi\|_{\mathrm{BV}}$. Applying both estimates at $m,2m$ and using Lemma~\ref{jet:variation} yields
\[
 \|p_m^\chi-p_{2m}^\chi\|_1
 \le\cst\big(m^{B_7}r+m^{-1/2}+r^{-1}\ee^{-m^{s/4}}\big).
\]
Taking $r=m^{-B_7-3}$ gives $\|p_m^\chi-p_{2m}^\chi\|_1\le\cst(m^{-3}+m^{-1/2}+m^{B_7+3}\ee^{-m^{s/4}})$, which is summable over dyadic $m$, and the weak limit identifies the $L^1$ limit. For any sufficiently large dyadic $m_0$
the nonnegative function
\[
 p_{m_0}^\chi+
  \sum_{\substack{m\ge m_0\\m\ {\rm dyadic}}}
       |p_m^\chi-p_{2m}^\chi|
\]
is in $L^1$ and dominates every finite density, using the chosen
representatives. Denote this majorant by $G$. At a Lebesgue point with
$G(t_*)<\infty$, the average of $G$ over $B_r(t_*)$ is bounded
by $1+G(t_*)$ for $0<r<r_0(t_*)$ and by
$\|G\|_1/|B_{r_0}(t_*)|$ for $r\ge r_0(t_*)$.
Multiplying by $|B_1(0)|r^k$ gives \eqref{jet:localvolume}. Absolute continuity of the weighted
limiting law transfers the conclusions to the indicated spectral
pairs. A larger cutoff equal to one on a neighborhood of a given
support allows the same reasoning at points of the support.
\end{proof}

\begin{cor}\label{jet:dos}
The restriction of $\nu$ to $\{L>0\}$ is absolutely continuous.
\end{cor}

\begin{proof}
Apply Proposition~\ref{jet:density} with $k=1$, $J=E$ and each of
the $\mathfrak d$ coordinate directions. By Lemma~\ref{jet:velocity}, countably
many cutoffs positive where the selected component of $g$ is
bounded away from zero cover almost every spectral pair.
More explicitly, for a Lebesgue null set $A$ in the band each cutoff $\chi$ gives $\int\1_A(E)\chi\dd\rho=0$. For cutoffs $\chi_j$ in the countable cover,
\[
 \rho\{E\in A\}\le
 \sum_{j,h\ge1}\rho\{E\in A,\ \chi_j\ge1/h\}
 \le\sum_{j,h\ge1}h\int\1_A(E)\chi_j\dd\rho=0.
\] Exhausting the positive region by compact bands proves the assertion for $\nu$.
\end{proof}

By Corollary~\ref{jet:dos}, at $\rho$-almost every pair over the
positive-exponent region, $E$ is a Lebesgue point of the density in a neighborhood of
$E$ with positive finite value. Indeed the zero set of the density has
zero $\nu$-mass there. The principal-value theorem recalled before
Lemma~\ref{lem:clip} now applies, so $E$ is regular for $\nu$ at
almost every such pair.

\subsection{Counting at a full-rank target}

The rank of a jet is the dimension of the span of its rows
$(F_{\alpha+e_1},\ldots,F_{\alpha+e_{\mathfrak d}})$. At full rank, after excluding the
null set of zero velocities, we can and do take $J$ with first
coordinate $E$ and invertible $D$ in the standard basis. All choices
come from a countable list. Fix a Borel conull set of good pairs
$\mathcal G$ on which the pointwise assertions of
Proposition~\ref{jet:limits} and the required relative estimates
hold. No uniform starting size over $\mathcal G$ is needed.

\begin{lemma}\label{jet:full-labels}
For a full-rank cutoff $\chi$ and Lebesgue-almost every $t_*$
the set
\[
 \left\{F(x,E):(x,E)\in\mathcal G,\ J(x,E)=t_*,
                    \ (E,D(x,E))\in\operatorname{supp}\chi\right\}
\]
is finite. Here a label is the entire vector of raw derivatives.
The disintegration of the weighted law of $(J,F)$ with respect
to $\dd t$ is therefore supported on a finite set of labels for
almost every $t$.
\end{lemma}

\begin{proof}
Choose $\chi^+$ equal to one on a neighborhood of the support
of $\chi$. Take any finite collection of distinct labels at $t_*$
with one phase-energy representative each. At every middle
placement of large dyadic length $m$ take an approximant
\eqref{jet:anchor} for each representative. Its finite $J_i$
is within $\exp(-m^s/9)$ of $t_*$ and its differential is close
to the prescribed invertible matrix by \eqref{jet:many}.
On an inverse polynomial ball its second derivatives have a
polynomial bound by Cauchy's estimate. The quantitative inverse
function theorem moves the phase by at most
$\cst_\chi\exp(-m^s/9)$ to a root $J_i=t_*$ on the same branch.
Indeed at the original phase $y_0$ put $A=D_i(y_0)^{-1}$. For
$\Phi(y)=y-A(J_i(y)-t_*)$ and $R=2\|A\|\exp(-m^s/9)$, on the closed $R$-ball
\[
 \|D\Phi\|\le\|A\|R\sup\|D^2 J_i\|\le1/2,\qquad
 |\Phi(y)-y_0|\le R/2+|\Phi(y_0)-y_0|\le R.
\]
Here $\|A\|$ is bounded by compactness of the cutoff support, so the fixed point gives the required displacement. The new cutoff is one there. For each fixed $\alpha$, the derivative change at the moved phase is bounded by $\cst_\alpha m^{C_\alpha}R=o(1)$ by Cauchy's inequality for the next derivatives. Thus the fixed-order jets still converge to their original values.

For a single representative, two distinct placements $j,j'\in\mathcal K_m$ satisfy $0<|j-j'|\le m/2$, so \eqref{eq:dc} gives
\[
 \|(j-j')\omega\|_{\T^{\mathfrak d},\infty}
 \ge\|(j-j')\omega_1\|_{\T}
 \ge\gamma|j-j'|^{-\tau}
 \ge\gamma m^{-\tau}\gg\exp(-m^s/9).
\]
Thus the moved phases from distinct placements are distinct. Two different representatives cannot produce the same phase on the same ordered branch for large $m$, since a fixed derivative distinguishes their labels and there are only finitely many comparisons in the chosen collection. Writing $c_\chi=(\sup_{\operatorname{supp}\chi^+}|\det D_i|)^{-1}>0$, formula \eqref{jet:count} counts each of the $L$ representatives $|\mathcal K_m|$ times with weight at least $c_\chi/m$, giving $Lc_\chi|\mathcal K_m|/m\le p_m^{\chi^+}(t_*)$. The finite common
bound of Proposition~\ref{jet:density} is independent of the chosen
collection. This proves finiteness. For the last assertion disintegrate
first on the original phase-energy space and then push the conditional
measures forward by $F$. They are supported on the designated fiber
in $\mathcal G$ for almost every $t$ by absolute continuity of the
first marginal.
\end{proof}

\begin{prop}\label{jet:full-trace}
At almost every full-rank spectral pair, for each $\beta>0$ and
$B_8\ge1$ there is a bound independent of the large integer $M$,
\begin{equation}\label{jet:middle}
 \sum_{j\in I_{\rm mid}}
 \langle\delta_j,\1_{|H_I(x)-E|\le \ee^{-M^\beta}}\delta_j\rangle
       \le \cst_{x,E}.
\end{equation}
Here $I$ has length $M$, lies in $[-M^{B_8},M^{B_8}]$ and
$I_{\rm mid}$ consists of its middle half. The estimate is uniform
over real endpoint changes and also holds with $v^{[M]}$ in the
box. In addition, the size of any orthonormal family of vectors
supported in $[-M,M]$ with full residuals at $E$ at most
$\ee^{-M^\beta}$ is bounded by the same constant after enlargement.
Only the threshold on $M$ depends on $\beta$ and $B_8$.
\end{prop}

\begin{proof}
Fix the target $t_*=J(x,E)$ and take a cutoff equal to one near the
marked energy and differential. We use the canonical bound of
Proposition~\ref{jet:density} there. Consider first a finite family
of vectors $w_l$ supported on $[-M^{B_8},M^{B_8}]$, with
$\sum_l w_l w_l^*\le 1$, at most $3M$ members and individual
full residuals bounded by $\exp(-M^b)$ for any fixed $b>0$.
Take a dyadic length $P$ between $16M^{B_8}$ and $32M^{B_8}$.
Every middle placement of the standard $P$-box contains the supports
and their neighbors. Take $0<b_1<\min(s,b/B_8,2)$. Since $\|w_l\|\le1$, in the placed truncated matrix $H$,
\[
 \|(H-E)w_l\|\le\ee^{-M^b}+\cst\ee^{-cP^2}\le\ee^{-P^{b_1}},
\]
as $P^{b_1}\le32^{b_1}M^{B_8b_1}=o(M^b)$. Write $\eta=\exp(-P^{b_1}/2)$ and $Q=\1_{[E-\eta,E+\eta]}(H)$. For the spectral measure $\mu_{w_l}$ of $H$ at $w_l$,
\[
 \eta^2\|(1-Q)w_l\|^2
 \le\int_{|\lambda-E|>\eta}|\lambda-E|^2\dd\mu_{w_l}(\lambda)
 \le\|(H-E)w_l\|^2\le\ee^{-2P^{b_1}}.
\]
Thus $\|(1-Q)w_l\|^2\le\ee^{-P^{b_1}}$ and the Bessel bound gives
\[
 \begin{aligned}
 \operatorname{rank}Q=\tr Q
 &\ge\tr\left(Q\Big(\sum_l w_lw_l^*\Big)Q\right)
 =\sum_l\|Qw_l\|^2\\
 &=\sum_l\big(\|w_l\|^2-\|(1-Q)w_l\|^2\big)
 \ge\sum_l\|w_l\|^2-3M\ee^{-P^{b_1}}.
 \end{aligned}
\]
Each of these near levels moves to an exact preimage of $t_*$
on the same ordered branch by an exponentially small phase shift,
as in Lemma~\ref{jet:full-labels}, using a reduced proximity exponent
in Proposition~\ref{jet:limits}. Distinct placements stay distinct
and within each placement all indices count separately. Thus \eqref{jet:count} gives
\[
 p_P^\chi(t_*)\ge c_\chi\frac{|\mathcal K_P|}{P}
 \left(\sum_l\|w_l\|^2-3M\ee^{-P^{b_1}}\right).
\]
The fixed cutoff, the canonical density bound and the
positive fraction of middle placements are independent of $b$ and $B_8$.
As $|\mathcal K_P|\ge P/2-1$ and $3M\ee^{-P^{b_1}}=o(1)$, the smaller exponent $b_1$ affects only the threshold. For an orthonormal family supported on $[-M,M]$, the number of members equals $\sum_l\|w_l\|^2$ and is a priori at most $2M+1\le3M$, proving the orthonormal assertion.

For \eqref{jet:middle} take all normalized eigenvectors in the
specified window. In each exterior quarter of $I$, away from
its endpoints, use Lemma~\ref{lem:cuts} at $E$ with cut interval
length comparable to $M^{b_2}$, where
$0<b_2<\min(\beta,1/A)$. The same cuts apply throughout the window
by the weighted resolvent perturbation bound and also after the
Fourier change. On the cut bonds each normalized vector has entries
bounded by $\exp(-c M^{b_2})$. Restrict every vector to the common
portion between the cuts and extend by zero. Writing $R$ for this restriction projection and $u_l$ for the normalized vectors, we have
\[
 \sum_l(Ru_l)(Ru_l)^*\le R,\qquad
 \sum_l\|Ru_l\|^2\ge\sum_{j\in I_{\rm mid}}\sum_l|u_l(j)|^2.
\]
The right side is the trace in \eqref{jet:middle}. The commutator with $R$ involves just the four sites at the cut bonds, and all changed endpoints lie outside $R$. Thus
\[
 \|(H_x-E)Ru_l\|\le2\exp(-cM^{b_2})+\exp(-M^\beta)+\cst\exp(-cM^2).
\]
The preceding family bound with
$b<b_2$ proves the result. Only a countable choice of rational
exponents and integer height bounds is necessary by monotonicity.
\end{proof}

\section{Arithmetic of projected integer columns}\label{sec:columns}

When the jet has deficient rank, its rows fail to detect motion along their common kernel. A translate by $q\omega$ is defined modulo $\Z^{\mathfrak d}$, so the relevant question is how close a lift $q\omega-p$ can come to this common kernel.
For a proper subspace \(U\subset\R^{\mathfrak d}\) write
\(\pi_U\) for orthogonal projection onto it.
At a spectral pair satisfying Proposition~\ref{jet:limits} we use
the common kernel \(U\) of the derivative rows. If \(F^{(j)}\)
is the symmetric form of order \(j\) with coordinate entries \(F_\alpha\),
then
\begin{equation}\label{flat:mixed}
 F^{(j)}(u,v_2,\ldots,v_j)=0\qquad
 (u\in U,\ v_i\in\R^{\mathfrak d},\ j\ge1).
\end{equation}
Indeed, on coordinate vectors $v_l=e_{i_l}$ the left side is
$\sum_{i=1}^{\mathfrak d}u_i F_{\alpha+e_i}=0$ with
$\alpha=\sum_{l=2}^j e_{i_l}$, and multilinearity gives the
general case. We allow any proper subspace $U$ in the arithmetic estimates.
Fix a lift of \(\omega\) to \(\R^{\mathfrak d}\). For \(a=(q,p)\in\Z\times\Z^{\mathfrak d}\)
let \(Pa=q\omega-p\) and \(\Delta_U(a)=\dist(Pa,U)\).
The map \(P\) also acts on real vectors. Denote by \(\Lambda_U\)
the group of all integer vectors with image in \(U\).

\begin{lemma}\label{flat:arithmetic}
Let \(1\le k\le\mathfrak d\) and let \(a_i=(q_i,p_i)\in\Z^{\mathfrak d+1}\) be
independent over \(\R\) with \(|q_i|\le X,\ |Pa_i|\le D\), where
\(X,D\ge1\). On their real span \(W\) one has
\begin{align}
 |Pa_1\wedge\cdots\wedge Pa_k|
     &\ge c_\omega (XD^{k-1})^{-\tau},\label{flat:wedge}\\
 |q|&\le \cst_\omega (XD^{k-1})^{\tau+1}|Pa|
       \quad(a=(q,p)\in W).\label{flat:height}
\end{align}
The group \(\Lambda_U\) has rank at most \(\dim U\). In the
case of equality we call \(U\) saturated. Then \(P\Lambda_U\)
is a lattice in \(U\) and for \(|q|\le\cst_1 n,\ |Pa|\le\cst_1\)
\begin{equation}\label{flat:exact}
 a\in\Z^{\mathfrak d+1}\setminus\Lambda_U\quad\Longrightarrow\quad
 \Delta_U(a)\ge c_{\omega,U,\cst_1} n^{-\tau}.
\end{equation}
\end{lemma}

\begin{proof}
Each \(k\)-row minor of the projected columns is an integer affine
form in \(\omega\). In the expansion by rows, a term with two copies
of the row \((q_i)_i\) vanishes. A linear coefficient is a signed
minor involving that row and \(k-1\) rows of the \(p_i\). Subtracting
multiples of the first row replaces the other rows by rows of
\((-Pa_i)_i\). The row norms in this minor are at most
$\sqrt k X,\sqrt k D,\ldots,\sqrt k D$, so Hadamard's inequality
bounds its modulus by $k^{k/2}XD^{k-1}$.
At least one form is nonzero as a polynomial. A nonzero original minor
using only phase rows is a constant coefficient up to sign. If the
minor uses the first row, adjoin an unused phase row in its place to
obtain a nonzero linear coefficient. For such a form $c_0+\mathbf c\cdot\omega$ with $\mathbf c\ne0$, Cauchy--Binet and \eqref{eq:dc} give
\[
 |Pa_1\wedge\cdots\wedge Pa_k|
 \ge|c_0+\mathbf c\cdot\omega|
 \ge\gamma|\mathbf c|_\infty^{-\tau}
 \ge c_\omega(XD^{k-1})^{-\tau}.
\]
This proves \eqref{flat:wedge}, since a nonzero constant form gives the lower bound one.

Form the $(\mathfrak d+1)\times k$ integer matrix with columns $a_1,\ldots,a_k$, select $k$ independent rows, and adjoin one unused row so that the first row belongs to the resulting $(k+1)$-row submatrix $A_0$. Define $b=(b_0,b')\in\Z^{\mathfrak d+1}$ by taking the signed $k\times k$ minors of $A_0$ on its rows and zeros elsewhere. By Laplace expansion of the singular $(k+1)\times(k+1)$ matrix obtained by repeating any column of $A_0$, we have $b\cdot a_i=0$ for $1\le i\le k$, and $b\ne0$ by rank $k$. Each entry of $b'$ is a signed $k\times k$ minor containing the first row $(q_i)$ and $k-1$ phase rows, so subtracting multiples of the first row and applying Hadamard's inequality yields $|b'_j|\le k^{k/2}XD^{k-1}$, hence $|b'|\le\sqrt{\mathfrak d}\,k^{k/2}XD^{k-1}$. For any $a=(q,p)\in W$, $b_0q+b'\cdot p=0$ gives
\[
 q(b_0+b'\cdot\omega)=b'\cdot(q\omega-p)=b'\cdot Pa.
\]
When $b'\ne0$, $|b_0+b'\cdot\omega|\ge\|b'\cdot\omega\|_\T\ge\gamma|b'|_\infty^{-\tau}$ by \eqref{eq:dc}, and Cauchy--Schwarz with $|b'|_\infty\le|b'|$ gives
\[
 |q|\le\frac{|b'|\,|Pa|}{\|b'\cdot\omega\|_\T}
 \le\gamma^{-1}|b'|\,|b'|_\infty^\tau|Pa|
 \le\cst_\omega(XD^{k-1})^{\tau+1}|Pa|.
\]
This proves \eqref{flat:height} for $b'\ne0$. The case \(b'=0\) gives \(q=0\) on \(W\).

If $\dim U+1$ columns in $\Lambda_U$ were independent, their projected exterior product would vanish since all images lie in $U$, contradicting \eqref{flat:wedge}. The images of a basis of the saturated group
are independent by \eqref{flat:wedge} when $\dim U>0$. For $U=\{0\}$ the basis is empty and we use volume one. Any integral column in the
real span of this basis belongs to the group by its definition.
For a column outside, put $V_0=Pa_1\wedge\cdots\wedge Pa_{\dim U}$
for the basis just chosen. Orthogonal decomposition gives
\[
 |V_0\wedge Pa|=|V_0\wedge(Pa-\pi_U Pa)|
 =|V_0|\,\Delta_U(a).
\] The basis is fixed, so in
\eqref{flat:wedge} we may take $X=O_{U,\cst_1}(n)$ and
$D=O_{\omega,U,\cst_1}(1)$. Dividing by the fixed positive basis volume proves \eqref{flat:exact}.
\end{proof}
Here saturation concerns integer columns before projection. It
does not require that $U$ be a rational subspace of phase space.
In fact $\Lambda_U$ is primitive, since $mZ\in\Lambda_U$ for
$Z\in\Z^{\mathfrak d+1}$ and $0\ne m\in\Z$ implies $PZ\in U$.
For example, the line generated by the chosen lift of $\omega$
is saturated by the column $(1,0)$ even though the line has no
nonzero integer normal.
We write \(q(Z)\) for the first entry of an integer column.

\section{Counting by transverse derivatives}

At full rank the selected derivative coordinates are locally invertible on regular finite branches. In lower rank the missing directions lead to a multiplicity in the change of variables. We keep this multiplicity in the integral estimate so that the same calculation also detects approximate returns when the kernel is nonsaturated.

\paragraph{Scale hierarchy guide.}
For dyadic lengths $N$ and $n$, a fixed $0<\delta\le1$ and the common exponent $\xi$ of the upper growth and counting estimates, choose $0<\beta<\delta\min(1,\xi)/16$. We use
\[
  1\ll N^\beta\ll N^{\delta/2}\le m<l\le n\le N<M=4N,
  \qquad n\ge N^\delta .
\]
The two comparisons with $\ll$ are strict power separations. Here $N^\beta$ is the initial logarithmic depth. Each marked interval has length $n$. The propagation proceeds from a parent of length $l$ to a descendant of length at least $m$. The common box of length $M$ contains the entire length-$N$ region and is used to count all descendants at once.

At rank $r$ a tube of width $\varrho$ along the kernel has volume
of order $\varrho^r$. To recover every power of $\varrho$ we
follow the energy in $r$ transverse variables and count with
the joint density of $r$ derivatives, starting with the energy.

\subsection{The transverse coordinates and the initial estimate}

Fix a spectral pair $(x,E)$ as in Proposition~\ref{jet:limits} with $g\ne0$,
rank $1\le r<\mathfrak d$ and common kernel $U$ of dimension
$k=\mathfrak d-r$. Work inside a compact interval with a positive
lower bound $L_0$ for $L$ on a neighborhood. Let $h$ be an
orthonormal frame for $U$ viewed as a matrix. For the standard columns $B$ complementary to a $k$-row set $I$, $|\det[B,h]|=|\det h_I|$. By Cauchy--Binet,
\[
 1=\det(h^th)=\sum_{|I|=k}|\det h_I|^2
 \le\binom{\mathfrak d}{k}\max_B|\det[B,h]|^2.
\]
Choose $B$ attaining this maximum.
Projecting every tensor slot onto the range of $B$ along $U$
preserves the value by \eqref{flat:mixed}. Thus rows using
derivatives only in these directions still span the whole
annihilator of $U$. Choose indices $\alpha_1=0,\ldots,\alpha_r$
of this kind such that
\[
 J=(F_{\alpha_i})_{1\le i\le r},\qquad
 D=\partial_B J,\qquad \det D\ne0 .
\]
Here $D$ uses the next-order entries. Denote the fixed target
by $t_*=J(x,E)$. For $f$ on the $y$-space $\R^r$ we use
$J(f)=(\partial_y^{\alpha_i} f)_i$ and $D(f)=\partial_y J(f)$
with the indices restricted to the chosen coordinates.

Let $\Lambda_i$ be the ordered levels of the standard length-$M$ box with Fourier degree $M^2$ and Dirichlet endpoints. Use $J_i,D_i$ for its corresponding coordinates and derivatives in the chosen directions. Choose the cutoff $\chi$ of Proposition~\ref{jet:density} equal to one on a neighborhood of $(E,D)$. Formula \eqref{jet:localvolume} yields
\begin{equation}\label{eq:line-density}
 \frac1M\sum_i\int_{\T^{\mathfrak d}}
  \chi(\Lambda_i,D_i)\1_{\{|J_i-t_*|\le a\}}\dd u
 \le \cst_*a^r\qquad (0<a<1)
\end{equation}
for sufficiently large dyadic $M$. All indices, coordinate choices and cutoff plateaus can be taken from countable lists. Consequently the estimate holds at almost every rank-$r$ pair. The orientation of $h$ does not enter the choice of the density law.

Write $T_I(u,E')$ for the transfer matrix on a physical interval $I$ at phase $u$ and energy $E'$. A reference branch $f_N(y)$ will always be a single ordered eigenvalue of a finite trigonometric Jacobi pencil with unit hopping sampled at $x+By$, of size and degree polynomial in $N$. Suppose it is bounded and holomorphic on a complex polydisc of radius $N^{-B_0}$ about zero, satisfies
\begin{equation}\label{eq:line-jet-start}
 |J(f_N)(0)-t_*|+\|D(f_N)(0)-D\|\le \ee^{-N^{a_0}}
\end{equation}
for some $a_0>0$ and has every fixed visible derivative converging to the chosen coefficient of $F$. For a disjoint collection of marked intervals $I$ of lengths $n$ within a length-$N$ interval, we require
\begin{equation}\label{eq:line-deficit}
 \sup_{|z|_\infty\le N^{-B_0}} n^{-1}
 \log\|T_I(x+By+hz,f_N(y))\|
 \le L(f_N(y))-b
 \quad (y\in\R^r,\ |y|_\infty\le N^{-B_0})
\end{equation}
with $b>0$, where $z\in\C^k$. We can increase $B_0$ for these simultaneous requirements.

For the single centered interval $I=[-N/2,N/2-1]\cap\Z$ the reference can be taken from a centered dyadic box of length $P\asymp N^{A}$ with $A$ sufficiently large. Indeed let $\lambda_P$ be the reference of \eqref{jet:anchor}, regarded as a function of the physical phase. Take $f_N(y)=\lambda_P(x+By)$. Taylor expansion using \eqref{jet:many} yields
\[
 |\lambda_P(x+By+hz)-f_N(y)|\le \ee^{-P^{a_1}}
\]
on a smaller polynomial polydisc, for a fixed $a_1>0$. All terms involving $z$ in the limiting Taylor polynomial vanish. The cost of the coordinate change is bounded by $\cst^j$ in each order $j$, so orders up to a sufficiently small positive power of $P$ are allowed by \eqref{jet:many}. In fact, at orders $j\le P^{s/2}$ the sum of the errors in the coefficients at arguments of norm at most one is bounded by
$\ee^{-P^s/8}\sum_{j\le P^{s/2}}\cst^j$. Reducing the radius so that the geometric ratio of the Cauchy majorant is at most $1/2$ bounds the tail by $O(2^{-P^{s/2}})$. This gives the claimed estimate for $0<a_1<s/2$ and also \eqref{eq:line-jet-start}. Take $A a_1>3$.

The column at the origin of the corresponding spectral projection has norm at most two and diagonal entry of modulus at least $P^{-3}/2$ by Lemma~\ref{jet:relative}. Normalize its adjacent entries at $0,-1$ to form a unit vector $u$. The forward and backward half-transfers $A_+,A_-$ at $f_N(y)$ both take $u$ to vectors of norm at most $\cst P^3+1$, since the initial pair has norm at least $P^{-3}/2$ and the final pair before normalization has norm at most two. In either direction telescoping the product bounds the cost of changing the energy and restoring the Fourier tail by
\[
 \sum_{i=1}^{N/2}\cst^{N/2-1}
 (\ee^{-P^{a_1}}+\cst\ee^{-cP^2})=o(1)
\]
for unit initial data.
Completing $u$ to a unitary basis $(u,v_1)$ of $\C^2$, write $M_\pm=[A_\pm u,A_\pm v_1]=A_\pm[u,v_1]$, so $A_+A_-^{-1}=M_+M_-^{-1}$ and $|\det M_-|=1$. Writing $M_-^{-1}=\begin{pmatrix}r_1^t\\r_2^t\end{pmatrix}$, the $2\times2$ cofactor formula gives $\|r_1\|=\|A_-v_1\|\le\|A_-\|$ and $\|r_2\|=\|A_-u\|$, whence
\[
 \|A_+A_-^{-1}\|
 =\|(A_+u)r_1^t+(A_+v_1)r_2^t\|
 \le\|A_+u\|\|A_-\|+\|A_+\|\|A_-u\|.
\] The complex transfer upper estimate therefore gives
\[
 \frac1N\log\|A_+A_-^{-1}\|
 \le\frac12 L(f_N(y))+\cst\left(N^{-\xi}+N^{-B_0}
       +\frac{\log P}{N}\right)
 \le L(f_N(y))-L_0/4
\]
for large $N$, proving \eqref{eq:line-deficit}. The calculation applies at any marked central site with a polynomial lower bound on the corresponding projection entry, provided the small energy error dominates the exponential cost on the chosen interval.

\subsection{Arithmetic and a common bound on the number of levels}

Use $Q=[-T,T]^k$ and $Y=[-\varrho,\varrho]^r$, where
$0<T\le 2\sqrt{\log N}+2$ and
\[
 \varrho=N^{-D_1}\quad\text{or}\quad
 \varrho=\ee^{-N^\gamma},\qquad 0<\gamma<\min(a_0,\beta).
\]
Choose $D_1>B_0+\tau+2$ sufficiently large for the fixed orders.
On the torus the cells with $N$ consecutive indices $j$,
\begin{equation}\label{eq:line-cells}
                x+By+hz+j\omega,\qquad y\in Y,\quad z\in Q ,
\end{equation}
have Jacobian $|\det[B,h]|$ and total multiplicity at most
\[
 \mathcal M=\#\{Z:\ |q(Z)|\le2N,\quad
 |PZ|\le 3\sqrt{\mathfrak d}(T+1),\quad
 \Delta_U(Z)\le2\sqrt{\mathfrak d}\,\varrho\}.
\]
Indeed fix a preimage $(y_0,z_0,j_*)$ and compare another with it. For some $p\in\Z^{\mathfrak d}$ and $q=j-j_*$,
\[
 q\omega-p=B(y_0-y)+h(z_0-z),\qquad
 \Delta_U(q,p)\le|B(y_0-y)|\le2\sqrt r\,\varrho.
\]
The full norm is at most $2\sqrt{\mathfrak d}(T+\varrho)$, and $(q,p)$ determines $j,y,z$ by invertibility of $[B,h]$.
For saturated $U$ take a fixed $T>0$ so small that
$4\sqrt{\mathfrak d}T$ is less than the shortest nonzero lattice
length in $P\Lambda_U$. For this choice use the sharper bound
$|PZ|\le2\sqrt{\mathfrak d}(T+\varrho)$ in $\mathcal M$.
Since $2\sqrt{\mathfrak d}\varrho=o(N^{-\tau})$, Lemma~\ref{flat:arithmetic}, specifically \eqref{flat:exact}, forces $Z\in\Lambda_U$. Also $2\sqrt{\mathfrak d}(T+\varrho)<4\sqrt{\mathfrak d}T$ eventually, so the only possible image is zero. By the one-column case this implies $Z=0$ and $\mathcal M=1$.

Let $j_0$ be the first site of the length-$N$ region. Use $j_0-N\le j<j_0$ as starts of standard boxes of length $M=4N$. Each contains the whole region and its two adjacent sites. For $w=\exp(-N^\beta/32)$ define
\[
 K(y,z)=\min_j\#\{i:|\Lambda_i(x+By+hz+j\omega)-f_N(y)|\le w\}.
\]

\begin{lemma}\label{lem:line-budget}
For all sufficiently large tested $N$ one has
\begin{equation}\label{eq:line-budget}
 \int_Y\int_Q K(y,z)\dd z\dd y\le \cst_2\mathcal M |Y|.
\end{equation}
The constant is independent of $T,\delta,\beta,D_1,\gamma$. It may be taken uniform for bounded $\cst_*$ and $D$ with fixed cutoff margins. The starting threshold can depend on each of the fixed parameters.
\end{lemma}

\begin{proof}
By \eqref{eq:line-jet-start} and Cauchy's estimate on the polynomial disc, increasing $D_1$ after the derivative orders are fixed yields
\[
 \sup_{y\in Y}|J(f_N)(y)-t_*|\le \cst_1\varrho,\qquad
 \sup_{y\in Y}\|D(f_N)(y)-D\|=o(1)
\]
with $\cst_1$ bounded in terms of $\|D\|$. Indeed if $\sup_Y\|\partial_y D(f_N)\|\le N^C$, the two errors are bounded, respectively, by
\[
 \ee^{-N^{a_0}}+\sqrt r\,\varrho(\|D\|+\ee^{-N^{a_0}}+\sqrt r\,N^C\varrho),
 \qquad \ee^{-N^{a_0}}+\sqrt r\,N^C\varrho.
\]
Here $N^C\varrho=o(1)$ and $\ee^{-N^{a_0}}/\varrho=o(1)$ in either case.

Fix real $z$. In the coordinate variables $y$ all the branches defining $K$ and the reference branch have trigonometric pencils of polynomial complexity. The shifts involving $z$ enter only the coefficients. Apply Lemma~\ref{jet:relative} in these $r$ variables to the differences $g_i$ of each such level and $f_N$, including all the starts. Its proof by successive resultants and the one-coordinate logarithmic derivative estimate applies on the $r$-torus by using the $r$ Laurent variables. Take $\zeta=\varrho^{r+1} N^{-\cst_3}$, with $\cst_3$ larger than the exponent of the exceptional measure bound by at least ten. Outside a volume at most $N^{-5}|Y|$, the relative estimate and Cauchy's inequalities give for every fixed finite list of derivative orders
\[
 |\partial_y^\lambda g_i(y)|
 \le \cst_\lambda (N/\varrho)^{\cst_\lambda}|g_i(y)|.
\]
In fact the exceptional volume is at most
$N^{-10}\varrho^{r+1}$ and the radius is $\ge N^{-C}\varrho^{r+1}$, which costs at most $\lambda!(N^C/\varrho^{r+1})^{|\lambda|}$ in Cauchy's estimate.
For each fixed order,
\[
 \log\left((N/\varrho)^{\cst_\lambda}w/\varrho\right)
 \le-N^\beta/32+O(\log N+N^\gamma)\longrightarrow-\infty.
\]
Consequently each counted index on this set has cutoff one and $|J_i-t_*|\le(\cst_1+1)\varrho$. For the integration in $z$ one can use the measurable set where the displayed derivative inequalities fail.

Bound $K$ by the average of the counts over the $N$ starts. The exceptional contribution is at most $M N^{-5}|Y||Q|=o(|Y|)$ in the indicated range of $T$. Change variables in the remaining integrals using the multiplicity bound for \eqref{eq:line-cells}. Formula \eqref{eq:line-density} bounds their sum before division by $N$ by
\[
 \binom{\mathfrak d}{k}^{1/2}\mathcal M M\cst_* ((\cst_1+1)\varrho)^r .
\]
Since $M/N=4$ and $|Y|=(2\varrho)^r$, division by $N$ leaves precisely the factor $\mathcal M|Y|$ up to a constant. In particular the integration introduces no factor $|Q|$ in the main term. This proves \eqref{eq:line-budget} with the indicated uniformity.
In particular, when the density estimate holds at the radii
used here, we may take
\[
 \cst_2=1+4\binom{\mathfrak d}{k}^{1/2}\cst_*
                      ((\cst_1+1)/2)^r .
\]
Here $MN^{-5}|Q|\le\cst N^{-4}(1+\log N)^{k/2}=o(1)$, so the first term absorbs the exceptional set since $\mathcal M\ge1$.
A varying cutoff margin changes the threshold for inclusion in the
plateau. No reciprocal of that margin occurs in this formula.
\end{proof}

\subsection{Propagation with a moving energy}

\begin{lemma}\label{lem:line-propagate}
Suppose $\mathcal M=1$ and $T>0$ is fixed, or
$T=2\sqrt{\log N}$ and $\mathcal M\le T^k$. Suppose there are $d_0$ disjoint marked intervals with \eqref{eq:line-deficit} and the common reference above. For every $y$ in a set $Y'\subset Y$ of volume at least $|Y|/2$ one has
\[
 \int_Q K(y,z)\dd z\le2\cst_2\mathcal M,\qquad
 K(y,z)\ge d_0/2\quad (|z|_\infty\le T/2).
\]
\end{lemma}

\begin{proof}
Markov's inequality in \eqref{eq:line-budget} supplies $Y'$ satisfying the integral bound. Fix such a $y$ and let $E'=f_N(y)$ and $L'=L(E')$. The bound now controls all physical subintervals and angular cubes simultaneously. In particular no density assumption at the moved energy is required.

For any interval of length $l$ inside the length-$N$ region partitioned into blocks $J$ of length $m\ge N^{\delta/2}$ consider the log determinants
\[
 \Phi_J(z,u)=
  \left\langle\log|\det(E'+\ci\ee^{-u}-H_J^{a,b'}(x+By+hz))|\right\rangle .
\]
The brackets average over independent uniform end shifts $a,b'$ on $[-1,1]$. For $N^\beta\le u\le\cst_0 m$, with $\cst_0$ sufficiently large, we claim
\begin{equation}\label{eq:line-drop}
 -\partial_u\sum_J\Phi_J(z,u)
 \le K(y,z)+\cst l\ee^{-cN^\beta}\qquad(z\in Q).
\end{equation}
For a real level $\lambda$ the logarithmic derivative is
\[
 -\partial_u\log|E'+\ci\ee^{-u}-\lambda|
 =\frac{\ee^{-2u}}{(E'-\lambda)^2+\ee^{-2u}}\le1.
\]
This also justifies differentiation under the average. Outside $W=[E'-\ee^{-3u/4},E'+\ee^{-3u/4}]$ the sum is at most $l\ee^{-2u+3u/2}$. Extend the other normalized eigenvectors $v_i$ by zero into any of the $M$-boxes, writing $H$ for its truncated matrix. For a block $[p,q]$,
\[
 \|(H-E')v_i\|^2\le\cst\big(\ee^{-3u/2}+\ee^{-cM^2}
        +|v_i(p)|^2+|v_i(q)|^2\big).
\]
Each end contributes both a removed diagonal shift and an exterior bond. With the other shift fixed, the derivative in the shift $t$ at $p$ is $\lambda_i'(t)=|v_i(p)|^2$ by Hellmann--Feynman. Rank-one interlacing gives $\lambda_i(1)\le\lambda_{i+1}(-1)$, so
\[
 \frac12\int_{-1}^1\sum_i\1_W(\lambda_i(t))|v_i(p)|^2\dd t
 =\frac12\sum_i|W\cap[\lambda_i(-1),\lambda_i(1)]|
 \le\ee^{-3u/4}.
\]
The same holds at $q$. Summing over blocks and using at most $l$ levels,
\[
 \left\langle\sum_{\lambda_i\in W}\|(H-E')v_i\|^2\right\rangle
 \le\cst l(\ee^{-3u/4}+\ee^{-cM^2}).
\]
The $v_i$ are orthonormal for each choice of shifts. For $\Pi=\1_{\{|H-E'|\le w\}}$,
\[
 \begin{aligned}
 \left\langle\#\{i:\lambda_i\in W\}\right\rangle
 &\le \tr\Pi+w^{-2}
 \left\langle\sum_{\lambda_i\in W}\|(H-E')v_i\|^2\right\rangle\\
 &\le\tr\Pi+\cst l\ee^{-cN^\beta},
 \end{aligned}
\]
since $w^{-2}=\ee^{N^\beta/16}$ and $u\ge N^\beta$. Taking the minimum over starts proves \eqref{eq:line-drop}.

At the initial depth $N^\beta$ the discrepancy estimate, endpoint interlacing and the Thouless formula give
\[
 m^{-1}\Phi_J(z,N^\beta)
 \ge L(E')-\cst(1+N^\beta)(m^{-\xi}+m^{-1})
 \ge L(E')-\cst N^{-c}.
\]
Indeed the regularized log dominates $\log|E'-\lambda|$, has variation $O(1+N^\beta)$ by monotonicity on each side of $E'$,  and
$N^\beta m^{-\min(1,\xi)}\le N^{\beta-\delta\min(1,\xi)/2}$. At depth $\cst_0m$ use
\[
 \det(\zeta-H_J^{a,b'})=(1,-b')T_J(\zeta)(1,a)^t,\qquad
 \|T_J(E'+\ci\ee^{-\cst_0m})-T_J(E')\|
 \le m\ee^{\cst m-\cst_0m}
\]
by telescoping, suppressing the phase. As $\|T_J(E')\|\ge1$, the terminal log is at most $\log\|T_J(E')\|+O(1)$. Integration of \eqref{eq:line-drop} over depth and over a cube $Q'\subset Q$ of radius $R$ costs, after normalization, at most
\[
 \frac{\cst_0m}{l(2R)^k}\int_{Q'}K(y,z)\dd z+\cst m\ee^{-cN^\beta}
 \le\frac{2\cst_0m\cst_2\mathcal M}{l(2R)^k}+\cst N\ee^{-cN^\beta}.
\]
Including the $O(m^{-1})$ endpoint loss gives
\begin{equation}\label{eq:line-mean}
 \frac1{l|Q'|}\int_{Q'}\sum_J\log\|T_J(x+By+hz,E')\|\dd z
 \ge L(E')-\cst N^{-c}-\cst(1+\cst_2\mathcal M)\frac{m}{lR^k}.
\end{equation}

We give the enlargement argument explicitly. At a real angular
center suppose a parent $G$ of dyadic length $l\ge n^{3/4}$ has
normalized log norm at most $L'-\eta$ on the complex polydisc
of radius $\ee^{-s}$ with $s_0\le s\le B_0\log N$.
Here $0<\eta\le b$ is sufficiently small depending on $L_0,k$.
Use $R=s^{-4}$ and choose a dyadic
\[
 lR^{k+5}/\mathcal M\le m<2lR^{k+5}/\mathcal M .
\]
For large $s_0,N$, $\mathcal M\le\max(1,T^k)$ and thus
\[
 \frac{m}{N^{\delta/2}}\ge
 \frac{cN^{\delta/4}}{(\log N)^{4(k+5)+k/2}}\longrightarrow\infty,\qquad
 \frac{4m}{l}<8R^{k+5}\le1 .
\]
Work on the real cube of radius $R$ contained in $Q$.
If no subinterval of dyadic length at least $m$, with arbitrary starting site, has the same
deficit on the complex polydisc of radius $R$, the following
argument applies with $Q$ temporarily denoting this smaller cube,
$L=L'$ and $T_K(z)=T_K(x+By+hz,E')$.

We claim that every tested block \(K\), of length \(l_K\), satisfies
\begin{equation}\label{flat:bad}
 \big|\{z\in Q:\log\|T_K(z)\|<l_K(L-L_0/50)\}\big|
 \le \cst R^6 |Q|.
\end{equation}
Choose a complex witness \(\zeta\) in the polydisc and a scalar
unit matrix coefficient \(g_K\) with
\(\log |g_K(\zeta)|>l_K(L-\eta)\).
Consider one coordinate disc of radius \(\sqrt R\) about a witness
with loss \(\delta_{\rm ang}\), fixing the other coordinates at distance at
most \(R\) from its center. For a prescribed output loss \(a>0\)
we take \(\delta_{\rm ang}>0\) sufficiently small, then \(s_0\) and \(N\)
large. The log modulus on the enlarged disc is at most
\(l_K(L+\delta_{\rm ang})\), since the normalized excess is at most
\(\cst(\sqrt R+l_K^{-\xi})\).
By Jensen's formula the number $n_0$ of zeros within $8R$ of the witness satisfies
\[
 n_0\log\frac{\sqrt R}{8R}\le2\delta_{\rm ang}l_K,
 \qquad n_0\le\frac{8\delta_{\rm ang}l_K}{\log(1/R)}
\]
for small $R$. Divide out the Blaschke
factors on a circle centered there of radius between \(6R\) and
\(8R\) avoiding zeros. Harnack's inequality for the difference
between \(l_K(L+\delta_{\rm ang})\) and the logarithm of the modulus of the
zero-free quotient bounds the latter logarithm below on the real
coordinate interval \(Q_1\) by \(l_K(L-\cst\delta_{\rm ang})\).
Each Blaschke factor has modulus at least \(|z-w|/(10R)\) there,
where \(w\) is the corresponding zero and \(z\) is now the scalar
coordinate. Thus at a point of loss at least \(a\),
\[
 \sum_{w}\log\frac{10R}{|z-w|}\ge l_K a/2 .
\]
If the number \(N_0\) of factors is zero the exceptional set is
empty. Otherwise H\"older's inequality yields
\[
 \frac1{|Q_1|}\int_{Q_1}\prod_w
      \left(\frac{10R}{|z-w|}\right)^{1/(2N_0)}\dd z\le \cst
\]
since for $a_w=\Re w$ the corresponding single integral satisfies
\[
 \frac{\sqrt{10R}}{2R}\int_{Q_1}\frac{\dd z}{|z-a_w|^{1/2}}
 \le\frac{\sqrt{10R}}{R}\int_0^{2R}\frac{\dd t}{\sqrt t}=2\sqrt{20}.
\]
The exceptional fraction is at most \(\cst\exp(-l_K a/(4N_0))\),
hence at most $\cst R^{a/(32\delta_{\rm ang})}\le\cst R^6$ if $\delta_{\rm ang}\le a/192$. Starting with the final allowed loss \(L_0/50\),
choose the tolerances backwards through \(k\) coordinates, then
choose \(\eta\) below the first tolerance. Varying one coordinate
at a time from the complex witness to its real interval and
applying Fubini yields \eqref{flat:bad}, since the total excluded
fraction is \(O_k(R^6)\).

For a block \(K\) set
\[
 A_K=|Q|^{-1}\int_Q\log\|T_K(z)\|\dd z,\qquad
 B_K=A_K-A_{K_{\rm left}}-A_{K_{\rm right}},
\]
where the two subblocks are its halves. If \(|K|=4d\) with \(d\ge m\), write \(K_{\rm mid}\) for its middle half.
Then
\begin{equation}\label{flat:join}
 |B_K-B_{K_{\rm mid}}|\le \cst |K| R^6 .
\end{equation}
Indeed outside the seven exceptional sets of \eqref{flat:bad} for the quarters and adjacent pairs of quarters, normalize each quarter transfer by its norm. The leading singular term has rank one and the remaining norm is at most \(\ee^{-1.96 Ld}\) since the determinant is one.
Each normalized adjacent pair has norm at least \(\ee^{-0.08Ld}\) by the transfer upper bound and the good pair inequality.
In the rank-one products the norm is the product of the consecutive scalar overlaps, each at least \(\ee^{-0.08Ld}/2\).
Replacing the two-, three- or four-factor products by their leading terms costs \(O(\ee^{-Ld})\) in logarithm, by telescoping the normalized matrices and dividing by these lower bounds.
Indeed, writing $p_{ij}$ for the modulus of the overlap at the join of quarters $i,j$, the leading contribution to the first join is
$\log(p_{12}p_{23}p_{34})-\log p_{12}-\log p_{34}=\log p_{23}$, the leading contribution to the second.
Since $d\ge m\ge N^{\delta/2}$ and $R\ge(B_0\log N)^{-4}$ for large $N$, the exponentially small term is $o(R^6)$. On the seven exceptional sets the absolute difference is \(O(|K|)\).
Averaging proves \eqref{flat:join}.

Partition \(G\) into \(d_{\rm sub}=l/m\) consecutive blocks \(J_1,\ldots,J_{d_{\rm sub}}\) of length \(m\).
Expanding \(A_G\) along the dyadic tree expresses it as the sum of the \(A_{J_i}\) plus a join at each internal node. Repeated use of \eqref{flat:join} takes the join of each node to the central pair of length-\(m\) neighbors at a cost bounded by \(\cst R^6\) times the length of the node, by geometric summation. The middle halves are among the tested blocks since no alignment was imposed.
Each interior boundary is the bisector of exactly one node. Consequently
\[
 A_G=\sum_{i=1}^{d_{\rm sub}-1} A_{J_i\cup J_{i+1}}
      -\sum_{i=2}^{d_{\rm sub}-1} A_{J_i}
      +O\big(l R^6\log(l/m)\big).
\]
Apply \eqref{eq:line-mean} to the partitions by adjacent pairs
of the two parities, omitting the extreme blocks for the shifted
partition. Use the transfer upper bound on the subtracted terms.
We obtain
\begin{align}
 l^{-1} A_G&\ge L'-\cst\left(N^{-c}
     +(1+\cst_2\mathcal M)\frac{m}{lR^k}+R^6\log(l/m)\right),
                \label{flat:averaged}\\
 l^{-1}\sup_Q\log\|T_G\|&\le L'-\eta\frac{\log(1/R)}{2s}
                  +\cst(\sqrt R+N^{-c}),\label{flat:three}
\end{align}
where the two partitions have total tested length $l+(l-2m)$ and the subtracted blocks have length $l-2m$. In \eqref{flat:three}, Hadamard's three-circles theorem on lines through the center gives the inner weight
\[
 \frac{\log(\sqrt R/R)}{\log(\sqrt R/\ee^{-s})}
 =\frac{\log(1/R)}{2s-\log(1/R)}
 \ge\frac{\log(1/R)}{2s}.
\]
In fact the term containing the multiplicity is bounded by
$2(1+\cst_2)R^5$, since the upper rounding bound on $m$ contains
$\mathcal M^{-1}$. The average is bounded by the supremum in the
second line, as the real cube lies in the complex polydisc.
For fixed $T$, $R=s^{-4}$ and $\mathcal M=1$, the sum of the errors is
$O(N^{-c}+s^{-20}+s^{-24}\log s+s^{-2})$. Since $s\le B_0\log N$, this is smaller than $\eta\log(1/R)/(2s)$ for large $s_0,N$.
For growing $T$ set $Y_0=\log\log N$ and instead take
$R=\max(s,Y_0)^{-4}$ with $s\ge8\log Y_0$.
Put $S=\max(s,Y_0)$. Then $\log(l/m)\le\log\mathcal M+4(k+5)\log S=O(Y_0)$ and the errors in \eqref{flat:averaged} and \eqref{flat:three} are negligible since
\[
 \frac{s}{\log(1/R)}\big(R^5+R^6Y_0+\sqrt R+N^{-c}\big)
 \le\cst\frac{S^{-19}+S^{-22}+S^{-1}+B_0N^{-c}\log N}{\log S}=o(1).
\]
Thus a descendant retains the deficit in either case.

Starting at $s=B_0\log N$ replace $s$ by $\log(1/R)$ until
below the lower threshold. Restrict the last polydisc to the
threshold radius and enlarge once more. A shift of the center
by at most $R/2$ leaves room to repeat this last step at the
threshold. Along a segment to a point of the inner half of the
original cube, choose $s_0$ so that every real test cube fits.
The number of steps for fixed $T$ is $O_T(1+\log\log N)$.
For growing $T$ it is $O(Y_0+T Y_0^4)$, with loss $O(Y_0)$
in log length per step in both cases. The total loss is
$o(\log n)$, validating the length restriction up to and
including every step. Each marked interval now yields a disjoint
descendant at every target.
Indeed, $4\log s\le s/2$ above a large fixed threshold, so reaching the last radius takes $O(\log\log N)$ steps. Along the segment each further step can advance the center by $R/2$. Each step loses at most
$\log\mathcal M+(k+5)\log(1/R)$ in log length, so the total cost in the growing case divided by $\log n$ is at most
\[
 \cst\,\frac{(\log\log N)^2+\sqrt{\log N}(\log\log N)^5}{\delta\log N}
 \longrightarrow0
\]
uniformly along all the segments.
For each such descendant $J$, the two determinant endpoint bounds give a drop of at least $\eta |J|/2$ between depths $N^\beta$ and $\cst_0|J|$. For $t=|\lambda-E'|>\ee^{-N^\beta/2}$ the drop per level is at most
$\tfrac12\log(1+\ee^{-2N^\beta}/t^2)\le\tfrac12\ee^{-N^\beta}$.
For all other levels the derivative bound one gives a drop at most $\cst_0|J|$. Thus
\[
 \left\langle\#\{\lambda:|\lambda-E'|\le\ee^{-N^\beta/2}\}\right\rangle
 \ge\frac{\eta-\ee^{-N^\beta}}{2\cst_0}.
\]
Writing $r_\lambda$ for the full-line residual of the zero-extended unit eigenvector at $\lambda$ and $N_W=\#\{\lambda:|\lambda-E'|\le\ee^{-N^\beta/2}\}$, the endpoint argument above gives $\langle\sum_{\lambda\in W}r_\lambda^2\rangle\le\cst(\ee^{-N^\beta/2}+|J|\ee^{-N^\beta})$. If every trial in $W$ had $r_\lambda>\ee^{-N^\beta/8}$, then
\[
 \frac{\eta-\ee^{-N^\beta}}{2\cst_0}\ee^{-N^\beta/4}
 \le\ee^{-N^\beta/4}\langle N_W\rangle
 <\Big\langle\sum_{\lambda\in W}r_\lambda^2\Big\rangle
 \le\cst(\ee^{-N^\beta/2}+|J|\ee^{-N^\beta}),
\]
impossible for large $N$. We may thus select one unit trial per
descendant, allowing different endpoint data. After zero extension
the trials refer to the same unmodified operator and the same $E'$.
Project these disjointly supported vectors to the $w$-window of each common $M$-box. The truncation error is $O(\ee^{-cM^2})$. For the projection $\Pi$ in any one of these boxes and each unit trial $u$, the spectral theorem yields
\[
 \|(1-\Pi)u\|\le w^{-1}\big(\ee^{-N^\beta/8}+\cst\ee^{-cM^2}\big)=o(1).
\]
The trials are orthonormal, so Bessel's inequality gives $\tr\Pi\ge\sum_u\|\Pi u\|^2\ge d_0/2$. The estimate survives the minimum over the starts in the definition of $K$.
\end{proof}

\subsection{The number of approximate returns}

At every pair under the preceding hypotheses there is a $c_1>0$
such that for every sufficiently large dyadic $N$, with
$W_N=\sqrt{\log N}$,
\begin{equation}\label{flat:many}
 \#\{Z:\ |q(Z)|\le2N,\ |PZ|\le 10\sqrt{\mathfrak d}(W_N+1),\
         \Delta_U(Z)\le\ee^{-N^{c_1}}\}\ge c_{x,E} W_N^k .
\end{equation}
Indeed take one centered interval, $\delta=1$, exponential
$\varrho$ and $T=2W_N$. If $\mathcal M\le T^k$ then
Lemma~\ref{lem:line-propagate} yields
$T^k/2\le2\cst_2\mathcal M$. Indeed the inner cube has volume $T^k$ and there $K\ge1/2$. In the opposite case $\mathcal M>T^k$ already gives the required count. Since
$3(T+1)\le10(W_N+1)$ and $2\sqrt{\mathfrak d}\ee^{-N^\gamma}\le\ee^{-N^{\gamma/2}}$ for large $N$, take $c_1=\gamma/2$.

\subsection{Consequences at saturated kernels}
For the rest of this section assume $U$ saturated and take
the fixed small $T$ with $\mathcal M=1$. Only countably many
such kernels exist, since each is spanned by projected integer
columns. These statements impose no assumption on the set of
other spectral pairs.

\begin{prop}\label{prop:line-trace}
At almost every rank-$r$ spectral pair with saturated kernel the middle trace bound \eqref{jet:middle} holds with a constant independent of the proximity power and the polynomial height exponent. It holds for the true sampling law, for the degree equal to the square of the interval length and for arbitrary real end shifts. Also, for each fixed $a>0$ and $A\ge1$, the cardinality of an orthonormal family supported in $[-N^A,N^A]$ with full-line residuals at most $\ee^{-N^a}$ at $E$ is bounded by a constant independent of $a,A$ for all sufficiently large $N$.
\end{prop}
\begin{proof}
First use the centered standard dyadic $N$-box with Fourier degree $N^2$ and let $S$ be the trace on its middle half of the projection $\Pi$ on $E\pm\ee^{-N^a}$. Take the reference $f_N$ of this very box. The Taylor comparison for its displacement along $h$ yields an error at most $\ee^{-N^{a_1}}$ for fixed $a_1>0$ on a polynomial polydisc. Choose $0<\delta<\min(a,a_1,1)/4$ and dyadic $N^\delta\le n<2N^\delta$.

Divide the middle half into consecutive length-$n$ blocks. On each block the trace is at most $2+o(1)$. Indeed forward iteration compares the restriction of each normalized eigenvector to the solution at $E$ with the same first two entries, at norm cost $\cst\sqrt n\ee^{\cst n-N^a}$. The solution space has dimension two. Writing $R$ for restriction to the block and $Q$ for projection onto this solution space, Bessel's inequality gives
\[
 \sum_i\|Ru_i\|^2
 \le \tr Q+\sum_i\|(1-Q)Ru_i\|^2
 \le 2+\cst Nn\exp(2\cst n-2N^a)=2+o(1)
\]
since $n<2N^\delta$ and $\delta<a$. Sites where $\Pi_{jj}<N^{-3}$ contribute at most $N^{-2}$. Thus at least $(S-N^{-2})/3$ blocks have a site with a diagonal entry at least $N^{-4}$ of a single eigenprojection in the window. Keeping a largest residue class of the block indices modulo four permits disjoint marked intervals of length $n$ centered at such sites for at least $(S-N^{-2})/12$ choices.

Each corresponding level is within $\ee^{-N^{2\delta}}$ of $f_N(y)$ on the common polynomial disc at $x+By+hz$. Indeed its difference from the reference at the central phase is bounded by $\ee^{-N^a}+\ee^{-N^{a_1}}$ after decreasing $a_1$ to include the reference energy error. Lemma~\ref{jet:relative} retains this bound up to a factor two and the reference has the Taylor estimate just noted. Each individual diagonal entry retains modulus at least $N^{-4}/2$. The half-transfer calculation proving \eqref{eq:line-deficit} now applies with total error $O(N^4\ee^{\cst n-N^{2\delta}})$ and with the same moving energy for all selected intervals. Taking $\beta$ as in the scale guide, Lemma~\ref{lem:line-propagate} gives
\[
 \frac{S-N^{-2}}{24}\,T^k\le\int_Q K(y,z)\dd z\le2\cst_2,
 \qquad S\le48\cst_2/T^k+N^{-2}.
\]
Its constants are independent of the small exponents.

For a family of full-line quasimodes as in the proposition use a common centered dyadic box of length $N'\asymp N^{A+1}$. Projection to $E\pm\exp(-(N')^{a'})$ with $0<a'<\min(a,1)/(2A+2)$ changes each vector by less than any negative power of $N$ by the spectral theorem, also allowing for the truncation error. There are only $O(N^A)$ orthogonal vectors and their supports lie in the middle half, so the centered trace estimate and Bessel's inequality apply.

For a length-$N$ box within the prescribed height range take two common cuts at $E$ in its outer quarters, retaining its entire middle half. Lemma~\ref{lem:cuts} gives witnessing intervals away from the ends of length comparable to $N^{b_1}$, where $0<b_1<\min(a,1)/2$ is sufficiently small that their required search lengths fit inside the quarters. The Dirichlet resolvent norm on each is at most $\ee^{o(N^{b_1})}$ and the central-to-end entries are bounded by $\ee^{-cN^{b_1}}$. The forcing from the energy and potential differences is bounded by $\ee^{-N^a}+\cst\ee^{-cN^2}$.

Each normalized eigenvector in the window thus has both entries across each cut bounded by $\ee^{-c'N^{b_1}}$. The restrictions extended by zero form a Bessel family of bound one, with sum of squared norms at least the local middle trace and full residuals $\le\ee^{-c''N^{b_1}}$. Projecting in the common centered box with $a'<b_1/(2A+2)$ as above proves the result.
More explicitly, let $Q'$ denote the last common spectral
projection and $P'$ the middle coordinate projection there.
For the cut vectors $w_i=P'w_i$ we have
\[
 \sum_i\|w_i\|^2
 \le \sum_i\|Q'w_i\|^2+o(1)
 \le \tr(P'Q'P')+o(1).
\]
Use the residuals in the common box, including Fourier truncation.
Indeed for at most $N$ cut vectors the total squared projection error is at most
\[
 N\exp(2(N')^{a'})
 \left(\ee^{-c''N^{b_1}}+\cst\ee^{-c(N')^2}\right)^2=o(1),
\]
since $(A+1)a'<b_1/2$. The last step uses $\sum_i w_iw_i^*\le P'$. Thus the constant is unchanged up to a
fixed enlargement even if the original end shifts are large.
\end{proof}

Consider bounded lifts of rank-$r$ points with fixed $U$, coordinate directions, multi-index, target $t_*$ and the compact plateau restrictions for \eqref{eq:line-density}. For uniform assertions we take pieces on which the initial estimates for the centered boxes, including the growth of the reference length as a power of $N$, the polynomial radii, the positive exponents and the starting thresholds, are common. The pointwise conclusions permit a countable exhaustion by such pieces. We can impose uniform bounds on $\cst_*$ as well.

\begin{prop}\label{prop:line-cover}
For such a family $S$ of lifted phases there are $a_2>0$ and $\cst_4<\infty$ such that for every sufficiently large dyadic $N$ there are at most $\cst_4$ representatives $x_i\in S$ satisfying
\[
 \min_{\substack{i,\ (q,p)\in\Z\times\Z^{\mathfrak d}\\ |q|\le N,\ |P(q,p)|\le\cst_4}}
 |\pi_{U^\perp}(x-x_i-P(q,p))|\le\ee^{-N^{a_2}}
 \qquad (x\in S).
\]
The constants and the threshold are uniform under the indicated common bounds, with the kernel and coordinate data fixed. Representatives may change with $N$.
\end{prop}

\begin{proof}
Take the single centered initial interval with $\delta=1$ and the exponential width $\varrho=\exp(-N^\gamma)$ used in \eqref{eq:line-cells}. Fix $0<a_2<\gamma$. Consider any finite list from $S$ for which the projected inequality fails between each pair, with the bound on $|P(q,p)|$ fixed larger than the diameter of the lift family plus $2\sqrt{k}T+1$. Each member uses the same starts $j$, $M$ and $Q$. Within one member the cells are disjoint. An intersection for two different members would give a difference of starts of modulus $\le N$, an integral image of length at most the lift diameter plus $2\sqrt{k}T+2\sqrt r\varrho$ and a projected phase difference modulo this image of norm at most $2\sqrt r\varrho<\ee^{-N^{a_2}}$. Thus the cells are disjoint throughout the list.

For each member use the real parameters $y\in Y'$ from Lemma~\ref{lem:line-propagate} and $|z|_\infty\le T/2$. Every start then yields a counted level because $K$ is integral. Removing the exceptional set of the relative derivative comparison in Lemma~\ref{lem:line-budget} costs at most $N^{-5}|Y||Q|$ in parameter volume. Every remaining counted level has cutoff one and $|J_i-t_*|\le(\cst_1+1)\varrho$. Changing variables and summing over starts and the $d_2$ members, \eqref{eq:line-density} yields
\[
 c d_2 N|Q|\varrho^r\le M\cst_* ((\cst_1+1)\varrho)^r .
\]
Here each retained parameter set has volume at least
$|Y||Q|(2^{-k-1}-N^{-5})$ and the Jacobian is at least $\binom{\mathfrak d}k^{-1/2}$. Since $M/N=4$, division gives a uniform bound for $d_2$. Repeated choice of an uncovered point therefore terminates, proving the assertion.
\end{proof}

\begin{prop}\label{prop:line-labels}
For a fixed saturated kernel, the visible data above and a common target satisfying \eqref{eq:line-density}, only finitely many distinct full jets occur among the indicated good points on the compact plateau.
\end{prop}

\begin{proof}
Take one representative for each of any finite list of distinct full jets. Each pair differs in some derivative involving only the columns of $B$, by the projection of the tensor slots along $U$. Include all these distinguishing derivatives in the comparison of Lemma~\ref{lem:line-budget}. Use a common polynomial width $N^{-D_1}$, increasing $D_1$ after fixing the list so that every distinguishing derivative of each reference converges uniformly on $Y$ to its central limiting value. Indeed if $F_\alpha$ is the corresponding value and the next derivative is bounded by $N^{C_\alpha}$ by Cauchy's estimate, then
\[
 \sup_Y|\partial^\alpha f_N-F_\alpha|
 \le |\partial^\alpha f_N(0)-F_\alpha|
 +\sqrt r\,N^{C_\alpha-D_1}=o(1)
\]
for $D_1>\max_\alpha C_\alpha$. Choose the largest necessary initial polynomial exponents and the smallest positive accuracy exponents for this finite list.

The incidences in the proof of Proposition~\ref{prop:line-cover} have the same lower volume bound for each representative by Lemma~\ref{lem:line-propagate}. Their cells can now overlap across representatives, but at a common phase the same spectral index cannot be counted for two representatives. Indeed all the distinguishing derivatives of each counted branch converge to those of its representative on the retained incidences. Two different values for one such derivative would contradict equality of the standard phase and index. Thus the sum over indices in \eqref{eq:line-density} again yields the bound in the proof of Proposition~\ref{prop:line-cover}. Its constants are independent of the list, including its distinguishing orders, since $\cst_1$ only uses the compact bound on $D$. This proves finiteness.
\end{proof}

For an orthonormal frame of $U^\perp$ the same selected coordinates have invertible differential there, since their rows vanish on $U$. The coordinate frame used to establish the volume bound therefore places no restriction on the choice of orthogonal coordinates for the augmented phase law.

\section{Conditional velocities and the choice of lengths}\label{sec:angular-setup}

The count at a saturated kernel is already available in Proposition~\ref{prop:line-trace}. To treat the remaining pairs we compare velocities over a common energy. It matters here that the measure on a fiber retains the density of states as its total mass.

Fix a compact interval \(\mathcal I\) in the region of positive
Lyapunov exponent with a compact enlargement still in that region.
Disintegrate the spectral measure on the enlargement using
Corollary~\ref{jet:dos}. The resulting measures satisfy
\[
 \rho(\dd x,\dd E)=\dd E\,\sigma_E(\dd x),\qquad
 V_E(h)=\int_{\T^{\mathfrak d}}|h\cdot g(y,E)|\dd\sigma_E(y)
 \quad(h\in\R^{\mathfrak d}).
\]
For a Borel energy set $A$ in the enlargement,
\[
 \int_A\sigma_E(\T^{\mathfrak d})\dd E
 =\rho(\T^{\mathfrak d}\times A)=\nu(A).
\]
Thus $\sigma_E$ has finite mass $\dd\nu/\dd E$ almost everywhere, without a probability normalization. The Hellmann--Feynman formula for a standard level gives
\[
 |\nabla\lambda_i(y)|
 =\left|\sum_j |u_i(y;j)|^2\nabla v^{[m]}(y+j\omega)\right|
 \le\sup|\nabla v^{[m]}|=\sup|\nabla v|+o(1)
\]
by Cauchy's estimate on a smaller strip. Passing to \eqref{jet:many} bounds $|g|$ by $\sup|\nabla v|$ up to null sets.
We use the ball of radius $\sup|\nabla v|+1$ for high-degree finite approximations. For the limiting velocities this also gives
\[
 |V_E(h)-V_E(h')|\le |h-h'|\int|g(y,E)|\dd\sigma_E(y)
 \le|h-h'|\sup|\nabla v|\,\sigma_E(\T^{\mathfrak d}).
\] Statements for
Lebesgue-almost every energy hold at \(\rho\)-almost every pair
on the band. When several points over the same energy are required
we first bound \(\sigma_E(\T^{\mathfrak d})\) by a fixed constant and then
exhaust the band by the resulting upper bounds on $\sigma_E(\T^{\mathfrak d})$.
Indeed, with $D(E)=\sigma_E(\T^{\mathfrak d})$ and $q\ge1$ integral,
\[
 \int_{\{E\in\mathcal I:D(E)\le M\}}\sigma_E^{\otimes q}
       ((\T^{\mathfrak d})^q)\dd E
 \le M^{q-1}\nu(\mathcal I),\qquad
 \int_{\{E\in\mathcal I:D(E)>M\}}D(E)\dd E\longrightarrow0.
\]

Suppose that on this band the set of pairs with nonsaturated kernel
has positive \(\rho\)-mass. Take the smallest rank \(r\) at which
this happens. Call a pair of this rank with nonsaturated kernel
a \emph{source}. This is a condition on the jet alone, since rank
is determined by countably many minors and saturation by countably
many tests on integer columns. We always discard the null set in
Lemma~\ref{jet:velocity}. The comparison up to the conditional mean identity also allows sources of any fixed deficient rank with a prescribed saturated kernel, subject to the arithmetic test and measure restrictions in that application. Nonsaturation and minimality are needed only for positive transverse mass and the final saturation argument. No part of the proof of absolute continuity uses this comparison.
At a source let
\[
 g=g(x,E),\qquad U=\ker(\partial_x F),\qquad
 V=U^\perp,\qquad k=\dim U=\mathfrak d-r .
\]
Here \(\partial_x F\) denotes the array with rows
\((F_{\alpha+e_j})_{1\le j\le\mathfrak d}\).
In particular \(1\le r<\mathfrak d\) and \(g\in V\).
We write \(p,p'\) for other velocities in the ambient phase space.

Work on closed caps of the Grassmannian of \(k\)-planes with a smooth
orthonormal frame \(\mathcal H_U\) defined on a neighborhood.
Use a fixed set \(B\) of \(r\) coordinate columns complementary to
\(U\), with \(|\det[B,\mathcal H_U]|\) bounded below on the cap.
Take \(J\) as in \eqref{eq:line-density} using only derivatives
in the \(B\) directions, including the energy. Restrict the jets
to pieces on which \(D=\partial_B J\) stays in a compact subset
of \(\mathrm{GL}(r,\R)\). The map
\[
             \Pi_U=D^{-1}\partial_x J
\]
has \(\Pi_U B=\mathrm{Id}\) and kernel \(U\), so it depends
only on \(U,B\). Thus \(B\Pi_U\) projects onto the column space
of \(B\) along \(U\). These charts and pieces may be chosen
from countable lists by the tensor symmetry and the choice of
coordinates in \eqref{eq:line-density}.
In particular the two components of any phase vector $\vartheta$ can be read off without differentiating the choice of frame. Indeed
$\partial_x J(\vartheta-B\Pi_U\vartheta)=0$ because $\partial_x J\,B=D$, so $\vartheta-B\Pi_U\vartheta\in U$.

We may rotate each frame by countably many constant orthogonal
matrices. In particular allow as first column \(h\) the images
under the original frame of the normalizations of
\((1,a,\ldots,a^{k-1})\), \(a\in\mathbb Q\). Denote the
remaining columns of the rotated frame by \(\mathcal H'_U\).
Thus \(\mathcal H_U(t,w)=th+\mathcal H'_U w\) in the chosen
frame. When \(k=1\), integration in the absent \(w\) variable
has mass one. Countably many conull conclusions for such frames
hold simultaneously.

\paragraph{Scale hierarchy guide.}
The following elementary selection works for \emph{every} proper
subspace, including the kernels at the other spectral pairs over
the same energy. We keep a finite list of exponents and allow the
length \(n\) to have logarithm \(X\) comparable with \(R^\beta\)
for an entry \(\beta\) of this list. Given \(0<\zeta<1\), the heights
we have to separate satisfy
\[
  1\ll \exp(X^\zeta)\ll\exp(20R^\beta)
                \ll\exp(X^{D_{\rm sep}}).
\]
Here \(R\) is the common large parameter. The first height limits
the number of relevant returns and the second includes all translates
under consideration. The reciprocal of the last quantity measures
accuracy in the normal directions. The symbol \(\ll\) here denotes
a ratio tending to zero.

\begin{lemma}\label{lem:sparse}
Choose \(0<\beta_1<\cdots<\beta_{J_0}<1/2\) with successive
ratios greater than \(3/\zeta\) and
\(D_{\rm sep}>2\beta_{J_0}/\beta_1\). For all sufficiently
large \(R\), uniformly over all proper subspaces \(U\), at most
\(\dim U\) entries \(\beta\) of this list can fail the following
test. For every \(R^\beta/2\le X\le 2R^\beta\), every
\(Z\in\Z^{\mathfrak d+1}\) with
\[
 |q(Z)|\le\exp(20R^\beta),\qquad |PZ|\le100(X+1),\qquad
 \Delta_U(Z)\le2\exp(-X^{D_{\rm sep}})
\]
satisfies \(|q(Z)|\le\exp(X^\zeta)\).
\end{lemma}
\begin{proof}
Otherwise choose one violating column $a_i=(q_i,p_i)$ at each of $k_0+1=\dim U+1$ increasing entries $\beta_{j_1}<\cdots<\beta_{j_{k_0+1}}$. If $a_{m+1}$ lay in the span of the preceding independent columns $a_1,\ldots,a_m$, then \eqref{flat:height} with $X\le\ee^{20R^{\beta_{j_m}}}$ and $D=O(R^{\beta_{j_m}})$ would give
\[
 \log|q_{m+1}|\le(\tau+1)\big(20R^{\beta_{j_m}}+O(\log R)\big)+O(\log R),
\]
contradicting $\log|q_{m+1}|>X_{j_{m+1}}^\zeta\ge2^{-\zeta}R^{\zeta\beta_{j_{m+1}}}$ since $\zeta\beta_{j_{m+1}}>3\beta_{j_m}$. Starting with $a_1\ne0$, induction proves that $a_1,\ldots,a_{k_0+1}$ are linearly independent.
The projected volume is at least
\(\exp(-\cst R^{\beta_{J_0}})\) by \eqref{flat:wedge}.
In the exterior product of the images the term entirely in
\(U\) vanishes. Every remaining term has a normal factor of
size at most \(2\exp(-(R^{\beta_1}/2)^{D_{\rm sep}})\), with
all other factors polynomially bounded in \(R\). Writing $k_0=\dim U$, we would obtain
\[
 \ee^{-\cst R^{\beta_{J_0}}}\le
 \cst R^{k_0\beta_{J_0}}
 \exp(-2^{-D_{\rm sep}}R^{\beta_1D_{\rm sep}}),
\]
impossible since $\beta_1D_{\rm sep}>2\beta_{J_0}$.
\end{proof}

The purpose of the conditional measure is to test a source against
the other levels at its own energy. A line in \(U\) detects a
velocity \(p\) with weight \(|h\cdot p|\). Both the absolute
variation of the real counting function and the increase of the
averaged logarithm at imaginary displacement in that direction
admit estimates in terms of \(V_E(h)\). The use of the same
normalization for the two estimates is essential.

\section{An integer count and the conditional velocities}\label{sec:integer}

Use the interval $\mathcal I$ and the absolute velocity $V_E$ of
Section~\ref{sec:angular-setup}. Write $N_\nu(E)=\nu((-\infty,E])$
for the distribution function of the full density of states.

\paragraph{Scale hierarchy guide.}
We compare the change of a Dirichlet count under translation by
$q\omega$ with the absolute velocity in the direction of a lift of
that translation. The count is taken on lengths comparable to $m$,
independently of $q$. A boundary correction of order one would obscure
the integer constraint. We cancel one boundary term exactly and sum
the remaining errors in the distance to the nearer endpoint.
We use dyadic groups of logarithmic sizes \(Y\) and a small
number \(\theta>0\). Our eventual comparison has
\[
  1\ll q\le\exp(3Y^\theta)\ll m
       \ll\exp(L_2Y^\theta)\ll\exp(Y)
\]
along the chosen returns. The symbols $\ll$ here express vanishing ratios. The large power in \(m\) suppresses
the discrepancy of the orbit. The reciprocal of the next scale
sets the tolerance of a finite cover of the kernel directions.
The last scale is a lower bound for the box length producing
the returns.

\subsection{The increment from adding one site}

Let $\mathcal N_I(E,x)$ count the levels strictly below $E$ of the Dirichlet
restriction on the integer interval $I$, with $\mathcal N_\varnothing=0$.
Write $\mathcal N_h=\mathcal N_{[0,h-1]}$ for $h\ge1$. A prime on the count denotes use
of $v^{[h]}$ for an interval of length $h$. Define the unnormalized
phase-averaged counting measures $\nu_h,\nu'_h$ for the two choices of
potential. The measure $\mu=\sum_{h\ge1}h^{-3}(\nu_h+\nu'_h)$ has total mass $2\sum_{h\ge1}h^{-2}<\infty$.
Its centered maximal density is finite at Lebesgue almost every $E$
by the maximal inequality. At such an $E$, $\mu([E-r,E+r])\le\cst_Er$ and hence
\[
 (\nu_h+\nu'_h)([E-r,E+r])\le \cst_E h^3r
 \qquad(h\ge1,\ r>0).
\]
This holds for every translate of the interval by covariance.

For fixed $E$ let
\[
 b_j(x)=\mathcal N_{[-j,0]}(E,x)-\mathcal N_{[-j,-1]}(E,x),\qquad j\ge0 .
\]
Interlacing gives $b_j\in\{0,1\}$. We show that for some $c>0$
there is a function $b_E$ with the same range such that
\[
 \|b_j-b_E\|_{L^1(\T^{\mathfrak d})}\le \cst_E\exp(-j^c).
\]
Choose $a>0$ with $2aA<1$ for the exponent $A$ in
Lemma~\ref{lem:cuts}. Outside a set of phase measure at most
$\cst_E (j+2)^3\exp(-j^a)$ the four inverses of $E-H_I$ entering the
two increments $b_j,b_{j+1}$ exist with norm at most $\exp(j^a)$.
Consider their two intervals ending at zero. The columns of $(E-H_I)^{-1}$
at zero solve the same homogeneous equation on a common strip in
the middle of $[-j,-1]$ of length $\lceil l^A\rceil$, where
$l=\lfloor j^{2a}\rfloor$. At a common cut bond in this strip both
columns have both entries bounded by $\exp(-c_1 l+j^a)$, by
Lemma~\ref{lem:cuts}.

To compare the columns, take their difference to the right of the
bond and extend it by zero on the left in the shorter interval.
Applying $E-H_{[-j,0]}$ gives zero except at the two sites of the
cut, since the unit sources at zero cancel. The forcing there is
bounded by the sum of the four cut entries in absolute value.
Thus the two diagonal inverse entries at zero differ by at most
$\cst\exp(-c_1 l+2j^a)$. In the shorter interval this entry is the
reciprocal of the Schur complement
\[
 E-v(x)-[(E-H_{[-j,-1]})^{-1}]_{-1,-1},
\]
so its absolute value is at least $(\cst_E+\exp(j^a))^{-1}$.
Since
$\cst(\cst_E+\ee^{j^a})\exp(-c_1 l+2j^a)\to0$
for $l=\lfloor j^{2a}\rfloor$, it retains its sign on adding the site at the left. The count is the positive index of $E-H_I$, so by inertia the increment is one precisely when this reciprocal is positive. Hence $b_j=b_{j+1}$ off the exceptional set. For any $0<c<a$,
\[
 \sum_{i\ge j}\Leb\{b_i\ne b_{i+1}\}
 \le\cst_E\ee^{-j^a/2}\sum_{i\ge1}(i+2)^3\ee^{-i^a/2}
 \le\cst'_E\ee^{-j^c}.
\]
This proves almost sure stabilization and bounds the $L^1$ distance to the limit.

Let $R_\omega x=x+\omega$ and use the unnormalized sums
$\mathcal S_h b_E=\sum_{j=0}^{h-1}b_E\circ R_\omega^j$.
Adding sites from left to right gives $\mathcal N_h(E,\cdot)=\sum_{j=0}^{h-1}b_j\circ R_\omega^j$, so
\[
 \mathcal N_h(E,\cdot)-\mathcal S_h b_E-B_E
 =-\sum_{j\ge h}(b_j-b_E)\circ R_\omega^j.
\]
By translation invariance of Haar measure and $\|b_j-b_E\|_1\le\cst'_E\ee^{-j^c}$,
\[
 \Big\|\sum_{j\ge h}(b_j-b_E)\circ R_\omega^j\Big\|_1
 \le\cst'_E\sum_{j\ge h}\ee^{-j^c}
 \le\cst''_E\ee^{-h^{c'}}
\]
for any $0<c'<c$, showing $B_E=\sum_{j\ge0}(b_j-b_E)\circ R_\omega^j\in L^1(\T^{\mathfrak d})$ and
\[
 \mathcal N_h(E,\cdot)=\mathcal S_h b_E+B_E+O_{L^1}(\cst_E\ee^{-h^{c'}}).
\] By Lemma~\ref{lem:discrepancy}, taking $0<\xi<1$,
\[
 \|\mathcal S_h b_E-hN_\nu(E)\|_1\le \cst_E h^{1-\xi}.
\]
The boundary term $B_E$ is independent of $h$.

\subsection{Absolute directional variation of the count}

For Lebesgue almost every $E$ we claim that simultaneously for every
$h\ge1$ and $u\in\R^{\mathfrak d}$,
\[
 \|\mathcal N_h(E,\cdot+u)-\mathcal N_h(E,\cdot)\|_1
 \le hV_E(u)+\cst_E|u|+\cst_E\ee^{-h^{c'}}
\]
after decreasing $c'$. To prove this, fix an integer interval $I$
containing zero. Use the Fourier cutoff of order $|I|^2$. Denote its
ordered levels by $\lambda_i(x)$, their gradients by $p_i(x)$ and
the spectral weights at zero by $w_i(x)$. For a unit vector $\theta$
define
\[
 V_I(E,\theta)\dd E
  =\int_{\T^{\mathfrak d}}\sum_i w_i(x)|\theta\cdot p_i(x)|
          \delta_{\lambda_i(x)}(\dd E)\dd x .
\]
Coarea yields a density since the integrand vanishes on critical
points. Its mass is bounded uniformly by the velocity bound and $\sum_i w_i=1$. More precisely, with $\dd S$ the induced hypersurface measure on the regular part of each fiber,
\[
 V_I(E,\theta)=\sum_i\int_{\lambda_i=E,\,p_i\ne0}
                  w_i\frac{|\theta\cdot p_i|}{|p_i|}\dd S .
\]
Since $\big||\theta\cdot p_i|-|\theta'\cdot p_i|\big|
\le|\theta-\theta'|\sum_k|e_k\cdot p_i|$, the pointwise Lipschitz constant in $\theta$ is at most $\sum_k V_I(E,e_k)$.
We can first use a countable dense set of directions
then extend on a common conull set.

The energy variation of $V_I(\cdot,\theta)$ is at most
$\cst |I|^{\cst}$ uniformly in $\theta$. Indeed, testing against
$\varphi'$ for $\varphi\in C_c^\infty(\R)$ yields
\[
 \int_{\T^{\mathfrak d}}\sum_i w_i\,\operatorname{sign}(\theta\cdot p_i)
             \,\partial_\theta[\varphi(\lambda_i)]\dd x .
\]
Take the sign at zero to be zero. The factor before the directional
derivative is bounded and piecewise rational in one simple level
and the circle variables. Its variation on each coordinate circle
is polynomially bounded by Lemma~\ref{jet:variation}, including
possible jumps of the sign. Integrating by parts on these circles
bounds the display by $\cst |I|^{\cst}\|\varphi\|_\infty$.

\paragraph{Comparison at shared or distant endpoints.}
Let $I,J$ contain zero with lengths between $l$ and $10l$. On each
side suppose the two endpoints coincide or both have distance at
least $l/10$ from zero. For some $a_1>0$ we have
\[
 \int_{\mathcal I}\sup_{|\theta|=1}
       |V_I(E,\theta)-V_J(E,\theta)|\dd E
 \le \cst\exp(-l^{a_1})
\]
on the compact interval $\mathcal I$ under consideration.
In fact the proof of Lemma~\ref{jet:coupling} couples the two weighted
level laws at each phase with energy error and exceptional probability
at most $\epsilon=\exp(-l^{s_1})$ for a fixed $s_1>0$ when either
energy lies in a compact enlargement. To see this, use the original
potential first. On each side where the endpoints differ take one
common cut strictly between zero and the nearer endpoint.
The strips used in that lemma fit since their length is $o(l)$.
At a shared endpoint no cut is needed. The two severed operators
thus have identical restrictions on the component of zero.
The resolvent estimate at imaginary part $\exp(-l^s)$ of that lemma
applies to both comparisons with this component. The two Fourier
errors cost at most $\cst\exp(2l^s-c l^2)$ in the resolvents.
Coupling the common parts of the Poisson convolutions and using the
Cauchy tail as there yields the assertion for smaller $s_1$.

For two levels in this coupling set $f=\lambda_i^I-\lambda_j^J$.
Then
\[
 \int_{\{|f|\le\epsilon\}}|\nabla f|^2\dd x
 \le \epsilon\int_{\T^{\mathfrak d}}|\Delta f|\dd x\le \cst l\epsilon .
\]
Indeed for $f_\epsilon=\max(-\epsilon,\min(f,\epsilon))$,
\[
 \int_{\{|f|\le\epsilon\}}|\nabla f|^2\dd x
 =\int\nabla f_\epsilon\cdot\nabla f\dd x
 =-\int f_\epsilon\Delta f\dd x,
\]
as the gradient vanishes almost everywhere on both clipping levels.
For the second inequality,
the sum of the $k$ largest eigenvalues has second derivative in
each coordinate bounded below by $-\cst k$. Indeed this sum is the
supremum of the sums of Rayleigh quotients over orthonormal
$k$-tuples. Each such function has this lower bound since the
matrix second derivatives are uniformly bounded. Adding a common
quadratic on a real lift preserves convexity under the supremum.
For this smooth sum $S_k$, periodicity gives
$\int|\partial_a^2S_k|=2\int(\partial_a^2 S_k)_-\le2\cst k$.
Each level is a difference of successive sums, so
$\int|\Delta f|\le\sum_a\int|\partial_a^2 f|\le\cst_{\mathfrak d}l$.

For each pair of levels its conditional coupling weight is at most one.
Summing the gradient estimate over $O(l^2)$ pairs and using
Cauchy--Schwarz bounds the mean velocity difference on successful
pairs within the energy comparison by $\cst l^{3/2}\sqrt\epsilon$.
Indeed, writing $\gamma_{ij}(x)$ for the coupling weights
and $G_{ij}$ for the successful comparisons under consideration,
\[
 \left(\int\sum_{i,j}\gamma_{ij}\1_{G_{ij}}
             |\nabla(\lambda_i^I-\lambda_j^J)|\,\dd x\right)^2
 \le\sum_{i,j}\int_{\{|\lambda_i^I-\lambda_j^J|\le\epsilon\}}
             |\nabla(\lambda_i^I-\lambda_j^J)|^2\,\dd x .
\]
Here the first Cauchy--Schwarz factor is at most one because the
coupling weights sum to one at each phase.
Smooth the two densities in
energy by a fixed smooth probability kernel rescaled to radius
$r=\epsilon^{1/10}$. Its $L^1$ change under a translation of length
$\epsilon$ is at most $\cst\epsilon/r$. Thus on $\mathcal I$ the
$L^1$ difference of the smoothed densities at each direction is at
most $\cst(l^{3/2}\sqrt\epsilon+\epsilon/r+\epsilon)$. Here both
energies outside the enlargement give zero contribution for large
$l$, while failures cost at most a constant times their mass.
Removing the smoothing costs $\cst l^{\cst}r$ by the variation
estimate. Take a net of the sphere of mesh $\epsilon^{1/(100\mathfrak d)}$ with
at most $\cst\epsilon^{-1/100}$ points. Summing on the net and integrating the Lipschitz bound for the remaining error gives a total of at most
\[
 \cst\epsilon^{-1/100}\big(l^{3/2}\epsilon^{1/2}+\epsilon^{9/10}
 +\epsilon+l^{\cst}\epsilon^{1/10}\big)+\cst\epsilon^{1/(100\mathfrak d)}
 \le\cst'\ee^{-l^{a_1}}
\]
for any $0<a_1<s_1$ and large $l$.

\paragraph{Summing over the sites.}
There are at most $(20l+1)^4$ such interval pairs at scale $l$. Markov's inequality with threshold $\ee^{-l^{a_1}/2}$ gives a summable exceptional measure bounded by $\cst(20l+1)^4\ee^{-l^{a_1}/2}$, so the comparisons hold simultaneously for all sufficiently large integer $l$ at almost every $E$ by Borel--Cantelli. The centered intervals $[-D,D-1]$ for dyadic $D$ can now be
compared at successive doublings. The integrated comparison yields
convergence in $L^1$ in energy for each direction. Its limit is
$V_E(\theta)$ by Lemma~\ref{jet:quantitative} at the central
placement, tested against continuous energy functions supported in
the enlargement. Indeed this coupling compares both the energies
and the velocities with the same observation point, with bounded
velocities on all pairs. Using the comparison on a slightly larger
interval if necessary identifies the limit throughout $\mathcal I$
up to a null set. The almost everywhere convergence is uniform in
direction by the summable comparisons and identification on a
countable dense set, since $\sigma_E$ has finite mass.

Write $I=[-j,k]$ and $d=1+\min(j,k)$. For $d\ge4$ compare
$I_0=I\cap[-d,d]$ with $[-D,D-1]$ for the largest dyadic $D\le d$.
The comparison applies at $l=d$. Next compare
$I_r=I\cap[-2^r d,2^r d]$ with $I_{r+1}$ until reaching $I$.
At $l=2^r d$ any side that changes has distance at least $l$.
For a distinct pair the lengths lie in $[l,10l]$. For $0<a_2<a_1$ the distinct-pair estimates together with the centered estimates have sum at most
\[
 \cst\sum_{r\ge0}\exp(-c(2^rd)^{a_1})\le\cst'\exp(-d^{a_2})
\]
since $D>d/2$ and successive ratios are eventually below $1/2$. Hence
\[
 \sup_{|\theta|=1}|V_I(E,\theta)-V_E(\theta)|
             \le \cst_E\exp(-d^{a_2}).
\]
For bounded $d$, including $d<4$, only finitely many initial
truncations below the comparison threshold are possible, even if
the farther endpoint is arbitrarily distant. Compare the first
truncation directly to $V_E$ using its finite coarea bound. All
these initial bounds are absorbed in $\cst_E$.

For $u\ne0$ the fundamental theorem of calculus applied to a smooth
approximation of the counting step yields
\[
 \|\mathcal N'_h(E,\cdot+u)-\mathcal N'_h(E,\cdot)\|_1
 \le |u|\sum_{j=0}^{h-1} V_{[-j,h-1-j]}(E,u/|u|).
\]
Indeed let $\Theta_\epsilon$ be a smooth increasing approximation of $\1_{(0,\infty)}$ with derivative a mollifier $\psi_\epsilon$, and let $\mathcal N'_{h,\epsilon}=\sum_i\Theta_\epsilon(E-\lambda_i)$. For $\theta=u/|u|$, integration along $x+tu$, $0\le t\le1$, and translation invariance yield
\[
 \begin{aligned}
 \|\mathcal N'_{h,\epsilon}(E,\cdot+u)-\mathcal N'_{h,\epsilon}(E,\cdot)\|_1
 &\le |u|\int\sum_i\psi_\epsilon(E-\lambda_i)|\theta\cdot p_i|\dd x\\
 &=|u|\sum_{j=0}^{h-1}
 (\psi_\epsilon*V_{[-j,h-1-j]}(\cdot,\theta))(E).
 \end{aligned}
\]
For the equality insert $\sum_j|u_i(j)|^2=1$ and translate the phase by $j\omega$. Pass to the limit at Lebesgue points, using the maximal density bound for $\nu'_h$ to exclude a phase atom at the threshold.
Rational displacements suffice first, then continuity of translations
in $L^1$ yields the result for all $u$. Each endpoint depth occurs
at most twice in the sum, so the total error in replacing the densities by $V_E(u/|u|)$ is at most $2\cst_E\sum_{d\ge1}\ee^{-d^{a_2}}<\infty$. Finally Weyl's
inequality and the maximal density bound give
$\|\mathcal N_h-\mathcal N'_h\|_1\le \cst_E h^3\exp(-ch^2)$.
This proves the claimed variation bound.

\subsection{An integer constraint on return times}

Subtract the two expansions of the count at lengths $2l$ and $l$.
The difference is $(\mathcal S_l b_E)\circ R_\omega^l$ up to
$L^1$ error at most $\cst_E\ee^{-l^{c'}}$, since $B_E$ cancels.
For $q\ge1$ and $z=(q,k)\in\Z^{\mathfrak d+1}$ write $u=Pz$. Translation by $u$
acts as $R_\omega^q$. Splitting $\mathcal S_{l+q}b_E$ first at $l$ and then at $q$ gives
\[
 (\mathcal S_q b_E)\circ R_\omega^l-\mathcal S_q b_E
 =(\mathcal S_l b_E)\circ R_\omega^q-\mathcal S_l b_E .
\]
Translating by $l\omega$ inside the norm on the right and applying the variation estimate at $2l$ and $l$, we get
\begin{align*}
 \|(\mathcal S_q b_E)\circ R_\omega^l-\mathcal S_q b_E\|_1
 &=\|(\mathcal S_l b_E)\circ R_\omega^q-\mathcal S_l b_E\|_1\\
 &\le 3l V_E(u)+\cst_E |u|+\cst_E\ee^{-l^{c'}} .
\end{align*}
On the other hand
\[
 \left\|\frac1m\sum_{l=m}^{2m-1}(\mathcal S_q b_E)\circ R_\omega^l
                         -qN_\nu(E)\right\|_1
 \le \frac qm\|\mathcal S_m b_E-mN_\nu(E)\|_1
 \le \cst_E q m^{-\xi}
\]
since the double sum before division by $m$ equals
$\sum_{j=0}^{q-1}(\mathcal S_m b_E)\circ R_\omega^{m+j}$. Averaging the first inequality
on the same range bounds $\|\mathcal S_q b_E-qN_\nu(E)\|_1$.
Now
$\|qN_\nu(E)\|_{\T}\le|\mathcal S_q b_E-qN_\nu(E)|$ pointwise, $3l<6m$ and $\ee^{-m^{c'}}=O(qm^{-\xi})$. Thus
\begin{equation}\label{eq:integer-return}
 \boxed{\ \|qN_\nu(E)\|_{\T}
    \le 6m V_E(Pz)+\cst_E |Pz|+\cst_E q m^{-\xi}\ }
\end{equation}
simultaneously for $z=(q,k)\in\Z^{1+\mathfrak d}$ with $q\ge1$ and all $m\ge1$, after adjusting
$\cst_E$.

\subsection{A common cover of the row spaces}

Use the distance between orthogonal projections in operator norm
as the distance on each Grassmannian. In this subsection the row
space of a jet is the span of the rows of \(\partial_x F\).

\begin{lemma}\label{lem:capentropy}
Up to a \(\rho\)-null set the spectral pairs in each rank stratum
are covered by countably many pieces with the following property.
For every sufficiently large \(Y\) the row spaces on a piece
are covered by at most \(Y^{\cst_0}\) caps of radius \(\ee^{-Y}\),
where \(\cst_0\) is fixed on the piece. The same holds for the
orthogonal complements. The caps can be chosen independently
of the energy at which the covered spaces are tested.
\end{lemma}

\begin{proof}
Specify a basis of rows by its multi-indices. Require the
corresponding rectangular matrix to have smallest singular
value at least \(c_*>0\). Use pieces on which the eventual
thresholds in Lemma~\ref{jet:relative} and
Proposition~\ref{jet:limits} for the centered dyadic boxes are
uniform. Countably many such choices suffice.

Take a dyadic length \(M\asymp Y^K\) with \(Ks>4\), where
\(s\) is the jet exponent. Subdivide the phase torus in local
lifts into \(O(M^{\mathfrak d B_0})\) cubes of side
at most \(M^{-B_0}\). Within each cube subdivide the pairs
by the ordered index in \eqref{jet:anchor}, using the least
qualifying index. There are at most \(M\) indices.
Fix one pair of each occupied cell, with phase \(x\) and row
space \(V_0\). The selected level \(\lambda\) has a bounded
holomorphic continuation on a polydisc of radius \(M^{-B_1}\)
about \(x\) with \(B_1\) fixed before \(B_0\).
Take \(B_0>B_1+3\). The continued level agrees with the ordered
one throughout the real cube by simplicity.

For each selected multi-index \(\alpha\) expand
\(\nabla\partial^\alpha\lambda\) through total degree
\(\lfloor Y^2\rfloor\) at \(x\). Up to this degree every
derivative differs by at most \(\cst\ee^{-M^s/8}\)
from a row in \(V_0\) by \eqref{jet:many}. Thus throughout the
cube the component orthogonal to \(V_0\) has norm at most
\[
 \cst_\alpha\big[
 \ee^{-M^s/8}
 +M^{B_1(|\alpha|+1)}
      (\cst M^{B_1-B_0})^{\lfloor Y^2\rfloor+1}\big].
\]
Indeed $Y^2+|\alpha|+1=o(M^s/\log M)$, and the sum of the Taylor weights on the cube is $\le\exp(\mathfrak d M^{-B_0})$. On half the larger polydisc the differentiated level is bounded by $\cst_\alpha M^{B_1(|\alpha|+1)}$ by Cauchy's estimate. Its tail therefore costs at most this bound times
$\sum_{j>\lfloor Y^2\rfloor}(\cst M^{B_1-B_0})^j$, giving the second term up to a constant.
At any other pair of the cell the same finite rows again
approximate its chosen basis by \eqref{jet:many}. A unit vector
in that row space is a combination of these limiting basis rows
with coefficient norm at most \(1/c_*\). Its distance to
\(V_0\) is consequently \(o(\ee^{-Y})\), uniformly over the
cell. For spaces of equal dimension the norm of the difference
of orthogonal projections is the largest such distance, as seen
by singular value decomposition of the overlap of orthonormal
frames. The number of cells is $O(M^{1+\mathfrak d B_0})=O(Y^{K(1+\mathfrak d B_0)})$. Complementation preserves the projection distance since $(I-P)-(I-Q)=Q-P$.
\end{proof}

\begin{lemma}\label{lem:collinear}
On a single \(\rho\)-conull set over the band the following
implication holds simultaneously for every row space \(V\)
in the pieces of Lemma~\ref{lem:capentropy}. If
\(g(y,E)\in V\) then every row at \((y,E)\) belongs to \(V\).
In particular the implication holds on a single
\(\sigma_E\)-conull set for almost every \(E\).
\end{lemma}

\begin{proof}
Fix a piece. For each dyadic \(M\) take the entire prescribed
cover with \(Y=M^{s/4}\). For every cap center choose an
orthonormal basis of its orthogonal complement. Include the
expressions \(u\cdot\nabla\lambda_i\) for all these basis vectors
\(u\) and all ordered levels of the centered \(M\)-box
in Lemma~\ref{jet:relative}. Their number is polynomial in \(M\)
and their rational degrees are polynomial by implicit differentiation.
The cover is fixed before the exceptional phase set is removed.
Borel--Cantelli and Cauchy's inequalities therefore give, eventually
at almost every phase, simultaneously for all these expressions,
\[
 |u\cdot\nabla\partial^\alpha\lambda_i(y)|
       \le \cst_\alpha M^{B_2|\alpha|}
                        |u\cdot\nabla\lambda_i(y)|
\]
for every fixed multi-index \(\alpha\), with \(B_2\) fixed.
The estimate also holds when the central value vanishes
by \eqref{jet:relbound}.

Take a good pair \((y,E)\) with \(g(y,E)\in V\). At each
length use a cap containing \(V\) and the level in
\eqref{jet:anchor} at this pair. The right side is bounded by
\(\cst_\alpha M^{B_2|\alpha|}(\ee^{-Y}+\ee^{-M^s/8})\)
by \eqref{jet:many} and boundedness of the velocity. If $r_\alpha$ is the limiting row and $V_M$ the cap center, then
\[
 \|\pi_{V^\perp}r_\alpha\|
 \le\ee^{-Y}|r_\alpha|+\|\pi_{V_M^\perp}r_\alpha\|
 \le\ee^{-Y}|r_\alpha|+\cst_\alpha(1+M^{B_2|\alpha|})
      (\ee^{-Y}+\ee^{-M^s/8})\to0.
\] No exception depended on the point of
the covered family chosen for this comparison. Take the countable
intersection over pieces and disintegrate in energy.
\end{proof}

\subsection{Short returns and positive transverse mass}

\begin{lemma}\label{lem:transverse}
At \(\rho\)-almost every source \((x,E)\),
\[
 \sigma_E\{y:g(y,E)\notin V\}>0 .
\]
Moreover \(\sigma_E\)-almost every \(y\) with \(g(y,E)\in V\)
is itself a source with the very same kernel \(U\).
\end{lemma}

\begin{proof}
Fix a piece of Lemma~\ref{lem:capentropy}.
Take \(0<\theta<1\) so small that
\(\theta(\cst_0+2)<1/(4k)\).
We first show that at each source satisfying \eqref{flat:many}
there are infinitely many dyadic \(Y\) admitting a column
\(z=(q,p_0)\) with
\begin{equation}\label{eq:short-source}
 1\le q\le\exp(3Y^\theta),\qquad
 |Pz|\le Y^{-1/(3k)},\qquad
 \Delta_U(z)\le\exp(-\exp(cY)).
\end{equation}
Here \(c>0\) can be taken sufficiently small in terms of the
return exponent in \eqref{flat:many}.

For this purpose use a separate list of \(k+1\) exponents
\(\beta_j\) in Lemma~\ref{lem:sparse} with \(\zeta=\theta\).
Choose \(0<\theta_0<\beta_1/2\) after the list. For a dyadic
length \(N\) let \(R=\log N\) and consider the columns with
\[
 |q|\le 2N,\qquad |PZ|\le100(R+1),\qquad
 \Delta_U(Z)\le\exp(-\exp(R^{\theta_0})).
\]
The sets at \(N,2N\) together have rank at most \(k\) by
\eqref{flat:wedge}, since a wedge of \(k+1\) such images has
a normal factor smaller than every negative power of $N$. Indeed independence would imply
\[
 c(N(R+1)^k)^{-\tau}\le
 \cst(R+1)^k\exp(-\exp(R^{\theta_0})),
\]
where $\exp(R^{\theta_0})/R\to\infty$.
For infinitely many \(N\) the set at \(N\) has rank less
than \(k\). Otherwise the spans stabilize on a single rational
\(k\)-plane. Each of its fixed integral basis columns can be
expressed in \(k\) independent columns at \(N\) with polynomially
bounded coefficients by an integer minor of modulus at least one
and Cramer's rule. Since every matrix entry is $O(N)$, each coefficient for a fixed basis column $b$ is $O_b(N^{k-1})$. Thus $\Delta_U(b)\le\cst_b N^{k-1}\exp(-\exp(R^{\theta_0}))\to0$, giving saturation.

For each of these infinitely many \(N\), choose a successful
entry of the list by Lemma~\ref{lem:sparse}. Let \(n\) be the
dyadic rounding down of \(\exp(R^\beta)\) and \(X=\log n\).
All the returns in \eqref{flat:many} at this \(n\), with
\(W_n=X^{1/2}\), belong to the preceding set at \(N\).
In fact \(X\asymp R^\beta\) with \(\beta>\theta_0\), the image bound
\(10\sqrt{\mathfrak d}(W_n+1)\) is at most \(100(X+1)\) for
large \(X\) and the
normal errors are bounded by \(\exp(-n^{c_1})\) for some fixed
\(c_1>0\). The same bounds allow Lemma~\ref{lem:sparse} to
restrict their heights to \(\exp(X^\theta)\). By
\eqref{flat:many} there are at least \(c_{x,E}W_n^k\) of
them in a space of dimension at most \(k-1\).
When \(k=1\) this is already impossible. Otherwise their
distinct images under \(P\) lie in a ball of radius
\(\cst W_n\) in a space of dimension at most \(k-1\).
For minimum distance $\delta_0>0$, disjoint open balls in an ambient $(k-1)$-plane give
\[
 c_{x,E} W_n^k(\delta_0/2)^{k-1}
 \le(\cst W_n+\delta_0/2)^{k-1}\le(\cst' W_n)^{k-1}.
\]
Hence $\delta_0\le\cst_{x,E}W_n^{-1/(k-1)}$. Subtract a closest
pair. Its image is nonzero by \eqref{flat:wedge} and has length
less than one, so the first coordinate is nonzero.
Choosing the sign and taking $Y\le X<2Y$ dyadic gives
\[
 q\le2\ee^{X^\theta}\le\ee^{3Y^\theta},\qquad
 |Pz|\le\cst_{x,E}Y^{-1/(2(k-1))}\le Y^{-1/(3k)}.
\]
Also $\Delta_U(z)\le2\exp(-\ee^{c_1 X})\le\exp(-\ee^{cY})$ for $0<c<c_1$, proving \eqref{eq:short-source}.

No proper saturated subspace \(U'\supset U\) can admit these
returns. Indeed choose a fixed integral basis for its exact
columns. If \(z\) is independent of the basis, the wedge of
its image with their images has size at most
\(\cst_{U'}\exp(-\exp(cY))\), contradicting \eqref{flat:wedge}.
Inside the span, the projected lattice has positive minimum
length, contradicting \(|Pz|\to0\). By Lemma~\ref{lem:collinear},
almost every label at \(E\) whose velocity belongs to \(V\)
has kernel containing \(U\). This kernel is proper by
Lemma~\ref{jet:velocity} and is nonsaturated by the preceding
argument. By minimality of \(r\) the nonsaturated pairs of lower
rank have zero \(\rho\)-mass. After disintegration, almost every
such label at the tested energy must therefore have rank \(r\)
and kernel \(U\). Here all conull assertions apply at once,
by the simultaneous form of Lemma~\ref{lem:collinear} and the
absolute continuity in Corollary~\ref{jet:dos}.

It remains to prove positive transverse mass. Fix \(L_1\)
with \(L_1\xi>5\) and \(L_2>L_1+2\).
At each dyadic \(Y\) cover the kernels on the piece using
Lemma~\ref{lem:capentropy} at accuracy \(\exp(-L_2Y^\theta)\).
For each cap center \(U_0\) fix the first column in a prescribed
ordering satisfying the first two bounds in
\eqref{eq:short-source} and
\(\Delta_{U_0}(z)\le 2\exp(-L_2Y^\theta)\), omitting the
center if no column qualifies. For a kernel in the cap,
$|\Delta_U(z)-\Delta_{U_0}(z)|\le\ee^{-L_2Y^\theta}|Pz|$.
Thus the source return qualifies for its center and the center's chosen column satisfies
$\Delta_U(z)\le3\exp(-L_2Y^\theta)$. The whole list has
length at most \((L_2Y^\theta)^{\cst_0}\) independent of
the tested energy.

The full measure \(\nu\) is atomless by the logarithmic
modulus following \eqref{eq:thouless}. Its distribution function
therefore sends it to uniform measure on \([0,1]\).
For each listed integer \(q\) the \(\nu\)-mass where
\(\|qN_\nu(E)\|_{\T}<Y^{-1/(4k)}\) is at most \(2Y^{-1/(4k)}\).
Indeed multiplication by $q$ preserves Haar measure on $\T$, and the total cost is bounded by
\[
 2L_2^{\cst_0}\sum_{j\ge0}2^{-j(1/(4k)-\theta\cst_0)}<\infty .
\] Since \(\nu\) is the energy
marginal of \(\rho\), almost surely all the listed integers
eventually pass this test.

If \(g(y,E)\in V\) for \(\sigma_E\)-almost every \(y\),
then $g(y,E)\perp U$ almost surely on this fiber. Hence
\[
 V_E(Pz)\le\Delta_U(z)\int|g(y,E)|\dd\sigma_E(y)
 \le3\ee^{-L_2Y^\theta}\sup|\nabla v|\,\sigma_E(\T^{\mathfrak d}).
\]
Use \(m=\lceil\exp(L_1Y^\theta)\rceil\) in the integer
constraint \eqref{eq:integer-return}. Along the infinite sequence this yields
\[
 Y^{-1/(4k)}
 \le\cst_E\big(\ee^{(L_1-L_2)Y^\theta}
          +Y^{-1/(3k)}+\ee^{(3-L_1\xi)Y^\theta}\big)
 =o(Y^{-1/(4k)}).
\]
This contradiction on each of the countably many pieces proves
the lemma.
\end{proof}

\begin{lemma}\label{lem:zeromean}
For Lebesgue almost every $E$ on the band,
\[
 \int g(y,E)\dd\sigma_E(y)=0 .
\]
\end{lemma}

\begin{proof}
Take a smooth compactly supported energy test $\varphi$ inside the
positivity region and let $G'=\varphi$. At dyadic length $m$ the
integral in phase of the gradient of $m^{-1}\sum_i G(\lambda_i)$ is zero by periodicity. Since $\sum_j|u_i(y;j)|^2=1$, this gives
\[
 0=\frac1m\sum_{j=0}^{m-1}
 \int\sum_i|u_i(y;j)|^2\varphi(\lambda_i(y))\nabla\lambda_i(y)\dd y.
\]
The uniform site average thus realizes the normalized trace. On the interior placements Lemma~\ref{jet:quantitative} controls the energy and gradient simultaneously. On the $O(\sqrt m)$ boundary placements use the uniform velocity bound. Thus
\[
 \left|\int\varphi(E)g(y,E)\dd\rho(y,E)\right|
 \le\cst_\varphi\big(\ee^{-m^{s/4}}+m^{-1/2}\big)\to0 .
\]
Disintegration in energy yields the
claim.
\end{proof}

\section{Transport along a flat subspace of arbitrary codimension}\label{sec:transport}

For a source with kernel $U$ we vary the phase in two ways. A small displacement transverse to $U$ changes the reference energy, whereas motion in $U$ keeps that energy fixed. Reflection requires a bound on the transfer across the origin for many such displacements, even though transfers on the two exterior intervals must still exhibit Lyapunov growth.

\paragraph{Scale hierarchy guide.}
Choose \(0<\alpha<1/2\), \(0<\zeta<\alpha/(100\mathfrak d)\)
and \(0<t_{\rm flat}<\min(1,\xi)/8\), with \(\xi\) a common
exponent in Lemmas~\ref{lem:upper} and~\ref{lem:discrepancy}.
Fix \(0<a<t_{\rm flat}/4\). Take the finite menu and
\(D_{\rm sep}\) of Lemma~\ref{lem:sparse}, increasing
\(D_{\rm sep}\) to exceed two if needed. At a deterministic
dyadic \(R\to\infty\), draw \(\beta\) uniformly from the menu,
then \(\ell\) uniformly among integers in \([R^\beta,2R^\beta]\).
Let \(n=2^\ell,\ X=\log n\). Use the dyadic roundings down
\(n_\pm\) of \(n\exp(\pm X^\alpha)\) and put
\begin{align*}
 v_\pm&=\lfloor n_\pm\exp(-X^{\alpha/2})\rfloor,\qquad
 \eta_0=\exp(-n^a),\quad
 \eta_1=\exp(-X^{D_{\rm sep}+1}),\\
 M_*&=2^{\lceil10R^\beta\rceil},\qquad M=n^A .
\end{align*}
For a sufficiently large fixed integer \(A\),
\begin{align*}
 1\ll |\log\eta_1|&\ll n^a\ll n_-^{t_{\rm flat}}\ll v_-\ll n_-\ll n,\\
 n&\ll v_+\ll n_+\ll M_*\ll M .
\end{align*}
Indeed $X=\ell\log 2\asymp R^\beta$ and rounding gives
\[
 \log n_\pm=X\pm X^\alpha+O(1),\qquad
 \log v_\pm=X\pm X^\alpha-X^{\alpha/2}+O(1).
\]
In particular
\[
 \begin{aligned}
 \log(|\log\eta_1|/n^a)&=(D_{\rm sep}+1)\log X-aX,\\
 \log(n^a/n_-^{t_{\rm flat}})&=(a-t_{\rm flat})X+t_{\rm flat}X^\alpha+O(1),\\
 \log(n_+/M_*)&\le-8R^\beta\log2+X^\alpha+O(1),\\
 \log(M_*/M)&\le(10-A)R^\beta\log2+O(1).
 \end{aligned}
\]
These tend to $-\infty$ for $A>10$, and the other ratios tend to zero by the first two expansions.
The smaller interval locates mass while the larger one supplies
a residual sufficiently small to follow the recurrence over distance
\(n\). We use \(M_*\) to control the trace over many spatial scales
and a reference level at length \(M\) for the change in energy.
The small displacements \(\eta_0\) are used for transportation.
The larger ones of size \(\eta_1\) allow the full transverse
derivatives to be recovered.

\paragraph{Successful choices.}
Independently draw \(\lambda\) uniformly in \([1,2]\).
A source passes the arithmetic test if
\begin{equation}\label{eq:source-overlap}
 \left.
 \begin{array}{c}
 Z\in\Z^{\mathfrak d+1},\quad |q(Z)|\le\exp(20R^\beta),\\
 |PZ|\le100(X+1),\quad
 \Delta_U(Z)\le\lambda\exp(-X^{D_{\rm sep}})
 \end{array}\right\}
 \ \Longrightarrow\quad |q(Z)|\le\exp(X^\zeta).
\end{equation}
By Lemma~\ref{lem:sparse} the failure probability is at most
\(k/J_0\). On success the number of columns in this test is at most
\[
 (2\ee^{X^\zeta}+1)\big(201(X+1)+1\big)^{\mathfrak d}
 \le\ee^{2X^\zeta}
\]
for large $R$, by counting lifts in the coordinate intervals for $p$ at each height.
All draws are common to the sources.

For \(u=(t,w)\in\R\times\R^{k-1}\) and \(s\in\R^r\) use
\[
 x_s=x+Bs,\qquad z_s(t,w)=x_s+\mathcal H_U u,\qquad
 C_b=T_{[-b,b)},\qquad C_0=\mathrm{Id}.
\]
Thus \(C_b\) maps data at \((-b,-b-1)\) to those at \((b,b-1)\).
For a scalar function \(f\) of the transverse parameter define
\[
 T=f(s),\qquad g_s=\Pi_U^{\mathsf t}\nabla f(s),\qquad
 \mathcal D_{s,\vartheta}=\partial_{x,\vartheta}
            +(g_s\cdot\vartheta)\partial_E .
\]
The pairing in the complex extension is bilinear. A \(k\)-cube
is interpreted as an interval when \(k=1\).

\begin{prop}\label{prop:source}
Let \(\mathcal A\) consist of the pairs with jets in a compact
set of source jets in the product topology over \(\mathcal I\).
Use one frame cap and fixed \(B,J\), with \(\|D^{-1}\|\)
uniformly bounded and a fixed component of \(B^{\mathsf t}g\)
bounded away from zero. Use the restriction of \(\rho|_{\mathcal A}\)
times the law of the draws to successes in \eqref{eq:source-overlap},
without renormalization. As \(R\to\infty\) the following conclusions
hold outside a set of measure tending to zero. The exceptional
volume fractions tend to zero in measure for this same restriction.

Take \(f(s)\) to be the centered \(M\)-box level for \(v^{[M]}\)
at \(x_s\), continued from the least index in \eqref{jet:anchor}.
It is real on the real cube and holomorphic on the polydisc
\(|s|_\infty\le\eta_0\). There
\[
 |f(0)-E|+|g_0-g|\le\ee^{-n^3},\qquad
 \sup_{|s|_\infty\le\eta_0}|g_s-g|=o(1).
\]
There are fixed \(c>0,\ \cst<\infty\) with the following properties.
Except on a set of volume \(o(1)\) of real centers in
\([-2,2]^k\), throughout the complex angular polydisc of
radius \(\exp(-\cst X^\alpha)\) about each center, for all
complex \(|s|_\infty\le\eta_0/4,\ 0\le b\le n\) and unit
\(\vartheta\in\R^{\mathfrak d}\),
\begin{equation}\label{eq:source-centered}
 \|C_b(z_s(t,w),T)\|+
 \|(\mathcal D_{s,\vartheta} C_b)(z_s(t,w),T)\|
               \le\exp\{n\exp(-c X^\alpha)\}.
\end{equation}
At \(s=0\) one may also use \(E,g\) in place of \(T,g_s\).
On a fraction \(1-o(1)\) of the real box
\([-2,2]^k\times[-\eta_0/4,\eta_0/4]^r\) in \((t,w,s)\),
simultaneously for \(I_+=[n/4,n/2)\) and \(I_-=[-n/2,-n/4)\),
\begin{equation}\label{eq:source-exterior}
 \log\|T_{I_\pm}(z_s(t,w),T)\|
        \ge |I_\pm|L(T)-n\exp(-c X^\alpha).
\end{equation}
\end{prop}

\begin{proof}
We treat the two transfer estimates separately. On the exterior intervals we need growth at a typical displaced input. For the centered product we use one solution that is small at both ends, so that the expanding factors of the two half-transfers cancel. We first control the amount of spectral mass that can arrive at a displaced input. The interpolation from real data will give the centered bound on complex neighborhoods.

Fix \(\epsilon>0\). We may discard a subset of \(\mathcal A\)
of mass below \(\epsilon\) to make the starting thresholds in
Proposition~\ref{jet:limits}, the phase estimates of
Lemma~\ref{jet:relative} for the centered boxes and the
constants and thresholds of \eqref{jet:localvolume} uniform.
For the last estimate use a cutoff equal to one on a neighborhood
of the compact range of \((E,D)\). All fixed finite sets of
coordinates of the jets are bounded on \(\mathcal A\) by
compactness. The discarded subset need not be defined by the jet.
We retain the original compact condition in estimating incoming mass.

Discard a further source if any individual test of \(\Delta_U(Z)\)
in \eqref{eq:source-overlap} is within \(\exp(-2X^{D_{\rm sep}})\)
of its threshold. For each fixed source, \(\beta,\ell\), the number of integer pairs $(q,p)$ tested is at most
$(2\ee^{20R^\beta}+1)(201(X+1)+1)^{\mathfrak d}=\exp(O(X))$. For each test, scaling $\lambda$ by $\exp(-X^{D_{\rm sep}})$ restricts $\lambda$ to an interval of length at most $2\exp(-2X^{D_{\rm sep}})/\exp(-X^{D_{\rm sep}})=2\exp(-X^{D_{\rm sep}})$, so the union over all tests has measure at most
\[
 2\exp(\cst X-X^{D_{\rm sep}})=o(1)
\]
before any conditioning, since $D_{\rm sep}>1$. Under a change of the projection \(\Pi_U\)
by \(o(X^{-1}\exp(-2X^{D_{\rm sep}}))\), every retained outcome
is unchanged since the orthogonal projector onto \(U\) is smooth
in \(\Pi_U\) on our chart.

\paragraph{An integral estimate in transverse coordinates.}
We give the details for both uses of this estimate. Take a physical
region \([-L,L]\) with \(L=8M_*\) or \(L=4n_+\).
Use standard boxes of length \(q_*=16L\) with squared-length
Fourier cutoff, starting at the integers
\(-6L\le j<-5L\). Each contains the region and its two neighbors.
Let \(f_*(s)\) be a centered reference level from \eqref{jet:anchor}
of length \(128M_*\) or \(M\), respectively, at \(x+Bs\).
Fix a sufficiently large constant \(C_s\) depending only on the
frame cap and dimension. On \(Y=[-C_s\rho_0,C_s\rho_0]^r\),
\(Q=[-7,7]^k\), use the choices
\begin{align*}
 L=8M_*:\quad &\rho_0=\exp(-R^{D_{\rm sep}+2}),
                \qquad u_0=R^{D_{\rm sep}+4},\\
 L=4n_+:\quad &\rho_0\in\{\eta_0,\eta_1\},
                \qquad u_0=n_-^{t_{\rm flat}} .
\end{align*}
In both cases $\log q_*+|\log\rho_0|=o(u_0)$, since the ratio is bounded in the first case by $\cst(R^\beta+R^{D_{\rm sep}+2})R^{-D_{\rm sep}-4}$ and in the second by $\cst(n^a+X^{D_{\rm sep}+1})n_-^{-t_{\rm flat}}$.
Define \(K(s,u)\) as the minimum over these starts of the number
of levels \(\Lambda_i\) at phase \(x+Bs+\mathcal H_U u+j\omega\)
within \(\exp(-u_0/32)\) of \(f_*(s)\). Then
\[
                \int_Y\int_Q K(s,u)\dd u\dd s
                         \le \exp(3X^\zeta)|Y| .
\]
Indeed two preimages of the map
\((s,u,j)\mapsto x+Bs+\mathcal H_U u+j\omega\) modulo the torus
give a column of height at most \(L\) with bounded image
and $\Delta_U\le\cst\rho_0$. Here $\log L\le10R^\beta\log2+O(1)$ for large $R$, and
$|\log\rho_0|-X^{D_{\rm sep}}\to\infty$ for each width, so \eqref{eq:source-overlap} applies. Relative to one fixed preimage the
columns determine all others by invertibility of
\([B,\mathcal H_U]\), with Jacobian bounded away from zero.
The total multiplicity is at most \(\exp(2X^\zeta)\).

For each \(u\), the functions \(\Lambda_i-f_*\) are differences
of levels of trigonometric pencils of polynomial complexity in
\(q_*\) in the \(r\) coordinate variables \(s\). The shift
\(\mathcal H_U u\) affects only the coefficients. Apply the
\(r\)-variable version of Lemma~\ref{jet:relative} with
parameter \(\rho_0^r q_*^{-C'}\), including every start.
Taking \(C'\) sufficiently large, outside volume
\(q_*^{-5}|Y|\) all counted levels agree with the reference
in the derivatives used by \(J,D\) up to
\(\exp(-u_0/32)(q_*/\rho_0)^{\cst}=o(\rho_0)\) by Cauchy's
inequalities. These derivatives are precisely in the coordinates of
\(B\). By \eqref{jet:many} the reference at zero agrees in
\(J,D\) with the source up to \(o(\rho_0)\), increasing \(A\)
if necessary. One further derivative is bounded by a fixed power
of \(q_*\) on a polynomial disc. Since \(\rho_0\) is smaller than
every inverse power of \(q_*\), throughout \(Y\) its derivative
matrix differs from \(D\) by \(o(1)\), hence its \(J\) stays
within \(O(\rho_0)\) of \(J(x,E)\). The counted levels off the
exception have cutoff one and their \(J\) lies in the same
enlarged ball. We may use the measurable exceptions defined by
the derivative inequalities. Bound the minimum by the average
over starts. The exceptional part contributes at most $q_*^{-4}|Y||Q|$. Changing variables in the rest, \eqref{jet:localvolume} gives
\[
 \frac{\cst\ee^{2X^\zeta}}L
 \sum_i\int\chi(\Lambda_i,D_i)\1_{\{|J_i-J(x,E)|\le\cst\rho_0\}}
 \le\cst'\ee^{2X^\zeta}\frac{q_*}L\,\rho_0^r .
\]
Since $q_*/L=16$ and $|Y|=(2C_s\rho_0)^r$, this proves the bound.

For these parameters use independent uniform endpoint additions
in \([-1,1]\) on each of any disjoint blocks inside the region.
At log depth \(u'\ge u_0\) the sum of the averaged terms
\[
 \frac{\exp(-2u')}{(f_*(s)-\lambda')^2+\exp(-2u')}
\]
over their Robin levels \(\lambda'\) is bounded by
\(K(s,u)+O(L\exp(-cu_0))\). Indeed levels farther than
\(\exp(-3u'/4)\) cost \(O(L\exp(-u'/2))\). For the others
the mean sum of squared residuals after zero extension into
any common box is
\(O(L(\exp(-3u'/4)+\exp(-c q_*^2)))\).
Indeed by Hellmann--Feynman and rank-one interlacing the integral of each end's total squared weight in the window is at most $\exp(-3u'/4)$. For the projection of a common box onto the window of radius $\exp(-u_0/32)$, the total complementary squared norm in mean is therefore at most
\[
 \cst L\ee^{u_0/16}\big(\ee^{-3u'/4}+\ee^{-c q_*^2}\big)
 \le\cst' L\ee^{-c'u_0},
\]
since $u_0=o(q_*^2)$. Orthogonality bounds the projected mass by the rank. Taking the minimum gives the assertion. This controls the negative
derivative of the sum of the averaged log absolute determinants
at \(f_*(s)+\ci\exp(-u')\).

\paragraph{A trace bound at the terminal length.}
For a finite set of sites \(G\) and an energy interval \(I\) write
\[
 \mathcal T_y(G,I)=\sum_{j\in G}\mu_y^j(I).
\]
Use the same \(u_0=R^{D_{\rm sep}+4}\) as for \(L=8M_*\).
Take \(H_0=\lceil R^{L_1}\rceil\) with \(L_1\) large enough that
\(L_1\min(1,\xi)/2>D_{\rm sep}+7\). We claim
\[
 \mathcal T_x([-M_*,M_*],I)\le 2D_*,\qquad
 D_*=\exp(10R^{\beta\zeta})
 \quad(E\in I,\quad |I|\le 2^{-100H_0}).
\]
The bound \(D_*\) does not depend on \(\ell\).

First consider \(K_1\) orthonormal vectors supported in
\([-4M_*,4M_*]\) with full residuals at \(E\) of norm at most
\(\ee^{-H_0}\). In the centered box of length \(P_*=128 M_*\)
with \(v^{[P_*]}\) let \(\Pi\) project onto levels within
\(\exp(-H_0/2)\) of \(E\). With $P$ the coordinate projection onto the indicated support, each trial $w$ satisfies
\[
 \|(1-\Pi)w\|\le\ee^{H_0/2}(\ee^{-H_0}+\cst\ee^{-cP_*^2})=o(1).
\]
Thus $\tr(P\Pi P)\ge\sum_w\|\Pi w\|^2\ge(1-o(1))K_1$ by Bessel's inequality. For real \(s\in Y\), on a complex angular
polydisc of radius \(P_*^{-\cst}\) each of these levels at
\(x+Bs+\mathcal H_U u\) lies within \(\exp(-H_0/3)\) of
\(f_*(s)\). Indeed every limiting tensor with a slot in \(U\)
vanishes by symmetry of the derivatives and the definition of
\(U\). Thus the Taylor expansion of the reference level at \(x\)
has all angular terms exponentially small in a fixed power of
\(P_*\) after a polynomial shrink. This follows by
\eqref{jet:many} through degree \(\lfloor P_*^{s_{\rm jet}/2}\rfloor\)
where \(s_{\rm jet}\) is the exponent in \eqref{jet:anchor}.
The cost of expanding each tensor of order \(j\) in the frame
is at most \(\cst^j\). The remaining tail follows by Cauchy's
inequalities. Now apply \eqref{jet:relbound} to differences
from the reference level.
 
Take \(l\asymp R^{L_1/2}\) dyadic. Each length-\(l\) block in
the support has trace at most \(2+o(1)\). By forward iteration
each restricted eigenvector
differs by \(O(\sqrt l\exp(\cst l-H_0/2))\) in norm from a
solution of the true recurrence at \(E\). The total squared error is at most
$\cst P_* l\exp(2\cst l-H_0)=o(1)$ since
$\log P_*=O(R^\beta)$, $l\asymp R^{L_1/2}$ and $H_0\ge R^{L_1}$. The solution space has
dimension at most two and its contribution is bounded by Bessel's
inequality. Shorter last blocks satisfy the same bound.
Sites with diagonal below \(P_*^{-3}\) cost \(o(1)\) in total
trace. From the remaining blocks take a largest residue class
modulo four of their block indices. We obtain at least \(cK_1\)
disjoint length-\(l\) intervals recentered at sites with an
individual near-level projection diagonal at least \(P_*^{-4}\).
The intervals are well inside the \(P_*\)-box.

For each recentered interval the projection column stays bounded
on the angular polydisc and its central entry has modulus at least
\(P_*^{-4}/2\) by \eqref{jet:relbound}. Indeed for a complex symmetric rank-one projection $vv^t$ with $v^tv=1$,
\[
 \|vv^t\|=\|v\|_2\|\bar v\|_2
 =\sum_j|(vv^t)_{jj}|\le\tfrac{11}{10}\sum_j\Pi^{\rm real}_{jj}
 =\tfrac{11}{10},
\]
by \eqref{jet:relbound}, where $\Pi^{\rm real}$ is the corresponding rank-one orthogonal projection at the original real phase. Normalize the adjacent central
pair of the chosen column to a unit vector \(v_0\). The
half-transfers \(B_\pm\) to the two ends at \(f_*(s)\) for
the original sampling satisfy
\[
 \|B_\pm v_0\|=O(P_*^4)
\]
with approximation error \(O(P_*^4\exp(\cst l-H_0/3))=o(1)\). We use the following inequality for determinant-one matrices,
\begin{equation}\label{eq:half-join}
 \|B_+B_-^{-1}\|
 \le\|B_+v_0\|\|B_-\|+\|B_+\|\|B_-v_0\|.
\end{equation}
Indeed, complete $v_0$ to an orthonormal basis $(v_0,v_1)$. The two rows of $[B_-v_0,B_-v_1]^{-1}$ have norms $\|B_-v_1\|$ and $\|B_-v_0\|$ by the two-by-two cofactor formula. Expanding the product with $[B_+v_0,B_+v_1]$ as a sum of two rank-one matrices proves \eqref{eq:half-join}. The uniform complex
transfer bound and \(\log P_*=o(l)\) therefore give a fixed
positive deficit in the normalized log norm relative to
\(L(f_*(s))\).
Three circles on complex lines from that radius to \(R^{-6}\)
with outer radius \(R^{-3}\) retain a normalized loss at least
\(c\log R/R^\beta\). Indeed for inner radius $P_*^{-C}$ the weight and outer error satisfy
\[
 \frac{3\log R}{C\log P_*-3\log R}\ge c\frac{\log R}{R^\beta},
 \qquad R^{-3}+l^{-\xi}=O(R^{-3}+R^{-L_1\xi/2})=o(R^{-\beta})
\]
by the complex upper bound in the proof of Lemma~\ref{lem:deviations}.

For the Robin averages at \(f_*(s)\) begin at log depth
\(u_0\) and end at \(\cst l\) with a sufficiently large constant.
The initial averaged log determinant is at least
\(lL(f_*(s))-O((1+u_0)l^{1-\xi})\)
by Lemma~\ref{lem:discrepancy}, endpoint interlacing and
the Thouless formula. At the final depth it is at most the
log transfer norm plus \(O(1)\) since the Robin determinant is
a matrix coefficient with bounded end vectors and removing
the imaginary part costs \(O(1)\) in absolute value before
taking the logarithm. At every angular point of the real cube
of radius \(R^{-6}\) the drop is at least \(c l\log R/R^\beta\)
for each recentered block because $(1+u_0)l^{-\xi}=O(R^{D_{\rm sep}+4-L_1\xi/2})=o(R^{-3})$.
The blocks are disjoint inside \([-8M_*,8M_*]\).
Integrating the drops and the upper bound on their sum over the angular cube and $Y$ gives
\[
 c K_1 l\,\frac{\log R}{R^\beta}(2R^{-6})^k |Y|
 \le \cst l |Y|\big(\ee^{3X^\zeta}+L\ee^{-cu_0}\big).
\]
Consequently, for $K_1>0$,
$\log K_1\le 3\cdot 2^\zeta R^{\beta\zeta}+(6k+\beta)\log R+O(1)
\le10R^{\beta\zeta}$, proving $K_1\le D_*$.

To pass to the true trace, choose two cut bonds outside
\([-M_*,M_*]\) in \([-4M_*,4M_*]\), one on each side, by
Lemma~\ref{lem:cuts} at \(E\). Use a witnessing length
\(l'\asymp H_0^{1+\epsilon'}\) with \(\epsilon'>0\) small enough
that \((l')^{1-2\xi_{\rm cut}}=o(H_0)\), where \(\xi_{\rm cut}\)
is the exponent in that lemma. The search strips fit since any
fixed power of \(R\) is \(o(M_*)\). Every unit vector in the
spectral subspace of \(I\) has residual at most \(2^{-100H_0}\).
At each site across the two bonds its modulus is bounded by
\[
 \ee^{-c l'}+\exp(\cst(l')^{1-2\xi_{\rm cut}})2^{-100H_0}.
\]
Restriction between the cuts with zero extension therefore has
full residual of norm at most \(\ee^{-10H_0}\) on that unit ball.
The map \(u\mapsto(H_x-E)u\) on vectors supported in
\([-4M_*,4M_*]\) has at most \(D_*\) right singular directions
of singular value at most \(\ee^{-H_0}\) by the orthonormal
vector bound. Write $P_c$ for restriction between the cuts with zero extension, $Q_0$ for projection onto these singular directions and $\Pi_I=\1_I(H_x)$. Then
\[
 \ee^{-H_0}\|(1-Q_0)P_c\Pi_I\|
 \le\|(H_x-E)P_c\Pi_I\|\le\ee^{-10H_0}.
\]
Hence, using orthogonality and the ranks of the two components,
\[
 \begin{aligned}
 \mathcal T_x([-M_*,M_*],I)
 &\le\|P_c\Pi_I\|_{\rm HS}^2\\
 &=\|Q_0P_c\Pi_I\|_{\rm HS}^2+\|(1-Q_0)P_c\Pi_I\|_{\rm HS}^2\\
 &\le D_*+(8M_*+1)\ee^{-18H_0}\le2D_*,
 \end{aligned}
\]
as $\log M_*=o(H_0)$.

\paragraph{A logarithmic decrement for spatial cells.}
We prove that up to a further loss \(o(1)\) in the experiment,
\[
 \mathcal T_x\big([-2n_+,2n_+],
 [E-\ee^{-v_-/8},E+\ee^{-v_-/8}]\big)
       \le 1+\e_R,\qquad \e_R=R^{-\beta(1-\alpha)/3}.
\]
For this calculation fix \(R,\beta\) and use all allowed
\(\ell\) before restricting to the selected sources.
Let \(S_*=[0,M_*)\). Draw \(y\) from Haar measure, \(j\)
uniformly in \(S_*\) independently, then \(E\) from \(\mu_y^j\).
The pair \((x,E)=(y+j\omega,E)\) has law \(\rho\) independently
of \(j\). Use half-open energy cells of length \(2^{-h}\) at
depth \(h\) with a common grid origin \(b_0\in[0,1]\) at every
depth. Denote the cell containing \(E\) by \(D_h(E)\). Fix
\(b_0\) temporarily. Let \(G\) be the event
\[
 \mathcal T_y(S_*,D_{100H_0}(E))\le 2D_*.
\]
It is determined by \(y\) and this energy cell and holds for
all \(j,b_0\) at a pair \((x,E)\) satisfying the terminal bound,
since \(S_*-j\subset[-M_*,M_*]\).

For each \(\ell\) partition \(S_*\) into cells of length
\(l_0=32n_+\), which divides \(M_*\) for large \(R\). Let
\[
 r_\ell=\lfloor v_-/100\rfloor,\qquad
 s_\ell=\lceil\cst_2 l_0\rceil
\]
with \(\cst_2\) a sufficiently large fixed constant. We have
\(100H_0<r_\ell<s_\ell\) for every allowed \(\ell\).
For any spatial cell \(S\) of this partition and any fine energy
cell \(D\) at depth \(s_\ell\), uniformly in \(y\),
\[
                 \mathcal T_y(S,D)\le1+\ee^{-c l_0}.
\]
To see this, take two real unit vectors \(u,v_1\) in the range
of the spectral projection of \(D\). At a fixed bounded energy
in \(D\) their residuals have norm at most \(2^{-s_\ell}\).
We need only consider cells meeting the bounded spectrum. Writing $f=(H_y-E')u$, $f_1=(H_y-E')v_1$ at that energy $E'$ and $W_j=u(j+1)v_1(j)-v_1(j+1)u(j)$, we have
\[
 W_j-W_{j-1}=f(j)v_1(j)-f_1(j)u(j),\qquad
 |W_j|\le\sum_{i\le j}(|f(i)v_1(i)|+|f_1(i)u(i)|)\le2\cdot2^{-s_\ell},
\]
since $W_j\to0$ at minus infinity.
For fixed \(i\in S\) the minor
\(u(i)v_1(j')-v_1(i)u(j')\) solves the same recurrence in \(j'\)
with forcing at most \(2\cdot 2^{-s_\ell}\). Starting at \(i\)
with value zero and the adjacent Wronskian yields a bound
\(\exp(\cst l_0)2^{-s_\ell}\) throughout \(S\).
Apply this to the first two real right singular vectors of the
restriction to \(S\). For singular values $\sigma_1\ge\sigma_2$ the restrictions are orthogonal, so
\[
 \sigma_2^2\le\sigma_1\sigma_2
 =\left(\sum_{i<j',\ i,j'\in S}|u(i)v_1(j')-v_1(i)u(j')|^2\right)^{1/2}
 \le l_0\ee^{\cst l_0}2^{-s_\ell}.
\]
The trace, equal to the sum of squared singular values, is at most
$1+l_0^2\ee^{(\cst-\cst_2\log2)l_0}\le1+\ee^{-c l_0}$ for large $\cst_2$, also when the rank is below two.

Conditional on \(y\) and the coarse cell \(D_{r_\ell}(E)\), let
\(a_i\) be the masses of that cell on the spatial cells \(S_i\),
with \(A_0=\sum_i a_i>0\). The probability that the cell
containing the observation site has \(a_i>1+\e_R\) equals
\[
          p_0=A_0^{-1}\sum_{a_i>1+\e_R} a_i.
\]
Call this failure event \(B_\ell\). On every fine subcell the
terminal spatial mass is at most
\[
 A_0-\sum_{a_i>1+\e_R}(a_i-1-\ee^{-c l_0})
                    \le (1-\e_R p_0/4) A_0.
\]
Indeed for each such $a_i$, $1-(1+\ee^{-cl_0})/a_i\ge(\e_R-\ee^{-cl_0})/(1+\e_R)\ge\e_R/4$.
If $p_0>0$, then $A_0>1+\e_R$ and
$(1-\e_R p_0/4)A_0\ge(1-\e_R/4)(1+\e_R)>1$.
Hence the decrease of
\[
 h\longmapsto \log\max\{1,\mathcal T_y(S_*,D_h(E))\}
\]
between these depths is at least $-\log(1-\e_R p_0/4)\ge\e_R p_0/4$, including $p_0=0$ by monotonicity. As $G$ is determined by the conditioning data,
$\mathbb E[\1_G p_0]=\mathbb E[\1_G\1_{B_\ell}]$.
The intervals \([r_\ell,s_\ell]\) have multiplicity
\(O(1+R^{\alpha\beta})\). Indeed their logarithmic endpoints
are \(\ell\log 2+O(1+R^{\alpha\beta})\), including rounding.
By summing the elementary decreases in \(h\) on each path,
\[
 \mathbb E\left[\1_G\sum_\ell\1_{B_\ell}\right]
   \le \frac{\cst(1+R^{\alpha\beta})}{\e_R}\log(2D_*).
\]

Now average \(b_0\) uniformly in \([0,1]\). If \(j\) is in the
middle half of its cell, the cell translated by \(-j\) contains
\([-2n_+,2n_+]\). The coarse energy cell contains the whole
interval of radius \(\ee^{-v_-/8}\) about \(E\) except for
a fraction at most
$2^{r_\ell+1}\ee^{-v_-/8}\le 2\exp(-v_-(1/8-(\log2)/100))=o(1)$
of grid origins, by the two boundary layers per period.
Since $\tfrac12(1-o(1))>1/3$, failure of the claimed trace bound at a pair with the terminal
bound forces \(B_\ell\cap G\) for at least one third of the
choices of \(j,b_0\). The terminal condition here may be taken
as the trace bound for all bins of the specified size containing
\(E\), or the sufficient singular value bound just proved.
The latter is measurable. Dividing the resulting failure count
by the number \(\asymp R^\beta\) of choices of \(\ell\) costs
at most
\[
 \cst\frac{(1+R^{\alpha\beta})\log(2D_*)}{R^\beta\e_R}
 \le \cst' R^{\beta\zeta-2\beta(1-\alpha)/3}=o(1).
\]
We may now impose the arithmetic test, since the terminal bound
holds at every retained source passing that test.

\paragraph{Two trials at one energy.}
Take \(f(s)=\lambda_M(x+Bs)\) with the index specified in the
statement. Fix \(A\) large enough that \(M^{s_{\rm jet}/4}\gg n^3\).
By \eqref{jet:many}, the projection identity
\(g=\Pi_U^{\mathsf t}B^{\mathsf t}g\) and Cauchy's inequalities
on the polynomial polydisc of Lemma~\ref{jet:relative}, the claimed
comparison at zero holds. The branch is uniformly bounded and
holomorphic on a complex polydisc of radius \(n^{-B_1}\) for fixed
\(B_1\). Its gradient is bounded on
\(|s|_\infty\le C_s\eta_1\), since
\[
 |g_s-g|\le |g_0-g|+\cst |s|\sup\|\partial^2 f\|
 \le\ee^{-n^3}+\cst\eta_1 n^{2B_1}=o(1),
\]
so the indicated component remains bounded away from zero. In particular
\(T=f(s)\) is in the compact enlargement at all real parameters
in this cube.

At either \(m=n_-,n_+\), with \(I_m=[-m/2,m/2)\), we have for
every such real \(s\) and some fixed \(B_2\)
\[
 \sup_{|u|_\infty\le n^{-B_2}}
 m^{-1}\log\|T_{I_m}(x_s+\mathcal H_U u,f(s))\|
       \le L(f(s))-L_0/4,\qquad u\in\C^k.
\]
Here \(L_0>0\) bounds the exponent below on the compact
enlargement. Indeed the Taylor argument for the terminal
estimate applies at \(M\), giving
\[
 |\lambda_M(x+Bs+\mathcal H_U u)-f(s)|
                             \le\exp(-cM^{s_{\rm jet}/2})
\]
on the indicated set by increasing \(B_2\). The central projection
column has norm \(O(M^3)\) after normalization at the central
pair by \eqref{jet:anchor} and \eqref{jet:relbound}. The propagated energy and potential errors are negligible since
\[
 M^3\ee^{\cst n_+}
 \big(\ee^{-cM^{s_{\rm jet}/2}}+\ee^{-cM^2}\big)=o(1),
 \qquad \log M/n_-=O(X\ee^{-X+X^\alpha})=o(1),
\]
using $n_+\le n^2$ and $M^{s_{\rm jet}/4}\gg n^3$.
The determinant-one
joining inequality just proved and the complex transfer upper
bound give the desired deficit with one reference for both lengths.

For either width \(\rho_0=\eta_0,\eta_1\), discard the parameters
\(s\in Y\) where \(\int_Q K(s,u)\dd u>\exp(4X^\zeta)\).
This costs a fraction \(\le\exp(-X^\zeta)\). For each remaining
\(s\), except on a set of angular volume \(O(X^{-2})\) in
\([-6,6]^k\), there exist full-line unit vectors \(u_\pm\)
supported respectively in \(I_{n_\pm}\) with
\[
        \|(H_{x_s+\mathcal H_U u}-T)u_\pm\|\le\exp(-v_\pm).
\]
We detail the length loss in obtaining this depth.
Let \(Y_1=X^\zeta\). Begin with either \(m=n_\pm\) and
\(b_1=B_2 X\). At a step with input angular radius
\(\exp(-b_1)\) and parent length \(l\), choose
\[
  r_1=\max(b_1,Y_1)^{-4},\qquad
  l_{\min}\asymp l r_1^{k+5}\exp(-6X^\zeta)
   \quad\text{dyadic}.
\]
Use \(8\log Y_1\le b_1\le B_2X\) and keep
\(l_{\min}\ge m^{3/4}\). If no subinterval of dyadic length
at least \(l_{\min}\), with arbitrary starting site, carries the same sufficiently small
fixed deficit on the concentric polydisc of radius \(r_1\),
the angular enlargement argument in Lemma~\ref{lem:line-propagate}
yields
\begin{align*}
 c\frac{\log(1/r_1)}{b_1}
 &\le \cst\bigg[
   m^{-c'}+\frac{\exp(4X^\zeta)l_{\min}}{l r_1^k}
     +r_1^6\log(l/l_{\min})+\sqrt{r_1}\bigg] \\
 &\le \cst'\big[m^{-c'}+r_1^5+
    r_1^6(X^\zeta+\log(1/r_1))+\sqrt{r_1}\big] .
\end{align*}
Indeed the left side is the normalized loss on the real
cube by \eqref{flat:three} at radii \(\exp(-b_1),r_1,\sqrt{r_1}\).
For the lower estimate on its mean log norm use the dyadic
join expansion \eqref{flat:averaged}. For either partition into adjacent pairs of
length-\(l_{\min}\) blocks the averaged log determinants are
integrated from \(u_0=n_-^{t_{\rm flat}}\) to
\(2\cst l_{\min}\). Their normalized starting errors are
\(O((1+u_0)l_{\min}^{-\xi})=O(m^{-c'})\). The integral of
the summed negative derivatives costs at most
\(\cst\exp(4X^\zeta)l_{\min}\) before division by \(lr_1^k\)
by the choice of \(s\). The remaining join error in \eqref{flat:join}
comes from the exceptional fraction of \eqref{flat:bad} of size \(O(r_1^6)\) at each tree depth.
Here the real cubes stay inside $Q$. With $Z_1=\max(b_1,Y_1)$,
\[
 \frac{b_1}{\log(1/r_1)}
 \left[m^{-c'}+r_1^5+r_1^6(Y_1+\log(1/r_1))+\sqrt{r_1}\right]
 \le\cst\frac{Xm^{-c'}+Z_1^{-19}+Z_1^{-22}+Z_1^{-1}}{\log Z_1}
 =o(1),
\]
a contradiction.

Replace \(b_1\) by \(4\log\max(b_1,Y_1)\) until it is at most
\(8\log Y_1\). Restrict to radius \(Y_1^{-8}\) and apply the step
once more to obtain radius \(Y_1^{-4}\). Advancing the center by
at most \(Y_1^{-4}/2\) retains radius \(Y_1^{-8}\), allowing
another application. Following a straight segment takes
\(O(\log X+Y_1^4)\) steps, each costing \(O(Y_1+\log X)\)
in log length. Thus the total loss is $O(Y_1^5)=o(X^{\alpha/2})$ since $5\zeta<\alpha/2$. In particular
$\log(l_{\min}/m^{3/4})\ge\tfrac14\log m-O(Y_1^5)\to\infty$,
justifying the length restriction inductively. Cover
\([-6,6]^k\) by \(O(Y_1^{4k})\) cubes of radius \(Y_1^{-4}\).
Each has a fixed block \(J'\) of length at least
\(m\exp(-\cst Y_1^5)\) carrying the deficit on that cube.

Let \(v_m=v_\pm\) according to \(m=n_\pm\).
The Robin drop on \(J'\) from depth \(u_0\) to
\(\cst|J'|\) is at least \(c|J'|\) at each point.
The angular integral through depth \(8v_m=o(|J'|)\)
is at most \(\cst\exp(4X^\zeta)v_m\).
Markov's inequality and summation over the cover leave
exceptional volume at most
\[
 \cst Y_1^{4k}\exp(4X^\zeta-X^{\alpha/2}+\cst Y_1^5)=o(X^{-2}).
\]
Elsewhere the remaining drop is at least \(c|J'|/2\).
Levels farther than \(\exp(-4v_m)\) from \(T\) contribute
\(O(|J'|\exp(-8v_m))\) by integrating the negative derivatives.
Each remaining level contributes at most \(\cst|J'|\), so
the mean count in this window is bounded below by a positive
constant. The mean sum of squared full residuals is
\(O(|J'|\exp(-4v_m))\) by endpoint averaging. If every such trial had residual greater than $\ee^{-v_m}$, the mean sum would be at least $c'\ee^{-2v_m}$, whereas $|J'|\ee^{-4v_m}/\ee^{-2v_m}\le m\ee^{-2v_m}\to0$.

\paragraph{Exterior counts.}
At the same good \(s\) consider the four intervals
\[
 [2n_-,2n],\qquad [-2n,-2n_-],\qquad I_+,\qquad I_- .
\]
For each take independent uniform Robin endpoint additions on
\([-1,1]\). At depth \(u_0=n_-^{t_{\rm flat}}\) the count
within \(\exp(-u_0)\) of \(T\) is bounded by twice the
sum of the Lorentzian terms in the derivative estimate.
The angular integral of the mean count is thus at most
\(\cst\exp(4X^\zeta)\). If the probability of exceeding $\exp(5X^\zeta)$ at an angle is $>1/4$, the mean count there is at least $\exp(5X^\zeta)/4$. The total volume of such angles for the four intervals is therefore at most $16\cst\exp(-X^\zeta)=O(X^{-4})$.

\paragraph{Displacements that are translations on each bin.}
Use the entries of \(\Pi_U\) outside the fixed identity columns
as coordinates for the frame cap. Partition them by an ambient
cubic grid of side \(\eta_0/D_5\) with a common uniform origin
modulo that side. Take \(D_5\) sufficiently large in terms of the
chosen chart. Discard sources within $\eta_0 n^{-2}$ of a grid face at expected cost at most
$2rk\,\eta_0 n^{-2}/(\eta_0/D_5)=O(n^{-2})$. Let \(\Pi_i\) correspond
to the center of bin \(i\), with \(U_i=\ker\Pi_i\) still in the
frame neighborhood. Independently draw \(u'\) uniformly on
\([-4,4]^k\) and \(s'\) uniformly on \([-1,1]^r\).
These draws and the grid are shared. For a source in bin \(i\) use
\[
 z_i=\mathcal H_{U_i}u'+\eta_0 Bs',\qquad
 s=\Pi_U z_i,\qquad \mathcal H_U u=z_i-Bs .
\]
Then \(x+z_i=z_s(t,w)\). The law of \((u,s)\) has constant
density comparable with \(\eta_0^{-r}\) on a parallelepiped
contained in \([-5,5]^k\times[-2\eta_0,2\eta_0]^r\) and containing
\[
                    [-3,3]^k\times[-\eta_0/2,\eta_0/2]^r .
\]
Indeed the coordinate change between \([\mathcal H_U,B]\)
and \([\mathcal H_{U_i},B]\), in either direction, differs
from the identity by \(O(\eta_0/D_5)\). In particular the absolute Jacobian for $(u',s')\mapsto(u,s)$ is
$\eta_0^r |\det[\mathcal H_{U_i},B]|/|\det[\mathcal H_U,B]|\asymp\eta_0^r$.
The two trial and exterior count requirements thus fail with probability \(O(X^{-2})\).

Also require that for at least half the real cube
\(|b'|_\infty\le\eta_1\) the smaller trial exists at phase
\(x+z_i+b'\) and energy \(f(s+\Pi_U b')\).
For independent uniform \(b'\) on this cube the law of
\(z_i+b'\) has density \(O(\eta_1^{-r})\). Indeed the intersection
of a translate of the cube with the displacement parallelepiped
has volume $O(\eta_1^k\eta_0^r)$, so convolution bounds the density by
$\cst\eta_0^{-r}\eta_1^{-\mathfrak d}\eta_1^k\eta_0^r=\cst\eta_1^{-r}$. The support has angular
coordinates in \([-6,6]^k\) and transverse coordinates of
norm at most \(C_s\eta_1\) by the choice of \(C_s\).
Thus the trial estimates at width \(\eta_1\) and Markov's
inequality cost another \(O(X^{-2})\) in the probability of
displacement. Existence of a supported trial can be tested
measurably by the least singular value of its finite residual map.

\paragraph{Exceptional phases at the images.}
At every \(y=x+z_i+j\omega\), \(j\in I_{n_+}\), require the
estimates of Lemma~\ref{jet:relative} for the centered \(M\)-box
and all its level differences on a common polydisc of radius
\(n^{-B_y}\). Their failure costs \(O(n^{-1})\) in the integral
over source pairs for sufficiently large fixed \(B_y\). The number
of bins prevents a direct sum of inverse power bounds over bins.

To prove this let \(L_M=\partial_xJ(\lambda_M)\) be the ambient
derivative matrix of the chosen coordinates of the source branch.
For \(\Pi_M=(L_MB)^{-1}L_M\), the jet estimate yields
\[
        \|\Pi_M(x)-\Pi_U\|+\|\nabla\Pi_M(x)\|\le\ee^{-n^2}.
\]
Indeed the first estimate follows from uniform invertibility,
while each phase derivative satisfies
\[
       \partial\Pi_M=(L_MB)^{-1}(\partial L_M)(1-B\Pi_M).
\]
The limiting matrix of \(\partial L_M\) vanishes on the range
of \(1-B\Pi_U\) since every tensor with a slot in \(U\)
vanishes. The fixed derivatives involved are bounded on the compact
set of jets. Partition phase space into \(O(n^{\mathfrak d B_3})\)
cubes of side at most \(n^{-B_3}\). For each cube and each
ordered level index realized by a retained source there,
the phase estimates at one meeting point and Cauchy's
inequalities bound the required derivatives of that level,
including two further orders, by fixed powers of \(n\)
on the cube. Thus \(B_3\) can be fixed so that \(L_MB\)
remains uniformly invertible and
\(\|\nabla\Pi_M\|\le c_1\) throughout that cube for an
arbitrarily small fixed \(c_1>0\). The ordered index agrees
with the continued branch by real simplicity.

Fix the grid and displacement parameters, the cube, the index
and \(j\). For two sources in this class with the same image phase,
using lifts in the cube and the smooth frame bound yields
\[
 |x_1-x_2|\le \cst(|\Pi^{(1)}-\Pi^{(2)}|+\eta_0)
             \le\cst(c_1|x_1-x_2|+\eta_0),
\]
where \(\Pi^{(1)},\Pi^{(2)}\) are their projection matrices.
The first inequality follows also by using distance on the torus,
which agrees with lift distance in the small cube. Hence
\(|x_1-x_2|=O(\eta_0)\) and only a bounded number of grid bins
can occur at the given image phase. On each bin the map is a
translation. Using the Haar phase marginal before restriction,
the preimage mass of a phase set of measure \(\delta_1\) is
at most \(\cst n^{\mathfrak d B_3} M\delta_1\) after summing over cubes
and indices. Equivalently one may integrate the conditional
source energy mass, bounded by one for each possible bin at each
image. Summing over $j$ costs at most
$\cst n_+ n^{\mathfrak d B_3}M\delta_1=O(n^{-1})$ for
$\delta_1=n^{-\mathfrak d B_3-A-3}$ since $n_+\le n^2$. This is available in Lemma~\ref{jet:relative} upon increasing $B_y$.
This proves the assertion without requiring a uniform bound on
the exceptional displacements for an individual source.

\paragraph{A kernel on spectral pairs.}
Let \(w_0=\exp(-v_-/2)\). For a source and parameters passing
all tests so far, take, for each \(j\in I_{n_+}\), the measure
\[
 \1_{\{|T'-T|\le w_0\}}\,\mu_{x+z_i}^{j}(\dd T')
 \quad\text{at the target } (y,T')=(x+z_i+j\omega,T').
\]
We add these measures over \(j\). At the target require a centered
\(M\)-box level \(\lambda_y\) whose energy and derivatives through
order \(\lfloor\log n\rfloor\) at \(y\) agree with the target
jet within \(\ee^{-n^2}\). Retain only these target marks.
The total removed mass, integrated in the sources, is \(o(1)\).
Indeed \(T'\) belongs to the compact enlargement. At a fixed
bin and \(j\), translation, the bound of one on the conditional
source mass and \(\mu_{x+z_i}^j=\mu_y^0\) allow us to charge the
failure of existence to the true target law \(\rho\).
Lemma~\ref{jet:quantitative} bounds this failure by
\(\exp(-M^{s_{\rm jet}/4})\). Thus the loss after summing over bins and sites is at most
\[
 n_+\exp(\cst n^a-M^{s_{\rm jet}/4})
 \le\exp(2X+\cst n^a-M^{s_{\rm jet}/4})=o(1).
\]
No conditioning of
the coupling on the chosen sources is needed.

We next prove for each retained incidence the complex estimate
\[
 \sup_{|b|_\infty\le10\eta_1}
 |\lambda_y(y+b)-f(s+\Pi_U b)|\le\exp(-v_-/3).
\]
The centered target box contains \(I_{n_-}-j\) and its neighbors.
For at least half the real \(b\)-cube of radius \(\eta_1\)
the smaller trial translated by \(-j\) puts a level of that
box within \(2\exp(-v_-)\) of \(f(s+\Pi_U b)\), including
the Fourier error. Some single ordered index works on a subset
of relative volume at least \(1/(2M)\). The difference for
this index is bounded and holomorphic on a polydisc of radius
\(n^{-B_4}\) for fixed \(B_4\), by the
phase estimates just imposed and the bounds on \(f\).

We record the elementary interpolation used here. A polynomial
of degree at most \(k_0\) in each of \(d_1\) variables bounded
by \(B_5\) on a subset of relative volume \(p_1>0\) of a real
cube is bounded on the concentric complex polydisc of ten times
the radius by
\[
                 B_5(\cst_{d_1}/p_1)^{d_1 k_0}.
\]
In one variable rescale to \([-1,1]\) and choose \(k_0+1\)
points separated by \(p_1/(2(k_0+1))\), possible by removing
intervals of that radius successively. In increasing order the
Lagrange denominators are bounded below by
\((p_1/(2(k_0+1)))^{k_0}i!(k_0-i)!\) for \(0\le i\le k_0\).
The interpolation numerators on $|z|\le10$ are at most $11^{k_0}$. For $k_0\ge1$ summation therefore costs at most
\[
 \left(\frac{22(k_0+1)}{p_1}\right)^{k_0}
 \sum_{i=0}^{k_0}\frac1{i!(k_0-i)!}
 =\left(\frac{22(k_0+1)}{p_1}\right)^{k_0}
 \frac{2^{k_0}}{k_0!}\le(\cst/p_1)^{k_0}.
\]
The constant case is immediate. In higher dimensions the base fraction $b_*$ of fibers of relative length at least $p_1/2$ satisfies $p_1\le b_*+(1-b_*)p_1/2$, hence $b_*\ge p_1/2$.
Apply the first bound on each such fiber
and use induction on the base with the first complex coordinate
fixed.

Take the Taylor polynomial of the difference of total degree
\(k_0=\lfloor c_2 v_-/\log n\rfloor\). With \(c_2>0\)
sufficiently small the interpolation factor is at most
\((\cst M)^{\mathfrak d k_0}\le\exp(v_-/20)\).
On \(|b|_\infty\le10\eta_1\) the Cauchy tail is at most
\(\cst(\cst n^{B_4}\eta_1)^{k_0+1}\), whose logarithm is at most
\[
 O(1)-(k_0+1)\big(X^{D_{\rm sep}+1}-B_4 X-O(1)\big)\le-2v_-.
\]
Thus on the enlarged polydisc the difference for this index is bounded by
$(2\ee^{-v_-}+\ee^{-2v_-})\ee^{v_-/20}+\ee^{-2v_-}\le\ee^{-4v_-/5}$.
At \(b=0\) this
level is within \(2w_0\) of \(\lambda_y(y)\). Applying
\eqref{jet:relbound} to the two levels proves the desired
estimate for \(\lambda_y\).

\paragraph{Recovery of the source data.}
Cauchy's inequality in the last comparison gives agreement
through each fixed order \(p\) with error
\(O_p(\eta_1^{-p}\exp(-v_-/3))\), also for the true target jet
by its imposed approximation. In particular the \(r\) chosen
derivative rows at the target agree to this accuracy with
\[
              \partial_s J(f)(s)\Pi_U .
\]
Here \(\Pi_UB=\mathrm{Id}\) and the derivatives defining \(J\)
use only \(B\). The matrix \(\partial_s J(f)(s)\) is uniformly
invertible by comparison with \(D\) at the source, using
\(|s|_\infty\le2\eta_0\). For $L'=\partial_xJ$ at the target and $D_s=\partial_sJ(f)(s)$, the recovered matrix satisfies
\[
 (L'B)^{-1}L'-\Pi_U
 =(L'B)^{-1}(L'-D_s\Pi_U)(1-B\Pi_U).
\]
The error is thus at most $\cst_p\exp(p X^{D_{\rm sep}+1}-v_-/3)\le\ee^{-v_-/4}$ with $p$ fixed above all the row orders.
Since \(v_-\ge\exp(cR^\beta)\), this error is
\(o(X^{-1}\exp(-2X^{D_{\rm sep}}))\) and \(o(\eta_0 n^{-2})\).
The threshold margins imply that the kernel of the recovered
matrix passes \eqref{eq:source-overlap}. The target also determines
the same grid bin by the discarded boundary layers.
Thus all arriving sources use the identical displacement \(z_i\).

Take two such incidences with source functions \(f_j\),
matrices \(\Pi^{(j)}\) and parameters \(s_j=\Pi^{(j)}z_i\)
for \(j=1,2\) in this comparison. Their centered target levels
lie within \(2\ee^{-n^2}\) at \(y\) and hence within
\(3\ee^{-n^2}\) on the small polydisc by \eqref{jet:relbound}.
Evaluate both estimates at \(b=-Bs_1\). Then
\(s_1+\Pi^{(1)}b=0\) and
\(|s_2+\Pi^{(2)}b|=O(\exp(-v_-/4))\).
Indeed $s_2+\Pi^{(2)}b=s_2-s_1=(\Pi^{(2)}-\Pi^{(1)})z_i$. The real gradient bound and the estimates at zero now give
\[
 |E_1-E_2|\le 2\ee^{-n^3}+2\ee^{-v_-/3}
     +3\ee^{-n^2}+\cst\ee^{-v_-/4}<\ee^{-v_-/6}.
\]

For fixed parameters the incoming measure is absolutely continuous
with respect to \(\rho(\dd y,\dd T')\). Indeed if $\mathcal B_{ij}$ denotes the set of retained incidences $(x,E,T')$ for bin $i$ and site $j$, the density is
\[
 \sum_{i,j}\int\1_{\mathcal B_{ij}}(y-z_i-j\omega,E,T')
           \,\mu^0_{y-z_i-j\omega}(\dd E).
\]
This follows by translating $x$ to $y=x+z_i+j\omega$, using $\mu_{x+z_i}^j=\mu_y^0$ and applying Tonelli's theorem.
At a target with any incidence the bin \(i\) is
unique. Take one incidence \((x_0,E_0,j_0)\) there. All the
remaining integrals use the laws
\[
           \mu^0_{y-z_i-j\omega}=\mu_{x_0}^{j_0-j}
\]
on energies within \(\exp(-v_-/6)\) of \(E_0\). Thus the density at this target is bounded by
\[
 \sum_{j\in I_{n_+}}\mu_{x_0}^{j_0-j}
 ([E_0-\ee^{-v_-/6},E_0+\ee^{-v_-/6}])
 \le\mathcal T_{x_0}([-2n_+,2n_+],
 [E_0-\ee^{-v_-/8},E_0+\ee^{-v_-/8}])\le1+\e_R,
\]
as $j\mapsto j_0-j$ is injective and $|j_0-j|\le2n_+$.
This pointwise
comparison requires no measurable choice of the incidence.
Thus the entire incoming law is dominated by
\((1+o(1))\rho\), uniformly in the fixed parameters, since
\(\sup_{\beta}\e_R\to0\).

\paragraph{The trace at the displaced input.}
For each fixed \(k_1\ge1\) the order-\(k_1\) tensor of the target
equals
\(f^{(k_1)}(s)\circ(\Pi_U,\ldots,\Pi_U)\) up to \(o(1)\) uniformly
on retained incidences. As \(|s|_\infty\le2\eta_0\), the Cauchy
bound \(O_{k_1}(n^{B_1(k_1+1)})\) for the next derivative yields
\(f^{(k_1)}(s)-f^{(k_1)}(0)=o(1)\).
Composing the latter tensor at zero with \(\Pi_U\) in each slot
yields the source tensor up to \(o(1)\) by \eqref{jet:many}
and the vanishing of every limiting tensor on a slot in \(U\).
The energy coordinates also agree up to \(o(1)\).

Use a metric for the countable product of jet coordinates given by
summing the successive absolute differences truncated at one with
weights \(2^{-j}\), starting at \(j=1\). All incoming jets are
within a distance tending uniformly to zero of the original
compact set defining \(\mathcal A\). By the domination just
proved and continuity from above for the jet law on the compact
energy enlargement, the incoming mass outside \(\mathcal A\)
is \(o(1)\). At each fixed draw let \(\mathcal A_R\) denote
the subset of \(\mathcal A\) passing \eqref{eq:source-overlap}.
At a target belonging to \(\mathcal A\) the recovered matrix
has kernel equal to its actual common kernel. Thus all arriving
targets in \(\mathcal A\) lie in \(\mathcal A_R\).
It follows that the incoming mass is at most
\(\rho(\mathcal A_R)+o(1)\), uniformly in the draws.

Let \(S\) be the trace of the true projection
\(\Pi_0=\1_{[T-w_0,T+w_0]}(H_{x+z_i})\) on \(I_{n_+}\) for
sources and parameters passing the input tests. Let \(S=0\)
on the other inputs. Before imposing the target jet restriction
this is exactly the outgoing mass. That restriction removed
\(o(1)\) in mean, so
\[
                         \int S\le\mathbb E\rho(\mathcal A_R)+o(1).
\]
Here and below the integral includes the auxiliary random choices.
The retained inputs have mass at least
\(\mathbb E\rho(\mathcal A_R)-\epsilon-o(1)\) since the costs
after exhaustion tend to zero uniformly over the finite menu.
At each such input
\[
 \|(\mathrm{Id}-\Pi_0)u_\pm\|^2\le w_0^{-2}\ee^{-2v_\pm}
 \le\ee^{-v_-},\qquad S\ge\|\Pi_0u_-\|^2\ge1-\ee^{-v_-}.
\]
Subtracting the lower bound on \(\int\min(S,1)\) yields
\[
                     \int (S-1)_+\le\epsilon+o(1).
\]
In particular the mass where $S>9/8$ is at most $8\int(S-1)_+\le8\epsilon+o(1)$.

The operator $P_\pm=u_-u_-^*+u_+u_+^*$ is positive semidefinite, supported in $I_{n_+}$, and has nonzero eigenvalues $1\pm|\langle u_-,u_+\rangle|$, so $P_\pm\le(1+|\langle u_-,u_+\rangle|)\1_{I_{n_+}}$. Taking the trace against $\Pi_0$ on the retained inputs with $S=\tr(\1_{I_{n_+}}\Pi_0)\le9/8$ gives
\[
 2-2\ee^{-v_-}
 \le\|\Pi_0u_-\|^2+\|\Pi_0u_+\|^2
 =\tr(P_\pm\Pi_0)
 \le(1+|\langle u_-,u_+\rangle|)S.
\] Cauchy--Schwarz on the smaller support now gives
\[
 \sqrt{n_-}\max_{j\in I_{n_-}}|u_+(j)|
 \ge\|\1_{I_{n_-}}u_+\|\ge|\langle u_-,u_+\rangle|
 \ge\tfrac{16}{9}(1-\ee^{-v_-})-1\ge\tfrac12.
\]
Choose $j_*$ attaining this maximum.

\paragraph{Determinants and centered products on the real box.}
For each of the four exterior intervals \(J\) used above, choose
Robin shifts satisfying the count bound and also the following
condition. Every normalized eigenvector at distance at most
\(\exp(-10v_-)\) in energy from \(T\) has squared endpoint sum
at most \(\exp(-5v_-)\). By interlacing and endpoint averaging, the expectation of the total squared endpoint mass in this window is at most $2\ee^{-10v_-}$, so failure costs at most $2\ee^{-5v_-}$ by Markov's inequality. These shifts can therefore be chosen simultaneously with the count bound. Any such eigenvector extended by zero would have full residual at most
$\ee^{-10v_-}+\sqrt2\,\ee^{-5v_-/2}=o(w_0)$.
Its support is in \(I_{n_+}\) and disjoint from \(I_{n_-}\).
Together with \(u_-\) it would force \(S\ge2-o(1)\) by
orthogonality. Thus the distance from \(T\) to this Robin
spectrum is at least \(\exp(-10v_-)\).

Let \(D_J^{\rm R}(T)\) be the determinant for these shifts.
Clip the logarithm at distance \(\exp(-u_0)\) with
\(u_0=n_-^{t_{\rm flat}}\). Its total variation on the bounded
spectral range is \(O(1+u_0)\) and clipping increases the integral
in \eqref{eq:thouless}. Lemma~\ref{lem:discrepancy}, followed by
removal of the clipping for at most \(\exp(5X^\zeta)\) levels, yields
\[
 \log |D_J^{\rm R}(T)|
 \ge |J|L(T)-\cst(1+u_0)n^{1-\xi}-10v_- \exp(5X^\zeta).
\]
The determinant is a matrix coefficient of \(T_J\) with boundary
vectors of bounded norm. This yields the required lower estimate
on \(I_+,I_-\) at the present real point. In the rest of the
real transfer estimates put
\[
 \Delta_n=(1+u_0)n^{1-\xi}+v_- \exp(5X^\zeta)+n_-+\log n .
\]
Since $n_-\le n\ee^{-X^\alpha}$ and $t_{\rm flat}<\xi$,
\[
 \frac{\Delta_n}{n\ee^{-X^\alpha/2}}
 \le 2\ee^{-(\xi-t_{\rm flat})X+X^\alpha/2}
 +\ee^{-X^\alpha/2+5X^\zeta}+\ee^{-X^\alpha/2}
 +X\ee^{-X+X^\alpha/2}=o(1).
\]

In \(J=[2n_-,2n]\) and \(J=[-2n,-2n_-]\) the Robin inverse has
norm at most \(\exp(10v_-)\). Its entry from an endpoint to a
site at distance \(l\) from that endpoint has modulus at most
\[
                   \exp(-l L(T)+\cst\Delta_n).
\]
Indeed the cofactor numerator is up to sign the determinant
on the remaining interval of length \(|J|-l-1\), with the
corresponding bounded end change. Its logarithm is at most
\((|J|-l-1)L(T)+O(1+n^{1-\xi})\) by
Lemma~\ref{lem:upper} and the determinant formula, including
the empty interval. Apply this inverse to the restriction
of \(u_+\), with bounded forcings at the endpoints from the
omitted sites and shifts, plus an error of norm at most
\(\exp(-v_+)\). For \(2n_-+2\le b\le n\) each of the sites
\(b,b-1,-b,-b-1\) is at distance at least \(b-2n_--2\)
from either endpoint of its corresponding interval. Each endpoint forcing is at most two. The residual contributes at most $\exp(10v_--v_+)$, smaller than $\exp(-\cst n)$ for every fixed $\cst$ since
$v_+/n\asymp\exp(X^\alpha-X^{\alpha/2})\to\infty$ and $v_-/n\to0$.
Thus each of the four entries is bounded by
$4\exp(-(b-2n_--2)L(T)+\cst\Delta_n)+\exp(10v_--v_+)$.
We have simultaneously
\[
 |u_+(b)|+|u_+(b-1)|+|u_+(-b)|+|u_+(-b-1)|
                    \le\exp(-bL(T)+\cst\Delta_n).
\]

Normalize the pair at \(j_*,j_*-1\) to a unit vector \(u_*\).
Let \(B_\pm\) be the transfers at \(T\) from that pair to the
pairs at \(\pm b,\pm b-1\), using the reverse transfer matrix product on the
left. Replacing the approximate recurrence by the exact one
costs at most \(\cst\sqrt{n_-}\exp(\cst n-v_+)\) by iteration.
Thus
\[
 \|B_\pm u_*\|\le\exp(-bL(T)+\cst\Delta_n),\qquad
 \|B_\pm\|\le\exp(bL(T)+\cst\Delta_n),
\]
the latter by Lemma~\ref{lem:upper} since \(|j_*|\le n_-/2\).
Inequality \eqref{eq:half-join} with $v_0=u_*$ applied to \(C_b=B_+B_-^{-1}\)
gives \(\log\|C_b\|\le\cst\Delta_n\). For smaller \(b\) the
elementary product bound suffices. This proves the estimate
for all \(b\) on a single event.

\paragraph{From sampling to product measure.}
The bounds on the real transfers depend only on the source,
its selected length and the coordinates \((t,w,s)\).
For definiteness use error \(n\exp(-X^\alpha/3)\) in each
real logarithmic estimate. For every fixed exhaustion this
absorbs all preceding constants for sufficiently large \(R\).
The constant density on the inscribed box shows that the
integral, over the experiment restricted to arithmetic successes, of the exceptional
fraction in
\[
                   [-3,3]^k\times[-\eta_0/2,\eta_0/2]^r
\]
is \(O(\epsilon)+o(1)\). Indeed the inscribed volume is $6^k\eta_0^r$ and the sampling volume is at most $10^k(4\eta_0)^r$, so the ratio is at least $(3/5)^k4^{-r}$. The coefficient
of \(\epsilon\) is independent of the exhaustion. Since the branch
rule and the specified errors are independent of \(\epsilon\),
letting \(\epsilon\) tend to zero gives convergence of the
exceptional fraction to zero in mean and hence in measure.
Here one can count a failure of the required branch estimates
as an entirely exceptional box. This proves
\eqref{eq:source-exterior} after restriction to the smaller
product box and a possible decrease of \(c\).

\paragraph{Interpolation in the normal and angular variables.}
By Fubini, except for a fraction tending to zero in measure of
the real angles in \([-3,3]^k\), all centered real estimates
hold for at least half the cube
\([-\eta_0/2,\eta_0/2]^r\) in \(s\). The entries of
\(C_b(z_s(t,w),f(s))\) have modulus at most \(\exp(\cst n)\)
on the complex polydisc \(|s|_\infty\le n^{-B_1}\), shrinking its radius
by a factor two if needed. Since
\(\log(n^{-B_1}/\eta_0)\ge n^a/2\), Taylor truncation at degree
\(\lceil\cst_3 n^{1-a}\rceil\) for a sufficiently large fixed
\(\cst_3\) yields error at most \(\ee^{-n}\) on
\(|s|_\infty\le\eta_0/2\). Apply the multivariate interpolation bound
on the good half of the real cube. Indeed the tail costs at most
$\cst\exp(\cst n-\cst_3 n^{1-a}n^a/2)\le\ee^{-n}$ after increasing $\cst_3$. The interpolation cost in logarithm is $O(n^{1-a})$, and
$n^{1-a}/(n\ee^{-X^\alpha/3})=\exp(-aX+X^\alpha/3)\to0$.
Thus on the retained angles,
uniformly for all such complex \(s\) and \(b\le n\),
\[
 n^{-1}\log\|C_b(z_s(t,w),f(s))\|
             \le \epsilon_n,\qquad \epsilon_n=\exp(-c_3 X^\alpha)
\]
for some fixed \(c_3>0\).

Extend the indicator of the discarded angles in \([-3,3]^k\)
by zero. By the weak maximal inequality, after removing at most
a constant times their volume from \([-2,2]^k\), every cube
of radius \(R_{\rm a}\le R_{\rm a,0}\) centered at a remaining point has at
least half its volume in the good set. Fix \(0<R_{\rm a,0}<1/2\) small
enough for the complex angular polydiscs to stay in the strip.
At any such center let \(B_{\rm ang}(R_{\rm a})\) be the supremum of the last
normalized log norms on the complex polydisc of radius \(R_{\rm a}\)
over the whole family of \(s,b\). Then \(0\le B_{\rm ang}(R_{\rm a,0})\le\cst\).
For a fixed sufficiently large \(A_0'>2\) we have
\[
 B_{\rm ang}(R_{\rm a}/A_0')\le\tfrac12 B_{\rm ang}(R_{\rm a})+\epsilon_n+\cst/n.
\]
Truncate the Taylor expansion in the angular variables at total
degree \(k_2\). On the smaller polydisc, Cauchy's inequality bounds
the remainder in each matrix entry by
\(\cst\exp(nB_{\rm ang}(R_{\rm a}))(2/A_0')^{k_2+1}\).
Take \(k_2=\lceil nB_{\rm ang}(R_{\rm a})/\log(A_0'/2)\rceil\) so that this
error is bounded. Interpolation from the good half of the real
cube of radius \(R_{\rm a}/A_0'\) costs at most
\(\exp(\cst_4(k_2+1))\), with \(\cst_4\) independent of
\(A_0'\) and \(R_{\rm a}\). Choosing \(\log(A_0'/2)>2\cst_4\)
yields the inequality, including the fixed matrix norm constants.

Iterating $B_{\rm ang}(r_{i+1})\le\tfrac12 B_{\rm ang}(r_i)+\epsilon_n+\cst/n$ from $r_0=R_{\rm a,0}$ to $r_j=R_{\rm a,0}(A_0')^{-j}$ with $j=\lceil 2c_3 X^\alpha/\log2\rceil$ gives
\[
 \begin{aligned}
 r_j&=R_{\rm a,0}\ee^{-j\log A_0'}\ge\exp(-\cst X^\alpha),\\
 B_{\rm ang}(r_j)&\le 2^{-j}B_{\rm ang}(R_{\rm a,0})
 +(\epsilon_n+\cst/n)\sum_{i=0}^{j-1}2^{-i}
 \le 2^{-j}\cst+2(\epsilon_n+\cst/n)
 =O(\epsilon_n+n^{-1}),
 \end{aligned}
\]
since $2^{-j}\le\ee^{-2c_3X^\alpha}=o(n^{-1})$.
Cauchy on half that
angular radius and on \(|s|_\infty\le\eta_0/4\) costs
\(O(X^\alpha+n^a)\) in log norm. Differentiation in \(u\)
yields the angular derivatives. Differentiation in \(s\)
yields the material derivatives in the \(B\) directions because
\(B^{\mathsf t}g_s=\nabla f(s)\). Every unit \(\vartheta\)
is the sum of \(B\Pi_U\vartheta\) and $\vartheta-B\Pi_U\vartheta\in U$ by Section~\ref{sec:angular-setup},
with bounded coefficients in this frame. Writing $\mathcal H_U u'=\vartheta-B\Pi_U\vartheta$, the chain rule gives
\[
 \partial_{u'} C_b+\partial_{s,\Pi_U\vartheta}C_b
 =\partial_{x,\vartheta}C_b+
   (\nabla f(s)\cdot\Pi_U\vartheta)\partial_E C_b
 =\mathcal D_{s,\vartheta}C_b,
\]
where the left derivatives act on the composite function of $(u,s)$. Since
$(X^\alpha+n^a)/(n\epsilon_n)\to0$, this proves \eqref{eq:source-centered} with a smaller $c$.
At \(s=0\) replacing the energy and velocity by \(E,g\)
costs \(O(\exp(\cst n-n^3))\) in norm by the elementary
first and second derivative estimates on a smaller strip.
The exceptional volumes throughout tend to zero in measure
on the indicated restriction, proving the proposition.
\end{proof}

\section{Counts in two reflected intervals}\label{sec:countsetup}

The two intervals in \eqref{eq:source-exterior} allow a comparison of crossings in opposite directions on the lattice. We count a positive-side input with its interior spectral mass, but allow every negative-side zero as a possible reflected image. Both counts must use the same normalization.

\paragraph{Scale hierarchy guide.}
Use the length \(n\) of Proposition~\ref{prop:source} and write
\(X=\log n\). Fix
\[
 0<\zeta<\gamma_0<\gamma_1<\gamma_2<\gamma_3<\gamma_4
          <\delta<\alpha<1/2 .
\]
Let \(A_i=\lfloor\exp(X^{\gamma_i})\rfloor\) for \(0\le i\le4\).
Use dyadic \(m,H\) obtained by rounding down to powers of two in
\(n\exp(-X^\delta)\) and \(A_4\), respectively. Thus
\begin{align*}
 X^D&\ll A_0\ll A_1\ll A_2\ll A_3\ll H
       \ll M_{\rm cut}:=m/A_2^2<m\ll n ,\\
 L_*&:=n\exp(-c X^\alpha)=o(M_{\rm cut}/A_1^D),\\
 \exp(-M_{\rm cut})&\ll r_{\rm ref}:=\exp(-100A_3)\ll
      \eta:=\exp(-X^{D_{\rm sep}+1})\ll1 .
\end{align*}
Here \(D\) is any fixed positive power and \(c\) may be any
fixed positive constant allowed by \eqref{eq:source-centered}.
Throughout this display \(\ll\) denotes a ratio tending to zero.
In fact $\log m=X-X^\delta+O(1)$, $\log H=X^{\gamma_4}+O(1)$ and
\[
 \log\frac{L_* A_1^D}{M_{\rm cut}}
 =-c X^\alpha+X^\delta+2X^{\gamma_2}+D X^{\gamma_1}+O(1)
 \sim-c X^\alpha .
\]
Also $\log(M_{\rm cut}/H)\sim X$ and
$X^{D_{\rm sep}+1}/A_3=\exp((D_{\rm sep}+1)\log X-X^{\gamma_3}+o(1))=o(1)$.
Use the same \(\zeta,D_{\rm sep}\) as in the arithmetic test.
The roles of \(A_0,A_1\) are to limit the size of the
integer columns tested and the number of possible locations of a
resonance. We use \(A_2\) in the error at the cut bonds, \(A_3\)
for spectral resolution and \(H\) for the comparison of conditional
densities. We count crossings on length \(m\). Their reflected
approximate eigenvectors have error at most \(\exp(-M_{\rm cut})\)
despite transfer factors \(\exp(L_*)\). To reach an angular line
we allow a normal adjustment of size \(\eta\). The much smaller
radius \(r_{\rm ref}\) separates groups of crossings on the line. We use
\(\e_{\rm sh}=X^{-C_5}\) as a tolerance for the variation of
spectral projections, with \(C_5\) a sufficiently large fixed exponent.

\subsection{Normalization of the angular tests}

For \(|s|_\infty\le\eta_0/4\) real keep the definitions
of \(x_s,T=f(s),g_s\) in Proposition~\ref{prop:source} and abbreviate
\[
 z(t,w)=x_s+th+\mathcal H'_U w .
\]
In particular \(g_s\cdot h=0\). We choose a nonnegative smooth
function \(b\) supported in \((-1,1)^k\) with integral one and
perform the tests in \((-2,2)^k\). The two macroscopic intervals
and their sets of starting sites are
\[
 I_+=[n/4,n/2),\qquad I_-=[-n/2,-n/4),\qquad
 \mathcal J_\pm=\{j\in\Z:[j,j+m)\subset I_\pm\}.
\]
Intersecting all site intervals with $\Z$, we have
\[
 n/4\le j\le n/2-m
 \ \Longleftrightarrow\ -n/2\le-j-m\le-n/4-m .
\]
Thus $j\mapsto-j-m$ sends $\mathcal J_+$ onto $\mathcal J_-$,
with $-(-j-m)-m=j$. Each list therefore has
$N=(n/2-m)-n/4+1=n/4-m+1$ starts.

For \(j\in\mathcal J_\pm\) the box is the true Jacobi matrix on
\([j,j+m)\) at \(z(t,w)\). On the positive side take Dirichlet
conditions. On the negative side add two independent uniform
\([-1,1]\) shifts at the endpoints and denote the corresponding
expectation by \(\mathbb E_{\rm R}\). Only the individual marginal
law of each ordered pair of shifts enters the averages. Denote the
\(i\)-th ordered real eigenvalue by \(\lambda_i\), its gradient
in phase at the point under consideration by \(p_i\) and a real
unit eigenvector in box coordinates by \(u_i\). For \(0<d_0<1/4\)
let
\[
 S_i=\sum_{d_0m\le l\le(1-d_0)m}|u_i(l)|^2 .
\]
For fixed \(j,w\), use the zeros in \(t\in(-2,2)\) of
\(\lambda_i=T\). The list \(\mathcal Z^-_{j,w}\) includes
all negative-side zeros with their multiplicities. The determinant
is almost surely not identically zero in \(t\) at each fixed \(w\).
Indeed at \(t=0\) its polynomial in the two shifts is nonzero
since the four coefficients are up to signs the four transfer
entries, with $\max_{a,b}|(T_{[j,j+m)})_{ab}|\ge
\|T_{[j,j+m)}\|/2\ge1/2$. The polynomial thus vanishes on a
planar null set. By Fubini and analyticity on a neighborhood of
$[-2,2]$, the lists are finite almost everywhere in the joint variables.
For \(\mathcal Z^+_{j,w}\) we permit a measurable subfamily of
simple positive-side zeros, counted once per zero. A positive-side
branch identically at \(T\) supplies no such zero.

For a nonnegative bounded Lipschitz function \(\Phi\) on the
velocity ball use the normalized counts
\begin{align*}
 R_+(\Phi)&=\frac1{mN}\sum_{j\in\mathcal J_+}\int
   \sum_{(t,i)\in\mathcal Z^+_{j,w}}
       b(t,w) S_i\Phi(p_i)\dd w,\\
 R_-(\Phi)&=\frac1{mN}\sum_{j\in\mathcal J_-}\int
   \mathbb E_{\rm R}\sum_{(t,i)\in\mathcal Z^-_{j,w}}
       b(t,w)\Phi(p_i)\dd w,\qquad Z_-=R_-(1).
\end{align*}
For each box, completeness gives
\[
 0\le S_i\le1,\qquad \frac1m\sum_i S_i
 =\frac1m\sum_{d_0m\le l\le(1-d_0)m}\sum_i |u_i(l)|^2
 =1-2d_0+O(m^{-1}).
\]
The factor $1/(mN)$ combines the level normalization $1/m$ with
the average $1/N$ over the starts on each side.
Only $R_+$ carries the interior weight $S_i$.
In lower estimates \(\Phi\) vanishes on \(|h\cdot p|\le c_0\)
for some fixed \(c_0>0\). All Lipschitz and supremum bounds
can be taken uniform for each fixed family of tests. In an
upper estimate of \(Z_-\) one must count even the crossings
whose angular derivative is arbitrarily small.

\section{Imaginary phase derivatives and the real crossing count}

The total number of real crossings must include those with arbitrarily
small angular speed. We control this count by a logarithmic integral
at two imaginary heights. Its first-order coefficient can be computed
from real spectral velocities.

\paragraph{Scale hierarchy guide.}
For the computation of the coefficient we use a long matrix of length
$M$ at imaginary height $u>0$ and real subintervals of a fixed dyadic
length $P$. We take $M\to\infty$, then $u\downarrow0$, then
$P\to\infty$. In the counting argument $m$ is the length of the
crossing interval. We take $n\to\infty$ with $m\to\infty$ and
$m=o(n)$ at fixed height before sending the height to zero.

\subsection{Two endpoint parameters and a strip integral}

For real $E$ and $y$ in the imaginary part of the analytic strip put
\[
 \mathcal L(E,y)=\lim_{M\to\infty}
    \frac1M\int_{\T^{\mathfrak d}}\log\|T_M(x+\ci y,E)\|\dd x.
\]
Writing $a_M$ for the integral, translation by $M\omega$ gives
$a_{M+l}\le a_M+a_l$. Thus the limit equals $\inf_M a_M/M$,
and $\mathcal L(E,0)=L(E)$.
For each $E$ this function of $y$ is convex. On a complex line of real direction $h$ the log norm is subharmonic. For
$U_M(s,t)=M^{-1}\int\log\|T_M(x+sh+\ci(y+th),E)\|\dd x$,
Haar invariance gives $U_M(s,t)=U_M(0,t)$. Thus
$\partial_t^2U_M=(\partial_s^2+\partial_t^2)U_M\ge0$
in distributions. Convexity passes to the pointwise limit, and conjugation gives evenness. On a
fixed smaller strip over a bounded energy interval the functions take
values in $[0,\cst]$ by determinant one and the product bound. They
are therefore uniformly Lipschitz near zero. Indeed, on any line
through such a point with unit direction and a fixed margin $r$ on
both sides, convexity bounds each secant slope from the point
between $-\cst/r$ and $\cst/r$. In particular the right directional derivative
\[
 D_h^+\mathcal L(E,0)=
 \lim_{u\downarrow0}\frac{\mathcal L(E,uh)-L(E)}u
\]
exists for every real $h$ by monotonicity of the quotients. Replacing
$h$ by $h'$ changes them by at most $\cst|h-h'|/r$ for all small $u$.

For an interval $I$ add independent uniform real parameters
$\zeta_1,\zeta_2$ in $[-1,1]$ to the left and right diagonal entries.
At any phase in the strip the characteristic determinant is
\[
 F=(1,-\zeta_2)T_I(1,\zeta_1)^t .
\]
Indeed the initial data are $(1,\zeta_1)^t$ and the final data are
tested against $(1,-\zeta_2)$. For expectation in these two parameters
one has
\[
 \left|\mathbb E_{\rm R}\log|F|-\log\|T_I\|\right|\le\cst,
 \qquad
 \mathbb E_{\rm R}\big|\log|F|\big|\le\cst(1+|I|).
\]
To see the first estimate, we verify that $\frac12\int_{-1}^1\log|c+dt|\dd t=\log\max(|c|,|d|)+O(1)$ for complex $c,d$ not both zero. If $|c|>2|d|$ then $|c|/2\le|c+dt|\le3|c|/2$ on $[-1,1]$, so the mean lies within $\log 2$ of $\log|c|$. Otherwise $|d|\ge|c|/2$ and $\max(|c|,|d|)\le2|d|$; setting $a=-c/d$ gives $|a|\le2$, $|t-a|\le3$ on $[-1,1]$, and with $\log^\pm r=\max(\pm\log r,0)$,
\[
 \frac12\int_{-1}^1\log^-|t-a|\dd t
 \le\frac12\int_{-1}^1\log^-|t-\Re a|\dd t
 \le\int_0^1(-\log t)\dd t=1,
\]
whence $\log|d|-1\le\frac12\int_{-1}^1\log|c+dt|\dd t\le\log|d|+\log 3$.
Write $T_I=(T_{ij})$ and choose a row $i$ containing a largest entry.
First averaging in $\zeta_2$, then in $\zeta_1$, gives
\[
 \mathbb E_{\rm R}\log|F|
 \ge\tfrac12\int_{-1}^1\log|T_{i1}+t T_{i2}|\dd t-\cst
 \ge\log\max_{a,b}|T_{ab}|-\cst
 \ge\log\|T_I\|-\cst .
\]
Since $|F|\le2\|T_I\|$ and $0\le\log\|T_I\|\le\cst|I|$,
\[
 \mathbb E_{\rm R}|\log|F||=
 2\mathbb E_{\rm R}\log^+|F|-\mathbb E_{\rm R}\log|F|
 \le\log\|T_I\|+\cst.
\]
The bounds hold on a smaller strip and bounded energy interval,
also for the Fourier cutoffs.

Consider $F$ as a function of the complex angular variable $t+\ci v$
along a unit real direction. For fixed remaining data, evaluation
at one real point excludes identically vanishing functions for
almost every Robin pair. Write $\mathcal U=m^{-1}\log|F|$ for $m=|I|$.
If $\psi\ge0$ is smooth with compact support on the real line and
$u>0$ lies strictly inside the strip, then
\begin{align*}
 \frac{2\pi u}{m}\sum_{t\in\R:\,F(t)=0}\psi(t)
 &\le \int_{\R}\psi(t)
   \big[\mathcal U(t+\ci u)+\mathcal U(t-\ci u)-2\mathcal U(t)\big]\dd t\\
 &\quad+\int_{-u}^u\int_{\R}
   (u-|v|)\psi''(t)\mathcal U(t+\ci v)\dd t\dd v .
\end{align*}
Here and below the sum counts multiplicities. Indeed $\Delta\mathcal U$ is
$2\pi/m$ times the zero counting measure. Hence the right side equals
\[
 \left\langle\Delta\mathcal U,\psi(t)(u-|v|)_+\right\rangle
 =\frac{2\pi}m\sum_{F(z)=0}\psi(\Re z)(u-|\Im z|)_+
 \ge\frac{2\pi u}m\sum_{F(t)=0,\ t\in\R}\psi(t),
\]
as the second derivative of the tent is
$\delta_u+\delta_{-u}-2\delta_0$. Smoothing in $v$ proves
the formula since horizontal integrals of the log modulus against a
smooth compactly supported weight are continuous in height. Indeed
after factoring the finitely many zeros $a+\ci b$ near the support,
each singular term is dominated on the compact region by
$\cst+\log^-|t-a|$, since $|t+\ci v-a-\ci b|\ge|t-a|$.
The weighted real count is measurable in the parameters. One can
test the full zero counting measure against the weight times a smooth
cutoff in height shrinking to the indicator of height zero. Each
such integral is measurable by the distributional identity and the
sums converge by local finiteness. The absolute logarithmic estimate
permits integration of the right side.

\subsection{The first-order coefficient}

\begin{lemma}
On the positive-exponent band, for Lebesgue almost every $E$
simultaneously for every $h\in\R^{\mathfrak d}$,
\[
 D_h^+\mathcal L(E,0)=\pi V_E(h).
\]
\end{lemma}

\begin{proof}
Fix a real unit $h$ and a nonnegative $\varphi\in C_c^\infty$
supported inside the interval of uniform positivity. We use a compact
enlargement of its support within that interval.

\paragraph{A real trace limit.}
For a dyadic length $P$, let $\lambda_j(x)$ be the levels of the real
matrix with potential $v^{[P]}$ and prescribed real endpoint changes
of modulus at most one. Write $p_j=\nabla\lambda_j$. Then
\[
 \lim_{P\to\infty}\frac1P\int_{\T^{\mathfrak d}}
       \sum_j\varphi(\lambda_j)|h\cdot p_j|\dd x
   =\int\varphi(E)|h\cdot g(x,E)|\dd\rho(x,E)
   =\int\varphi(E)V_E(h)\dd E .
\]
Indeed choose the observation site $a$ uniformly among the $P$
placements. Given $a$ and the phase $y$ at the observation site,
the finite law at $x=y-a\omega$ assigns level $j$ the squared
modulus of its unit eigenvector at $a$. Thus for $q_j(x)=
\varphi(\lambda_j(x))|h\cdot p_j(x)|$ the finite expectation is
\[
 \frac1P\sum_a\int\sum_j |u_j(y-a\omega;a)|^2q_j(y-a\omega)\dd y
 =\frac1P\int\sum_j q_j(x)\sum_a|u_j(x;a)|^2\dd x .
\]
The velocities are bounded by $\sup_P\|\nabla v^{[P]}\|_\infty$
by Hellmann--Feynman and, for $g$, jet convergence. There are at
most $2\lceil\sqrt P\rceil$ shallow placements. Elsewhere apply
Lemma~\ref{jet:quantitative} if either energy meets the test support.
The difference between the finite and limiting expectations is at most
\[
 \cst_\varphi\left(\frac{2\lceil\sqrt P\rceil}P
          +\ee^{-P^{s/4}}+\ee^{-P^{s/4}}\right)=o(1),
\]
using the probability of failure and the Lipschitz error on success.
Bounded convergence allows averaging over the two endpoint changes.

\paragraph{Lower bound.}
Use the strip inequality at phase $x+th$ for the cutoff matrix of
length $P$ with the two Robin parameters. Take $\int\psi=1$.
Integrate in $x$, the parameters and $\varphi(E)\dd E$. The term
with $\psi''$ vanishes since the phase integral is independent of $t$
and $\int\psi''=0$. Each real ordered branch is analytic by simplicity.
For $\lambda(t)=\lambda_j(x+th)$ the area formula gives
\[
 \int\varphi(E)\sum_{\lambda(t)=E}\psi(t)\dd E
 =\int\psi(t)\varphi(\lambda(t))|h\cdot p_j(x+th)|\dd t .
\]
Summing and translating $x$ yields the integrated left side
\[
 \frac{2\pi u}P\,\mathbb E_{\rm R}\int_{\T^{\mathfrak d}}
       \sum_j\varphi(\lambda_j)|h\cdot p_j|\dd x .
\]
Critical values, including values of constant branches, are null in
the energy integral. On the right, Robin averaging replaces the
normalized log determinants by normalized log transfer norms at cost
$O_\varphi(P^{-1})$. For the truncated and true transfers $T_P^{[P]},T_P$,
telescoping on a smaller strip and the lower norm bound one yield
\[
 \big|\log\|T_P^{[P]}\|-\log\|T_P\|\big|
 \le\|T_P^{[P]}-T_P\|
 \le\sum_{a=0}^{P-1}\ee^{\cst a}\cst\ee^{-cP^2}\ee^{\cst(P-1-a)}
 =o(1).
\]
Taking $P\to\infty$ at fixed $u$ and using evenness yields
\[
 \pi u\int\varphi(E)V_E(h)\dd E
 \le \int\varphi(E)\big[\mathcal L(E,uh)-L(E)\big]\dd E .
\]

\paragraph{Reduction of the upper bound to real quadratic forms.}
Now use the true matrix $A_M$ of length $M$ at phase $x$ with the
two Robin changes. Write $\dot A_M=\partial_h A_M$ for its real
directional derivative. The matrix $B_M$ at $x+\ci u h$ satisfies
\[
 B_M=A_M+\ci u\dot A_M+O(u^2)
\]
in operator norm uniformly in the length, phase and parameters.
Indeed only the diagonal changes, and the error is at most
$u^2\sup|\partial_h^2v|/2$ on a fixed smaller strip.
Let $z_i=a_i+\ci b_i$ be its eigenvalues with algebraic
multiplicities. Define
\[
 G(z)=\int\varphi(E)\log|E-z|\dd E .
\]
By the characteristic polynomial and the Robin estimate, at each
fixed $u$,
\[
 \int\varphi(E)\mathcal L(E,uh)\dd E
   =\lim_{M\to\infty}
     \frac1M\,\mathbb E_{\rm R}\int_{\T^{\mathfrak d}}\sum_i G(z_i)\dd x .
\]
For each root in the common bounded disk,
\[
 \int|\varphi(E)\log|E-z_i||\dd E
 \le\cst\|\varphi\|_1+\|\varphi\|_\infty
       \int_{-1}^1|\log|t||\dd t
 =\cst\|\varphi\|_1+2\|\varphi\|_\infty .
\] The limit uses
bounded convergence for the normalized log norms. At height zero
the sum is $\tr G(A_M)$.

Choose an orthonormal Schur basis $v_i$ of $B_M$ with upper triangular
matrix and diagonal $z_i$. The entries strictly above the diagonal
in column $i$ agree with those of the same column of $B_M-B_M^*$
in this basis. Thus
\[
 \|(B_M-z_i)v_i\|^2
 =\sum_{j<i}|v_j^*(B_M-B_M^*)v_i|^2
 \le\|B_M-B_M^*\|^2\le\cst u^2 .
\]
Using $z_i=v_i^*B_Mv_i$ and
$\|(A_M-a_i)v_i\|\le\|(B_M-z_i)v_i\|+\|B_M-A_M\|+|b_i|$ gives
\[
 |a_i-v_i^*A_Mv_i|+|b_i-u v_i^*\dot A_Mv_i|\le\cst u^2,
 \qquad
 \|(A_M-a_i)v_i\|\le\cst u .
\]
The Schur-basis estimates for $a_i$ and $(A_M-a_i)v_i$ include defective eigenvalues. On the real axis
$G$ has bounded first and second derivatives on the common compact
range, since $G^{(k)}(a)=\int\varphi^{(k)}(a+t)\log|t|\dd t$
for $k=1,2$. Taylor expansion in the spectral measure of $A_M$ at $v_i$ gives
\[
 |v_i^*G(A_M)v_i-G(a_i)|
 \le |G'(a_i)|\,|v_i^*A_Mv_i-a_i|
    +\tfrac12\|G''\|_\infty\|(A_M-a_i)v_i\|^2
 \le \cst_\varphi u^2 .
\]
Moreover
\[
 G(a+\ci b)=G(a)+\pi|b|\varphi(a)+O_\varphi(b^2).
\]
Indeed the derivative in $s=|b|>0$ is convolution with
$s/(t^2+s^2)$, of mass $\pi$. Pair the terms at $t,-t$ and use
$|\varphi(a+t)+\varphi(a-t)-2\varphi(a)|\le\cst_\varphi\min(t^2,1)$
to obtain
\[
 \big|\partial_s G(a+\ci s)-\pi\varphi(a)\big|
 \le\cst_\varphi s\left(\int_0^1\frac{t^2}{t^2+s^2}\dd t+
                       \int_1^\infty\frac{\dd t}{t^2}\right)
 \le2\cst_\varphi s .
\]
Integration from zero gives the expansion. Thus
\[
 \frac{\sum_i G(z_i)-\tr G(A_M)}{Mu}
   =\frac{\pi}{M}\sum_i\varphi(a_i)|v_i^*\dot A_Mv_i|+O_\varphi(u).
\]
We bound the sum pointwise for every choice of Schur basis. The
resulting bound on the left side can be integrated without selecting
such a basis measurably.

\paragraph{Cutting the approximate eigenvectors.}
Tile by disjoint length-$P$ intervals $J$ with $P$ dyadic, omitting
tiles meeting the two outer endpoints and an incomplete remainder,
of total length $O(P)$. Let $W_J$ be restriction to $J$ and
$w_{iJ}=W_Jv_i$. Write $A_J$ for the short Dirichlet matrix sampled
with $v^{[P]}$ and $\dot A_J$ for its directional derivative. Since
$\dot A_M$ is diagonal, completeness and the Fourier error give
\[
 \frac1M\sum_i\varphi(a_i)|v_i^*\dot A_Mv_i|
 \le \frac1M\sum_{i,J}\varphi(a_i)|w_{iJ}^*\dot A_J w_{iJ}|
       +\cst_\varphi(P/M+\ee^{-cP^2}).
\]
Indeed for any site set $D$, $\sum_i\|W_Dv_i\|^2=\tr(W_DW_D^*)=|D|$,
giving $P$ on each tile and $O(P)$ on the omitted sites.

Use the constants $A,\xi$ of Lemma~\ref{lem:cuts}. Choose
$t_{\rm c}(1-\xi)<s_{\rm c}<t_{\rm c}<1/(2A)$ with $s_{\rm c}>0$
and put
\[
 \ell=\lfloor P^{t_{\rm c}}\rfloor,\qquad d_P=\exp(-P^{s_{\rm c}}).
\]
For each $a_i\in\operatorname{supp}\varphi$ apply that lemma at $a_i$
within the two strips at distances between $\sqrt P$ and $2\sqrt P$
from the respective ends of $J$. Indeed $\ell^A/\sqrt P\le
P^{At_{\rm c}-1/2}\to0$, and the Fourier error divided by
$\exp(-\ell^{1-\xi})$ is $O(\exp(-cP^2+P^{t_{\rm c}(1-\xi)}))=o(1)$.
Let $b_{iJ}$ agree with $w_{iJ}$ between the two cut bonds and
vanish elsewhere. Let $r_i=(A_M-a_i)v_i$. The estimate on both
sites of each bond yields
\[
 \|(A_J-a_i)b_{iJ}\|
 \le \cst\ee^{-c\ell}\|w_{iJ}\|
       +\cst\exp(\cst\ell^{1-2\xi})\|W_Jr_i\|.
\]
Indeed, with $\chi$ the indicator between cuts, the commutator
$[A_J,\chi]$ contributes squared norm
$\sum_{(a,a+1)\ {\rm cut}}(|v_i(a)|^2+|v_i(a+1)|^2)$.
The interior forcing has norm at most
$\|W_Jr_i\|+\cst\ee^{-cP^2}\|w_{iJ}\|$. For the spectral projection
$Q_{iJ}=\1_{[a_i-d_P,a_i+d_P]}(A_J)$ this implies
\begin{align*}
 \frac1M\sum_J\sum_{i:\,a_i\in\operatorname{supp}\varphi}
       \|(1-Q_{iJ})w_{iJ}\|^2
 &\le \cst P^{-1/2}\\
 &\quad+\cst d_P^{-2}
    \big(\ee^{-2c\ell}+\exp(\cst\ell^{1-2\xi})u^2\big).
\end{align*}
Indeed the removed entries lie in fixed strips $D_J$ of size
$O(\sqrt P)$ including the two ends. By completeness and the spectral theorem,
\[
 \begin{aligned}
 \sum_{i,J}\|W_{D_J}v_i\|^2&=\sum_J|D_J|\le\cst M/\sqrt P,\\
 \|(1-Q_{iJ})w_{iJ}\|&\le\|W_{D_J}v_i\|+d_P^{-1}\|(A_J-a_i)b_{iJ}\|,\\
 \sum_J\|W_Jr_i\|^2&\le\|r_i\|^2\le\cst u^2 .
 \end{aligned}
\]
For $w=w_{iJ}$ and $Q=Q_{iJ}$,
\[
 |w^*\dot A_J w-(Qw)^*\dot A_J Qw|
 \le 2\|\dot A_J\|\|w\|\|(1-Q)w\|.
\]
Since $\sum_{i,J}\|w_{iJ}\|^2\le M$, Cauchy--Schwarz bounds the
normalized cost by $\cst_\varphi$ times the square root of the preceding projection estimate.

\paragraph{Off-diagonal terms in a short interval.}
At a given $J$ write the eigenvalues of $A_J$ in decreasing order
$\lambda_j$ with unit eigenvectors $u_j$. For
$S_k=\sum_{j\le k}\lambda_j$ and the corresponding joint projection
$\Pi_{\le k}$ one has
\[
 \partial_h^2 S_k
 =\tr(\Pi_{\le k}\partial_h^2 A_J)
       +2\sum_{j\le k<l}
              \frac{|u_j^*\dot A_J u_l|^2}{\lambda_j-\lambda_l}.
\]
Indeed differentiating the eigenvector equation yields
$u_l^*\partial_h u_j=u_l^*\dot A_Ju_j/(\lambda_j-\lambda_l)$ for
$l\ne j$ using local real unit eigenvectors. Differentiate the
Hellmann--Feynman formula and cancel pairs internal to the first
$k$ levels. The remaining denominators are positive. The integral
of the left side on the real phase torus is zero by periodicity,
while the trace has modulus at most $\cst k$. Summing over $k<P$
counts $(j,l)$ precisely $l-j$ times. Thus
\[
 \int_{\T^{\mathfrak d}}\sum_{j<l}
   \frac{|u_j^*\dot A_Ju_l|^2}{\lambda_j-\lambda_l}\dd x
 \le \frac{\cst}2\sum_{k<P} k\le\cst P^2 .
\]
In this basis let $R_J$ retain only the off-diagonal entries of
$\dot A_J$ for which $|\lambda_j-\lambda_l|\le2d_P$, with all
other entries set to zero. Counting both orders gives
\[
 \|R_J\|_{\rm HS}^2
 =2\sum_{\substack{j<l\\\lambda_j-\lambda_l\le2d_P}}|u_j^*\dot A_Ju_l|^2
 \le4d_P\sum_{j<l}\frac{|u_j^*\dot A_Ju_l|^2}{\lambda_j-\lambda_l}.
\]
Therefore
\[
 \int_{\T^{\mathfrak d}}\|R_J\|\dd x
 \le \left(\int_{\T^{\mathfrak d}}\|R_J\|_{\rm HS}^2\dd x\right)^{1/2}
 \le \cst P\sqrt{d_P}.
\]
Every off-diagonal compression at $a_i$ equals $Q_{iJ}R_JQ_{iJ}$.
Indeed the window has diameter $2d_P$.
The normalized cost at each phase is bounded by
\[
 \frac{\cst_\varphi}M\sum_J\|R_J\|\sum_i\|w_{iJ}\|^2
 =\frac{\cst_\varphi}M\sum_J P\|R_J\|,
\]
whose integral is $O_\varphi(P\sqrt{d_P})$ since there are at
most $M/P$ tiles.

\paragraph{Diagonal terms and limits.}
For each $J$ the diagonal entries are $h\cdot p_j$ with $p_j$ the
phase gradients of its levels. Bound the absolute value of the
diagonal sum term by term. Replacing $\varphi(a_i)$ by
$\varphi(\lambda_j)$ inside the window costs $O_\varphi(d_P)$ in
the normalized sum. By nonnegativity one can now include all $i,j$.
For each $J,j$ one has exactly
\[
 \sum_i |u_j^*W_Jv_i|^2
 =u_j^*W_J\left(\sum_i v_iv_i^*\right)W_J^*u_j=1 .
\]
This uses the original Schur vectors because the cuts may depend on $i$.
Indeed
\[
 \begin{aligned}
 &\frac1M\sum_{J,i,j:\,|\lambda_j-a_i|\le d_P}
 \varphi(a_i)|h\cdot p_j|\,|u_j^*W_Jv_i|^2\\
 &\qquad\le\frac1M\sum_{J,j}
 \big(\varphi(\lambda_j)+\|\varphi'\|_\infty d_P\big)|h\cdot p_j|\\
 &\qquad\le\frac1M\sum_{J,j}\varphi(\lambda_j)|h\cdot p_j|+\cst_\varphi d_P .
 \end{aligned}
\]

Integrate the resulting bound on the logarithmic potential
difference and let $M\to\infty$ at fixed $P,u$. Haar invariance
yields the same integrated trace for every short interval. Using
the standard length-$P$ Dirichlet box for the trace on the right,
we obtain
\begin{align*}
 \int\varphi(E)\frac{\mathcal L(E,uh)-L(E)}u\dd E
 &\le \frac\pi P\int_{\T^{\mathfrak d}}\sum_j
                 \varphi(\lambda_j)|h\cdot p_j|\dd x\\
 &\quad+\cst_\varphi\big(u+P^{-1/4}+P\sqrt{d_P}\big)\\
 &\quad+\cst_\varphi d_P^{-1}
            \big(\ee^{-c\ell}+\exp(\cst\ell^{1-2\xi})u\big).
\end{align*}
First send $u\downarrow0$, then $P\to\infty$ through dyadics.
At fixed $P$ the coefficient of $u$ is finite. After this limit,
\[
 \log(d_P^{-1}\ee^{-c\ell})=P^{s_{\rm c}}-cP^{t_{\rm c}}+O(1)
 \longrightarrow-\infty,\qquad \log(P\sqrt{d_P})=\log P-P^{s_{\rm c}}/2\longrightarrow-\infty .
\]
The real trace limit and the integrated lower bound give equality
against every such $\varphi$, using the uniform Lipschitz bound to
pass to the derivative. This proves the lemma for each fixed $h$
almost everywhere. Take a countable dense family of unit directions.
For energies where $\sigma_E$ has finite mass and $g$ is essentially
bounded for this measure,
\[
 |V_E(h)-V_E(h')|\le|h-h'|\int |g(y,E)|\dd\sigma_E(y).
\]
These conditions hold almost everywhere by Corollary~\ref{jet:dos}
and the velocity bound. Continuity on both sides and positive homogeneity
completes the proof.
\end{proof}

\subsection{An upper count at one moving energy}

Take a compact set $K$ of energies within the band on which the
preceding derivative identity holds for every direction. We may
require bounded conditional masses and weak continuity on $K$ of
the velocity laws, the images of $\sigma_E$ under $g(\cdot,E)$.
This costs arbitrarily little source mass by absolute continuity,
Lusin's theorem and inner regularity. Then $V_E(h)$ is jointly
continuous on $K$ times the unit sphere, since the velocities are
bounded. The real exponent $L$ is continuous on the band by the
uniform estimates following Lemma~\ref{lem:upper}.

\begin{prop}\label{prop:upper}
In the notation of Section~\ref{sec:countsetup}, suppose that along
a sequence with $n\to\infty$ one has $T=f(s)\in K$,
$T\to E_*\in K$ and $h\to h_*$. Assume that at this choice of $s$
the real exterior estimate on $I_-$ holds in the form
\[
 \log\|T_{I_-}(z(t,w),T)\|\ge |I_-|L(T)-o(n)
\]
uniformly outside a set of volume $o(1)$ in $(-2,2)^k$. Then
\[
 \limsup Z_-\le V_{E_*}(h_*).
\]
For a fixed smooth nonnegative weight compactly supported in
$(-2,2)^k$ in place of $b$, the right side is multiplied by the
integral of that weight.
\end{prop}

\begin{proof}
For each fixed sufficiently small $u>0$,
\[
 \limsup_{n\to\infty}\sup_{y\in\T^{\mathfrak d}}
     \frac1m\log\|T_m(y\pm\ci u h,T)\|
       \le \mathcal L(E_*,u h_*).
\]
Indeed for any fixed length $l$ apply submultiplicativity to
consecutive $l$-blocks. Writing $a_q(y)=\log\|T_q(y\pm\ci uh,T)\|$,
average over all $l$ offsets and include unused starts by nonnegativity,
\[
 \frac{a_m(y)}m\le\frac1{ml}\sum_{j=0}^{m-l}a_l(y+j\omega)
        +\frac{2\cst l}m
 \le\frac1m\sum_{j=0}^{m-1}\frac{a_l(y+j\omega)}l+\frac{2\cst l}m.
\]
For this fixed $l$ the summand $a_l/l$ converges
uniformly to its value at the limiting parameters by continuity.
The orbit averages of the limiting continuous function converge
uniformly to the Haar mean by trigonometric approximation and
\eqref{eq:dc}, since for $q\in\Z^{\mathfrak d}\setminus\{0\}$
\[
 \left|\frac1m\sum_{j=0}^{m-1}\ee^{2\pi\ci q\cdot(y+j\omega)}\right|
 \le\frac{2}{m|1-\ee^{2\pi\ci q\cdot\omega}|}
 \le\frac{\cst |q|^\tau}m .
\]
Take the infimum over $l$ and use conjugation for
the other sign. This permits arbitrary real starting phases.

On the real line apply submultiplicativity to the full interval $I_-$ for each offset $r\in\{0,\ldots,m-1\}$, factoring $T_{I_-}$ into consecutive $m$-blocks starting at $j\in\mathcal J_-$ with $j\equiv r\pmod m$ together with two boundary remainders of length $<m$. Each remainder has log norm at most $\cst m$, so summing over $r=0,\ldots,m-1$ hits every $j\in\mathcal J_-$ exactly once and gives
\[
 \sum_{j\in\mathcal J_-}\log\|T_{[j,j+m)}(z(t,w),T)\|
 \ge m\log\|T_{I_-}(z(t,w),T)\|-\cst m^2.
\]
Dividing by $mN$ yields
\[
 \frac1{mN}\sum_{j\in\mathcal J_-}
    \log\|T_{[j,j+m)}(z(t,w),T)\|
 \ge \frac{\log\|T_{I_-}(z(t,w),T)\|}{N}-\frac{\cst m}{N}.
\]
Since $N=|I_-|-m+1$ and $m=o(n)$, this yields a lower bound
$L(T)-o(1)$ on the good set. Elsewhere the left side is nonnegative.
If $\mathcal E$ is the exceptional set, the integral is at least
$(L(T)-o(1))(1-\|b\|_\infty|\mathcal E|)=L(E_*)-o(1)$
by continuity and $|\mathcal E|=o(1)$.

At fixed $j,w$ use the strip inequality with $\psi(t)=b(t,w)$ for
the Robin determinant of the corresponding $m$-box along $z(t,w)$
at energy $T$. The real eigenvalues are simple, so a real determinant
zero has exactly the order of the vanishing of its single zero
factor $T-\lambda_i$. Average in the two shifts and over the $N$
starts, then integrate in $w$. The left side is $2\pi u Z_-$.
The term involving $\partial_t^2 b$ has modulus at most
$\cst(1+m^{-1})\|\partial_t^2 b\|_1\int_{-u}^u(u-|v|)\dd v
\le\cst_b u^2$ by the absolute logarithmic estimate.
In each of the three horizontal integrals Robin averaging replaces
the normalized log determinant by the normalized log norm up to
$O_b(1/m)$. Using both complex upper estimates and the real lower
estimate gives, at fixed $u$,
\[
 2\pi u Z_-\le2\mathcal L(E_*,u h_*)-2L(E_*)+\cst_b u^2+o(1).
\]
Dividing and taking the upper limit gives
\[
 \limsup Z_-\le
     \frac{\mathcal L(E_*,u h_*)-L(E_*)}{\pi u}+\cst_b u .
\]
Here $u$ was fixed until after the limit superior. Let $u\downarrow0$
and use $D_{h_*}^+\mathcal L(E_*,0)=\pi V_{E_*}(h_*)$ to cancel the factor $\pi$ in the denominator. The calculation is linear
in the weight, giving the stated version for general weights.
\end{proof}

In particular a second weight equal to one near the support of $b$
bounds the normalized total count in that neighborhood. The lower
estimate in the proposition is needed only on the selected real
slice. The argument does not require that the slice $s=0$ be
typical in the sampling box.

\section{Finite tests for all ranks and interior cuts}\label{sec:markers}

To obtain a lower crossing count we need many levels with spectral mass in the interior. A rank test based only on the first derivatives would discard jets whose higher derivatives supply independent rows. We therefore truncate the array of rows and control the error of that truncation before selecting the cuts.

\paragraph{Scale hierarchy guide.}
Use the parameters of Section~\ref{sec:countsetup} and denote
\(\mathcal Y=\log(1/\eta)=X^{D_{\rm sep}+1}\).
A test of the derivative array through order \(K=A_3\)
will provide a bound on the number of orthogonal trial vectors.
The lengths and logarithmic depths obey
\[
 X\ll\mathcal Y\ll A_0\ll A_1\ll A_2
 \ll l\asymp K^{1/2}\ll K\ll H\ll m<128n .
\]
For every fixed $D,\xi>0$,
\[
 \log(\mathcal Y^D A_2 l^{-\xi})
 =D(D_{\rm sep}+1)\log X+X^{\gamma_2}
    -(\xi/2)X^{\gamma_3}+O(1)\longrightarrow-\infty .
\]
A growth deficit at length \(l\) yields a trial
vector at logarithmic depth comparable with \(A_2\). We use
intervals of length comparable with \(m/A_1^2\) to place the cuts.

\subsection{The weights and their mass}

We allow all ranks in the tests, regardless of the rank of the
source. In this section let \(b\) denote the number of selected
rows, \(1\le b\le\mathfrak d\). For a raw derivative array \(G\)
denote its rows by
\[
 p_\lambda=(G_{\lambda+e_j})_{j=1}^{\mathfrak d},
                       \qquad p=p_0 .
\]
Fix a coordinate frame \(B\) with \(b\) columns and a list of
\(b\) derivative indices involving only these coordinates, starting
with the zero index. Let \(J\) be the corresponding tuple of
entries of \(G\), \(L_J\) the matrix of their rows and
\(D=L_JB\). Include a cutoff \(\chi(G_0,D)\) as in
\eqref{jet:law} taking values in \([0,1]\) together with a compactly
supported Lipschitz cutoff on \(L_J\) with finitely many polynomial
pieces. On the support of both we have
\[
 U_G=\ker L_J,\qquad
 P_G=\mathrm{Id}-L_J^{\mathsf t}(L_JL_J^{\mathsf t})^{-1} L_J ,
\]
where \(P_G\) is the orthogonal projection onto \(U_G\).
For any orthonormal frame \(\mathcal H_G\) of \(U_G\), we have \(\mathcal H_G\mathcal H_G^{\mathsf t}=P_G\) and \(\mathrm{Id}-P_G=L_J^{\mathsf t}(L_JL_J^{\mathsf t})^{-1}L_J\). Taking the Schur complement of \(\mathcal H_G^{\mathsf t}\mathcal H_G=\mathrm{Id}\) in the Gram matrix of \([B,\mathcal H_G]\) yields
\[
 \begin{aligned}
 |\det[B,\mathcal H_G]|^2
 &=\det\!\begin{pmatrix}B^{\mathsf t}B&B^{\mathsf t}\mathcal H_G\\
     \mathcal H_G^{\mathsf t}B&\mathrm{Id}\end{pmatrix}
  =\det\!\big(B^{\mathsf t}(\mathrm{Id}-P_G)B\big)\\
 &=\det\!\big(D^{\mathsf t}(L_JL_J^{\mathsf t})^{-1}D\big)
  =\frac{|\det D|^2}{\det(L_JL_J^{\mathsf t})}\ge c .
 \end{aligned}
\]

Take a fixed continuous piecewise affine function \(\phi\) on
\([0,\infty)\) equal to one through 1, zero from 2 onwards and
linear in between. Use also a fixed piecewise polynomial Lipschitz
cutoff in \(|p|^2\) equal to one on \(|p|\ge c_0\) and zero on
\(|p|\le c_0/2\). All cutoffs take values in \([0,1]\) and the fixed
compact supports and plateaus may be taken from countable lists.

For one piece of the covering in Lemma~\ref{lem:capentropy}
of rank \(b\), use the kernels \(U\) on that piece satisfying
\begin{align}
 &Z\in\Z^{1+\mathfrak d},\quad |q(Z)|\le512n,\quad |PZ|\le10,\quad
  \Delta_U(Z)\le\exp(-X^{D_{\rm sep}})\notag\\*
 &\hspace{4em}\Longrightarrow\qquad |q(Z)|\le\exp(X^\zeta).
 \label{eq:marker-height}
\end{align}
By the covering lemma there is a finite list of these kernels
whose orthogonal projections \(P_a\) approximate those of the
entire selected set to error \(\exp(-100K)\). Indeed take
radius \(\exp(-101K)\) in that lemma and choose one
representative in each occupied ball. The list has size at most
\(K^{\cst}\) for large \(n\). For \(b=\mathfrak d\) we can
always take the single zero projection, by the one-column lower
bound from the Diophantine condition.

Multiply the preceding cutoffs by
\[
 \phi\left(\ee^{10K}\max_{|\lambda|<K}
                    |p_\lambda P_G|_\infty\right)
 \phi\left(\ee^{50K}\min_a\|P_G-P_a\|_{\max}\right),
\]
using the largest absolute entry for the matrix norm. For an empty
list take the weight zero and extend it by zero outside the cutoff
supports. The list may depend on \(n\), while all the choices used
to define it apart from the height test and covering radius are
fixed. In particular \eqref{eq:marker-height} is imposed only in
choosing the list. It is never evaluated on a varying finite level.

Denote the resulting weight by \(W_{n,j}\), where \(j\) labels
the fixed choices. Use finitely many such weights to form
\[
              W_n(G)=1-\prod_j(1-W_{n,j}(G)).
\]
A level accepted by several tests still has weight at most one.
For any positive constituent the corresponding \(U_G\) satisfies
\begin{equation}\label{eq:marker-overlap}
 \#\{Z\in\Z^{1+\mathfrak d}: |q(Z)|\le512n,\ |PZ|\le 10,\
                 \Delta_{U_G}(Z)\le\ee^{-2X^{D_{\rm sep}}}\}
                  \le A_0 .
\end{equation}
In fact, positivity of the second factor gives a listed projector
$P_a$ with $\|P_G-P_a\|_{\max}\le2\ee^{-50K}$. For the indicated $Z$,
\[
 |(\mathrm{Id}-P_a)PZ|\le\Delta_{U_G}(Z)+10\mathfrak d\|P_G-P_a\|_{\max}
 \le\ee^{-2X^{D_{\rm sep}}}+\cst\ee^{-50K}\le\ee^{-X^{D_{\rm sep}}}.
\]
For each signed height $q$, the lifting vectors $p$ have all their
coordinates in intervals of length $20$ by $|q\omega-p|\le10$.
Hence \eqref{eq:marker-height} bounds the count by
$21^{\mathfrak d}(2\exp(X^\zeta)+1)=o(A_0)$.

\begin{lemma}\label{lem:markermass}
Let \(\mathcal A\) be a measurable set of sources on the fixed band
where the conditional total mass is bounded. Given \(\epsilon>0\),
one can use a sufficiently large finite menu of exponents as in
Lemma~\ref{lem:sparse} and finitely many tests so that
\[
 \limsup_{R\to\infty}\int_{\mathcal A}\mathbb E\left[
   \int_{|g(y,E)|\ge c_0}(1-W_n(F(y,E)))\dd\sigma_E(y)\right]
                          \dd\rho(x,E)<\epsilon .
\]
The expectation uses the uniform menu choice and the length
choice in Proposition~\ref{prop:source}.
\end{lemma}

\begin{proof}
The measure
\(\1_{\mathcal A}(x,E)\dd E\,\dd\sigma_E(x)\dd\sigma_E(y)\)
has marginal $\sigma_E(\{x:(x,E)\in\mathcal A\})\dd\rho(y,E)$,
bounded by a constant times $\dd\rho(y,E)$ and hence finite.
At rank \(b\) and \(|g(y,E)|\ge c_0\),
one can choose \(b\) standard coordinate vectors complementary
to the common kernel. Projecting every tensor slot onto these
coordinates along the kernel leaves the tensor values unchanged.
Consequently the rows obtained with derivative indices in the chosen
coordinates span the row space. Complete the nonzero energy row
to a basis using such indices. The resulting \(D\) is invertible
and all rows annihilate \(U_G\). By countable exhaustion the mass
missed by finitely many choices of the covering pieces and fixed
cutoff plateaus is arbitrarily small.

For each remaining pair a test with all fixed cutoffs equal to
one gives weight one whenever \eqref{eq:marker-height} holds at
its true kernel. Indeed the two arguments of $\phi$ are then zero
and at most $\ee^{50K-100K}<1$, respectively. At most
\(\mathfrak d-b\) entries of the menu can fail that height test
at any allowed length for all sufficiently large \(R\), by
Lemma~\ref{lem:sparse}. Indeed \(512n\le\exp(20R^\beta)\)
in the specified range. Write $\mu$ for the displayed product measure restricted to
$|g(y,E)|\ge c_0$, $\mathcal E$ for the omitted set in the
exhaustion and $J_0$ for the menu size. Tonelli's theorem and the
reverse Fatou inequality for functions bounded by one give
\[
 \limsup_{R\to\infty}\int\mathbb E(1-W_n(F(y,E)))\dd\mu
 \le\mu(\mathcal E)+\int_{\mathcal E^c}
       \limsup_{R\to\infty}\mathbb E(1-W_n(F(y,E)))\dd\mu
 \le\mu(\mathcal E)+\mathfrak d\,\mu(\mathrm{all})/J_0 .
\]
This permits the same draw at every pair.
This proves the claim by taking the menu sufficiently large.
\end{proof}

\begin{lemma}\label{lem:markerregularity}
Fix \(n\) and its weight. At every dyadic size \(q\ge H\) let
\(\mathcal F_i\) be the raw jet of the \(i\)-th ordered level
of the box with Fourier degree \(q^2\). The functions
\(W_n(\mathcal F_i)\) are Lipschitz at each fixed size and
\[
       \sum_i\int_{\T^{\mathfrak d}}|\nabla W_n(\mathcal F_i)|\dd y
                                                  \le q^{\cst}.
\]
Write \(s_{\rm jet}\) for the exponent \(s\) of
Lemma~\ref{jet:quantitative} and put \(d_{\rm jet}=s_{\rm jet}/100\).
In the coupling there, for any placement of depth at least
\(\sqrt q\), the weights differ from \(W_n(F)\) by at most
\(\exp(-q^{s_{\rm jet}/4}/2)\) when either energy is in the
band, outside an event of probability at most
\(\cst q^{\cst}\exp(-q^{d_{\rm jet}})\).
\end{lemma}

\begin{proof}
Simplicity gives smooth finite jets at real phases. The projection
is a rational function of the selected rows with denominator bounded
away from zero on the cutoff support. Hence the extended weights
are Lipschitz for each fixed size. The implicit differentiation
estimate following Lemma~\ref{jet:relative} gives rational formulas
of degrees \(O(K\deg P_{\rm char})\) in a level and the circle
variables through order \(K\). There are
\(O(K^{\mathfrak d})\) rows and at most \(K^{\cst}\) choices
in the minimum. Since \(K\le H^{d_{\rm jet}}\) for large \(n\),
the numbers and degrees of all formulas and comparisons are polynomial
in $q$, including the fixed finite product. In fact
$\log(K/H^{d_{\rm jet}})=X^{\gamma_3}-d_{\rm jet}X^{\gamma_4}+O(1)\to-\infty$. Lemma~\ref{jet:variation}
applies on each coordinate circle independently of the numerical
coefficients. Integration over the remaining coordinates proves the
first bound.

Apply Lemma~\ref{jet:relative} with parameter
\(\exp(-q^{d_{\rm jet}})\). The phase exception has the indicated
probability by the Haar marginal. Cauchy's inequality on the resulting
disc bounds every finite entry through order \(K\) by
\(\exp(\cst q^{2d_{\rm jet}})\), since the logarithmic cost is at
most \(\log(K!)+\cst K(q^{d_{\rm jet}}+\log q)\).
Lemma~\ref{jet:quantitative} controls the differences from the
true entries by \(\exp(-q^{s_{\rm jet}/4})\) on its good event.
When either constituent is positive, the two row matrices lie in
a common compact neighborhood of full rank. For these matrices $L,L'$, writing $S=LL^{\mathsf t}$ and $S'=L'(L')^{\mathsf t}$, we have $\|S-S'\|\le(\|L\|+\|L'\|)\|L-L'\|$ and
\[
 \|S^{-1}-(S')^{-1}\|
 \le\|S^{-1}\|\|S-S'\|\|(S')^{-1}\|\le\cst\|L-L'\|.
\]
Since $P'-P=(L-L')^{\mathsf t}S^{-1}L+(L')^{\mathsf t}(S^{-1}-(S')^{-1})L+(L')^{\mathsf t}(S')^{-1}(L-L')$, compactness of the full-rank set gives $\|P-P'\|\le\cst\|L-L'\|$.
For a finite row $p_\lambda$, its limiting counterpart $p'_\lambda$
and the two projectors $P,P'$, we obtain
\[
 \begin{aligned}
 |p_\lambda P-p'_\lambda P'|
 &\le |p_\lambda-p'_\lambda|+|p_\lambda|\|P-P'\|\\
 &\le\cst\exp(\cst q^{2d_{\rm jet}}-q^{s_{\rm jet}/4}).
 \end{aligned}
\]
Maxima and minima preserve uniform errors. Telescoping the fixed
product of factors in $[0,1]$ and using both slopes costs at most
$\cst\ee^{50K}$. Since $50K+\cst q^{2d_{\rm jet}}+\log\cst
=o(q^{s_{\rm jet}/4})$, this proves the asserted bound.
\end{proof}

\subsection{Densities with interior observation weights}

We need an upper bound at a center chosen by a finite level.
In particular the center need not be a differentiation point
of any limiting density. Fix one of the coordinate maps \(J\)
of dimension \(b\) above. Choose a cutoff
\(\chi^+\) as in \eqref{jet:law} equal to one on a neighborhood
of the support of its \(\chi\). For a standard dyadic box of
size \(q\) with Fourier degree \(q^2\), put
$\mathcal K_q=[q/4,3q/4]\cap\Z$ and let
\[
 f_q(t)\dd t=\frac1q\sum_i\int_{\T^{\mathfrak d}}
        \chi^+(\lambda_i,D_i)
        \sum_{q/4\le j\le3q/4}|u_i(j)|^2
                    \,\delta_{J_i}(\dd t)\dd y ,
 \qquad c_q=\#\mathcal K_q/q .
\]
Here the levels, jets and normalized eigenvectors are evaluated
at \(y\). The coarea formula gives absolute continuity.

\begin{lemma}\label{lem:interiordensity}
Let \(q_*=128n\). For any fixed \(D_1>0\), \(\varrho=\eta^{D_1}\)
and fixed \(\cst_1>0\), uniformly in \(t_*\in\R^b\),
\[
  \int_{|t-t_*|\le \cst_1\varrho} f_{q_*}(t)\dd t
                    \le \cst X^{\cst}\varrho^b .
\]
The exponent of \(X\) can be taken independent of \(D_1\).
\end{lemma}

\begin{proof}
There are constants \(a_1>0\) and \(\cst<\infty\) such that
\[
       \|f_q/c_q-p^{\chi^+}\|_1\le \cst\ee^{-q^{a_1}},
             \qquad \|f_q\|_\infty\le \cst q^{\cst}.
\]
For the first claim use the proof of Proposition~\ref{jet:density}
with the observation site chosen uniformly among the retained
sites. Changing the phase to the left endpoint gives precisely
the normalized law \(f_q/c_q\), since $1/(qc_q)=1/\#\mathcal K_q$.
Each depth is at least $q/4-1\ge\sqrt q$ for large $q$. The vector fields in the
proof of Lemma~\ref{jet:variation} can be multiplied by the sum
of the indicated diagonal projection entries, a rational function
of polynomial degree with values in \([0,1]\). Thus the variation
bound still costs only a power of \(q\). With mollifier radius
\(u=\exp(-q^{s_{\rm jet}/8})\), comparison of sizes \(q,2q\)
through Lemma~\ref{jet:quantitative} costs at most
\[
  \cst\big(q^{\cst}u+u^{-1}\exp(-q^{s_{\rm jet}/4})\big)
\]
in \(L^1\), including removal of both mollifiers. With $s=s_{\rm jet}$,
the two errors sum to at most $\cst\exp(-q^{s/8}/2)$ for large $q$,
since $q^{s/4}-q^{s/8}\ge q^{s/8}$. The successive dyadic bounds
have ratio $\exp(-(2^{s/8}-1)q^{s/8}/2)=o(1)$.
Summing and identifying the weak limit proves the claim.

For the second claim freeze all unused circle coordinates. On the support of \(\chi^+\) the Jacobian in the
remaining \(b\) variables is bounded away from zero. Each inverse
image is a nonsingular solution of \(b+1\) polynomial equations
in the energy and the \(b\) circle variables, given by the
characteristic equation and \(J_i=t\). Indeed clearing the
denominators from implicit differentiation and the Laurent
powers only uses nonzero factors at these points. Eliminating
the energy differential by simplicity leaves the Jacobian of
\(J_i\) up to invertible coordinate factors. All degrees are
polynomial in \(q\). The B\'ezout bound yields at most a polynomial
number of such points. This also follows in the presence of
other components by a generic perturbation preserving any
given finite list of simple zeros. Writing $\widehat y$ for the frozen
variables, the area formula gives, almost everywhere,
\[
 f_q(t)=\frac1q\int\sum_{i,\,y_B:\,J_i(y)=t,\ \chi^+>0}
      \frac{\chi^+(\lambda_i,D_i)\sum_{j\in\mathcal K_q}|u_i(j)|^2}
           {|\det D_i|}\dd\widehat y
 \le \cst q^{\cst}.
\]
Here $y_B$ denotes the selected coordinates, with the integral omitted if $b=\mathfrak d$.

Take a dyadic \(q'\asymp X^L\) with \(La_1>D_{\rm sep}+2\). Compare
\(f_{q_*}/c_{q_*}\) to \(f_{q'}/c_{q'}\) in \(L^1\) by the
first estimate. Since $c_{q_*}/c_{q'}=O(1)$, the second estimate gives
\[
 \begin{aligned}
 \int_{|t-t_*|\le\cst_1\varrho} f_{q_*}(t)\dd t
 &\le\cst (q')^{\cst}\varrho^b+\cst\ee^{-(q')^{a_1}},\\
 \varrho^{-b}\ee^{-(q')^{a_1}}
 &\le\exp(bD_1 X^{D_{\rm sep}+1}-cX^{La_1})=o(1).
 \end{aligned}
\]
Thus the power of $X$ depends on $L$ and the polynomial degree bound,
independently of $D_1$.
\end{proof}

\subsection{Trial vectors and cuts at the initial phase}

We work at all energies \(T\) in the compact band. Write \(\widetilde\lambda_i\)
for the ordered levels on \([0,m)\) with Fourier degree \(m^2\)
and fixed real endpoint additions in \([-1,1]\), including
Dirichlet ends. Tildes denote this approximation throughout
the argument. The same index without a tilde uses the true
sampling.

\begin{prop}\label{prop:trialcuts}
For every fixed \(D_{\rm exc}>0\), exclude a set of phases \(y\) of measure
at most \(\eta^{D_{\rm exc}}\), independently of the energy
and for the given endpoint additions. Suppose at a
remaining phase
\[
          \widetilde\lambda_i(y)=T,\qquad
                     W_n(\widetilde{\mathcal F}_i(y))>0 .
\]
For all sufficiently large \(n\) the map
\[
     v_0\longmapsto(H_y-T)v_0,\qquad
                 \operatorname{supp} v_0\subset[0,m),
\]
has at most \(A_1^2\) singular values at most \(\ee^{-A_3}\).
In fact this bounds the size of any orthonormal family in
the box with individual full-line residuals at most \(\ee^{-A_3}\).

Suppose also that the two ordered levels and their projections
extend simply and holomorphically to the complex ball of radius
\(c X\eta\) about \(y\), with projection norms at most two and
projection difference at most \(\cst\ee^{-cm^2}\). There exist
bonds \((a_0-1,a_0)\), \((b_0-1,b_0)\) in the strips
\[
 [d_0m/4,d_0m/2],\qquad [(1-d_0/2)m,(1-d_0/4)m]
\]
respectively. At every real \(y'\) with
\(|y'-y|\le \cst_2\eta\), for any fixed \(\cst_2\), all four entries
of the true normalized eigenvector \(u_i(y')\) have modulus
at most \(\exp(-m/A_2)\). With \(p_i(y')=\nabla\lambda_i(y')\)
we have
\[
 \left|\sum_{j=a_0}^{b_0-1}
      \big(\nabla v(y'+j\omega)-p_i(y')\big)|u_i(y')(j)|^2\right|
                                        \le\ee^{-4M_{\rm cut}} .
\]
\end{prop}

\begin{proof}
Take \(q_*=128n\) and the \(q_*\)-boxes at all starts
\(b'\in[-9q_*/16,-7q_*/16]\cap\Z\), including the centered
box. Their middle halves contain \([-3n,3n]\). Use their
standard squared-length Fourier approximations. Apply
Lemma~\ref{jet:relative} at physical phase \(y\) to the entire
list with the \(m\)-box, all pair differences and projection
entries. Choosing the parameter
\(\eta^{D_{\rm exc}+1}\) yields the stated exceptional measure, since
\[
 n^{\cst}\eta^{D_{\rm exc}+1}/\eta^{D_{\rm exc}}
 =\exp(\cst X-\mathcal Y)=o(1).
\]
The common radius is at least $n^{-\cst}\eta^{D_{\rm exc}+1}\ge
\eta^{D_2}$ for fixed $D_2>D_{\rm exc}+2$ and large $n$.

Let \(K_0\ge1\) orthonormal unit vectors as in the first
assertion be given. In each of the larger boxes denote by
\(Q_{b'}\) its spectral projection on
\(|\lambda-T|\le\ee^{-K/2}\), with \(K=A_3\). Fourier errors
are \(O(\ee^{-c q_*^2})\). For the trials $v_a$ and the coordinate
projection $\Pi$ onto $[0,m)$, the spectral theorem and
$\sum_a v_av_a^*\le\Pi$ give
\[
 \begin{aligned}
 \|(1-Q_{b'})v_a\|^2
 &\le\ee^K(\ee^{-K}+\cst\ee^{-cq_*^2})^2\le\cst\ee^{-K},\\
 \tr(Q_{b'}\Pi Q_{b'})&\ge\sum_a\|Q_{b'}v_a\|^2
 \ge(1-\cst\ee^{-K})K_0 .
 \end{aligned}
\]
Choose any positive constituent of \(W_n\).

\paragraph{Restoring an angular neighborhood.}
Use the trace on \([0,m)\) at the centered placement only.
Divide this interval into dyadic blocks of length
\(l\asymp K^{1/2}\). Each has trace at most \(2+o(1)\).
In fact, let \(u_k\) be a normalized eigenvector of the \(q_*\)-box in the window \(|\lambda_k-T|\le\ee^{-K/2}\), and let \(w_k\) solve the true recurrence at \(T\) on the length-\(l\) block with the same first two entries. With one-step transfer norms bounded by \(\ee^{\cst}\), the adjacent-pair difference at step \(r<l\) satisfies
\[
 \|U_{u_k}(r)-U_{w_k}(r)\|
 \le(\ee^{-K/2}+\cst\ee^{-cq_*^2})\sum_{s=0}^{r-1}\ee^{\cst s}
 \le\cst\ee^{\cst l-K/2},
\]
so \(\|u_k-w_k\|_{\ell^2}\le\cst\sqrt l\,\ee^{\cst l-K/2}\). If \(P_{\rm sol}\) denotes orthogonal projection onto the two-dimensional true solution space on the block, then \(\sum_k\|P_{\rm sol}u_k\|^2\le\tr P_{\rm sol}=2\) by Bessel's inequality, while
\[
 \sum_k\|(I-P_{\rm sol})u_k\|^2
 \le\sum_k\|u_k-w_k\|_{\ell^2}^2
 \le\cst q_*l\ee^{2\cst l-K}=o(1),
\]
since \(\tr Q_{b'}\le q_*\), \(l\asymp K^{1/2}\) and \(X=o(l)\).
Sites of projection diagonal below $q_*^{-3}$ contribute at most
$m q_*^{-3}=o(1)$. Thus at least
$((1-o(1))K_0-o(1))/(2+o(1))\ge cK_0$ blocks have a site $j_0$
where some individual eigenprojection in the window has diagonal
at least $q_*^{-3}/q_*=q_*^{-4}$. Retain a largest residue class of the
block indices modulo four and recenter length-\(l\) intervals
at the chosen sites. We get at least \(c' K_0\) disjoint
intervals \(J_0\) inside \([-l,m+l)\).

Use \(G=\widetilde{\mathcal F}_i(y)\) in the chosen test and let
\(U'=U_G\). Contraction of any tensor through order \(K\) in one
slot against a unit vector in \(U'\), with all other slots
coordinate vectors, has modulus at most \(\cst\ee^{-10K}\)
by positivity of the first factor involving \(P_G\).
For \(v_1\in\R^b\) put
\[
        \Delta=Bv_1,\qquad f_1(v_1)=\widetilde\lambda_i(y+Bv_1).
\]
For a sufficiently large fixed \(D_3>D_2\) and
\(|\Delta|,|\theta|\le \eta^{D_3}\), \(\theta\in U'+\ci U'\),
we have
\[
       |\widetilde\lambda_i(y+\Delta+\theta)-f_1|\le\ee^{-K}.
\]
Indeed through degree \(K\) every term of the difference
has a slot in \(U'+\ci U'\). By symmetry put it first.
The sum in degree \(j\) is bounded by
\(\cst\ee^{-10K}(2\sqrt{\mathfrak d})^j/j!\) by expansion in the other
slots. On the complex lines from $y$ through either argument,
Cauchy's bound gives the sum of the two tails as at most
\[
 \cst\sum_{j>K}(2\eta^{D_3-D_2})^j
 \le\cst \exp(-(K+1)((D_3-D_2)\mathcal Y-\log 2))=O(\ee^{-2K}).
\]

Every selected centered-box level at this complex phase is
therefore within \(\ee^{-K/3}\) of \(f_1\), by
\eqref{jet:relbound}, since $(11/10)\ee^{-K/2}+\ee^{-K}<\ee^{-K/3}$.
For its projection the entrywise bound gives Hilbert--Schmidt norm
at most $11/10$ times its norm at the real center, hence operator
norm at most two. Its chosen diagonal
has modulus at least $q_*^{-4}/2$. Normalize the column
at \(j_0\) to a unit adjacent pair at \(j_0,j_0-1\).
Both half-transfers of \(J_0\) at energy \(f_1\) send it
to vectors of norm \(O(q_*^4)\). Indeed the column norm is at most two while its adjacent pair has
norm at least $q_*^{-4}/2$. Telescoping the transfers over at most
$l$ sites costs at most
$\cst q_*^4\ee^{\cst l}(\ee^{-K/3}+\ee^{-c q_*^2})=o(1)$,
since $l+\log q_*=o(K)$.
For the two half-transfers \(A_\pm\) and the unit
adjacent pair \(u\) the determinant-one inequality yields
\[
 \|A_+A_-^{-1}\|
    =\|A_+[u,v]\operatorname{adj}(A_-[u,v])\|
    \le\|A_+u\|\|A_-\|+\|A_+\|\|A_-u\|,
\]
where $v$ completes $u$ to a unitary pair. Indeed the first and
second rows of the adjugate have norms $\|A_-v\|$ and $\|A_-u\|$.
The half-lengths are $l/2+O(1)$, so the log norm on the right is
at most $(l/2)L(f_1)+O(l^{1-\xi}+\log q_*+l\eta^{D_3})$ by the
uniform transfer upper bound. Since $\log q_*=o(l)$, this yields
\[
    l^{-1}\log\|T_{J_0}(y+\Delta+\theta,f_1)\|
                  \le L(f_1)-L_0/4
\]
with \(L_0>0\) a common lower bound on the enlarged band.

On each complex line in a real unit direction in \(U'\),
apply three circles to scalar unit coefficients with radii
\(\eta^{D_3},2\mathcal Y^{-6},\mathcal Y^{-3}\). At the outer radius the
normalized upper error over \(L(f_1)\) is at most
\(\cst(l^{-\xi}+\mathcal Y^{-3})\) by the complex phase estimate
in Lemma~\ref{lem:deviations}. Here \(f_1\) is real and
lies on the compact enlargement for all the allowed \(\Delta\).
The weight of the inner bound is
\[
 \frac{\log(\mathcal Y^{3}/2)}
 {D_3\mathcal Y-3\log\mathcal Y}
 \ge c\frac{\log\mathcal Y}{\mathcal Y},
 \qquad l^{-\xi}+\mathcal Y^{-3}=o(\log\mathcal Y/\mathcal Y).
\]
Taking the supremum over coefficients yields, for all
real \(\theta\in U'\) of length at most \(2\mathcal Y^{-6}\),
\[
   l^{-1}\log\|T_{J_0}(y+\Delta+\theta,f_1)\|
                         \le L(f_1)-c'\log \mathcal Y/\mathcal Y .
\]
For \(b=\mathfrak d\) this is just the original bound at \(\theta=0\)
and integration in \(\theta\) uses unit mass on the zero space.

At each of these parameters take independent uniform endpoint
shifts on \(J_0\). Between logarithmic depths \(A_2\) and
\(\cst' l\) the averaged log determinant at
\(f_1+\ci\ee^{-u}\) drops by at least \(c l\log \mathcal Y/\mathcal Y\).
Indeed on a fixed symmetric interval $[f_1-R,f_1+R]$ enclosing
the spectra and $\operatorname{supp}\nu$, the function
$g(t)=\tfrac12\log((t-f_1)^2+\ee^{-2A_2})$ has variation
$2(g(f_1+R)-g(f_1))=2A_2+O(1)$. By
Lemma~\ref{lem:discrepancy}, integration by parts and \eqref{eq:thouless},
\[
 \sum_i g(\lambda_i)\ge l\int g\dd\nu-\cst(1+A_2)l^{1-\xi}
 \ge lL(f_1)-o(l\log\mathcal Y/\mathcal Y).
\]
At the final depth the real determinant is a bounded boundary
coefficient of the transfer and replacing the energy costs
\(O(l\exp(\cst l-\cst' l))\) in absolute value before the
logarithm. Choose $\cst'$ large. Since $L(f_1)\ge L_0$,
with the same endpoints,
\[
 \begin{aligned}
 |D_{J_0}(f_1+\ci\ee^{-\cst'l})|
 &\le 2\|T_{J_0}(f_1)\|+\cst l\ee^{(\cst-\cst')l}\\
 &\le 3\exp(lL(f_1)-c'l\log\mathcal Y/\mathcal Y).
 \end{aligned}
\]
Here $l\log\mathcal Y/\mathcal Y\to\infty$, so the constant factor
does not affect the stated drop after reducing $c$. With $d_i=|\lambda_i-f_1|$
the drop per level is
\[
 0\le\tfrac12\log\frac{d_i^2+\ee^{-2A_2}}{d_i^2+\ee^{-2\cst'l}}
 \le\cst'l,\qquad
 \tfrac12\log(1+\ee^{-2A_2}/d_i^2)\le\tfrac12\ee^{-A_2}
 \quad(d_i>\ee^{-A_2/2}).
\]
Thus the expected number in $W=[f_1-\ee^{-A_2/2},f_1+\ee^{-A_2/2}]$
is at least $(cl\log\mathcal Y/\mathcal Y-l\ee^{-A_2}/2)/(\cst'l)$.
At either end $a$, fix the other shift. For the increasing levels
in the shift $t$ at $a$, interlacing makes the swept intervals
disjoint up to endpoints. Hence
\[
 \frac12\int_{-1}^1\sum_{\lambda_i(t)\in W}|u_i(t;a)|^2\dd t
 =\frac12\sum_i|W\cap[\lambda_i(-1),\lambda_i(1)]|\le |W|/2
\]
by Hellmann--Feynman. After zero extension the squared residual \(r_i^2=\|(H-f_1)u_i\|^2\) satisfies \(r_i^2\le 2d_i^2+4\sum_{a\ {\rm end}}|u_i(a)|^2\), accounting for both the endpoint shifts and the exterior bonds. Writing \(N_W=\#\{i:\lambda_i\in W\}\), we have
\[
 \mathbb E\sum_{\lambda_i\in W}r_i^2
 \le 2l\ee^{-A_2}+4\ee^{-A_2/2}
 =o\!\left(\ee^{-A_2/4}\,\mathbb E N_W\right),
\]
since \(\mathbb E N_W\ge c'\log\mathcal Y/\mathcal Y\). Thus \(\mathbb E\sum_{\lambda_i\in W}(\ee^{-A_2/4}-r_i^2)>0\), so some choice of endpoint shifts and some level \(\lambda_i\in W\) in \(J_0\) satisfy \(r_i\le\ee^{-A_2/8}\). These vectors are orthogonal
by disjointness. Let \(w_*=\ee^{-A_2/16}\).

\paragraph{Counting in the selected coordinates.}
For \(\theta\in U'\) real with \(|\theta|\le\mathcal Y^{-6}\)
take \(|v_1|_\infty\le\varrho=\eta^{D_1}\) with \(D_1\)
sufficiently large after \(D_3\) and the derivative indices in
the fixed tests. At every such parameter the projection onto
\(|\lambda-f_1(v_1)|\le w_*\) of each \(q_*\)-box has middle
trace at least \(cK_0\). Indeed its middle half contains all
the trial supports and the squared projection loss per trial
bounded by $\ee^{A_2/8}(\ee^{-A_2/8}+\cst\ee^{-c q_*^2})^2
=O(\ee^{-A_2/8})$, including the Fourier error.

For fixed \(\theta\), compare all these finite levels with
\(f_1(v_1)\) in the \(b\) coordinate variables \(v_1\).
The shifted boxes and the reference are trigonometric
polynomial pencils of size and degree polynomial in \(n\)
in those variables. Apply Lemma~\ref{jet:relative} with
parameter \(n^{-\cst}\varrho^b\) for a sufficiently large fixed
exponent. Outside a set of volume at most \(n^{-10}\varrho^b\)
the differences of the derivatives used in \(J,D\) are
bounded by \((n/\varrho)^{\cst}w_*\) for each counted level,
by Cauchy's inequalities. The comparison uses only derivatives
in the chosen coordinates. Indeed
\[
 \log\big((n/\varrho)^{\cst}w_*/\varrho\big)
 =\cst X+(\cst+1)D_1\mathcal Y-A_2/16\longrightarrow-\infty .
\]
The bounds are uniform in \(\theta,y\)
by the coefficient independence of the relative estimate. The
exceptional set can be defined by failure of the derivative
comparisons themselves.

At zero the reference has precisely the selected \(m\)-level
coordinates \(t_*=J(G)\) and bounded derivative matrix \(D\).
The estimates on the disc of radius \(\eta^{D_2}\) bound the
next derivatives by \(\eta^{-\cst}\) with an exponent independent
of \(D_1\). Writing $J_{\rm ref}$ for the selected reference coordinates,
\[
 \|\nabla_{v_1}J_{\rm ref}(v_1)-D\|\le\cst\varrho\eta^{-\cst}=o(1),
 \qquad |J_{\rm ref}(v_1)-t_*|\le(\|D\|+o(1))\sqrt b\,\varrho .
\]
Thus \(\chi^+=1\) and \(|J-t_*|\le\cst\varrho\) for the counted levels
off the exception. The lower bound on their middle trace holds
on the retained set at every placement.

The parametrizations of the left-endpoint phases
\[
                y+b'\omega+Bv_1+\theta
\]
have total multiplicity at most \(A_0\) modulo the torus.
Indeed differences from one preimage specify integer columns
of height \(O(n)\) bounded by \(512n\), with image length
at most \(10\) and distance to \(U'\) at most
\(2\sqrt b\varrho<\exp(-2X^{D_{\rm sep}})\). Indeed two preimages $(b'_i,v_i,\theta_i)$, $i=1,2$, give
\[
 (b'_1-b'_2)\omega-p=B(v_2-v_1)+\theta_2-\theta_1,\qquad p\in\Z^{\mathfrak d}.
\]
The left side has length at most $2\sqrt b\,\varrho+2\mathcal Y^{-6}$,
and $\theta_2-\theta_1\in U'$. With the first preimage fixed, the
column determines the other start and both parameters uniquely by
invertibility of $[B,\mathcal H_G]$. Apply \eqref{eq:marker-overlap}.
The parametrizations have Jacobian bounded below. The $q_*/8+1$
starts cancel the normalization $1/q_*$ up to a constant, and the
retained volume per start is at least
\[
 \big((2\varrho)^b-n^{-10}\varrho^b\big)
 \operatorname{vol}_{\mathfrak d-b}\{|\theta|\le\mathcal Y^{-6}\}
 \ge c\varrho^b\mathcal Y^{-6(\mathfrak d-b)} .
\]
Integrating the lower trace bound and summing over starts yields
\[
   c K_0 \varrho^b \mathcal Y^{-6(\mathfrak d-b)}
       \le A_0 \int_{|t-t_*|\le\cst\varrho}f_{q_*}(t)\dd t
       \le \cst A_0 X^{\cst}\varrho^b
\]
by Lemma~\ref{lem:interiordensity}. Since
\(A_0X^D=o(A_1)\) for every fixed \(D>0\), we obtain
\(K_0\le A_1^2\) uniformly over the fixed finite list.
Taking right singular vectors proves the assertion on singular
values.

\paragraph{The cuts.}
Partition each of the two strips in the statement into
\(A_1^2+1\) disjoint intervals of comparable lengths.
On either side one interval \(J'\) contains no full-line
unit trial of residual at most \(\ee^{-K}\) at \((y,T)\).
Otherwise disjoint support would violate the bound just
proved. Write \(l'=|J'|\asymp m/A_1^2\), with constants
depending on \(d_0\).

For the restriction to \(J'\) of the \(m\)-box potential draw independent uniform endpoint shifts in \([-1,1]\), and set \(W=[T-\ee^{-8K},T+\ee^{-8K}]\). For each end \(a\) with the other shift fixed, Hellmann--Feynman and rank-one interlacing yield
\[
 \frac12\int_{-1}^{1}\sum_{\lambda_i(t)\in W}|u_i(t;a)|^2\dd t
 =\frac12\sum_i|W\cap[\lambda_i(-1),\lambda_i(1)]|
 \le\frac{|W|}{2}=\ee^{-8K}.
\]
Averaging over the other shift and summing both ends gives \(\mathbb E\sum_{\lambda_i\in W}\sum_{a\ {\rm end}}|u_i(a)|^2\le2\ee^{-8K}\). Choose shifts with this sum at most \(\ee^{-5K}\). Any level in \(W\) would supply a forbidden unit trial by zero extension, with full-line residual bounded by
\[
 \ee^{-8K}+\Big(2\sum_{a\ {\rm end}}|u_i(a)|^2\Big)^{1/2}+\cst\ee^{-cm^2}
 \le\cst(\ee^{-8K}+\ee^{-5K/2}+\ee^{-cm^2})<\ee^{-K},
\]
including the endpoint shifts, exterior bonds and Fourier error. For these shifts the log absolute determinant
at \(T\) is at least
\[
         l'L(T)-\cst(1+K)(l')^{1-\xi}=l'L(T)-o(l')
\]
by clipping below at depth \(8K\), Lemma~\ref{lem:discrepancy}
and \eqref{eq:thouless}. Here \(K=n^{o(1)}\) and
\(l'=n^{1-o(1)}\).

For either of the two sites of the middle bond of \(J'\),
the Green coefficients to both ends have modulus at most
\(\ee^{-c l'}\). Indeed the cofactor from the left end
to such a site is up to sign the determinant strictly to
its right, with the right endpoint shift. Its log modulus is at most \((l'/2)L(T)+o(l')\) by Lemma~\ref{lem:upper} and the bounded boundary data. Replacing the true potential by \(v^{[m]}\) changes each entry of this matrix of size \(\le l'\) by \(O(\ee^{-cm^2})\), so telescoping the determinant column by column and applying Hadamard's inequality costs at most
\[
 \cst l'\ee^{\cst l'-cm^2}=o\!\left(\ee^{(l'/2)L(T)}\right),
\]
since \(l'\le m=o(m^2)\). The left determinant yields the other cofactor. For a middle site \(j\) and either end \(a\), Cramer's rule gives
\[
 |G_{J'}(j,a)|\le\exp\big(-(l'/2)L(T)+o(l')\big)\le\ee^{-cl'} .
\]
The restriction solves the equation with forcing at the two ends
only, each term of modulus at most $1+1$ from the missing neighbor
and the diagonal change. Hence the modulus is at most
$4\ee^{-cl'}\le\ee^{-c'l'}$ on both sites. Use these middle bonds for
the indicated cuts.

For any of the four sites the corresponding diagonal entry
of the approximate projection thus has modulus at most
\(2\ee^{-2c'l'}\) on radius \(\eta^{D_2}\) about \(y\), by
\eqref{jet:relbound}. It has modulus at most two on the
ball of radius \(cX\eta\) by hypothesis. On complex lines
through the center apply Hadamard's three-circles theorem with intermediate
radius \((1+\cst_2)\eta\) and outer radius \(cX\eta/2\).
The inner weight is
\[
   \frac{\log(cX/(2+2\cst_2))}
        {\log(c X\eta^{1-D_2}/2)}
                 \ge c''\log X/\mathcal Y .
\]
Since
\[
 \frac{m/A_2}{l'\log X/\mathcal Y}
 \le\cst\frac{A_1^2\mathcal Y}{A_2\log X}
 =\exp(2X^{\gamma_1}-X^{\gamma_2}+O(\log X))=o(1),
\]
the log modulus is at most $\log 2-2c'c''l'\log X/\mathcal Y\le-4m/A_2$.
The projection comparison at each real point gives
$|u_i(y')(j)|^2\le\ee^{-4m/A_2}+\cst\ee^{-cm^2}\le\ee^{-2m/A_2}$.

Finally at any such real \(y'\) choose a real normalized eigenvector
\(u=u_i(y')\) and,
for one phase coordinate, put \(\dot u=(\partial\Pi_i)u\)
for the true projection \(\Pi_i\). The coordinate disc of radius
$c X\eta/2$ at $y'$ lies inside the given ball since $\cst_2<cX/2$.
Cauchy's bound gives $\|\dot u\|\le 4/(cX\eta)$. Differentiating the
eigenprojection equation gives on the box
\[
    (H_{[0,m)}(y')-\lambda_i(y'))\dot u
              =-(\partial H_{[0,m)}(y')-\partial\lambda_i(y'))u .
\]
For the summation over $[a_0,b_0)$ define
$W_j=u(j)\dot u(j+1)-\dot u(j)u(j+1)$. Subtracting
the equation for $u$ multiplied by $\dot u$ from that for $\dot u$ multiplied by $u$ yields the discrete Green identity
\[
 \sum_{j=a_0}^{b_0-1}\big(\partial\lambda_i-\partial H_{jj}\big)u(j)^2
       =\sum_{j=a_0}^{b_0-1}(W_j-W_{j-1})
       = W_{b_0-1}-W_{a_0-1}.
\]
Here $H_{jj}$ denotes the diagonal of the true box at $y'$. Each boundary Wronskian is bounded by $2\ee^{-m/A_2}\|\dot u\|$.
The ratio to $\ee^{-4M_{\rm cut}}$ is at most
\[
 \frac{\cst}{X}\exp\big(\mathcal Y-(1-4/A_2)m/A_2\big)=o(1),
\]
since $\mathcal Y=o(m/A_2)$.
The \(\mathfrak d\) coordinate estimates prove the last assertion.
\end{proof}

\section{Conditional laws and exact angular crossings}

Averaging a thin neighborhood of the plane \(U\) will give a count
on the plane itself. We first estimate the number of finite levels
that cannot be followed through the required change of phase.
A comparison of conditional laws then yields the normalization of
the count before this change.

\paragraph{Scale hierarchy guide.}
Use the parameters of Section~\ref{sec:countsetup}. Denote the
exponent of \eqref{eq:discr} by \(\beta_{\rm dis}\) and fix
\[
 0<\epsilon_0<\beta_{\rm dis}/(100(1+\mathfrak d)^4),\qquad r_*=n^{-\epsilon_0}.
\]
The angular averaging radius \(r_*\) satisfies
\[
 r_{\rm ref}\ll\eta<X\eta\ll r_*\ll\exp(-\cst X^\alpha).
\]
Here $\ll$ denotes a ratio tending to zero. Indeed
\[
 \log(X\eta/r_*)=\log X-X^{D_{\rm sep}+1}+\epsilon_0X\to-\infty,
 \qquad -\epsilon_0 X+\cst X^\alpha\to-\infty .
\]
The normal width is \(\eta\). We use a continuation radius of
order \(X\eta\) to adjust the finite levels. In the estimates for
conditional laws, \(H^{d_{\rm jet}}\gg X^2\) gives errors smaller
than every inverse power of \(n\), while any fixed power of \(H\)
is \(n^{o(1)}\).

\subsection{Continuation of individual levels}

\begin{lemma}\label{lem:sheet}
Consider the connected box of length \(m\) with either the original
sampling or its Fourier approximation \(v^{[m]}\), allowing real
endpoint additions in \([-1,1]\). At real phase \(y\), call an
ordered level good if it extends as a simple holomorphic eigenvalue
to the complex Euclidean ball of radius \(\zeta\) about \(y\)
with spectral projection \(\Pi\) satisfying
\[
             \|\Pi(y+z)-\Pi(y)\|\le\e\qquad (|z|<\zeta).
\]
For \(0<\e\le1/4\) and all sufficiently small \(\zeta>0\),
\[
 \int_{\T^{\mathfrak d}}\#\{i:\ i\text{ is not good at }y\}\dd y
                  \le\cst m^2\zeta\e^{-2}.
\]
The constants are independent of the endpoint additions. The
same bound therefore holds in their average.
\end{lemma}

\begin{proof}
Fix a real unit vector \(a\). On the line \(y+ta\) write \(J(t)\)
for the matrix. Its norm is uniformly bounded on \(|t|<4b_0\)
for a fixed $b_0>0$. Write $P_t(w)=\det(w-J(t))$ and $\Delta_J(t)$
for its discriminant. At a real central root $\lambda_i(0)$ the adjugate
is $P'_0(\lambda_i(0))\Pi_i(0)$ and has a corner entry of modulus one.
Since $\|\Pi_i(0)\|=1$, we have
\[
 |\Delta_J(0)|=\prod_i|P'_0(\lambda_i(0))|\ge1,\qquad
 |\Delta_J(t)|=\prod_{i<j}|\lambda_i(t)-\lambda_j(t)|^2
 \le\cst^{m(m-1)} .
\]
The roots in the last product are listed pointwise. Choose $3b_0<R<4b_0$
avoiding zeros on the circle. Listing the zeros $a_j$ with multiplicity,
Jensen's formula gives
\[
 \begin{aligned}
 \#\{j:|a_j|<2b_0\}\log(3/2)
 &\le\sum_{|a_j|<R}\log\frac R{|a_j|}\\
 &=\frac1{2\pi}\int_0^{2\pi}\log|\Delta_J(R\ee^{\ci\theta})|\dd\theta
       -\log|\Delta_J(0)|\le\cst m^2 .
 \end{aligned}
\]

Use real centers at spacing \(\zeta\) covering \([-b_0,b_0]\)
by their radius-\(\zeta\) intervals, with complex discs of radius
$8\zeta$ in $|t|<2b_0$. A point belongs to at most $1+16\zeta/\zeta=17$
discs by projection onto the real axis. In each
disc punctured at the discriminant zeros take loops based at its
real center, one going out to each puncture, circling it once and
returning, chosen to generate the fundamental group. Discard each
label that joins a multiple root along any of the chosen outgoing
paths. At a puncture \(t_*\), a cluster of size \(k>1\) contributes
at least $k-1$ to the discriminant order. Indeed, around the multiple
root $w_*$ take $|w-w_*|=C_*|t-t_*|^{1/k}$.
For $C_*$ sufficiently large and then $t$ close enough to $t_*$,
\[
 |P_t(w)-P_{t_*}(w)|\le C|t-t_*|
 < cC_*^k |t-t_*|\le |P_{t_*}(w)|.
\]
Rouch\'e's theorem puts all $k$ cluster roots inside. Their contribution is
\[
 \prod_{1\le i<j\le k}|\lambda_i(t)-\lambda_j(t)|^2
 =O\big(|t-t_*|^{(2/k)\binom k2}\big)=O(|t-t_*|^{k-1}).
\]
The orders add over clusters. Since $k\le2(k-1)$, the total number of
discarded disc-label pairs is at most $34\sum_{|a_j|<2b_0}1\le\cst m^2$.
The remaining labels are
fixed by the generating loops. They are single-valued and extend
simply at each puncture by the chosen paths.

On such a disc use the holomorphic eigenvector \(u\) with first coordinate one given by the recurrence. Since \(\partial_{\bar t}u=0\), we have \(\partial_t\log\|u\|^2=(u^*u')/\|u\|^2\), and differentiating in \(\bar t\) gives
\[
 A(t)=\frac{\|u\wedge u'\|^2}{\|u\|^4}
 =\frac{\|u\|^2\|u'\|^2-|u^*u'|^2}{\|u\|^4}
 =\partial_t\partial_{\bar t}\log\|u\|^2
 =\tfrac12\Delta\log\|u\|,
\]
where \(\Delta=4\partial_t\partial_{\bar t}\) is the real two-dimensional Laplacian.
We claim the sum of the integrals of \(A\) over the remaining
disc-label pairs is \(\le\cst m^2\). For a standard circular
complex Gaussian vector \(Z\) form the holomorphic determinant
\[
          D_Z(t)=\det[Z,J(t)Z,\ldots,J(t)^{m-1}Z].
\]
By Hadamard's inequality its modulus is at most $\prod_{j=0}^{m-1}(\cst^j\|Z\|)=\|Z\|^m\cst^{m(m-1)/2}$. In a real orthonormal eigenbasis of \(J(0)\), the coordinates \(\xi_1,\ldots,\xi_m\) of \(Z\) are i.i.d.\ standard circular complex Gaussians, and the Vandermonde factorization gives
\[
 |D_Z(0)|
 =\prod_{1\le i<j\le m}|\lambda_j(0)-\lambda_i(0)|
  \prod_{i=1}^m|\xi_i|
 =|\Delta_J(0)|^{1/2}\prod_{i=1}^m|\xi_i|.
\]
Since \(|\Delta_J(0)|\ge1\), \(\mathbb E|\log|\xi_i||=\int_0^\infty 2r\ee^{-r^2}|\log r|\dd r<\infty\) and \(\mathbb E\log^+\|Z\|\le\frac12\log\mathbb E(1+\|Z\|^2)=\frac12\log(1+m)\) by Jensen's inequality, writing \(N_Z\) for the zero count in \(|t|<2b_0\) yields
\[
 \log(3/2)\,\mathbb E N_Z
 \le\cst m^2+m\mathbb E\log^+\|Z\|-\mathbb E\log|D_Z(0)|
 \le\cst m^2+\tfrac m2\log(1+m)+m\mathbb E|\log|\xi_1||
 \le\cst' m^2 .
\]

Locally in a given disc the rows \(u^t\) of all remaining labels
can be completed to a holomorphic invertible matrix since they
are left eigenvectors for distinct simple roots. Multiplication
on the left factors \(u^t Z\) out of each corresponding row of
the determinant, since $u^tJ^j Z=\lambda^j u^tZ$.
Their zero counts thus add with multiplicities
within the bound for \(D_Z\). The expected zero measure of
\(u^t Z\) is \(A(t)\dd^2t/\pi\), by applying
\(\Delta/(2\pi)\) to
\(\mathbb E\log|u^t Z|=\log\|u\|+\mathrm{const}\).
This identity holds against compactly supported smooth tests by
the Gaussian logarithmic moment bound. The claimed estimate
follows by bounded overlap of the discs.

Write \(I_A\) for the integral on one disc. If it is smaller
than an absolute constant then
\[
                 \sup_{\text{half disc}} A\le\cst I_A/\zeta^2 .
\]
Indeed, away from zeros, subharmonicity of $\log\|u\wedge u'\|$ gives
\[
 \Delta\log A\ge-4\Delta\log\|u\|=-8A,\qquad
 \Delta A=A\Delta\log A+A|\nabla\log A|^2\ge-8A^2 .
\]
At zeros $\Delta A\ge0$ by minimality. Maximize $R^2 A$ with
\(R\) the distance to the boundary of the concentric disc of
radius \(7\zeta\). At a maximizer \(t_0\) with \(A_*=A(t_0)>0\)
the disc of radius \(R/2\) has \(A\le4A_*\). Apply the submean
inequality to \(A+32 A_*^2|t-t_0|^2\) there at radius
\(d_1=\min(R/2,1/(8\sqrt{A_*}))\). This yields
\[
 A_*\le I_A/(\pi d_1^2)+32A_*^2d_1^2
      \le I_A/(\pi d_1^2)+A_*/2 .
\]
The second radius would give $I_A\ge\pi A_*d_1^2/2=\pi/128$.
Otherwise $R^2 A_*\le8I_A/\pi$ and the boundary distance on the
half disc is at least $3\zeta$, proving the estimate.

The number of pairs discarded for $I_A>c\e^2$ is at most $(c\e^2)^{-1}\sum I_A\le\cst m^2\e^{-2}$.
On each remaining half disc the line of
$u$ stays within $\cst\sqrt c\e$ of its position at the real center.
Along a radial segment choose a unit
representative, initially real, whose derivative is orthogonal to
it in the Hermitian inner product. Indeed, along the segment
parametrized by arc length $\ell$, let $w=u/\|u\|$ with initial sign
chosen real. Then $w^*\dot w$ is purely imaginary. For
$v(\ell)=w(\ell)\exp(-\int_0^\ell w^*\dot w\dd s)$ we have
$v^*\dot v=0$ and
\[
 \|\dot v\|^2
 =\|(\mathrm{Id}-ww^*)\dot w\|^2
 =\frac{\|u\|^2\|\dot u\|^2-|u^*\dot u|^2}{\|u\|^4}=A .
\]
For this representative $v$ and its initial value $v_0$,
put $d=\|v-v_0\|\le4\zeta\sup\sqrt A\le\cst\sqrt c\e$. Then
\[
 |v^tv-1|\le2d,\qquad
 \left\|\frac{vv^t}{v^tv}-v_0v_0^t\right\|
 \le\frac{\|vv^t-v_0v_0^t\|+|1-v^tv|}{1-2d}
 \le\frac{4d}{1-2d}.
\]
Choose $c$ so this is at most $\e/2$. The disc of radius $2\zeta$
about any real point of the central radius-$\zeta$ interval lies
in the half disc, so the projection differs from its value at that
point by at most $\e$. Along the real segment the index of
the continued eigenvalue is preserved by simplicity.

In particular, if \(P_k(a)\) denotes the homogeneous Taylor term
of degree \(k\) of the projection at a real phase evaluated on \(a\),
the bounds
\[
                 \|P_k(a)\|\le\e(2\zeta)^{-k},\qquad k\ge1,
\]
hold along the covered real segment except for a total length
\(O(m^2\e^{-2}\zeta)\) summed over the labels. Use these countable
coefficient tests for measurability. For the failure count $N_a(y)$,
translation invariance gives
\[
 2b_0\int N_a(y)\dd y
 =\int\int_{-b_0}^{b_0}N_a(y+ta)\dd t\dd y
 \le\cst m^2\e^{-2}\zeta .
\]
Average over normalized sphere measure. By Markov's inequality the
phase and counting measure where more than half the directions fail
is at most $2\int\!\int N_a(y)\dd y\dd a$.

By homogeneity the bounds then hold on a subset of the real unit
ball of fixed positive volume. For a scalar polynomial of degree
\(k\) bounded by one on such a set, the supremum on the complex
unit polydisc is \(\le\cst^k\). To see this, on a subset of a
real coordinate interval of fixed positive length take \(k+1\) ordered points \(x_0<\cdots<x_k\) with \(x_{\ell+1}-x_\ell\ge c/k\). For each \(0\le j\le k\),
\[
 \prod_{\ell\ne j}|x_j-x_\ell|
 \ge\prod_{\ell=0}^{j-1}(j-\ell)\frac ck
    \prod_{\ell=j+1}^k(\ell-j)\frac ck
 =\Big(\frac ck\Big)^k j!(k-j)! .
\]
For \(|z|\le1\) the numerators satisfy \(\prod_{\ell\ne j}|z-x_\ell|\le 2^k\), so the sum of absolute interpolation coefficients is at most
\[
 \Big(\frac{2k}c\Big)^k\sum_{j=0}^k\frac1{j!(k-j)!}
 =\Big(\frac{2k}c\Big)^k\frac{1}{k!}\sum_{j=0}^k\binom kj
 =\frac{(4k/c)^k}{k!}\le\Big(\frac{4\ee}c\Big)^k.
\]
In successive coordinates
retain base points where the fiber has at least a fixed positive
length, leaving a set of base points of fixed positive measure by
Fubini. Iterating proves the assertion. Apply it to each scalar
pairing of \(P_k\) between complex unit vectors to obtain
\(\|P_k\|\le\e(\cst/\zeta)^k\) on the complex unit polydisc.

For $\cst c'\le1/2$ we have
$\sum_{k\ge1}\|P_k(z)\|\le\e\sum_{k\ge1}(\cst c')^k\le\e$
on $|z|\le c'\zeta$. The sum including the constant term is holomorphic.
The projection
identities, trace one and commutation with the matrix persist by
analytic continuation. The eigenvalue on its range is the trace
of the matrix times the projection. It is simple since the
invariant complement cannot have the same eigenvalue, by the
one-dimensional geometric eigenspace from the recurrence. These
extension conditions are measurable also for varying real endpoint
parameters. One can test normal convergence of the homogeneous
Taylor series on smaller closed balls of rational radii and the
norm bound on a countable dense set. Rescaling \(\zeta\) by a
fixed factor proves the lemma.
\end{proof}

\paragraph{Passage to the true sampling.}
On a ball of good continuation for a cutoff level the derivative
of the characteristic polynomial in energy at this level has
modulus at least \(1/2\). Indeed the adjugate equals this derivative
times the projection and its corner entry has modulus one also
at complex phases. For $m\ge2$, writing $\lambda$ for the chosen
root and $C$ for an upper bound on all gaps, we have
\[
 \tfrac12\le\prod_{j:\lambda_j\ne\lambda}|\lambda-\lambda_j|
 \le C^{m-2}\min_{\lambda_j\ne\lambda}|\lambda-\lambda_j|.
\]
Thus the separation is at least $\ee^{-C_1m}$. For
$|w-\lambda|=r=\ee^{-C_2m}$ with $C_2$ sufficiently large,
\[
 \prod_{\lambda_j\ne\lambda}|w-\lambda_j|
 \ge\tfrac12(1-r\ee^{C_1m})^{m-1}\ge\tfrac14 .
\]
For $m=1$ the product is empty. The adjugate entries are bounded
by $\ee^{\cst m}$ by Hadamard's inequality. The cutoff resolvent
$R_0$ on the circle thus has norm at most $4m\ee^{\cst m}/r\le\ee^{C_3m}$.
For the perturbation \(V\) to the true sampling, \(\|V\|\le\cst\ee^{-cm^2}\), so \(\|R_0V\|<1/2\). By the resolvent identity \(R-R_0=R_0VR=R_0V(1-R_0V)^{-1}R_0\),
\[
 \|R-R_0\|\le2\|R_0\|^2\|V\|,
 \qquad \|\Pi-\Pi_0\|\le r\sup_{|w-\lambda|=r}\|R-R_0\|\le\cst\ee^{-c'm^2}.
\]
Since \(\Pi,\Pi_0\) vary continuously from \(V=0\) with \(\|\Pi-\Pi_0\|<1\), both have rank one. Writing \(M=\lambda\Pi-\lambda_0\Pi_0=\frac1{2\pi\ci}\int_{|w-\lambda|=r}w(R-R_0)\dd w\), we have \(\|M\|\le\cst\ee^{-c'm^2}\), and since \(\operatorname{rank}(\Pi-\Pi_0)\le2\),
\[
 |\lambda-\lambda_0|
 =|\tr M+\lambda_0\tr(\Pi_0-\Pi)|
 \le2\|M\|+2|\lambda_0|\|\Pi-\Pi_0\|
 \le\cst\ee^{-c'm^2}.
\]
The selected root is holomorphic
by local uniqueness. Its real ordered index agrees with the cutoff
index by Weyl's inequality and the real gap.

\subsection{Conditional comparison at the observation site}

Use the dual norm \(\|\cdot\|_{\rm Lip^*}\) of the Lipschitz
norm including the supremum on the product of phase and the
velocity ball. Fix a smooth function \(0\le\chi\le1\) of
velocity, zero on \(|p|\le c_0/8\) and one on \(|p|\ge c_0/4\).
For \(D=W_n\) or \(D=1\) put
\[
 J^D_T(\dd y,\dd p)=D(F(y,T))\chi(g(y,T))
                         \sigma_T(\dd y)\delta_{g(y,T)}(\dd p).
\]
For a box of length \(q\) using \(v^{[q]}\) take a placement
\(l\), so \(y\) is the phase at site zero on \([-l,q-1-l]\).
Write \(a_i\) for the squared eigenvector weight there,
\(p_i=\nabla\lambda_i\) and \(D_i=D(\mathcal F_i)\).
The finite law \(J^D_{q,l,T}\) is defined by
\[
 J^D_{q,l,T}\dd T=
 \int_{\T^{\mathfrak d}}\sum_i a_i(y)D_i(y)\chi(p_i(y))
       \delta_{(y,p_i(y))}\delta_{\lambda_i(y)}(\dd T)\dd y .
\]
We use coarea on the regular support for its density in \(T\).
Endpoint additions are held fixed in these definitions. We use
\(D=W_n\) only for Dirichlet conditions.

\paragraph{Variation in energy.}
For dyadic \(q\ge H\) the positive measure
\[
 \Gamma_{q,l}(\dd T)=\cst\int_{\T^{\mathfrak d}}\sum_i
 (1+|\nabla a_i|+|\nabla D_i|+|\nabla^2\lambda_i|)
                 \delta_{\lambda_i(y)}(\dd T)\dd y
\]
has mass \(\le\cst q^{\cst}\), uniformly in the placement. For
the weights use Lemmas~\ref{jet:variation} and
\ref{lem:markerregularity}. For the Hessians, each directional
second derivative in a unit direction of the sum of the \(j\)
largest levels is bounded below by \(-\cst j\). Indeed the sum is
the maximum of the traces on fixed orthonormal \(j\)-frames, all
with this lower derivative bound by the uniform second derivative
bound on the matrix. Adding a common quadratic makes each trace
convex on lifted lines. For the sum $S_j$ and unit direction $a$,
periodicity gives
\[
 \int|\partial_a^2 S_j|=2\int(\partial_a^2 S_j)_-\le2\cst j,\qquad
 \int|\partial_a^2(S_j-S_{j-1})|\le4\cst j .
\]
Polarize using $2\partial_i\partial_j=\partial_{e_i+e_j}^2-
\partial_{e_i}^2-\partial_{e_j}^2$ and sum over levels.

The distributional derivative in \(T\) of every evaluation of
\(J^D_{q,l,T}\) against a test of Lipschitz norm at most one is
dominated in total variation by \(\Gamma_{q,l}\) with the indicated
constant chosen sufficiently large. In fact set
\[
 Z_i=\chi(p_i)p_i/|p_i|^2
\]
with zero extension near zero. For smooth tests \(\Theta(y,p)\)
and \(\varphi(T)\), integrate the divergence in \(y\) of
\(a_iD_i Z_i\Theta(y,p_i)\varphi(\lambda_i)\). Since $Z_i\cdot p_i=\chi(p_i)$,
\[
 -\int\varphi'(T)\langle J^D_{q,l,T},\Theta\rangle\dd T
 =\sum_i\int\varphi(\lambda_i)
 \operatorname{div}_y(a_iD_i Z_i\Theta(y,p_i))\dd y .
\]
Here $|\nabla Z_i|\le\cst|\nabla^2\lambda_i|$ and
$|\nabla_y(\Theta(y,p_i))|\le\|\Theta\|_{\rm Lip}(1+|\nabla^2\lambda_i|)$.
The product rule bounds the right side by
$\|\Theta\|_{\rm Lip}\int|\varphi|\dd\Gamma_{q,l}$.
This also works with
Lipschitz factors by weak differentiation. Using a countable
uniformly dense family of smooth approximants with uniformly
bounded Lipschitz norms, we obtain off a common null set of
endpoints
\[
 \|J^D_{q,l,T_1}-J^D_{q,l,T_2}\|_{\rm Lip^*}
                 \le\Gamma_{q,l}([T_1,T_2])\qquad(T_1<T_2).
\]
Here we used the one-dimensional variation inequality at Lebesgue
points of each evaluation. In particular smoothing by a probability
kernel in energy of radius \(u\) costs at most \(\cst q^{\cst}u\)
in the integral of the dual norm, since for $0\le s\le u$,
\[
 \int_\R\Gamma_{q,l}([T,T+s])\dd T
 =\int|[z-s,z]|\dd\Gamma_{q,l}(z)
 =s\Gamma_{q,l}(\R),
\]
with the same bound for negative translations of size $s$.

\paragraph{Interior placements.}
For the Dirichlet box and \(l\) at distance at least \(\sqrt q\)
from both endpoints we have
\begin{equation}\label{eq:interior-law}
 \int_{\mathcal I}\|J^D_{q,l,T}-J^D_T\|_{\rm Lip^*}\dd T
                    \le \cst\exp(-c q^{d_{\rm jet}}).
\end{equation}
To verify this, freeze the marker of size \(n\) at all dyadic
lengths from \(q\) upwards. Work first on a compact enlargement
of \(\mathcal I\) inside the positive interval. Smooth in energy
at width \(u=\exp(-q^{d_{\rm jet}}/4)\) with a rescaled fixed
smooth compactly supported probability kernel. For coupled labels with common observation phase \(y\), energies \(E_1,E_2\), velocities \(p_1,p_2\) and weights \(D_1,D_2\in[0,1]\), testing against \(\Theta(y,p)\) with \(\|\Theta\|_{\rm Lip}\le1\) gives
\[
 \begin{aligned}
 &\int_\R\big|D_1\chi(p_1)\Theta(y,p_1)\phi_u(T-E_1)
            -D_2\chi(p_2)\Theta(y,p_2)\phi_u(T-E_2)\big|\dd T\\
 &\quad\le\cst\big(|p_1-p_2|+|D_1-D_2|\big)\|\phi_u\|_1
          +\|\phi_u(\cdot-E_1)-\phi_u(\cdot-E_2)\|_1\\
 &\quad\le\cst\big(|p_1-p_2|+|D_1-D_2|+|E_1-E_2|/u\big),
 \end{aligned}
\]
using \(\|\phi_u\|_1=1\) and \(\|\phi_u(\cdot-E_1)-\phi_u(\cdot-E_2)\|_1\le|E_1-E_2|\|\phi'\|_1/u\). The observation
weights are already incorporated in the coupling. If neither
energy is in the enlargement there is no contribution on
\(\mathcal I\). Lemmas~\ref{jet:quantitative} and
\ref{lem:markerregularity} thus give error
\(O(\exp(-c q^{d_{\rm jet}}))\) when comparing the smoothed
finite law with the smoothed limiting law.

Compare \(q\) and a centered \(2q\) by using this same smoothing
and the common limiting law. Removing the mollifiers for both
finite laws costs \(O(q^{\cst}u)\). Since $q^{\cst}u\le\exp(-q^{d_{\rm jet}}/8)$ for large $q$,
the sum of the successive integrated errors is bounded by
$\cst\sum_{j\ge0}\exp(-c(2^jq)^{d_{\rm jet}})
\le2\cst\exp(-cq^{d_{\rm jet}})$ by the decreasing ratios. To identify the limit, one
can telescope each scalar evaluation on a countable dense family.
The coupling gives weak convergence against continuous energy
tests, so the scalar limits are the evaluations of \(J^D_T\)
almost everywhere. Taking the common supremum using the sum of
the successive dual errors yields the asserted estimate.

\begin{lemma}\label{lem:moveweight}
There are compact sets \(K\subset\mathcal I\) of regular energies
with arbitrarily small omitted \(\nu\)-mass such that for all
sufficiently large dyadic \(n\), all \(E,T\in K\) and both
\(D=W_n,1\),
\[
 \|J^D_T-J^D_E\|_{\rm Lip^*}\le 2n^{-10}+2n^2|T-E| .
\]
In particular the difference tends uniformly to zero for
\(|T-E|\le\cst\eta_0\).
\end{lemma}

\begin{proof}
For the centered \(H\)-box the preceding comparison yields error
at most \(\exp(-X^{D_{\rm sep}+3})\le n^{-10}\) pointwise for
almost every energy eventually, also for the marked law,
by Markov's inequality and dyadic summation. Indeed the exceptional
length is bounded by
\[
 \cst\exp(X^{D_{\rm sep}+3}-cH^{d_{\rm jet}})\le n^{-2},
\]
since $\log H^{d_{\rm jet}}=d_{\rm jet}X^{\gamma_4}+O(1)\gg\log X$.
We keep the stronger estimate for tests supported near an
angular plane at the same energy. The variation majorant has mass
\(O(H^{\cst})=n^{o(1)}\). By the weak maximal inequality for finite
measures and the same summation, at almost every \(E\) eventually
\[
 \sup_{u>0}\frac{\Gamma_{H,H/2}([E-u,E+u])}{2u}\le n^2 .
\]
The exceptional length here is at most $\cst H^{\cst}/n^2=n^{-2+o(1)}$.
Writing $d=|T-E|$, the two comparison errors and the variation
between endpoints sum to at most
$2n^{-10}+\Gamma_{H,H/2}([E-d,E+d])\le2n^{-10}+2dn^2$.
The starting thresholds can be made uniform on compact subsets
of the regular energies with arbitrarily small loss by
Corollary~\ref{jet:dos}, regularity at \(\nu\)-almost every energy
and inner regularity. All fixed lists here are prescribed before
the energy exclusions.
\end{proof}

\paragraph{The unmarked comparison near an endpoint.}
For \(D=1\) we also need placements of the \(m\)-box at arbitrary
depths with Dirichlet or averaged Robin conditions. At distance
at least \(H\) from both ends compare to the centered Dirichlet
\(H\)-box. Otherwise retain the nearer end at its original distance
with the same addition and take the box of length \(4H\) extending
inwards with Dirichlet condition at the other end. Denote this
short conditional law by \(J^{\rm short}_T\). Uniformly in the
endpoint parameters we have for some \(a_1>0\)
\begin{equation}\label{eq:boundary-law}
 \int_{\mathcal I}
 \|J^1_{m,l,T}-J^{\rm short}_T\|_{\rm Lip^*}\dd T
              \le \cst n^{\cst}\exp(-H^{a_1}).
\end{equation}
Indeed the resolvent proof of Lemma~\ref{jet:coupling} at scale
\(H\) yields an energy coupling with tolerance
\(\delta_1=\exp(-H^{a_2})\) and failure probability at most
\(\delta_1\) on the enlarged interval, for some \(a_2>0\).
One common cut is used on each side where the endpoints differ.
Such a side has room of length \(\gtrsim H\) in both boxes.
At a shared endpoint the restrictions already agree before Fourier
approximation. In the resolvent identity the two Fourier errors
are at most \(\cst\exp(-cH^2)\) in matrix norm. The estimates
are independent of the length beyond the common cuts.

For any pair of levels of the two boxes put \(F_1=\lambda_i-\lambda'_j\).
Write $F_c=\max(-\delta_1,\min(F_1,\delta_1))$.
Integration by parts and the Hessian bound give
\[
 \int_{|F_1|\le\delta_1}|\nabla F_1|^2\dd y
 =-\int F_c\Delta F_1\dd y\le\delta_1\int|\Delta F_1|\dd y\le\cst n\delta_1 .
\]
The gradient vanishes almost everywhere on either clipping level.
There are at most $4mH$ pairs. Bounding their conditional probabilities
by one and applying Cauchy--Schwarz gives mean velocity error on the good
event at most $(4mH\cst n\delta_1)^{1/2}$. Smoothing at
$u=\delta_1^{1/10}$ yields combined error bounded by
\[
 \cst n^{\cst}(\delta_1+\sqrt{\delta_1}+\delta_1/u+u)
 \le\cst' n^{\cst}\exp(-H^{a_2}/10),
\]
including removal of both mollifiers. This suffices with $0<a_1<a_2$.

For averaged Robin conditions integrate the dual errors and the
positive majorants in the two parameters before applying Markov.
The coarea formulas with cutoff give versions simultaneously
measurable in the parameters and energy by local inverse charts.
In particular the relevant error is the mean of the dual norms.
For normalized Robin law $\dd P_{\rm R}(\zeta)$ and errors $e_l(T,\zeta)$
in the last comparison, Markov's inequality gives
\[
 \left|\left\{T\in\mathcal I:\max_l\int e_l(T,\zeta)\dd P_{\rm R}(\zeta)
                       >\ee^{-X^{D_{\rm sep}+3}}\right\}\right|
 \le\cst m n^{\cst}\exp(X^{D_{\rm sep}+3}-H^{a_1}) .
\]
Thus no intersection over all endpoint additions is needed. Both comparisons have pointwise error
smaller than \(\exp(-X^{D_{\rm sep}+3})\), eventually for
almost every energy, simultaneously for all indicated placements
and the centered short law. For the Robin comparison the pointwise
bound here is on the averaged error. Indeed the list of placements
has polynomial size in \(n\), absorbed by the exponential estimates
under Markov and dyadic summation. We can make these thresholds
uniform by further restriction of \(K\) with arbitrarily small loss.

\subsection{Averaging near the angular plane}

Let \(r_v=\mathfrak d-k\) and let \(\mathcal B_U\) be an
orthonormal frame of \(U^\perp\). Choose nonnegative smooth
probability kernels \(\kappa,\psi\) compactly supported in the
open unit balls of \(\R^{r_v},\R^k\), respectively. Both can be
taken radial. Use the rescalings
\[
 \kappa_\eta(u)=\eta^{-r_v}\kappa(u/\eta),\qquad
 \psi_*(v)=r_*^{-k}\psi(v/r_*).
\]
The periodic kernel
\[
 \mathcal K_U(y)=\sum_{\ell\in\Z^{\mathfrak d}}
   \kappa_\eta(\mathcal B_U^{\mathsf t}(y-\ell))
   \psi_*(\mathcal H_U^{\mathsf t}(y-\ell))
\]
has mass one, since unfolding the translates and using the
orthogonal frame $[\mathcal B_U,\mathcal H_U]$ gives
$\int_{\T^{\mathfrak d}}\mathcal K_U=\int\kappa_\eta\int\psi_*=1$.
Let \(M(p)\) be nonnegative with a fixed Lipschitz
norm bound, supported on \(|h\cdot p|\ge c_0/2\).
Differentiation in $y$ costs at most $\cst(\eta^{-1}+r_*^{-1})$
in addition to the amplitude $\eta^{-r_v}r_*^{-k}$. Hence the
finite-law comparisons at the same energy cost at most
\[
 \cst\eta^{-r_v-1}r_*^{-k-1}\ee^{-X^{D_{\rm sep}+3}}
 =\cst\exp((r_v+1)\mathcal Y+(k+1)\epsilon_0X-X^{D_{\rm sep}+3})=o(1).
\]
We use Lemma~\ref{lem:moveweight} only after removing the kernel.

For a short law \(J\) at \(T\), including the centered marked law
and the unmarked endpoint laws, let
\[
 F_2(z)=\int\mathcal K_U(y-z)M(p)\dd J(y,p).
\]
We prove, uniformly in the frames, \(T\in\mathcal I\),
endpoint additions, placements, tests and \(N\ge n^{1/2}\),
\begin{equation}\label{eq:short-discrepancy}
 \sup_z\left|\frac1N\sum_{j=0}^{N-1}F_2(z+j\omega)
                        -\int M\dd J\right|=o(1),
 \qquad \int M\dd J\le H^{\cst}.
\end{equation}
In particular, the bounds in \eqref{eq:short-discrepancy} pass to the Robin averages. For the
proof we count transverse roots along just one angular coordinate.
The other coordinates are frozen before the discrepancy estimate.
No factor \(\eta^{-1}\) will enter that estimate.

\emph{Reduction to transverse roots.}
Let \(q\) be the length of the short box, \(H\le q\le4H\).
Use the level data \(a_i,p_i,D_i\) at the observation phase.
Define \(G_h(p)=M(p)/|h\cdot p|\), extended by zero where the
denominator vanishes. The functions \(G_h\) are uniformly bounded
and Lipschitz. The velocity cutoff \(\chi\) equals one on the
support of \(M\). With \(z\) lifted to the unit cube, fix
\(|u|\le1\) in \(\R^{r_v}\) and \(|v'|\le1\) in \(\R^{k-1}\)
and set
\[
 y(t)=z+\eta\mathcal B_Uu+r_*\mathcal H'_U v'+th .
\]
For the fixed \(u,v'\), let
\begin{equation}\label{eq:short-sum}
 B(z)=
 \sum_{\substack{|t|\le r_*,\,i:\ \lambda_i(y(t))=T\\
                  |h\cdot p_i(y(t))|\ge c_0/2}}
 a_i(y(t))D_i(y(t))G_h(p_i(y(t)))\psi(t/r_*,v').
\end{equation}
The change of variable from \(t\) to the level on its regular
part gives exactly
\[
 F_2(z)=r_*^{-1}\int \kappa(u)\int_{|v'|\le1} B(z)\dd v'\dd u.
\]
Indeed $\partial_t\lambda_i=h\cdot p_i$, and the change of variables yields
\[
 \frac{\eta^{r_v}r_*^{k-1}}{\eta^{r_v}r_*^k}
 \frac{M(p_i)}{|\partial_t\lambda_i|}=r_*^{-1}G_h(p_i).
\]
The formula holds at every \(T\) for the coarea
representative, by the implicit function theorem in each patch with
nonzero angular derivative. Lifting the finite laws periodically
accounts for all the integer translates of the kernel.
When \(k=1\) the inner integral means evaluation at the absent
coordinate. We show that \(B\) has discrepancy \(o(r_*)\) for
the prescribed translates, uniformly in \(u,v'\).

\emph{A polynomial approximation on bounded lifts.}
Replace the trigonometric diagonal of the short matrix by a real
polynomial in the lifted observation phase of degree \(H^{\cst}\).
For any fixed large \(A\) the error can be made smaller than
\(\exp(-H^A)\) on a complex neighborhood of fixed width of
\([-4,5]^{\mathfrak d}\), with the exponent of the degree depending
on \(A\). Indeed the Fourier frequencies are \(O(H^2)\) and their
number is polynomial in $H$. With $L=\lceil H^{A+4}\rceil$,
the Taylor remainders sum to at most
\[
 H^{\cst}\ee^{\cst H^2}\frac{(\cst H^2)^{L+1}}{(L+1)!}
 \le H^{\cst}\ee^{\cst H^2}
       \left(\frac{\ee\cst H^2}{L+1}\right)^{L+1}<\ee^{-H^A}.
\]
The site shifts enter only the coefficients as unit phases.
Retain the real endpoint additions and the unit hopping.
Use hats for the data of this polynomial matrix.

At every real point in the lift both short matrices have gaps at
least \(\exp(-\cst H)\). Their entries are bounded and the unit corner
cofactor implies that the derivative of the monic characteristic
polynomial at each root has modulus at least one. The product of
all the other gaps except one is at most \(\exp(\cst H)\).
On complex phase balls of radius \(\exp(-\cst' H)\) with
\(\cst'\) sufficiently large, each real root therefore has a simple
continuation. Indeed the diagonal derivatives are bounded on a
smaller fixed strip by the Fourier bounds and Cauchy's estimate.
On a circle of radius one quarter of the real gap lower bound
about the original root the real resolvent has norm at most four
times the reciprocal of that bound. Writing $g=\exp(-\cst H)$ for the gap bound,
$4\cst(g^{-1})(\ee^{-\cst' H}+\ee^{-H^A})<1/2$ for large $H$,
so both resolvents have norm at most $8/g$ on the circle throughout
the ball by the Neumann series. Riesz integration gives projection norms
at most two and
\[
 \|\widehat\Pi_i-\Pi_i\|\le (g/4)(8/g)^2\ee^{-H^A}=16g^{-1}\ee^{-H^A}.
\]
The same integral with the spectral parameter inserted and the
rank-two trace bound give level errors at most $\exp(-H^A+\cst'' H)$.

The marker uses derivatives through order \(K=A_3\le H\).
Cauchy's bounds for derivatives up to \(K+2\) cost at most
$\exp(\cst H^2)$, since
$\log((K+2)!)+(K+2)(\cst'H+\log 2)=O(H^2)$
on the half-radius balls. At real phases all the required entries, their
first derivatives and the Hessians of levels are thus bounded by
\(\exp(H^3)\). The corresponding differences are bounded by
\(\exp(-H^A/2)\) for large \(A\). On these ranges the marker
has Lipschitz constant at most \(\exp(H^4)\). In fact the fixed
compact cutoffs keep the selected projection formulas away from
singular denominators whenever the constituent is nonzero. Their
derivatives are uniformly bounded there, contraction against
the other rows costs at most \(\cst\exp(H^3)\) and the two
piecewise linear slopes cost at most \(\exp(60K)\) together.
Maxima and minima preserve uniform errors. If the second argument lies outside the fixed support while
the first lies inside it, an exterior cutoff vanishing at the second
argument controls the difference across the boundary.
The boundary cutoff estimates apply with \(D=1\) as well.

Take \(A>10\). In the sums with the continuous weights each
nonzero term corresponds to a simple root in the other model
at distance at most \(\exp(-H^A/3)\) with the same ordered index
and speed at least $c_0/3$. Indeed put $d=\exp(-H^A/3)$.
For the partner level minus $T$, denoted by $f$, at the original
root $t_0$ we have $|f(t_0)|\le\exp(-H^A/2)$. On $|t-t_0|\le2d$
the derivative differs from the original speed by at most
$\exp(-H^A/2)+2d\exp(H^3)=o(1)$. With $\sigma$ its constant sign,
\[
 \pm\sigma f(t_0\pm d)\ge(c_0/3)d-\exp(-H^A/2)>0 .
\]
Continuity and strict monotonicity give a unique root. The roots are away from the endpoints
\(\pm r_*\) by a fixed multiple of \(r_*\) on the support of
\(\psi\). The correspondence on nonzero terms from either
side gives disjoint pairs, allowing the partner to have zero
weight. Two possible partners would contradict strict monotonicity
for that index on the doubled neighborhood. The same proof pairs
all roots of speed at least \(c_0/2\) on \([-1,1]\) with roots
of the polynomial model on \([-2,2]\), in the direction from the
original to the polynomial model.

At fixed lifted \(z\) the latter transverse roots are simple roots of
\[
 P(z,t)=\det(T-\widehat H_q(y(t))),
\]
where \(\widehat H_q\) denotes the polynomial matrix. This is a
polynomial of degree \(H^{\cst}\). If it vanishes identically in
\(t\) there are no transverse roots, by simplicity of each real
Jacobi level. Otherwise the degree bounds the number of such roots.
The number of paired terms is therefore at most \(H^{\cst}\).
For each pair the evaluation at the moved root costs at most
$\cst(1+r_*^{-1})\exp(H^4+H^3-H^A/3)$ by the derivative
and marker bounds, while the fixed-point model change costs
$O(\exp(H^4-H^A/2))$. Thus the error in \eqref{eq:short-sum} divided
by $r_*$ is bounded by
\[
 \exp\big(O(\log H)+2\epsilon_0 X+H^5-H^A/3\big)=o(1).
\]
Here the cutoff on angular speed may always be relaxed to
\(c_0/3\) because \(G_h\) vanishes below \(c_0/2\). The root
count for the original levels on \([-1,1]\) also yields
\(\int M\dd J\le H^{\cst}\) by integrating along lines parallel
to \(h\) in the unit phase cube, subdividing into a bounded
number of unit segments. For each segment the same lift argument
applies with its initial point in the cube and frozen offsets zero.

\emph{Counting weighted roots on a grid.}
For fixed \(v'\) approximate the nonnegative function
\(G_h(p)\psi(\sigma,v')\) on a velocity cube times \([-1,1]\)
by its tensor product Bernstein polynomial of coordinate degrees
\(\lceil n^{6\epsilon_0}\rceil\), first extending \(G_h\) to
the cube by nearest point projection to the closed velocity ball.
Both sets of short velocities lie inside the ball by the
Hellmann--Feynman formula and the uniform margin in its radius.
For the rescaled Lipschitz function $f$ on the unit cube, write
$B_L f(x)=\mathbb E f(Y/L)$ with independent binomials
$Y_j$ of parameters $L=\lceil n^{6\epsilon_0}\rceil,x_j$. Then
\[
 |B_L f(x)-f(x)|\le\cst\left(\sum_j x_j(1-x_j)/L\right)^{1/2}
 \le\cst\sqrt{(\mathfrak d+1)/(4L)}=O(n^{-3\epsilon_0}).
\]
Its range lies in a fixed interval \([0,\cst]\). At roots of the
polynomial model with \(|t|\le r_*\) and speed at least \(c_0/3\)
use this polynomial at \(\sigma=t/r_*\), keeping the factors
\(\widehat a_i,\widehat D_i\). The error in the sum is
\(O(H^{\cst}n^{-3\epsilon_0})=o(r_*)\).

For a fixed threshold \(\lambda\in[0,\cst]\), count the selected
real roots with the new weight above \(\lambda\). At \(P(z,t)=0\)
the inequalities for this count are Boolean combinations of
sign tests on at most \(H^{\cst}\) real polynomials of degrees
at most \(H^{\cst}n^{6\epsilon_0}\) in \(z,t\). In fact the
cofactor formula gives \(\widehat a_i\) and implicit differentiation
yields the jet as rational functions of the phase and the energy
evaluated at \(T\), with denominators powers of the nonzero energy
derivative. The degree bound through order \(K\) is polynomial
in \(H\) by the implicit differentiation estimate following
Lemma~\ref{jet:relative}. The formula and sign counts of
Lemma~\ref{lem:markerregularity} then apply to the same tests on
these rational functions. In particular the list of projections
in the marker was fixed before the phase varied. The Bernstein
polynomial uses only the velocity coordinates with a common
denominator and the rescaled \(t\), so clearing denominators costs
at most the additional degree factor \(O(n^{6\epsilon_0})\).
Include the interval and speed constraints. These tests do not
require distinguishing the ordered level indices since the energy
at a real root determines the unique level.

If \(P\) is the zero polynomial the count is zero. Otherwise
factor \(P\) in \(\R[z,t]\), keeping multiplicities. Outside the
zeros of factors depending only on \(z\), a simple root comes
from a factor of multiplicity one. For every distinct irreducible
factor of positive \(t\)-degree take its leading coefficient and
its discriminant in \(t\). Take also the pairwise Sylvester
resultants of these factors and their resultants with the test
polynomials, omitting a test on a factor when the factor divides it,
in which case the test polynomial vanishes on that factor.
All the retained polynomials in \(z\) are nonzero by characteristic
zero and Gauss's lemma over \(\R(z)\). There are \(H^{\cst}\)
of them with degrees at most \(H^{\cst}n^{6\epsilon_0}\), since
one side of each resultant has degree at most \(H^{\cst}\) and
the resultant is homogeneous in the two coefficient lists
separately with the opposite degrees. On a closed cube avoiding
these zeros each factor has constant real root count with its
real roots continuous in order. No two such roots meet and all
test signs are constant on each of them. Hence the threshold
count is constant on that cube.

Partition the unit cube into \(Q^{\mathfrak d}\) cubes with
\[
 Q=\left\lceil n^{\beta_{\rm dis}/(4\mathfrak d)}\right\rceil .
\]
The polynomial grid estimate in Lemma~\ref{lem:quad} bounds the
total volume of the cubes whose closures meet any listed zero by
\(H^{\cst}n^{6\mathfrak d\epsilon_0}/Q\). Their frequency along
the orbit costs at most this volume plus
\(\cst Q^{\mathfrak d}N^{-\beta_{\rm dis}}\) by \eqref{eq:discr},
using half-open cubes. The threshold count is bounded by
\(H^{\cst}\) everywhere. The same box discrepancy on the remaining
cubes and the identity $\sum_i w_i=\int_0^{\cst}\#\{i:w_i>\lambda\}\dd\lambda$
for the selected weights $0\le w_i\le\cst$ therefore give
an error in the weighted sum at most
\[
 H^{\cst}\left(
 n^{6\mathfrak d\epsilon_0}/Q+
 Q^{\mathfrak d}N^{-\beta_{\rm dis}}\right)=o(r_*) .
\]
Indeed $H^{\cst}=n^{o(1)}$ and
\[
 \frac{n^{6\mathfrak d\epsilon_0}}{Qr_*}
 \le n^{(6\mathfrak d+1)\epsilon_0-\beta_{\rm dis}/(4\mathfrak d)},\qquad
 \frac{Q^{\mathfrak d}N^{-\beta_{\rm dis}}}{r_*}
 \le2^{\mathfrak d}n^{\epsilon_0-\beta_{\rm dis}/4}.
\]
Both exponents are strictly negative by the choice of $\epsilon_0$.
All degree and grid bounds are independent of numerical coefficients
and frozen offsets. The polynomial matrix is used only on the
chosen unit cube of lifts, so no periodic matching of its faces is
required. Reinstating the two approximation errors, integrating
against the frozen-variable measures and multiplying by \(r_*^{-1}\)
gives discrepancy \(o(1)\) for \(F_2\). Its phase integral is
\(\int M\dd J\) by normalization of the kernel. This proves
\eqref{eq:short-discrepancy}.

\subsection{Multiplicity after integration over the source}

A tube of thickness \(a\) in the \(r_v\) normal directions costs
\(a^{-r_v}\) in a normalized integral. A bound for the volume
of the bad sheets supplies only one factor \(a\). We recover
the other \(r_v-1\) factors by fixing the phase and energy of the
target and counting the possible sources of an incidence. The
comparison takes place on the original source branch. It places
no regularity requirement on the target sheets being discarded.

Use the experiment in Proposition~\ref{prop:source}. In addition
draw \(s\) uniformly on the real cube \(|s|_\infty\le\eta_0/4\)
and set \(T=f(s)\). All restrictions of its measure will be
without renormalization. Fix the cap, selected coordinates and
compact set \(\mathcal A\) of that proposition. We may number
the columns of \(B\) so that \(|g\cdot B_1|\ge b_*>0\).
We write \(\mathbb E_{\rm src}\) for integration in this
restricted experiment, including \(\rho\) on the sources.
The following estimate is uniform for the draws determining \(n\),
so these draws can equally be averaged afterwards.

\begin{lemma}\label{lem:incidences}
Use either \(a=\eta\) or \(a=r_{\rm ref}\). Given an arbitrarily
small loss of source mass we may fix a compact set of original
energies \(E\) and uniform starting thresholds for the pointwise
source estimates. Restrict to \eqref{eq:source-overlap}, the uniform starting thresholds
and the component bound on \(f\) in
Proposition~\ref{prop:source}. Outside an additional set of
source phases of measure \(o(1)\) at each \(n\), for every
nonnegative measurable \(A(y,T)\) we have
\begin{align}
 &\mathbb E_{\rm src}
 \sum_{|j|\le n}\int_{[-3,3]^k}\int_{|u|\le a}
     A(x_s+j\omega+\mathcal H_U v+\mathcal B_Uu,T)
               \dd u\dd v \notag\\
 &\hspace{25mm}\le
 H^{\cst} a^{r_v-1}
       \int_{\R}\int_{\T^{\mathfrak d}} A(y,T)\dd y\dd T .
 \label{eq:incidences}
\end{align}
More precisely let \(I_j(y)\) indicate that for some lift
and some \(|v|_\infty\le3\) we have
\(|y-x-j\omega-\mathcal H_U v|\le C_a a\), where \(C_a\)
is any fixed constant. For every measurable kernel of finite
positive measures \(A_T(\dd y)\) we have
\begin{equation}\label{eq:incidence-measures}
 \mathbb E_{\rm src}\int\sum_{|j|\le n}I_j(y)A_T(\dd y)
 \le H^{\cst} a^{r_v-1}\int_{\R} A_T(\T^{\mathfrak d})\dd T .
\end{equation}
A fixed constant enlargement of the normal radius is permitted.
The phase exclusions and the restrictions on the sources are
independent of \(A\).
\end{lemma}

\begin{proof}
For fixed \(x,E,j,s\) change variables from \((v,u)\) to the
lift of \(y\) in the argument of \(A\). The Jacobian is one.
Use only the necessary condition, for some lift,
\[
 y=x+j\omega+\mathcal H_U v+O(a),\qquad |v|_\infty\le 3 ,
\]
since \(\eta_0=o(r_{\rm ref})\). Lift multiplicities are bounded by
a dimensional constant. The energy \(T\) lies within
$\cst\eta_0$ of $E$. At the fixed source, varying $s_1$
with the other coordinates fixed yields density at most
\[
 \frac{2}{\eta_0}\sup_{s}\frac1{|\partial_{s_1}f|}
 =\frac{2}{\eta_0}\sup_s\frac1{|g_s\cdot B_1|}
 \le\frac{4}{b_*\eta_0}
\]
in $T$, since the derivative has constant sign and modulus at least $b_*/2$.
The necessary phase condition is now independent of \(s\).
We will bound the sum of its conditional masses at \(E\) for
fixed \(y,T\), uniformly in \(|E-T|\le\cst\eta_0\).

\paragraph{Short reference cells.}
Use the centered Dirichlet branch \(\lambda\) from \eqref{jet:anchor}
at length \(H\), with the standard cutoff. As usual write
\(s_{\rm jet}\) for the exponent in \eqref{jet:many}.
For any fixed \(D'>0\),
\[
           H^{s_{\rm jet}/20}\gg D' A_3,\qquad
           \ee^{-D'A_3}\ll a
            \quad\text{if }D'>100 .
\]
Indeed
$\log(H^{s_{\rm jet}/20}/A_3)=(s_{\rm jet}/20)X^{\gamma_4}-X^{\gamma_3}+O(1)\to\infty$,
and $\ee^{-D'A_3}/a\le\exp(-(D'-100)A_3)$.
We can require uniform pointwise jet and polynomial radius
bounds by discarding arbitrarily small mass once. This is
legitimate along all sufficiently large dyadic \(H\).
Uniformly at each retained reference, on a ball about \(x\)
of radius \(H^{-C_1}\), the branch is holomorphic and bounded,
with derivatives of each of the fixed orders used in \(J,D\)
and one more order bounded by \(H^{C_2}\) on the half ball.
The estimates of Proposition~\ref{jet:limits} and \eqref{flat:mixed}
give, for \(|z|\le H^{-C_3}\), \(z\in U\),
\begin{equation}\label{eq:incidence-flat}
 |\lambda(x+z)-E|+
 |J(\lambda)(x+z)-J(\lambda)(x)|\le\exp(-1000 A_3).
\end{equation}
Here \(J(\lambda)\) takes the specified \(B\)-derivatives in
phase. To verify the estimate, use Taylor's formula through
\(\lfloor H^{s_{\rm jet}/20}\rfloor\), compare the coefficients
including those fixed derivatives by \eqref{jet:many} and sum
the Cauchy tail with \(C_3>C_1+3\). All positive degree terms
of the limiting expansion along $U$ vanish. With
$L=\lfloor H^{s_{\rm jet}/20}\rfloor$ the errors are bounded by
\[
 \cst\ee^{-H^{s_{\rm jet}}/8}\sum_{j=0}^L\frac{(\sqrt{\mathfrak d}|z|)^j}{j!}
 +\cst H^{C_2}\sum_{j>L}(2H^{C_1-C_3})^j
 =o(\ee^{-1000A_3}),
\]
since $L\log H/A_3\to\infty$.

Partition lifted \(x\) into cubes of side \(H^{-C_4}\) and
subdivide by the index of the reference and a cap for \(U\)
of diameter \(\exp(-1000A_3)\). By Lemma~\ref{lem:capentropy},
on each of its uniform pieces the number of caps is at most
\(H^{\cst}\). A finite collection of pieces suffices after an
arbitrarily small loss. Equivalently the covering proof of that
lemma works directly under the uniform jet, radius and minor
bounds just imposed. Use the smooth frames on the source chart.
Partition the witnessing \(v\)'s into cubes of side \(H^{-C_4}\)
as well. Choose \(C_4>C_3+C_2+10\), increasing it for fixed
dimensional factors. There are at most \(H^{\cst}\) cells in all.
In fact the number of cells is bounded by
$\cst H^{C_4(\mathfrak d+k)}H\cdot H^{\cst}$, accounting for
the two cube partitions, the level index and the cap.
All estimates allow any witness in the specified angular cell.

\paragraph{Comparison of two incidences in a cell.}
Apply Lemma~\ref{jet:relative} in the source phase with size
parameter \(n\) to all the \(H\)-box levels and their translates
by \(q\omega\), \(|q|\le2n\), including their differences.
Remove an exceptional set of Haar measure \(O(n^{-2})\). This
costs at most the same \(\rho\)-mass. At every retained \(x\)
each fixed derivative used in \(J\), applied to such a difference,
has modulus at most $n^{C_5'}$ times its central modulus.
Indeed, choosing $\zeta'=n^{-B'-2}$ for the exponent $B'$ of that
lemma gives radius $n^{-2B'-2}$, hence for each such difference $f$
and fixed order $\alpha$,
\[
 |\partial^\alpha f(x)|\le2\alpha!\,n^{(2B'+2)|\alpha|}|f(x)|.
\] This exclusion is made before the choice
of any incidences.

Suppose two incidences have original data \(x_i,E_i,j_i,U_i,v_i\),
\(i=1,2\), with \(|E_i-T|\le\cst\eta_0\).
In a common cell the ordered reference branch \(\lambda\) is
the same on the phase cube by simplicity. For \(q=j_1-j_2\),
subtract the two lifted relations to get
\[
 x_1+q\omega=x_2+z+O(a)\pmod{\Z^{\mathfrak d}},
 \qquad z=\mathcal H_{U_2}(v_2-v_1)\in U_2,\quad |z|\le H^{-C_3}.
\]
Indeed $\|(\mathcal H_{U_1}-\mathcal H_{U_2})v_1\|
\le\cst\sqrt k\,\exp(-1000A_3)=o(a)$, and
$|v_2-v_1|\le\sqrt k\,H^{-C_4}<H^{-C_3}$. Since \(|\lambda(x_1)-E_1|\le\ee^{-1000A_3}\) and \(|\lambda(x_2+z)-E_2|\le\ee^{-1000A_3}\) by \eqref{eq:incidence-flat}, the triangle inequality and the first-derivative bound \(H^{C_2}\) give
\[
 \begin{aligned}
 \big|\lambda(x_1+q\omega)-\lambda(x_1)\big|
 &\le|\lambda(x_1+q\omega)-\lambda(x_2+z)|+2\ee^{-1000A_3}+|E_2-E_1|\\
 &\le\cst H^{C_2}a+2\ee^{-1000A_3}+|E_2-E_1|\le H^{\cst}a .
 \end{aligned}
\]
Applying the relative derivative bound to \(x\mapsto\lambda(x+q\omega)-\lambda(x)\) at \(x_1\), the derivative bound \(H^{C_2}\) between \(x_1+q\omega\) and \(x_2+z\), and \eqref{eq:incidence-flat} at \(x_2\) gives
\[
 \begin{aligned}
 |J(\lambda)(x_1)-J(\lambda)(x_2)|
 &\le|J(\lambda)(x_1)-J(\lambda)(x_1+q\omega)|
     +|J(\lambda)(x_1+q\omega)-J(\lambda)(x_2+z)|\\
 &\quad+|J(\lambda)(x_2+z)-J(\lambda)(x_2)|\\
 &\le\cst n^{\cst}H^{\cst}a+\cst H^{C_2}a+\ee^{-1000A_3}\le n^{\cst}a .
 \end{aligned}
\]
Decompose \(x_1-x_2=z'+Bb\), where \(z'\in U_2\).
The components have size \(O(H^{-C_4})\) by the frame bound.
Along the segment from \(x_2+z'\) to \(x_1\), the \(B\)-Jacobian
of \(J(\lambda)\) differs by \(o(1)\) from the invertible
matrix \(D(x_2,E_2)\), uniformly on the cell by the next
derivative bound. In fact, putting $D_2=D(x_2,E_2)$ and
$\mathcal J=J(\lambda)$, we have by \eqref{eq:incidence-flat} at $z'$,
\[
 \begin{aligned}
 |\mathcal J(x_1)-\mathcal J(x_2+z')-D_2 b|
 &\le|b|\int_0^1\|\partial_B\mathcal J(x_2+z'+tBb)-D_2\|\dd t=o(|b|),\\
 (1-o(1))|b|&\le\|D_2^{-1}\|(n^{\cst}a+\ee^{-1000A_3})\le n^{\cst}a .
 \end{aligned}
\]
Fix the second incidence and vary the first. Thus each possible
difference of indices yields a column of height at most \(2n\)
with bounded image and normal error at most
\(n^{\cst}a=o(\exp(-X^{D_{\rm sep}}))\) relative to the
\emph{fixed} \(U_2\). Indeed $n^{\cst}a\exp(X^{D_{\rm sep}})\le
\exp(\cst X+X^{D_{\rm sep}}-\mathcal Y)=o(1)$, since $a\le\eta$.
By \eqref{eq:source-overlap} there are
at most \(1+2\exp(X^\zeta)\le H^{\cst}\) possible indices
in the cell. This bound did not require any distributional
hypothesis on the target. The estimate also applies if the
second incidence is only fixed after \(y,T\) are prescribed.

\paragraph{Mass per index.}
For one index in this cell the normal condition places \(x\)
in a bounded number of tubes
\[
                |\Pi_{U_c}(x-y+j\omega-p)|\le\cst a
\]
on bounded lifts of the difference, where \(p\) is integral
and \(U_c\) is a cap representative. The cap error is smaller
than \(a\). We claim that the \(\sigma_E\)-mass in each tube
with \(|g\cdot B_1|\ge b_*\) is at most \(H^{\cst}a^{r_v-1}\).
To obtain this bound, apply the argument of \eqref{eq:interior-law} for \(D=1\)
at length \(H\) with a velocity cutoff equal to one on
\(|p'\cdot B_1|\ge b_*\) and supported on
\(|p'\cdot B_1|\ge b_*/2\), where \(p'\) denotes velocity.
The proof by energy variation is unchanged because this support
avoids zero velocity. The comparison to the conditional measure
in dual Lipschitz norm has error at most
\(\exp(-H^{d_{\rm jet}/2})\) uniformly on a compact set of
original energies of arbitrarily large retained mass. This follows
from the integrated exponential bound by Markov's inequality and
dyadic summation. Majorize the tube by a Lipschitz cutoff on twice
the width, of norm \(O(1/a)\), periodizing on a bounded lift
with a smooth outer cutoff. After division by $a^{r_v}$ the
error is at most
\[
 \cst a^{-1-r_v}\exp(-H^{d_{\rm jet}/2})
 \le\cst\exp(100(1+r_v)A_3-H^{d_{\rm jet}/2})=o(1).
\]

For the finite conditional measure solve in the \(B_1\) coordinate
by coarea. The coarea factor $|\partial_{B_1}\lambda_i|^{-1}$ is bounded by \(2/b_*\) on the support of the cutoff.
On every circle the characteristic determinant at \(E\) has
degree \(O(H^3)\). On an identically vanishing circle all
crossings have zero derivative by simplicity, so there are at
most \(O(H^3)\) contributing roots in all cases. The remaining
normal coordinates of \(\Pi_{U_c}\) are unchanged by motion
in \(B_1\) and have identity derivative in the remaining
columns of \(B\). They restrict the volume in the other
coordinates to $O(a^{r_v-1})$ on each bounded lift by Fubini.
Thus the mass is at most
$(2/b_*)\cst H^3(\cst a)^{r_v-1}+o(a^{r_v})$, since the observation
weight is bounded by one.
For $r_v=1$ there is no remaining normal coordinate and the volume factor is one. The bound holds simultaneously for all tube centers by the
dual norm bound.

Summation over cells and indices costs only \(H^{\cst}\).
For fixed $y,T$ the resulting bound after integrating in $E$ is
\[
 \frac{4H^{\cst} a^{r_v-1}}{b_*\eta_0}
 \int_{|E-T|\le\cst\eta_0}\dd E\le\cst' H^{\cst}a^{r_v-1}.
\]
Integrating against $A_T(\dd y)\dd T$ after the change from $s_1$ to $T$
proves \eqref{eq:incidence-measures}. The absolutely continuous case yields \eqref{eq:incidences} by
Tonelli's theorem. All conditional estimates are applied on the
original energy set. The counting bound is pointwise, so no
measurable choice of a distinguished incidence is required.
\end{proof}

\subsection{Lower bounds with the actual root weights}

\begin{prop}\label{prop:lower}
Use the notation of Section~\ref{sec:countsetup} and the fixed
tests of Section~\ref{sec:markers}. Take real \(|s|_\infty\le\eta_0/4\)
and \(T=f(s)\in K\), allowing a further restriction of \(K\)
with arbitrarily small loss of \(\nu\)-mass. Assume
\eqref{eq:source-overlap} with a sufficiently large fixed image
bound and \eqref{eq:source-centered} outside volume \(o(1)\) of
the centers. There is a family \(\mathcal Z^+_{j,w}\) such that
for \(p=g(y,T)\) in the integrals,
\begin{align*}
 R_+(\Phi)&\ge(1-2d_0)
     \int W_n(F(y,T))|h\cdot p|\Phi(p)\dd\sigma_T(y)-o(1),\\
 R_-(\Phi)&\ge(1-2d_0)
     \int |h\cdot p|\Phi(p)\dd\sigma_T(y)-o(1).
\end{align*}
Here and in the reflection argument the error notation permits
an additional nonnegative error with integral \(o(1)\) in
the experiment of Lemma~\ref{lem:incidences}. We use the same
restrictions on the original sources, including the small fixed
loss allowed there. The bounds are uniform for the indicated
nonnegative tests vanishing
on \(|h\cdot p|\le c_0\).

Each retained positive crossing \((t,i)\) lies in
\((-3/2,3/2)^k\) in \((t,w)\) and satisfies
\[
        |h\cdot p_i|\ge c_0/2,\qquad
                        S_i\ge\sqrt{\e_{\rm sh}}/2 .
\]
It has a phase \(y\) within \(\cst\eta\) of \(z(t,w)+j\omega\)
at which the ordered cutoff level equals \(T\) and satisfies
the hypotheses of Proposition~\ref{prop:trialcuts}, including
positivity of its weight. The true and cutoff projections are
holomorphic on the ball of radius \(c X\eta\) about \(y\),
of norm at most two, with variation \(O(\e_{\rm sh})\) there
and mutual difference \(O(\exp(-cm^2))\). Thus the trial bound
and cut conclusions hold. Estimate \eqref{eq:source-centered}
holds throughout the angular polydisc of radius \(r_*\) about
the crossing.
\end{prop}

\begin{proof}
We take \(K\) with bounded conditional total mass. All energy
exclusions in this proof use fixed tests at dyadic \(n\) before
the choice of source, frame or displacement. Write tildes for
the \(m\)-box cutoff data, now at phase \(y\) at the left
endpoint. Let \(D=W_n\) on the positive side and \(D=1\) on
the negative side. On the negative side average all expressions
in the two Robin parameters. At a real angular center
\((t_0,w_0)\) write \(z_0=z(t_0,w_0)\) and consider
\[
 \frac1{mN}\sum_{j\in\mathcal J_\pm}
   \int\sum_i \widetilde S_i D(\widetilde{\mathcal F}_i)
       M(\widetilde p_i)\mathcal K_U(y-z_0-j\omega)
                    \delta_{\widetilde\lambda_i(y)}(\dd T)\dd y ,
 \qquad M(p)=|h\cdot p|\Phi(p).
\]
Use its coarea density at \(T\). Expanding \(\widetilde S_i\)
and translating \(y\) by \(l\omega\) at each observation \(l\)
translates the segment of starts by $l$. Indeed with $y_l=y+l\omega$
the kernel argument is $y_l-z_0-(j+l)\omega$ and the weight
$|\widetilde u_i(y;l)|^2$ becomes $a_i(y_l)$ for the placement $l$.
Each depth is at least $d_0m-1\ge\sqrt m$ for large $n$. For the marked
Dirichlet law apply \eqref{eq:interior-law} at $q=m$ for every
interior placement and at $q=H$ for the centered placement, with
the same marker $W_n$ in both comparisons with $J_T^{W_n}$.
The marker is fixed before the source and displacement are chosen.
By Markov's inequality and a union bound, the Lebesgue measure of
energies in $\mathcal I$ where any of these errors exceeds
$\exp(-X^{D_{\rm sep}+3})$ is at most
\[
 \cst\exp(X^{D_{\rm sep}+3})\big(
 m\exp(-c m^{d_{\rm jet}})+\exp(-c H^{d_{\rm jet}})\big).
\]
Both terms are summable over dyadic $n$, since
$H^{d_{\rm jet}}/X^{D_{\rm sep}+3}\to\infty$.
Take the corresponding uniform thresholds on the compact energy
set as above. For the unmarked Robin law use \eqref{eq:boundary-law}
with the centered $H$-box, since $\sqrt m>H$ at large $n$.
With the pointwise bounds obtained after averaging the Robin
parameters, \eqref{eq:short-discrepancy} yields the value
\[
 \frac{\#\{l:\ d_0m\le l\le(1-d_0)m\}}{m}
                  \int M\dd J^D_T +o(1)
\]
uniformly in the center. The prefactor is \(1-2d_0+O(m^{-1})\)
and \(\chi=1\) on the support of \(M\).

We also need an upper bound when \(\widetilde S_i\) and \(D\)
are both replaced by one. Insert the sum of all \(m\) observation
weights, which is one. All placements at depth at least \(H\)
have uniformly bounded averages by \eqref{eq:boundary-law} and \eqref{eq:short-discrepancy}. At most \(2H\) placements
remain. Their individual short-law averages are bounded by
\(H^{\cst}\) by \eqref{eq:short-discrepancy}.
Their total cost after division by $m$ is at most
$2H^{1+\cst}/m=\exp(-X+X^\delta+O(X^{\gamma_4}))=o(1)$. Thus this
unweighted upper bound is \(O(1)\). It applies also to
\[
       M_1(p)=|h\cdot p|\theta(h\cdot p),
\]
where \(0\le\theta\le1\) is a fixed smooth function equal to one
on \(|u|\ge c_0\) and zero on \(|u|\le c_0/2\).

\paragraph{Exclusions before adjustment.}
Integrate the density at the centers against
\(b(t_0,w_0)\dd t_0\dd w_0\). On the positive side keep only
the centers of \eqref{eq:source-centered}, at cost \(o(1)\)
by the uniform bound. On both sides discard
\(\widetilde S_i<\sqrt{\e_{\rm sh}}\) at cost
\(O(\sqrt{\e_{\rm sh}})\) by the unweighted estimate.

Apply Lemma~\ref{lem:sheet} to the cutoff levels with
\(\zeta=X\eta\), \(\e=\e_{\rm sh}\). For the failing labels
use the target measure \(A_T(\dd y)\) obtained by coarea
from \(m^{-1}\sum_i\dd y\) restricted to the failures and
\(|\widetilde p_i|\ge c_0/2\), pushed to \((\widetilde\lambda_i,y)\).
Include the Robin average on the negative side. On the positive
side include also failures of Proposition~\ref{prop:trialcuts}
with \(D_{\rm exc}=4\). The phase marginal before restriction
is Haar measure. Hence
\[
            \int A_T(\T^{\mathfrak d})\dd T
           \le\cst m X\eta\e_{\rm sh}^{-2}+\eta^4 .
\]
The support restriction for transverse velocities bounds every
coarea term to be removed by this measure up to a constant,
including the normalization in \(m\). The angular kernel has
integral one in the center coordinates. For each relevant lift
write $v=\mathcal H_U^{\mathsf t}(y-x_s-j\omega)$ and
$u=\mathcal B_U^{\mathsf t}(y-x_s-j\omega)$. Then
\[
 \kappa_\eta(u)\int\psi_*(v-v_0)b(v_0)\dd v_0
 \le\eta^{-r_v}\|\kappa\|_\infty\|b\|_\infty\1_{\{|u|\le\eta\}},
\]
and nonzero terms require $|v|_\infty\le1+r_*$. Thus the integrated
cost for a source, summed over the \(N\) starts and normalized,
is at most
\[
 \frac{\cst}{N\eta^{r_v}}\int\sum_{|j|\le n}
                I_j(y) A_T(\dd y),
\]
using the tube condition of \eqref{eq:incidence-measures} at
\(a=\eta\). The bounded number of lifts is included in the constant.
The kernel \(A_T\) here may be singular in phase.
Averaging the last display by \eqref{eq:incidence-measures}
bounds its integral by
\[
 \frac{H^{\cst}}{N\eta}
   \big(m X\eta\e_{\rm sh}^{-2}+\eta^4\big)=o(1).
\]
After cancellation of $\eta$, the first term is at most $\cst H^{\cst}(m/n) X^{1+2C_5}$ and the second is $O(H^{\cst}\eta^3/n)$. Both tend to zero since \(N\asymp n\), \(m/n\le\exp(-X^\delta)\) and
\(\log H=O(X^{\gamma_4})\) with \(\gamma_4<\delta\).
We take this removed mass as the additional error in the proposition.

\paragraph{Coarea and passage to the real plane.}
For each \(j\) unfold the periodic sum in the coordinates
\[
             y=x_s+j\omega+\mathcal H_U(t,w)+\mathcal B_Uu,\qquad |u|\le\eta .
\]
The Jacobian has modulus one. On the support of the integrand
solve \(\widetilde\lambda_i(y)=T\) in \(t\) at fixed \(w,u\).
The absolute derivative \(|h\cdot\widetilde p_i|\) is at least
\(c_0\) and cancels the coarea denominator exactly. This is
a change of variables on regular level charts at the specified
\(T\). Each root in the resulting integral in \(w,u,t_0,w_0\)
has integrand
\[
 \kappa_\eta(u)\psi_*\big(t-t_0,w-w_0\big)b(t_0,w_0)
             \widetilde S_i D(\widetilde{\mathcal F}_i)
                         \Phi(\widetilde p_i)
\]
subject to the retained conditions. We use real \(t\)-coordinates,
so different lifts are counted by the unfolding.

For each contributing root, the cutoff and true branches extend
simply to the ball of radius \(cX\eta\) about \(y\) with the
asserted projection bounds by Lemma~\ref{lem:sheet} and the
passage to the true sampling. On that ball the gradients of
both branches differ from \(\widetilde p_i(y)\) by at most
$\cst(\e_{\rm sh}+X\eta)$. Indeed for a coordinate derivative and
$|y'-y|<cX\eta$, write $\widetilde\Pi$ for the initial cutoff projection and
$\Pi'$ for the projection under consideration. Hellmann--Feynman gives
\[
 |\partial\lambda(y')-\partial\widetilde\lambda_i(y)|
 \le 2\|\Pi'-\widetilde\Pi\|\|\partial H(y')\|
   +\|\partial H(y')-\partial\widetilde H(y)\|,
\]
since the projection difference has rank at most two and the initial
projection is orthogonal. Here $\lambda,H$ use the same sampling at $y'$.
For $F(q)=\lambda_i(y-\mathcal B_Uu+qh)-T$ in the true sampling,
$|F(0)|\le C\eta$ including the cutoff error. With
$\sigma=\operatorname{sgn}(h\cdot\widetilde p_i(y))$ we have
$\sigma F'(q)\ge c_0/2$ for $|q|\le d=4C\eta/c_0$, since
$\eta+d<cX\eta$ for large $n$. Thus
$\pm\sigma F(\pm d)\ge c_0d/2-C\eta>0$.
Continuity and strict monotonicity give a unique nearby solution
\[
         \lambda_i(z(t',w)+j\omega)=T,\qquad |t'-t|\le\cst\eta .
\]
With $P_{\rm int}$ the interior coordinate projection, at this point
\[
 |S_i-\widetilde S_i|
 =|\tr(P_{\rm int}(\Pi'-\widetilde\Pi))|
 \le2\|\Pi'-\widetilde\Pi\|\le\cst\e_{\rm sh}
 \le\cst\sqrt{\e_{\rm sh}}\,\widetilde S_i.
\]
For every positive contribution on the right,
Proposition~\ref{prop:trialcuts} applies at the initial phase.
The adjusted angle is within \(r_*+\cst\eta\) of a successful
center. The radius in \eqref{eq:source-centered} is much larger
than \(r_*\), proving the asserted margin.

At fixed \(j,w,u\) and fixed boundary conditions the map from
these roots to the adjusted roots is injective. Indeed coincidence
of two adjusted roots yields the same ordered index by simplicity,
also through the change from cutoff to true sampling. The two
original values of \(t\) would be within \(2\cst\eta\) of each
other. On the entire intervening segment at that same \(u\) the
cutoff derivative has fixed nonzero sign by the continuation at the
first root. Thus the two original values agree. The adjustment
is independent of which centers or which tests admitted the root.

To choose \(\mathcal Z^+_{j,w}\) independently of \(\Phi\), allow
all witnesses satisfying the retained conditions with
\(|h\cdot\widetilde p_i|\ge c_0\), positive \(W_n\) and nonzero
center and kernel weights. Keep an adjusted positive root once if
its set of witnessing \((u,t_0,w_0)\) has positive Lebesgue
measure. This costs zero in the integral. Indeed for fixed \(j,w\)
there are only finitely many possible adjusted transverse roots on
the compact inner cube, by analyticity and the derivative bound.
The witness condition is measurable. For fixed data the original
transverse roots in \(t\) are covered by countably many local
inverse charts in \((w,u)\) and the adjusted roots by such charts
in \(w\). On any pair of charts the tests are Borel, including
continuation by the coefficient description in Lemma~\ref{lem:sheet}.
Taking the union and integrating the indicator in \((u,t_0,w_0)\)
therefore gives measurable membership on each adjusted chart.
Use the first chart containing a root to count it only once.
All stated bounds hold for every witness.

In the integrated expression replace \(b(t_0,w_0)\) by \(b(t',w)\),
\(\Phi(\widetilde p_i)\) by \(\Phi(p_i)\) and
\(\widetilde S_i\) by \(S_i\) at the adjusted root. The pointwise error in the product of these factors is bounded by
\[
 \cst\widetilde S_i\big(r_*+\eta+\e_{\rm sh}+X\eta+\sqrt{\e_{\rm sh}}\big),
\]
using the two Lipschitz bounds and the relative mass estimate.
Its integral with the remaining factors is $o(1)$ by the uniform
estimate for $M_1$, using a bounded majorant on the fixed cube of centers. The factor
\(|h\cdot\widetilde p_i|\) of that estimate is exactly the
factor canceled in coarea.

Now bound \(D\) by one, retaining the restriction to the indicated
adjusted roots. For fixed \(j,w,u\) each contributing root has
angular kernel integral at most one over the admissible centers.
By injectivity its adjusted weight is used at most once, since for
each $u$ there is at most one corresponding $t=t(u)$ and
\[
 \int\kappa_\eta(u)\int_{\rm admissible}
   \psi_*(t(u)-t_0,w-w_0)\dd t_0\dd w_0\dd u
 \le\|\kappa_\eta\|_1\|\psi_*\|_1=1 ,
\]
with inner integral zero when the preimage is absent. On the negative
side also bound \(S_i\) by one and include all zeros of the Robin
determinant by nonnegativity. After division by \(mN\) the resulting
upper bounds on the two integrals are \(R_+(\Phi)\) and
\(R_-(\Phi)\), respectively, up to \(o(1)\). Comparing with their
initial values proves both lower bounds.
\end{proof}

\section{Reflection and multiplicity of angular crossings}

We compare the positive crossings of Proposition~\ref{prop:lower}
to the zeros on the reflected intervals. Two different issues arise.
A very small residual on the reflected interval need not by itself
give a real crossing. Also several positive crossings might give
the same reflected zero. We use continuation of the reflected
levels for the first issue and a dimension bound on the middle
coordinates for the second.

\paragraph{Scale hierarchy guide.}
Use the notation of Section~\ref{sec:countsetup} and put
\[
 M=M_{\rm cut},\qquad K_0=\lceil A_1^3\rceil,\qquad
 \Delta=\frac{M}{1000(K_0+1)} .
\]
In particular
\[
 L_*+\log(1/r_{\rm ref})+X=o(\Delta),\qquad
 K_0\exp(-M/128)=o(r_{\rm ref}),\qquad r_{\rm ref}=o(\eta).
\]
Indeed $\log\Delta=X-X^\delta-2X^{\gamma_2}-3X^{\gamma_1}+O(1)$,
so $L_*/\Delta=\exp(-cX^\alpha+O(X^\delta))$ and
$\log(A_3/\Delta)\sim-X$. Also
$\log K_0-M/128+100A_3\sim-M/128$.
The radius \(r_{\rm ref}\) is used for the continuation test. At the smaller
scales \(\exp(-\ell)\), \(M/16\le\ell\le M/8\), a gap in the
distances between consecutive roots will let us use a common
spectral subspace for each group of inputs.

\begin{prop}\label{prop:mirror}
Use the retained positive crossings of Proposition~\ref{prop:lower}
under \eqref{eq:source-centered} and \eqref{eq:source-overlap}.
One may further restrict the compact energy set for \(T\) with
arbitrarily small loss of measure. For each \(j\in\mathcal J_+\),
almost every \(w\) and almost every choice of the Robin parameters
there is a fractional matching from \(\mathcal Z^+_{j,w}\) to
\(\mathcal Z^-_{-j-m,w}\). Each input \((t,i)\) has available
weight \(S_i\) and each output has capacity one. Writing \(D_{j,w}\)
for the total unused input weight, we have
\[
 \sum_{j\in\mathcal J_+}\int\mathbb E_{\rm R}D_{j,w}\dd w=o(mN).
\]
The normalized error after division by \(mN\) has the
same interpretation as in Proposition~\ref{prop:lower},
including a term tending to zero in the mean.
Every pair receiving positive weight satisfies, uniformly,
\[
 |t'-t|=o(1),\qquad p'-g_s=-a_i(p_i-g_s)+o(1),
 \qquad 0<a_i\le\cst ,
\]
where \(t',p'\) are the output parameter and velocity. The output
is simple with \(h\cdot p'\) of sign opposite to \(h\cdot p_i\).
The matching uses the positive family as a whole, independently of
which of the tests defining \(W_n\) succeeds at each input.
\end{prop}

\begin{proof}
For fixed \(j,w\) write \(J=[j,j+m)\), \(J'=[-j-m,-j)\) and
index the inputs by \(i\), with root \(t_i\). Use physical site
indices on both intervals. Let \(W\) be the orthogonal projection
on the middle coordinates of \(J\) in the definition of \(S_i\).
At \(t_i\) write \(u_i\) for a real unit eigenvector, so that
\(S_i=\|Wu_i\|^2\). The inputs satisfy
\[
 |h\cdot p_i|\ge c_0/2,\qquad S_i\ge\sqrt{\e_{\rm sh}}/2 .
\]
For each input choose one unadjusted witness at phase \(y_i\)
in the coordinates with origin \(j\). Thus
\(\dist(y_i,z(t_i,w)+j\omega)\le\cst\eta\).

The number of inputs at fixed \(j,w\) is \(O(m)\). Indeed split
the real parameter interval into a fixed number of short segments.
On a segment containing an input \(t_0\) let \(P(t)=\det(T-H_J(z(t,w)))\). Since \(P(t_0)=0\), differentiating at the simple root gives
\[
 |P'(t_0)|
 =\big|\partial_E\det(w-H_J)\big|_{w=T}\big|\,|h\cdot p_i|
 \ge 1\cdot\tfrac{c_0}2=\tfrac{c_0}2,
\]
using the unit corner cofactor of the adjugate. Set \(Q(t)=P(t)/(t-t_0)\). On a fixed circle \(|t-t_0|=r_0\) inside the analytic strip we have \(|Q(t)|\le r_0^{-1}\exp(\cst m)\), while \(|Q(t_0)|=|P'(t_0)|\ge c_0/2\). For the \(N_{1/2}\) zeros \(a_k\) of \(Q\) in \(|t-t_0|<r_0/2\), Jensen's formula gives
\[
 N_{1/2}\log 2
 \le\sum_{|a_k-t_0|<r_0}\log\frac{r_0}{|a_k-t_0|}
 =\frac1{2\pi}\int_0^{2\pi}\log|Q(t_0+r_0\ee^{\ci\theta})|\dd\theta
  -\log|Q(t_0)|
 \le\cst m+\log\frac{2}{c_0r_0}.
\]
Taking segments shorter than the half radius and restoring the
removed zero gives the bound.

\paragraph{Local multiplicity of the inputs.}
There are at most \(K_0\) inputs on any interval of length \(10r_{\rm ref}\).
To prove this take a nonempty collection on such an interval,
numbered from \(1\) to \(q\). The true positive branches are
simple on a common complex ball of radius \(cX\eta\) about
\(y_*=z(t_1,w)+j\omega\) after decreasing \(c\). Use local lifts.
Their projection norms are at most two. Hellmann--Feynman yields
bounded complex gradients since a rank-one projection has trace
norm equal to its operator norm. Cauchy's estimate yields a Hessian
bound $\cst/(X\eta)$ on the half ball. Between any two roots,
the change of the angular derivative of one branch is at most
$10\cst r_{\rm ref}/(X\eta)=o(c_0)$, so it cannot give both roots.
The differences of distinct branches have
no zeros in the ball. Coincidence at a simple level would give
local equality and hence equality throughout.

At \(y_*\) each level differs from \(T\) by at most \(\cst r_{\rm ref}\). For \(i\ne1\), the function \(h=\log(\cst_*/|\lambda_i-\lambda_1|)\) is positive and harmonic on the complex line disc of radius \(R=cX\eta\) centered at \(y_*\), with \(\cst_*\) greater than twice the uniform level bound. For \(d=|y_1-y_*|=O(\eta)\), the Harnack factor satisfies \((R-d)/(R+d)\ge1/2\) for large \(n\), so \(h(y_1)\ge\tfrac12 h(y_*)\), i.e.\ \(|\lambda_i(y_1)-\lambda_1(y_1)|\le\cst_*^{1/2}|\lambda_i(y_*)-\lambda_1(y_*)|^{1/2}\). Since \(|\lambda_1(y_1)-T|\le\cst\ee^{-cm^2}\),
\[
 |\lambda_i(y_1)-T|
 \le \cst_*^{1/2}|\lambda_i(y_*)-\lambda_1(y_*)|^{1/2}
       +\cst\ee^{-cm^2}
 \le\cst\ee^{-50A_3}+\cst\ee^{-cm^2}\le\ee^{-20A_3},
\]
where the second term compares the first true level at $y_1$ to its cutoff value.
Their unit vectors $\tilde u_i$ there are orthonormal. By the projection
variation in Proposition~\ref{prop:lower} and the rank-two trace bound,
\[
 \|W\tilde u_i\|^2
 \ge S_i-2\|\tilde u_i\tilde u_i^t-u_i u_i^t\|
 \ge\tfrac12\sqrt{\e_{\rm sh}}-\cst\e_{\rm sh}\ge c\e_{\rm sh}.
\]

Restrict each \(\tilde u_i\) between its own two cut bonds and
extend by zero in \(J\), obtaining \(v_i\). Then
\(Wv_i=W\tilde u_i\). The four cut estimates of
Proposition~\ref{prop:trialcuts} hold at \(y_1\) since it is within
\(\cst\eta\) of each \(y_i\). Let \(F\) take a vector supported
in this box to its full-line residual at \((y_1,T)\), with
the box starting at zero in the coordinates of \(y_1\). The energy
error and the four boundary terms give
$\|Fv_i\|\le\ee^{-20A_3}+2\ee^{-m/A_2}\le\ee^{-10A_3}$.
Let
\[
 Q_0=\1_{[0,\exp(-2A_3)]}\big((F^*F)^{1/2}\big),\qquad
 \mathcal V=W\operatorname{ran}Q_0 .
\]
The trial bound of Proposition~\ref{prop:trialcuts} at the first
witness alone gives \(\dim\mathcal V\le\tr Q_0\le A_1^2\).
Also $\|(1-Q_0)v_i\|\le\ee^{2A_3}\|Fv_i\|\le\ee^{-8A_3}$,
so $WQ_0v_i\in\mathcal V$ approximates $W\tilde u_i$ with this error.
For the orthogonal
projection \(P_{\mathcal V}\) onto \(\mathcal V\subset\operatorname{ran}W\),
\[
 \|W\tilde u_i\|^2
 =\|P_{\mathcal V}\tilde u_i\|^2+
     \dist(W\tilde u_i,\mathcal V)^2
 \le\|P_{\mathcal V}\tilde u_i\|^2+\exp(-16A_3).
\]
Bessel's inequality for the uncut vectors yields
\[
 q\le \frac{A_1^2}{c\e_{\rm sh}-\exp(-16A_3)}
 \le\cst A_1^2 X^{C_5}=o(K_0).
\]
The cuts can vary freely among
the inputs.

\paragraph{Removal of exceptional reflected levels.}
For the standard true \(m\)-box with Robin pair \(\zeta\) let
\(A_{T,\zeta}(y)\) be the number of levels at phase \(y\) within
\(\cst_1 r_{\rm ref}\) of \(T\) failing to continue simply with projection
norm at most two on the complex ball of radius \(10r_{\rm ref}\).
This is measurable by testing convergence of the Taylor series
of the projection on smaller closed balls and the norm bound
on a countable dense set. The projection identities persist
under continuation, giving simplicity by the Jacobi recurrence
as in Lemma~\ref{lem:sheet}.
Take \(\cst_1>1+\sup|\nabla v|\). Lemma~\ref{lem:sheet} with
fixed tolerance bounds the phase integral of the number failing
by \(\cst m^2 r_{\rm ref}\). Integrating in the energy variable contributes
a further factor \(2\cst_1 r_{\rm ref}\). Hence
\[
 \int\int_{\T^{\mathfrak d}}\mathbb E_{\rm R} A_{T,\zeta}(y)\dd y\dd T
   \le\cst m^2 r_{\rm ref}^2 .
\]
We use this integral before selecting a particular source and energy.

For fixed Robin pair discard a positive root if at \(t_i\) some
level of \(J'\) within \(r_{\rm ref}\) of \(T\) fails the analogous
radius-\(r_{\rm ref}\) continuation. On the real ball
\((t-t_i)^2+|u|^2\le r_{\rm ref}^2\), \(u\in\R^{r_v}\), we have
\[
 A_{T,\zeta}\big(z(t,w)-(j+m)\omega+\mathcal B_Uu\big)\ge1.
\]
Indeed the real ordered index continues by simplicity, its
energy changes by at most \(r_{\rm ref}\sup|\nabla v|\) and a successful
\(10r_{\rm ref}\)-continuation there would restrict to a successful
\(r_{\rm ref}\)-continuation at the discarded point.

Each discarded input therefore charges volume at least
\(c r_{\rm ref}^{r_v+1}\) in these variables. For fixed \(j,w,t,u\)
the overlapping balls have multiplicity at most \(K_0\)
by the local bound, since all their centers lie in $[t-r_{\rm ref},t+r_{\rm ref}]$.
In particular, writing $d_{j,w,\zeta}$ for the number discarded,
\[
 c r_{\rm ref}^{r_v+1}d_{j,w,\zeta}
 \le K_0\int_{-3}^3\int_{|u|\le r_{\rm ref}}
 A_{T,\zeta}\big(z(t,w)-(j+m)\omega+\mathcal B_Uu\big)\dd u\dd t .
\]
Integrate in \(w\) and sum over \(j\).
The reflected starts are distinct and of modulus at most \(n\).
All the angular coordinates involved have modulus at most three.
By linearity we may take a common Robin pair for all starts
when estimating the sum of expectations. Apply
\eqref{eq:incidences} to \(A(y,T)=\mathbb E_{\rm R} A_{T,\zeta}(y)\)
at \(a=r_{\rm ref}\). The integral over the source experiment of the
number discarded, including integration in \(w\) and Robin
averaging, is at most
\[
 \frac{\cst K_0 H^{\cst} r_{\rm ref}^{r_v-1}}{r_{\rm ref}^{r_v+1}}\,
    m^2 r_{\rm ref}^2 \le H^{\cst}m^2=o(mN).
\]
Indeed $K_0\le H^{\cst}$ and $H^{\cst}m/N\le
\cst\exp(\cst X^{\gamma_4}-X^\delta)\to0$.
This accounts for the additional normalized error. For the
rest of the argument \(k\) in transfer subscripts or site sums
is a spatial index.

\paragraph{Reflection of a cut solution.}
Fix a remaining input \(t_i\) and write \(z=z(t_i,w)\).
Extend \(u_i\) by the true recurrence at \(T\) in both directions,
writing \(u(k)\) for the result and \(U_k=(u(k),u(k-1))^t\).
Denote the two cuts by the pairs \(k_\nu-1,k_\nu\), \(\nu=1,2\),
with \(k_1<k_2\). In particular all middle sites lie strictly
between the pairs. Let
\[
 C_k=T_{[-k,k)}(z,T),\qquad
 \mathcal D_\xi=\mathcal D_{s,\xi}
       =\partial_{x,\xi}+(\xi\cdot g_s)\partial_E
 \quad (|\xi|=1).
\]
We have \(C_k U_{-k}=U_k\). By \eqref{eq:source-centered}
the norms of \(C_k,C_k^{-1},\mathcal D_\xi C_k\) are bounded
by \(\exp(L_*)\) for \(k\le n\), using determinant one.
Consequently
\[
 \|U_{k_\nu}\|\le 2\exp(-m/A_2),\qquad
 \|U_{-k_\nu}\|\le 2\exp(L_*-m/A_2).
\]

For clarity, the discrete Green identity at the moving energy is
\[
 \sum_{l=-k}^{k-1}
   \xi\cdot(\nabla v(z+l\omega)-g_s)u(l)^2
    =U_k^t\mathcal J(\mathcal D_\xi C_k)U_{-k},
 \qquad
 \mathcal J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Indeed propagate a second solution with initial pair \(U_{-k}\)
held fixed under differentiation. Write \(\dot U_l\) for its
derivative at the given parameters. With \(A_l=A(z+l\omega,T)\)
the increment of \(U_l^t\mathcal J\dot U_l\) is
$U_l^t A_l^t\mathcal J(\mathcal D_\xi A_l)U_l$, since
$A_l^t\mathcal J A_l=\mathcal J$. With $d_l=\xi\cdot(\nabla v(z+l\omega)-g_s)$,
\[
 A_l^t\mathcal J(\mathcal D_\xi A_l)
 =\begin{pmatrix}T-v(z+l\omega)&1\\-1&0\end{pmatrix}
 \begin{pmatrix}0&0\\ d_l&0\end{pmatrix}
 =\begin{pmatrix}d_l&0\\0&0\end{pmatrix}.
\]
Sum from $-k$ to $k-1$ using $\dot U_{-k}=0$ and
$\dot U_k=(\mathcal D_\xi C_k)U_{-k}$.

Let \(c_i\) be \(u\) on \([-k_2,-k_1)\) with zero extension
in \(J'\). Let
\[
 \mathfrak m_+=\sum_{k=k_1}^{k_2-1}u(k)^2\ge S_i,\qquad
 \mathfrak m_-=\|c_i\|^2 .
\]
Subtracting the Green identity at \(k_1\) from that at \(k_2\) yields, for every unit \(\xi\),
\[
 \begin{aligned}
 &\sum_{k=k_1}^{k_2-1}\xi\cdot(\nabla v(z+k\omega)-g_s)u(k)^2
 +\sum_{k=-k_2}^{-k_1-1}\xi\cdot(\nabla v(z+k\omega)-g_s)u(k)^2\\
 &\qquad=U_{k_2}^t\mathcal J(\mathcal D_\xi C_{k_2})U_{-k_2}
  -U_{k_1}^t\mathcal J(\mathcal D_\xi C_{k_1})U_{-k_1}.
 \end{aligned}
\]
Each boundary term has modulus at most \(4\ee^{2L_*-2m/A_2}=o(\ee^{-4M})\) since \(m/A_2=A_2M\). On the positive segment, Proposition~\ref{prop:trialcuts} gives
\[
 \sum_{k=k_1}^{k_2-1}(\nabla v(z+k\omega)-g_s)u(k)^2
 =(p_i-g_s)\mathfrak m_++O(\ee^{-4M}).
\]
Combining the two displays over the \(\mathfrak d\) coordinate directions gives
\[
 \sum_{k=-k_2}^{-k_1-1}(\nabla v(z+k\omega)-g_s)u(k)^2
   =-(p_i-g_s)\mathfrak m_++O(\exp(-3M)).
\]
Taking the component along $h$ and using $h\cdot g_s=0$ gives
\[
 \|\nabla v\|_\infty\mathfrak m_-
 \ge(c_0/2)\mathfrak m_+-\cst\ee^{-3M}
 \ge(c_0/4)\mathfrak m_+ ,
\]
since $\mathfrak m_+\ge X^{-C_5/2}/2$. Conversely
\[
 \mathfrak m_-\le\sum_{k=k_1+1}^{k_2}\|U_{-k}\|^2
       \le \exp(2L_*)\sum_{k=k_1+1}^{k_2}\|U_k\|^2
       \le 2\exp(2L_*) .
\]
Thus $a_i=\mathfrak m_+/\mathfrak m_-$ satisfies
\[
 \cst\ge a_i\ge\frac{\sqrt{\e_{\rm sh}}}{4}\ee^{-2L_*}
 \ge\exp(-\cst L_*),
\]
since $\log X=o(L_*)$.

Write \(\mathcal H(t)\) for the true Robin matrix on \(J'\)
at \(z(t,w)\) and \(D(t)=\nabla_x\mathcal H(t)\) componentwise.
For \(\widehat c_i=c_i/\sqrt{\mathfrak m_-}\) we obtain
\begin{align*}
 \|(\mathcal H(t_i)-T)\widehat c_i\|&\le\exp(-M),\\
 \langle\widehat c_i,D(t_i)\widehat c_i\rangle
     &=g_s-a_i(p_i-g_s)+O(\exp(-M)).
\end{align*}
In fact the residual of the zero extension before normalization
has only the four boundary terms with moduli
\(|u(-k_2-1)|, |u(-k_2)|, |u(-k_1-1)|, |u(-k_1)|\).
The reflected cuts have a positive proportional margin from the
ends of \(J'\), so the Robin additions make no contribution.
Since $\mathfrak m_-^{-1/2}\le\cst X^{C_5/4}$, normalization gives
\[
 \cst X^{C_5/4}\ee^{L_*-m/A_2}\le\ee^{-M},
 \qquad \cst X^{C_5/2}\ee^{-3M}\le\ee^{-M}
\]
for the two errors, as $m/A_2=A_2 M$ and $L_*=o(M)$.

\paragraph{Groups with separated output intervals.}
At fixed \(j,w,\zeta\) sort the remaining positive roots.
First join consecutive roots when their gap is at most
\(\exp(-M/128)\). Each resulting group has at most \(K_0\)
members since a chain of \(K_0+1\) would already contradict the
local bound. Within each such group choose one
\(\ell\in[M/16,M/8]\) at distance at least \(\Delta\) from
the negative logarithms of all its consecutive gaps. The total
length forbidden is at most $2K_0\Delta\le M/500<M/8-M/16$.
For each gap $d$ in the group,
\[
 d\le\ee^{-\ell}\ \Longrightarrow\ -\log d\ge\ell+\Delta,\qquad
 d>\ee^{-\ell}\ \Longrightarrow\ -\log d\le\ell-\Delta .
\]
Now join consecutive roots within that group only for gaps
at most \(\exp(-\ell)\). Each final group has diameter at most
\(K_0\exp(-\ell-\Delta)\). Within one first group, different
final groups are separated by at least \(\exp(-\ell+\Delta)\).

For a final group choose its first point \(t_0\) and set
\[
 Q=\1_{[T-\exp(-\ell),\,T+\exp(-\ell)]}(\mathcal H(t_0)).
\]
The maps \(\mathcal H,D\) are uniformly Lipschitz in \(t\) in
operator norm. The residual bound and the spectral theorem give
for each member
\[
 \|(1-Q)\widehat c_i\|
 \le\ee^\ell\|(\mathcal H(t_0)-T)\widehat c_i\|
 \le\ee^\ell(\ee^{-M}+\cst |t_i-t_0|)
 \le\ee^{-M+\ell}+\cst K_0\ee^{-\Delta}.
\]
In particular \(Q\ne0\). All its levels are within \(r_{\rm ref}\) of \(T\)
and continue simply with projection norm at most two on the
complex radius-\(r_{\rm ref}\) ball about the phase at \(t_0\), by the
removal step.

For two distinct such levels \(\lambda,\mu\), Harnack's inequality
applied to the logarithm of the reciprocal gap as above yields
\(|\lambda-\mu|\le\cst\exp(-\ell/2)\) on the ball of radius
\(r_{\rm ref}/3\). Indeed the initial gap is at most \(2\exp(-\ell)\)
and the Harnack factor on each complex line is at least \(1/2\).
By Cauchy's estimate the gradients at the center differ by at
most \(\cst r_{\rm ref}^{-1}\exp(-\ell/2)\). For orthonormal real vectors
\(u_\lambda,u_\mu\) of these levels at the center,
\[
 |\langle u_\lambda,D(t_0)u_\mu\rangle|
    \le \cst r_{\rm ref}^{-1}|\lambda-\mu| .
\]
Indeed differentiate \(\mathcal H\Pi_\mu=\mu\Pi_\mu\) in phase,
multiply on the left and right by the two vectors and use Cauchy's
estimate on radius $r_{\rm ref}/2$,
\[
 \langle u_\lambda,(\partial\mathcal H)u_\mu\rangle
 =(\mu-\lambda)\langle u_\lambda,(\partial\Pi_\mu)u_\mu\rangle,
 \qquad \|\partial\Pi_\mu\|\le4/r_{\rm ref}.
\]
The diagonal entries are the phase gradients. Since the operator
norm on $\operatorname{ran}Q$ is at most the Hilbert--Schmidt norm,
we can bound it by $\tr Q$ times the maximum entry.
Thus for each $\lambda$ of $Q$, using $\tr Q\le m$,
\[
 \|QD(t_0)Q-(\nabla\lambda)Q\|
       \le\cst m r_{\rm ref}^{-1}\exp(-\ell/2)
\]
componentwise. Testing against each \(\widehat c_i\) and using
$\|\widehat c_i\|=1$, the projection loss costs at most
$2\|D(t_0)-(\nabla\lambda)I\|\|(1-Q)\widehat c_i\|$ componentwise.
Together with the change in $D$ and the velocity estimate, the total error is bounded by
\[
 \cst\big(m r_{\rm ref}^{-1}\ee^{-\ell/2}
          +\ee^{-M+\ell}+K_0\ee^{-\Delta}\big)=O(\ee^{-\Delta/2}),
\]
since $\log m+100A_3+\log K_0=o(\Delta)$ and $\ell\ge M/16$.
Thus
\[
 \nabla\lambda=g_s-a_i(p_i-g_s)+O(\exp(-\Delta/2))
\]
for every member \(i\) and every level of \(Q\).

In particular
\[
 \partial_t\lambda(t_0)=-a_i h\cdot p_i+O(\ee^{-\Delta/2}),\qquad
 |a_i h\cdot p_i|\ge(c_0/2)\ee^{-\cst L_*}\gg\ee^{-\Delta/2}.
\]
Hence $|\partial_t\lambda(t_0)|\ge\exp(-\cst L_*)$ with sign opposite
to the input angular derivative.
On the half ball the Hessian has norm at most \(\cst/r_{\rm ref}\) by
Hellmann--Feynman and Cauchy's estimate. On $|t-t_0|\le d=\exp(-\ell+\Delta/3)$
the derivative changes by at most
$\cst d/r_{\rm ref}=o(\exp(-\cst L_*))$.
Writing $\sigma=\operatorname{sgn}\partial_t\lambda(t_0)$, we get
\[
 \pm\sigma(\lambda(t_0\pm d)-T)
 \ge\tfrac12 d\ee^{-\cst L_*}-\ee^{-\ell}
 =\ee^{-\ell}(\tfrac12\ee^{\Delta/3-\cst L_*}-1)>0.
\]
Thus each level yields a unique simple crossing there. At that
crossing the velocity formula holds with error \(O(\exp(-\Delta/3))\).
These zeros are distinct by real simplicity. Their intervals
are disjoint across final groups of the same first group by
the choice of $\ell$, since $2d/\exp(-\ell+\Delta)=2\exp(-2\Delta/3)<1$.
Across different first groups,
$d/\exp(-M/128)\le\exp(-7M/128+\Delta/3)=o(1)$.
All crossings stay in the working cube by the margins on
the positive family.

\paragraph{Capacity of the reflected subspace.}
It remains to compare \(\tr Q\) with the sum of the input
weights in this final group. For a vector \(v'\) on \(J'\)
define \(\mathcal U(t)v'\) on the middle sites \(k\) of \(J\)
by taking the first component of
\[
   C_k(z(t,w),T)
      \begin{pmatrix}v'(-k)\\ v'(-k-1)\end{pmatrix}
\]
and put it equal to zero elsewhere in \(J\). Here \(C_k\)
denotes $T_{[-k,k)}$ as in Section~\ref{sec:transport}. Each coordinate on the
left enters at most two pairs. Since \(h\cdot g_s=0\),
$\partial_t C_k=\mathcal D_h C_k$. For either $\mathcal U$ or its derivative,
the squared output norm is at most
\[
 \ee^{2L_*}\sum_{k\ {\rm middle}}(|v'(-k)|^2+|v'(-k-1)|^2)
 \le2\ee^{2L_*}\|v'\|^2 .
\]
Thus
\[
 \|\mathcal U(t)\|+\|\partial_t\mathcal U(t)\|
      \le\cst\exp(L_*)
\]
throughout the segments from \(t_0\) to the group members.
Indeed \eqref{eq:source-centered} holds on the angular
neighborhoods supplied at the retained points, whose radii
dominate \(r_{\rm ref}\). For each input both negative coordinates used
at a middle site lie inside its reflected cuts. It follows
from the recurrence that
\(\mathcal U(t_i)c_i=Wu_i\) exactly, with the unnormalized \(c_i\).
In particular for \(\mathcal W=\operatorname{ran}(\mathcal U(t_0)Q)\)
we have
\begin{align*}
 \dist(Wu_i,\mathcal W)
 &\le\|(\mathcal U(t_i)-\mathcal U(t_0))c_i\|
       +\|\mathcal U(t_0)(1-Q)c_i\|\\
 &\le\cst\exp(2L_*)\big(
     K_0\exp(-\Delta)+\exp(-M+\ell)\big)
 \le\exp(-\Delta/2).
\end{align*}

The positive branches in the group are distinct on a common
ball as in the local multiplicity argument. At \(t_0\) their
real normalized vectors \(u_i^0\) are orthonormal. Choosing
their signs, Cauchy's estimate on the positive projections yields
\[
 \|u_i^0-u_i\|\le \cst (X\eta)^{-1}K_0\exp(-\ell-\Delta).
\]
Indeed, for $\xi=\langle u_i^0,u_i\rangle\ge0$,
\[
 \|u_i^0-u_i\|^2=2(1-\xi)\le2(1-\xi^2)
 =2\|(\Pi_i(t_0)-\Pi_i(t_i))u_i\|^2
\]
with $\Pi_i$ the positive branch projection.
Let $P_{\mathcal W}$ denote the orthogonal projection onto $\mathcal W$. As $\mathcal W\subset\operatorname{ran}W$, we have $P_{\mathcal W}W=P_{\mathcal W}$ and hence
\[
 S_i=\|Wu_i\|^2=\|P_{\mathcal W}u_i\|^2+\dist(Wu_i,\mathcal W)^2 .
\]
Replacing $u_i$ by $u_i^0$ in the first term costs at most $2\|u_i-u_i^0\|$. Bessel's inequality and $\dim\mathcal W\le\tr Q$ therefore imply
\[
 \sum_{\text{group}} S_i
 \le \sum_{\text{group}}\|P_{\mathcal W}u_i^0\|^2
       +\exp(-\Delta/3)
 \le \tr Q+\exp(-\Delta/3) .
\]
Indeed the two errors sum to at most
$K_0\ee^{-\Delta}+\cst K_0^2(X\eta)^{-1}\ee^{-\ell-\Delta}
\le\ee^{-\Delta/3}$ by $\log K_0+\log(1/\eta)=o(\Delta)$.

There are \(\tr Q\) distinct available outputs for this group,
each satisfying the velocity estimate with every member. Fill
their unit capacities successively from the input weights in
order, splitting a weight at a capacity boundary. Thus for each group the unused weight is exactly
$(\sum_{\rm group}S_i-\tr Q)_+\le\exp(-\Delta/3)$. These choices
can be made measurably by ordering the roots, choosing the first
admissible rational \(\ell\) in a fixed enumeration and ordering
the output levels at \(t_0\). The construction of the matching
does not use a selection among the possible original witnesses.
The initial \(O(m)\) bound per \(j,w\) makes the total additional
loss \(O(mN\exp(-\Delta/3))\). Adding the earlier removal cost
and using the bijection \(j\mapsto-j-m\) proves the assertion.
\end{proof}

\section{Saturation of the kernel in every rank}\label{sec:saturation}

The unit capacity in Proposition~\ref{prop:mirror} allows the use
of a single velocity test on both sides. An odd function of a
slope would give a cancellation under reflection, but a signed
test would require control of the discarded crossings. Adding
a constant after truncation yields a nonnegative test. We keep
the constant in both lower bounds and use the sharp upper bound
for the entire reflected count.

\begin{prop}\label{prop:endpoint}
For every \(\omega\) satisfying \eqref{eq:dc}, at
\(\rho\)-almost every pair over \(P_+\), the common kernel of the jet rows is saturated.
\end{prop}

\begin{proof}
Work first on \(\mathcal I\) as in Section~\ref{sec:angular-setup}.
Use a fixed cap and one of the countably many frame directions
\(h\). Fix a signed coordinate vector \(v_0\), a positive integer
\(D_{\rm tr}\) and a positive rational \(c_0\). Denote by
\(\chi_{c_0}(a)\) the function of \(|a|\) equal to zero up to
\(c_0\), to one from \(2c_0\) on and affine in between.
For \(u\perp h\) in the velocity ball take
\[
 \Phi_u(p)=\chi_{c_0}(h\cdot p)
 \left[D_{\rm tr}+
   \operatorname{clip}_{[-D_{\rm tr},D_{\rm tr}]}
       \left(\frac{v_0\cdot(p-u)}{|h\cdot p|}\right)\right],
\]
where clipping means projection onto the indicated real interval.
The value at a zero denominator is zero. The test takes values in
\([0,2D_{\rm tr}]\) and is uniformly Lipschitz in the three
arguments $h,u,p$ on these bounded sets for fixed parameters.
In fact the denominator may be replaced by $\max(c_0,|h\cdot p|)$
without changing the test, and the reciprocal then has Lipschitz
constant at most $c_0^{-2}$ as a function of $h\cdot p$.

We claim that at almost every source
\begin{equation}\label{eq:clipped-current}
 \mathcal B(E,g,h):=\int |h\cdot p|\Phi_g(p)\dd\sigma_E(y)
          \le D_{\rm tr} V_E(h),\qquad p=g(y,E).
\end{equation}
Here \(g\) without arguments denotes \(g(x,E)\). We justify in
detail the simultaneous choices needed for the claim.

\paragraph{Choice of one experiment.}
Suppose that the reverse strict inequality with an additional
gap \(\epsilon_1>0\) holds on a positive mass of sources.
Restrict to a positive mass portion with fixed chart and
derivative coordinates, on which a fixed component of
\(B^{\mathsf t}g\) is bounded away from zero and
\(\sigma_E(\T^{\mathfrak d})\le D_\sigma<\infty\). The source
condition, the restrictions on the velocity and the band and
the gap test are measurable conditions on the jet, since \(E\)
is included in the jet and the conditional measures can be
chosen as a Borel kernel. By inner regularity of the jet law
on the countable product retain a compact subset of these
jets whose preimage \(\mathcal A\) has mass \(\rho(\mathcal A)>0\).
Since $\mathcal B(E,g,h)\le 2D_{\rm tr}D_\sigma\sup|p|$ on this set,
choose \(0<d_0<1/4\) so small that
\[
  4d_0\,\sup_{\mathcal A} \mathcal B(E,g,h)<\epsilon_1/4 .
\]
Fix the exponents $\alpha,\zeta,t_{\rm flat},a$ of the source
experiment and the intervening powers $\gamma_i,\delta$ of
Section~\ref{sec:countsetup}. Leave the size of the menu and
$D_{\rm sep}$ open for the moment.
Apply Lemma~\ref{lem:markermass} on \(\mathcal A\) with the
finite measure
\[\1_{\mathcal A}(x,E)\dd E\,\sigma_E(\dd x)\sigma_E(\dd y).\]
Choose the fixed cutoff list and the finite menu of length
exponents so the omitted integral satisfies
\begin{equation}\label{eq:missed-mass}
 \int (1-W_n(F(y,E)))\,|h\cdot p|\Phi_g(p)\dd\sigma_E(y)
                   <\epsilon_1/4
\end{equation}
except for mass less than \(\rho(\mathcal A)/8\) for all sufficiently
large \(R\) in the experiment of Proposition~\ref{prop:source}.
Indeed the integrand apart from \(1-W_n\) is bounded by
\(2D_{\rm tr}\sup|p|\) and supported on \(|p|\ge c_0\).
For the nonnegative integral $Y$ on the left,
$\int\1_{\{Y\ge\epsilon_1/4\}}\le(4/\epsilon_1)\int Y$
in the source experiment. Take the menu sufficiently large also for
the loss of source mass from the arithmetic test to be less
than \(\rho(\mathcal A)/8\), by Lemma~\ref{lem:sparse}.
The menu, all the powers depending on it and the fixed choices
of marker tests are now held constant as \(R\) increases.
More explicitly, if $q_{\rm miss}$ is the product mass omitted by
the fixed plateaus and $P_{\max}$ bounds $|p|$, the limiting upper bound
for the integral of the left side of \eqref{eq:missed-mass} over
sources and draws is
\[
 2D_{\rm tr}P_{\max}\big(q_{\rm miss}
       +\mathfrak d D_\sigma\rho(\mathcal A)/J_0\big).
\]
Choose first $q_{\rm miss}$ small and then $J_0$ large so this is
strictly less than $\epsilon_1\rho(\mathcal A)/32$ and
$\mathfrak d/J_0<1/8$. Now choose the separated powers of this
menu, then $D_{\rm sep}$. For each such fixed choice,
$\eta_0\ll r_{\rm ref}\ll\eta\ll\exp(-X^{D_{\rm sep}})$.
No power is adjusted to the outcome of a draw.

Take a common compact set \(K\) of energies for
Proposition~\ref{prop:upper}, Lemma~\ref{lem:moveweight} and
Propositions~\ref{prop:lower} and~\ref{prop:mirror}.
We may assume joint continuity of \(V_E(h)\) on \(K\) times
the sphere by the compact restriction preceding
Proposition~\ref{prop:upper}. Compact restrictions and uniform
eventual estimates cost arbitrarily little \(\nu\)-mass
by Corollary~\ref{jet:dos}. Arrange that \(E\notin K\)
costs less than \(\rho(\mathcal A)/8\) on \(\mathcal A\).
At the original energies retain Lebesgue density points of
\(K\), with uniform density convergence by Egorov's theorem
at a further cost less than \(\rho(\mathcal A)/8\).

Impose also the common source restrictions of
Lemma~\ref{lem:incidences} at both radii, including the
uniform pointwise thresholds. The total additional fixed loss
can be made smaller than \(\rho(\mathcal A)/8\), with a further
loss \(o(1)\) in the experiment. These restrictions preserve
the compact set used in the incoming measure comparison.

Use normalized Lebesgue measure on the parameter cube
\(|s|_\infty\le\eta_0/4\) in \(\R^r\) together with the measure
of the experiment. On the retained charts the first row of
\(D\) has norm bounded below by compact invertibility.
Since \(\partial_s f(s)=B^{\mathsf t}g_s\) in gradient notation
and \(g_s=g+o(1)\), at least one coordinate derivative of \(f\)
has modulus bounded below throughout this cube, choosing the
coordinate fixed on the chart. All derivatives of order
one are bounded above and \(|f(0)-E|=o(\eta_0)\), so the image
lies in $[E-\cst\eta_0,E+\cst\eta_0]$. If the chosen derivative
has modulus at least $c$, monotonicity in that coordinate gives
\[
 \frac{|\{s:f(s)\notin K\}|}{(\eta_0/2)^r}
 \le\frac{2}{c\eta_0}|[E-\cst\eta_0,E+\cst\eta_0]\setminus K|=o(1)
\]
by the uniform density property.

The five fixed losses and this last exclusion leave mass at least
$(1-5/8)\rho(\mathcal A)-o(1)$ on which
\eqref{eq:missed-mass} and \eqref{eq:source-overlap}
hold with $E,T\in K$. The additional exceptional fractions
in \eqref{eq:source-centered} and \eqref{eq:source-exterior}
tend to zero in measure there by Proposition~\ref{prop:source}
and Fubini's theorem. The errors in the crossing and reflection
estimates of Propositions~\ref{prop:lower} and~\ref{prop:mirror}
can also be taken to tend to zero in measure by their averaged
bounds and Markov's inequality. For the finite list of nonnegative errors $e_i$, choose successive
$R$ so that $\sum_i\int\1_{\{e_i>1/j\}}<\rho(\mathcal A)/8$
at the $j$th choice. This leaves a positive mass of simultaneous
choices of sources, lengths and individual parameters $s$ with
$\max_i e_i\le1/j$. This selection uses the
whole experiment before fixing \(s\). We have \(|T-E|=O(\eta_0)\)
and \(g_s-g=o(1)\). Take a subsequence with \(T,E\to E_*\in K\)
and \(h\to h_*\). All errors below are along this subsequence.

\paragraph{Comparison of both counts.}
Apply Proposition~\ref{prop:lower} with the test \(\Phi_{g_s}\).
Lemma~\ref{lem:moveweight} transfers the two conditional
integrals from \(T\) to \(E\) up to \(o(1)\), including the
varying marker \(W_n\). The uniform Lipschitz bound allows
$g_s$ to be replaced by $g$. In fact the combined error is at most
$\cst(n^{-10}+n^2\eta_0+D_\sigma|g_s-g|)=o(1)$.
Consequently
\begin{align*}
 R_+(\Phi_{g_s})+R_-(\Phi_{g_s})
 &\ge(1-2d_0)\big(2\mathcal B(E,g,h)-\epsilon_1/4\big)-o(1)\\
 &\ge 2D_{\rm tr} V_E(h)+\epsilon_1
\end{align*}
eventually. The first line uses \eqref{eq:missed-mass}. The
second follows since
\[
 (1-2d_0)(2\mathcal B-\epsilon_1/4)-2D_{\rm tr}V_E(h)
 \ge2\epsilon_1-4d_0\mathcal B-\epsilon_1/4>3\epsilon_1/2.
\]

For every matched pair in Proposition~\ref{prop:mirror} one has
\[
                  \Phi_{g_s}(p_i)+\Phi_{g_s}(p')\le 2D_{\rm tr}+o(1).
\]
If either angular speed is at most \(c_0\), one term vanishes.
Otherwise \(p'-g_s=-a_i(p_i-g_s)+o(1)\) and \(g_s\perp h\)
imply \(|h\cdot p'|=a_i|h\cdot p_i|+o(1)\). Putting the two unclipped ratios over the common denominator $|h\cdot p_i||h\cdot p'|\ge c_0^2$, we obtain the numerator
\[
 v_0\cdot(p_i-g_s)\big(|h\cdot p'|-a_i|h\cdot p_i|\big)+o(1)=o(1).
\]
Thus the ratios sum to $o(1)$ uniformly for the fixed cutoff.
Clipping is odd and Lipschitz. The cutoffs can only decrease
the nonnegative brackets. This comparison needs no fixed
positive lower bound for \(a_i\).

The bound \(O(m)\) for the number of inputs at fixed \(j,w\)
in the proof of Proposition~\ref{prop:mirror} allows replacement
of \(b(t,w)\) by \(b(t',w)\) on matched pieces at normalized
cost $o(1)$. For each output $l$ write $w_{il}$ for the matched
amount from input $i$ and $c_l=\sum_i w_{il}\le1$. With $\Phi=\Phi_{g_s}$,
\[
 \sum_i w_{il}\big(\Phi(p_i)+\Phi(p'_l)\big)+(1-c_l)\Phi(p'_l)
 \le2D_{\rm tr}+o(1)c_l .
\]
Multiply by $b(t'_l,w)$ and sum. The error uses only
$\sum_l c_l\le\sum_i S_i=O(m)$. The unmatched input costs at most
$2D_{\rm tr}\|b\|_\infty D_{j,w}$, which contributes $o(1)$ after
integration, averaging and normalization by $mN$.
The bijection of starts now yields
\[
 R_+(\Phi_{g_s})+R_-(\Phi_{g_s})\le 2D_{\rm tr}Z_-+o(1).
\]
By Proposition~\ref{prop:upper} and continuity on \(K\),
\(\limsup (Z_--V_E(h))\le0\). The lower and upper bounds are
incompatible, proving \eqref{eq:clipped-current}.

\paragraph{Removal of the cutoffs and the final contradiction.}
Impose \eqref{eq:clipped-current} simultaneously for the
countably many choices above. At a fixed source let \(c_0\)
decrease to zero first. The integrand is bounded by
$2D_{\rm tr}|h\cdot p|$ for fixed $D_{\rm tr}$. Dominated convergence
and subtraction of $D_{\rm tr}V_E(h)$ give
\[
 \int_{h\cdot p\ne0}\operatorname{clip}_{[-D_{\rm tr}|h\cdot p|,\,D_{\rm tr}|h\cdot p|]}
          (v_0\cdot(p-g))\dd\sigma_E\le0 .
\]
As $D_{\rm tr}\to\infty$ the integrand converges on this set to
$v_0\cdot(p-g)$ and has modulus at most $|p-g|$, integrable for the
finite measure $\sigma_E$. Dominated convergence and both signs
of each coordinate vector give
\[
                 \int_{h\cdot p\ne0}(p-g)\dd\sigma_E=0 .
\]
Fix the original orthonormal frame on the cap. For \(p\notin V\)
the inner product of \(p\) with the image of
\((1,a,\ldots,a^{k-1})\) is a nonzero polynomial in \(a\) of degree
at most \(k-1\). Thus along distinct rational values of \(a\) at
most \(k-1\) directions in the parametrized sequence miss this
$p$. For $p\in V$ every direction misses $p$. Thus for this sequence
$h_j$ the indicators $\1_{\{h_j\cdot p\ne0\}}$ converge pointwise to
$\1_{\{p\notin V\}}$. Dominated convergence in the last identity now yields
\begin{equation}\label{eq:barycenter}
          \int_{p\notin V}p\dd\sigma_E
                  =g\,\sigma_E\{p\notin V\}.
\end{equation}
Up to this identity there has been no division by the mass of
$\{p\notin V\}$. For the nonsaturated sources of minimal rank
under consideration it is now positive by Lemma~\ref{lem:transverse}.

For the common exceptional source set $Z$,
$0=\rho(Z)=\int\sigma_E(\{x:(x,E)\in Z\})\dd E$.
Hence for Lebesgue almost every $E$ the source conclusions hold for
$\sigma_E$-almost every source at that energy, with
Lemma~\ref{lem:zeromean} also valid.
If sources have positive conditional mass, fix one such
source satisfying all the conclusions. By Lemma~\ref{lem:transverse}
almost every label with velocity in \(V\) is itself a source
with the same row space. For every such label outside the
common null set, \eqref{eq:barycenter} computes its velocity
as the barycenter of the same part of the law outside \(V\).
Hence these velocities all equal \(g\). Adding their contribution
to \eqref{eq:barycenter} yields
\[
         0=\int p\dd\sigma_E
 =g\,\sigma_E\{p\notin V\}+g\,\sigma_E\{p\in V\}
 =g\,\sigma_E(\T^{\mathfrak d})\ne0 .
\]
The last inequality uses both $g\ne0$ and the positive conditional mass of sources. Thus no minimal rank of positive source mass exists.
Integration in \(E\) and a countable covering of \(P_+\)
finish the proof.
\end{proof}

\section{Matching nearby levels by small phase translations}\label{sec:match}

Saturation reduces the possible kernels to a countable family. We can now fix the kernel and match the transverse coordinates of many finite levels with the same target. The main issue is simultaneity. A small probability of a bad match under the finite spectral weights need not control a level of very small individual weight.

\paragraph{Scale hierarchy guide.}
For a fixed integer $B\ge1$ the relevant lengths satisfy
\[
 Q^{1/(3B)}\le m\le (Q/10)^{1/B},
 \qquad Q\le R,\qquad Q=2^{2^j},\quad R\text{ dyadic}.
\]
The input interval has length $m$ and lies in $[-m^B,m^B]$. For $Q/4\le l\le3Q/4$,
\[
 [-m^B,m^B]\subset[-Q/10,Q/10]\subset[-l,Q-1-l]
\]
for large $Q$, so every middle placement contains the input interval. The larger lengths $R$ serve to compare distributions of derivatives with the limiting law at resolution fixed by $Q$.

We work on a compact positive-exponent energy interval in the interior of a larger such interval. Choose $0<\sigma<s/10$, where $s$ is the Poisson exponent in Lemma~\ref{jet:coupling}. We weaken the error rates in that lemma and in Lemma~\ref{jet:quantitative} by using $\sigma$ in their conclusions, keeping the original regularization in the coupling. We also require real cuts in strips of length comparable with $m$ to give adjacent amplitudes at most $\ee^{-m^{8\sigma}}$ for unit eigenvectors at energies in the larger interval. These requirements are compatible by taking $\sigma$ smaller than one sixteenth of the real cut exponent. The estimates apply to Fourier cutoffs of degree at least $m^2$ since the residual from replacing the analytic sampling law is $O(\ee^{-c m^2})$ and the Green-matrix norm bounds on the cut intervals are $\ee^{o(m)}$.
Indeed, writing $\theta$ for the real cut exponent, the resulting
entry bound is
$\cst\ee^{-c m^\theta}+\cst\exp(-cm^2+o(m))\le\ee^{-m^{8\sigma}}$
since $\theta>16\sigma$.

Write $\mathcal K_m=[m/4,3m/4]\cap\Z$ for the middle sites in $[0,m-1]$. At standard phase $y$ let $\lambda_i(y)$ denote the $i$th ordered level, $\Pi_i(y)$ its rank-one orthogonal projection and $w_i(y;l)=(\Pi_i(y))_{ll}$ its weight at site $l$. For a box starting at $q$ the standard phase is $x+q\omega$. We write $f_i(x)=\lambda_i(x+q\omega)$ when using the original phase. Standard boxes in distributional arguments use Dirichlet ends and $v^{[m]}$. The boxes whose levels we match may have other end data.
When an input interval carries endpoint changes or a different
sampling law, its projection entries and corresponding input weights
are those of that interval. The standard
boxes used for the distributional comparisons always retain the
Dirichlet convention.

\subsection{The two inputs from fixed-target counting}

Denote the jet rank by $r$, the common kernel by $U$ and its orthogonal complement by $V$. By Proposition~\ref{prop:endpoint}, each deficient rank allows restriction to one of countably many fixed subspaces $U$. At full rank use $U=\{0\}$. Select a list $J$ of $r$ raw derivatives including the energy and assume that the matrix $D$ of derivatives of $J$ in an orthonormal basis of $V$ is invertible. In the deficient case use a list from Proposition~\ref{prop:line-labels}, with multi-indices supported on the chosen transverse coordinate axes. Its differential may be expressed in the orthonormal basis because every row annihilates $U$. Denote the corresponding list and matrix on a finite branch by $J_i,D_i$. Derivatives of the limiting array here mean the corresponding entries one order higher.

Two conclusions apply on a countable exhaustion by good compact sets $A$ of pairs $p=(x,E)$, up to a $\rho$-null set.
\begin{enumerate}[\upshape (i)]
\item For $t\in J(A)$ there are finitely many arrays
\[
 \mathcal L_A(t)=\{F(p):p\in A,\ J(p)=t\}.
\]
This follows from Lemma~\ref{jet:full-labels} and Proposition~\ref{prop:line-labels}. For any exceptional null set $Z$ of targets and a cutoff equal to one on the piece,
$\rho(A\cap\{J\in Z\})\le\int_Z p^\chi(t)\dd t=0$
by absolute continuity of the cutoff $J$-law. No finiteness of the phase fiber is used.
\item Given $\beta>0$, for all large dyadic $Q$, $p\in A$, $l_0\in\mathcal K_Q$ and $y_0=x-l_0\omega$,
\begin{equation}\label{eq:match-trace}
 \sum_{i:\,|\lambda_i(y_0)-E|\le\ee^{-Q^\beta}}
       \sum_{l\in\mathcal K_Q}w_i(y_0;l)\le\cst_{A,\beta}.
\end{equation}
This is the middle trace bound of Propositions~\ref{jet:full-trace} and~\ref{prop:line-trace}.
\end{enumerate}
Only finitely many exponents need be made uniform in one application. All ensuing almost-everywhere statements may be intersected for countably many choices of these data. We take $F$ continuous on $A$ in the product topology by Lusin's theorem. Write $D^{\rm all}$ for the matrix of derivatives of $J$ in all phase directions. Choose a nonnegative Lipschitz piecewise polynomial cutoff $\chi(E,D^{\rm all})$ supported on a compact set where $D$ is invertible, equal to one on a neighborhood of the marked parameters in $A$. Take its energy support in the interior of the larger positive-exponent
interval, as in Section~\ref{sec:jets}. Thus $|\det D|$ is bounded
above and bounded away from zero on the support. The cutoff in the finite law is $\chi_i=\chi(\lambda_i,D_i^{\rm all})$. The limiting law with this cutoff includes points outside $A$, even points of a different rank.

\subsection{Two distributional comparisons}

Let
\[
 b=\frac{\sigma}{12B},\qquad c=\frac{\sigma}{24B},
 \qquad h_Q=\ee^{-Q^b},\qquad H_Q=h_Q^{-1}.
\]
For an array $G=(G_\alpha)$ bin all entries with $|\alpha|\le\lfloor Q^c\rfloor$, clipping them at $\pm H_Q$ before using intervals of length $h_Q$. A single translation of the interval grid is allowed. Denote this joint bin by $\mathcal B_Q(G)$ and the full raw derivative array of a branch by $\mathcal F_i$. In a second comparison use a lift chart of the phase torus of side less than one, with a nonnegative piecewise linear cutoff $\kappa$ supported in its interior. Denote the lift by $\widetilde x$ and partition the chart into coordinate boxes of side $h_Q$. We use finitely many charts with $\kappa=1$ on smaller open cubes covering the torus.

\begin{lemma}\label{lem:match-bins}
The translation of the derivative grid can be chosen for each $Q$ so that both of the following comparisons hold, with the error measured by the sum over bins of the $L^1$ distances of the target densities.
\begin{enumerate}[\upshape (i)]
\item At standard phase $y$ give each level the measure $Q^{-1}\chi_i(y)\dd y$. Use target $J_i(y)$ and bins $\mathcal B_Q(\mathcal F_i(y))$. The comparison with the target $J$ and bins $\mathcal B_Q(F)$ under $\chi\rho$ has error $O(Q^{-1/2})$.
\item Fix $l\in\mathcal K_Q$. At $y=x-l\omega$ use weight $\kappa(\widetilde x)\chi_i(y)w_i(y;l)\dd x$, the phase bins of $\widetilde x$ and target
\[
 (J_i(y),\pi_U\widetilde x).
\]
The comparison with the same phase bins and the target $(J,\pi_U\widetilde x)$ under $\kappa\chi\rho$ has error at most $\ee^{-Q^{\sigma/8}}$, uniformly in $l$. At full rank the additional coordinate is absent.
\end{enumerate}
\end{lemma}

\begin{proof}
Keep the bins fixed at resolution $Q$ and consider all dyadic $R\ge Q$. In the second comparison use the prescribed site at $R=Q$ and the central site at larger sizes. At a site of depth at least $\sqrt R$ the joint coupling of Lemma~\ref{jet:quantitative} compares all raw derivatives through order $\lfloor Q^c\rfloor$ to accuracy $\ee^{-R^{\sigma/4}}$ except on joint mass at most $\ee^{-R^{\sigma/4}}$ whenever either cutoff is positive. The estimate includes the finitely many derivatives in $J,D$ for $Q$ large. Phase bins always match since the coupled physical phases agree. For a uniform grid translation in $[0,h_Q)$ the expected mismatch of derivative bins at such a site is bounded by
\[
 \big(1+\cst(1+Q^c)^{\mathfrak d}h_Q^{-1}\big)\ee^{-R^{\sigma/4}}.
\]
Indeed the probability of separation of two clipped entries is bounded by their difference divided by $h_Q$, capped at one. Let $M_R$ be the mismatch mass averaged over interior sites.
Since $b<\sigma/4$ and $R\ge Q$,
\[
 \mathbb E\sum_{R\ge Q,\ R\ {\rm dyadic}}\ee^{R^{\sigma/4}/4}M_R
 \le\sum_{R\ge Q,\ R\ {\rm dyadic}}\exp\big(Q^b+O(\log Q)-3R^{\sigma/4}/4\big)
 =o(1).
\]
Choose a translation for which the sum is below one. Then
$M_R\le\exp(-R^{\sigma/4}/4)$ simultaneously at every such $R$.

For (i) average over all observation sites. The sites of depth less than $\sqrt R$ cost at most
$2\lceil\sqrt R\rceil/R=O(R^{-1/2})$ in total mass by completeness. For each bounded test $f$ of target and bin write $f_i(y)=f(J_i(y),\mathcal B_Q(\mathcal F_i(y)))$.
Changing variables $y=x-l\omega$ yields
\[
 \frac1R\sum_l\int\sum_i(\chi_i w_i(\cdot;l) f_i)(x-l\omega)\dd x
 =\frac1R\int\sum_i\chi_i(y)f_i(y)\sum_l w_i(y;l)\dd y
 =\frac1R\int\sum_i\chi_i f_i\dd y .
\] This identity uses the absence of any phase coordinate in its target and bins. In (ii) no exterior sites occur.

For clarity, let $p_{R,d}$ be the finite density in bin $d$ for either comparison. The densities exist by the area formula in (ii), since the augmented Jacobian has absolute determinant $|\det D_i|$. In (i) use the same formula on local lifts augmented by $\pi_U\widetilde y$ and integrate out this coordinate, or apply the coarea formula. Uniformly for $R\ge Q$ one has
\begin{equation}\label{eq:match-bv}
 \sum_d\|p_{R,d}\|_{BV}\le R^{\cst}\ee^{\cst Q^b}.
\end{equation}
We give the details that concern the growing derivative orders. In Laurent variables $X_j=\exp(2\pi\ci y_j)$ let $P(X,w)$ be the characteristic polynomial and $\mathcal D_j=2\pi\ci X_j\partial_{X_j}$. Differentiating $A/P_w^u$ on a simple root gives denominator $P_w^{u+2}$ and numerator
\[
 P_w^2\mathcal D_j A-P_w A_w\mathcal D_jP
 -uA(P_w\mathcal D_jP_w-P_{ww}\mathcal D_jP).
\]
Starting from $A=w$, $u=0$, each differentiation increases the degree and the Laurent radii of the numerator by at most twice the corresponding bounds for $P$. All required jet tests therefore have degrees bounded by a fixed power of $R$.

For a target derivative in (i) multiply the corresponding column of $D_i^{-1}$, embedded in $V$, by the cutoff weight $R^{-1}\chi_i$. For (ii) the target map in the splitting $V\oplus U$ has block triangular derivative. Its inverse is
\[
 \begin{pmatrix}D_i&\partial_U J_i\\0&I\end{pmatrix}^{-1}
  =\begin{pmatrix}D_i^{-1}&-D_i^{-1}\partial_U J_i\\0&I\end{pmatrix}.
\]
Use the corresponding column of this matrix multiplied by $\kappa\chi_i w_i$. The fields are set equal to zero off the cutoff. The cutoff on $D_i^{\rm all}$ bounds $\partial_U J_i$, so all the fields are uniformly bounded. Before binning or multiplying by the chart cutoff $\kappa$, the scalar components have polynomially many monotonicity intervals on each coordinate line by Lemma~\ref{jet:variation}. Along a line the chart cutoff has boundedly many affine pieces. For each component $f$,
$\operatorname{Var}(\kappa f)\le\|\kappa\|_\infty\operatorname{Var}(f)
+\|f\|_\infty\operatorname{Var}(\kappa)$,
so no rationality of the lift coordinate is needed.

A clipped derivative adds at most $2+2H_Q/h_Q$ threshold tests. Each threshold on a coordinate circle is either attained identically on the branch or attained at polynomially many points by the resultant argument of Lemma~\ref{jet:variation}. The identically attained case introduces no cuts. Phase bins alone add $O(1+h_Q^{-1})$ cuts. On each remaining subinterval exactly one bin receives the field. For a component $f$ split among bins as $f_d$, the variation along this line satisfies
\[
 \begin{aligned}
 \sum_d\operatorname{Var}(f_d)&\le\operatorname{Var}(f)+
       2\|f\|_\infty\,\#\{\text{cuts}\},\\
 \#\{\text{cuts}\}
 &\le R^{\cst}(1+Q^c)^{\mathfrak d}(2+2H_Q/h_Q)+\cst(1+h_Q^{-1})
 \le R^{\cst'}\ee^{2Q^b}.
 \end{aligned}
\]
Here variation is distributional, so values at isolated points do not enter. Multiplication by the number of levels and summation over the $\mathfrak d$ phase coordinates retain the bound in \eqref{eq:match-bv}. More explicitly, for target map $T_i$, bin $d$ and coordinate $j$,
let $X_{i,d,j}$ be the corresponding binned field including its weight.
For a smooth compactly supported test $\varphi$,
\[
 \begin{aligned}
 \int\partial_j\varphi\,p_{R,d}
 &=\sum_i\int\nabla(\varphi\circ T_i)\cdot X_{i,d,j}\\
 &=-\sum_i\int(\varphi\circ T_i)\dd(\operatorname{div}X_{i,d,j}).
 \end{aligned}
\]
Thus the variation of the target derivative is bounded by the sum
of the total variations of these divergence measures. This proves \eqref{eq:match-bv} without counting the joint alphabet.

Mollify each target at scale $\exp(-R^{\sigma/4}/10)$ with a smooth probability kernel. The cost of removing this mollification at sizes $R,2R$ is at most
\[
 (2R)^{\cst}\exp(\cst Q^b-R^{\sigma/4}/10)
\]
by \eqref{eq:match-bv}. Compare the two mollified laws through the true one. The $L^1$ translation estimate for the kernel costs at most $\cst\exp(R^{\sigma/4}/10)$ times the target displacement on matched good pairs. Cutoff differences are bounded by Lipschitz continuity. Exceptional and mismatched mass costs at most a constant times that mass, independently of the mollifier radius. The summed $L^1$ distance of the adjacent densities is therefore $O(R^{-1/2})$ in (i) and at most $\exp(-R^{\sigma/4}/20)$ in (ii). Indeed $Q^b+\log R=o(R^{\sigma/4})$ uniformly for $R\ge Q$.
Telescoping yields the asserted errors since
\[
 \sum_{j\ge0}(2^j Q)^{-1/2}=\frac{Q^{-1/2}}{1-2^{-1/2}},\qquad
 \sum_{j\ge0}\exp(-(2^j Q)^{\sigma/4}/20)
 \le2\exp(-Q^{\sigma/4}/20)\le\ee^{-Q^{\sigma/8}}
\]
for large $Q$, by the decreasing successive ratios in the second sum. For fixed $Q$ and each bin the limit is identified by bounded Lipschitz test functions and the same coupling, proving absolute continuity also for the augmented limiting law.
\end{proof}

\subsection{An annulus estimate at the exact target}

Use the metric on derivative arrays given by
\[
 d_{\rm jet}(G,G')=\sum_\alpha\ee^{-|\alpha|}
                    \min\{1,|G_\alpha-G'_\alpha|\}.
\]
The tail above order $h$ is at most
\[
 \sum_{l>h}\binom{l+\mathfrak d-1}{\mathfrak d-1}\ee^{-l}
 \le\cst(1+h)^{\mathfrak d-1}\ee^{-h}
           \sum_{j\ge0}(1+j)^{\mathfrak d-1}\ee^{-j}.
\] For $t\in J(A)$ denote by $\Delta_A(t,G)$ the distance to $\mathcal L_A(t)$ in this metric. This distance is measurable by compactness. Restrict the points being tested to measurable subsets $A'\subset A$ on which distinct members of $\mathcal L_A(J(p))$ have mutual distance at least $\delta_*>0$. These subsets exhaust $A$ as $\delta_*$ decreases to zero, since the fibers are finite. Measurability follows by testing distances between two points in a common fiber on closed intervals in $(0,\infty)$ and using compact projection.

Fix $a>0$ and denote $a'=\min(a,\sigma/1000)$ and $\zeta=\sigma/(48B)$. The annuli
\[
 \ee^{-Q^{2\zeta}}\le \Delta_A(t,G)\le\ee^{-Q^{a'/(12B)}},
 \qquad Q=2^{2^j},\quad t\in J(A),
\]
have bounded overlap in $(t,G)$. Indeed replacing $j$ by $j+l$ replaces $Q$ by $Q^{2^l}$, so it suffices to choose $l$ with $2^l a'/(12B)>2\zeta$.
Then the outer radius at $j+l$ is smaller than the inner radius at $j$,
and the multiplicity is at most $l$. The distance zero is excluded. Their total $\chi\rho$-mass under $(J,F)$ is summable in $j$.

Represent a derivative bin by its lower endpoints through order $\lfloor Q^c\rfloor$ followed by zeros. If the tested entries all have magnitude at most $H_Q/2$, the distance to the representative is bounded for large $Q$ by
\[
 h_Q\sum_\alpha\ee^{-|\alpha|}
 +\cst(1+Q^c)^{\mathfrak d-1}\ee^{-Q^c}
 \le\ee^{-Q^{\sigma/(30B)}}
\]
since $b>c>\sigma/(30B)$. Call the bin exceptional at $t$ if $t\in J(A)$, its representative $G_d$ has tested entries bounded by $3H_Q/4$ and
\begin{equation}\label{eq:match-annulus}
 \tfrac12\ee^{-Q^\zeta}\le \Delta_A(t,G_d)\le 2\ee^{-Q^{a'/(10B)}} .
\end{equation}
Every array in such a bin lies in the preceding annulus for large $Q$, since none of its tested coordinates can have been clipped. Applying Lemma~\ref{lem:match-bins}(i) to the target-dependent selection of bins yields
\begin{align}
 B_Q&=\frac1Q\sum_i\int_{\T^{\mathfrak d}}\chi_i(y)
       \1_{\{\mathcal B_Q(\mathcal F_i(y))\ \mathrm{exceptional\ at}\ J_i(y)\}}\dd y,
       \qquad \sum_{j} B_{2^{2^j}}<\infty .
       \label{eq:match-sum}
\end{align}
Indeed, writing $\mathcal A_Q$ for the displayed annulus and $p_d$
for the limiting bin densities at this resolution,
\[
 B_Q\le(\chi\rho)\{(J,F)\in\mathcal A_Q\}
 +\sum_d\|p_{Q,d}-p_d\|_1
 \le(\chi\rho)\{(J,F)\in\mathcal A_Q\}+\cst Q^{-1/2}.
\]
Both bounds are summable along the prescribed sequence. The argument uses no rate of concentration of the full limiting law near the marked arrays.

\subsection{A simultaneous translation for all nearby levels}

For each integer $m$ allow a predetermined family of at most $m^{D_0}$ interval data, with $D_0$ fixed. Each interval has length $m$, is contained in $[-m^B,m^B]$ and has fixed real end shifts of modulus at most one. Use the true sampling law or a common Fourier truncation of degree at least $m^2$. In comparisons of finitely many different interval lengths, polynomially bounded cutoff degrees are allowed, with the polynomial fixed in advance. A width condition at energy $E$ always refers to the same pair $(x,E)$ before any branch or interval is chosen.

\begin{prop}\label{prop:match-coherent}
For each such prescribed family there is a conull set of marked pairs $p=(x,E)$, possibly depending on the family, on which the following holds. For every fixed $a>0$ and every sufficiently large $m$, consider all ordered levels $f_i$ in these data satisfying
\begin{equation}\label{eq:match-input}
 |f_i(x)-E|\le\ee^{-m^a},\qquad
 \sum_{l\in\mathcal K_m} w_i(x+q\omega;l)\ge\ee^{-m^\sigma}
\end{equation}
in their respective boxes starting at $q$. Each has a displacement $v_i\in V$ with $|v_i|\le\ee^{-m^{a'}/2}$ at which its selected jet equals $J(p)$. Moreover
\begin{equation}\label{eq:match-all}
 \max_{|\alpha|\le m^{\sigma/100}}
  |\partial^\alpha f_i(x+v_i)-F_\alpha(p)|\le\ee^{-m^{\sigma/100}} .
\end{equation}
For any two distinct indices of the same box let $\Delta_{ij}=|f_i(x)-f_j(x)|$. For fixed sufficiently large $\cst_1,\cst_2$ and a positive $\cst_0$,
\begin{equation}\label{eq:match-shift}
 \cst_0\Delta_{ij}\le |g\cdot(v_i-v_j)|,\qquad
 |v_i-v_j|\le m^{\cst_1}\Delta_{ij}.
\end{equation}
There is a bounded holomorphic function $f_*$ on a complex polydisc of radius $2m^{-\cst_2}$ about $x$ such that simultaneously
\begin{equation}\label{eq:match-germ}
 \sup_{|z|_\infty\le m^{-\cst_2}}
 |f_i(x+z)-f_*(x+z-v_i)|\le\ee^{-m^{\sigma/200}}.
\end{equation}
The exponents $\sigma/100$ and $\sigma/200$ do not depend on $a,B$ or $D_0$. The polynomial radii may depend on the family complexity and height exponents.
\end{prop}

\begin{proof}
We give the proof using polynomial Fourier cutoffs. If the true sampling law is requested for a length-$m$ interval, replace it throughout the proof by the cutoff of degree $m^2$. Real eigenvalue and projection errors are $\ee^{-c_1m^2}$ after decreasing $c_1>0$, by the real Jacobi gap bound $\ee^{-\cst m}$. On a relative regularity polydisc all simple gaps of the truncated pencil stay at least $\ee^{-\cst' m}$ and its spectral projections are bounded. Resolvent integration on circles of radius $\ee^{-2\cst' m}$ about each level gives uniform errors $\ee^{-c_2m^2}$ also on a smaller polydisc. The circles can be fixed locally. Indeed the Fourier tail there is $\ee^{-c m^2}$ and the resolvent bound from the spectral projections costs only $O(m\ee^{2\cst' m})$. For a higher cutoff the tail relative to degree $m^2$ is still $O(\ee^{-c m^2})$ on the smaller strip, so the same resolvent contours apply. Indeed on a polydisc of radius $m^{-C}$ Cauchy's estimate on the half disc
costs $|\alpha|!(2m^C)^{|\alpha|}$. For $|\alpha|\le m^{\sigma/100}$
or $|\alpha|\le Q^c$ in the stated window, its logarithm is
$O(m^{\sigma/8}\log m)=o(m^2)$ since $Q^c\le m^{3Bc}=m^{\sigma/8}$.

For relative comparisons use the truncated differences plus this additive error. In \eqref{eq:match-shift} the two levels are in the same connected box, so its real gap absorbs that error. The implicit-function shifts can always be taken for the actual functions, since the comparisons below have spare powers in their exponents.

\smallskip
\noindent\emph{Local inversion.}
The windows of the scale hierarchy cover every sufficiently large integer $m$ since the lower endpoint of the next window is $Q^{2/(3B)}<(Q/10)^{1/B}$ eventually. At the original phase $x$ use Lemma~\ref{jet:relative} simultaneously for the listed boxes in each window, a centered dyadic reference of comparable length for each $m$, the standard $Q$-box at every middle placement and all the differences between these levels. Include the individual diagonal entries of the spectral projections. All these lists have polynomial size in $Q$. If $Q^{C}$ is the polynomial
factor in the exceptional estimate, taking its small parameter
$Q^{-C-3}$ leaves mass at most $Q^{-3}$ by the phase marginal of $\rho$,
summable even over all integer $Q$. The resulting radius $Q^{-2C-3}$
is at least $m^{-3B(2C+3)}$.

We can impose all estimates with uniform thresholds on the compact pieces already used, by exhaustion. More precisely, fix the frame, the indices, the family of intervals and a positive rational input exponent $a$ before making the compact exhaustion. In \eqref{eq:match-trace} use a fixed rational exponent below $a'/(5B)$, which yields a larger window than needed. For a finite number of eventual bounds take the sets on which all thresholds are below an integer and then use inner regularity and Lusin's theorem. For countably many bounds choose the individual thresholds with summable losses of arbitrarily small total mass before taking compact subsets. The cutoff can be fixed with a plateau around the marks on each piece. Proposition~\ref{jet:limits} supplies the reference approximants and their fixed derivatives on these pieces.

For a level $f_i$ in \eqref{eq:match-input} its difference from the length-comparable reference at $x$ is $O(\ee^{-m^{a'}})$, hence uniformly of this size on an inverse-polynomial polydisc by relative regularity. The fixed jet derivatives agree with the limiting ones to within $m^{\cst}\ee^{-m^{a'}}$ there at the center, by Cauchy's inequalities and the dyadic telescope. Write $J_{f_i}$ for the selected jet in physical coordinates. The derivative in $V$ is close to $D(p)$ at $x$ and differs from it by $o(1)$ throughout a smaller inverse-polynomial ball by the second derivative bound. Indeed with $D_0'=D(p)$ the map
$G(v)=v-(D_0')^{-1}(J_{f_i}(x+v)-t)$, $t=J(p)$, satisfies
\[
 \sup\|G'\|\le\|(D_0')^{-1}\|\sup\|\partial_VJ_{f_i}-D_0'\|
   \le\tfrac12,\qquad |G(0)|\le m^{\cst}\ee^{-m^{a'}} .
\]
It preserves the closed ball of radius $2|G(0)|$ centered at zero,
contained in the smaller polynomial ball. Its fixed point is unique there and satisfies
\[
 J_{f_i}(x+v_i)=J(p)=t,\qquad |v_i|\le\ee^{-m^{a'}/2}.
\]
The claimed closeness of derivatives at the center holds through order $m^{a'/2}$ with error $\ee^{-m^{a'}/3}$. Indeed Cauchy's estimates cost $O(m^{a'/2}\log Q)=o(m^{a'})$ in the logarithm, while at dyadic sizes $R\gtrsim m$ the telescoping costs $O(m^{a'/2}\log R)$ against the fixed larger power from the energy accuracy. The move to $x+v_i$ costs at most $\ee^{-m^{a'}/2+O(m^{a'/2}\log Q)}$. Thus the metric error is at most
\[
 \cst\ee^{-m^{a'}/3+o(m^{a'})}
 +\cst(1+m^{a'/2})^{\mathfrak d-1}\ee^{-m^{a'/2}},
\]
which yields
\begin{equation}\label{eq:match-near}
 d_{\rm jet}(\mathcal F_{f_i}(x+v_i),F(p))\le\ee^{-m^{a'/3}} .
\end{equation}

\smallskip
\noindent\emph{Transfer to every larger placement.}
Let $S_Q\subset A'$ consist of points for which some $m$ in the window and some level in \eqref{eq:match-input} violate \eqref{eq:match-all}. By \eqref{eq:match-near} and the separation on $A'$, the nearest member of $\mathcal L_A(t)$ to the offending array is $F(p)$. The distance is at least $\ee^{-2m^{\sigma/100}}$, by the weight of a coordinate witnessing the failure.

Fix such a point and one offending branch $f_i$. Writing $u$ for the unit eigenvector,
\[
 m\max_{l\in\mathcal K_m}|u(l)|^2
 \ge\sum_{l\in\mathcal K_m}|u(l)|^2\ge\ee^{-m^\sigma}.
\]
Choose a maximizing middle site, of amplitude at least $m^{-1/2}\ee^{-m^\sigma/2}$. Cut the normalized eigenvector on either side of this site inside the same box, using the real cuts at energy $f_i(x)$. After normalization of the restriction and extension by zero its full residual at that energy is bounded by
\[
 \cst\sqrt m\,\exp(m^\sigma/2-m^{8\sigma})+\cst\ee^{-c_1m^2}
 \le \ee^{-Q^{2\sigma/B}}.
\]
Here $m^{8\sigma}\ge Q^{8\sigma/(3B)}$ and $8/3>2$,
so even $\tfrac12 m^{8\sigma}-Q^{2\sigma/B}\to\infty$.
In particular this vector fits inside every placement $[-l,Q-1-l]$ with $l\in\mathcal K_Q$. The spectral theorem supplies a level $f'$ in each such placement differing at $x$ from $f_i$ by at most $\ee^{-Q^{2\sigma/B}}$, absorbing the larger truncation tail with the slack in the estimate. By the relative difference bound on a common inverse-polynomial ball, this comparison survives near $x+v_i$. Cauchy's inequalities and inversion on $V$ give
\begin{align*}
 J_{f'}(x+v')&=t,\qquad |v'-v_i|\le\ee^{-Q^{\sigma/B}},\\
 d_{\rm jet}(\mathcal F_{f'}(x+v'),\mathcal F_{f_i}(x+v_i))
 &\le\ee^{-Q^{\sigma/(30B)}}.
\end{align*}
For the second estimate the entrywise error through order $Q^c$
is at most
\[
 \exp(O(Q^c\log Q))
   \big(\ee^{-Q^{2\sigma/B}}+\ee^{-Q^{\sigma/B}}\big),
\]
by Cauchy's estimate for the difference and integration of the next
derivative over the displacement. This is $o(\exp(-Q^c))$.
The metric tail has the bound used for the bin representatives. Each tested entry is bounded by $H_Q/2$ by Cauchy, since $Q^c\log Q=o(Q^b)$. The standard phase $y'=x-l\omega+v'$ is therefore a preimage on a standard $Q$-branch at the exact target $t$, with cutoff one. Its bin satisfies \eqref{eq:match-annulus}. Indeed $m^{\sigma/100}\le Q^{\sigma/(100B)}=o(Q^\zeta)$ while $m^{a'/3}\ge Q^{a'/(9B)}$. In fact, with $\epsilon_Q=2\ee^{-Q^{\sigma/(30B)}}$ for the two
metric errors, the triangle inequality gives
\[
 \begin{aligned}
 \Delta_A(t,G_d)&\ge\ee^{-2m^{\sigma/100}}-\epsilon_Q
   \ge\tfrac12\ee^{-Q^\zeta},\\
 \Delta_A(t,G_d)&\le\ee^{-m^{a'/3}}+\epsilon_Q
   \le2\ee^{-Q^{a'/(10B)}}.
 \end{aligned}
\] Each of the order-$Q$ placements has thus produced an exceptional preimage.

\smallskip
\noindent\emph{Summing the observation weights.}
We prove
\begin{equation}\label{eq:match-charge}
 \rho(S_Q)\le \cst_A B_Q+\cst_A\ee^{-Q^{\sigma/8}} .
\end{equation}
Work in one of the smaller physical chart cubes, where $\kappa=1$. At each augmented target $(t,z)$ select all phase bins containing at least one point $p=(x,E)$ of $S_Q$ in that cube with $(J(p),\pi_U\widetilde x)=(t,z)$. The integral of the resulting true mass dominates the mass of $S_Q$ in the cube. Lemma~\ref{lem:match-bins}(ii), applied for each $l\in\mathcal K_Q$, bounds this integral by $\ee^{-Q^{\sigma/8}}$ plus the integral of the sum over the corresponding preimages of
\[
 \frac{\chi_i(y_i)\kappa(\widetilde x_i)}{|\det D_i(y_i)|}\,
  w_i(y_i;l),\qquad
 y_i=x_i-l\omega,\quad J_i(y_i)=t,\quad \pi_U\widetilde x_i=z .
\]
Here $i$ indexes a standard $Q$-level. The local solution of $J_{f_i}(x+v_i)=t$ on each compact piece is Borel, since the Newton iterations with $D_i(x)^{-1}$ frozen at the base point are measurable and converge there. The finite window tests defining $S_Q$ are therefore Borel. The selection sets are universally measurable as projections of Borel relations. Cover the regular locus of each augmented map by countably many injective open patches and disjointize them in order. On each resulting Borel piece the augmented map has a Borel inverse, so compatible preimages can be counted by summing indicators in the completed measure. This procedure permits overcounting by all compatible preimages without choosing a measurable witness.

For each contributing preimage, a point of $S_Q$ with the same target has $|\widetilde x_i-\widetilde x|\le\cst h_Q$ and $\widetilde x_i-\widetilde x\in V$. The preceding transfer at this point for the same $l$ yields an exceptional preimage $(y',i')$ with
\[
 J_{i'}(y')=t,\qquad y_i-y'\in V,\qquad
 |y_i-y'|\le \ee^{-Q^{a'/(4B)}}
\]
in a common small lift. Indeed
\[
 |y_i-y'|\le\cst h_Q+\ee^{-m^{a'}/2}+\ee^{-Q^{\sigma/B}}
 \le\cst\ee^{-Q^b}+\ee^{-Q^{a'/(3B)}/2}+\ee^{-Q^{\sigma/B}},
\]
and all three powers exceed $a'/(4B)$. Choose a smaller standard chart containing $y'$ and put $z'=\pi_U\widetilde y'$. Since $v'\in V$,
\[
 z'=z-\pi_U\widetilde{l\omega}+\pi_U h
\]
for a bounded integral vector $h$, where $\widetilde{l\omega}$ is a fixed fundamental lift. For each of the finitely many chart choices and $h$ the change $(t,z)\mapsto(t,z')$ preserves Lebesgue measure. Sum first over $l$ and make these changes of variables, counting a contribution for every compatible exceptional preimage.
Here compatibility at a given placement and choice of charts means
that \emph{some} original point of $S_Q$ in the selected bin at
$(t,z)$ produces the exceptional preimage by the transfer just
proved for that placement. We count the indicator of existence
once for the pair of inverse images on the specified charts.
This indicator is universally measurable by the projection
argument above. Proximity of two inverse images alone would
not supply the original point needed to bound the sum.

Fix such an exceptional preimage $(y',i')$ and choose a single witness $p_0=(x_0,E)\in S_Q$, $l_0\in\mathcal K_Q$ giving rise to it. At $y_*=x_0-l_0\omega$ all the standard eigenvalues and diagonal projections have the common polynomial-radius bounds. Every contributing $y_i$ is within $2\ee^{-Q^{a'/(4B)}}$ of $y_*$, regardless of the witness used to obtain it. Since the first entry of $t$ is $E$, Weyl's inequality yields
\[
 |\lambda_i(y_*)-E|\le\ee^{-Q^{a'/(5B)}}.
\]
For fixed $i$, two such lifts $y_i,\widehat y_i$ have difference
$w\in V$ and the same selected jet. On their segment comparison with
the reference at $x_0$ gives $\partial_V J_i=D(p_0)+o(1)$.
Consequently
$0=|J_i(\widehat y_i)-J_i(y_i)|\ge(\|D(p_0)^{-1}\|^{-1}-o(1))|w|$,
so they coincide. For fixed $i,l$ the phase $x_i$ is then determined modulo one. Chart multiplicities are bounded. The sum of the weights attributed to $(y',i')$ over all sites is at most
\[
 \cst\sum_{i:\,|\lambda_i(y_*)-E|\le\ee^{-Q^{a'/(5B)}}}
             \sum_{l\in\mathcal K_Q} w_i(y_*;l)
       + Q^{\cst}\ee^{-Q^{a'/(4B)}} \le \cst_A .
\]
Indeed, for each of at most $Q^2$ pairs $(i,l)$, Cauchy's bound for
the diagonal entry gives
$|w_i(y_i;l)-w_i(y_*;l)|\le Q^{\cst}|y_i-y_*|
\le 2Q^{\cst}\ee^{-Q^{a'/(4B)}}$.
The last inequality is \eqref{eq:match-trace} at $p_0$. In particular the count is evaluated at one original spectral point. No trace hypothesis at a selected exceptional preimage is needed.

Each exceptional preimage receiving a contribution has cutoff one and bounded Jacobian. By the area formula for the standard augmented target $(J_{i'},\pi_U\widetilde y')$, the integral in $(t,z')$ of their number is at most $\cst Q B_Q$, using the bounded chart overlap. The factor $Q$ comes from undoing the normalization in \eqref{eq:match-sum}. The left side has counted each marked point in the smaller physical
chart cube $C$ once per site. Thus
\[
 |\mathcal K_Q|\rho(S_Q\cap\{x\in C\})
 \le\cst_A Q B_Q+|\mathcal K_Q|\ee^{-Q^{\sigma/8}} .
\]
Division by $|\mathcal K_Q|\ge Q/2$ and summation over the fixed
physical charts prove \eqref{eq:match-charge}.

Equations \eqref{eq:match-sum} and \eqref{eq:match-charge} imply \eqref{eq:match-all} by Borel--Cantelli. For \eqref{eq:match-all} a decreasing countable sequence of $a>0$ suffices by inclusion of the energy windows. Indeed for $0<a_0<a$ one has $\ee^{-m^a}\le\ee^{-m^{a_0}}$.
The polynomial-radius comparisons at the original phase were made
for entire lists, independently of the width. Applying local inversion
to the actual difference for this $a$ thus gives the stronger displacement
bound. Its shift agrees with the one for $a_0$ by uniqueness in the
common polynomial ball.

\smallskip
\noindent\emph{Relative displacement and a common germ.}
For two different levels of the same connected box, relative regularity makes their gap at $x+v_i$ lie between $\Delta_{ij}/2$ and $2\Delta_{ij}$. All differences in the selected jet there are bounded by $m^{\cst}\Delta_{ij}$ by Cauchy. For the upper bound in \eqref{eq:match-shift}, the lower Lipschitz estimate on the injectivity ball gives
\[
 c|v_i-v_j|
 \le |J_{f_j}(x+v_i)-J_{f_j}(x+v_j)|
 =|J_{f_j}(x+v_i)-J_{f_i}(x+v_i)|\le m^{\cst}\Delta_{ij}.
\] Since $f_i(x+v_i)=f_j(x+v_j)=E$, Taylor expansion of $f_j$ at $x+v_j$ yields
\[
 \tfrac12\Delta_{ij}
 \le |g\cdot(v_i-v_j)|+\cst\ee^{-m^{\sigma/100}}|v_i-v_j|
                  +m^{\cst}|v_i-v_j|^2.
\]
After division by $\Delta_{ij}>0$ the last two terms are at most
$\cst m^{\cst_1}\ee^{-m^{\sigma/100}}
+2m^{\cst+2\cst_1}\ee^{-m^a}=o(1)$ by the upper displacement bound and \eqref{eq:match-input}. This proves the other bound even when the gap is much smaller than the absolute accuracy in \eqref{eq:match-all}.

If the list is nonempty, choose one index $i_*$ and let $f_*(x+z)=f_{i_*}(x+v_{i_*}+z)$. Expand the two functions in \eqref{eq:match-germ} at $x+v_i$ and $x+v_{i_*}$ with the common argument $z-v_i$. The coefficients through order $\lfloor m^{\sigma/100}\rfloor$ agree to within $2\ee^{-m^{\sigma/100}}/\alpha!$ by \eqref{eq:match-all}. On a sufficiently small inverse-polynomial polydisc the two Taylor tails are bounded by
$\cst\sum_{h>m^{\sigma/100}}(h+1)^{\mathfrak d-1}m^{-2h}$
by the common holomorphic radius. The ratio of consecutive summands
is at most $2^{\mathfrak d-1}m^{-2}$. Writing $L=m^{\sigma/100}$,
the total error is bounded by
\[
 2\ee^{-L}\exp\Big(\sum_j|z_j-(v_i)_j|\Big)
 +\cst(1+L)^{\mathfrak d-1}m^{-2L}
 \le\ee^{-m^{\sigma/200}},
\]
proving \eqref{eq:match-germ}. The empty list requires only a constant function.
\end{proof}

\subsection{A radius independent of the height of the placement}

A direct union bound for all phases $x+q\omega$ would give a radius exponent depending on the largest allowed $|q|$. A middle trace estimate removes this dependence for boxes with a level close to the marked energy.

\begin{prop}\label{prop:match-start}
For each integer $m$ prescribe at most $m^{D_0}$ profiles, each consisting of a length in $[c_1m,c_2m]$ and two end shifts in $[-1,1]$, where $0<c_1<c_2<\infty$ are fixed. For each prescribed sequence of these families there is a conull set of marked pairs $(x,E)$ and a constant $\cst_{\rm ini}$ independent of $B$ and $a$ with the following property. The conull set may depend on the sequence. For every fixed $B\ge1$ and $a>0$, for all large $m$ and all placements $|q|\le m^B$, suppose a profile at $y=x+q\omega$ has an eigenvalue within $\ee^{-m^a}$ of $E$. Let $r_{\rm ini}=m^{-\cst_{\rm ini}}$. Every ordered level and projection of this box is holomorphic on $|z|_\infty<4r_{\rm ini}$ about $y$. On $|z|_\infty\le 2r_{\rm ini}$,
\[
 \|\Pi_i(y+z)\|\le2,\qquad
 |\lambda_i(y+z)|+\|\nabla\lambda_i(y+z)\|\le\cst_v .
\]
For $|z|_\infty\le r_{\rm ini}$,
\begin{align*}
 \|\Pi_i(y+z)-\Pi_i(y)\|
 +\|\nabla\lambda_i(y+z)-\nabla\lambda_i(y)\|
 &\le \cst_v |z|_\infty/r_{\rm ini},\\
 |(\lambda_i-\lambda_j)(y+z)-(\lambda_i-\lambda_j)(y)|
 &\le \tfrac12|(\lambda_i-\lambda_j)(y)| .
\end{align*}
The assertions hold for $v$ and all Fourier cutoffs of degree at least $m^2$. At the original phase, each level within $\ee^{-m^a}$ of $E$ has every fixed-order derivative within $\ee^{-m^{a_1}}$ of the corresponding entry of $F(x,E)$, for each $0<a_1<\min(a,\sigma)$.
\end{prop}

\begin{proof}
Take the Fourier cutoff $m^2$ in one standard profile. By Lemma~\ref{jet:relative} there is an exceptional set $Z$ of standard phases of measure $\le m^{-D_0-6}$ outside which all internal gaps and diagonal projection entries are stable to relative error $1/10$ in a common inverse-polynomial polydisc. Its radius exponent depends on the profile complexity and exceptional power only. For $y\notin Z$ write the complex symmetric rank-one idempotent
$\Pi_i(y+z)=uu^t$ with $u^tu=1$. Since $u^t=(\bar u)^*$,
\[
 \begin{aligned}
 \|\Pi_i(y+z)\|&=\|u\|_2\|\bar u\|_2
 =\sum_j |u_j|^2=\sum_j|(\Pi_i(y+z))_{jj}|\\
 &\le\tfrac{11}{10}\sum_j(\Pi_i(y))_{jj}=\tfrac{11}{10},
 \end{aligned}
\]
using orthogonality and rank one at the real center. By the complex
Hellmann--Feynman identity,
\[
 |\partial\lambda_i|=|\tr(\Pi_i\partial H)|
 =|u^t(\partial H)u|\le\|u\|_2^2\|\partial H\|
 \le\tfrac{11}{10}\|\partial H\|.
\]
Take $4r_{\rm ini}$ inside the common radius. For $G=\Pi_i$ or
$\nabla\lambda_i$, Cauchy's bound on coordinate circles of radius
$r_{\rm ini}$ about points on the segment gives
\[
 \|G(y+z)-G(y)\|\le
 \frac{\mathfrak d|z|_\infty}{r_{\rm ini}}
 \sup_{|w|_\infty\le2r_{\rm ini}}\|G(y+w)\|,
 \qquad |z|_\infty\le r_{\rm ini}.
\]
The gap change is bounded directly by the relative estimate. The same Fourier perturbation argument as in Proposition~\ref{prop:match-coherent} includes all higher cutoffs and $v$ with the same exceptional set, using the slack in the bounds.

For the exceptional mass take $B$ integral and a dyadic $Q\asymp m^{B+2}$ large enough to have $l_q=Q/2-q\in\mathcal K_Q$ for every allowed $q$. Let $w=\ee^{-m^a}+\cst\ee^{-c m^2}$. A union bound and the change $y=x+q\omega$ bound the mass of marked points in $A$ with a qualifying box in $Z$ by
\begin{equation}\label{eq:match-site}
 \sum_i\int_Z\sum_{|q|\le m^B}
 \mu_{y-q\omega}^0
 \big(\{E':|E'-\lambda_i(y)|\le w,\ (y-q\omega,E')\in A\}\big)\dd y .
\end{equation}
Here $\lambda_i$ are the ordered levels of the cutoff profile. For fixed $y,i$ with a positive summand choose one witness $q_*,E_*$ in the indicated event. Every summand concerns a subset of $[E_*-2w,E_*+2w]$. At phase $y-q\omega$ use the coupling at site $l_q$ of the standard $Q$-box. The standard phase for every comparison is
\[
 Y=(y-q\omega)-l_q\omega=y-(Q/2)\omega.
\]
Use Lemma~\ref{jet:coupling} with the original exponent $s>10\sigma$. Since $\ee^{-Q^s/3}\le\ee^{-Q^\sigma/2}$, the fixed-phase comparison enlarges the energy interval by at most $\cst\ee^{-Q^\sigma/2}$ and costs at most that much mass per site. It is applicable since $E_*$ lies in the compact energy interval and all sites are in the middle half. Choose $0<\beta<\min(a,\sigma,1)/(2(B+2))$. Since $Q^\beta=O(m^{(B+2)\beta})=o(\min(m^a,m^2))$
and $\beta<\sigma$, we have
\[
 \ee^{Q^\beta}(2w+\cst\ee^{-Q^\sigma/2})
 \le 2\ee^{Q^\beta-m^a}+\cst\ee^{Q^\beta-cm^2}
       +\cst\ee^{Q^\beta-Q^\sigma/2}=o(1).
\]
Thus the enlarged interval lies in $E_*\pm\ee^{-Q^\beta}$. The distinct $q$ correspond to different sites. Their total mass is at most
\[
 \sum_{i':\,|\lambda_{i'}(Y)-E_*|\le\ee^{-Q^\beta}}
        \sum_{l\in\mathcal K_Q}w_{i'}(Y;l)+\cst Q\ee^{-Q^\sigma/2}
 \le\cst_{A,\beta}
\]
by \eqref{eq:match-trace} at the original witness $(y-q_*\omega,E_*)$. The levels in this display are those of the standard $Q$-box. This pointwise bound requires no measurable selection of a witness. Thus \eqref{eq:match-site} is at most $\cst_{A,\beta}m\Leb(Z)$, summable even after adding the prescribed profiles, since
$\sum_m m^{D_0}m\,m^{-D_0-6}=\sum_m m^{-5}<\infty$. Borel--Cantelli and countable exhaustion prove the uniform radius assertion. The derivative comparison at the origin follows separately by comparing at $x$ with a centered dyadic approximant of length comparable with $m$, using the polynomial-height list of placements in Lemma~\ref{jet:relative} and the dyadic telescope. For each fixed $\alpha$ the comparison gives
\[
 |\partial^\alpha\lambda_i(y)-F_\alpha(x,E)|
 \le m^{C_{\alpha,B}}(\ee^{-m^a}+\ee^{-c m^s}+\ee^{-c m^2})
 \le\ee^{-m^{a_1}},
\]
since $m^{a_1}+C_{\alpha,B}\log m=o(\min(m^a,m^s,m^2))$. For any $a_1<\min(a,\sigma)$ choose rational numbers $a_0,a_2$ with $a_1<a_2<\min(a_0,\sigma)$ and $a_0<a$. Applying the estimate at $a_0,a_2$ yields the simultaneous assertion by countability.
\end{proof}

All profile assertions permit random end data chosen on an auxiliary probability space independently of the original spectral pair. Conditional on the entire family of such data the arguments concern predetermined lists. For joint measurability use the success tests themselves at fixed
integer bounds and rational exponents. Real simplicity makes the
derivatives and projection entries Borel in the phase and real
end data. Use the first qualifying index in each finite selection.
The iterations solving for the phase shifts, with a default value on failure, are jointly
Borel and convergence is a countable Cauchy condition. Holomorphic
extensions can be tested by normal convergence of Taylor series
on smaller rational polydiscs, the projection identities and bounds
on a countable dense subset. Analytic continuation and the
one-dimensional eigenspace from the recurrence give simplicity on
these discs. Thus eventual success is a jointly measurable event.
The compact sets used in proving that its sections are conull
need not be chosen measurably in the profiles.
Writing $\mathbb P$ for the law of the end data and $Z$ for failure
of eventual success, Fubini gives
\[
 \int\mathbb P(Z_{(x,E)})\dd\rho(x,E)
 =\int\rho(Z_\zeta)\dd\mathbb P(\zeta)=0 .
\]
Thus the conclusions hold for almost every pair and almost every
realization of the data, simultaneously at all sufficiently large sizes. No independence among the different end choices is required for these statements. In particular a single pair of end shifts can be used at every placement of one starting profile. The number of distinct profiles in Proposition~\ref{prop:match-start} is counted before taking the union over placements.

\section{Selection of spatial centers}\label{sec:islands}

A failure of decay supplies two appreciable entries of a solution. To use the trace bound we first locate these entries relative to a bounded family of disjoint trials. We seek two consecutive trial lengths with the same maximal number of separated centers, so that shortening the trials leaves no additional center uncovered.

\paragraph{Scale hierarchy guide.}
Fix a pair $(x,E)$ in the full-measure set of the preceding conclusions, with $E$ regular for $\nu$. We use
\[
 1\ll R_0\ll s=R_0^2\ll p_0\ll N^\beta\ll N\ll P\asymp_K M.
\]
The powers of $N$ at the successive strict comparisons are separated by fixed positive margins.
Here $N$ measures the distance between two appreciable entries of a solution. The scale $M$ is an arbitrarily large fixed power of $N$ up to rounding. We choose the terminal radius $P$ to avoid cutting a center. The cores of radius $R_0/2$ have separations exceeding $N^\beta$. Trials inside the starting intervals of radius $p_0$ have errors much smaller than $\exp(-s)$.

\subsection{Generalized solutions}

A polynomially bounded solution of $H_x u=Eu$ with $u(0)=1$ exists at $\rho$-almost every pair. For completeness take positive weights $a_j=\cst(1+|j|)^{-4}$ of sum one. Put $\mu=\sum_j a_j\mu_x^j$ and write $P_x$ for the spectral resolution.
Since $|\langle\delta_i,P_x(S)\delta_j\rangle|^2\le\mu_x^i(S)\mu_x^j(S)$,
all matrix measures admit derivatives $K_{ij}$ with respect to $\mu$.
For each finitely supported rational complex vector $c$,
\[
 \sum_{i,j}\bar c_i K_{ij} c_j
 =\frac{\dd\langle c,P_x c\rangle}{\dd\mu}\ge0,\qquad
 \sum_j a_j K_{jj}=\frac{\dd\mu}{\dd\mu}=1 .
\]
A countable intersection and continuity on finite coordinate sets give
positive semidefiniteness. Taking matrix entries in
$H_xP_x(\dd E)=E P_x(\dd E)$ gives simultaneously
\[
 K_{i-1,j}+v(x+i\omega)K_{ij}+K_{i+1,j}=E K_{ij}
\]
for all $i,j$, $\mu$-almost everywhere. These assertions can also be imposed jointly in $(x,E)$ by differentiating the joint measures, or by measurable interval differentiation. Since $\mu_x^0(\{K_{00}=0\})=\int_{\{K_{00}=0\}}K_{00}\dd\mu=0$,
we have $K_{00}>0$ at $\mu_x^0$-almost every energy. With $u(j)=K_{j0}/K_{00}$ we have $u(0)=1$. Positivity of the two-by-two principal minors and $\sum_j a_jK_{jj}=1$ imply
\[
 |u(j)|^2\le K_{jj}/K_{00}\le(a_jK_{00})^{-1}.
\]
This is the required polynomial bound, with a constant depending on the spectral pair.

Let $u$ be any such solution. We consider a sequence $N\to\infty$, with $|j_N|=N$, satisfying one of the two lower bounds
\begin{align*}
 & |u(j_N)|\ge\exp(-N^{1-\delta_0}) &&(0<\delta_0<1/2),\\
 & |u(j_N)|\ge\exp(-o(N)). &&
\end{align*}
Call the first case the power version and the second the fixed-ratio version. The spatial construction works under the second bound alone. For any $0<\delta'<\delta_0$ and fixed $C>0$,
$N^{1-\delta_0}+C\log N=o(N^{1-\delta'})$, so decreasing $\delta_0$
absorbs any fixed polynomial factor.

\subsection{A finite set of disjoint trials}

Propositions~\ref{jet:full-trace} and~\ref{prop:line-trace} give an integer $K=K(x,E)$ independent of $a>0$ such that for all sufficiently large $M$ at most $K$ orthonormal vectors supported on $[-M,M]$ can have full residual at $E$ bounded by $\exp(-M^a)$. The threshold can depend on $a$. By Lemma~\ref{lem:cuts}, for some $b_0\in(0,1)$, in every strip of length comparable to $l$ one can cut at two adjacent sites where
\begin{equation}\label{eq:is-cut}
 |w(j)|+|w(j+1)|
 \le\ee^{-c l^{b_0}}\max_{\rm strip}|w|
    +\ee^{\cst l^{b_0}}\max_{\rm strip}|(H_x-E)w|.
\end{equation}
Indeed take a Green interval of length comparable to $L=\lfloor l^{b_0}\rfloor$
with $Ab_0<1$. Since $L^A/l\le l^{Ab_0-1}\to0$, the search fits in the
strip, leaving the two neighboring sites inside it. At either cut
site the two boundary terms cost at most
$2\ee^{-cL}\max_{\rm strip}|w|$, and the forcing costs at most
$\exp(\cst L^{1-2\xi})\max_{\rm strip}|(H_x-E)w|$
by the row norm bound. Combining the two estimates gives the assertion. Fix $M$ dyadic comparable to $N^{A_0}$, where $A_0$ is large enough that $A_0 b_0>10$ and $A_0\sigma/200>4$ for the $\sigma$ in Proposition~\ref{prop:match-coherent}.

Choose integers $D,B$ with $D>\max(16/b_0,16/\xi)$ and $B>10D$. The ratio $B/D$ may be prescribed arbitrarily large. Fix $\eta_0\in(0,1/10)$ and use $K+2$ trial lengths
\[
 l_i=\lfloor N^{\eta_0 B^{i-K-1}}\rfloor,\qquad 0\le i\le K+1 .
\]
For $|j|\le M/2-10iN^{2\eta_0}$ put $j\in S_i$ if there is a unit vector supported in $[j-l_i,j+l_i]$ of full residual at most $\exp(-l_i^{b_0/4})$. The origin belongs to every $S_i$, by cutting $u$ on the two sides between distances $l_i/4$ and $l_i/2$, then normalizing. The cut portion has norm at least $|u(0)|=1$.
Only the two removed bonds contribute, so \eqref{eq:is-cut} bounds the
residual by $\cst l_i^{\cst}\ee^{-c l_i^{b_0}}\le\ee^{-l_i^{b_0/4}}$. Write $k_i$ for the maximal number of centers in $S_i$ mutually separated by more than $100l_i$. Since $l_i\ge l_0\asymp M^{\eta_0 B^{-K-1}/A_0}$, for
$0<a<b_0\eta_0 B^{-K-1}/(4A_0)$ all these trials have residuals at
most $\exp(-M^a)$ eventually. Disjointness makes them orthonormal,
so $1\le k_i\le K$ for every $i$.

For each trial at $j\in S_{i+1}$ let $c$ be a site of maximal modulus. The modulus is at least $(2l_{i+1}+1)^{-1/2}$. Apply \eqref{eq:is-cut} in both strips between distances $l_i/4$ and $l_i/2$ from $c$. The portion between the cuts, extended by zero and normalized, has residual at most
\[
 \cst\sqrt{l_{i+1}}\left(\ee^{-c' l_i^{b_0}}
      +\ee^{\cst l_i^{b_0}-l_{i+1}^{b_0/4}}\right)
   \le\ee^{-l_i^{b_0/4}} .
\]
Indeed if $\chi$ denotes the portion retained from a trial $w$, then
\[
 (H_x-E)\chi w=\chi(H_x-E)w+[H_x,\chi]w,\qquad
 \|[H_x,\chi]w\|^2=\sum_{(a,a+1)\ {\rm cut}}(|w(a)|^2+|w(a+1)|^2).
\]
Divide by $\|\chi w\|\ge(2l_{i+1}+1)^{-1/2}$ and use
$l_{i+1}^{b_0/4}\asymp l_i^{Bb_0/4}\gg l_i^{b_0}\gg\log l_{i+1}$.
As $|c-j|\le l_{i+1}\le N^{\eta_0}$ the smaller spatial cutoff
leaves room for $c$ in $S_i$. Shortening the separated family preserves
separations greater than $(100-2)l_{i+1}>100l_i$. Hence $k_i\ge k_{i+1}$ for $0\le i\le K$. Since $\sum_{i=0}^K(k_i-k_{i+1})=k_0-k_{K+1}\le K-1<K+1$,
at least one of the nonnegative integer differences is zero.

Choose $i$ with $k_i=k_{i+1}$. The shortened sites $c_a$ of a maximizing family for $S_{i+1}$ are maximal in $S_i$, so every element of $S_i$ is within $100l_i$ of one of them. Let
\[
 R_0=400l_i,\qquad u_*=R_0^{b_0/2},\qquad
 s=R_0^2,\qquad R_0^D\le p_0<2R_0^D
\]
with $p_0$ dyadic. Two consequences will be useful.
\begin{enumerate}
\item Every unit vector supported in $[-M/3,M/3]$ outside all $|j-c_a|\le R_0/2$ has residual greater than $\ee^{-u_*}$. Otherwise center a shortening at a maximal entry, of modulus at least $M^{-1/2}$, now using strips of length comparable to $l_i^{1/3}$ at distances between $l_i^{1/3}$ and $3l_i^{1/3}$. The normalized residual is bounded by
\[
 \cst\sqrt M\left(\ee^{-c l_i^{b_0/3}}+
 \ee^{\cst l_i^{b_0/3}-u_*}\right)\le \ee^{-l_i^{b_0/4}}.
\]
Here $\log M=o(l_i^{b_0/4})$ and
$l_i^{b_0/4}=o(l_i^{b_0/3})$, $l_i^{b_0/3}=o(u_*)$.
The maximizing site would belong to $S_i$ at distance greater
than $R_0/2=200l_i$ from every center, contradicting the cover.
\item Shortening each original trial of $S_{i+1}$ at distances between $p_0/4$ and $p_0/2$ from its maximizing site yields a normalized vector of residual at most $\ee^{-12s}$. Indeed the cost is at most
\[
 \cst\sqrt{l_{i+1}}\left(\ee^{-c p_0^{b_0}}
   +\ee^{\cst p_0^{b_0}-l_{i+1}^{b_0/4}}\right)
\]
by \eqref{eq:is-cut}. Since $Db_0>16$ and $B>10D$,
\[
 \frac{s}{p_0^{b_0}}\asymp l_i^{2-Db_0}\to0,\qquad
 \frac{p_0^{b_0}}{l_{i+1}^{b_0/4}}\asymp l_i^{b_0(D-B/4)}\to0,\qquad
 \log l_{i+1}=o(s).
\]
Both exponential terms therefore absorb the normalization cost.
\end{enumerate}

Choose a dyadic $P\asymp_K M$, $P\le M/(1000K)$ such that no $|c_a|$ lies in $[P/10,10P]$. Indeed let $P_*$ be the largest dyadic at most $M/(1000K)$
and take $P_j=256^{-j}P_*$, $0\le j\le K$.
Since $10P_{j+1}<P_j/10$, the closed annuli are disjoint.
At most $K$ meet a center and $P_K>M/(2000K\,256^K)$. Retain just the $\ell$ centers with $|c_a|<P/10$, renumbered increasingly. At least one remains since $0\in S_i$. For dyadic $p_0\le p\le P$ let $\Lambda_p$ be the union of the intervals of radius $p$ about the remaining centers. The extreme retained centers differ by less than $P/5$, so
$\Lambda_P$ is one interval and all retained centers are in its middle half.
Since $\Lambda_P\subset[-11P/10,11P/10]\subset[-M/3,M/3]$
while every omitted center has modulus greater than $10P$,
the exterior lower bound in item 1 applies there with the retained cores alone. Equation \eqref{eq:is-cut} also supplies cuts between radii $R_0$ and $2R_0$ on both sides of each center. Passing to a subsequence fixes the choice of $i$ and $\ell$. If $p_0\asymp N^{a_0}$, we may take
\[
 \beta=\frac{B a_0}{2D}
\]
as a separation exponent. In fact $l_i\asymp N^{a_0/D}$, so
\[
 l_{i+1}\asymp N^{Ba_0/D}=N^{2\beta},\qquad
 98 l_{i+1}-2p_0>N^\beta,\qquad a_0<\beta\le\eta_0/2 .
\]
This permits moving each site by at most $p_0$. In particular $\beta/a_0$ can exceed any prescribed constant independent of the height $M/p_0$.

\subsection{Locating the two entries}

The central site is within $R_0/4$ of a center. We claim that $j_N$ is within $o(N)$ of some retained center. In the power version the distance is at most $2N^{1-\delta_0/2}$. Indeed, if the first assertion fails, an interval of radius $d=\lfloor c N\rfloor$ about $j_N$ lies outside the cores along a subsequence, with $c>0$ fixed. For the second use $d=\lfloor N^{1-\delta_0/2}\rfloor$ if the asserted bound fails.

In each case we can choose real shifts in $[-1,1]$ of both end diagonals so that the interval has no eigenvalue within $\exp(-s)$ of $E$. To see this, average each endpoint separately. For $I=[a,b]=[j_N-d,j_N+d]$, $W=[E-\ee^{-s},E+\ee^{-s}]$,
the same endpoint averaging calculation with rank-one interlacing
gives, for independent uniform shifts,
\[
 \mathbb E\sum_{\lambda_i\in W}(|v_i(a)|^2+|v_i(b)|^2)
 \le2\cdot\tfrac12|W|=2\ee^{-s}.
\]
Choose shifts with sum no larger than this bound. For any corresponding
unit eigenvector in the window, the omitted bonds and both end shifts
give after zero extension
\[
 \|(H_x-E)v_i\|
 \le\ee^{-s}+\sqrt{2(|v_i(a)|^2+|v_i(b)|^2)}
 \le\ee^{-s}+2\ee^{-s/2}<\ee^{-u_*}
\]
since $u_*/s=R_0^{b_0/2-2}\to0$, contradicting the exterior residual bound.

Here $R_0\le\cst N^{\eta_0/B}$ since $i\le K$, while $d\gtrsim N^{3/4}$.
Thus $s/d^\xi\le\cst N^{2\eta_0/B-3\xi/4}\to0$ by $B>10D$ and
$D>16/\xi$. The error in Lemma~\ref{lem:clip} is
$O(d\ee^{-s}+(1+s)d^{1-\xi})=o(d)$.
The clipped sum equals the log absolute determinant on $I$ by the gap,
and bounds it from above on each complementary interval of length $d$.
For either end $a'\in\{a,b\}$ Cramer's rule therefore gives
\[
 |G_I(j_N,a')|
 \le\frac{\exp(dL(E)+o(d))}{\exp((2d+1)L(E)-o(d))}
 \le\exp(-dL(E)+o(d)).
\]
The boundary forcing has absolute sum at most
$|u(a-1)|+|u(a)|+|u(b)|+|u(b+1)|\le N^{\cst}$
including the diagonal shifts. Hence
$\log|u(j_N)|\le-dL(E)+o(d)$, contradicting the respective lower
bounds since $d\asymp N$ in the fixed-ratio case and
$N^{1-\delta_0}/d=O(N^{-\delta_0/2})$ in the power case.

Cut $u$ between distances $P/2$ and $3P/4$ on both sides of zero and normalize the restriction, extended by zero inside $\Lambda_P$. Write $w$ for this unit vector. It vanishes at both endpoints of
$\Lambda_P$, so arbitrary diagonal changes there contribute zero.
For the matrix $H$ with potential $v^{[M]}$, \eqref{eq:is-cut} gives
\[
 \|(H-E)w\|\le\cst P^{\cst}\ee^{-cP^{b_0}}+\cst\ee^{-cM^2}
 <\ee^{-N^3}
\]
since $P^{b_0}\asymp_K N^{A_0 b_0}$ and $A_0 b_0>10$.
For $Q=\1_{[E-\ee^{-N^2},E+\ee^{-N^2}]}(H)$ the spectral theorem gives
\[
 \|w-Qw/\|Qw\|\|\le2\|(1-Q)w\|
 \le2\ee^{N^2}\|(H-E)w\|\le2\ee^{-N^3+N^2}.
\] Indeed $P\gg N$, and the norm of the unnormalized restriction is
between one and $\cst P^{\cst}\le N^{C}$ for some fixed $C$.
At $j=0,j_N$ we therefore have
\[
 \frac{|(Qw)(j)|}{\|Qw\|}
 \ge N^{-C}|u(j)|-2\ee^{-N^3+N^2}
 \ge\tfrac12 N^{-C}|u(j)| .
\]
This preserves the lower bounds in the corresponding version, with
$\delta_0$ decreased if needed. We use the actual two entries at this point, without transferring a scalar lower bound through the recurrence.

\section{Simultaneous continuation of the marked subspace}\label{sec:frames}

When the intervals around two centers meet, the gap between their marked levels may be too small to continue the levels separately. Instead we represent the full marked subspace by a frame. The restriction of that frame to the observation sites records the original spatial coordinates through the merger.

\paragraph{Scale hierarchy guide.}
Let $\ell\le K$ be the number of retained centers $c_a$. The scales satisfy
\[
 1\ll R_0\ll s=R_0^2\ll p_0\le p\le P\asymp_K M,
 \qquad p_0\ll\min_{a\ne b}|c_a-c_b|.
\]
The powers of $R_0$ here are $1,2,D$ with $D>2$ as in Section~\ref{sec:islands}. The running radius $p$ may equal either endpoint of its range.
An empty minimum is infinite. The cuts near each center are at distance
$O(R_0)$, the logarithmic depth $s$ isolates the marked spectrum at
$x$ and $p$ runs through successive doublings of the starting radius
$p_0$ up to $P$. We keep the same truncation $v^{[M]}$ throughout.
The centers lie in the middle half of the single terminal interval.
Neither the increment bound nor the cost of the continuation involves
the reciprocal of an internal spacing.

\subsection{Real data at the center of the scan}

We specify the inputs from the center selection. All radii $p_0,M$
are between fixed positive powers of $N$ and $s$ is at least a fixed
positive power of $N$. Decrease the discrepancy exponent $\xi\in(0,1)$
if needed for Lemma~\ref{lem:clip}. The starting radius is chosen so
that $s\le p_0^{\xi/4}$. We work at a spectral pair $(x,E)$ satisfying
the typical estimates above. In particular $L=L(E)>0$,
$\nu([E-h,E+h])=O_E(h)$ and the symmetric principal-value
truncations at $E$ are bounded.

Let $\Lambda_p=\bigcup_{a=1}^\ell[c_a-p,c_a+p]\cap\Z$, joining
overlapping or adjacent intervals. Write $H_p$ for the direct sum
on the components with real endpoint changes of absolute value
at most one. An end interval $T$ of length $\lfloor p/2\rfloor$ in
each component is called a tail. It inherits the outer endpoint
change and has a separate inner endpoint change. We use both tails
of each component. The real inputs are as follows.
\begin{enumerate}[\upshape (i)]
\item There are $\ell$ normalized trials, one strictly inside each
starting component away from the endpoints, with full residual
at $E$ at most $\ee^{-12s}$.
\item Every vector supported in $\Lambda_P$ outside the cores
$|j-c_a|\le R_0/2$ has full residual at $E$ at least
$\ee^{-u_*}$ times its norm. Here $u_*+\log M=o(R_0^{b_0})$ for
a fixed $0<b_0<1$.
\item On both sides of each core there is a cut bond between
distances $R_0$ and $2R_0$ from $c_a$ where \eqref{eq:is-cut}
holds on the corresponding strip for every vector, with the local
inhomogeneous term included.
\end{enumerate}
Conditions \textup{(i)}--\textup{(iii)} may be imposed for the original potential. Its
truncation contributes $O(\ee^{-c_v M^2})$ to the residual of a
unit vector. For a normalized eigenvector of a truncated component
with eigenvalue within $2\ee^{-s}$ of $E$, neither strip meets a
component endpoint. On each cut bond the sum of the two absolute
entries is therefore at most
\[
 \ee^{-cR_0^{b_0}}+
 \ee^{\cst R_0^{b_0}}\big(2\ee^{-s}+\cst\ee^{-c_vM^2}\big)
 \le \ee^{-c'R_0^{b_0}}.
\]
Here $s=R_0^2$ and $b_0<1$. The cut estimate holds even if the
unperturbed energy is absent from the component spectrum.

\begin{lemma}\label{lem:frame-real}
The endpoint changes can be fixed so that at $x$ each $H_p$ has
exactly $\ell$ levels, counted with multiplicity, in
$[E-2\ee^{-s},E+2\ee^{-s}]$. All are within $\ee^{-11s}$ of $E$.
Each tail has empty spectrum in the larger window. Every unit vector
in the indicated subspace of $H_p$ has mass $1-o(1)$ between the
pairs of cuts, summed over the centers. The choices may simultaneously
satisfy the phase comparisons for polynomial lists of profiles and
the uniform starting estimates.
\end{lemma}

\begin{proof}
Draw each pair of endpoint changes with independent uniform entries
in $[-1,1]$, allowing reuse across placements of the same starting
profile. At a tail draw the inner change independently of the inherited
outer change. For a fixed component or tail, condition on the opposite
endpoint. By the Hellmann--Feynman formula the derivative of an ordered
level in the remaining change is the squared modulus of the normalized
endpoint entry. Rank-one interlacing gives disjoint interiors for the
intervals swept out by different levels. For $W=[E-2\ee^{-s},E+2\ee^{-s}]$
and the varied site $j$, the conditional mean is
\[
 \frac12\sum_i\int_{-1}^1\1_W(\lambda_i(t))|v_i(t;j)|^2\dd t
 =\frac12\sum_i|W\cap[\lambda_i(-1),\lambda_i(1)]|
 \le |W|/2=2\ee^{-s}.
\]
An entry larger than $\ee^{-s/4}$ contributes more than $\ee^{-s/2}$.
Thus Markov's inequality and a union bound give failure probability
$\le\cst M^{\cst_K}\ee^{-s/2}$ for all geometric choices.
A tail eigenvector $v_0$ in $W$, extended by zero, would violate (ii), since
the lost bonds and the end shifts give
\[
 \|(H_x-E)v_0\|\le 2\ee^{-s}
 +\Big(2\sum_{j\in\partial T}|v_0(j)|^2\Big)^{1/2}
 +\cst\ee^{-c_vM^2}
 \le 2\ee^{-s}+2\ee^{-s/4}+\cst\ee^{-c_vM^2}=o(\ee^{-u_*}).
\]

Choose a real orthonormal basis of eigenvectors supported on individual
components in the larger window. For one such vector $v$, extended
by zero, let $\chi$ indicate the exterior of the intervals between
the cuts. The commutator $[H_x,\chi]v$ has at most two entries per
cut bond, each bounded by (iii). Thus by (ii)
\begin{align*}
 \ee^{-u_*}\|\chi v\|&\le\|(H_x-E)\chi v\|
 \le\|\chi(H_x-E)v\|+\|[H_x,\chi]v\|\\
 &\le\cst_K\big(\ee^{-s/4}+\ee^{-c_v M^2}+\ee^{-cR_0^{b_0}}\big)
 =o(\ee^{-u_*}) .
\end{align*}

Suppose there are $\ell+1$ such orthonormal eigenvectors. On any
one interval between the cuts, all two-row minors of any two columns
are bounded by $\cst\ee^{-s+\cst R_0}$. Indeed two vectors on different
components give zero. For two vectors $f,g$ on the same component
of eigenvalues $\lambda,\mu$, put $W_i=f(i)g(i+1)-g(i)f(i+1)$.
The common left condition gives zero initial Wronskian and
\[
 W_i-W_{i-1}=(\mu-\lambda)f(i)g(i),\qquad
 |W_i|\le4\ee^{-s}\|f\|\|g\|.
\]
For $h(i)=f(j)g(i)-g(j)f(i)$ one has $h(j)=0$, $h(j+1)=W_j$
and $(H_p-\mu)h=(\mu-\lambda)g(j)f$. With transfer norms per step
bounded by $C>1$, propagation in either direction for $k=O(R_0)$
steps costs at most $4\ee^{-s}\sum_{a=0}^{k+1} C^a\le\cst\ee^{-s+\cst R_0}$.
For the restricted matrix $V$ with singular values in decreasing order,
\[
 \sigma_2^2\le\sigma_1\sigma_2=\|\wedge^2 V\|
 \le \|\wedge^2 V\|_{\rm HS}
 \le\sqrt{\binom{4R_0+2}{2}\binom{\ell+1}2}\,\cst\ee^{-s+\cst R_0}=o(1).
\]
A unit coefficient vector orthogonal to a leading
right singular vector for each of the $\ell$ restrictions yields a
linear combination of norm $o(1)$ on each interval and on the
exterior, contradicting orthonormality.

Conversely, for the orthonormal trials $v_a$ in (i), write
$f=\sum_a t_a v_a$. At every enlargement,
\[
 \|(H_p(x)-E)f\|\le\sum_a|t_a|(\ee^{-12s}+\cst\ee^{-c_vM^2})
 \le 2\sqrt K\ee^{-12s}\|f\|<\ee^{-11s}\|f\|
\]
for $f\ne0$. The $\ell$th smallest eigenvalue of $(H_p(x)-E)^2$
is therefore below $\ee^{-22s}$ by min--max. On the marked subspace
the exterior norm for a unit vector is at most $\sqrt\ell$ times
the largest exterior norm of a basis vector.

For the simultaneous choices, prescribe all integer placements,
lengths and component lists before using $(x,E)$. For fixed endpoint
data the relative estimates and the uniform starting estimates hold
eventually on a conull set. Fubini's theorem applies to the sequence
of endpoint data. The endpoint failure probabilities just obtained
are summable for every fixed spectral pair. A union bound over a predetermined polynomial list of windows at each size preserves summability.
Borel--Cantelli and Fubini give a joint conull set. Reusing the
starting pair for a given length requires only the marginal estimates
at the different placements. All subsequent continuations use the
same endpoint data on every parameter line.
\end{proof}

\paragraph{One choice before selecting centers.}
For clarity, the preceding construction can be implemented on one
countable product space independent of $(x,E)$. Assign one independent
pair of uniform changes to each integer length and reuse it at all
placements of that length, including components used to restart
a continuation. Index any further component pairs by the
integer geometry and the scale and give each artificial inner tail
end its own independent change. The other tail end is inherited.
List all admissible integer configurations up to each fixed bound
on the number of components and on the powers of the sizes. Include
all possible placements, lengths, cut sites and observation sites
within the prescribed component-count and size-power bounds. The starting estimate uses one profile per
length, irrespective of the placement.

For each prescribed schedule with large integer parameter $R$,
$M\le R^C$ and $s\ge cR^\theta$ for some $C,c,\theta>0$,
the sum of the endpoint failure bounds for a fixed pair is at most
\[
 \sum_{R\ {\rm large}} C'R^{C'}\exp(-cR^\theta/2)<\infty .
\]
Here $C'$ includes the polynomial cost of listing configurations.
For fixed end data use the predetermined profile estimates in the
other order of integration. Intersect the resulting joint full
measure sets over integer bounds and rational power schedules and
fix a realization with a conull section in the spectral pairs.
One can then choose centers and lengths from these lists using the
pair. This procedure never conditions an endpoint distribution on
the success of an earlier test. The analytic comparisons with these
data hold on their stated domains, so subsequent choices of real
directions need no further intersection of phase sets.

At $p_0$ each component has one marked level, by (i) and
Lemma~\ref{lem:frame-real}. Choose an observation site $y_a$ between
the cuts of that component where the corresponding normalized vector
attains its maximum modulus on this cut interval, hence at least
$((1-o(1))/(2p_0+1))^{1/2}\ge 1/(3\sqrt{p_0})$ by the mass estimate. Let $R$ denote restriction to
these sites, in order. In the geometry under consideration the sites
are in the middle half of $\Lambda_P$.

\subsection{The determinant bounds at one enlargement}

Use a local complex lift $y$ of the phase. For a component or subinterval
$I$, write $D_I(y,w)=\det(w-H_I(y))$ with the specified endpoint changes.
Let $r$ be an inverse power of $N$ and let $a_r=\cst_0 r$ for a fixed
large $\cst_0$. We take $\cst_0$ large compared with the uniform
bound on the phase derivatives of the initial levels. Define
\[
 \mathcal E_p(r)=p r+(1+s)p^{1-\xi}+\log N .
\]
The constants in the following estimates may depend on the fixed
spectral pair, $K$, the polynomial size bounds and $\cst_0$. They
are independent of the endpoint choices, the enlargement step and
the deletion thresholds. For $|y-x|\le4r$, $|w-E|\le a_r$ and
every $I$ of length at most $\cst_K p$, Lemma~\ref{lem:clip} yields
\begin{equation}\label{eq:frame-upper}
 \log |D_I(y,w)|\le |I|L+\cst\mathcal E_p(r).
\end{equation}
The term $p r$ in \eqref{eq:frame-upper} has no logarithmic factor.
For shorter intervals we used $|I|^{1-\xi}\le\cst_K p^{1-\xi}$.

Given a transpose-orthonormal frame $B$ for the old marked subspace,
extended by zero to the next spatial union, let
\[
 H=H_{2p}(y),\qquad m=|\Lambda_{2p}|,\qquad
 \Pi=BB^t,\qquad H_\perp=(1-\Pi)H\big|_{\ker B^t}.
\]
Throughout the complex continuation the superscript $t$ means ordinary
transpose and all norms are Euclidean operator norms. Define
\begin{equation}\label{eq:frame-border}
 \mathcal G(w)=\begin{pmatrix}w-H&B\\B^t&0\end{pmatrix},
 \qquad Q(w)=(-1)^\ell\det\mathcal G(w)
             =[t^\ell]\det(w-H+t\Pi).
\end{equation}
Both expressions for $Q$ equal $\det(w-H_\perp)$. Indeed the
symmetric bilinear form is nondegenerate on $\ker B^t$, so $B$
can be completed pointwise to a transpose-orthonormal basis. In these
coordinates write $w-H=\left(\begin{smallmatrix}D&V^t\\ V&W\end{smallmatrix}\right)$,
with $W=w-H_\perp$. Then
\[
 \det\begin{pmatrix}D&V^t&1\\V&W&0\\1&0&0\end{pmatrix}
 =(-1)^\ell\det W,\qquad
 [t^\ell]\det\begin{pmatrix}D+t1&V^t\\V&W\end{pmatrix}=\det W.
\]
For $\mathcal G(w)\binom f g=\binom h0$ in the original coordinates,
$B^tf=0$ and $(w-H_\perp)f=(1-\Pi)h$. Thus for $Q(w)\ne0$
the leading inverse block is $(w-H_\perp)^{-1}(1-\Pi)$.

\begin{lemma}\label{lem:frame-tests}
The list of polynomials $F$ at the step $p\to2p$ consists of $Q$
and all $D_T$ for old tails. Denote by $j_F$ the number $m$ for $Q$
or $|T|$ for $D_T$. At the real center, with $B$ any real
orthonormal frame of the old marked space, every old marked level
$\lambda$ satisfies
\[
 \log |F(\lambda)|\ge j_F L-\cst\mathcal E_p(r).
\]
For complex parameters in \eqref{eq:frame-upper}, whenever
$\|B\|\le 2$, one has
\[
 |F(w)|\le \exp(j_F L+\cst\mathcal E_p(r)),\qquad
 \|\operatorname{adj}\mathcal G(w)\|\le\exp(mL+\cst\mathcal E_p(r)).
\]
The same upper bounds hold for first $w$-derivatives on
$|w-E|\le3a_r/4$ after an increase of the constant.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:frame-real} the tail spectrum avoids $\lambda$
by at least $\ee^{-s}$. The clipped logarithm lower estimate yields
the tail assertion, since $|\lambda-E|\le\ee^{-11s}$ and
$|T|\ee^{-s}=o(1)$. For an old normalized eigenvector $v$, let
$i,o$ be the inner and outer endpoints of $T$, let $i'$ be the
neighbor outside $T$ on the inner side and $\delta_i$ the added
diagonal there. The inherited shift cancels in the restriction. Hence
\[
 (\lambda-H_T)v|_T=(v(i')-\delta_i v(i))e_i,\qquad
 |v(o)|=\frac{|v(i')-\delta_i v(i)|}{|D_T(x,\lambda)|}
 \le2\ee^{-|T|L+\cst\mathcal E_p(r)}
\]
by the unit endpoint cofactor.
Write $b_{\rm fr}=L/3$, so $|T|L\ge b_{\rm fr}p$ for large $p$.
The old eigenvector extended by zero has residual in $H$ at
$\lambda$ bounded by $\epsilon_p=\cst_K
\exp(-b_{\rm fr}p+\cst\mathcal E_p(r))$.

Let $\Pi_*$ be the marked orthogonal projection of the new real
matrix. For an old normalized eigenvector $v$ the exterior gap gives
$\ee^{-2s}\|(1-\Pi_*)v\|^2\le\|(H-\lambda)v\|^2\le\epsilon_p^2$.
Writing $B_*$ for a real orthonormal basis of the new space, we have
\[
 \|\Pi_*(1-\Pi)\|^2=1-\sigma_{\min}(B^tB_*)^2
 =\|(1-\Pi_*)\Pi\|^2\le\ell\,\epsilon_p^2\ee^{2s}.
\]
Here $\mathcal E_p(r)/p\le r+2p^{-3\xi/4}+p^{-1}\log N=o(1)$
and $s=o(p)$, so $\epsilon_p\ee^s=o(1)$. For a unit vector
$f\perp\operatorname{ran}B$, the exterior gap of $H$ implies
$\|(\lambda-H)f\|\ge\ee^{-s}\|(1-\Pi_*)f\|$. Moreover
$\|\Pi H f\|\le\sqrt K\,\epsilon_p$ by transposing the old residual
equations. Thus
\[
 \|(\lambda-H_\perp)f\|\ge
 \ee^{-s}(1-K\epsilon_p^2\ee^{2s})^{1/2}-\sqrt K\,\epsilon_p
 \ge\ee^{-s}/2.
\]
The clipped logarithm estimate at depth $2s$ applies to this
real compression since $|\lambda-E|\le\ee^{-11s}$.
For component sizes $m_i$ summing to $m$, compression of
codimension $\ell$ changes the unnormalized count by at most $\ell$,
so the discrepancy relative to $(m-\ell)N_\nu$ is bounded by
\[
 2\ell+\cst\sum_i m_i^{1-\xi}\le2K+\cst K^\xi m^{1-\xi}.
\]
Clipping is inactive since $\ee^{-s}/2>\ee^{-2s}$. The omitted
$\ell L$ and $m\ee^{-2s}$ are absorbed by $\mathcal E_p(r)$.

For the complex upper bounds, expansion along the last rows and
columns of \eqref{eq:frame-border} reduces the determinants and
cofactors to polynomially many minors of $w-H$ with at most
$K+1$ deleted rows and as many deleted columns. All coefficients
are polynomially bounded since $\|B\|\le2$. Each nonzero minor
factors up to sign into unit off-diagonal entries and $O_K(1)$
principal interval determinants. To see the factorization, order
sites from left to right and count retained rows minus retained
columns in each prefix. Across a bond a count of one forces the
last row to use the next column. A count of minus one forces the
reverse crossing. A larger absolute count, or a nonzero count across
a missing bond, makes a matching impossible. With count zero the
only possible crossing is a transposition. After removal of the
forced entries the remaining rows and columns therefore coincide.
Their intervals are split only at deleted sites, nonzero prefix
runs or component boundaries. The number of such runs is $O_K(1)$
since the count changes only at deleted indices. Applying
\eqref{eq:frame-upper} on the remaining intervals $I_j$, we obtain
\[
 \|\operatorname{adj}\mathcal G\|
 \le(m+\ell)\max_{i,j}|(\operatorname{adj}\mathcal G)_{ij}|
 \le (m+\ell)^{\cst_K}\exp\big(mL+\cst_K\mathcal E_p(r)\big)
\]
since $\sum_j |I_j|\le m$ and $L>0$. The same expansion applies
to $Q$. Cauchy's estimate for each function on circles of radius
$a_r/4$ costs $4/a_r$ on $|w-E|\le3a_r/4$. Both losses are
absorbed since $\log(m+\ell)+\log(1/r)=O(\log N)$.
\end{proof}

\subsection{Continuation through all components}

Let $d\in\R^{\mathfrak d}$ be a unit vector and consider
\[
 y=x+zd+u,\qquad z\in D_r=\{z\in\C:|z|<r\}.
\]
The translations $u\in\R^{\mathfrak d}$ may be chosen from any finite list of
superpolynomially small vectors, meaning $\max |u|=O_A(N^{-A})$
for every fixed $A$. Proposition~\ref{prop:match-start} with
$m=p_0$ applies to our single starting profile of length $2p_0+1$
and all its placements. It yields the starting estimate on a complex
phase ball of radius $p_0^{-\cst_{\rm st}}$, where we fix
$\cst_{\rm st}>\cst_{\rm ini}+3$ independently of the height of the placements.
Take $4r\le p_0^{-\cst_{\rm st}-2}$.
All phase bounds below are on a fixed lift.

Fix positive numbers
\[
 b_{\rm fr}=L/3,\qquad \eta_{\rm fr}=b_{\rm fr}/30,\qquad
 \kappa_{\rm fr}<\min\{\eta_{\rm fr}/10,b_{\rm fr}/(200(K+1))\}.
\]
For a step $p\to2p$ use depth $d_p=\kappa_p p$ with
$0<\kappa_p\le\kappa_{\rm fr}$. The hypothesis on the depths is
\begin{equation}\label{eq:frame-cost}
 \sum_{p_0\le p<P}\frac{\mathcal E_p(r)}{d_p}=o(1)
 \qquad\text{over dyadic }p .
\end{equation}
The coefficient $\kappa_p$ can change at a prescribed scale.
Inequality \eqref{eq:frame-cost} implies uniformly
$\log N=o(d_p)$ and $\mathcal E_p(r)=o(d_p)$.

\begin{prop}\label{prop:frames}
For each line there are nested open sets
$D_r=\Omega_{p_0}\supset\cdots\supset\Omega_P$
with holomorphic matrices $B_p(z,u)$, $A_p(z,u)$ and
$\Pi_p(z,u)=B_p B_p^t$ on $\Omega_p$. All are real at real
arguments. The following conclusions hold.
\begin{enumerate}[\upshape (i)]
\item $B_p^tB_p=1$, $\|B_p\|\le2$, $H_p B_p=B_p A_p$ and
$A_p=B_p^t H_p B_p$ is symmetric with spectrum in
$|w-E|\le a_r/2$. At $(z,u)=(0,0)$ the range is the marked
subspace. Each column is supported on the component containing
its original center. In particular $A_p$ is diagonal as long as
the components are disjoint with one center each. At $2p$ the
projection is a Riesz projection of rank $\ell$ with distance
at least $\ee^{-6d_p}$ between the selected and complementary
spectra. The same estimates apply if one stops at any intermediate
radius.
\item With old spatial objects extended by zero, on $\Omega_{2p}$
one has
\begin{equation}\label{eq:frame-step}
 \|B_{2p}-B_p\|+\|\Pi_{2p}-\Pi_p\|+\|A_{2p}-A_p\|
 \le \ee^{-b_{\rm fr}p/3}.
\end{equation}
The same estimate up to fixed constants holds for the differences
of traces of fixed powers of $A_p$ and the coefficients of
$\det(w-A_p)$. For $Y_p=RB_p$,
\[
 Y_p=Y_{p_0}+O(\ee^{-c_{\rm fr}p_0}),\qquad
 Y_{p_0}\text{ diagonal},\qquad
 \|Y_p^{-1}\|\le \cst\sqrt{p_0},
\]
where $c_{\rm fr}=b_{\rm fr}/5$.
\item At each step there are at most $2K+1$ holomorphic tests
$f_{p,F}$ of modulus at most one on $\Omega_p$ with
$-\log |f_{p,F}(0)|\le\cst\mathcal E_p(r)$. Keep \emph{all}
components on which every test has modulus $>\ee^{-d_p}$.
There is a continuous nonnegative superharmonic barrier $U$ on
$D_r$, equal to one outside $\Omega_P$, bounded above by one
and satisfying
\[
 U(0)\le\cst\sum_{p_0\le p<P}\mathcal E_p(r)/d_p .
\]
On $\Omega_P$ the barrier is the sum of all
$-\log |f_{p,F}|/d_p$ capped at one. All tests pass on a common
disc $|z|\le N^{-\cst_{\rm sm}}$, where at each step the marked
space is the continuation of the sum of the selected ordered
component projections at $x$.
\item On $|z|\le r/2$ with the line barrier $U(z)\le1/2$, each
increment $X_p$ in (ii) extends to the ambient phase ball of
radius $r\ee^{-\eta_{\rm fr}p}$ about $y$, with the same supremum
bound as in (ii). The extensions are consistent on overlaps.
At any two such base points $y,y'$ on any of the lines, with
$h=y'-y$, one has
\begin{align*}
 \|X_p(y)\|+\|D X_p(y)\|+\|D^2 X_p(y)\|&\le H_p^{\rm err},\\
 \|X_p(y')-X_p(y)\|+\|D X_p(y')-D X_p(y)\|&\le H_p^{\rm err}|h|,\\
 \|X_p(y')-X_p(y)-D X_p(y)h\|&\le H_p^{\rm err}|h|^2,
 \qquad H_p^{\rm err}=\cst r^{-2}\ee^{-c_{\rm fr}p}.
\end{align*}
Here $D$ denotes differentiation in the physical phase. The
constants in (i)--(iv) are independent of the $\kappa_p$.
\end{enumerate}
\end{prop}

\begin{proof}
\emph{Initialization.}
Let $B_*$ consist of the normalized real marked vectors at the
starting scale in component order. Let $\Pi_0(y)$ be the sum of
the corresponding continued simple component projections. The
uniform starting estimates apply because the levels are within
$\ee^{-11s}$ of $E$, with $s$ a fixed positive power of $p_0$
up to bounded factors. On $|y-x|\le4r$ use
\[
 B_{p_0}(y)=\Pi_0(y)B_*
          \big(B_*^t\Pi_0(y)B_*\big)^{-1/2}.
\]
Indeed the starting projection differs from its value at $x$ by
$O_K(p_0^{\cst_{\rm st}}r)$ by Cauchy's estimate on half the
starting ball. For $G=\Pi_0(y)B_*$, symmetry and idempotence give
\[
 G^tG=B_*^t\Pi_0(y)B_*,\qquad
 \|(G^tG)^{-1/2}-1\|\le\sum_{j\ge1}\|G^tG-1\|^j=O_K(p_0^{-2}).
\]
The normalizing factor is symmetric and commutes with $G^tG$.
Thus the frame is transpose-orthonormal, of norm at most $3/2$
and within $O_K(p_0^{-2})$ of $B_*$. The observation diagonal has moduli
at least $1/(4\sqrt{p_0})$. The bounded first derivatives of the
starting levels give their inclusion in $|w-E|\le a_r/4$ by the
choice of $\cst_0$. The starting norm and separation bounds hold on a full ambient ball and
the same starting formula is used on all lines.

\smallskip
\noindent\emph{Holomorphic tests.}
First work on the ambient ball and perform the construction
pointwise wherever the preceding tests pass. Use the notation
of \eqref{eq:frame-border} with $B=B_p$, $A=A_p$. Assuming the
norm and energy bounds of (i), for each polynomial of
Lemma~\ref{lem:frame-tests} use
\begin{equation}\label{eq:frame-test}
 f_{p,F}(y)=
 \exp\big(-\ell j_F L-\cst_1\mathcal E_p(r)\big)
                  \det F(y,A).
\end{equation}
Polynomial substitution is in the energy variable. Triangularizing
$A$ pointwise identifies the last determinant with
$\prod_{\lambda\in\spec A}F(y,\lambda)$, counted with algebraic
multiplicities even at defective matrices. Thus the test is
holomorphic without any ordering of the roots. The upper estimates
give $|f_{p,F}|\le1$ with fixed $\cst_1$ and the center estimates
give $-\log |f_{p,F}(x)|\le\cst\mathcal E_p(r)$ whenever the old
marked subspace has been identified at $x$.

Where the tests pass, for each root $\lambda$ of $A$ remove one
factor from the product to get
\[
 \log|F(y,\lambda)|\ge \ell j_F L+\cst_1\mathcal E_p(r)-d_p
  -(\ell-1)(j_F L+\cst\mathcal E_p(r))\ge j_F L-2d_p .
\]
Let $\varrho_p=\ee^{-5d_p}$. By
Lemma~\ref{lem:frame-tests} and \eqref{eq:frame-cost} the
$2\varrho_p$-neighborhood of $\spec A$ is in $|w-E|<3a_r/4$ and
throughout that neighborhood
\begin{equation}\label{eq:frame-near}
 |F(y,w)|\ge\ee^{j_F L-3d_p},\qquad
 \|(w-H_\perp)^{-1}(1-\Pi)\|\le\ee^{4d_p}.
\end{equation}
Indeed $2\varrho_p/a_r=o(1)$, and for $|w-\lambda|\le2\varrho_p$
\[
 \frac{|F(y,w)-F(y,\lambda)|}{|F(y,\lambda)|}
 \le 2\ee^{-5d_p+2d_p+\cst\mathcal E_p(r)}=o(1).
\]
For the inverse block in \eqref{eq:frame-border} use $\|\operatorname{adj}\mathcal G\|/|Q|
\le\exp(3d_p+\cst\mathcal E_p(r))$.

Take $\Gamma$ to be the oriented boundary of the union of discs
about the distinct points of $\spec A$ of a common radius between
$\varrho_p$ and $2\varrho_p$. Avoid the finitely many tangencies
and triple intersections. Inner boundary components have negative
orientation. The length is at most $4\pi K\varrho_p$. Every $w\in\Gamma$ stays at distance at least $\varrho_p$ from every eigenvalue of the $K\times K$ matrix $A$, so $|\det(w-A)|\ge\varrho_p^K$; since $\|A\|\le4\|H_p\|$ and $|w|\le\cst$, the entries of $\operatorname{adj}(w-A)$ are bounded by $\cst_K$, giving
\[
 \|(w-A)^{-1}\|
 =\frac{\|\operatorname{adj}(w-A)\|}{|\det(w-A)|}
 \le\cst_K\varrho_p^{-K}.
\]
Overlapping discs cause no loss in this bound.

\smallskip
\noindent\emph{Small endpoint entries and a graph equation.}
On each old tail, with $\delta_{\rm in}$ its inner endpoint vector,
\[
 H_T B|_T-(B|_T)A=\delta_{\rm in} c_T,\qquad
 \|c_T\|\le2\|B\|.
\]
The forcing row accounts for the adjacent site and the inner
endpoint change. The Sylvester equation yields
\[
 B|_T=-\frac1{2\pi\ci}\int_\Gamma
      (w-H_T)^{-1}\delta_{\rm in}c_T(w-A)^{-1}\dd w .
\]
Indeed the first resolvent has no poles inside by
\eqref{eq:frame-near}. Write $R_T=(w-H_T)^{-1}$, $R_A=(w-A)^{-1}$
and $Z=\delta_{\rm in}c_T$. Then
\[
 H_T R_T ZR_A-R_T ZR_A A=R_T Z-ZR_A.
\]
Integration with the indicated minus sign yields $Z$, since
$\int_\Gamma R_T\dd w=0$ and $\int_\Gamma R_A\dd w=2\pi\ci I$.
Disjoint spectra give uniqueness. The outer component of
$(w-H_T)^{-1}\delta_{\rm in}$ has modulus $1/|D_T(y,w)|$.
Consequently every outer row of $B$ has norm at most
$\cst_K\varrho_p^{1-K}\exp(-|T|L+3d_p)$. Restoring the bonds and
removing the old shifts uses at most $2K$ such rows. Since
\[
 \log\big(\varrho_p^{1-K}\ee^{-|T|L+3d_p}\big)
 \le-b_{\rm fr}p+(5K-2)d_p\le-(39/40)b_{\rm fr}p,
\]
we obtain
\begin{equation}\label{eq:frame-residual}
 T_0=HB-BA,\qquad \|T_0\|\le\ee^{-3b_{\rm fr}p/4},
\end{equation}
by the choice of $\kappa_{\rm fr}$.

On matrices with $B^t X=0$ the Sylvester map
$\mathcal L X=H_\perp X-XA$ has inverse
\[
 \mathcal L^{-1} Z=-\frac1{2\pi\ci}\int_\Gamma
 (w-H_\perp)^{-1}(1-\Pi)Z(w-A)^{-1}\dd w,
 \qquad \|\mathcal L^{-1}\|\le\ee^{(5K+5)d_p}.
\]
In fact \eqref{eq:frame-near} gives
\[
 \|\mathcal L^{-1}\|\le\frac{|\Gamma|}{2\pi}\ee^{4d_p}
      \cst_K\varrho_p^{-K}
 \le\cst'_K\ee^{(5K-1)d_p}.
\]
The contour can be held fixed
locally. Uniqueness gives agreement on overlaps, including on a
multiply connected parameter set.

Define $D_0=B^t H B$ and $C_1=(1-\Pi)T_0$. Invariance of the
graph $B+X$ with $B^tX=0$ is equivalent to
\begin{equation}\label{eq:frame-graph}
 X=\mathcal L^{-1}\big(-C_1+X(D_0-A)+XC_1^tX\big).
\end{equation}
Indeed $B^tH(B+X)=D_0+C_1^tX$ by transpose symmetry, while
$(1-\Pi)H(B+X)=C_1+H_\perp X=X(D_0+C_1^tX)$ by invariance of the
graph. Rearrangement gives \eqref{eq:frame-graph}. Since $D_0-A=B^tT_0$, both $\|C_1\|$ and $\|D_0-A\|$
are at most $5\ee^{-3b_{\rm fr}p/4}$ by \eqref{eq:frame-residual}.
On the closed ball $\|X\|\le\ee^{-b_{\rm fr}p/2}$ the right hand
side has norm at most $15\ee^{(5K+5)d_p-3b_{\rm fr}p/4}$
and Lipschitz constant at most the same bound, using
$\|XC_1^tX-YC_1^tY\|\le(\|X\|+\|Y\|)\|C_1\|\|X-Y\|$.
This bound divided by the ball radius is at most
$15\exp((1/40-1/4)b_{\rm fr}p)=o(1)$. Iteration from zero yields a
unique holomorphic small solution, real on real data. With
$S=(1+X^t X)^{1/2}$ defined by the power series at the identity,
let
\[
 B_{2p}=(B+X)S^{-1},\qquad
 A_{2p}=S(D_0+C_1^t X)S^{-1}=B_{2p}^t H B_{2p}.
\]
The first formula gives transpose orthonormality and the second
uses invariance. Since $\|S^{\pm1}-1\|\le\cst\|X\|^2$,
the three differences in \eqref{eq:frame-step} have respective bounds
\[
 O(\|X\|),\qquad O(\|X\|),\qquad
 O\big(\|X\|^2+\|D_0-A\|+\|C_1\|\|X\|\big).
\]
This proves \eqref{eq:frame-step}. Summing the increments costs at most
$\ee^{-b_{\rm fr}p_0/3}/(1-\ee^{-b_{\rm fr}p_0/3})$, keeping frame
norms below two. In particular
$\sigma_{\min}(Y_p)\ge(4\sqrt{p_0})^{-1}-O(\ee^{-b_{\rm fr}p_0/3})$.
For bounded matrices $V,W$ of this size use
$\|V^k-W^k\|\le k\max(\|V\|,\|W\|)^{k-1}\|V-W\|$
and $|\tr(V^k-W^k)|\le\ell\|V^k-W^k\|$. For
$C=\max(1,\|V\|,\|W\|)$ let $a_j(V)$ be the coefficient of
$w^{\ell-j}$ in $\det(wI-V)$. Expanding in principal minors
and replacing their columns one at a time gives, for $1\le j\le\ell$,
\[
 |a_j(V)|\le\binom\ell j C^j,\qquad
 |a_j(V)-a_j(W)|\le\binom\ell j jC^{j-1}\|V-W\|,
\]
since each changed column has norm at most $\|V-W\|$ and
Hadamard's inequality bounds each mixed determinant.
Grouping old columns by their new connected components makes
all equations block diagonal in that grouping. The iterates
starting from zero and the normalization preserve the grouping.
In particular coincident levels on different components present
no ambiguity.

\smallskip
\noindent\emph{Identification of the range.}
Consider $H^{(0)}=BAB^t+(1-\Pi)H(1-\Pi)$. Using
$H\Pi=BAB^t+T_0B^t$ and symmetry we obtain
\[
 H-H^{(0)}=T_0B^t+BT_0^t-B(B^tT_0)B^t,
 \qquad\|H-H^{(0)}\|\le\cst\ee^{-3b_{\rm fr}p/4}
\]
by \eqref{eq:frame-residual}.
On $\Gamma$ the resolvent of $H^{(0)}$ is
\[
 B(w-A)^{-1}B^t+(w-H_\perp)^{-1}(1-\Pi)
\]
of norm at most $\ee^{(5K+5)d_p}$. For $0\le t\le1$,
\[
 \|t(H-H^{(0)})(w-H^{(0)})^{-1}\|
 \le\cst\exp((-3/4+1/40)b_{\rm fr}p)<1.
\]
Thus the contour stays in the resolvent set throughout the linear
homotopy by the Neumann series. The Riesz rank remains $\ell$.
Every level $\lambda'$ of $A_{2p}$ obeys
\[
 \dist(\lambda',\spec A)^\ell\le |\det(\lambda'-A)|
 \le \cst_K\ee^{-b_{\rm fr}p/3}<(\varrho_p/4)^\ell .
\]
We subtracted $\det(\lambda'-A_{2p})=0$ and used
\eqref{eq:frame-step}. The invariant graph supplies the entire
Riesz space and its transpose-orthogonal complement is invariant
by symmetry. Thus $B_{2p}B_{2p}^t$ is the Riesz projection. The
exterior spectral distance is at least $\varrho_p/2\ge\ee^{-6d_p}$.
The total root displacement is bounded by
\[
 \cst_K\sum_{j\ge0}\ee^{-b_{\rm fr}2^jp_0/(3K)}
 \le 2\cst_K\ee^{-b_{\rm fr}p_0/(3K)}=o(\min(r,\ee^{-s})),
\]
since $s+\log N=o(p_0)$. Thus the spectrum stays in
$|w-E|\le a_r/2$. At $x$ these root displacements are also
$o(\ee^{-s})$. Lemma~\ref{lem:frame-real} identifies exactly the
new marked levels, which closes the induction from $p_0$.

\smallskip
\noindent\emph{The common small disc.}
At $x$ include in Lemma~\ref{jet:relative} every ordered
connected-interval level and projection, all differences between
ordered levels of any two profiles and the quantities
\[
 D_T(y,\lambda_i(y)),\qquad
 [t^\ell]\det\big(\lambda_i(y)-H_{2p}(y)+t\Pi_p^{\rm ord}(y)\big).
\]
Here $\Pi_p^{\rm ord}$ is a sum of $\ell$ selected ordered
component projections extended by zero. Include every possible
choice of $\ell$ indices and of the old index $i$ among them.
The lists are polynomial in $M$ since $K$ is fixed. The expressions
are rational in the circle variables and a bounded number of levels,
of polynomial degree by the adjugate formula for each simple
projection and determinant expansion after clearing denominators.
The endpoint choices satisfy these comparisons by the simultaneous
selection in Lemma~\ref{lem:frame-real}.

On a common ambient ball of radius $2N^{-\cst_{\rm sm}}$ every
nonzero scalar just listed stays within one tenth of its center
value in relative error. Increasing $\cst_{\rm sm}$ puts this ball
inside the starting ball. At $p_0$ the constructed projection is
the ordered sum. Given that identity at $p$, the ordered levels
are precisely the roots of the effective matrix on the ball.
The product in \eqref{eq:frame-test} has logarithmic deficit
$\le \cst\mathcal E_p(r)+O_K(1)$ there by the ordered comparisons.
Every test passes. At $2p$ the constructed projection equals the
new ordered sum near $x$ by real spectral separation at $x$ and
the Riesz formula, hence on the whole ball by holomorphic
uniqueness. Induction proves the assertion. This argument permits
all the stated translations because their centers are in this
ball. It requires no new real gap at the unchanged energy $E$
after translation and no exceptional-set estimate at a phase
selected from the data.

\smallskip
\noindent\emph{Barriers and ambient estimates.}
On each line start with $U_{p_0}=0$. On $\Omega_p$ let
\[
 U_{2p}=\min\left(1,\ U_p+
              \sum_F\frac{-\log |f_{p,F}|}{d_p}\right)
\]
and assign one outside $\Omega_p$. At a test zero the value
is one. On an old interior boundary $U_p$ tends to one.
The minimum rule for superharmonic functions and the super-mean
inequality at points of value one prove inductively that each
$U_{2p}$ is continuous and superharmonic on $D_r$. Outside
$\Omega_{2p}$ the value is one. Taking $U=U_P$ gives (iii) by
the preceding common-ball estimates.

At a base point in (iv) all tests have modulus at least
$\ee^{-d_p/2}$. Suppose the old frame is defined on the ambient
ball of radius $r\ee^{-\eta_{\rm fr}p/2}$ with the asserted bounds.
For the first step this follows from initialization. Each normalized
test is bounded by one on this larger ball. Let
$R=r\ee^{-\eta_{\rm fr}p/2}$ and $a=r\ee^{-\eta_{\rm fr}p}$.
For $|v|\le a<R/2$ Cauchy's estimate on the complex line gives
\[
 |f_{p,F}(y+v)-f_{p,F}(y)|\le a/(R-a)
 \le 2\ee^{-\eta_{\rm fr}p/2}<\ee^{-d_p/2}(1-\ee^{-d_p/2}),
\]
since $d_p\le\eta_{\rm fr}p/10$ and $d_p\to\infty$ uniformly.
Thus the entire smaller
ball passes all tests and the graph construction yields the same
bounds throughout it. The radius just obtained equals $r\ee^{-\eta_{\rm fr}(2p)/2}$, exactly the radius needed as input at the next doubling. This proves the induction. On intersections
the frames agree pointwise since the starting frame, the unique
small solution of \eqref{eq:frame-graph} and the normalizing series
are pointwise prescriptions.

Set $a=r\ee^{-\eta_{\rm fr}p}$ and $M_p=\ee^{-b_{\rm fr}p/3}$.
Cauchy's estimate in the half-ball gives
$\|D^jX_p\|\le\cst_j M_pa^{-j}$ for $j\le2$. For $|h|\le a/2$
integrate along the segment, using in particular
\[
 X_p(y')-X_p(y)-DX_p(y)h
 =\int_0^1(1-t)D^2X_p(y+th)[h,h]\dd t .
\]
For $|h|>a/2$ the same remainder is bounded by
$2M_p+\cst M_p|h|/a\le\cst' M_p|h|^2/a^2$.
The endpoint bounds similarly give
$\|D^jX_p(y')-D^jX_p(y)\|\le\cst M_p|h|/a^{j+1}$ for $j=0,1$.
In both cases $b_{\rm fr}/3-2\eta_{\rm fr}=4b_{\rm fr}/15>c_{\rm fr}$.
\end{proof}

On the retained real set of Proposition~\ref{prop:frames}(iv),
$A_p$ has Lipschitz constant $O(1)$ in the physical phase, uniformly
in $p$. Indeed the initial diagonal has this bound by
Hellmann--Feynman and the corrections have total Lipschitz constant
$O(r^{-2}\ee^{-c_{\rm fr}p_0})$. Weyl's inequality yields the same
bound for the ordered roots on this set. Their Lipschitz constant
in the coordinate $t=z/r$ for a fixed line is $O(r)$. In addition
every marked root on the unshifted real line satisfies
\[
 \lambda(z)=E+(g\cdot d)z+o(1)|z|
      +O(\ee^{-10s}+\ee^{-c_{\rm fr}p_0}),\qquad |z|\le r/2 ,
\]
where the estimate is on the retained points. In fact the initial
derivatives at $x$ converge to $g$ by Proposition~\ref{prop:match-start}.
The bounded holomorphic first derivatives and Cauchy's inequality
give variation $O(p_0^{\cst_{\rm st}}r)$, and
$s^2p_0^{\cst_{\rm st}}r\le p_0^{\xi/2-2}/4=o(1)$.
At the center a unit vector $B_P c$ in the terminal space satisfies
\[
 \sum_{a=1}^\ell |(B_P c)(y_a)|^2=\|Y_P c\|^2
 \ge\|c\|^2/\|Y_P^{-1}\|^2\ge1/(\cst^2p_0).
\]
In particular
the middle-weight requirement of Proposition~\ref{prop:match-coherent}
holds for every marked terminal eigenvector. The energy requirement
holds for some fixed positive exponent by Lemma~\ref{lem:frame-real}.

\subsection{Determinants between adjacent observation sites}

\begin{lemma}\label{lem:frame-cancel}
Let $H$ be real symmetric and let the real orthonormal columns
of $B$ span an invariant subspace. Let $R$ be coordinate restriction
to as many sites as columns and suppose $Y=RB$ invertible. For real
$w$, assume the complementary spectrum is at distance at least
$\delta>0$ from $w$ and
\[
 \|B^t H B-w\|\,\|Y^{-1}\|^2\le \delta/2.
\]
Then the compression of $H-w$ to $\ker R$ has inverse norm at
most $2(1+\|Y^{-1}\|)^2/\delta$.
\end{lemma}

\begin{proof}
The map $J=(1-BY^{-1}R)|_{\ker B^t}$ takes $\ker B^t$ bijectively
onto $\ker R$, with inverse the restriction of $1-BB^t$. Indeed
$RJ=0$ and subtracting $BY^{-1}R$ removes precisely the component
needed to impose $R f=0$. With $Z=Y^{-1}R|_{\ker B^t}$ the two
invariant summands give
\[
 J^t(H-w)J=(H-w)|_{\ker B^t}+Z^t(B^t H B-w)Z .
\]
Writing $D,V$ for the two terms, the complementary gap gives
$\|D^{-1}\|\le1/\delta$. Thus
\[
 \|D^{-1}V\|\le\delta^{-1}\|Y^{-1}\|^2\|B^tHB-w\|\le\tfrac12,\qquad
 \|(D+V)^{-1}\|\le\frac{\|D^{-1}\|}{1-\|D^{-1}V\|}\le\frac2\delta .
\]
The inverse of the compression on $\ker R$ equals $J(D+V)^{-1}J^t$,
of norm at most $2(1+\|Y^{-1}\|)^2/\delta$.
\end{proof}

\begin{cor}\label{cor:frame-bridge}
At $x$ the compression of $H_p$ to the complement of all
observation sites has spectral distance at least
$\ee^{-21s/20}$ from $E$ and from every marked level.
Let $I=(y_a,y_{a+1})\cap\Z$ lie between consecutive observation
sites in the same component of $\Lambda_p$. Use Dirichlet ends
on $I$. For each marked level $\lambda$ of $H_p(x)$,
\[
 \big|\log|D_I(x,\lambda)|-|I|L\big|
       \le \cst(1+s)|I|^{1-\xi}.
\]
For $p_0\le m'\le P$ with $|I|\le\cst_K m'$ one may append the
test
\[
 f_I(y)=
 \exp(-\ell |I|L-\cst_1\mathcal E_{m'}(r))
                 \det D_I(y,A_p(y)).
\]
It has modulus at most one and central logarithmic deficit
$\le\cst\mathcal E_{m'}(r)$ on every translated line. At depth
$d'$ with $\mathcal E_{m'}(r)=o(d')$, passing the test implies
$\log|D_I(y,\lambda)|\ge |I|L-2d'$ for every root $\lambda$
of $A_p(y)$.
\end{cor}
\begin{proof}
Apply Lemma~\ref{lem:frame-cancel} at $x$ with $w=E$ or
$w=\lambda$ and $\delta=\ee^{-s}$. The marked energies are
within $2\ee^{-11s}$ of $w$, so the smallness and inverse
bounds follow from
\[
 2\ee^{-11s}\|Y_p^{-1}\|^2\le\cst p_0\ee^{-11s}<\ee^{-s}/2,\qquad
 2(1+\|Y_p^{-1}\|)^2\ee^s\le\cst p_0\ee^s\le\ee^{21s/20},
\]
using $\log p_0=o(s)$.
The open interval $I$ is a summand of the compression.
Lemma~\ref{lem:clip} at depth $2s$ proves the
first estimate, since $|I|\ee^{-2s}\le 1$.
For the shifted centers include $D_I(y,\lambda_i(y))$ for all
ordered component labels and all such integer intervals in
Lemma~\ref{jet:relative}. This is a polynomial list, even including
all possible choices of observation sites. On the common small
disc the lower bound persists up to an additive constant. The
upper bound follows from Lemma~\ref{lem:clip} for
$|\lambda-E|\le a_r/2$. The product and the bound on its other
factors now give the conclusion as in \eqref{eq:frame-test}.
\end{proof}

\subsection{Splitting the costs and varying the aperture}

The construction permits stopping at any dyadic $p'\le P$.
For dyadic $q_1\le p<p'\le q_2$ the two useful sums are
\begin{align*}
 \sum_{q_1\le p<p'}\mathcal E_p(r)
 &\le\cst\big(q_2 r+(1+s)q_2^{1-\xi}+(\log N)^2\big),\\
 \sum_{q_1\le p<p'}\frac{\mathcal E_p(r)}p
 &\le\cst\big(r\log(2q_2/q_1)+(1+s)q_1^{-\xi}
                   +q_1^{-1}\log N\big).
\end{align*}
Indeed for $\alpha>0$ the sums of $p^\alpha,p^{-\alpha}$ are bounded by
$q_2^\alpha/(1-2^{-\alpha}),q_1^{-\alpha}/(1-2^{-\alpha})$,
respectively, and there are at most $1+\log_2(q_2/q_1)$ terms.
In particular $(1+s)p_0^{-\xi}\le2p_0^{-3\xi/4}$, so the second
sum divided by a fixed positive lower bound on $\kappa_p$
is polynomially small from $q_1=p_0$. For $q_1=p_*$ with
$(1+s)p_*^{-\xi}=O(r)$, the cost of every step from $p_*$ on
is $O(r/\kappa_p)$ since $p_*^{-1}\log N=o(p_*^{-\xi})$.
For example $\kappa_p=N^{-5\delta}$ there gives total cost
$O(rN^{5\delta}\log N)$ per line whenever $5\delta$ is smaller
than the aperture exponent. For a fixed $\kappa_p=\kappa>0$ on
an interval of radii $[\eta n,\cst_* n]$ with fixed
$\eta,\cst_*>0$, the total is $O_{\eta,\kappa,\cst_*}(r)$
if $(1+s)n^{-\xi}=O(r)$. The first sum up to $\eta n$ is
$O(\eta n r)+o(nr)$ if $(1+s)n^{-\xi}=o(r)$ with a power
saving and $nr$ grows as a positive power of $N$. The constant
on $\eta n r$ is independent of $\eta$.

Here are the rules for combining barriers. For a finite collection
of lines take the sum capped at one. The central upper bounds
add. If the tests are partitioned into an initial list and a
subsequent list, construct the initial barrier $U_0$ on the
disc and a separate barrier $W$ starting at zero on
$\Omega_0=\{U_0<1\}$. Add the subsequent tests there by the
same capping rule. The total barrier on the original disc is
\[
 \min(1,U_0+W)\quad\text{on }\Omega_0,\qquad
 1\quad\text{elsewhere}.
\]
It is continuous and superharmonic by the boundary argument in
Proposition~\ref{prop:frames}. The upper bound on $W(0)$ uses
only the subsequent tests. To impose a smaller fixed threshold
on the total barrier it suffices to require both parts below
half that threshold. More precisely, at threshold $a\in(0,1)$
replace $U_0$ by $\min(1,2U_0/a)$, restrict $W$ to the smaller
initial open set and replace it there by $\min(1,2W/a)$. On the
new retained set both requirements hold. Further tests are pasted
inside the smaller initial open set. Iterating a bounded number of
such operations costs at most the product of the rescaling factors
on each part separately. All these operations retain every component
satisfying the pointwise inequalities.

For two polynomial apertures $r\le r'$ use common depths, end data
and starting frames. Normalize \eqref{eq:frame-test} with the same
constant $\cst_1$ on both discs. On their common prior domain the
logarithmic costs at a point differ by exactly
$\cst_1 p(r'-r)/d_p$ because the unnormalized functions agree
pointwise. For Corollary~\ref{cor:frame-bridge} the corresponding
difference is $\cst_1 m'(r'-r)/d'$. Thus if the sum of these
differences, including the lines and any rescalings, is $o(1)$,
a point with accumulated smaller-disc cost bounded away from one
passes all corresponding larger-disc tests for sufficiently large
$N$. The assertion follows inductively, first comparing the common
starting formula and then using uniqueness in
\eqref{eq:frame-graph} at every retained point. One can impose
fixed extra margins by decreasing the smaller-disc threshold.
No continuation through an excluded part of a line is required.

\subsection{Harmonic comparison on the retained set}

We record a comparison in which a change of aperture affects
the exponent of analytic propagation through a ratio of logarithms.
The required barrier threshold is absolute.

\begin{lemma}\label{lem:frame-green}
Let $U$ be continuous, nonnegative and superharmonic on $D_r$,
with $U(0)\le1/10$. Let $\Omega\subset D_r$ be open, possibly
disconnected, with $U\ge1$ on $D_r\setminus\Omega$.
Write $g_r(z)=\log(r/|z|)$ and let $G_\Omega(0,z)$ be the
Green function on the component of zero, normalized with logarithmic
pole and extended by zero on the other components.
\begin{enumerate}[\upshape (i)]
\item On any segment or disc $J\subset\{|z|\le3r/4\}$ of diameter
$h>0$, the normalized length or area mean of $U$ is bounded by
$\cst(1+\log(2r/h))U(0)$.
\item If $0<|z|\le r/2$ and $U(0),U(z)\le1/200$ then
$G_\Omega(0,z)\ge g_r(z)/2$. If a holomorphic function $F$ on
$\Omega$ satisfies $|F|\le1$ and $|F|\le\ee^{-D}$ on
$\Omega\cap\{|z|\le r_*\}$ for $0<r_*<r/4$ and $D>0$, then at
the same points
\[
 -\log|F(z)|\ge \frac D2\min\left(1,
                 \frac{g_r(z)}{\log(r/r_*)}\right).
\]
Both comparisons also hold for $0<|z|\le3r/4$ with threshold
$1/400$. In particular if $U(0)\le1/400$ and $F(0)\ne0$, the
zeros of a holomorphic $F$ bounded by one on $\Omega$ with
$|z|\le 3r/4$ and $U(z)\le1/400$ number at most
$\cst(-\log|F(0)|)$, with multiplicity.
\end{enumerate}
\end{lemma}
\begin{proof}
Rescale to $r=1$ and abbreviate $g_1$ to $g$. Use the Riesz
decomposition $U=h_0+\int G(\,\cdot\,,t)\dd\mu(t)$ with
$h_0\ge0$ harmonic, $\mu\ge0$ and
\[
 G(z,t)=\log\left|\frac{1-\overline t z}{z-t}\right|.
\]
The measure has no atom at zero. Harnack's inequality bounds
$h_0$ on $|z|\le3/4$ by a constant times $h_0(0)$ and yields
the same estimate for $G(\,\cdot\,,t)$ when $|t|>7/8$.
For the remaining $t$ we have $g(t)\ge\log(8/7)$ and the mean
of $\log(2/|z-t|)$ over $J$ is at most
$\cst+\log(2/h)$. Indeed for normalized length or area $\sigma_J$
and $a>0$ the fraction $\sigma_J(B(t,h\ee^{-a}))$ is bounded by
$2\ee^{-a}$ or $4\ee^{-2a}$, respectively. Thus
\[
 \int_J G(z,t)\dd\sigma_J(z)
 \le\log(2/h)+\int_0^\infty\sigma_J(B(t,h\ee^{-a}))\dd a
 \le\log(2/h)+2 .
\]
Integrate in $t$ by Tonelli, using $\int g(t)\dd\mu(t)\le U(0)$,
to obtain (i).

To weight the holes near zero define the superharmonic function
\[
 W(z)=8\left(U(z)+\int G(z,t)g(t)\dd\mu(t)\right).
\]
It can take the value $+\infty$ at zero. At every point $\zeta$
with $U(\zeta)\ge1$ one has $W(\zeta)\ge g(\zeta)$. Indeed for
$|\zeta|\ge1/16$ use $g(\zeta)\le\log 16$. For smaller $|\zeta|$,
Harnack's inequality gives $h_0(\zeta)\le2h_0(0)$ and
$G(\zeta,t)\le2g(t)$ for $|t|\ge\sqrt{|\zeta|}$ by applying it
in the disc of radius $|t|$. Their total contribution to $U(\zeta)$
is at most $2U(0)$. The remaining part has $g(t)\ge g(\zeta)/2$,
so $W(\zeta)\ge4g(\zeta)(1-2U(0))\ge g(\zeta)$.

For $0<|z|\le1/2$ one has
$\min(G(z,t),g(t))\le3g(z)$. If $|t|\ge |z|/2$ use
$g(t)\le\log(2/|z|)$, otherwise use
$G(z,t)\le\log(4/|z|)$. Consequently
\[
 W(z)\le40g(z)(U(z)+U(0)),
\]
since the product of the kernels is at most $3g(z)$ times
their sum. For $0<|z|\le3/4$ replace the constants $3,40$ by
$6,80$ respectively. The argument on any smaller compact subdisc
with constants depending on its radius also gives finiteness of
$W$ off zero.
At the respective thresholds we have $W(z)/g(z)\le
40\cdot 2/200=80\cdot 2/400<1/2$.

On $\Omega$ the minimum principle yields
$G_\Omega(0,z)\ge g(z)-W(z)$. In the component of zero the
difference $G_\Omega(0,z)-g(z)$ has a removable singularity.
At every interior boundary point use $W\ge g$ and lower
semicontinuity of $W$. At the outer circle use $g\to0$.
The same boundary comparison on other components yields
$0\ge g-W$ there. Applying the minimum principle on
$\Omega\cap\{|z|>r_*\}$ to
\[
 -\log |F(z)|+\frac D{\log(1/r_*)}(W(z)-g(z))
\]
uses the smallness assumption on the inner circle and the same
boundary inequalities elsewhere. The displayed function is
superharmonic, with nonnegative lower boundary limits. This proves
the propagation bound by the pointwise estimates on $W$ and the
original inner bound. Finally the Green--Jensen inequality applied
to $-\log|F|$ yields the sum of $G_\Omega(0,z)$ over zeros in
the central component bounded by $-\log|F(0)|$, by exhaustion
if needed. Each counted zero lies there by the comparison and
contributes at least $\log(4/3)/2$.
\end{proof}

\subsection{The two ends of the construction}

\begin{cor}\label{cor:match-terminal}
On the terminal interval, let $\lambda_i(y)$, $1\le i\le\ell$, be the ordered branches of the marked levels at the actual phase $x$. There are real displacements $v_i$ of size smaller than every inverse power of $N$ and a single bounded holomorphic function $f_*$ on a polydisc of inverse polynomial radius about $x$ such that on a smaller such polydisc
\[
 |\lambda_i(y)-f_*(y-v_i)|\le\ee^{-N^3},\qquad
 |v_i-v_j|\le N^{\cst}|\lambda_i(x)-\lambda_j(x)|.
\]
On the starting intervals let $f_a$ be the marked ordered levels. On the phase ball of radius $p_0^{-\cst_{\rm st}}$ they and their first derivatives are uniformly bounded. Every fixed derivative at $x$ differs from the corresponding $F_\alpha(x,E)$ by at most $\ee^{-p_0^{c}}$ for some $c>0$. The constant $\cst_{\rm st}$ can be chosen independently of $B/D$.
\end{cor}
\begin{proof}
At each starting length use a single pair of end changes shared by all placements. Lemma~\ref{lem:frame-real} and Proposition~\ref{prop:match-start} apply since $s$ is a fixed power of $p_0$ up to constants. Take $\cst_{\rm st}>\cst_{\rm ini}+3$ to absorb the conversion from length to radius. Indeed $(2p_0+1)^{\cst_{\rm ini}}p_0^{-\cst_{\rm st}}=O(p_0^{-3})$.
Cauchy's estimate for the bounded first derivatives on the half-ball
therefore gives second derivatives $O(p_0^{\cst_{\rm st}})$.

The terminal length $m$ satisfies $c_K M\le m\le M$. At fixed $m$ all eligible lengths $M$, starting locations and endpoint data used here form a predetermined polynomial list, by the choice of common profiles and the simultaneous construction in Lemma~\ref{lem:frame-real}. Every marked vector has at least half its squared norm in the middle half by that lemma. Each level is within $\ee^{-11s}$ of $E$, which is less than $\ee^{-m^a}$ for some fixed $a>0$. The common cutoff has degree $M^2\ge m^2$. Apply \eqref{eq:match-shift} and \eqref{eq:match-germ}, using $A_0\sigma/200>4$. This proves both assertions.
\end{proof}

\section{Recovering groups of levels from their translated traces}\label{sec:cmp}

The trace on the marked subspace remains accessible even where individual eigenvalues cannot be followed. At the starting phase we know more, since Proposition~\ref{prop:match-coherent} identifies the individual levels with translates of a single germ to high accuracy. We use translated traces to retain that information when a group splits.

\paragraph{Scale hierarchy guide.}
The spatial sizes in this section satisfy
\[
  1\ll p_0\ll p_*\ll m_1\ll\cdots\ll m_J\ll M,\qquad
  P_j\asymp m_j .
\]
The initial intervals of radius $p_0$ are still disjoint at $p_*$.
The sizes $m_j$ compare spatial distances with negative logarithms of
level spacings. We use the frame at radius $P_j$ for the comparison
at $m_j$. The large box of size comparable with $M$ supplies the
initial translated germs on a very small phase ball.
Successive ratios $m_j/m_{j+1}$ tend to zero, possibly without a
power rate. The largest comparison size is comparable with $N$ in
one construction and lies in $[N,N^{1+\delta}]$ in the other.

\subsection{Lists of scales}

Let $y_1<\cdots<y_\ell$ be the observation sites, $\ell\le K$,
separated by at least $N^\beta$ for a fixed $\beta>0$.
In this section $\beta$ denotes the separation exponent.
Write $L=L(E)>0$. Index the terminal marked levels by $i=1,\ldots,\ell$
and denote their values at the center by $\lambda_i$. Let
\[
 S_{il}=-\log|\lambda_i-\lambda_l|\qquad(i\ne l).
\]
The width bound in Lemma~\ref{lem:frame-real} yields
$S_{il}\ge N^a$ for some fixed $a>0$. Choose a dyadic
$p_*\asymp N^\theta$ between $p_0\asymp N^{a_0}$ and the smallest
spatial separation, with $a_0<\theta-\zeta<\theta+\zeta<\beta<1$. Here $\zeta>0$ is fixed.
We may require each $S_{il}$ be either at most $N^{\theta-\zeta}$ or at least
$N^{\theta+\zeta}$. Indeed in any prescribed open interval of admissible
exponents one can test $K^2+1$ disjoint closed subintervals
$[\theta-\zeta,\theta+\zeta]$. Call the first set of logarithms early.
Pairs in the second set are in the same initial group, by the triangle
inequality. Singletons are always allowed.

Use the sizes $N$, $L(y_b-y_a)$ for $a<b$ and the non-early $S_{il}$.
Only sizes through the class of $N$ will be processed. Logarithms larger
than $N^2$ may be treated as an unresolved tail. We use two versions of
the following elementary selection. In either version a class has
comparison size $m$, lower scale $h$ and error scale $e$.
Within a class, a round means separating all the pairs whose logarithms
are within the indicated error of a common representative $b$.

\begin{lemma}\label{lem:cmp-scales}
The list can be put in increasing classes $m_1,\ldots,m_J$ with
$J\le 2K^2+1$. In each class the following properties hold.
\begin{enumerate}[\upshape (i)]
\item Members lie between $h$ and $\cst m$. Earlier sizes are $O(e)$.
For each later size its ratio to $m$ tends to infinity.
We have $\log N=o(e)$ and $e=o(h)$.
\item The round representatives $b$ are at least $h$, separated by at
least $h$ and processed in increasing order. Each logarithm in a round
equals $b+O(e)$. After every round the remaining ties form equivalence
classes, using the diagonal and the pairs with larger logarithms.
\item For any sum of at most $K$ scaled distances $L(y_l-y_i)$ in
the class minus at most $K$ of its round representatives, repetitions
allowed, the absolute value is either $O_K(e)$ or at least $h$.
\end{enumerate}
In the \emph{power version} fix $D_0=10^4(K+2)^4$, a constant
$D_1>100D_0$ and an arbitrarily small $\gamma_0>0$. One can take
\[
   h=mN^{-\delta},\qquad e=mN^{-\Delta},\qquad
   \Delta=D_1\delta<\gamma_0,
\]
where $\delta$ belongs to a fixed finite set of positive exponents.
In the \emph{fixed-ratio version}, after passing to a subsequence,
$h=c_*m$ with a fixed $c_*>0$ and $e=o(m)$. The latter error can
be enlarged to dominate any prescribed finite list of $o(m)$ errors.
\end{lemma}

\begin{proof}
In the power version form the absolute values of all nonzero integer
linear combinations of the list with coefficients bounded by
$10(K+2)^3$. Write $J_0$ for an upper bound on the number of ordered
ratios between the resulting positive quantities. For
$\delta_j=\gamma_0(2D_1)^{-j-1}$, $0\le j\le J_0$, one of the
disjoint closed bands
$[N^{-D_1\delta_j},N^{-\delta_j}]$ contains no ratio.
Use the corresponding $\delta=\delta_j$.
Indeed for $R$ the ratio of the smaller to the larger of two sizes,
two successive comparisons within $N^\delta$ give
$R\ge N^{-2\delta}>N^{-\Delta}$, hence $R>N^{-\delta}$ by
exclusion. Take the largest member of a class as $m$.
Every smaller class has sizes at most $e$.
Within the class join logarithms differing by at most $e$.
Two such steps give a difference at most $2e<h$, hence at most $e$
by exclusion for the difference divided by $m$. Choose one logarithm per round as
representative. The exclusion applied to the sums in (iii) proves
the last property. The early logarithms are $O(e)$ on taking
$\gamma_0<\zeta$.

For the fixed-ratio version take limits in $[0,\infty]$ of every
pairwise ratio, grouping quantities with positive finite ratio.
Choose one member as $m$, taking $N$ in its class. Use as representatives
the distinct positive limiting ratios of the logarithms to $m$,
multiplied by $m$. The finite nonzero limiting ratios, their positive
differences and all nonzero limiting absolute values in (iii) after
division by $m$ have a common positive lower bound.
Take $c_*$ smaller than one tenth of that bound and smaller than $1/10$. Include all errors of these
limits multiplied by $m$, all preceding sizes, $p_*$ and $\sqrt m$ in $e$.
In particular $p_*=o(m)$ and the logarithms from early pairs are
$O(e)$ already at entry to the first class.
In either version the triangle inequality gives
$S_{il}\ge\min(S_{ij},S_{jl})-\log 2$ for distinct indices.
The minimum log gap of the unprocessed rounds exceeds the largest
processed log gap by at least $h-O_K(e)>\log 2$ within a class,
and the separation across classes also tends to infinity. Thus two
remaining ties force a third.
\end{proof}

\subsection{Translation data and contours}

Use a real direction $d$ with $1/2\le |d|\le2$ and write the phase as $x+zd+u$,
where $z$ is complex and $u$ a small shift in $\R^{\mathfrak d}$.
All matrices on translated lines use the same intervals, endpoint data,
frame conventions and Fourier truncation. By
Corollary~\ref{cor:match-terminal}, on a polydisc of inverse polynomial
radius the terminal roots have the representation
\begin{equation}\label{eq:cmp-seed}
 \lambda_{i,u}(z)=f_*(x+zd+u-v_i)+O(\ee^{-N^2}),\qquad
 |v_i-v_l|\le N^{\cst}\ee^{-\min(S_{il},N^2)} .
\end{equation}
Here $f_*$ is a bounded holomorphic eigenvalue germ. All $v_i$ are smaller than any fixed inverse power of $N$, so
the shifted arguments lie well inside its domain after a fixed reduction
of the polydisc. We can use a higher power than $2$ in the accuracy by
increasing the outer size beforehand. We have capped the shift exponent
at $N^2$ because only earlier logarithms are resolved.
The tiny polydisc can also be chosen so that every terminal difference
preserves its size within a factor two and so that the frame construction
agrees there with the selected spectral subspaces through the terminal radius.
These comparisons are at the original center by
Lemma~\ref{jet:relative} and Proposition~\ref{prop:frames}.
Thus \eqref{eq:cmp-seed} can be used on prescribed lists of
superpolynomially small translates defined from the center data.

Write $A_P(z,u)$ for the effective matrix at a physical enlargement $P$,
$B_P(z,u)$ for the frame and $Y_P=RB_P$, with $R$ restriction to the $\ell$
observation sites. By Proposition~\ref{prop:frames}, $Y_P$ is within
$\ee^{-c p_0}$ of a diagonal matrix with polynomially bounded inverse,
on the retained complex domains, after reducing $c>0$. In particular
$Y_P^{-1}$ has polynomial norm. We use the following meaning of a
Whitney bound $B_{\rm W}$ on a finite list of translation arguments.
The values and their first derivatives in $u$ are bounded by $B_{\rm W}$,
the derivatives have Lipschitz constant $B_{\rm W}$ and
\[
 \|g(u')-g(u)-\partial_u g(u)(u'-u)\|\le B_{\rm W} |u'-u|^2 .
\]
The derivatives here come from the local ambient extensions.
For the frame increments starting at $P$ the sum of the derivative bounds is
$\le N^{\cst}\ee^{-cP}$, with $c$ independent of the sufficiently
small deletion coefficient. Here and below, when applying Proposition~\ref{prop:frames}(iv)
on a common working disc we first restrict to the concentric
half-disc and to points where the capped sum of the current line
barriers is less than $1/2$. Equivalently, we may start with twice
the working aperture and include a factor two in the fixed barrier
rescaling. Each individual line then satisfies the hypotheses of
that proposition, including at nonreal $z$. The same restriction
serves all frame increments available at that stage. More precisely,
a single factor two on the sum of the unscaled line costs suffices
throughout an enlargement sequence at a given aperture. It is not
iterated over the dyadic radii.

We record details of two contour estimates. A group is a fixed
subset of the roots specified by a holomorphic monic factor.
Suppose its distance to all other roots of the bounded matrix $A_P$
is at least $\ee^{-\cst_1m}$, for a fixed $\cst_1$.
Use the oriented boundary of a union of discs around its roots of
common radius between $\ee^{-\cst_1m}/5$ and $\ee^{-\cst_1m}/4$.
Avoid tangencies and multiple boundary intersections. With $q=\ee^{-\cst_1m}$
we have $|\det(w-A_P)|\ge(q/5)^\ell$ there, so the adjugate gives
$\|(w-A_P)^{-1}\|\le\cst_K(5/q)^\ell$.
For a group of size $k$ with monic coefficients $a_j$ in descending
order, Newton's identities give
\[
 s_i=\frac1{2\pi\ci}\int_\Gamma w^i\tr(w-A_P)^{-1}\dd w,\qquad
 ja_j=-\sum_{i=1}^j a_{j-i}s_i\quad(1\le j\le k),\qquad a_0=1 ,
\]
where $s_i$ are its power sums and $\Gamma$ is the contour above.
Integrating the resolvent itself gives the Riesz projection.
The contour works locally unchanged and yields the same functions
on overlaps because the specified root group is the same.
If a second matrix differs from the first by $\le\ee^{-\cst_2m}$
with $\cst_2$ sufficiently large in terms of $K,\cst_1$, its nearby
group is unambiguously defined by these contours. In fact the spectra
of the two matrices can be matched to accuracy
$O_K(\ee^{-\cst_2m/(2K)})$ because on the boundary of the union of discs of
this radius about the original roots the monic polynomial has modulus
at least $\ee^{-\cst_2m/2}$, whereas the polynomial difference is
$O_K(\ee^{-\cst_2m})$. Apply Rouch\'e's theorem on each component
and bound its diameter by $2K$ times the radius.
If the matrix difference has the same bound on its first derivatives,
the projection and coefficient differences have first-order bounds
$\ee^{-\cst_2m/2}$ after increasing $\cst_2$, provided the matrices themselves
have polynomial first-order bounds. Indeed for $A,\widetilde A$ with
resolvents $R,\widetilde R$, respectively,
\[
 R-\widetilde R=R(A-\widetilde A)\widetilde R,\qquad
 \partial_u R=R(\partial_u A)R .
\]
Differentiating the first product thus costs at most three resolvent
factors, giving an integrated error bounded by
$N^\cst\exp((3\cst_K(\cst_1+1)-\cst_2)m)$.
Here $\log N=o(m)$ and the fixed Newton recursions have bounded
coefficients since the roots are bounded.

For monic polynomials of bounded degree use the logarithmic derivative
instead of the resolvent. On a fixed common contour where both polynomials
have modulus at least $\ee^{-\cst_1m}$, the errors of the enclosed factors
and of their first derivatives are bounded by
\begin{equation}\label{eq:cmp-contour}
 \ee^{\cst_3m}\big(\|\mathcal R\|+\|\partial_u\mathcal R\|\big)
\end{equation}
if $\mathcal R$ is the coefficient difference and both first-order bounds are
$\ee^{o(m)}$. Here $\cst_3$ depends only on $K,\cst_1$ and a fixed root
bound. For instance, integrate $w^j \chi'(w)/\chi(w)$ for each polynomial
$\chi$ on the contour, with prime denoting energy differentiation.
For $\chi=\widetilde\chi+\mathcal R$, where the coefficient vector
also denotes its polynomial,
\[
 \frac{\chi'}{\chi}-\frac{\widetilde\chi'}{\widetilde\chi}
 =\frac{\mathcal R'}{\chi}
 -\frac{\widetilde\chi'\mathcal R}{\chi\widetilde\chi}.
\]
A first derivative in $u$ introduces at most one more inverse
factor. Integration and Newton's identities give the claimed bound.
The same operations preserve a Whitney bound
$\ee^{O_{K,\cst_1}(m)}$ if the original bound is $\ee^{o(m)}$.
Indeed, with $\Delta g=g(u')-g(u)$ and $v=u'-u$,
\[
 \frac1{g(u')}-\frac1{g(u)}+\frac{\partial_ug(u)v}{g(u)^2}
 =-\frac{\Delta g-\partial_ug(u)v}{g(u)^2}
 +\frac{(\Delta g)^2}{g(u)^2 g(u')}.
\]
This uses only values and jets at the two given arguments.
Whenever we use the Whitney estimate, the contours at the two
arguments enclose the same designated groups.

\subsection{Inverting the mean over translates}

For a group $D$ choose $i_0\in D$ and set
$w_i=v_{i_0}-v_i$. On the translation variable define
\[
  T g(u)=\frac1{|D|}\sum_{i\in D}g(u+w_i),\qquad
  \mathcal T_b=\sum_{j=0}^{b-1}(I-T^*T)^j T^* ,
\]
where $T^*$ uses the opposite shifts and $b$ in this display is a positive
integer. We use $b_{\rm inv}$ for this integer in applications.
Then $\mathcal T_b T=I-(I-T^*T)^b$ and the sum of absolute values of
the translation coefficients of $\mathcal T_b$ is at most
$b(2b+3)^{K/2}$. To see the latter bound, lift the shifts to the
free abelian group on their symbols. Each summand has Fourier multiplier
bounded by one in modulus. In fact, writing $\varphi$ for the average of the characters of the shifts, the multiplier of the $j$th summand is $(1-|\varphi|^2)^j\overline\varphi$ with $|\varphi|\le1$. Plancherel's identity bounds the
$\ell^2$ norm of its coefficients $c_{j,k}$ by one. The support in the free group lies in
$[-b-1,b+1]^K$ since a shift of $T^*T$ changes each integer coordinate
by at most one. Thus even after identifying coincident translates the resulting coefficients $[\mathcal T_b]_h$ satisfy
\[
 \sum_h|[\mathcal T_b]_h|\le\sum_{j<b}\sum_k|c_{j,k}|
 \le\sum_{j<b}(2b+3)^{K/2}
       \left(\sum_k|c_{j,k}|^2\right)^{1/2}\le b(2b+3)^{K/2}.
\]

Suppose all the logarithms in $D$ are $\ge h/2$.
Let $\chi_{D,u}$ be the group's monic polynomial and $\tau_D(u)$ the
arithmetic mean of its roots, suppressing $z$. Define
\begin{equation}\label{eq:cmp-inversion}
 \hhat\lambda_{i,u}=(\mathcal T_{b_{\rm inv}}\tau_D)(u+w_i),\qquad
 \mathcal R_u(w)=\chi_{D,u}(w)-\prod_{i\in D}(w-\hhat\lambda_{i,u}).
\end{equation}
If the roots on the tiny polydisc match \eqref{eq:cmp-seed}
with error $\ee^{-H}$ then there
\begin{equation}\label{eq:cmp-taylor}
 |\hhat\lambda_{i,u}-f_*(x+zd+u-v_i)|
 \le \ee^{-b_{\rm inv}h/3}+N^\cst\ee^{-H}
\end{equation}
for polynomial $b_{\rm inv}$ and large $N$. Indeed $\tau_D$ equals
$Tg$ up to the stated error for $g(u)=f_*(x+zd+u-v_{i_0})$.
The operator $I-T^*T$ lowers the degree of any polynomial by at least
one, since translation preserves the leading homogeneous part and the coefficients of $T^*T$ sum to one. Taylor expansion through degree $b_{\rm inv}-1$ cancels those
terms. Each displacement $v$ has size at most
$\cst b_{\rm inv} N^\cst\ee^{-h/2}$, less than half the available
radius $R\ge N^{-\cst}$ for large $N$. The sum of absolute
coefficients of $(I-T^*T)^{b_{\rm inv}}$ is at most $2^{b_{\rm inv}}$.
Cauchy's estimate along each displacement gives a total remainder at most
\[
 2^{b_{\rm inv}}\|g\|_\infty
 \max_v\frac{(|v|/R)^{b_{\rm inv}}}{1-|v|/R}
 \le 2^{b_{\rm inv}}(\cst b_{\rm inv}N^\cst\ee^{-h/2})^{b_{\rm inv}} .
\]
The logarithm of the remainder is at most $-b_{\rm inv}h/2+O(b_{\rm inv}\log N)$. Thus it is bounded in modulus by the first term of \eqref{eq:cmp-taylor} because
$h/\log N\to\infty$. The norm bound for $\mathcal T_b$ handles the error
in the mean.

\subsection{The complex comparison}

Take $D_0,D_1,\delta,\Delta$ as in Lemma~\ref{lem:cmp-scales} in the
power version. The following conventions specify the two choices of
aperture and the error precision. Use $p_0\asymp N^{a_0}$ and
$r=N^{-\rho_{\rm out}}$ with
\[
   0<a_0<\rho_{\rm in}<\rho_{\rm out}<\theta .
\]
Assume $4N^{-\rho_{\rm in}}=o(p_0^{-\cst_{\rm st}-2})$. For $1/2\le |d|\le2$ rescale $z$ by $|d|$ in the unit-direction statement of Proposition~\ref{prop:frames}. All aperture estimates permit this fixed factor. Require
$(1+s)p_0^{-\xi}\le N^{-c_0}$ with $0<c_0<a_0$ and
$(1+s)p_*^{-\xi}=o(r)$ with a fixed power saving.
Take $100\gamma_0<\min(a,\zeta,c_0,\rho_{\rm in},
\theta-\rho_{\rm out},\theta)$ in the power version, reducing it
further if needed. In either version use
$0<\alpha<1$ with $(\theta+\zeta)(1-\alpha)>\rho_{\rm out}$,
taking $\alpha\theta>2\gamma_0$ in the power version after reducing
$\gamma_0$. In the power version, $m\gtrsim N^{\theta+\zeta}$ and
$\alpha\theta>2\gamma_0>\Delta$, so
\[
 \frac{m^{1-\alpha}+\log N}{mN^{-\Delta}}
 \le\cst\big(N^{\Delta-\alpha(\theta+\zeta)}
       +N^{\Delta-\theta-\zeta}\log N\big)=o(1).
\]
In the fixed-ratio version enlarge $e$ to include
$m^{1-\alpha}$ and the logarithms of polynomial factors.
The notation $O_K$ for the comparison estimates also allows dependence
on the fixed limiting ratios in the fixed-ratio version.

\begin{prop}[Comparison of separated factors]\label{prop:cmp-packets}
Use the frame hypotheses, the terminal germ \eqref{eq:cmp-seed}
and the scale list above. For the frame tests take a sufficiently
small fixed depth coefficient $\kappa_P$ before $p_*$.
From $p_*$ onward use a sufficiently small fixed coefficient
in the fixed-ratio version and $N^{-5\delta}$ in the power version.
Prescribe a fixed number $B_*>0$,
larger than ten times the sum of the limiting length and gap ratios
in any fixed-ratio class, or larger than $100(K+1)$ in the power version.
There exist dyadic enlargements $P_j\asymp m_j$ such that the
following assertions hold on common perforated discs containing
the center.
\begin{enumerate}[\upshape (i)]
\item At $P_j$ the effective spectrum has holomorphic monic factors
for each of the successive groupings at this class. On the retained
complex domain, if two roots lie in different children of a common
parent at round $b$, their distance has logarithm $-b+O_K(e)$.
Before the round the parent diameter is at most
$\exp(-b+O_K(e))$. After all rounds the remaining group diameters
are $\le\ee^{-B_*m_j}$. The latter bound includes a class at which
no spectrum splits.
\item The associated Riesz projections have norms $\le\ee^{\cst_*m_j}$
for a fixed $\cst_*$. The final group projections at one class change by
$\le\ee^{-B_*m_j}$ upon lifting to the next truncation. On the tiny
disc the grouping is the one specified by the original labels.
For real parameters the projections are orthogonal and continuous
on the retained set. No choice of ordered ranks across gaps of that
set is required.
\item At the scan radius $r$, up to fixed reductions, the cost of
these comparisons consists of the frame tests, finitely many
additional normalized log tests of raw center deficit $O(\log N)$
and a bounded number of fixed rescalings of barriers.
In the fixed-ratio case the number of translated lines is bounded
independently of $N$. In the power case it is at most
$N^{10(K+2)^3\delta}$. The tests at $P_j$ use no frame larger
than $P_j$ on the scan disc. All computations up to that class
can be performed before any larger enlargement there.
\end{enumerate}
\end{prop}
\begin{proof}
We first fix the precision and the requested translation sets, then
construct the factors in increasing spatial order.

\emph{Apertures and precision.}
Reserve an increasing list of exponents from $\rho_{\rm in}$ to
$\rho_{\rm out}$ for one early and $J$ subsequent propagations,
leaving a final spare step. On a working disc of radius
$N^{-\rho_i}$ let the tiny-disc radius be $N^{-B}$, with $B$ fixed
large enough for all initial comparisons. The exponent $B$ may be
fixed before the truncation constants and the deletion thresholds.
Indeed all dyadic enlargements up to the terminal size are included
in the relative comparisons of Proposition~\ref{prop:frames}, which
apply on an ambient polydisc containing the entire translation list.
The normalized costs there are bounded by the center costs with an
additional $O(1)$ in each numerator by the same relative estimates.
In passing to
$N^{-\rho_{i+1}}$, Lemma~\ref{lem:frame-green} retains at least
the following fraction $c_{\rm pr}$ of an exponent of smallness, where
\[
  c_{\rm pr}=\tfrac14\min_i
       \frac{\rho_{i+1}-\rho_i}{B-\rho_i}>0 .
\]
Indeed the logarithmic ratio for $0<|z|\le N^{-\rho_{i+1}}$
is bounded below by
$((\rho_{i+1}-\rho_i)\log N+O(1))/((B-\rho_i)\log N+O(1))$,
and the lemma costs a factor two.
Fixed extra shrinkages of a disc are absorbed for large $N$.
The lemma needs only a fixed restriction on the barrier.
At each such restriction we keep all points below the threshold
and cap the rescaled barrier at one. All the formulas will be specified
on every component.

Choose $D_2>2B_*$ to use group contours at distances comparable with
$\ee^{-D_2m}$. The logarithmic derivatives on these contours require
denominators at least $\ee^{-2K D_2m}$.
Let $\cst_3$ be as in \eqref{eq:cmp-contour} for this bound and choose
\[
 D_3>10(\cst_3+D_2+1),\qquad
 H_*>10K(D_3+\cst_3+B_*).
\]
In a size class $m$ take $b_{\rm inv}=\lceil 100H_*m/(c_{\rm pr} h)\rceil$.
Choose $P_j$ in $[\cst_{{\rm tr},j}m_j,2\cst_{{\rm tr},j}m_j]$ with fixed $\cst_{{\rm tr},j}$ so large that
the frame tail $\le N^\cst\ee^{-cP_j}$ has
$cP_j/(3K)>100H_*m_j/c_{\rm pr}$. Increase $\cst_{{\rm tr},j}$ to absorb the
fixed constants in the contour estimates and to connect all sites
at distances of this class or shorter. Larger distance classes remain
disconnected as their ratios diverge. All these choices precede
the small constant in the frame deletion thresholds.
At the tiny disc the spectra at $P_j$ and at the terminal size match
within $\ee^{-cP_j/(3K)}$ by the frame tail and the polynomial argument
above. The same statement holds at $p_*$ with $P_j$ replaced by $p_*$.

\emph{Translation lists.}
A node is one entry parent processed through all rounds of a single size class. The inversion is performed once for that parent. Intermediate factors within the class are obtained by grouping the resulting roots. Start with the
request $u=0$ at the last class. For every requested output $u$ of a node
of size $m$ also evaluate \eqref{eq:cmp-inversion} at
\[
 u+\eta_{\rm probe} e_l,\qquad \eta_{\rm probe}=\ee^{-D_3m},\qquad 1\le l\le\mathfrak d,
\]
where $e_l$ is a phase coordinate vector. Supply the input mean for
all these evaluations by requesting the preceding node's factor
at the required arguments of the convolution. Include each $u$ and all $\mathfrak d$ arguments $u+\eta_{\rm probe}e_l$ themselves before combining coincident arguments, as required for the untranslated input mean. Include zero among
the outputs at every node. Work backward through this finite list
before forming the common domains. If no split is made at a node
we still perform the inversion to estimate its diameter. We omit the
operation for a singleton.

The output arguments $u$ at size $m$ consist only of displacements
arising at strictly larger comparison sizes.
Consequently, for every fixed $\cst>0$ and large $N$,
\begin{equation}\label{eq:cmp-translates}
   |u|\le\ee^{-\cst m}.
\end{equation}
Indeed the shift symbols at the next size have modulus
$\le N^\cst\exp(-h_{\rm next}/2)$ with $h_{\rm next}/m\to\infty$
and the coordinate probes at that size are even smaller than
$\ee^{-\cst m}$ for large $N$. Multiplication by polynomially many terms
does not affect the conclusion. The $\mathfrak d$ probes at the present node
are local evaluations. Only its original output requests
are passed on as outputs. A stencil at one node has at most
$(\mathfrak d+1)K(2b_{\rm inv}+5)^K$ arguments per output.
The depth is at most $2K^2+1$ and the branching into groups is bounded
in terms of $K$. Thus in the power version $b_{\rm inv}=O_K(N^\delta)$ gives
\[
 \#\{\text{lines}\}\le \cst_{K,\mathfrak d}N^{K(2K^2+1)\delta}
 \le N^{10(K+2)^3\delta}
\]
including the bounded early list. The fixed-ratio version uses bounded
$b_{\rm inv}$ and hence boundedly many lines.

\emph{The first grouping.}
Until $p_*$ the effective matrix is diagonal, since the component
intervals have disjoint supports and each contains a single marked
column. The pointwise frame construction preserves this decomposition.
Name the entries $a_i(z,u)$ by a matching to the terminal roots
at the center. On the tiny ambient ball their discrepancies with
the corresponding terminal branches are $\le\ee^{-c' p_*}$.
Indeed each difference at zero has that bound with a possibly
larger exponent constant by the frame comparison. Apply the relative
pair estimate of Lemma~\ref{jet:relative} to the two connected
intervals. An identically vanishing difference needs no estimate.

Use the extra lines $v_l-v_i$ up to $p_*$.
By \eqref{eq:cmp-seed} the differences
$a_i(z,0)-a_l(z,v_l-v_i)$ are $\le\ee^{-c' p_*}$ in modulus
on the tiny disc, after reducing $c'$.
Propagating to the next aperture and applying the ambient translation
estimate to $a_l$ yields
\[
 |a_i(z,0)-a_l(z,0)|
 \le \ee^{-c''p_*}+N^\cst\ee^{-\min(S_{il},N^2)} .
\]
For early pairs this is bounded by $N^{\cst_4}\ee^{-S_{il}}$ since
$S_{il}=o(p_*)$. Test their differences by adding the
nonnegative superharmonic functions
\begin{equation}\label{eq:cmp-first}
 \frac{\cst_4\log N-S_{il}-\log|a_i(z,0)-a_l(z,0)|}{\sqrt{S_{il}}}
\end{equation}
to the barrier, capping at one. The capped sum has value one
where the previous barrier was one. The superharmonic pasting
rule applies because the new numerator is nonnegative. The center numerator is
$O(\log N)$ since $\ee^{-c'p_*+S_{il}}=o(1)$ at the center.
On the surviving domain each added term is less than one, so
\[
 \log |a_i(z,0)-a_l(z,0)|
 \ge\cst_4\log N-S_{il}-\sqrt{S_{il}}\ge -2N^{\theta-\zeta}.
\]
For the remaining pairs $S_{il}\ge N^{\theta+\zeta}$ gives
diameter $\le\ee^{-c'''p_*}$.
The same estimates, with harmless constant factors, hold at all the
arguments required at $p_*$ by the next stencil, using the polynomial
translation bound and the power margin above $p_*$. In particular
the extra shifts used solely for \eqref{eq:cmp-first} are no longer
needed.

Lift these groups to the first comparison truncation by the resolvent
identity. The effective matrix differs from its diagonal predecessor
in Whitney bounds by $\le N^\cst\ee^{-c p_*}$.
The contours of relative size $\ee^{-3N^{\theta-\zeta}}$ about
the groups have inverse costs $\ee^{o(p_*)}$.
The grouped projections therefore differ from the fixed coordinate
projections by $\le\ee^{-c' p_*}$, also in Whitney bounds.
For the latter claim, write the difference of resolvents on the
same contour as a product with the small matrix difference, apply
the product and reciprocal difference rules and integrate.
Every term contains a matrix difference or one of its first jets or
quadratic remainders. All inverse costs are absorbed by the
exponentially small factor. The group coefficients have polynomial
Whitney bounds, by comparison with the diagonal coefficients.

\emph{A subsequent comparison.}
Use the actual parent factor at $P_j$. Inductively its assignment
on the tiny disc agrees as a multiset with the corresponding terminal
labels, up to the current truncation error. The coefficient values
are polynomially Lipschitz on the requested translation set and
their first derivatives have polynomial supremum norm in $N$.
We use only the inherited Whitney bound for the variation of
these derivatives. This bound is at most $\ee^{O_K(m_-)}$ where
$m_-$ is the preceding size or $p_*$.
Write $m=m_j$.
The smallest parent log gap is at least $h/2$ on the center list,
including for a group whose next split is beyond this class.

For $k=|D|$, if two lists bounded by $C$ match within $\epsilon$,
their $j$th monic coefficients differ by at most
$\binom{k}{j}jC^{j-1}\epsilon$, by telescoping each elementary product.
Here \eqref{eq:cmp-taylor} and the choices of $P_j,b_{\rm inv}$ give
\[
 \epsilon\le\ee^{-b_{\rm inv}h/3}
  +(1+N^\cst)(\ee^{-cP_j/(3K)}+\ee^{-N^2})
 \le \ee^{-20H_*m/c_{\rm pr}},
\]
since $m=o(N^2)$. Thus in \eqref{eq:cmp-inversion} we have $\|\mathcal R_u\|\le\exp(-10H_*m/c_{\rm pr})$
on the tiny disc. On the common working domain its coefficients
are polynomially bounded by the convolution norm.
Apply the propagation estimate once, at all requested arguments
including the probes. After normalization by polynomial factors
we obtain
\begin{equation}\label{eq:cmp-error}
                       \|\mathcal R_u\|\le\ee^{-H_*m}.
\end{equation}
The inherited polynomial Lipschitz estimate implies
\begin{align}
 |\hhat\lambda_{i,u}-\hhat\lambda_{l,u}|&\le N^{\cst_5}\ee^{-\min(S_{il},N^2)},
 & |\hhat\lambda_{i,u}-\hhat\lambda_{i,u'}|&\le N^{\cst_5}|u-u'| . \label{eq:cmp-upper}
\end{align}
In the first inequality the two quantities are translates of one
convolution and the paired arguments differ by $v_l-v_i$.
For the second, use the corresponding paired arguments at $u$ and
$u'$. Both include the probe evaluations.
For all pairs separating within this class add the tests
\begin{equation}\label{eq:cmp-late}
 \frac{\cst_5\log N-S_{il}-\log|\hhat\lambda_{i,0}-\hhat\lambda_{l,0}|}{m^{1-\alpha}} .
\end{equation}
Again these tests have nonnegative numerators and center cost
$O(\log N)$ before division, by the tiny-disc accuracy.
On the retained set the distance at zero translation is at least
$\exp(-S_{il}-m^{1-\alpha})$. For an output or its probe,
\eqref{eq:cmp-upper} and \eqref{eq:cmp-translates} bound the relative
loss in this distance by
$4N^{\cst_5}\exp(-D_3m+S_{il}+m^{1-\alpha})=o(1)$
since $S_{il}\le B_*m$ and $D_3>2B_*$.
The precision in the logarithm is $O(m^{1-\alpha}+\log N)=O(e)$.
For labels tied beyond the class, their approximants have distance
$\le\ee^{-\cst m}$ for every fixed $\cst$ and large $N$ by
\eqref{eq:cmp-upper}.

Use the boundary of a union of discs about the approximants
of a common radius comparable with $q=\ee^{-H_*m/(2K)}$ and at least $q$.
Writing $\widehat\chi(w)=\prod_{i\in D}(w-\hhat\lambda_{i,u})$, every $w$ on the boundary satisfies $|w-\hhat\lambda_{i,u}|\ge q$ for all $i\in D$, so $|\widehat\chi(w)|\ge q^{|D|}\ge q^K$. By \eqref{eq:cmp-error} and the polynomial bound on $|w|$,
\[
 |\chi_{D,u}(w)-\widehat\chi(w)|
 \le N^\cst\ee^{-H_*m}< q^K\le q^{|D|}\le|\widehat\chi(w)|,
\]
since $H_*m/2<H_*m-\cst\log N$. Rouch\'e's theorem on each connected component of the union of discs (each of diameter at most $2K\cdot 2q=4Kq$) gives a bijection between roots of $\chi_{D,u}$ and $\widehat\chi$ with error $O_K(q)\le\ee^{-H_*m/(3K)}$. In particular the approximants are bounded by the spectral bound plus one. Around each child at the end of the class
use a circle of radius $\ee^{-D_2m}$ centered at a representative
approximant. Distinct children are separated by much more than this
radius. The group selection is pointwise and the monic child factors
are holomorphic by locally fixed contour integration, including
when internal roots coalesce. Intermediate round factors are products
of these factors. The intra-child diameter at the end of the class
is at most $\ee^{-B_*m}$. If there are no separating pairs, repeating the child-diameter bound without separating factors gives this last estimate without \eqref{eq:cmp-late}.
All label identifications on the tiny disc follow from
\eqref{eq:cmp-taylor} since the errors are smaller than the
inter-child separations.

\emph{Inheritance of the first derivative bound.}
A direct contour bound for the first derivatives of the child
coefficients could be exponentially large. We use the probe values
of \eqref{eq:cmp-error} to avoid that loss.
The inherited Whitney estimates and the polynomial convolution norm
give a quadratic remainder bound $\ee^{o(m)}$ for $\mathcal R_u$,
since $m_-/m\to0$.
For every actual output $u$ the two evaluations a distance $\eta_{\rm probe}$
apart give
\[
 \|\partial_{u_l} \mathcal R_u\|
 \le 2\ee^{-H_*m}/\eta_{\rm probe}+\ee^{o(m)}\eta_{\rm probe}
 \le\ee^{-D_3m/2}.
\]
By \eqref{eq:cmp-contour} the first derivatives of the actual
child coefficients differ from those of the corresponding approximant
product by at most
$\ee^{\cst_3m}(\ee^{-H_*m}+\cst\ee^{-D_3m/2})=o(1)$.
The latter derivatives are polynomially bounded by the convolution formula.
The quadratic Whitney bound for the actual child coefficients is
$\ee^{O_K(m)}$ by the contour estimates. The same contour works at
every actual output argument, by \eqref{eq:cmp-translates}
and \eqref{eq:cmp-upper}. For the coefficient vector $a$ and distinct
output arguments, the first-order estimate yields
\[
 \frac{\|a(u)-a(u')\|}{|u-u'|}
 \le N^\cst+\ee^{O_K(m)}|u-u'|\le N^\cst+o(1).
\]
This uses no power rate for $m_-/m\to0$.

If a larger spatial comparison is requested, lift the grouped factors
to the new truncation by the resolvent estimate already proved.
The matrix difference in Whitney bounds is
$\le N^\cst\ee^{-cP_j}$. The resolvent-norm costs along the group contours
are $\ee^{O_K(m)}$, absorbed by the initial choice of $\cst_{{\rm tr},j}$.
This proves the projection comparison, keeps first derivatives
polynomial and yields the stated Whitney and Lipschitz bounds at
the next class. On the tiny disc the two truncations match the
same terminal groups, with membership fixed by the previous
separation. The new root accuracy there is the one obtained by
comparing the new truncation directly to the terminal matrix.
The inherited error of the preceding class is used only to identify
the group. This closes the induction.

\emph{Restrictions and costs.}
All operations on the scan domain at this size use only frames up to
$P_j$. We may include at that step, before the inversion, the bounded
list of original adjacent bridge tests of
Corollary~\ref{cor:frame-bridge} at $p=m'=P_j$ and at depth
$\kappa_{P_j}m_j$ for bridges of the current size class.
Indeed their lengths are $\le 2K P_j$ and
$\mathcal E_{P_j}(N^{-\rho_{\rm in}})=o(\kappa_{P_j}m_j)$
by the scale restrictions.
These additional tests have the same type of normalization as the
frame tests. In particular no such test involving a larger frame
is charged at a smaller enlargement.

For precision about the apertures, normalize the frame tests again
at the final radius $r$ and use the same unnormalized determinants.
For instance all frame tests for the propagations can first be
constructed with radius $N^{-\rho_{\rm in}}$ and then restricted
to successive smaller discs in the indicated order.
For every disc used in the earlier propagation, replacing its
normalization by that at $r$ changes each normalized log test by a
deterministic constant bounded by
\[
 \frac{\cst\big(PN^{-\rho_{\rm in}}+(1+s)P^{1-\xi}+\log N\big)}
      {\kappa_P P}.
\]
Here $P$ is the associated enlargement, up to a fixed factor.
Use a fixed small $\kappa_P$ for $P<p_*$ and either a sufficiently
small fixed constant in the fixed-ratio version or $N^{-5\delta}$
in the power version thereafter. With $A_1=10(K+2)^3$ in the
power version, the sum over sizes and lines, including fixed rescalings,
is bounded by
\[
 \cst N^{(A_1+5)\delta}\big(N^{-\rho_{\rm in}}\log N+
 N^{-c_0}+N^{-a_0}\log N\big)=o(1)
\]
since $(A_1+5)\delta<\gamma_0$. In the fixed-ratio version the same
estimate holds without the power prefactor.
The gap tests \eqref{eq:cmp-first} and \eqref{eq:cmp-late}
can keep their polynomial normalizations at every aperture.

To justify the comparison of domains, reserve a fixed margin in each
of the finitely many restrictions for propagation and halo bounds.
At a point of small accumulated final-radius cost the same tests
on the larger radius pass with these margins. Indeed this follows
inductively from the displayed sum, since the smaller-radius and
larger-radius formulas coincide wherever all earlier tests pass.
The initial frame is common, the graph continuation is pointwise
unique and the contour selections use the same groups of the same
approximants. On every enlargement one keeps all passing components.
Thus no continuation through a deleted disc is needed. Equivalently
one may reduce each of the finitely many fixed thresholds by a
factor two at the final radius. This proves the asserted comparison
with the stated raw costs.
\end{proof}

\subsection{Fixing the assignment of sites to levels}

We give a criterion for retaining a real assignment through deleted
intervals of the scan. Write $\mathcal P$ for a parent and
$\mathcal C$ for one of its children in the current round.
Denote the corresponding Riesz projections of $A_{P_j}$ by
$\mathsf P_{\mathcal P},\mathsf P_{\mathcal C}$, using
$\mathcal P=\mathcal C$ for an unchanged group. For any such group
$\mathcal D$ use the projection
\[
     Q_{\mathcal D}=Y_{P_j}\mathsf P_{\mathcal D}Y_{P_j}^{-1}.
\]
All arguments in this subsection have $u=0$.

\begin{lemma}[Consistency of assignments]\label{lem:cmp-assign}
Suppose the working domain contains
$\{|z|<r_1,\ U(z)<\eta\}$, where $U$ is a continuous
nonnegative superharmonic barrier, $0<\eta\le1$ and $r_1\le r$.
For each site $y_a$ assigned to $\mathcal P$ assume
$|(Q_{\mathcal P})_{aa}-1|\le1/10$ there.
Suppose at every retained real point there is a designation of one
child for each such site with the following property. For an
orthogonal eigenbasis $O$ of the effective real matrix compatible
with the groups, all entries of row $a$ of $Y_{P_j}O$ corresponding
to \emph{other children of the same parent} have modulus
$\le\ee^{-c h}$ for some fixed $c>0$.
There is a fixed $c_1>0$ such that on replacing both $r_1,\eta$
by $c_1 h/m$ times their original values the designation is constant,
provided zero is retained after this reduction. On the smaller complex domain the diagonal
entry of the designated child projection $Q_{\mathcal C}$ differs
from that of $Q_{\mathcal P}$ by $O(\ee^{-c h/8})$.
\end{lemma}

\begin{proof}
For a fixed candidate child define the product
\[
   f=(Q_{\mathcal C})_{aa}
          (Q_{\mathcal P}-Q_{\mathcal C})_{aa}.
\]
Its logarithmic modulus is at most $\cst_*m$ by
Proposition~\ref{prop:cmp-packets}. At a retained real point each
projection is $(Y_{P_j}O)\1_{\mathcal D}(Y_{P_j}O)^{-1}$, where
$\1_{\mathcal D}$ selects the corresponding columns. With $Z=Y_{P_j}O$,
for any subset of other children with union $\mathcal D$,
\[
 |(Q_{\mathcal D})_{aa}|=
 \left|\sum_{i\in\mathcal D}Z_{ai}(Z^{-1})_{ia}\right|
 \le\sqrt K\,\ee^{-ch}\|Y_{P_j}^{-1}\|.
\]
This controls the first factor if another child is designated and the
second if $\mathcal C$ is designated. The remaining factor has polynomial
size, so $\log|f|\le-ch+O(\log N)\le-ch/2$ on the retained real diameter.

In the upper half-disc let $\psi$ be the harmonic measure of the
semicircular arc. It is bounded by $\cst|\Im z|/r_1$ for
$|z|<r_1/2$, by odd harmonic reflection across the diameter and
the interior gradient bound. Compare the subharmonic function
$\log|f|+ch/2$ with the superharmonic function
$\cst_*'m(\psi+U/\eta)$. On the arc the first term of the majorant
suffices and on the deleted boundary the second suffices. On the
remaining diameter the subharmonic function is nonpositive.
The two corner points may be omitted by adding positive logarithmic
poles there with arbitrarily small coefficients. The same comparison
in the lower half-disc yields
\[
 \log|f(z)|\le -ch/2+\cst_*''m
          \left(|\Im z|/r_1+U(z)/\eta\right),
 \qquad |z|<r_1/2,\quad U(z)<\eta .
\]
Thus $\log|f|\le-ch/4$ after multiplying $r_1,\eta$ by a sufficiently
small fixed multiple of $h/m$. Denote the reduced parameters by
$r_2,\eta_2$, choosing the multiplier constant so that
$2\cst_*''m(r_2/r_1)\le ch/4$. Since the factors sum to an entry
of modulus at least $9/10$, the larger has modulus at least $9/20$.
The smaller therefore has modulus $\le(20/9)\ee^{-ch/4}<1/4$.
The choice is constant on each component by continuity.

Apply Lemma~\ref{lem:frame-green}(ii) with barrier $U/\eta_2$
and $\Omega=\{|z|<r_2,\ U(z)<\eta_2\}$. All points of
$|z|<r_2/2$, $U(z)<\eta_2/200$ are in the component of zero
if $U(0)<\eta_2/200$, since the Green function is positive there
away from the pole. The choice at zero therefore holds at all these
points. Taking a common minimum of the reduction factors over the
bounded list of sites and children proves the lemma.
\end{proof}

The initial groups at $p_*$ are coordinate groups. Their designated
diagonals differ from one by $O(\ee^{-c'p_*})$ at the first
truncation, by the first grouping estimate and the frame tail
from the diagonal $Y_{p_*}$.
Each subsequent change from $P_j$ to $P_{j+1}$ changes the oblique
projections by $O(\ee^{-c'm_j})$, by the projection comparison and
the bound on the change of $Y_{P_j}$, taking the truncation constants
large enough. Thus the $1/10$ allowance persists through every
application of Lemma~\ref{lem:cmp-assign}. There are at most $K^2$
rounds, applied simultaneously to all sites in each round.
Their cumulative reduction factor in radius and threshold is
bounded below by a positive constant in the fixed-ratio version.
In the power version it is at least
$(c_1N^{-\delta})^{K^2}\ge N^{-3(K^2+1)\delta}$, decreasing $c_1$
if needed. There the center cost is $o(N^{-D_0\delta})$ before
these reductions. Indeed the frame
bound at radius $r$ is at most
\[
 \cst N^{(10(K+2)^3+5)\delta}
       \big(r\log N+(1+s)p_0^{-\xi}+p_0^{-1}\log N\big),
\]
while \eqref{eq:cmp-first} and \eqref{eq:cmp-late} have respective
costs $O(N^{-a/2}\log N)$ and
$O(N^{-(\theta+\zeta)(1-\alpha)}\log N)$ per pair.
In the fixed-ratio version the same bounds without the power
prefactor tend to zero. Each application can use the barrier for
the current prefix of comparisons with all subsequent tests omitted.

\begin{cor}\label{cor:cmp-min}
Suppose that at each completed split the assigned site count equals
the spectral multiplicity of each child and the hypotheses of
Lemma~\ref{lem:cmp-assign} hold. At the next retained real comparison
the projection of any current parent in the effective coordinates
is $o(1)$ from the coordinate projection of its assigned sites.
If $\lambda_{\min}(z)$ is the least real level of the parent then
\[
 |\lambda_{\min}(z)-\lambda_{\min}(z')|\le\cst |z-z'|
\]
for any two retained real points. The constant is independent of
the disc size, the positions of the two points and the spectral gaps.
\end{cor}

\begin{proof}
The assertion for the first parent groups follows from the
comparison at $p_*$. Proceed by induction on the splitting depth. Rows of $Y_{P_j}O$
assigned to other children of this parent have exponentially small
entries in the child columns by the leakage hypothesis.
Since $Y_{P_j}$ is exponentially close to a diagonal matrix with
polynomially bounded inverse, the corresponding entries of $O$ are
$o(1)$. The rows outside this parent have $o(1)$ entries in the child
columns by the parent projection estimate. Equality of dimension
and assigned site count now gives norm convergence of the child
projection to its coordinate projection. Indeed for the child
columns $V$ and the assigned coordinate projection $P$,
\[
 \|V^tPV-I\|=\|(1-P)V\|^2=o(1),\qquad
 \|VV^t-P\|_{\rm HS}^2=2\tr(I-V^tPV)=o(1).
\]
Lifting to the next truncation
preserves the error by Proposition~\ref{prop:cmp-packets}.

On the full physical space the parent projection is consequently
$o(1)$ from the projection onto its assigned initial columns of
$B_{p_0}(0,0)$, since $B_{P_j}(z,0)=B_{p_0}(0,0)+o(1)$ by
Proposition~\ref{prop:frames} and the initial normalization.
For a unit eigenvector $v$ at the least parent level at $z$ and
an orthonormal parent eigenbasis $(v_i')$ at $z'$,
$\sum_i|\langle v,v_i'\rangle|^2=1-o(1)$ by these two projection
comparisons. Some overlap therefore has modulus at least
$1/(2\sqrt K)$. Denote the corresponding level by $\lambda'$. Testing
the difference of the two physical eigenvalue equations against
the opposite vectors yields
\[
  |\lambda_{\min}(z)-\lambda'|
  \le 2\sqrt K\,\|H_{P_j}(x+zd)-H_{P_j}(x+z'd)\|
  \le\cst |z-z'| .
\]
The last estimate uses the uniform derivative bound for the
truncated sampling functions and unchanged endpoints. Since
$\lambda_{\min}(z')\le\lambda'$, interchanging $z,z'$ proves the
two-sided assertion without interpolating across a deleted interval.
\end{proof}

\section{Distances, splittings and a single intervening interval}\label{sec:passage}

To find a single interval on which to count crossings we compare the size of a spectral splitting with the distance between the assigned sites. The comparison uses the matrix inverse of the resolvent compressed to those sites (via Schur complementation). Its entries between neighbors retain the Dirichlet determinants of the open intervals between them.

\paragraph{Scale hierarchy guide.}
In one class of Lemma~\ref{lem:cmp-scales} we use
\[
 \log N\ll e\ll h\le\cst m,\qquad P_j\asymp m,\qquad m\ll M.
\]
In particular $e/h\to0$ and $(\log N)/e\to0$.
Here $e$ measures the allowed error in logarithms, $h$ separates consecutive rounds and in a nonempty round $h\le b\le\cst m$ approximates the negative logarithm of a splitting up to $O(e)$. The enlargement $P_j$ connects centers at distances of this class. All estimates are uniform on the retained real set. Constants in $O(\cdot)$ may depend on the fixed spectral pair, $K$ and the finite limiting ratios in the fixed-ratio construction.

\subsection{The compressed inverse}

All matrices and interval determinants in this section use the common Fourier truncation $v^{[M]}$ from Section~\ref{sec:frames}. Fix a real parameter and write $H=H_{P_j}$ at that parameter. A group of $k$ eigenvalues with multiplicity is observed on $k$ sites if the matrix $V$ of the values of an orthonormal basis of its eigenvectors on those sites is invertible. Write $\Lambda$ for the diagonal of these eigenvalues and $R_S$ for restriction to the selected set $S$ of sites. Denote the diameter by $w_0$, the distance to all remaining levels capped at one by $g_0$ and $\max(1,\|V^{-1}\|)$ by $B_0$.

\begin{lemma}\label{lem:real-inverse}
Suppose $g_0>0$ and $B_0^2 w_0\le g_0/100$. In a neighborhood of the real group interval the meromorphic matrix
\[
 T_S(w)=\big[R_S(H-w)^{-1}R_S^t\big]^{-1}
\]
is holomorphic. At every group level $\lambda_i$ it satisfies
\[
 \|T_S(\lambda_i)\|\le 2B_0^2 w_0,\qquad
 T_S(\lambda_i)V e_i=0.
\]
On the real interval $-T_S'(w)\succeq I$. In each component $T_S$ is tridiagonal on the selected sites in their natural order. Between successive selected sites $a<c$ its off-diagonal entry has modulus $1/|D_{(a,c)}(w)|$, where the intervening interval is open with Dirichlet ends and the empty determinant is one.
\end{lemma}
\begin{proof}
The compressed resolvent is $V(\Lambda-w)^{-1}V^t+R_1(w)$ where $R_1$ comes from the complementary spectral subspace.
For $w$ within $g_0/4$ of the interval every complementary level
$\mu$ satisfies $|w-\mu|\ge g_0-w_0-g_0/4>g_0/2$.
Compression is contractive, so $\|R_1(w)\|\le2/g_0$. For $T_0=V^{-t}(\Lambda-w)V^{-1}$ the identity $T_S=(1+T_0R_1)^{-1}T_0$ yields the first two assertions by a Neumann series on the neighborhood of radius $g_0/(10 B_0^2)$ of the interval. Indeed throughout this neighborhood,
\[
 \|T_0 R_1\|\le\frac{2B_0^2}{g_0}
         \left(w_0+\frac{g_0}{10B_0^2}\right)\le \frac{11}{50}.
\]
The formula extends across the poles of the compressed resolvent. At $w=\lambda_i$ we have $T_0 V e_i=0$ and hence $T_S V e_i=0$, while
$\|T_S\|\le\|T_0\|/(1-11/50)\le2B_0^2 w_0$.

With $S^c$ the complementary sites, Lemma~\ref{lem:frame-cancel} gives invertibility of $H_{S^c}-w$ on the group interval. Write $D=H_{S,S^c}$. The Schur complement formula yields
\[
 T_S=H_{SS}-w-D(H_{S^c}-w)^{-1}D^t,\qquad
 -T_S'=I+D(H_{S^c}-w)^{-2}D^t .
\]
For real $w$ the excess over $I$ is $ZZ^t$ with $Z=D(H_{S^c}-w)^{-1}$.
The restriction $H_{S^c}$ splits over the intervening intervals and exterior
pieces, so only consecutive selected sites can couple. For $c>a+1$ in
the same component and $I=(a,c)\cap\Z$,
\[
 |(T_S)_{ac}|=|(H_I-w)^{-1}_{a+1,c-1}|
 =\frac{\prod_{j=a+1}^{c-2}|H_{j,j+1}|}{|\det(H_I-w)|}
 =\frac1{|D_I(w)|}.
\]
For $c=a+1$ the direct bond gives one.
\end{proof}

\subsection{A stopping criterion}

Let $d$ be a real vector with $1/2\le |d|\le2$ and $g\cdot d>0$. We use a normalized complex variable $t$ with physical phase $x+rt d$, $r=N^{-\rho_{\rm out}}$. We allow $d$ to vary in a fixed small sector on which $g\cdot d$ stays uniformly positive. This amounts to bounded changes of aperture in the unit direction construction. Use the common barriers through the class being processed, on the unit disc in $t$, with fixed spare margins. Once a class is processed we keep the restrictions already imposed. All choices of $P_j$ and all translation lists can be made in advance, including the restrictions for all classes whether or not they are reached.

\begin{prop}\label{prop:real-passage}
Assume the construction of Section~\ref{sec:islands} along one of its two contradiction sequences, including the terminal unit vector in $[E-\ee^{-N^2},E+\ee^{-N^2}]$. In particular, if $h_N$ denotes $h$ in the class containing $N$, the two entries at $0$ and $j_N$ have moduli at least $\exp(-o(h_N))$ and each lies within $o(h_N)$ of an observation site. Impose the scale and aperture assumptions of Proposition~\ref{prop:cmp-packets} and choose $B_*$ sufficiently large and the fixed deletion coefficient sufficiently small in the fixed-ratio version. In the power version take the late coefficient $N^{-5\delta}$. In addition require
\[
 (1+s)m^{-\xi}+r+m^{-1}\log N=o(N^{-\Delta})
\]
at each comparison size in the power version, with $\delta<\delta_0/10$. In the fixed-ratio version include the upper log errors $\cst\mathcal E_m(r)$ in $O(e)$.
Then some class $m$ has two fixed observation sites bounding an open interval $I$ of length $c h\le n\le\cst m$. There is a real function $\lambda(t)$ such that
\begin{equation}\label{eq:real-low}
 \log|D_I(x+rt d,\lambda(t))|\ge n L-O(e).
\end{equation}
This holds on $|t|\le R_*$ where the barrier through this class is at most $a_*$. The radius and threshold are fixed positive constants in the fixed-ratio version. In the power version they may be taken equal to $N^{-D_0\delta}$. On that set $\lambda$ has Lipschitz constant $\cst r$ and
\begin{equation}\label{eq:real-reference}
 |\lambda(t)-f_a(x+rt d)|\le\ee^{-c p_0}
\end{equation}
for a single starting level $f_a$ from Corollary~\ref{cor:match-terminal}. The interval, class and reference can be chosen from the center data, independently of the direction in the sector.
\end{prop}

\begin{proof}
\emph{Initial observations and passage to a new class.}
At the first comparison the initial groups are the coordinate groups of the diagonal matrix at $p_*$. Their projections in the effective space are exponentially close to the corresponding coordinate projections by the first grouping in Proposition~\ref{prop:cmp-packets}. Assign each group the corresponding sites.

At entry to each class we maintain the following properties. Each group has a fixed set of as many assigned sites as roots. The values of its orthonormal eigenvectors on other assigned sets are superpolynomially small. Its observation matrix on its own sites has inverse norm at most $N^{\cst}$. Indeed, for a real orthogonal matrix $O$ of effective eigenvectors the matrix of all values is $Y_{P_j}O$. Writing $F$ for its off-block part, $\|F\|\le K\max_{a,i}|F_{ai}|$ is superpolynomially small. Hence
\[
 \|(Y_{P_j}O-F)^{-1}\|\le
 \frac{\|Y_{P_j}^{-1}\|}{1-\|Y_{P_j}^{-1}\|\|F\|}\le2\|Y_{P_j}^{-1}\|.
\] Since $Y_{P_j}$ is superpolynomially close to a diagonal matrix with polynomially bounded inverse, the effective group projections are also superpolynomially close to their coordinate projections. These properties pass to the next class by the comparison of projections in Proposition~\ref{prop:cmp-packets} and the summable increments \eqref{eq:frame-step}. An older leakage estimate need only remain superpolynomially small.

At entry every group has diameter at most $\exp(-h+O(e))$, including a group with no splits at this size. Other marked groups are separated by at least $\exp(-O(e))$. At $P_j$ the gap to all unmarked levels is at least $\exp(-\varepsilon_m m)$ with $\varepsilon_m=N^{-4\delta}$ in the power version or an arbitrarily small fixed $\varepsilon_m>0$ in the fixed-ratio version. Indeed the last step of Proposition~\ref{prop:frames} uses depth at most $\kappa_{P_j/2}P_j/2$ and $P_j/m$ is bounded. In particular, in the power version,
\[
 \frac{6d_{P_j/2}}{\varepsilon_m m}
 \le 3(P_j/m)N^{-\delta}=o(1).
\] Choose $\kappa_{P_j/2}$ after this bound is fixed. At the center the exterior loss is only $s=O(e)$ by Lemma~\ref{lem:frame-real}.

At each subsequent round with representative $b$ in this class a parent that splits has width at most $\exp(-b+O(e))$. Its gap to other groups of marked levels is at least $\exp(-\max(0,b-h)-O(e))$. Taking $\varepsilon_m m\le h/10$, we have
\[
 B_0^2 w_0/g_0\le
 \exp\big(-b+\max(b-h,\varepsilon_m m)+O(e+\log N)\big)
 \le\exp(-9h/10+O(e))=o(1).
\]
At entry use $b=h$ in this inequality. Thus the hypothesis of Lemma~\ref{lem:real-inverse} holds initially and at every such split, as long as the observation bounds are maintained.

No two sites assigned to one entry group can be at a distance from a shorter class. Otherwise some consecutive assigned pair in a common component would have distance $O(e)$. Writing $S$ for this group's assigned set, on the open interval $I$ between the two sites the bounded matrix norm would yield
\[
 \ee^{-O(e)}\le(\cst+|\lambda_i|)^{-|I|}
 \le |D_I(\lambda_i)|^{-1}\le\|T_S(\lambda_i)\|
 \le\ee^{-h+O(e)},
\]
impossible since $e=o(h)$. All consecutive assigned pairs in one component therefore have distances in the present class. Call these open intervals the starting intervals of this class for this group.

\emph{Lower bounds for the starting intervals.}
Use the additional tests of Corollary~\ref{cor:frame-bridge} at $P_j$ for every original consecutive pair with distance in this class. At all marked energies of $H_{P_j}$ the original intervals of this size have log determinants at least $|I|L-O(\varepsilon_m m)$ on the retained real set and $|I|L-O(e)$ at the center. Every subinterval of length $O_K(m)$ has log determinant at most its length times $L$ plus $O(e)$ by Lemma~\ref{lem:clip}. The upper and lower log-determinant bounds include the bounded number of changes by one site in the length convention.

Consider a starting interval $I$ at a level of its entry group. Deleting all sites assigned to that group, Lemma~\ref{lem:frame-cancel}
gives
\[
 \|(H_{S^c}-\lambda_i)^{-1}\|
 \le 2(1+B_0)^2/g_0
 \le \exp(\varepsilon_m m+O(e))
\]
since $\log B_0=O(\log N)=o(e)$.
At zero the same argument gives $\exp(O(e))$. The restriction to $I$ is a direct summand.

Within $I$ eliminate by Schur complementation all open original intervals of this class. The remaining sites form at most $K$ runs of total length $O_K(e)$, since only distances in earlier classes and the original sites themselves remain. The matrix inverse of the resulting Schur complement equals the compression of $(H_I-\lambda)^{-1}$ to the runs, where $\lambda$ is the chosen group level. Its couplings between runs have modulus at most $\ee^{-h/2}$ by the original determinant tests and the endpoint cofactor. Choose the fixed coefficient so small that $\varepsilon_m m<h/10$. For the Schur complement $S_1$ and its inter-run part $F$,
\[
 \|S_1^{-1}F\|\le 2K\ee^{-h/2+\varepsilon_m m+O(e)}=o(1),
 \qquad \|(S_1-F)^{-1}\|\le2\|S_1^{-1}\|.
\]
Each run block $D$ is a unit-bond path with possibly changed diagonal
endpoints, so $|\det D|^{-1}=|(D^{-1})_{1,|D|}|\le2\|S_1^{-1}\|$,
also for a singleton, where $|D|$ denotes the run length.

To restore the couplings, denote the block diagonal matrix of the runs by $A$ and the matrix of couplings by $F$. Then
\[
 \|A^{-1}F\|\le \cst_K\exp(-h/2+\varepsilon_m m+O(e))=o(1).
\]
As $\operatorname{rank}F\le 2K$, the nonzero eigenvalues counted with multiplicity give
\[
 |\det(\mathrm{Id}+A^{-1}F)-1|\le (1+\|A^{-1}F\|)^{2K}-1=o(1).
\] With no remaining sites the residual determinant is one. If $\mathcal J_0$ denotes the eliminated intervals, then
\[
 \log|D_I|=\sum_{J\in\mathcal J_0}\log|D_J|+\log|\det A|+o(1),
 \qquad |I|-\sum_{J\in\mathcal J_0}|J|=O_K(e).
\]
Together with the separate upper bounds this yields
\begin{align}
\log|D_I|&=|I|L+O_K(e) &&\text{at the center},\notag\\
  \log|D_I|&\ge |I|L-O_K(e+\varepsilon_m m)
                   &&\text{on the retained real set}. \label{eq:real-start}
\end{align}
In the second estimate the multiplier of $\varepsilon_m m$ depends only on the number of sites and the numerical constants in the Schur-complement norm bounds. Thus the deletion coefficient can be chosen in advance to make $K$ times the error smaller than $h/4$ for large $N$.

\emph{One splitting round.}
Take a current parent which splits at $b$, with assigned set $S$. For successive sites $a<c$ of $S$ in the same component, let $\mathcal J$ list the starting intervals of this entry group between $a$ and $c$. For each intervening site removed from this entry group in an earlier round of this class let $b_u$ be the representative of its removal round. At each current parent level $\lambda_i$ we use the identity
\begin{equation}\label{eq:real-edge}
 \log |(T_S(\lambda_i))_{ac}|
    =-\sum_{I\in\mathcal J}\log |D_I(\lambda_i)|
       +\sum_u b_u+O_K(e).
\end{equation}
It holds at the first round by Lemma~\ref{lem:real-inverse}. We verify the induction step when eliminating the rows. The effective distance in logarithmic units is
\[
 D_{\rm eff}=\sum_{I\in\mathcal J} L(|I|+1)-\sum_u b_u .
\]
At zero, \eqref{eq:real-start}, \eqref{eq:real-edge} and $\|T_S(\lambda_i)\|\le\exp(-b+O_K(e))$ give $D_{\rm eff}\ge b-O_K(e)$. Lemma~\ref{lem:cmp-scales} leaves two possibilities.

If $|D_{\rm eff}-b|<h/2$, equivalently $D_{\rm eff}=b+O_K(e)$ for large $N$ by the separation in that lemma, the same norm bound at every retained real point gives
$\sum_{I\in\mathcal J}\log|D_I|\ge b+\sum_u b_u-O_K(e)$.
Substituting $b=D_{\rm eff}+O_K(e)$ yields
\[
 \sum_{I\in\mathcal J}\log|D_I(\lambda_i)|
 \ge \sum_{I\in\mathcal J}|I|L-O_K(e).
\]
The separate upper bounds yield \eqref{eq:real-low} for each starting interval in this list. Stop at the first such occurrence, with any ties resolved at the center. Choose $\lambda$ to be the least parent level. Corollary~\ref{cor:cmp-min} yields the asserted Lipschitz estimate. Choose one assigned coordinate $a$ of the parent. Some effective unit eigenvector in it has coordinate of modulus at least $1/(2\sqrt K)$ by the projection comparison. For this eigenvector $v$ and its eigenvalue $\lambda_i$, diagonality at $p_0$ gives
\[
 |\lambda(t)-f_a(x+rt d)|\le |\lambda(t)-\lambda_i|
 +\frac{|((A_{P_j}-A_{p_0})v)_a|}{|v_a|}
 \le \ee^{-b+O_K(e)}+2\sqrt K\,\ee^{-c p_0}.
\]
This gives \eqref{eq:real-reference} after decreasing $c$, since $h\gg p_0$.

In the other case every such pair satisfies $D_{\rm eff}\ge b+h$. Hence \eqref{eq:real-start} and \eqref{eq:real-edge} give
$|(T_S(\lambda_i))_{ac}|\le\exp(-b-h/2)$.
There are no couplings between different components. Every row $a$ of the value matrix $V$ has an entry of modulus at least $N^{-\cst}$ in some column $i$ since $\|V^{-1}\|\le N^{\cst}$ and there are at most $K$ columns. By the null-vector equation and tridiagonality in Lemma~\ref{lem:real-inverse},
\[
 |(T_S(\lambda_i))_{aa}|\le 2\ee^{-b-h/2}/|V_{ai}|
 \le \ee^{-b-h/3}.
\]
For $\lambda_l$ in a different child, integrate $-(T_S')_{aa}\ge1$
between the levels. Then
\[
 |(T_S(\lambda_l))_{aa}|\ge|\lambda_l-\lambda_i|-\ee^{-b-h/3}
 \ge \ee^{-b-O(e)}-\ee^{-b-h/3}.
\]
Using the null-vector equation at $\lambda_l$ gives
\[
 |(T_S(\lambda_l))_{aa}|\ge\exp(-b-O(e)),
 \qquad |V_{al}|\le\exp(-h/4).
\]
Indeed $|V_{al}|\le 2\ee^{-h/2+O(e)}$. Assign $a$ to the child containing $i$. The estimates make this choice unique. Zeroing the indicated entries perturbs $V$ by norm at most
$K\ee^{-h/4}<\|V^{-1}\|^{-1}$. For the resulting invertible block
matrix with row and column counts $r_i,c_i$ in each child,
\[
 |S|\le\sum_i\min(r_i,c_i)
 =|S|-\tfrac12\sum_i|r_i-c_i|,
\]
so each child receives exactly as many sites as levels.

For the chosen child evaluate at any of its levels. The diagonal terms of removed rows have log moduli $-b+O_K(e)$ by the preceding lower bound and the parent inverse estimate. For a run of $k'$ removed rows write its matrix as $D+F$, with $D$ diagonal. Then
\[
 \|D^{-1}F\|\le 2\ee^{-h/2+O_K(e)}=o(1),\qquad
 \log|\det(D+F)|=\sum_u\log|D_{uu}|+o(1)=-k'b+O_K(e).
\] This precision uses the parent norm and monotonicity. The larger loss $\varepsilon_m m$ from \eqref{eq:real-start} was needed only to make the off-diagonal entries negligible compared with the diagonal lower bound. In particular it does not enter the run determinant error in \eqref{eq:real-edge}.

Taking the Schur complement onto the retained sites gives their inverse compressed resolvent by associativity, first at nonspectral parameters and then by continuity. Its edge across a removed run is, in modulus, the product of all the intervening old edges divided by the run determinant, by the tridiagonal cofactor formula. Thus with consecutive old sites $a=u_0,\ldots,u_{k'+1}=c$,
\[
 \log|(T_{\rm new})_{ac}|
 =\sum_{i=0}^{k'}\log|(T_S)_{u_i u_{i+1}}|+k'b+O_K(e),
\]
which is \eqref{eq:real-edge} at the next round. Exterior runs affect only diagonals.

The row estimates so far are pointwise on the entire real set retained by the current prefix of tests and the previous assignment restrictions. No later test is used to prune that set before applying the consistency lemma. Lemma~\ref{lem:cmp-assign} applies with leakage $\exp(-h/4)$ inside each parent and the multiplicities just verified. On the reduced domain it fixes each assignment to the one at zero. This is the only further restriction of the real set in the induction. The stated bounds on $R_*,a_*$ follow from the cumulative costs following that lemma.

At each lift the projection estimates preserve the assigned sites. Thus all subsequent choices of starting intervals and all effective distances can be computed at zero. At $t=0$ every translated phase is $x+u$, independent of $d$. The center data, including the translations, are fixed before choosing a direction. Using a fixed tie rule at zero therefore yields the same stopping class and reference throughout the sector.

\emph{End of a class.}
If no stopping occurred, each group now has diameter at most $\exp(-B_*m)$ by Proposition~\ref{prop:cmp-packets}. Its exterior gap suffices for Lemma~\ref{lem:real-inverse}, since the preceding round representatives are bounded by a fixed multiple of $m$ strictly smaller than $B_*m/2$. Two assigned sites in the same component would give a consecutive pair with off-diagonal modulus at least $\exp(-L|I|-O(e))$, contradicting the compressed inverse bound. Here the span between sites in one component is at most the sum of the physical distances of this and earlier classes. This is why $B_*$ dominates the sum of the length ratios. The argument includes a class without any splits. This finishes the induction between successive classes.

\emph{Why the process stops.}
Suppose it reaches the class containing $N$. In the power case $N\le m\le N^{1+\delta}$, $h\ge N^{1-\delta}$ and $e=o(N)$. In the fixed-ratio case $m\asymp N$, $h\asymp N$ and $e=o(N)$. Work at zero. The terminal vector from Section~\ref{sec:islands} belongs to a single initial group of this class since its window has diameter $2\exp(-N^2)$ and earlier groups are separated by $\exp(-O(e))$.

Its marked coordinates can be projected to the corresponding group of the truncation at $P_j$, changing the physical vector extended by zero by at most $\exp(-B_*m)$ after increasing the truncation constant. Indeed the frame and effective matrix errors are at most $\exp(-cP_j)$ by \eqref{eq:frame-step}. For real effective eigenvectors $u_i,v_l$ at respective
eigenvalues $\lambda_i,\mu_l$ of the terminal and truncated
matrices $A_P,A_{P_j}$,
\[
 (\lambda_i-\mu_l)\langle u_i,v_l\rangle
   =\langle u_i,(A_P-A_{P_j})v_l\rangle .
\]
Across a separation $g$ the norm of the overlap matrix is thus
at most $K\ee^{-cP_j}/g$ by the Hilbert--Schmidt bound. At each split of this class, division by the separating gap costs at most $\exp(B_*m/2)$, still absorbed by the $\exp(-cP_j)$ error for a sufficiently large truncation constant. Denote the resulting normalized vector of the initial group by $v_0$.

Join successive sites of shorter distance classes into blocks. Each block has span $O_K(e)$ and contains at most one assigned site of the initial group. Cut halfway across each original bridge of the present class. For a bridge $(a,c)$ and either cut site $j$, Cramer's rule for a unit eigenvector $v$ of this initial group gives
\[
 |v(j)|\le
 \frac{|v(a)||D_{(j,c)}|+|v(c)||D_{(a,j)}|}{|D_{(a,c)}|}
 \le 2\exp(-L(c-a)/2+O(e))\le\ee^{-h/3}
\]
by the central bridge estimate and $L(c-a)\ge h$.

For a block restriction $w$ of $v_0$ extended by zero, the
diameter and the at most two cut bonds give, at any level of the initial group $\lambda_i$,
\[
 \|(H-\lambda_i)w\|\le\ee^{-h+O(e)}+4\sqrt K\,\ee^{-h/3}
 \le\ee^{-h/4},
\]
using Cauchy--Schwarz for the combination of unit eigenvectors. There is no residual at the boundary of a disconnected component. For this restriction $w$ and the group projection $\Pi$, the central gap gives
\[
 \|(1-\Pi)w\|\le \ee^{O(e)-h/4}\le\ee^{-h/5},\qquad
 \|\Pi w\|\le\|V^{-1}\|(\|R_S w\|+\ee^{-h/5}).
\]
Here $S$ is the assigned set at entry. Thus at any site $j$ of the block region,
\[
 |v_0(j)|\le N^{\cst}\big(|v_0(a)|+\ee^{-h/5}\big)
\]
if $a$ is its assigned site, with the first term on the right omitted if there is no assigned site.

Both original large entries are in the same component and in distinct block regions. Indeed they are within $o(h)$ of observation sites by Section~\ref{sec:islands}, since $\delta<\delta_0/10$ in the power case. Those sites are at distance $N+o(N)$ from one another. This distance is in the class of $N$. Both entries of $v_0$ have modulus $\exp(-o(h))$ or larger, hence both blocks have assigned representatives of at least this size. Since $\delta<1$ in the power case and $m\asymp N$ in the
fixed-ratio case, $2\exp(-N^2)=o(\exp(-C m))$ for every fixed
$C>0$ in either case. At each split the child separation at zero
is at least $\exp(-B_*m/2)$. The terminal window, even enlarged
by the truncation error on either side, can thus meet only one
child. The projection comparison above places the narrow terminal
combination in that child up to the stated error. The leakage bound $\exp(-h/4)$ keeps both representatives in that child. This contradicts the end-of-class conclusion that two assigned sites cannot be in the same component. Therefore some round stops.
\end{proof}

\section{Crossings and the two deletion costs}\label{sec:capacity}

The determinant bound of Proposition~\ref{prop:real-passage} excludes crossings on a closed set. Its complementary gaps are created by two families of tests. We cover the first family by small discs and use a Green potential to bound how many distinct ordered levels can cross in the remaining gaps.

\paragraph{Scale hierarchy guide.}
Use the normalized scan disc $|t|<1$ and the physical aperture $r$. The interval of Proposition~\ref{prop:real-passage} has length $n$. The scales satisfy
\[
 n^{-A}\ll rR_*\le r\ll1,\qquad nrR_*\longrightarrow\infty .
\]
The resolution is chosen so that $n^{-A}/(rR_*)\to0$.
The constant $A$ can be arbitrarily large. We use a polynomial mesh to separate the effects of different deletions. The early deletions are localized by counting zeros. The late ones are controlled by the value of a superharmonic function at zero.

\subsection{A covering by small discs}

The following elementary form of a zero count permits the number of tests to grow. Use a sequence of holomorphic tests $F_j$ with $|F_j|\le1$ on the current open set, which initially is the whole unit disc. Add $-\log|F_j|/d_j$, $d_j>0$, to the accumulated barrier, cap at one and keep the open set where the barrier is less than one. Fixed rescalings by factors at least one followed by the same capping are permitted. The capped barrier is extended by one off the previous open set. All components are kept. For this lemma a bounded product of rescaling factors suffices.

\begin{lemma}\label{lem:cap-cover}
Suppose $A_j\ge-\log|F_j(0)|$ and
$\sum_j A_j/d_j\le N^{-c}$ for fixed $c>0$. Suppose the number of tests is at most $N^{c/8}$ for large $N$. For every fixed $B>0$, outside at most $\cst\sum_j A_j$ discs of radius $N^{-B}$ in $|t|\le1/2$ all tests pass and the barrier is at most $N^{-c/2}$ for large $N$. The counting constant is independent of $B$.
\end{lemma}
\begin{proof}
At step $j$ count all zeros with $|t|\le3/4$ where the previous barrier is at most $1/400$. By Lemma~\ref{lem:frame-green}(ii) their number with multiplicity
is at most $2A_j/\log(4/3)$ since every prefix has central value
$O(N^{-c})<1/400$. Take $b=N^{-B-c-2}$ and after step $j$ work inside radius $3/4-3jb$, excluding discs of radius $3(j-i+1)b$ about the zeros counted at steps $i\le j$. At any remaining point the disc of radius $b$ lies in the previous working region and contains no new zero, provided the previous barrier there is at most $1/400$. Thus $-\log|F_j|/d_j$ is nonnegative harmonic on this small disc.

The new total capped barrier has value $O(N^{-c})$ at zero. Its mean on the concentric half disc is $O_{B,c}(N^{-c}\log N)$ by Lemma~\ref{lem:frame-green}(i). For large $N$ the mean is less than one, so at some point of that half disc the cap is inactive and the new contribution is at most the mean. For $q_j=-\log|F_j|/d_j$ and this point $z'$ in the half-disc
about $z$, Harnack's inequality gives
\[
 q_j(z)\le\frac{b+|z-z'|}{b-|z-z'|}\,q_j(z')
 \le 3q_j(z')\le\cst_{B,c}N^{-c}\log N .
\] Summing over the tests, including the bounded rescaling cost, proves the induction starting with barrier zero. The total loss in radius is $o(1)$ and the exclusions have radii smaller than $N^{-B}$.
In fact after $J\le N^{c/8}$ steps the accumulated bound is
$O_{B,c}(J N^{-c}\log N)=o(N^{-c/2})$ and the total radial loss
is at most $3Jb=o(N^{-B})$. The prefactor in the number of discs
comes only from the zero count.
\end{proof}

For use with Proposition~\ref{prop:cmp-packets}, at an enlargement one can generate the tests successively, taking the intersection of the translated domains. A test of one line remains holomorphic after restricting to any smaller common open set. Thresholds in the simultaneous construction can be enforced by the capped sum, with fixed rescalings at the finitely many changes of class or propagation radius. The quantitative reductions in Lemma~\ref{lem:cmp-assign} are imposed at the end by restricting the real interval and the upper bound on the total cost. They do not require multiplying the individual logarithms in the zero count. These conventions realize the hypotheses of Lemma~\ref{lem:cap-cover}.

For precision, list the tests in the order of construction and normalize them at the final aperture. Write $q_i=-\log|F_i|/d_i$ on the current domain. The total change to larger apertures is $o(1)$ as above. Reserve fixed margins for these changes. Let $\cst_{\rm wt}\ge1$ dominate the products of the bounded rescalings for propagation, including the margins, independently of the place of the split. At a split after test $k$ we can use
\[
 U=\min\left(1,2\cst_{\rm wt}\sum_{i\le k}q_i\right),\qquad
 W=\min\left(1,2\cst_{\rm wt}\sum_{i>k}q_i\right)
       \quad\text{on }\{U<1\}.
\]
The sums are formed successively by capping and pasting, with $U$ formed first. Wherever both caps are inactive the two partial sums together meet all the preceding domain restrictions, since every term is nonnegative and each sum uses less than half the available margin. The next test is thus defined on the required open set. Bounded weights can be absorbed into the denominators $d_i$ and leave the raw zero budgets $A_i$ unchanged.

\subsection{Charging the late deletions}

Suppose the disc barrier has two parts $U,W$ as in Section~\ref{sec:frames}, where $U$ is defined on the unit disc and $W$ on $\Omega=\{U<1\}$. We use the closed real set
\[
 G=\{t\in[-R_*,R_*]: U(t)\le a_*/4,\ W(t)\le a_*/4\}
\]
with $a_*\le1/200$ and $R_*<1/2$, reducing fixed constants if necessary. All points satisfy the conclusions of Proposition~\ref{prop:real-passage}. Suppose the total capped barrier at zero divided by $a_*$ tends to zero at a power rate. Write $V_0$ for the total barrier $\min(1,U+W)$ extended by one outside $\Omega$. On an interval $J$ in the scan with $|J|\ge N^{-B}$, Lemma~\ref{lem:frame-green}(i) gives uniformly
\[
 \frac{|J\setminus G|}{|J|}\le\frac4{a_*|J|}\int_J V_0(t)\dd t
 \le \cst(1+\log(2N^B))\,V_0(0)/a_*=o(1).
\] In particular every complementary interval has length smaller than every prescribed inverse power for sufficiently large $N$.

Denote the continuous ordered eigenvalues of the Dirichlet matrix on the length-$n$ interval by $\mu_i(t)$. They are $\cst r$-Lipschitz by the matrix norm estimate. Extend $\lambda$ to the gaps of $G$ by interpolating its difference from $f_a(x+rt d)$ linearly, using constant difference at exterior gaps. For a bounded gap $(a,b)$ the difference $D=\lambda-f_a(x+rt d)$ has
\[
 D(t)=\frac{b-t}{b-a}D(a)+\frac{t-a}{b-a}D(b),\qquad
 |D'(t)|=\frac{|D(b)-D(a)|}{b-a}\le\cst r .
\]
Thus \eqref{eq:real-reference} holds throughout. Comparing across
gaps via the intervening endpoints gives Lipschitz constant $\cst r$. For $r'=rR_*$ we have throughout the scan
\begin{equation}\label{eq:cap-linear}
 \lambda(t)=E+(g\cdot d)rt+o(r'),\qquad
 |\lambda(t)-E|\le\cst r' .
\end{equation}
Indeed Corollary~\ref{cor:match-terminal} yields the fixed-order data and the second derivative error is $O(p_0^{\cst_{\rm st}}(r')^2)=o(r')$.

\begin{lemma}\label{lem:cap-late}
Let $V$ denote a nonnegative loss in the bound
$\log|D_I(x+rt d,\lambda(t))|\ge nL-V$ on $G$. Suppose $n^{-\xi}\log N=o(r')$. Suppose $J$ distinct indices admit points $s_i$ with $\mu_i(s_i)=\lambda(s_i)$ in gaps of $G$ whose two endpoints belong to $G$ and on whose closures $U\le a_*/4$. Then
\[
 J\le \frac{\cst W(0)}{a_*}\big(nr'+V+J\big).
\]
\end{lemma}
\begin{proof}
At $t\in G$ put $b_i=|\lambda(t)-\mu_i(t)|$ for all $n$ levels.
For selected indices $b_i\le \cst r|t-s_i|$ by both Lipschitz bounds.
Take $\cst_2\ge2\cst$ large enough also to ensure $|\lambda(t)-E|\le\cst_2r'$.
Lemma~\ref{lem:clip} at depth $-\log(\cst_2r')$ and the determinant
lower bound give
\[
 \sum_{i=1}^n\log\frac{\max(b_i,\cst_2 r')}{b_i}
 \le\cst(nr'+n^{1-\xi}\log N)+V\le\cst' nr'+V .
\]
Each selected summand dominates $\log(2R_*/|t-s_i|)$, whence
\begin{equation}\label{eq:cap-potential}
 \sum_i\log\frac{2R_*}{|t-s_i|}\le \cst nr'+V .
\end{equation}
Distinct indices are essential since each uses one factor of the determinant.

For each $N$, replace every unit mass at $s_i$ by the uniform
probability measure on the closure of its gap. Write $\zeta$ for
the resulting measure of mass $J$, counting repeated gaps with
their multiplicities. On the scale of the unit disc the Green kernel is bounded above by $\log(2/|z-y|)$. Passing from \eqref{eq:cap-potential} to this kernel costs $J\log(1/R_*)$. To avoid that cost for a shrinking $R_*$, work instead in $\Omega\cap\{|z|<2R_*\}$ with $\Omega$ as above. By domain monotonicity its Green kernel satisfies
\[
 G(z,y)\le\log\left|\frac{4R_*^2-\bar y z}{2R_*(z-y)}\right|
 \le\log\frac{4R_*}{|z-y|}.
\]
The comparison in Lemma~\ref{lem:frame-green}(ii) yields a uniform positive lower bound for the kernel from zero on the support of $\zeta$.

At $t\in G$, for a gap of length $l$ at distance $b$, the inequality $b+ul\ge u(b+l)$ yields
\[
 \int_0^1\log\frac{4R_*}{b+ul}\dd u
       \le\log\frac{4R_*}{b+l}+1.
\]
Since $|t-s_i|\le b+l$, the cost relative to the summand of \eqref{eq:cap-potential} is at most $1+\log 2$ per mass.

At a point inside a gap the contributions of masses to the left and right are bounded by evaluation at the respective endpoints. At relative position $v\in[0,1]$ each mass on the gap contributes at most
\[
 \log(4R_*/l)-\int_0^1\log|u-v|\dd u
 =\log(4R_*/l)+1-v\log v-(1-v)\log(1-v)
 \le\log(4R_*/l)+1+\log2 ,
\]
where $0\log0=0$. This is controlled by its original contribution at an endpoint up to a constant. For complex points project onto the closed interval between the first and last retained points, which can only decrease distances. The Green potential is thus everywhere bounded by $\cst(nr'+V+J)$.

The support is compact inside $\Omega\cap\{|z|<2R_*\}$ and $W\ge a_*/4$ on it, by continuity from the interiors of the selected gaps. On a smooth interior exhaustion consider the Green potentials of $\zeta$. These are continuous, vanish at the exhausting boundaries and have the same uniform upper bound. Comparison with $W$ off the support, followed by monotone convergence of the Green functions at zero, yields the claimed inequality by the lower bound on the kernel there.
Explicitly, if $P_j$ denotes one of these potentials, then
$P_j\le 4\cst(nr'+V+J)W/a_*$ on the support and on the exhausting
boundary. The minimum principle gives the same inequality at zero.
On the support $U\le a_*/4$ and $|y|\le R_*$. Hence the limiting potential at zero is at least
$\frac12\int\log(2R_*/|y|)\dd\zeta(y)\ge J(\log2)/2$.
\end{proof}

\subsection{The power version and pure point spectrum}

\begin{prop}\label{prop:cap-power}
At $\rho$-almost every pair with $L(E)>0$ every polynomially bounded solution with $u(0)=1$ satisfies
\[
  |u(j)|\le \cst_{u,\delta_0}\exp(-|j|^{1-\delta_0})
  \qquad (0<\delta_0<1/2).
\]
Consequently for almost every phase the positive-exponent spectral subspace is pure point.
\end{prop}
\begin{proof}
We specify the choices for a contradiction sequence of the power version. All exponent choices can be made rational, using strict inequalities. Decrease $\xi$ to a common power in $(0,1/4)$ valid for the estimates of Sections~\ref{sec:islands}--\ref{sec:passage}. In Section~\ref{sec:islands} take $D>16/\xi$ as well as $D>16/b_0$. Have $B/D$ large enough that for each possible index $i$ the exponents $a_0,\beta$ there admit the choices
\begin{align*}
 &\xi\beta/200<\theta<\xi\beta/100,\qquad
  4(\cst_{\rm st}+4)a_0<\rho_{\rm in}<\rho_{\rm out}/1.5,\\
 &\rho_{\rm out}<\xi^2\beta/10^4 .
\end{align*}
This is possible because $\cst_{\rm st}$ is independent of the height and $\beta/a_0=B/(2D)$. For instance take $\rho_{\rm out}$ close to
$\xi^2\beta/(2\cdot10^4)$ and $\rho_{\rm in}$ close to
$\rho_{\rm out}/2$, with $B/D>10^6(\cst_{\rm st}+4)/\xi^2$.
Then $\xi\theta-2a_0/D>\rho_{\rm out}$ throughout the indicated
open interval for $\theta$. Choose $\theta$ from the finite list with a margin $\zeta$ in Section~\ref{sec:cmp}. We have $s\asymp N^{2a_0/D}$ and $S_{il}\ge N^a$ for a fixed $0<a<2a_0/D$. Thus
\[
 (1+s)p_0^{-\xi}\le\cst N^{-a_0(\xi-2/D)}=O(N^{-a_0\xi/2}),\qquad
 \frac{(1+s)p_*^{-\xi}}r\le\cst N^{-(\xi\theta-2a_0/D-\rho_{\rm out})}=o(1).
\] Use $\alpha=1/2$ in the comparison. Decrease $\gamma_0$ in Lemma~\ref{lem:cmp-scales} so that
\[
 10^4\gamma_0<\min\{a,\zeta,a_0\xi,\rho_{\rm in},\delta_0\}.
\]
Keep $D_1>100D_0$ in that lemma. The inequalities in the power version of Proposition~\ref{prop:real-passage} follow since $m\gtrsim N^{\theta+\zeta}$ or $m\gtrsim N^\beta$ and
\[
 N^\Delta\big((1+s)m^{-\xi}+r+m^{-1}\log N\big)
 \le\cst N^\Delta\big(N^{2a_0/D-\xi\theta}
 +N^{-\rho_{\rm out}}+N^{-\theta}\log N\big)=o(1).
\] We may use the direction $g/|g|$. There are finitely many possible indices and power bands, so all upper estimates hold along a subsequence making these choices fixed. This suffices on any sequence contradicting the assertion.
In particular $D_0\delta<\gamma_0/100$ and
\[
  2\theta+\rho_{\rm out}+D_0\delta<\xi\beta,\qquad
  2D_0\delta<\rho_{\rm out},\qquad (3D_0+1)\delta<\Delta .
\]
These three margins pay, respectively, for the number of early
gaps and for the two terms bounding $U(0)$ and $W(0)$ in the subsequent estimate.

Use Proposition~\ref{prop:real-passage} with $R_*=a_*=N^{-D_0\delta}$. Every starting interval at the stopping class has $n\ge N^\beta/2$ by the separation of observation sites. Split the tests after the first grouping at $p_*$, including \eqref{eq:cmp-first} on the early side. By the sums in Section~\ref{sec:frames}, the line count of Proposition~\ref{prop:cmp-packets} and the gap costs, the early raw sum and the two center bounds satisfy
\begin{align*}
 \sum_{\rm early} A_j&\le N^{2\theta},&
 U(0)&\le N^{-10\gamma_0},&
 W(0)&\le r N^{D_0\delta}.
\end{align*}
Indeed put $u_1=10(K+2)^3\delta$. There are at most $N^{u_1}$ lines with $O_K(\log N)$ tests apiece. The early raw sum on one line is $O_K(p_*+(\log N)^2)$, its normalized cost at most
\[
 \cst\big(r\log N+(1+s)p_0^{-\xi}+p_0^{-1}\log N+N^{-a/2}\log N\big).
\]
Later frame tests and the added bridge tests cost $O_K(rN^{5\delta}\log N)$ per line. The other later tests cost $O_K(N^{-(\theta+\zeta)/2}\log N)$ by \eqref{eq:cmp-late}. Indeed
\[
 N^{u_1}(p_*+(\log N)^2)=o(N^{2\theta}),\qquad
 \frac{N^{u_1}(rN^{5\delta}+N^{-(\theta+\zeta)/2})\log N}{rN^{D_0\delta}}
 \le 2N^{-D_0\delta/2}\log N=o(1),
\]
since $u_1+5\delta<D_0\delta/2$ and $\rho_{\rm out}<\theta/2$. The early and late test bounds also apply to every shorter prefix ending at a stopping class. They give the required power smallness at zero relative to $a_*$. By Lemma~\ref{lem:cap-cover} the early part exceeds $a_*/4$ only in at most $\cst N^{2\theta}$ discs of arbitrarily small polynomial radius. Indeed $N^{u_1}\log N\ll N^{10\gamma_0/8}$.

Work at a Lebesgue point $E$ of the density of $\nu$ on the positive interval, with density $D_E>0$. This is justified by Corollary~\ref{jet:dos}. We have
\begin{equation}\label{eq:cap-tv}
 \|\nu-D_E\dd y\|_{\mathrm{TV}([E-\cst r',E+\cst r'])}=o(r')
\end{equation}
for any fixed $\cst>0$. Keep the extension of $\lambda$ already
defined using $G$. Choose an exponent $B'>2\theta+D_0\delta+1$
for the covering radii $N^{-B'}$. Delete from $G$ an open interval
around the real projection of each early covering disc, enlarging the
projection by its radius at each end. Denote the resulting compact
set by $\widetilde G$. The extra length deleted is
$O(N^{2\theta-B'})=o(R_*)$. The relative length estimate for the
original $G$ therefore allows us to take endpoints in $\widetilde G$
in both $[-R_*/2,-R_*/4]$ and $[R_*/4,R_*/2]$.
For these endpoints $t_-<t_+$ set $\lambda_\pm=\lambda(t_\pm)$.
By \eqref{eq:cap-linear}, $\lambda_+-\lambda_-\ge(g\cdot d)r'/2+o(r')$.
For $C(t)=\#\{i:\mu_i(t)<\lambda(t)\}$ we obtain from
\eqref{eq:cap-tv} and Lemma~\ref{lem:discrepancy}
\[
 \frac{C(t_+)-C(t_-)}{n}
 =N_\nu(\lambda_+)-N_\nu(\lambda_-)+O(n^{-\xi})
 =D_E(\lambda_+-\lambda_-)+o(r')\ge c r',
\]
since $n^{-\xi}/r'\le 2^\xi N^{-\xi\beta+\rho_{\rm out}+D_0\delta}$.
The determinant never vanishes on $G$.

Among the gaps of $\widetilde G$ between these endpoints call those
meeting a deleted open interval early. Each deleted interval meeting
the interior of the scan between the endpoints belongs there to a
single gap. Hence there are at most $\cst N^{2\theta}$ early gaps.
Every other gap is an original gap of $G$, with $U\le a_*/4$ on
its closure. There $W\ge a_*/4$ by continuity from the interior.
We will apply Lemma~\ref{lem:cap-late} with the original $G$ and only
these latter gaps. In particular, enlarging the deletions introduces
no change in the potential estimate.

For each early gap take the energy interval between the two endpoint values of the extended $\lambda$. Writing $U_E$ for their union, the omitted relative length gives
\[
 |U_E|\le\sum_{(u,v)\ {\rm early}}|\lambda(v)-\lambda(u)|
 \le\cst r\sum_{(u,v)\ {\rm early}}(v-u)=o(rR_*)=o(r').
\] Hence $\nu(U_E)\le D_E|U_E|+o(r')=o(r')$ by \eqref{eq:cap-tv}. For an index changing sign across a gap, its value divided by $n$ lies in the image of that energy interval by $N_\nu$, enlarged by $\cst(n^{-\xi}+1/n)$ at both ends. Indeed for endpoints $t_1,t_2$ of the gap,
$\min_j C(t_j)<i\le\max_j C(t_j)$ and
$|C(t_j)/n-N_\nu(\lambda(t_j))|\le\cst n^{-\xi}$. Merge the energy intervals before counting indices. By monotonicity of $N_\nu$ the number of distinct indices changing sign across any early gap is at most
\[
 n\,o(r')+\cst n N^{2\theta}(n^{-\xi}+1/n)=o(nr').
\]
Here $2\theta+\rho_{\rm out}+D_0\delta<\xi\beta$. At least $c' nr'$ distinct indices must therefore change sign on a late gap. Indeed the two sign sets on the compact retained set for any one such index are separated, so the first point of the final sign and the last preceding point of the initial sign enclose a gap. In each chosen gap continuity yields a point of equality for the actual extended path.

Use $J\asymp nr'$ such indices in Lemma~\ref{lem:cap-late}. The loss in \eqref{eq:real-low} is at most $\cst mN^{-\Delta}\le\cst n N^{\delta-\Delta}$. Since $W(0)/a_*\le rN^{2D_0\delta}$ and
$V/(nr')\le\cst r^{-1}N^{(D_0+1)\delta-\Delta}$, division by $nr'$ yields
\[
 1\le\cst\big(r N^{2D_0\delta}
             +N^{(3D_0+1)\delta-\Delta}\big)=o(1),
\]
a contradiction. Intersect over a sequence $\delta_k\downarrow0$ in $(0,1/2)$.
For $0<\delta_k<\delta_0$ and $|j|\ge1$ one has
$\ee^{-|j|^{1-\delta_k}}\le\ee^{-|j|^{1-\delta_0}}$. For any one of the countably many exponents the first lower bound of Section~\ref{sec:islands} can hold at only finitely many sites. Its failure at every sufficiently distant site yields square summability,
since for any one such $\delta_k$,
\[
 \sum_{|j|\ge J}|u(j)|^2\le 2\sum_{l\ge J}\ee^{-2l^{1-\delta_k}}
 \le 2\sum_{l\ge J}l^{-2}<\infty
\]
once $J$ is large enough that $l^{1-\delta_k}\ge\log l$ for $l\ge J$.

By the generalized solution construction and Fubini's theorem, for almost every $x$ the site-zero measure on $\{L>0\}$ is carried by eigenvalues. Apply the same assertion to $x+j\omega$ for all $j\in\Z$ by countable intersection. Indeed if $X_0$ is the conull site-zero set then
$|\T^{\mathfrak d}\setminus\bigcap_{j\in\Z}(X_0-j\omega)|\le\sum_{j\in\Z}|X_0^c|=0$,
and translation covariance gives
$\langle\delta_j,\1_A(H_x)\delta_j\rangle
=\langle\delta_0,\1_A(H_{x+j\omega})\delta_0\rangle$
for every Borel $A$. The eigenvalues of $H_x$ form a countable set by separability.
For their complement $A$ in $\{L>0\}$,
$\|\1_A(H_x)\delta_j\|^2=\mu_x^j(A)=0$ for all $j$, so
$\1_A(H_x)=0$ by density. This proves pure point spectrum there. For two square-summable solutions $u,v$ at the same energy,
the recurrence gives
$u(j+1)v(j)-v(j+1)u(j)=u(j)v(j-1)-v(j)u(j-1)$.
This constant tends to zero at either end, so the adjacent pairs
are dependent and uniqueness for the recurrence gives simplicity.
\end{proof}

\section{Signed changes of the eigenvalue count}
\label{sec:count}

To compare translated levels in the subsequent sharp-rate analysis, we
need many crossings separated in the scan parameter. We bound
the positive net change of the long count on each grid cell by
weighted contacts on short intervals, allowing a small total
error over the grid.

\paragraph{Scale hierarchy guide.}
The long interval has length \(n\), the radius of a short box is \({\ell_{\mathrm b}}\) and \(s\) controls the resolvent of the deleted matrix at the central parameter.
Use a common counting and orbit discrepancy exponent \(0<\xi<1/4\), decreasing the exponents of \eqref{eq:discr} and Lemma~\ref{lem:discrepancy} if necessary.
We work with
\begin{align*}
 &\log n\ll s\le{\ell_{\mathrm b}}^{\xi/8},\qquad
 n^{\delta_-}\le{\ell_{\mathrm b}}\le n^{\delta_+},\qquad
 n^{-a_+}\le r\le n^{-a_-},\\
 &0<a_-\le a_+\le\xi/4,\qquad
 0<\delta_-\le\delta_+\ll a_-,\qquad
 {\ell_{\mathrm b}}^{1-\xi/2}\le p_0 .
\end{align*}
Here $\log n\ll s$ means $s/\log n\to\infty$, whereas $\delta_+\ll a_-$ requires a sufficiently small fixed ratio.
The aperture \(r\) measures phase displacement and \(p_0\) controls the approximation error of the energy.
One may take \({\ell_{\mathrm b}}=p_0\).
The upper constraint on \(\delta_+\) depends only on \(a_-\) and the fixed algebraic complexity exponents in the argument.
It is independent of the resolution \(n^{-A}\) of the final grid.

The aim is to bound the net increase of the number of levels below a moving energy on each grid interval.
A long ordered level may change direction or exchange its spatial concentration with other levels.
For that reason we first compare the entire count with a sum of weighted short-box counts.
We will charge the changes of the weights only on a family of intervals of very small total length.

\subsection{The counting statement}

Fix an energy \(E\) in our compact interval with
\(0<D_E=N_\nu'(E)<\infty\).
We will remove a further Lebesgue null set of energies, independently of the initial phase.
Let \(B(t)\) be the Jacobi matrix on any integer interval of \(n\) sites with fixed real endpoint shifts of modulus at most one and phases
\[
 Y_j+\theta(t),\qquad
 Y_j=x+j\omega,\quad \theta(t)=rt d_z,\quad |d_z|\le 2,\qquad
 -1/2\le t\le 1/2 .
\]
The sampling can be \(v\) or \(v^{[M]}\) with \(M\ge n\).
Delete at most \(K\) fixed sites and denote the resulting principal submatrix by \(B^\circ(t)\), a direct sum on the remaining components.
Assume
\begin{equation}\label{count:centralgap}
 \dist(E,\spec B^\circ(0))\ge \ee^{-s}.
\end{equation}
Neither a lower bound on the lengths of these components nor a gap of \(B(0)\) is assumed.

Let \(f_0\) be holomorphic for \(|t|<3\), real on the real axis, with
\begin{align}
|f_0(0)-E|&\le\ee^{-10s},&
 \sup_{|t|<3}|f_0(t)-E|&\le\cst_f r,\notag\\
 b&=f_0'(0)/r,&
 \sup_{|t|\le1/2}|f_0'(t)/r-b|&=o(s^{-2}). \label{count:reference}
\end{align}
In applications \(b\) is positive and bounded away from zero.
For a continuous energy \(\lambda\) on a nonempty closed retained subset of \([-1/2,1/2]\) assume
\[
 |\lambda(t)-f_0(t)|\le\ee^{-c_0p_0},\qquad c_0>0 .
\]
Extend the difference \(\lambda-f_0\) by affine interpolation across gaps and constantly at the outer ends.
Adding \(f_0\) back preserves the displayed error everywhere. If \(\lambda\) is \(\cst r\)-Lipschitz on the retained set, the extension has Lipschitz constant \(O(r)\) as well.
Denote by \(N(t)\) the number of eigenvalues of \(B(t)\) strictly below the extended \(\lambda(t)\).

For each undeleted site \(j\), let \(J_j\) be the intersection of \([j-{\ell_{\mathrm b}},j+{\ell_{\mathrm b}}]\) with its component.
The short matrix \(B_j(\theta)\) uses the indicated sampling with common displacement \(\theta\).
Keep all actual boundary data at shared ends. At an artificial end add a fixed shift from \(\{-1,1\}\).
Write \(\lambda_{ji}(\theta)\) for its ordered eigenvalues and \(w_{ji}(\theta)\) for the diagonal entry at \(j\) of the corresponding orthogonal projection.
The index \(i\) ranges from \(1\) to \(m_j=|J_j|\).

\begin{prop}\label{prop:count-flow}
For Lebesgue-almost every energy as above, the following conclusions hold uniformly in the starting phase and physical interval.
One can choose the artificial shifts at zero and keep them fixed along the scan.
For any prescribed \(H>0\) and each component \(D\) of length \(d\),
\begin{equation}\label{eq:count-central}
 \sum_{j\in D}\sum_{i:\,|\lambda_{ji}(0)-E|\le Hr} w_{ji}(0)
 \le (2H D_E+o(1))dr+\cst d^{1-\xi}+o(1).
\end{equation}
In particular the right side is \((2H D_E+o(1))dr\) when \(d\asymp n\) and \(o(nr)\) when \(d=o(n)\).

For each fixed \(\eta>0\) there is \(\e>0\) such that for every fixed \(A>0\) one can translate a uniform grid of mesh \(n^{-A}\) so that the following holds on every complete grid cell \(W=[t_-,t_+]\subset[-1/2,1/2]\).
There are pairwise disjoint families \(\mathcal A_W\) of short labels at sites further than \({\ell_{\mathrm b}}\) from all component ends, with
\begin{align}
\lambda_{ji}(\theta(t_{ji}))&=f_0(t_{ji})\qquad (t_{ji}\in W),\notag\\
  f_0'(t)-\tfrac{\mathrm d}{\mathrm d t}\lambda_{ji}(\theta(t))&\ge \e r
              \qquad (|t|\le1/2),\notag\\
  w_{ji}(0)&\ge{\ell_{\mathrm b}}^{-6},\qquad |\lambda_{ji}(0)-E|\le Hr , \label{eq:count-contacts}
\end{align}
where in the last line \(H\) is any sufficiently large fixed constant depending only on the sampling and \(\cst_f\).
The levels and their projections for these labels are holomorphic on a phase polydisc of radius \({\ell_{\mathrm b}}^{-B_1}\) about the unshifted phase, with bounded projections, for a fixed \(B_1\).
There are nonnegative \(e_W\) such that
\begin{equation}\label{eq:count-grid}
 \big(N(t_+)-N(t_-)\big)_+
 \le K+\sum_{(j,i)\in\mathcal A_W}w_{ji}(0)+e_W,
 \qquad \sum_W e_W\le\eta nr .
\end{equation}
Here \(u_+=\max(u,0)\). The assertions hold for all sufficiently large \(n\) with the stated hypotheses. For uniformity in the reference one may require the last bound in \eqref{count:reference} to be at most \(s^{-2}/4\), which suffices throughout the proof.
\end{prop}

\subsection{Boundary data and small determinant intervals}

We prove Proposition~\ref{prop:count-flow} in several steps.
For a short box let \(A_j\) be the unmodified compression of \(B^\circ(0)-E\) and let \(S_j\) be the matrix whose columns are the coordinate unit vectors of its artificial endpoints. Thus \(S_j^*\) restricts to those endpoints.
The compression retains all physical endpoint shifts.
For $u$ extended by zero within its component, the exterior part of
$(B^\circ(0)-E)u$ consists exactly of the artificial endpoint entries
transported across distinct unit bonds. Thus \eqref{count:centralgap} gives
\[
 \|A_j u\|^2+\|S_j^*u\|^2
 =\|(B^\circ(0)-E)u\|^2\ge\ee^{-2s}\|u\|^2 .
\]
When there is no artificial endpoint the gap is already sufficient.
Otherwise write \(S=S_j\) and \(G=(A_j+\ci SS^*)^{-1}\).
Indeed $(A_j+\ci SS^*)u=0$ implies $S^*u=0$ by the imaginary part of the quadratic form. Then $A_j u=0$ and the lower bound forces $u=0$. The matrix is square, so $G$ exists.
For $u=Gv_1$, $\|S^*u\|^2=\Im\langle u,v_1\rangle$ with the
inner product linear in the second variable. Since $\|S\|=1$,
\[
 \ee^{-2s}\|u\|^2\le\|v_1-\ci SS^*u\|^2+\|S^*u\|^2
 \le2\|v_1\|^2+3\|u\|\|v_1\| .
\]
For $\|u\|\ge\|v_1\|>0$ divide by $\|u\|$, obtaining
$\|G\|\le5\ee^{2s}$ together with the complementary case.
For \(v_1=Sv_2\), putting $a=S^*GSv_2$, the same identity gives
$\|a\|^2=\Im\langle a,v_2\rangle\le\|a\|\|v_2\|$, hence $\|S^*GS\|\le1$.

For a diagonal sign matrix \(\Delta\) consider
\(M_\Delta=1+(\Delta-\ci)S^*GS\).
Its determinant is affine in each of at most two signs and equals one at \(\Delta=\ci\,1\).
With $k\le2$ signs, since $|(1+\ci\delta_\ell)/2|=2^{-1/2}$ and there are $2^k$ choices of $\delta\in\{-1,1\}^k$, multilinear interpolation gives
\[
 1=\left|\sum_{\delta\in\{-1,1\}^k}
 \det M_{\operatorname{diag}\delta}
 \prod_{\ell=1}^k\frac{1+\ci\delta_\ell}2\right|
 \le 2^k\cdot 2^{-k/2}\max_\Delta|\det M_\Delta|
 =2^{k/2}\max_\Delta|\det M_\Delta|.
\]
At a maximizing choice, $|\det M_\Delta|\ge 2^{-k/2}\ge 1/2$ and $\|M_\Delta\|\le 1+|\pm1-\ci|\,\|S^*GS\|\le 1+\sqrt2$. Writing $s_1\ge\cdots\ge s_k>0$ for its singular values, we have $s_1\ge2^{-1/2}$ if $k=1$ and $s_1s_2=|\det M_\Delta|\ge1/2$ if $k=2$, so $\|M_\Delta^{-1}\|=s_k^{-1}\le 2(1+\sqrt2)$. Thus the finite-rank inverse formula and the
bound $\|G\|+\cst\|G\|^2\le\cst'\ee^{4s}$ yield
\[
 (A_j+S\Delta S^*)^{-1}
   =G-GS M_\Delta^{-1}(\Delta-\ci) S^*G,\qquad
 \|(B_j(0)-E)^{-1}\|\le \cst\ee^{4s}.
\]
Thus all interior boxes use one of four fixed profiles.

Let
\[
 D_j(t)=\det(B_j(\theta(t))-f_0(t)),\qquad
 Q_{\ell_{\mathrm b}}={\ell_{\mathrm b}}^{1-3\xi/4},\qquad
 d_{\ell_{\mathrm b}}=\min(c_0 p_0/10,{\ell_{\mathrm b}}^{1-\xi/2}).
\]
In particular \(d_{\ell_{\mathrm b}}/Q_{\ell_{\mathrm b}}\ge c{\ell_{\mathrm b}}^{\xi/4}\) and \(d_{\ell_{\mathrm b}}=o({\ell_{\mathrm b}})\).
We have
\begin{equation}\label{count:det}
 \log|D_j(0)|\ge m_j L(E)-\cst Q_{\ell_{\mathrm b}},\qquad
 \sup_{|t|<3}\log|D_j(t)|\le m_j L(E)+\cst Q_{\ell_{\mathrm b}} .
\end{equation}
Clip the real logarithm at $\ee^{-6s}$ about $E$.
For each level $\mu$ the inverse estimate gives
$|\mu-E|\ge c\ee^{-4s}>\ee^{-6s}$ and
\[
 \left|\log\frac{|\mu-f_0(0)|}{|\mu-E|}\right|
 \le 2\frac{|f_0(0)-E|}{|\mu-E|}\le \cst\ee^{-6s}.
\]
The discrepancy in Lemma~\ref{lem:discrepancy} times the variation
of the clipped logarithm costs
$O(\ell_{\mathrm b}^{1-\xi}s)=O(\ell_{\mathrm b}^{1-7\xi/8})$,
while clipping only increases the integral in \eqref{eq:thouless}.
For the upper estimate each ordered singular value is at most the corresponding one at zero and energy \(E\) plus \(\cst r\).
The test \(\log(|y-E|+\cst r)\) has variation \(O(\log(2/r))\) on the spectral range.
Put $a=\cst r$ and $d=|y-E|$. The density bound and layer integration give
\[
 \int_{d\le a}\log(1+a/d)\dd\nu
 \le \nu(d\le a)\log 2+\int_0^\infty\nu(d<a\ee^{-t})\dd t
 \le\cst_E a .
\]
On $2^ja<d\le2^{j+1}a$, $j\ge0$, the inequality $\log(1+u)\le u$ yields
\[
 \int_{2^ja<d\le2^{j+1}a}\log(1+a/d)\dd\nu
 \le 2^{-j}\nu(d\le2^{j+1}a)
 \le 2^{-j}\cdot\cst_E 2^{j+1}a=2\cst_E a.
\]
By boundedness of $\operatorname{supp}\nu$, only $O(\log(2/a))$ annuli are nonempty, giving a total increase over $L(E)$ of $\cst_E a+O_E(a\log(2/a))=O_E(r\log(2/r))$.
The errors are bounded by
\[
 \cst_E({\ell_{\mathrm b}}^{1-\xi}+{\ell_{\mathrm b}} r)\log(2/r)=O(Q_{\ell_{\mathrm b}}).
\]
Indeed after division by $Q_{\ell_{\mathrm b}}$ the two terms are
$O((\ell_{\mathrm b}^{-\xi/4}+n^{-a_-+3\xi\delta_+/4})\log n)=o(1)$.
The upper bound by singular values applies to every subinterval of length \(m\le 3{\ell_{\mathrm b}}\), with \(mL(E)\) as the main term and with any tested energy within \(O(r)\) of \(E\).
All estimates hold for \(m=1\) and for the empty determinant with value one.
For the allowed Fourier truncation the real and complex norms of the omitted tail are \(O(\ee^{-c M^2})\) on a fixed smaller strip.

Every real failure of
\begin{equation}\label{count:test}
 |D_j(t)|\ge\exp\big(m_jL(E)-d_{\ell_{\mathrm b}}\big)
\end{equation}
lies in a union of \(O(Q_{\ell_{\mathrm b}})\) intervals of length
\(\le\cst\exp(-c d_{\ell_{\mathrm b}}/Q_{\ell_{\mathrm b}})\).
Indeed divide the determinant by the exponential of the upper bound in \eqref{count:det}.
For the resulting $F$ and a zero-free circle of radius
$5/2<R<3$, Jensen's formula gives, with multiplicity,
\[
 \#\{a:F(a)=0,\ |a|\le2\}\log(5/4)
 \le\sum_{|a|<R}\log(R/|a|)\le-\log|F(0)|\le\cst Q_{\ell_{\mathrm b}}.
\]
Choose $3/2<R_1<2$ avoiding the zero radii. Divide by all the
Blaschke factors $b_a(t)=R_1(t-a)/(R_1^2-\bar a t)$ for $|a|<R_1$.
The quotient extends without zeros, has modulus at most one by
the maximum principle and has negative log modulus at zero at most
$-\log|F(0)|$. By Harnack's inequality on $|t|<R_1$ (with $(R_1+|t|)/(R_1-|t|)\le5$ for $|t|\le1/2$), its negative log modulus on the segment is $O(Q_{\ell_{\mathrm b}})$. Since $3/2<R_1<2$ and $|a|<R_1$ give $|R_1^2-\bar a t|\le R_1(R_1+1)<3R_1$ for $|t|\le1$, we have $|b_a(t)|=R_1|t-a|/|R_1^2-\bar a t|\ge|t-a|/3$ there,
failure of \eqref{count:test} implies
\[
 d_{\ell_{\mathrm b}}-\cst Q_{\ell_{\mathrm b}}
 \le\sum_{|a|<R_1}\log\frac3{|t-a|}.
\]
Thus some summand is at least $c d_{\ell_{\mathrm b}}/Q_{\ell_{\mathrm b}}$,
giving the claimed intervals.

Take slightly enlarged open intervals covering all these failures and merge overlapping intervals across all \(j\).
Their number is polynomial in \(n\) and their total length is at most
\(\ee^{-2{\ell_{\mathrm b}}^{a_1}}\) for any fixed \(0<a_1<\xi/4\), once \(n\) is sufficiently large.
Indeed their total length is bounded by
$\cst nQ_{\ell_{\mathrm b}}\exp(-c{\ell_{\mathrm b}}^{\xi/4})$
and $\log n=O(\log\ell_{\mathrm b})$.
The union refers only to the short determinant tests and imposes no condition on how the original retained set was constructed.

\subsection{Comparing spectral projections, including distant energies}

At every point passing \eqref{count:test} for all \(j\), write \(N^\circ(t)\) for the count of the direct sum strictly below \(\lambda(t)\).
We claim
\begin{equation}\label{count:fermi}
 N^\circ(t)=\sum_{j,i}w_{ji}(\theta(t))
       \1_{\lambda_{ji}(\theta(t))<f_0(t)}
                 +O(n\ee^{-c{\ell_{\mathrm b}}}).
\end{equation}
There is no direct-sum level equal to \(\lambda(t)\) at such a point.

In fact for every real \(u\) with \(|u-f_0(t)|\le2\ee^{-3d_{\ell_{\mathrm b}}}\) the lower determinant bound persists with factor \(1/2\).
Differentiate the determinant with respect to energy. Each of the \(m_j\) diagonal cofactors is a product of two complementary subinterval determinants. Their upper bounds following \eqref{count:det} cost \(2\cst Q_{\ell_{\mathrm b}}=o(d_{\ell_{\mathrm b}})\) in the logarithm beyond the main term. Writing $D(u)=\det(B_j(\theta(t))-u)$, the mean value theorem gives
\[
 \frac{|D(u)-D_j(t)|}{|D_j(t)|}
 \le 2m_j\exp(-2d_{\ell_{\mathrm b}}-L(E)+2\cst Q_{\ell_{\mathrm b}})
 =o(1),
\]
which also excludes short levels.
At each artificial end \(k\) of \(J_j\), Cramer's rule yields
\begin{equation}\label{count:offdiag}
 \big|(B_j(\theta(t))-u-\ci y)^{-1}_{jk}\big|
 \le\ee^{-c{\ell_{\mathrm b}}}\qquad(|y|\le y_0)
\end{equation}
for a fixed small \(y_0>0\).
Indeed the denominator in modulus increases with \(|y|\) and the complementary determinants in the numerator have total length at most \(m_j-{\ell_{\mathrm b}}-1\).
The error in the upper estimate increases by at most \(\cst_E{\ell_{\mathrm b}} y_0\log(2/y_0)\) in the logarithm by the singular-value argument with \(r+y_0\) in place of \(r\).
Choose \(y_0\) so small that this loss is less than \({\ell_{\mathrm b}} L(E)/4\).
Hence the log modulus of the entry is at most
$-(\ell_{\mathrm b}+1)L(E)+\ell_{\mathrm b}L(E)/4+d_{\ell_{\mathrm b}}+
O(Q_{\ell_{\mathrm b}})$.
If $u$ were a direct-sum level, restrict its eigenvector $v$ at a
site $j$ of largest modulus to $J_j$. A missing bond at $k$ and
the artificial sign $\delta_k$ give a source of size
$|\delta_kv(k)-v(k_{\rm out})|\le2\|v\|_\infty$.
Thus $|v(j)|\le4\ee^{-c\ell_{\mathrm b}}\|v\|_\infty$ by
\eqref{count:offdiag}, a contradiction. Without artificial ends
the local exclusion suffices.

Since $|\lambda(t)-f_0(t)|\le\ee^{-10d_{\ell_{\mathrm b}}}$,
the direct-sum resolvent $R$ at $\lambda(t)+\ci y$ has norm at most
$\ee^{3d_{\ell_{\mathrm b}}}$. Denote the corresponding short
resolvent by $G_j$. Restricting $R\delta_j$ to $J_j$ gives
\[
 R_{jj}-(G_j)_{jj}
 =\sum_{k\ {\rm artificial}}(G_j)_{jk}
     \big(\delta_k R_{kj}-R_{k_{\rm out},j}\big).
\]
By \eqref{count:offdiag} the modulus is at most
$4\ee^{3d_{\ell_{\mathrm b}}-c\ell_{\mathrm b}}$ for $|y|\le y_0$.
For $|y|\ge y_0$ the bound is $\cst\ee^{-c'\ell_{\mathrm b}}/y^2$.
Indeed, for $D_{ll}=\exp(-c'|l-j|)$, the operator $W=DB_jD^{-1}-B_j$ is supported on the two adjacent off-diagonals with $|W_{l,l\pm1}|=|\ee^{c'(|l\pm1-j|-|l-j|)}-1|\le\ee^{c'}-1$. Both the maximum row sum and maximum column sum are at most $2(\ee^{c'}-1)$, so choosing $c'>0$ with $2(\ee^{c'}-1)<y_0/2$ gives $\|W\|<y_0/2$ by Schur's test. Since $\|(B_j-\lambda(t)-\ci y)^{-1}\|\le1/|y|$, a Neumann series gives
\[
 \ee^{c'\ell_{\mathrm b}}|(G_j)_{jk}|
 =|(DG_jD^{-1})_{jk}|
 \le\|DG_jD^{-1}\|
 \le\frac{1/|y|}{1-\|W\|/|y|}
 \le\frac{1/|y|}{1-y_0/(2|y|)}\le\frac2{|y|}.
\]
The direct-sum norm is at most $1/|y|$.
The spectral theorem and
\[
 \1_{u<0}=\tfrac12-\frac1\pi\int_0^\infty
          \operatorname{Re}(u-\ci y)^{-1}\dd y
 \qquad (u\in\R\setminus\{0\})
\]
yield \eqref{count:fermi}, since the short indicators at \(f_0(t)\) and \(\lambda(t)\) coincide.
Indeed the integral equals $\operatorname{sgn}(u)\pi/2$ by $y=|u|v$,
and the integrated resolvent difference is bounded by
$\cst(y_0\ee^{3d_{\ell_{\mathrm b}}-c\ell_{\mathrm b}}+
\ee^{-c'\ell_{\mathrm b}}/y_0)$ per site.
All the conclusions hold separately on any component, with \(d\) in place of \(n\) in the error.

We next prove \eqref{eq:count-central} and a bound for thinner windows.
For \(s^{-2}\le w\le1\) choose bracketing energies \(u_\pm\), one on either side of \(E\), at distances between
\((H+{\ell_{\mathrm b}}^{-1})wr\) and \((H+2{\ell_{\mathrm b}}^{-1})wr\).
We may require that each avoids every short level at zero by
\(\tau_0=wr/(20n{\ell_{\mathrm b}}^2)\), since the forbidden length is at most
$6n\ell_{\mathrm b}\tau_0=3wr/(10\ell_{\mathrm b})<wr/\ell_{\mathrm b}$.
For these test energies at zero all short determinants satisfy the lower bound in \eqref{count:test} with \(o(d_{\ell_{\mathrm b}})\) in place of \(d_{\ell_{\mathrm b}}\).
Indeed clip the log about \(u_\pm\) at \(\tau_0\).
The discrepancy costs \(O({\ell_{\mathrm b}}^{1-\xi}\log(2/\tau_0))\).
To bound the loss relative to the Thouless integral put $a=(H+2)wr$.
On $|y-E|\le 2a$, since $|u_\pm-E|\le a$, we have $|y-u_\pm|\le 3a$, so the positive part is at most $\log(3a/\tau_0)$. On $|y-E|>2a$, $|y-u_\pm|>|y-E|/2$ and $\log(|y-u_\pm|/|y-E|)\le\log(1+a/|y-u_\pm|)\le 2a/|y-E|$. Thus the integrated loss is bounded by
\[
 \begin{aligned}
 &\cst_E a\log(3a/\tau_0)
 +\sum_{j\ge1}2^{1-j}\nu(2^j a<|y-E|\le 2^{j+1}a)\\
 &\qquad\le\cst_E a\log(3a/\tau_0)+O_E(a\log(2/a))
 \le\cst_{E,H}wr\log(2/\tau_0).
 \end{aligned}
\]
With $\log(2/\tau_0)=O(\log n)$ the discrepancy and the loss
multiplied by length sum to $o(d_{\ell_{\mathrm b}})$.
Hence the weighted count in the window is bounded by the difference
of the two short counts at $u_\pm$. The projection comparison at
these energies and the discrepancy on $D$ yield
\begin{equation}\label{count:thin}
 \sum_{j\in D}\sum_{|\lambda_{ji}(0)-E|\le Hwr} w_{ji}(0)
 \le (2H D_E+o(1))dwr+\cst d^{1-\xi}+O(d\ee^{-c{\ell_{\mathrm b}}}).
\end{equation}
The derivative of \(N_\nu\) at \(E\) suffices uniformly in the indicated \(w\), since both displacements are \(O_H(wr)\).
Taking \(w=1\) proves \eqref{eq:count-central}.
Summing over the at most \(K+1\) components yields the bound
\(O_{E,H,K}(nwr+n^{1-\xi})\).

\subsection{Exceptional phases and the cost of their variation}

Call \(j\) active if \(|\lambda_{ji}(0)-E|\le Hr\) for at least one \(i\), where \(H\) exceeds \(\cst_f\) plus twice a common Lipschitz constant of the sampling plus two.
By Weyl's inequality an inactive box has no level within \(r\) of \(f_0(t)\) anywhere on the segment.
We call all sites within distance \({\ell_{\mathrm b}}\) of component ends exceptional. There are \(O_K({\ell_{\mathrm b}})\) such sites.
For the interior sites use the four fixed profiles with Fourier cutoff \({\ell_{\mathrm b}}^2\).
Lemma~\ref{jet:relative} supplies a common exceptional phase set \(Z_{\ell_{\mathrm b}}\) of measure at most \({\ell_{\mathrm b}}^{-30}\).
By its proof \(Z_{\ell_{\mathrm b}}\) can be taken to be a union of polynomially many tests of signs of real trigonometric polynomials of polynomial degree in \({\ell_{\mathrm b}}\), obtained by squaring the coefficient derivative inequalities.
A site with \(Y_j\in Z_{\ell_{\mathrm b}}\) is also exceptional.

At all remaining sites the eigenvalues and projections extend holomorphically to a complex phase polydisc of radius \({\ell_{\mathrm b}}^{-B_1}\) with projections of norm at most two. We justify passage from the cutoff to the sampling used here.
Every real Jacobi matrix of length at most \(3{\ell_{\mathrm b}}\) and uniformly bounded coefficients with unit hopping has gaps at least \(\ee^{-\cst{\ell_{\mathrm b}}}\).
Indeed the solution initialized by \(u_0=0,u_1=1\) has norm at least one on the interval starting at site one. On the fixed spectral range differentiation of a product of $k$ transfer matrices costs at most $kC^{k-1}$ for a uniform one-step bound $C$. Putting $\hat u(E)=u(E)/\|u(E)\|$, orthogonality gives $\|\hat u(\lambda_i)-\hat u(\lambda_l)\|=\sqrt2$, while $\|\partial_E\hat u\|=\|(I-\hat u\hat u^*)\partial_E u\|/\|u\|\le\|\partial_E u\|/\|u\|$. The mean value inequality therefore gives
\[
 \|\partial_E u\|\le\sqrt{m_j}\,m_jC^{m_j}\le\ee^{\cst\ell_{\mathrm b}},
 \qquad
 \sqrt2\le |\lambda_i-\lambda_l|\sup_E \frac{2\|\partial_E u\|}{\|u\|}
 \quad(i\ne l).
\]
The relative bounds for pair differences preserve half this separation on the complex polydisc for the cutoff matrix.
On a circle of radius $q=\ee^{-\cst'\ell_{\mathrm b}}$ around one
root, with $\cst'$ larger than the gap exponent, the cutoff resolvent
$R$ has norm at most $2m_j/q$ by spectral expansion. The Fourier
perturbation $V$ has norm $O(\ee^{-c\ell_{\mathrm b}^2})$, so the
Riesz projections obey
\[
 \|RV\|=o(1),\qquad
 \|\Pi_{\rm new}-\Pi_{\rm old}\|\le2q\sup\|R\|^2\|V\|
 \le \cst m_j^2q^{-1}\ee^{-c\ell_{\mathrm b}^2}=o(1).
\]
The contours can be fixed locally. Each retains rank one throughout
the perturbation, giving simple holomorphic labels and the asserted
projection bound since the cutoff relative estimate gives norm at
most $11/10$.
In particular Cauchy's estimate for the bounded projections and the Hellmann--Feynman derivative of a simple eigenvalue yields
\begin{equation}\label{count:smooth}
 \frac{|L_{ji}'(t)-L_{ji}'(0)|}{r}
     +|W_{ji}'(t)|\le \cst r{\ell_{\mathrm b}}^{B_1},
\end{equation}
where \(L_{ji}(t)=\lambda_{ji}(\theta(t))\) and \(W_{ji}(t)=w_{ji}(\theta(t))\).
Indeed the phase derivative is a trace against a bounded rank-one
projection and hence bounded. On the inner half-polydisc, Cauchy's
estimate costs $O(\ell_{\mathrm b}^{B_1})$ for one more phase derivative
of the level or one phase derivative of the projection. Since
$\|\theta'(t)\|\le2r$, this gives $|L_{ji}''|\le\cst r^2\ell_{\mathrm b}^{B_1}$
and $|W_{ji}'|\le\cst r\ell_{\mathrm b}^{B_1}$. We require
$r\ell_{\mathrm b}^{B_1+20}=o(1)$.

For Lebesgue-almost every \(E\) the following bounds hold for all sufficiently large \(n\):
\begin{align}
\#\{j:\ j\text{ active and exceptional}\}&\le \cst_K nr{\ell_{\mathrm b}}^{-20},\notag\\
 \#\{(j,i):|\lambda_{ji}(0)-E|\le Hr\}&\le \cst_K nr{\ell_{\mathrm b}}^4 . \label{count:active}
\end{align}
Here is the measure and orbit argument, which does not condition on the choice of a level or an endpoint profile.
For dyadic \(r_1\) let \(V_{\ell_{\mathrm b}}(E,r_1)\) be the set of phases where one of the truncated profiles has a level within \(2Hr_1\) of \(E\).
For each phase the energy set is covered by at most
$4\cdot3\ell_{\mathrm b}$ intervals of length $4Hr_1$.
Tonelli's theorem, first on $Z_{\ell_{\mathrm b}}$ and then on the torus, gives
\begin{align*}
 \int |V_{\ell_{\mathrm b}}(E,r_1)\cap Z_{\ell_{\mathrm b}}|\dd E&\le\cst_H r_1{\ell_{\mathrm b}}^{-29},\\
 \int |V_{\ell_{\mathrm b}}(E,r_1)|\dd E&\le\cst_H r_1{\ell_{\mathrm b}} .
\end{align*}
By Markov's inequality and Borel--Cantelli the two volumes are eventually at most \(r_1{\ell_{\mathrm b}}^{-21}\) and \(r_1{\ell_{\mathrm b}}^3\), respectively, for every integer \({\ell_{\mathrm b}}\) and all dyadic \(r_1\in[{\ell_{\mathrm b}}^{-P_1},1]\) for each fixed \(P_1\).
Indeed the exceptional measures sum as \(O_H(({\ell_{\mathrm b}}^{-8}+{\ell_{\mathrm b}}^{-2})\log{\ell_{\mathrm b}})\) per \({\ell_{\mathrm b}}\), with constant depending on \(P_1\).
We can take a countable intersection over positive integers \(P_1,H\).
Choose \(P_1>a_+/\delta_-+1\) and round \(r\) up to a dyadic \(r_1\), absorbing the Fourier error.

The normalized discrepancy of both phase sets on the full length-\(n\) orbit is \(O({\ell_{\mathrm b}}^{B_2}n^{-\xi})\) for a fixed \(B_2\).
To verify this, reduce \(\xi\) at the outset so that the exponent in \eqref{eq:discr} is at least \((\mathfrak d+2)\xi\), then use a grid of \(\lceil n^\xi\rceil\) divisions per coordinate.
The determinant equations at \(E\pm2Hr_1\) and the polynomial tests defining \(Z_{\ell_{\mathrm b}}\) have total degrees bounded by a power of \({\ell_{\mathrm b}}\).
If a determinant is identically zero, the corresponding endpoint belongs to the closed test window at every phase.
Ignore constant sign tests.
Away from the remaining zero sets each test is constant on a cell by continuity of the ordered roots.
The boundary-cell estimate in the proof of Lemma~\ref{lem:quad} gives volume \(O({\ell_{\mathrm b}}^{B_2}n^{-\xi})\) and the sum of the box discrepancies is \(O(n^{\mathfrak d\xi}n^{-(\mathfrak d+2)\xi})=O(n^{-2\xi})\).
Choose \(\delta_+\) sufficiently small that
\[
 {\ell_{\mathrm b}}^{B_2+21}n^{-\xi}=o(r),\qquad
 {\ell_{\mathrm b}}^{21}=o(nr).
\]
In fact the exceptional active count and the total number of active
sites are at most, respectively,
\begin{align*}
 &\cst_K\big(\ell_{\mathrm b}+nr\ell_{\mathrm b}^{-21}
           +\ell_{\mathrm b}^{B_2}n^{1-\xi}\big)\le\cst_K' nr\ell_{\mathrm b}^{-20},\\
 &\cst_K\big(\ell_{\mathrm b}+nr\ell_{\mathrm b}^{3}
           +\ell_{\mathrm b}^{B_2}n^{1-\xi}\big)\le\cst_K' nr\ell_{\mathrm b}^3 .
\end{align*}
Multiplying the latter by $3\ell_{\mathrm b}$ proves the second
bound in \eqref{count:active}.
For example, after fixing $B_1,B_2$ the constraints above follow from
\[
 \delta_+<\min\left\{\frac{a_-}{B_1+20},
       \frac{\xi-a_+}{B_2+21},\frac{1-a_+}{21}\right\}.
\]
Shrinking $\delta_-$ together with $\delta_+$ changes the required
integer $P_1$, already covered by the countable intersection.
In particular neither the grid exponent nor the selected signs
enlarge the exceptional set.
The estimate uses every original site before deletion, so its constants have no dependence on the lengths of individual components.

Consider any disjoint collection of the merged intervals inside the real segment whose endpoints pass the tests.
At one active exceptional site the sum of absolute increments of
\[
 \sum_i W_{ji}(t)\1_{L_{ji}(t)<f_0(t)}
\]
over this collection is \(O({\ell_{\mathrm b}}^{10})\).
First, the sum of the indicator changes costs at most \(O({\ell_{\mathrm b}} Q_{\ell_{\mathrm b}})\) by the zero count for \(D_j\) after \eqref{count:test}. The endpoints are never zeros.
For the weight changes we cannot assume a regular branch on a polynomial disc.
Instead Taylor approximate the entries in \(t\) by real polynomials of degree \({\ell_{\mathrm b}}^2\), preserving the unit hopping.
On $|t|\le1/2$ the Taylor tail is bounded by
$\cst\sum_{j>\ell_{\mathrm b}^2}4^{-j}=O(\ee^{-c\ell_{\mathrm b}^2})$
using $|t|=2$ for Cauchy's estimate. Taking the real gap divided by
three as contour radius gives projection error
$O(\ee^{\cst\ell_{\mathrm b}-c\ell_{\mathrm b}^2})$.
Even $n^C$ times this error tends to zero for fixed $C$, since
$\ell_{\mathrm b}\ge n^{\delta_-}$.

For the polynomial pencil write \(P(t,u)\) for the characteristic polynomial \(\det(u-B_j)\) and \(Q_1(t,u)\) for the diagonal cofactor at \(j\).
On a simple root $u(t)$ the weight is $Q_1/P_u$ by the adjugate formula.
Using $u'=-P_t/P_u$ and multiplying the total derivative by $P_u^3$,
we find that stationary points obey
\begin{align*}
 P&=0,\\
 (Q_{1,t}P_u-Q_1P_{ut})P_u
    -(Q_{1,u}P_u-Q_1P_{uu})P_t&=0.
\end{align*}
Both degrees are \(O({\ell_{\mathrm b}}^3)\).
A given real branch stays on one irreducible factor of \(P\) since it cannot meet another factor at a simple root.
If its factor divides the second polynomial the weight is constant.
Otherwise B\'ezout's theorem gives $O(\ell_{\mathrm b}^6)$ stationary
points. On each intervening monotonicity interval the variation of a
weight is at most one, so
\[
 \sum_{i=1}^{m_j}\operatorname{Var}(W^{\rm poly}_{ji})
 \le3\ell_{\mathrm b}(1+\cst\ell_{\mathrm b}^6)=O(\ell_{\mathrm b}^7)
\]
for the polynomial pencil. This proves the exceptional-site bound.
By \eqref{count:active} the total cost is
$O_K(nr\ell_{\mathrm b}^{-20}\ell_{\mathrm b}^{10})=o(nr)$.

At an inactive site the occupied projection has derivative of norm at most \(\cst{\ell_{\mathrm b}}\).
Indeed let $P$ be that projection, $p_i$ the occupation indicators.
Differentiating $P^2=P$ and $B_jP=PB_j$ in an instantaneous eigenbasis yields
\[
 (p_i+p_l-1)P'_{il}=0,\qquad
 (L_{ji}-L_{jl})P'_{il}=(p_i-p_l)(B_j')_{il}.
\]
For unequal occupancy the gap is at least $2r$, so
$\|P'\|\le m_j\max|P'_{il}|\le m_j\|B_j'\|/(2r)=O(\ell_{\mathrm b})$.
Thus the sum of absolute increments over all inactive sites costs only
\(O(n{\ell_{\mathrm b}}\ee^{-2{\ell_{\mathrm b}}^{a_1}})\).

\subsection{Grazing levels and the net grid increments}

It remains to estimate the contribution to \eqref{count:fermi} from active nonexceptional sites.
For a merged interval \(I=[u,v]\) use the two passing endpoints, writing the closure when necessary.
For one label write $P_{ji}=\1_{L_{ji}<f_0}$. We decompose its increment as
\[
 W_{ji}(v)P_{ji}(v)-W_{ji}(u)P_{ji}(u)=(W_{ji}(v)-W_{ji}(u))P_{ji}(v)+W_{ji}(u)(P_{ji}(v)-P_{ji}(u)).
\]
The first term is controlled by the length of $I$, while the second is present only when the indicator changes.
Summed over all labels and all merged intervals the first contributions cost
\(O(n{\ell_{\mathrm b}}^{B_1+1}r\ee^{-2{\ell_{\mathrm b}}^{a_1}})\)
by \eqref{count:smooth}.
For the second contributions replace the initial weight by \(W_{ji}(0)\), at a cost \(O(r{\ell_{\mathrm b}}^{B_1})\) per indicator change.
Each label at an active nonexceptional site has at most \(O(s)\) changes.
In fact \(L_{ji}-f_0\) is holomorphic and bounded on \(|t|<2\), while its modulus at zero is at least \(\ee^{-5s}/2\) by the short inverse bound and \eqref{count:reference}.
A Jensen circle of radius between $1$ and $3/2$ avoiding zeros gives
$\#\{t:|t|\le1/2,\ L_{ji}(t)=f_0(t)\}\log2\le5s+O(1)$.
By \eqref{count:active} the aggregate replacement error is \(O(nr{\ell_{\mathrm b}}^4 s r{\ell_{\mathrm b}}^{B_1})=o(nr)\).
Freezing the weight only in the increment avoids an error proportional to the number of grid cells.

For $|L_{ji}'(0)/r-b|\le 2s^{-2}$ a change gives a zero $t_0$ of
$L_{ji}-f_0$. By \eqref{count:reference} and \eqref{count:smooth},
\[
 |L_{ji}(0)-E|
 \le \ee^{-10s}+|t_0|r(2s^{-2}+s^{-2}/4+\cst r\ell_{\mathrm b}^{B_1})
 \le4rs^{-2},
\]
since $s/\log n\to\infty$ and $s^2r\ell_{\mathrm b}^{B_1}=o(1)$.
Their total weighted contribution in absolute value, allowing all \(O(s)\) changes, is at most
\[
 \cst_K s\big(nrs^{-2}+n^{1-\xi}\big)=o(nr)
\]
by \eqref{count:thin}. Indeed division by $nr$ leaves $O_K(s^{-1}+s n^{-\xi}/r)$, which tends to zero since $s\le\ell_{\mathrm b}^{\xi/8}$ and $r\ge n^{-\xi/4}$.
For every remaining label the relative derivative varies from
$L_{ji}'(0)-rb$ by at most $r(s^{-2}/4+o(s^{-2}))$,
so it has constant strict sign and permits at most one change.
Among them those with \(|L_{ji}'(0)/r-b|\le 2\e\) and a change have \(|L_{ji}(0)-E|\le4\e r\) for large \(n\).
Another application of \eqref{count:thin} bounds their total weight by
\(\cst_{E,K}\e nr+o(nr)\).
The constant is independent of small fixed \(\e\) since \eqref{count:thin} uses \(H=4\) and \(w=\e\).
Labels of weight \(W_{ji}(0)<{\ell_{\mathrm b}}^{-6}\) cost \(O_K(nr{\ell_{\mathrm b}}^{-2})\) by \eqref{count:active}.
For retained labels \eqref{count:smooth} gives uniformly
$|W_{ji}(t)-W_{ji}(0)|/W_{ji}(0)\le\cst r\ell_{\mathrm b}^{B_1+6}=o(1)$.

We may now drop all negative indicator increments for an upper bound.
For each merged interval \(I=[u,v]\) with passing endpoints the endpoint estimates together with \eqref{count:fermi} yield
\begin{equation}\label{count:micro}
 \big(N^\circ(v)-N^\circ(u)\big)_+
 \le\sum_{(j,i)\in\mathcal A_I}w_{ji}(0)+e_I,\qquad
 \sum_I e_I\le \cst_{E,K}\e nr+o(nr),
\end{equation}
where \(e_I\ge0\).
Each surviving positive increment has $f_0'-L_{ji}'\ge r(2\e-o(1))\ge\e r$ and gives a unique contact in \(I\) satisfying \eqref{eq:count-contacts}, so the \(\mathcal A_I\) are pairwise disjoint.
There are only polynomially many endpoint comparisons, hence their exponential errors are absorbed.

For the mesh $q=n^{-A}$ the excluded shifts in $[0,q)$ have measure at most
\[
 \sum_I\sum_{k\in\Z}|(I-kq)\cap[0,q)|
 =\sum_I |I|\le\ee^{-2\ell_{\mathrm b}^{a_1}}=o(q)
\]
since $A\log n=o(\ell_{\mathrm b}^{a_1})$.
Fix any remaining shift avoiding the interval closures.
On a complete cell \(W\), the direct-sum count is constant between merged intervals by the spectral exclusion proved with \eqref{count:fermi} and continuity of the extended threshold.
Cauchy interlacing gives \(0\le N-N^\circ\le K\) at both grid endpoints.
Consequently
\[
 \big(N(t_+)-N(t_-)\big)_+
 \le K+\sum_{I\subset W}\big(N^\circ(\sup I)-N^\circ(\inf I)\big)_+ .
\]
Indeed the difference of the two endpoint corrections $N-N^\circ$ is at most $K$, even if the cell contains many merged intervals. Thus the interlacing cost is paid once per grid cell.
Apply \eqref{count:micro}, take \(\mathcal A_W=\bigcup_{I\subset W}\mathcal A_I\), \(e_W=\sum_{I\subset W}e_I\) and then choose \(\e\) small enough for the prescribed \(\eta\).
This proves \eqref{eq:count-grid} and completes the proof of Proposition~\ref{prop:count-flow}.

For clarity, on any component of length \(d=o(n)\) the sum of the retained weights over the entire grid is \(o(nr)\) by \eqref{eq:count-central} and disjointness of the families.
The discarded contributions on that component also sum to \(o(nr)\).
For the levels of intermediate speed use \eqref{count:thin} on the component, since $(dr+d^{1-\xi})/(nr)\le d/n+n^{-\xi+a_+}=o(1)$ even for fixed \(\e\). All other discarded errors were \(o(nr)\) on the full interval.
Applying the direct-sum calculation on that component alone before interlacing therefore bounds the sum of its positive net grid increments by \(o(nr)\).
No factor counting grid cells occurs in this conclusion.

\section{Geometry of translated level contacts in arbitrary dimension}

The bound \eqref{eq:count-grid} still permits many short labels to contribute in one cell. To limit this multiplicity we associate the labels with translates of smooth local energy functions. We first recover these functions from centered eigenvectors and then use their tangential Hessians to distinguish nearby contacts.

\paragraph{Scale hierarchy guide.}
A scan has phase displacement $rt(d+\mathsf{B}z)$, where $d$ is a unit vector,
$\mathsf{B}$ is an isometry from $\R^{\mathfrak d-1}$ onto $d^\perp$,
$z$ ranges over a small fixed ball and $t$ belongs to a fixed compact
subinterval of $(0,1/2)$.  For $n$ consecutive translates we use
\[
 1\ll m\asymp n^{\eta_{\rm loc}}\ll n,\qquad
 \ee^{-n^{c_{\rm loc}}}\ll r n^{-A}\ll r\ll m^{-B}\ll 1 .
\]
The requirement $r\ll m^{-B}$ is ensured by taking $B\eta_{\rm loc}<a_-$.
Here $m$ is a local box size, $m^{-B}$ an analytic radius and
$\ee^{-n^{c_{\rm loc}}}$ a local spectral tolerance.
We take $n^{-a_+}\le r\le n^{-a_-}$ with $0<a_-\le a_+$ sufficiently
small, then $\eta_{\rm loc}$ small in terms of $a_-$ and $B$.
The exponent $A$ of the required resolution in $t$ may be arbitrarily
large but stays fixed. It affects the number of derivatives used in
Taylor expansions. Uniformly over the indicated $r$,
\begin{align*}
 rm^B&\le \cst n^{B\eta_{\rm loc}-a_-}\longrightarrow0,
 &\frac{rn^{-A}}r&=n^{-A}\longrightarrow0,\\
 \frac{\ee^{-n^{c_{\rm loc}}}}{rn^{-A}}
 &\le\exp\big(-n^{c_{\rm loc}}+(A+a_+)\log n\big)\longrightarrow0.
\end{align*}

We work on compact subintervals of the positive Lyapunov region, where Proposition~\ref{prop:cap-power} gives pure point spectrum at almost every phase. A contact is an equality between two local energy functions evaluated at the same phase displacement. The choice of direction will depend on the conditional law of the gradients at a common energy.

\subsection{Centered eigenfunctions and conditional phase charts}

For a real normalized eigenfunction let its center be the leftmost site
where its absolute value is maximal.  The maximum exists by square
summability.  The constant discrete Wronskian shows that an eigenspace
is one-dimensional.  Fix the sign by requiring positivity at the center.
Let $\mathcal S$ consist of pairs $(y,E)$ with center zero and write $u_y$
for the corresponding eigenfunction when the energy is understood.
Equip $\mathcal S$ with the measure $\mathfrak m$ given by phase Lebesgue
measure times counting measure on the energies at that phase.
These conventions are measurable.  Indeed, the atomic spectral projection
is the strong limit of $\ee^{-k(H_y-E)^2}$ as $k\to\infty$.
For a rank-one atom $P$ the center $c$ is the first maximizer of $P_{jj}=|u(j)|^2$ and $P\delta_c/\sqrt{P_{cc}}$ is the
normalized eigenfunction.  Over each phase the atoms at site zero of
mass at least $1/k$ form a finite list which can be ordered measurably
by energy.  For example, one can enumerate the atoms by the quantiles at
rational probabilities strictly inside their jumps and remove repetitions.

\begin{prop}\label{geo:charts}
Up to a null set for $\mathfrak m$, the centered labels admit countably
many disjoint graph pieces, each contained in a compact graph on which
the eigenfunction is continuous in $\ell^2$ and the energy has a smooth
Whitney extension $G$ with $\partial^\alpha G=F_\alpha$ on the graph.
The gradient is nonzero.  The jets are invariant on translating the
eigenpair by any integer site shift.  A source at an arbitrary fixed
center consequently has a translated chart, denoted by $f$.

For $\nu$-almost every energy $E$ in the region, the unnormalized
conditional measure $\pi_E$ of centered labels relative to Lebesgue
measure in energy has total mass $D_E\in(0,\infty)$, the derivative
of the distribution function of $\nu$ at $E$.  In each chart
\[
 \dd\pi_E(y)=\frac{\dd\mathcal H^{\mathfrak d-1}(y)}{|\nabla G(y)|}
 \quad\text{on the retained part of }\{G=E\}.
\]
The probability law $\mathfrak b_E$ of $\nabla G(y)$ under
$\pi_E/D_E$ satisfies
\begin{equation}\label{geo:mean}
 \int_{\R^{\mathfrak d}} b\,\dd\mathfrak b_E(b)=0 .
\end{equation}
\end{prop}

\begin{proof}
For any nonnegative observable $h$ invariant under simultaneous
translation of the phase and eigenfunction,
\begin{equation}\label{geo:center}
 \int h\,\dd\rho=\int_{\mathcal S} h\,\dd\mathfrak m .
\end{equation}
In fact, the contribution on the left from center $k$ becomes the
centered contribution weighted by $|u_y(-k)|^2$ upon putting
$y=x+k\omega$.  Tonelli's theorem permits summation inside the centered integral. The total weight $\sum_{k\in\Z}|u_y(-k)|^2$ equals one by normalization, proving \eqref{geo:center}.  In particular
$\mathfrak m$ is finite and has energy marginal $\nu$ on the region.
On the centered locus $\dd\rho=|u_y(0)|^2\dd\mathfrak m$,
so positivity of the center weight gives equivalence there.

For a general nonnegative Borel test $\Phi$ the calculation before
summing the weights gives the more precise identity
\[
 \int\Phi(x,E)\,\dd\rho
  =\sum_{k\in\Z}\int_{\mathcal S}
     |u_y(-k)|^2\Phi(y-k\omega,E)\,\dd\mathfrak m(y,E).
\]
All measures here are restricted to the band. Testing also against
energy indicators and using a countable determining family of phase
sets gives, on a single conull energy set,
\[
 \sigma_E=\sum_{k\in\Z}
       (y\mapsto y-k\omega)_*\big(|u_y(-k)|^2\pi_E(\dd y)\big).
\]
Indeed both sides have the same integrals over every energy set
for each determining test and finite measures agreeing on those
tests agree on every Borel set. Thus a conull assertion on centered
labels lifts to the corresponding translated charts. This does not
assume invariance of the measure $\rho$ under a phase shift alone.

We explain the jet compatibility used here.  For each fixed integer
shift take finite intervals with the shifted center in the middle half,
also including the intervals centered at zero.  The good real cuts,
applied on both sides of the center, truncate the true eigenfunction
to a vector of norm tending to one with residual at most
$\ee^{-m^{c_2}}$ for a fixed $c_2>0$ at large size $m$.  One can place
the cuts at distances between $m/10$ and $m/4$.  The error in replacing
the sampling by $v^{[m]}$ is smaller still.  Thus the translated
approximants can be compared at the original phase by translating the
intervals back. Lemma~\ref{jet:relative} and Proposition~\ref{jet:limits}
identify all fixed derivatives. Indeed, if two approximating levels satisfy $|\lambda(x)-\lambda'(x)|\le 2\ee^{-m^{c_2}}$ at the center, their relative bound gives $\sup_{\|z-x\|_\infty\le m^{-B}}|\lambda(z)-\lambda'(z)|\le 3\ee^{-m^{c_2}}$ on the $m^{-B}$ polydisc. Cauchy's estimate with radius loss $m^{-B}$ per coordinate therefore yields
\[
 |\partial^\alpha(\lambda-\lambda')(x)|
 \le 3\alpha!\,m^{B|\alpha|}\ee^{-m^{c_2}}=o(1)
\]
for every fixed multi-index $\alpha$. The comparison defines compatible
jets when the site at the translated origin has zero weight. A countable
intersection covers every fixed shift.  Nonvanishing of the gradient
follows from Lemma~\ref{jet:velocity}.

Explicitly, on the orbit of a good centered label put the jet at
$(x,E)$ equal to the jet at $(x+k\omega,E)$ with $k$ the center of
the eigenfunction at $x$. The center convention and simplicity give
a unique value. At positive site weight the identity for general
tests and the preceding comparison identify this value almost
everywhere with the original jet. At zero site weight this is an
extension by definition. It entails no assertion about a conditional
law at a null atom.

By Lusin's theorem and countable exhaustion, take compact subsets of
the measurable graphs with continuous normalized eigenfunctions and
uniform eventual estimates.  In particular their $\ell^2$ tails are
uniformly small as the truncation radius tends to infinity.  All fixed
derivative orders can be treated on one exhaustion.  For any prescribed
loss of measure impose the countably many eventual thresholds with
summable losses.  We can also impose continuity of every jet coordinate.
For two points $y,y'$ of a compact graph at distance $h_0>0$ small,
take a centered dyadic box of size $m\asymp(\log(1/h_0))^{B_0}$.
At either point write $v$ for the cut vector and $P$ for the
projection onto levels within $\ee^{-m^{c_1}}$ of its energy $E$.
With $0<c_1<c_2$, the spectral theorem gives
$\|(1-P)v\|\le\ee^{m^{c_1}}\|(H-E)v\|\le\ee^{m^{c_1}-m^{c_2}}=o(1)$
with $H$ the corresponding finite matrix. The two cut vectors have
scalar product tending uniformly to one. Every ordered projection varies by at most
$\cst m^{B_1}h_0$ between these points by the analytic relative bounds
and Cauchy's estimate. If $P,Q$ denote the two window projections
and $Q_y$ the second index set's projection at $y$, then
$\|Q-Q_y\|\le\cst m^{B_1+1}h_0=o(1)$. Disjoint index sets would
imply $\|PQ\|\le\|P(Q-Q_y)\|=o(1)$, contradicting the overlap of
the captured vectors. Hence a common ordered eigenvalue approximates
both energies.

For each fixed derivative order the common branch approximates the
prescribed jets at both points up to $\ee^{-m^{c_3}}$ with $c_3>0$
by Proposition~\ref{jet:limits}.  Taylor expansion on its polynomial analytic disk
yields, in local coordinates and for every fixed $k,\alpha$,
\[
 \left|F_\alpha(y')-
  \sum_{|\beta|\le k}\frac{F_{\alpha+\beta}(y)}{\beta!}(y'-y)^\beta\right|
 \le \cst_{\alpha,k}
 \big(m^{B_{\alpha,k}}h_0^{k+1}+\ee^{-m^{c_3}}\big)=o(h_0^k)
\]
by taking $B_0c_3>1$. Indeed writing $u=\log(1/h_0)$ the two
errors divided by $h_0^k$ are bounded by
$\cst u^{B_0B_{\alpha,k}}\ee^{-u}$ and
$\exp(ku-cu^{B_0c_3})$, respectively.
The graph supplies the energy argument in the jets. The Whitney extension
theorem now yields the smooth extension.
Overlapping compact graphs may be made disjoint by ordering the graphs
and removing the previous pieces, keeping the extensions on their
original compact sets. On a disjoint graph piece over $D$ the
coarea formula gives for nonnegative Borel $\Phi$
\[
 \int_D\Phi(y,G(y))\dd y
 =\int\!\left(\int_{D\cap\{G=E\}}
       \frac{\Phi(y,E)}{|\nabla G(y)|}\dd\mathcal H^{\mathfrak d-1}(y)
       \right)\dd E .
\]
Sum over pieces and test against energy indicators. By the energy
marginal, $\pi_E(\T^{\mathfrak d})=D_E$ almost everywhere.

Finally let $\varphi$ be smooth and compactly supported in the
energy region and let $\Psi$ be a primitive.  For a dyadic Dirichlet
interval $[0,m-1]$ with sampling $v^{[m]}$ and ordered levels
$\lambda_i$, integration of
$\nabla\Psi(\lambda_i)$ on the torus yields
\[
 \frac1m\sum_{i=1}^m\int_{\T^{\mathfrak d}}
 \varphi(\lambda_i(y))\nabla\lambda_i(y)\dd y=0.
\]
Insert $1=\sum_{j=0}^{m-1}|u_i(y;j)|^2$ for the corresponding
normalized eigenvectors. If $\mathcal B$ denotes the end layers
of width $\sqrt m$, their contribution is at most
\[
 \frac{\cst_\varphi}{m}\sum_{j\in\mathcal B}
   \int\sum_i|u_i(y;j)|^2\dd y
 =\frac{\cst_\varphi|\mathcal B|}{m}=O_\varphi(m^{-1/2})
\]
by completeness and the uniform Hellmann--Feynman bound.
For every remaining site change variables to $x=y+j\omega$. Lemmas~\ref{jet:coupling}
and~\ref{jet:quantitative} give convergence of the weighted integral
to $\int\varphi(E)g\,\dd\rho$ uniformly in $j$, by boundedness of
both gradients. Applying \eqref{geo:center} componentwise and
disintegrating now gives
\[
 0=\int\varphi(E)g\,\dd\rho
 =\int\varphi(E)D_E\left(\int b\,\dd\mathfrak b_E(b)\right)\dd E .
\]
Thus \eqref{geo:mean} holds for $\nu$-almost every $E$ in the band.
\end{proof}

\begin{lemma}\label{geo:uniform}
The compact graphs in Proposition~\ref{geo:charts} can be chosen with the
following uniform estimates.  For every sufficiently large integer
$m$, take the box $[b_0-m,b_0+m]$ at phase $y$, where $|b_0|\le m/10$
is integral, with either Dirichlet data or either sign of a unit
diagonal change at each end.  For the true sampling and for Fourier
cutoffs of degree at least $m^2$ the ordered levels and their projections
are holomorphic on the phase polydisk of radius $m^{-B}$ about $y$,
with the levels uniformly bounded and the projections of norm at most
two.  The exponent $B$ is independent of the Taylor order.  For some
$c_1,c_3>0$ all the levels in $E\pm\ee^{-m^{c_1}}$ agree with the
chart jets at $y$ through each fixed order up to $\ee^{-m^{c_3}}$.
The spectral projection on the window, extended by zero, captures $u_y$
up to $o(1)$ in norm.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{jet:relative} to the degree-$m^2$ profiles, the comparable
centered dyadic approximants, the pair differences and the diagonal
projection entries.  There are only polynomially many tests and
the exceptional measures can be made summable over all integer $m$.
For a complex symmetric rank-one projection written $w w^t$ with
$w^t w=1$, the operator norm is the sum of the absolute values of
the diagonal entries.  Their relative stability bounds that sum by
$3/2$ on a common polynomial disk.  The near levels agree in fixed
jets by comparison with the centered dyadic approximants, reducing
the exponents as in Proposition~\ref{geo:charts}.

For completeness, the real gap inside each such box is at least
$\ee^{-\cst m}$. Indeed, for the characteristic polynomial $\chi$
and any two distinct levels $\lambda_i,\lambda_l$, the unit endpoint
cofactor and the rank-one adjugate identity give
\[
 1\le|\chi'(\lambda_i)|=\prod_{k\ne i}|\lambda_i-\lambda_k|
 \le C^{2m-1}|\lambda_i-\lambda_l|.
\]
The gap bound persists up to a fixed factor on the complex disk by
relative stability of internal gaps. The
resolvent on circles of radius $\ee^{-\cst' m}$ around the simple roots
is bounded by $\ee^{\cst''m}$ by its spectral expansion, choosing
$\cst'$ larger than the gap exponent.  The perturbation from any
larger cutoff or the true sampling is $O(\ee^{-c m^2})$ on that disk.
If $R_1,R_2$ are the two resolvents on such a circle and $V$ is
the perturbation, then
\[
 \|R_1 V\|\le\cst\ee^{\cst''m-cm^2}<\tfrac12,\qquad
 \|R_2-R_1\|\le 2\|R_1\|^2\|V\|\le\ee^{-c'm^2}.
\]
Integration preserves the rank one along the perturbation and gives
the same error for the projections. Taking the trace against the
matrix gives the level error, with the polynomial dimension factor
absorbed by decreasing $c'$. On the half-disk, the Cauchy loss for
fixed order $k$ is at most $\cst_k m^{Bk}$. A level within the stated window
is within twice that window for the initial cutoff, which the jet
comparison allows by decreasing the input exponent.  The real cut
vector used in Proposition~\ref{geo:charts} works for all the indicated
offsets and endpoint data, since its support stays away from the
endpoints.  Its residual divided by $\ee^{-m^{c_1}}$ tends to zero for
$c_1$ small.  The spectral theorem proves the projection assertion.
\end{proof}

\subsection{The shape of a typical level hypersurface}

The kernel of the restricted Hessian could in principle be larger
than the common kernel of the jet rows. We compare these spaces
by counting at fixed energy and fixed gradient direction.
The common kernel is already saturated. This yields an arithmetic
separation estimate even for the larger space, although the latter
can initially depend on the point.

\paragraph{Scale hierarchy guide.}
For dyadic $n$ the physical lengths and the small parameters satisfy
\begin{align*}
 1\ll n^{1/2}\le m\le l\le n<M=4n\ll N,\qquad N\asymp n^{A_{\rm rul}},\\
 \ee^{-n^2}\ll w=\ee^{-n^\beta/32}\ll
 \varrho=n^{-D_{\rm rul}}\ll n^{-B_{\rm rul}}\ll 1 .
\end{align*}
Here $D_{\rm rul}>B_{\rm rul}$ puts the transverse displacement strictly inside the radius of the germs.
An initial transfer deficit on a length $n$ is restored on descendants
by testing blocks of length $m$ inside parents of length $l$.
The $M$-box counts levels within $w$ of a moving energy.
The $N$-box supplies analytic germs on radius $n^{-B_{\rm rul}}$.
Transverse parameters vary on scale $\varrho$.

\begin{prop}\label{prop:shapes}
At $\mathfrak m$-almost every centered label let $g=\nabla G(x)$,
let $S$ be the restriction of the symmetric bilinear form $D^2G(x)$
to $g^\perp$ and denote by $U$ the common kernel of all jet rows.
Then
\[
 \ker S=U,\qquad \operatorname{rank}F=1+\operatorname{rank}S .
\]
In particular $\ker S$ is spanned by integer images $PZ$ and every
positive-order derivative tensor of $G$ vanishes if one of its arguments
belongs to $\ker S$. The conclusions hold for $\pi_E$-almost every
centered label at almost every energy under consideration.
\end{prop}

\begin{proof}
By Proposition~\ref{geo:charts} we can work in a smooth extension
of a centered chart with Lebesgue measure on its retained phase set.
Here $g(X)=\nabla G(X)$ is nonzero almost everywhere. By Proposition~\ref{prop:endpoint}, saturation of $U$ at
$\rho$-almost every pair passes to this law since the two measures
have the same null sets on the centered locus. In particular there
are only countably many possibilities for $U$. The inclusion
$U\subset\ker S$ follows from the rows of orders zero and one.
Indeed for $u\in U$ these rows give $g\cdot u=0$ and $D^2G(x)u=0$. For the reverse inclusion the information is weaker at the outset. If $u\in\ker S$, we know only that $u\in g^\perp$ and $D^2G(x)u\in\R g$. We must rule out such directions outside $U$. Once the kernels agree, rank-nullity on $g^\perp$ gives $\operatorname{rank}S=(\mathfrak d-1)-\dim U=\operatorname{rank}F-1$.

\emph{Separation from the tangent hyperplane.}
For each fixed $U$ and almost every point of this stratum there is
a finite exponent $D_x$ such that for every fixed $H_0\ge1$ and all
sufficiently large dyadic $n$,
\begin{equation}\label{rul:sep}
 |g(x)\cdot PZ|\ge n^{-D_x}
 \quad\bigl(Z=(q,p)\in\Z^{\mathfrak d+1},\ |q|\le 2n,\ |PZ|\le H_0,\
                  PZ\notin U\bigr).
\end{equation}
Indeed for $j=\dim U$ let $V_U$ be the exterior product of $j$
fixed projected columns forming a basis of $U$, with $V_U=1$ if $j=0$.
For $PZ\notin U$, the projected volume bound \eqref{flat:wedge} yields
\[
 |\pi_{U^\perp}PZ|=\frac{|V_U\wedge PZ|}{|V_U|}
 \ge c_{\omega,U,H_0}n^{-\tau}.
\]
At each marked point the derivatives of $g$ through some finite order
span $U^\perp$. For every unit vector $b$ in $U^\perp$ a derivative
of $b\cdot g$ there is nonzero. By polarization it can be taken to
be a repeated derivative in one fixed direction, possibly of order
zero. Compactness of the unit sphere and continuity give a phase ball,
a finite list of directions and orders at most $p_0\ge1$ and a
positive lower bound. For every such $b$ at least one test has modulus
above the bound on the entire ball. On this ball the set
$|b\cdot g|\le\eta$ has measure $O(\eta^{1/p_0})$ uniformly in $b$
for small $\eta$. Indeed for a test of order $p\ge1$ slice along
its direction and write $f=b\cdot g$ on that line. From a sublevel set of measure $a>0$ choose $t_0,\ldots,t_p$ greedily with $|t_i-t_l|\ge a/(3p)$ for $i\ne l$; each previously chosen point excludes an interval of length $2a/(3p)$, so $p$ points exclude total length at most $2a/3<a$. Using $\prod_{l\ne i}|t_i-t_l|\ge(a/(3p))^p$ and $|f(t_i)|\le\eta$, the divided-difference mean value theorem gives an intermediate $t$ with
\[
 \frac{c}{p!}\le\frac{|f^{(p)}(t)|}{p!}
 =\left|\sum_{i=0}^p\frac{f(t_i)}{\prod_{l\ne i}(t_i-t_l)}\right|
 \le(p+1)\eta\Big(\frac{3p}{a}\Big)^p,
\]
whence $a\le 3p\big((p+1)!\,\eta/c\big)^{1/p}=C_p\eta^{1/p}\le C_p\eta^{1/p_0}$ for $\eta\le1$. Integrate in the transverse
variables. An order-zero test excludes the sublevel set altogether.

Use a countable cover by these balls. On each ball take
$b=\pi_{U^\perp}PZ/|\pi_{U^\perp}PZ|$. Since $g\in U^\perp$
on the stratum, failure of \eqref{rul:sep} gives
$|b\cdot g|\le\cst_{\omega,U,H_0} n^{\tau-D_x}$. There are at most
$(4n+1)(2\lceil H_0\rceil+1)^{\mathfrak d}$ columns since
$|p-q\omega|\le H_0$. Thus for $D_x>\tau+2p_0$ the exceptional
measures on this ball have sum bounded by
$\cst\sum_{l\ge1}2^{l(1+(\tau-D_x)/p_0)}<\infty$ over dyadic $n$,
with constant depending also on the ball. Borel--Cantelli and
countable exhaustion in $H_0$ give \eqref{rul:sep}.

\emph{The formal affine leaves.}
Fix $k=\dim\ker S$ and suppose $k>j$. Let $p_*=\mathfrak d-k$.
The argument takes place on the measurable set with these dimensions.
A smooth function vanishing on a measurable set has all derivatives
zero almost everywhere on that set. A nonzero first differential would
exclude zeros in a cone of fixed solid angle at a density point.
Iteration on the successive conull subsets yields the assertion.
Thus smooth identities on the stratum hold as identities of formal
series at almost every marked point.

Locally choose a coordinate $b_0$ with
$g_{b_0}(x)\ne0$. The map consisting of $G$ and all ratios
$g_i/g_{b_0}$ has differential with kernel $\ker S$ at $x$. Indeed
\[
 D(g_i/g_{b_0})h=
 \frac{g_{b_0}(D^2G\,h)_i-g_i(D^2G\,h)_{b_0}}{g_{b_0}^2},
\]
so on $g^\perp$ the ratios have vanishing differential in direction
$h$ precisely when $D^2G\,h$ is parallel to $g$.
Select $p_*-1$ of the ratios, with index set $\mathcal A$, so that
\[
 J(X)=\big(G(X),(g_i(X)/g_{b_0}(X))_{i\in\mathcal A}\big)
\]
has full row rank $p_*$ near $x$. A smooth matrix $\mathcal H(X)$ whose columns
$h_i(X)$, $1\le i\le k$, span $\ker DJ(X)$ can be obtained by
solving $DJ\,\mathcal H=0$ with a fixed square submatrix of $\mathcal H$ equal to the
identity. More precisely one prescribes the $k$ rows complementary
to an invertible minor of $DJ$. On the stratum in this patch
\[
 g^t h_i=0,\qquad D^2G\,h_i=\kappa_i g,\qquad
 \kappa_i=\frac{g^tD^2G\,h_i}{|g|^2}.
\]
All these identities hold formally at almost every marked point
by the preceding density argument with countably many patches.

For a smooth tangent field $T$ one has
$g\cdot D_T h_i=-D^2G(T,h_i)=0$ formally. Thus
\begin{align*}
 0&=D_T(D^2G(h_i,h_a))\\
  &=D^3G(T,h_i,h_a)+\kappa_a g\cdot D_T h_i+\kappa_i g\cdot D_T h_a
    =D^3G(T,h_i,h_a),\\
 D^2G(T,D_{h_a}h_i)
  &=(D_{h_a}\kappa_i)g\cdot T+\kappa_i D^2G(T,h_a)-D^3G(h_a,T,h_i)=0 .
\end{align*}
Since $D_{h_a}h_i$ is tangent, $DJ(D_{h_a}h_i)=0$ formally.
The prescribed rows of
$D_{h_a}h_i$ vanish, so inversion of the remaining minor yields
$D_{h_a}h_i=0$ to all orders. In particular
\begin{equation}\label{rul:formal}
 G(X+\mathcal H(X)z)=G(X)
\end{equation}
as a formal series in $(X-x,z)$ for $z\in\R^k$. Indeed $D_{\mathcal H(X)z}G=0$ and no derivative of the direction
along itself contributes in successive differentiations.

By a constant change of basis in the columns of $\mathcal H$ at our chosen
point we may assume that $\mathcal H(x)$ has orthonormal columns with the first
$j$ spanning $U$. Fix an orthonormal matrix of columns $B$ spanning
$(\ker S)^\perp$. These choices are made after all the almost-everywhere
assertions concerning the patches. They do not enter the choice of
the spectral coordinates $J$.

\emph{Counting at fixed spectral coordinates.}
Fix a compact energy interval $\mathcal I$ in the positive-exponent
region with $E=G(x)$ in its interior. Denote the ordered levels of
the standard dyadic $M$-box with sampling $v^{[M]}$ by $\Lambda_a$.
Let $J_a$ denote the coordinates of $J$ with $\Lambda_a$ in place of
$G$ wherever defined. For almost every marked point with
$t_*=J(x)$ there is a constant $\cst_*$ such that for all large
dyadic $M$ and $\ee^{-M^{c_0}}\le b<1$,
\begin{equation}\label{rul:target}
 \frac1M\sum_a\int_{\T^{\mathfrak d}}
 \1_{\{\Lambda_a\in\mathcal I,\ |\partial_{b_0}\Lambda_a|\ge M^{-1},\
                        |J_a-t_*|\le b\}}\dd X
 \le\cst_* b^{p_*}.
\end{equation}
To prove the estimate let $\mu_J$ be the pushforward of $\rho$ on a
slightly larger compact interval by
$(E,(F_{e_i}/F_{e_{b_0}})_{i\in\mathcal A})$ on the set of nonzero
denominator. Use the coupling of Lemma~\ref{jet:quantitative} and
average over the observation placements. Each level contributes
its total weight one before division by $M$. Placements of depth below
$\sqrt M$ and the bad events project in the finite coordinates to a
measure $\epsilon_M$ of mass $O(M^{-1/2})$, restricting to the finite
denominator cutoff. On the other placements the energy and gradient
errors are at most $\epsilon=\ee^{-M^{s/4}}$, with $s$ the fixed
exponent in the spectral coupling. For a numerator
and denominator $u,v$ at the finite level and $u',v'$ at the
coupled point we have $|u'|\le C$ by Hellmann--Feynman, $|v|\ge M^{-1}$ and $|v'|\ge M^{-1}-\epsilon\ge(2M)^{-1}$ for large $M$. Using $|u-u'|,|v-v'|\le\epsilon$,
\[
 \left|\frac uv-\frac{u'}{v'}\right|
 =\left|\frac{u-u'}v+\frac{u'(v'-v)}{vv'}\right|
 \le\frac{\epsilon}{M^{-1}}+\frac{C\epsilon}{M^{-1}(2M)^{-1}}
 =(M+2CM^2)\epsilon .
\]
Choosing $0<c_0<s/4$ thus bounds the left
side by the mass of the ball about $t_*$ of radius $2b$ for
$\mu_J+\sum_{M\ {\rm dyadic}}\epsilon_M$. Indeed $\cst M^2\epsilon=o(\ee^{-M^{c_0}})$ and $\sum_{j\ge1}2^{-j/2}<\infty$. The measure is finite,
so Lebesgue differentiation for measures bounds the mass as in
\eqref{rul:target} at Lebesgue-almost every $t_*$. The coarea formula
for the submersion $J$ on each chart gives absolute continuity of
the law of the marked $t_*$. Only countably many intervals and
coordinate lists are needed.

\emph{Moving the leaf.}
Fix $x$ satisfying these conclusions and the anchor and jet
estimates. Choose the centered dyadic box of length $N\asymp
n^{A_{\rm rul}}$ and its level $\lambda_N$ from \eqref{jet:anchor}.
Construct $\mathcal H_N$ by the formulas for $\mathcal H$, replacing $G$ by $\lambda_N$
and retaining the constant change of basis. The denominators have
positive lower bounds in modulus at $x$. By Lemma~\ref{jet:relative},
Cauchy's estimates and the convergence of fixed derivatives the
fields are bounded and holomorphic on an inverse polynomial polydisc
after decreasing the radius. Define
\[
 f_N(y)=\lambda_N(x+By),\qquad
 \Phi_N(y,z)=x+By+\mathcal H_N(x+By)z,\qquad y\in\C^{p_*},\quad z\in\C^k.
\]
For some fixed $B_{\rm rul}$ we have
\begin{equation}\label{rul:small}
 |\lambda_N(\Phi_N(y,z))-f_N(y)|\le\ee^{-n^2}
 \qquad(|y|,|z|\le 2n^{-B_{\rm rul}}).
\end{equation}
Indeed, for $k_0=\lfloor N^{s/3}\rfloor$ the Taylor polynomials of
$\lambda_N$ and $G$ at $x$ through order $k_0+2$ have corresponding
coefficients within $\ee^{-N^s/8}$ by \eqref{jet:many}. On a smaller
polynomial polydisc both polynomials and their first three derivatives
are uniformly bounded, since Cauchy's estimate bounds coefficients
of order $a$ by $N^{\cst a}$ and low orders converge. The denominators
stay bounded away from zero. The fields computed from both polynomials
therefore differ by at most $\ee^{-N^s/9}$ on a further polynomial
polydisc. After decreasing the radius to keep the substitutions
in the preceding domain the two substituted differences are bounded
and differ by at most $\ee^{-N^s/10}$. The formal identity
\eqref{rul:formal} gives zero coefficients through order $k_0$ for
the difference formed from the polynomial of $G$, since computing
the field costs only two derivatives. The difference formed from
the polynomial of $\lambda_N$ agrees through order $k_0$ with the
actual substituted germ. On a fixed smaller fraction of the
radius the degree tail of each bounded germ, by one-variable
Cauchy along radial lines, costs $O(\sum_{j>k_0}2^{-j})$.
Thus for $A_{\rm rul}s/3>3$ and then $B_{\rm rul}$ sufficiently large,
the left hand side of \eqref{rul:small} is at most
\[
 \ee^{-N^s/10}+\cst 2^{-k_0}
 \le\cst'\exp(-c n^{A_{\rm rul}s/3})\le\ee^{-n^2}.
\]

Choose $D_{\rm rul}>B_{\rm rul}+D_x+4$ sufficiently large,
$\varrho=n^{-D_{\rm rul}}$ and $Y=[-\varrho,\varrho]^{p_*}$.
For real $y\in Y$ and complex $|z|\le n^{-B_{\rm rul}}$, the
centered interval $I_n=[-n/2,n/2-1]\cap\Z$ has a transfer deficit
\begin{equation}\label{rul:loss}
 \frac1n\log\|T_{I_n}(\Phi_N(y,z),f_N(y))\|
       \le L(f_N(y))-b_1
\end{equation}
for fixed $b_1>0$. The spectral projection $\Pi_N$ at $\lambda_N$
has norm at most two on the small polydisc and diagonal entry at
zero of modulus at least $N^{-3}/2$ by the relative bounds. For its
central column $v=\Pi_N\delta_0$, put $a=\|(v(0),v(-1))\|$.
Then $a\ge N^{-3}/2$, so $\|v/a\|\le4N^3$ and the initial pair $u$
of $v/a$ has norm one. By \eqref{rul:small} and the Fourier tail,
the equation at energy $f_N(y)$ for the true potential has local
errors bounded by $4N^3(\ee^{-n^2}+\cst\ee^{-cN^2})$.
For the two half transfers $A_\pm$ to the right and left ends, iterating the inhomogeneous recurrence with one-step norms and inverse norms bounded by $C>1$ gives
\[
 \|A_\pm u\|\le 4N^3+
 4N^3(\ee^{-n^2}+\cst\ee^{-cN^2})\frac{C^{n/2+1}}{C-1}=O(N^3),
\]
since $n\ll N$ and $(n/2)\log C-\min(n^2,cN^2)\to-\infty$.
The complex transfer
upper bound in Lemma~\ref{lem:deviations} yields
$\|A_\pm\|\le\exp((n/2)L(f_N(y))+o(n))$.
Complete $u$ to a unitary pair $(u,v)$. For $w\in\C^2$ write
$[w]=(-w_2,w_1)$. Since $|\det[A_-u,A_-v]|=1$, the two-row
inverse formula gives
\[
 \|A_+ A_-^{-1}\|
 =\|-(A_+u)[A_-v]+(A_+v)[A_-u]\|
 \le\|A_+u\|\|A_-\|+\|A_+\|\|A_-u\|.
\]
The normalized log norm is therefore at most
$L(f_N(y))/2+o(1)+O((\log N)/n)$, giving \eqref{rul:loss}
with $b_1=\inf_{\mathcal I}L/4$.

\emph{The transverse Jacobian.}
Denote $\{Z\in\Z^{\mathfrak d+1}: PZ\in U\}$ by $\Lambda_U$.
Fix $0<a_0<1$ so small that $10a_0$ is below the shortest nonzero
length in the lattice $P\Lambda_U$ when $j>0$. When $j=0$ take
$a_0=1/2$. For any fixed $T\ge2$ consider the cone of unit directions
\[
 \mathcal D_T=\{\theta\in\mathbb S^{k-1}:
              |(\theta_1,\ldots,\theta_j)|\le a_0/(T+1)\}.
\]
Its surface measure is bounded below by $c_{a_0,k}T^{-j}$.
For $0<j<k$ the first $j$ coordinates $v$ have surface marginal
$\cst_{j,k}(1-|v|^2)^{(k-j-2)/2}\dd v$ by spherical coordinates,
bounded below on the ball $|v|\le a_0/(T+1)$ of volume
$\asymp_{a_0,j}T^{-j}$. For $j=0$ the whole sphere occurs,
using counting measure on $\mathbb S^0$.
Use the real domain $\Omega_T=\{t\theta:0<t<T+1,\ \theta\in\mathcal D_T\}$.
For $M_N(y,z)=D_{(y,z)}\Phi_N(y,z)$ let
\[
 J_0(z)=\det[B+D(\mathcal H(\cdot)z)(x)B,\mathcal H(x)],\qquad
 Z_n=\{z\in\Omega_T: |J_0(z)|\ge\varrho^{1/4}\}.
\]
The polynomial $J_0$ has degree at most $p_*$ with $|J_0(0)|=1$.
Taking $D_{\rm rul}$ larger if needed, the derivatives through order
six of $\lambda_N$ are uniformly bounded on $x+BY$ by their convergence
at $x$ and polynomial Cauchy bounds on one more derivative.
Hence on $Y\times\Omega_T$ the matrix $M_N$ differs from the matrix
in $J_0$ by $O_T(\varrho)$, and likewise for its determinant.
On $Y\times Z_n$, where $|J_0(z)|\ge\varrho^{1/4}$, we have $|\det M_N|\ge|J_0|-\cst_T\varrho\ge|J_0|/2\ge\varrho^{1/4}/2$. Since $|\det M_N|=\prod_{i=1}^{\mathfrak d}\sigma_i(M_N)\le\sigma_{\min}(M_N)\|M_N\|^{\mathfrak d-1}$ and $\|M_N\|\le\cst'_T$,
\[
 \sigma_{\min}(M_N)\ge\frac{|\det M_N|}{\|M_N\|^{\mathfrak d-1}}
 \ge\frac{\varrho^{1/4}}{2(\cst'_T)^{\mathfrak d-1}}=c_T\varrho^{1/4}.
\]

The parametrization $\Phi_N$ is injective modulo the torus on
$Y\times Z_n$ and its translates by any $n$ consecutive multiples
of $\omega$ are disjoint. Indeed a coincidence would give
$PZ=\mathcal H(x)(z-z')+O_T(\varrho)$ with $|q|\le n$ and $|PZ|\le 2T+4$.
The scalar product with $g(x)$ is $O_T(\varrho)$, so
\eqref{rul:sep} forces $PZ\in U$ for all large $n$. Its projection
to $U$ has length at most $2a_0+O_T(\varrho)$, giving $PZ=0$ and
hence $Z=0$ by \eqref{eq:dc}. Now $|z-z'|=O_T(\varrho)$.
Writing $\Delta=(y'-y,z'-z)$, Taylor's formula with uniformly
bounded second derivative along the segment gives
\[
 c_T\varrho^{1/4}|\Delta|\le |M_N(y,z)\Delta|
 \le \cst_T|\Delta|^2\le\cst_T'\varrho|\Delta|,
\]
forcing $\Delta=0$.

Let $g_N=\nabla\lambda_N(x+By)$ and define $\kappa_{N,i}$ by the
formula for $\kappa_i$ at the same point with the finite fields.
In row notation set $b_N=(D_y f_N,0)M_N^{-1}$ on $Y\times Z_n$.
The vector $D^2\lambda_N h_{N,i}-\kappa_{N,i}g_N$ is $O(\varrho^3)$
there, where $h_{N,i}$ are the columns of $\mathcal H_N(x+By)$. Its Taylor
coefficients at zero through second order are stretched exponentially
small by the formal identities and \eqref{jet:many}, with third
derivatives uniformly bounded. Differentiating $g_N^t h_{N,i}=0$
along $Bv$ yields
$g_N^tD h_{N,i}Bv=-(D^2\lambda_N h_{N,i})^tBv
=-\kappa_{N,i}D_y f_N v+O(\varrho^3|v|)$.
Summation against $z_i$, followed by multiplication by $M_N^{-1}$,
gives
\begin{align*}
 g_N^t M_N&=((1-\kappa_N\cdot z)D_y f_N,0)+O_T(\varrho^3),\\
 (1-\kappa_N\cdot z)b_N&=g_N^t+O_T(\varrho^{11/4}).
\end{align*}
Put $v=(1-\kappa_N\cdot z)b_N$. Since $|v_{b_0}|\ge |g_{b_0}(x)|/2$
and $|1-\kappa_N\cdot z|\le\cst_T$, we have $|(b_N)_{b_0}|\ge c_T>0$.
The scalar factor cancels in the ratios and
\[
 \left|\frac{v_i}{v_{b_0}}-\frac{(g_N)_i}{(g_N)_{b_0}}\right|
 \le\frac{|v_i-(g_N)_i|}{|v_{b_0}|}
   +\frac{|(g_N)_i|\,|v_{b_0}-(g_N)_{b_0}|}
          {|v_{b_0}(g_N)_{b_0}|}
 =O_T(\varrho^{11/4}).
\]
Consequently
\begin{equation}\label{rul:ratio}
 \left|\frac{(b_N)_i}{(b_N)_{b_0}}-
            \frac{g_i(x)}{g_{b_0}(x)}\right|\le\cst_1\varrho
 \qquad(i\in\mathcal A).
\end{equation}
The ratio for $g_N$ varies by $O(\varrho)$ independently of $T$,
so $\cst_1$ is independent of $T$ for sufficiently large $n$
depending on $T$.

\emph{An integrated count.}
Let $j_0=\min I_n$ and use the $n$ starts $b=j_0-n,\ldots,j_0-1$
for the $M$-box, so each placement contains $I_n$ and its two neighbors.
Take $0<\beta<\min(1,\xi)/10$ with the exponent $\xi$ of
Lemma~\ref{lem:discrepancy}. Define
\[
 K(y,z)=\min_b\#\{a:|\Lambda_a(\Phi_N(y,z)+b\omega)-f_N(y)|\le w\}.
\]
We claim that
\begin{equation}\label{rul:int}
 \int_Y\int_{Z_n}|J_0(z)|K(y,z)\dd z\dd y\le\cst_2 |Y|
\end{equation}
with $\cst_2$ independent of $T$.

For each level and start denote the difference inside the count by
$D_a(y,z)$. On any coordinate line of $Y\times[-T-1,T+1]^k$ we have
$|D_a'|\le\cst_T$ and $\int|D_a''|\le\cst_T M$. Indeed the matrix
along the line has first and second derivative norms bounded by
$\cst_T$. By the Ky Fan maximum principle the sum of its top $i$
levels has second derivative at least $-i\cst_T$, since adding
a quadratic of second derivative $i\cst_T$ makes every trial trace
convex. The sum has first derivative bounded by $i\cst_T$ in modulus.
For this sum $S_i$ on a chord $[u,v]$,
\[
 \int_u^v|S_i''|
 = S_i'(v)-S_i'(u)+2\int_u^v(S_i'')_-
 \le 2i\cst_T(1+v-u),
\]
where $v_-=\max(-v,0)$. Subtract consecutive sums and use the
uniform second derivative bound for $f_N$. With $F=\max(-w,\min(D_a,w))$,
integration by parts gives
\[
 \int_{\{|D_a|\le w\}}|D_a'|^2
 =[FD_a']_{\rm ends}-\int F D_a''
 \le w(2\|D_a'\|_\infty+\|D_a''\|_1)\le\cst_T M w .
\]
Fubini's theorem and Chebyshev's inequality bound the contribution
of $|D_a|\le w$, $|\nabla D_a|>w^{1/4}$ to \eqref{rul:int} by
$O_T(nM^2w^{1/2})=o(|Y|)$ even on summing over all starts and levels.
Indeed $nM^2w^{1/2}/|Y|\le\cst n^{3+D_{\rm rul}p_*}\ee^{-n^\beta/64}\to0$.

For every remaining incidence at the moved and translated phase
the chain rule gives
\[
 (\nabla\Lambda_a)^t-b_N=(\nabla D_a)^tM_N^{-1}
 =O_T(w^{1/4}\varrho^{-1/4})=o_T(\varrho).
\]
By \eqref{rul:ratio},
$|\partial_{b_0}\Lambda_a|\ge M^{-1}$ and
$|J_a-t_*|\le\cst_3\varrho$ with $\cst_3$ independent of $T$.
Here $|f_N(y)-E|=O(\varrho)$ yields the energy component and places
the level in $\mathcal I$. Bound the minimum in $K$ by the average
over starts and change variables in the disjoint translated cells.
Writing $A_a$ for the test set of \eqref{rul:target} with radius
$\cst_3\varrho$, the remaining contribution is at most
\[
 \frac2n\sum_{a,b}\int_{Y\times Z_n}
    \1_{A_a}(\Phi_N(y,z)+b\omega)|\det M_N|\dd z\dd y
 \le \frac{2}{n}\sum_a|A_a|
 \le\frac{2M}{n}\cst_*(\cst_3\varrho)^{p_*}=O(|Y|),
\]
since $M=4n$, $|Y|=(2\varrho)^{p_*}$ and
$\ee^{-M^{c_0}}\ll\varrho\ll1$.
This proves \eqref{rul:int}.

\emph{Propagation along a ray.}
By polar coordinates and $\Leb_{\mathbb S^{k-1}}(\mathcal D_T)
\ge c_{a_0,k}T^{-j}$, choose $y\in Y$ and $\theta\in\mathcal D_T$
for which
\begin{equation}\label{rul:radial}
 \int_{\{0<t<T+1:\ t\theta\in Z_n\}}
 t^{k-1}|J_0(t\theta)| K(y,t\theta)\dd t\le \cst_4 T^j .
\end{equation}
The constant $\cst_4$ is independent of $T$. Both parameters may
depend on $n$. For a symmetric interval about zero the bound is
also needed for negative $t$, so choose the pair by averaging the
sum of the two integrals for $\theta$ and $-\theta$. The cone is
symmetric and only the constant doubles. In the propagation keep
$y,\theta$ and $E'=f_N(y)$ fixed.

The real polynomial $P_\theta(t)=t^{k-1}J_0(t\theta)$ has degree
at most $\mathfrak d-1$ and its coefficient at degree $k-1$ has modulus one.
Let $p_{\rm rad}=2\mathfrak d$. For small $R>0$ the set
\[
 \{t\in[-T-1,T+1]:|P_\theta(t)|<R^{p_{\rm rad}}\}
\]
has length at most $\cst_T R^2$ uniformly in $\theta$. Indeed, from
a set of length $a>0$ one can choose $\mathfrak d$ points separated by
$a/(2\mathfrak d)$. Lagrange interpolation at those points bounds each
coefficient of $P_\theta$ by $\cst_T R^{2\mathfrak d}a^{-(\mathfrak d-1)}$.
Thus $1\le\cst_T R^{2\mathfrak d}a^{1-\mathfrak d}$, giving
$a\le\cst_T' R^{2\mathfrak d/(\mathfrak d-1)}\le\cst_T'R^2$.
For $R\gtrsim(\log n)^{-4}$ the complement of this small
set has $|J_0(t\theta)|\ge\varrho^{1/4}$ for large $n$. The two
bounds \eqref{rul:radial} control the integral of $K(y,t\theta)$
there by $\cst_T R^{-p_{\rm rad}}$.

For any interval $Q\subset[-T-1,T+1]$ of radius $R$ as above, a
partition of a length-$l$ interval in $I_n$ into blocks $J$ of
length $m\ge n^{1/2}$ satisfies
\begin{align}
 \frac1{l|Q|}\int_Q\sum_J
   \log\|T_J(\Phi_N(y,t\theta),E')\|\dd t
 &\ge L(E')-\cst_T
       \left(n^{-c}+R+\frac m{lR^{p_{\rm rad}+1}}\right).
       \label{rul:mean}
\end{align}
To verify the bound, make independent uniform end changes in
$[-1,1]$ on each block. At each fixed $t$ and depth $u\ge n^\beta$
the negative $u$-derivative of the sum of the averaged log absolute
determinants at $E'+\ci\ee^{-u}$ is at most
\[
 K(y,t\theta)+\cst l\ee^{-c n^\beta}.
\]
Indeed, for a block level $\mu$,
\[
 -\partial_u\log|E'+\ci\ee^{-u}-\mu|
 =-\tfrac12\partial_u\log\big((E'-\mu)^2+\ee^{-2u}\big)
 =\frac{\ee^{-2u}}{(E'-\mu)^2+\ee^{-2u}}.
\]
This fraction is at most $1$ when $|E'-\mu|\le\ee^{-3u/4}$ and at most $\ee^{-2u}/\ee^{-3u/2}=\ee^{-u/2}$ when $|E'-\mu|>\ee^{-3u/4}$, giving the bound $\1_{\{|E'-\mu|\le\ee^{-3u/4}\}}+\ee^{-u/2}$.
Extend the nearby eigenvectors by zero into each standard placement.
By the Hellmann--Feynman
formula and rank-one interlacing at each endpoint their averaged
sum of squared residuals is
$O(l(\ee^{-3u/4}+\ee^{-cM^2}))$ including the Fourier error.
The squared entries at a varied endpoint are the level derivatives
and their integrals sum to at most the length of the tested window
because the level images have disjoint interiors. With $Q_b$ the
$w$-window projection and $H_b$ the corresponding placement, these
extended unit vectors $v_i$ are orthonormal across the blocks, so
\[
 \sum_i1\le\operatorname{rank}Q_b+
 w^{-2}\sum_i\|(H_b-E')v_i\|^2 .
\]
In expectation the second term costs at most
$\cst l\ee^{n^\beta/16}(\ee^{-3u/4}+\ee^{-cM^2})
\le \cst l\ee^{-c'n^\beta}$. Minimize over $b$.

At the starting depth the discrepancy estimate and Thouless formula
lose $O(n^\beta m^{-\xi})=O(n^{\beta-\xi/2})$ per site.
At terminal depth $\cst_0m$, changing the energy back to $E'$
in the transfer product costs at most $m C^{m-1}\ee^{-\cst_0m}=o(1)$
for $\cst_0>\log C+1$. The endpoint changes multiply on either side
by uniformly bounded shears, so the complex determinant is bounded
by a constant times the real transfer norm. Integrating over depth
and the retained part $Q'$ of $Q$ costs at most
\[
 \frac{\cst_0m}{l|Q|}\int_{Q'}\big(K(y,t\theta)+\cst l\ee^{-c n^\beta}\big)\dd t
 \le\cst_T\frac m{lR^{p_{\rm rad}+1}}+\cst m\ee^{-c n^\beta}.
\]
On the omitted part the real transfer norm is at least one, costing
$O_T(R^2/|Q|)=O_T(R)$.
This proves \eqref{rul:mean} without a density requirement at $E'$.

Use the enlargement step in the proof of Lemma~\ref{lem:line-propagate}
in one angular coordinate starting with \eqref{rul:loss}.
For an initial radius $\ee^{-s_1}$ with $s_1\le B_{\rm rul}\log n$
choose $R=s_1^{-4}$ and dyadic
$lR^{p_{\rm rad}+3}\le m<2lR^{p_{\rm rad}+3}$.
While $l\ge n^{3/4}$ we have
\[
 m\ge n^{3/4}(B_{\rm rul}\log n)^{-4(p_{\rm rad}+3)}\ge n^{1/2},
 \qquad \frac m{lR^{p_{\rm rad}+1}}<2R^2 .
\]
Along the ray the phase depends affinely on $t$ with bounded real
direction. The scalar Jensen and Harnack argument for \eqref{flat:bad}
therefore applies with one coordinate. Both partitions by adjacent
pairs in the four-block argument satisfy \eqref{rul:mean} up to
a fixed factor. Thus if no descendant retained the small fixed
deficit $\eta$ on the larger disc, the three-circles comparison
would give
\[
 \eta\frac{\log(1/R)}{2s_1}
 \le\cst_T\big(n^{-c}+\sqrt R+R^2+R^6\log(1/R)\big).
\]
For fixed $\eta>0$ divide by $\log(1/R)/s_1=4(\log s_1)/s_1$.
Since $\sqrt R=s_1^{-2}$, the right side after division is at most
$\cst_T(n^{-c}\log n+1/(s_1\log s_1))$. Take the lower threshold
on $s_1$ sufficiently large in terms of $T,\eta$, then $n$ large,
to obtain a contradiction. Iterating $s_1\mapsto4\log s_1$
down to the fixed threshold costs $O(\log\log n)$ in logarithmic
length. Indeed the cost per step is at most $\cst\log s_1$, and for
large $s_1$, $\log(4\log s_1)\le(\log s_1)/2$. The geometric sum is
$O(\log(B_{\rm rul}\log n))=o(\log n)$.
Shifting centers by half the final fixed radius at a time and
restoring the deficit takes only a bounded number of further
steps for fixed $T$, with all real intervals inside $[-T-1,T+1]$.
The length condition therefore persists.

At each $t\in[0,T]$ the resulting deficit and the Robin endpoint
argument starting at $n^\beta$ give a unit vector on $I_n$ with
residual at most $\ee^{-n^\beta/8}$ for the moved operator at $E'$.
Indeed the total logarithmic drop on the descendant of length $l'$
is at least $\eta l'/2$. Levels outside the window of radius
$\ee^{-n^\beta/2}$ contribute $O(l'\ee^{-n^\beta})$, while each
other level contributes at most $\cst_0 l'$. Thus for the number
$N'$ in this window, $\mathbb E N'\ge(\eta/2-o(1))/\cst_0$.
By the endpoint calculation the expected sum of squared residuals
is $O(l'\ee^{-n^\beta/2})=o(\ee^{-n^\beta/4}\mathbb E N')$.
Some realization and level therefore give residual at most
$\ee^{-n^\beta/8}$. In each standard placement the distance to
the spectrum is at most $\ee^{-n^\beta/8}+\cst\ee^{-cM^2}<w$,
giving $K(y,t\theta)\ge1$.

Finally, for every unit $\theta$ one has
\[
 \int_0^T t^{k-1}|J_0(t\theta)|\dd t
 = T^k\int_0^1 u^{k-1}|J_0(Tu\theta)|\dd u
 \ge c_{\mathfrak d,k} T^k .
\]
Indeed the weighted integral on $[0,1]$ defines a norm on polynomials
of degree at most $p_*$, which controls the modulus of the constant
coefficient. The discarded set where $|J_0|<\varrho^{1/4}$ costs
at most $T^k\varrho^{1/4}/k$. Hence \eqref{rul:radial} implies
$c_{\mathfrak d,k}T^k\le\cst_4 T^j$ on letting $n$ tend to infinity for fixed
$T$. Since $k>j$, arbitrarily large $T$ give a contradiction.
This proves the kernel identity. The rank and tensor assertions
follow by rank-nullity and symmetry of the derivative tensors.
Disintegrating the centered law yields the conditional assertion.
\end{proof}

\subsection{Choosing a direction for the phase scan}

Fix a source chart $f$ at $x$ and an auxiliary chart $G$ at $y$
with $f(x)=G(y)=E$. Denote the respective gradients by $a$ and $b$.
Use the subscripts $\mathrm{s}$ and $\mathrm{a}$ for the source
and auxiliary, respectively. For either label let $U$ be the common
kernel of its jet rows, let $V=U^\perp$ be its visible space and
denote orthogonal projection to $V$ by $\pi$. By
Proposition~\ref{prop:shapes} all such spaces may be taken from a
countable family. At the auxiliary point the gradient $b$ belongs
to $V_{\mathrm a}$ and the Hessian of $G$ restricted to
$V_{\mathrm a}\cap b^\perp$ is nonsingular. The corresponding
statements hold at the source. We use the convention that the form
on a zero-dimensional space is nonsingular.

When $V_{\mathrm s}=V_{\mathrm a}=V$, let $H_V$ be the compression
of $D^2G(y)$ to $V$. Call the pair regular if
\begin{equation}\label{geo:rank}
 \R b+H_V\big(V\cap(a-b)^\perp\big)=V .
\end{equation}
For $a\ne b$ the second summand consists of the gradients in $V$
of auxiliary first derivatives in the tangent directions of the
contact hypersurface $G(y+\theta)=f(x+\theta)$ inside $V$.

\begin{prop}\label{geo:selection}
For almost every source in the centered law, also allowing a fixed
site translation, there is a unit $d\in V_{\mathrm s}$ with $a\cdot d>0$.
For $\pi_E$-almost every auxiliary with $(a-b)\cdot d\ne0$ one of
the following cases holds.
\begin{enumerate}[\upshape (i)]
 \item $a\notin V_{\mathrm a}$.
 \item $V_{\mathrm s}=V_{\mathrm a}$ and the pair is regular.
 \item $V_{\mathrm s}\subsetneq V_{\mathrm a}$ and $b\notin V_{\mathrm s}$.
\end{enumerate}
For an isometry $\mathsf{B}:\R^{\mathfrak d-1}\to d^\perp$ let
$d_z=d+\mathsf{B}z$. Then
\[
 \int (a-b)\cdot d_z\dd\pi_E(y)=D_E a\cdot d_z .
\]
For every $\e>0$ there is a sector $|z|\le z_0$ of positive radius
with $a\cdot d_z\ge a\cdot d/2$. Up to any prescribed loss of
$\pi_E$-mass one can retain finitely many disjoint compact pieces
on which either $|(a-b)\cdot d_z|\le 3\e/4$ throughout the sector
or a fixed case above holds with uniform strict bounds and
$|(a-b)\cdot d_z|\ge\e/4$ throughout the sector.
\end{prop}

\begin{proof}
Fix a typical energy. For each $V$ let $\mu_V$ denote the distribution
of $b$ on labels with $V_{\mathrm a}=V$ under $\pi_E$.
Suppose first that $\dim V\ge2$. On the smooth level hypersurface
near a retained point consider the map
\[
 y'\longmapsto \frac{\pi\nabla G(y')}{|\pi\nabla G(y')|}.
\]
With $\widehat b=b/|b|$, at the marked point the differential
on $h\in V\cap b^\perp$ is
\[
 \frac{(I-\widehat b\widehat b^t)\pi D^2G(y)h}{|b|}
 =\frac{\pi_{V\cap b^\perp}D^2G(y)h}{|b|}.
\]
This is invertible by the tangential Hessian bound. By the coarea
formula and the density in
Proposition~\ref{geo:charts} the angular projection of $\mu_V$ is
absolutely continuous on the unit sphere of $V$. Thus $\mu_V$
assigns zero mass to every proper linear subspace of $V$. This
last conclusion also holds if $\dim V=1$ because $b\ne0$.
Applying the conclusion to the countably many intersections of
visible spaces shows that $a\notin V_{\mathrm a}$ whenever
$V_{\mathrm s}\not\subset V_{\mathrm a}$ outside a null set
of sources. If $V_{\mathrm s}\subsetneq V_{\mathrm a}$, applying the same measure-zero proper-subspace exclusion gives $b\notin V_{\mathrm s}$ for almost every auxiliary.

For a common visible space $V$ of dimension one, regularity follows
from $b\ne0$. Suppose $\dim V\ge2$. The affine hyperplane
\[
 \Lambda_y=b+H_V(V\cap b^\perp)
\]
does not contain zero, since the compression of $H_V$ to
$V\cap b^\perp$ is invertible. If \eqref{geo:rank} fails for
$a\ne b$, choose a nonzero $v\in V$ orthogonal to both summands.
Then $v\perp b$ and $H_V v$ is a nonzero multiple of $a-b$ by
symmetry. Indeed $H_Vv$ annihilates $V\cap(a-b)^\perp$ and its projection to $V\cap b^\perp$ is nonzero by invertibility of the compression there. Hence $a\in\Lambda_y$.

The intersection of two distinct affine hyperplanes is empty or
is contained in a proper linear subspace of $V$, since adjoining
the origin to an affine space of codimension two raises its dimension
by at most one. Hence any finite family of distinct hyperplanes
of mass at least $1/k$ has cardinality at most $k\mu_V(V)$ by
additivity modulo null intersections. Taking the union over $k$
gives countably many positive-mass hyperplanes, with at most one
through $\mu_V$-almost every $a$. For the others, Fubini gives
\[
 \int_{\{\mu_V(\Lambda_y)=0\}}\int_V\1_{\Lambda_y}(a)
           \dd\mu_V(a)\dd\pi_E(y)=0 ,
\]
with $y$ restricted to this class. Consequently if
failures with $a\ne b$ have positive auxiliary mass they are
concentrated on a single hyperplane through $a$. These statements
pass to the joint law without a measurable enumeration of the
hyperplanes. Indeed the conditional mass of pairs with $a\in\Lambda_y$
and zero hyperplane mass vanishes, as does the mass of triples with
two incidences through the same source and distinct positive-mass
hyperplanes. The incidence relations and their conditional integrals
are measurable functions of the jets and the energy.

In the case of positive failure mass take the unit normal $d\in V$
of that hyperplane, oriented so $a\cdot d>0$. This is possible
since the hyperplane omits zero. Every remaining failure then
has $(a-b)\cdot d=0$. Otherwise take $d=a/|a|$.
By \eqref{geo:mean},
$\int(a-b)\cdot d_z\dd\pi_E=D_E(a-\int b\dd\mathfrak b_E)\cdot d_z$.
For a common velocity bound $C$ choose $z_0$ with
$2Cz_0\le\min(\e/4,a\cdot d/2)$. Then
$|(a-b)\cdot(d_z-d)|\le 2C|z|$ and $a\cdot d_z\ge a\cdot d/2$.
Split the pieces at $|(a-b)\cdot d|=\e/2$.
On the larger-speed part use a countable exhaustion by lift charts,
fixed kernels and strict bounds on the nonzero quantities. In
case \textup{(ii)} take a lower bound on the least singular value
of the full row rank test in \eqref{geo:rank} in orthonormal frames.
Inner regularity yields the finite compact collection, with any
further finite subdivisions at an arbitrarily small additional cost.
\end{proof}

\subsection{Contact surfaces and a regular offset}

Fix a source and a compact auxiliary piece $S$ at energy $E$ in the
sector just chosen. We consider pieces on which the relative speed is
bounded away from zero. The estimate concerns lifts
\[
 Y_j=y_0+j\omega-p_j,\qquad p_j\in\Z^{\mathfrak d},\qquad
 \dist(Y_j,S)\le \cst r
\]
for indices $j$ in an integer interval of length at most $\cst n$.
The common base $y_0$ and the starting index are arbitrary.
Take small lift charts to ensure uniqueness of each lift for a given
index. We call a solution of
\begin{equation}\label{geo:contact}
 G(Y_j+rt d_z)=f(x+rt d_z),\qquad
 0<c_-\le t\le c_+<1/2
\end{equation}
a contact. We allow a fixed enlargement of the test interval inside
$(0,1/2)$ throughout. At $t=0$ the difference of the two sides is
$O(r)$. On every fixed interval $|t|\le\cst_{\rm ext}$ its derivative
divided by $r$ has modulus bounded below for all large $n$, uniformly in
$z$. Indeed the normalized derivative is within $O(r)$ of
$(b-a)\cdot d_z$ for $b$ at a representative of $S$ at distance
$O(r)$ from $Y_j$. Orient the difference $D$ so that $D'/r\ge c>0$.
If $|D(0)|\le Cr$, choose $\cst_{\rm ext}>C/c+1$. Then
\[
 D(-\cst_{\rm ext})\le r(C-c\cst_{\rm ext})<0,\qquad
 D(\cst_{\rm ext})\ge r(c\cst_{\rm ext}-C)>0 .
\]
This gives a unique root $t=\psi_j(z)$ even when it lies outside
the test interval. Every positive-order derivative of $D$ in $(t,z)$
of fixed order is $O(r)$ there, so implicit differentiation starting
with $D_z\psi_j=-(\partial_z D)/(\partial_t D)$ gives uniform
bounds at each fixed order. These assertions also hold for smooth
models with the same uniform estimates.

\begin{lemma}\label{geo:offset}
Fix positive integers $k,B_2$. For any prescribed list of at most
$n^{B_3}$ pairs of such root functions, with uniform bounds through
order $k+1$, the following implication holds simultaneously outside
a set of offsets of measure $o(1)$ for sufficiently large fixed $A$.
\begin{equation}\label{geo:near}
 |\psi_j(z)-\psi_l(z)|\le 8n^{-A}
 \quad\Longrightarrow\quad
 \max_{0\le i\le k}\|D^i\psi_j(z)-D^i\psi_l(z)\|\le n^{-B_2}.
\end{equation}
The exceptional measure bound is uniform over lists satisfying the
given bounds. The exceptional set can depend on the list.
\end{lemma}

\begin{proof}
Polarization recovers derivatives of orders $1$ through $k$ from
pure derivatives in finitely many fixed directions in the offset
space. Fix such a direction and restrict one difference to parallel
lines. Divide each chord of the offset ball into $O(n^{B_2+1})$
intervals of length at most $n^{-B_2-1}$. If the derivative of
order $i$ exceeds $c_k n^{-B_2}$ in modulus at one point, its modulus
is at least $c_k n^{-B_2}/2$ on the interval by the next derivative
bound. Here $c_k>0$ is chosen sufficiently small for polarization.
The set where the difference has modulus at most $8n^{-A}$ then has
length $O_k(n^{-(A-B_2)/i})$ on the interval. Indeed for a set
of length $s_0>0$ choose $i+1$ points separated by $s_0/(3i)$.
The divided-difference mean value formula gives
\[
 \frac{c_k n^{-B_2}}{2i!}\le8(i+1)n^{-A}(3i/s_0)^i.
\]
Fubini and the union bound over intervals, directions, orders and pairs
give exceptional measure at most
$\cst_k n^{B_3+B_2+1-(A-B_2)/k}=o(1)$ for $A>B_2+k(B_2+B_3+3)$.
The value bound follows from the premise.
\end{proof}

\begin{lemma}\label{geo:pull}
Suppose the difference of the two sides of \eqref{geo:contact},
viewed as a function of displacement $\theta=rt d_z$, has derivative
in a fixed unit direction $e$ of modulus bounded below near zero.
Write its zero surface as $\theta=u+\mathcal W_j(u)e$, $u\in e^\perp$,
using the implicit function theorem. At a pair of contacts in the
test interval satisfying \eqref{geo:near} one has
\begin{equation}\label{geo:pull-bound}
 \|D^i\mathcal W_j(0)-D^i\mathcal W_l(0)\|
 \le \cst_k r^{1-i}(n^{-B_2}+r^k),\qquad 0\le i\le k .
\end{equation}
In particular, for any fixed $p,D_1$, these errors through order $p$
are at most $n^{-D_1}$ on choosing $k,B_2$ sufficiently large before $A$.
\end{lemma}

\begin{proof}
The physical graphs have uniformly bounded derivatives of each fixed
positive order on a fixed neighborhood of zero, with
$\mathcal W_j(0)=O(r)$. Let $\pi_e$ denote projection to $e^\perp$.
In normalized coordinates use the parametrization
\[
 \widehat u_j=\pi_e(\psi_j d_z),\qquad
 \widehat v_j=\langle e,\psi_j d_z\rangle,\qquad
 \widehat{\mathcal W}_j(\widehat u_j)=\widehat v_j,\qquad
 \widehat{\mathcal W}_j(U)=r^{-1}\mathcal W_j(rU).
\]
Since $D_z(\psi_j d_z)=d_zD_z\psi_j+\psi_j\mathsf B$, subtracting
multiples of the last column gives
\[
 |\det[D_z(\psi_j d_z),d_z]|
 =|\psi_j|^{\mathfrak d-1}|\det[\mathsf B,d]|
 =|\psi_j|^{\mathfrak d-1}\ge c_-^{\mathfrak d-1}.
\]
The columns of $D_z(\psi_jd_z)$ span the
tangent space to the contact surface and their exterior product
has norm bounded below on the test annulus. The component of
the unit normal along $e$ is bounded away from zero by transversality
and the upper gradient bound. Hence projection to $e^\perp$
preserves a fixed lower volume bound and $D_z\widehat u_j$ has
uniformly bounded inverse.
The chain rule for the local chart parametrization and
\eqref{geo:near} give $O_k(n^{-B_2})$ differences in the derivatives
of the normalized graphs through order $k$ at their respective
arguments. The same bounds hold at the common argument
$\widehat u_j(z)$ by the next derivative bounds. On a fixed ball
containing the segments from those arguments to zero, the derivatives
of order $k+1$ are bounded by $r^k\sup\|D^{k+1}\mathcal W_j\|=O_k(r^k)$
in the corresponding physical variables. With $U=\widehat u_j(z)$
and $D_*=\widehat{\mathcal W}_j-\widehat{\mathcal W}_l$,
Taylor expansion gives
\[
 \|D^iD_*(0)\|
 \le\sum_{a=0}^{k-i}\frac{\|D^{i+a}D_*(U)\||U|^a}{a!}
    +\cst_k r^k |U|^{k+1-i}
 \le\cst'_k(n^{-B_2}+r^k).
\]
Multiplication by $r^{1-i}$ proves \eqref{geo:pull-bound}.
For $i\le p$ the right side is bounded by
$\cst_k(n^{p a_+-B_2}+n^{-a_-(k+1-p)})$, so one may take
$k>p+(D_1+2)/a_-$ and $B_2>D_1+2+p a_+$.
\end{proof}

At the source it suffices throughout to replace $f(x+\theta)$ by
\[
 F_{\mathrm s}(\theta)=f(x+\pi_{\mathrm s}\theta) .
\]
Indeed all positive-order derivative tensors at $x$ vanish on
insertion of a vector of $U_{\mathrm s}$. By Taylor's theorem
the replacement costs $O_K(r^{K+1})$ in values and $O_K(r^K)$
in first derivatives on $|\theta|\le\cst r$ for every fixed $K\ge1$.
Choosing $K a_->A+1$ yields a change of $o(n^{-A})$ in the
normalized root times on pieces with relative speed bounded below.
The replacement function itself is independent of $K$.

\subsection{Representatives on fixed transverse sections}

On a fixed auxiliary piece with $\dim V_{\mathrm a}<\mathfrak d$ use
$U=U_{\mathrm a}$, $V=V_{\mathrm a}$ and $\pi=\pi_{\mathrm a}$.
The jet identities at a single point express formal invariance under
translation by $U$. In using a whole compact piece one must also
control possible differences between distinct base points on that
piece. We do so by pairing points with the same full jet separately
at each scale.

\paragraph{Scale hierarchy guide.}
We use a dyadic radius $m\asymp n^{\delta_{\rm anc}}$ with
$\delta_{\rm anc}>0$ sufficiently small. For a fixed sufficiently
large derivative exponent $B_{\rm anc}$ and small $\zeta_{\rm anc}>0$
the relevant scales satisfy
\[
 1\ll m\ll n,\qquad
 \max\{\ee^{-n^{\kappa_{\rm anc}}},\ee^{-m^{c_{\rm anc}}}\}
 \ll \ee^{-n^{\zeta_{\rm anc}}}\ll r\ll m^{-B_{\rm anc}}.
\]
For these separations it suffices to impose $\zeta_{\rm anc}<\min(\kappa_{\rm anc},\delta_{\rm anc}c_{\rm anc})$ and $\delta_{\rm anc}B_{\rm anc}<a_-$.
The projected phase error has exponent $\kappa_{\rm anc}>0$.
The $m$-box transfers spectral information under perturbations of
size $O(r)$ with stretched exponential errors, for which
$c_{\rm anc}>0$ denotes a sufficiently small exponent. The larger
energy window on the common box of length comparable to $n$ detects
the resulting vectors. Its exponent is chosen last.

\begin{lemma}\label{geo:anchor}
Take a sufficiently small compact auxiliary piece $S$ as above, with
the uniform estimates of Lemma~\ref{geo:uniform} and the uniform
conditions of Propositions~\ref{prop:line-trace},
\ref{prop:line-labels} and~\ref{prop:line-cover}. Impose also
the growing comparison \eqref{jet:many} for centered Dirichlet boxes
of dyadic radius $m$ with cutoff $m^2$, at a positive rational
proximity exponent smaller than $c_1$ of Lemma~\ref{geo:uniform}
and the exponent of Proposition~\ref{jet:limits}.
For each $\eta>0$ and each sufficiently large $n$ there is a compact
$S_n\subset S$ with $\pi_E(S\setminus S_n)<\eta$. For lifts $Y_j$ as
in \eqref{geo:contact}, each with a chosen $y_j\in S_n$ satisfying
$|Y_j-y_j|\le \cst r$, one can make the following replacements.
There are a bounded number of vectors $t_i\in U$ (called anchors)
and corresponding smooth functions on projected charts
\[
 g_i(u)=G(u+t_i),\quad u\in V,\qquad G_i(Z)=g_i(\pi Z).
\]
Each $j$ is assigned to one anchor and one shifted lift
\begin{equation}\label{geo:shifted}
 W_j=Y_j-PZ_j=y_0+k_j\omega-p''_j,\quad
 Z_j=(q_j,p'_j)\in\Z^{\mathfrak d+1},\quad k_j=j-q_j,\quad |Z_j|\le \cst n .
\end{equation}
The lifts $W_j$ are bounded. Each shifted index $k_j$ has bounded
multiplicity. For every fixed $K\ge1$ and $|\theta|\le\cst r$ one has
\begin{equation}\label{geo:anchor-model}
 G(Y_j+\theta)=G_i(W_j+\theta)+O_K(r^{K+1}),\qquad
 \nabla G(Y_j+\theta)=\nabla G_i(W_j+\theta)+O_K(r^K).
\end{equation}
The projected point $\pi W_j$ lies within $O(r)$ of the projection
of a point of $S$ at height $t_i$ with the same full jet as $y_j$.
All constants are uniform in $n$, the starting index, the chosen
lifts and the anchor values. They may depend on $S$ and $\eta$.
\end{lemma}

\begin{proof}
Choose on $S$ a fixed list of derivative coordinates including
the energy, as in \eqref{eq:line-density}. Denote the list by
$J=(G,p)$, where $p$ consists of $\dim V-1$ derivatives, with the
empty list allowed. Its differential has rank $\dim V$ and its
rows annihilate $U$ at the marked points. Thus $(J,t)$ with
$t=(1-\pi)y$ are smooth coordinates near the piece, with inverse
$y=\mathcal Y(J,t)$ on a rectangle after subdivision. By the change
of variables and the disintegration in Proposition~\ref{geo:charts},
on $S$ at $J=(E,p)$ the conditional density is
\[
 \dd\pi_E=|\det D_{(J,t)}\mathcal Y(E,p,t)|\dd p\dd t,
\]
bounded on compact subrectangles. Take compact margins within the rectangle.
The required uniform conditions on $S$ can be imposed
on a countable exhaustion before disintegration. In particular the
bound in \eqref{eq:line-density} and its starting threshold are
uniform for the targets on the piece. We take the uniform growing
jet and middle trace estimates for the fixed exponents used below,
which can be chosen from countable lists.

\emph{Choosing the anchors.}
At each fixed $J$, Proposition~\ref{prop:line-labels} bounds the
number of full jets on the fiber. Proposition~\ref{prop:line-cover}
applied at a dyadic length comparable to $n$ covers that fiber by
a bounded number of projected neighborhoods modulo shifts of height
$O(n)$. Intersect the resulting classes with classes of identical
full jets. By subtracting the shifts to a common representative and
decreasing the positive exponent, we obtain a partition into at most
$L_{\rm anc}$ sets such that two members $y,b_*$ of any one set have
identical jets and satisfy
\begin{equation}\label{geo:anchor-pair}
 |\pi(y-b_*-PZ)|\le\ee^{-n^{\kappa_{\rm anc}}}
 \quad Z\in\Z^{\mathfrak d+1},\quad |Z|\le\cst n,\quad |PZ|\le\cst .
\end{equation}
To see uniformity in $J$, let $r_V=\dim V$. For any finite
sample of distinct jets at one target, the phase--index count in
Proposition~\ref{prop:line-labels} gives, for all sufficiently
large dyadic $N$ depending on the sample,
\[
 c\,N_{\rm jet} N |Q| \varrho^{r_V}
       \le 4N\cst_* (\cst_1+1)^{r_V}\varrho^{r_V},
\]
where $N_{\rm jet}$ is the sample size and $Q$ is the fixed flat
cell. The frame, the density bound and the upper bound for
$\|D\|$ are fixed on the piece. Canceling $N\varrho^{r_V}$
bounds the number of jets on every fiber. The scale in this
argument can be arbitrarily large, independently of the scale
used to cover that fiber by projected neighborhoods. Only the
latter cover has to be constructed at the specified length.
The partition can vary with $J$ and $n$. We use only the closed
relation of having identical jets, common $J$ and
\eqref{geo:anchor-pair} on $S\times S$.

Sample $M_{\rm anc}$ independent heights from normalized Lebesgue
measure on the fixed $t$ rectangle. For a point $\mathcal Y(J,t)\in S$
denote by $b(J,t)$ the probability that a single sampled height
$t'$ yields a point $\mathcal Y(J,t')$ in $S$ related to the first
point. The function is measurable by the closed relation.
For each $J$, the part of the fiber with $b(J,t)<\delta$ has normalized
volume at most $L_{\rm anc}\delta$. Indeed each class meeting this
part is contained in the successful section for one member with
probability below $\delta$. Thus even the outer volume of each such
class is bounded by $\delta$. On the remaining part the failure
probability for all samples is $(1-b(J,t))^{M_{\rm anc}}
\le\exp(-\delta M_{\rm anc})$. Thus, writing $S_n$ for the covered set,
\[
 \mathbb E\,\pi_E(S\setminus S_n)
 =\int_S (1-b(J,t))^{M_{\rm anc}}\dd\pi_E
 \le\cst_S\big(L_{\rm anc}\delta+\ee^{-\delta M_{\rm anc}}\big)
\]
by Tonelli and the uniform density bound.

Choose first $\delta$ small and then $M_{\rm anc}$ large to make the
bound less than $\eta$. Some fixed choice of the heights $t_i$ then
suffices. The covered set $S_n$ is compact by the closed relation
and the finiteness of the list.

For $y_j\in S_n$ choose a related point
$b_j=\mathcal Y(J(y_j),t_i)$ at one successful height and take
$Z_j$ from \eqref{geo:anchor-pair}. Formula \eqref{geo:shifted}
defines a bounded lift by the last bound in \eqref{geo:anchor-pair}.
We have
\[
 \pi(W_j-b_j)=\pi(Y_j-y_j)+O(\ee^{-n^{\kappa_{\rm anc}}}).
\]
Expand $G$ at $y_j$ and at $b_j$ using the identical jets. Every
positive derivative tensor at either point vanishes on insertion
of any vector in $U$. The projected increments differ by at most the displayed
error and have size $O(r)$ after adding the scan displacement.
For the common Taylor polynomial of degree $K$ the value difference
at these projected arguments is $O_K(\ee^{-n^{\kappa_{\rm anc}}})$
by the derivative bounds. The remainders are $O_K(r^{K+1})$ for
the values and $O_K(r^K)$ for their gradients. This gives
\eqref{geo:anchor-model}. On pieces with relative speed bounded below,
the displacement in root time is $O_K(r^{K+1}/r)=o(n^{-A})$ if
$Ka_->A+1$.

\emph{Multiplicity.}
Fix an anchor and a common shifted index $k_j=k$. Since the lifts
are bounded, only a bounded number of integer vectors $p''_j$ can
occur. Consider the indices giving one common lift $W$. Fix one
of these indices $j_0$. The points $b_j$ all have the same height vector
$t_i$ and have projections within $O(r)$ of $\pi W$, so
$|b_j-b_{j_0}|=O(r)$. Moreover, with
$\theta_j=y_{j_0}+P(Z_j-Z_{j_0})-y_j$,
\begin{equation}\label{geo:anchor-increment}
 |\theta_j|=O(r),\qquad
 \pi\theta_j=\pi(b_{j_0}-b_j)+O(\ee^{-n^{\kappa_{\rm anc}}}).
\end{equation}
The first estimate uses $Y_j-Y_{j_0}=P(Z_j-Z_{j_0})$ exactly.
The second follows by subtracting the two projected comparisons.

Use a common centered box of dyadic radius $m$ with Dirichlet data
and Fourier cutoff $m^2$. For a point $y$ of $S$ let $\mathcal I(y)$
be the indices of its ordered levels in $E\pm\ee^{-m^{c_1}}$.
Take $c_1$ equal to the smaller rational exponent in the hypotheses
of this lemma. This enlarges the capture window of
Lemma~\ref{geo:uniform}. The proximity test in \eqref{jet:many}
at that exponent includes every member of $\mathcal I(y)$.
Take $B_{\rm anc}$ sufficiently large for the growing Taylor
comparison following \eqref{jet:many} and for the sum of the
derivative bounds of the $2m+1$ individual projections. We can take
$0<\delta_{\rm anc}<a_-/(2B_{\rm anc})$. Thus for the ordered
projections $P_i$ and $|\theta|\le\cst r$ we have
\[
 \sum_i\|P_i(y+\theta)-P_i(y)\|
 \le\cst m^{B_{\rm anc}}r
 \le\cst' n^{\delta_{\rm anc}B_{\rm anc}-a_-}=o(1).
\]

The centered vectors at $b_j$ and $b_{j_0}$ have scalar product
tending uniformly to one by continuity on the compact graph.
To verify intersection of the index lists, write $P$ and $Q$ for
the projections at $b_{j_0}$ onto the indices of $\mathcal I(b_j)$
and $\mathcal I(b_{j_0})$, respectively. Extend both by zero.
Writing $u,v$ for the two centered vectors in that order gives
\[
 \|(1-P)u\|+\|(1-Q)v\|=o(1),\qquad
 |\langle Pu,Qv\rangle|=1-o(1).
\]
The first term uses the summed change of the projections.
Disjoint lists would give $PQ=0$ by self-adjointness at the
common real phase. A common ordered level at $b_j$ takes a value within
$\ee^{-m^{c_1}}$ of $E$ after the increment $b_{j_0}-b_j$.
By the growing Taylor comparison, every level in $\mathcal I(y_j)$
after the increment $\theta_j$ is within $\ee^{-m^{c_2}}$ of $E$
for some $c_2>0$. Indeed the jets at $b_j$ and $y_j$ are identical
and the common Taylor polynomial through
$\lfloor c' m^{c_1}/\log m\rfloor$ for sufficiently small $c'>0$
is independent of the $U$ component by \eqref{flat:mixed}.
This order is allowed by \eqref{jet:many} with proximity
exponent $c_1$. The Taylor tails and coefficient
errors are stretched exponentially small. The projected error in
\eqref{geo:anchor-increment} is absorbed by the real eigenvalue
Lipschitz bound after decreasing $c_2$.
In detail one may first replace $\theta_j$ by
$\theta_j+\pi(b_{j_0}-b_j-\theta_j)$. The two projected arguments
then agree exactly. The coefficient errors sum to at most
$\cst\exp(-m^{c_1}/8)\sum_\alpha(\cst r)^{|\alpha|}/\alpha!
\le\cst\exp(-m^{c_1}/8+\cst' r)$.
For $p=\lfloor c'm^{c_1}/\log m\rfloor$ the two Taylor tails
are bounded by
\[
 \cst(\cst m^{B_{\rm anc}}r)^p
 \le\cst\exp\big(p(\log\cst'-(a_-/2)\log n)\big)
 \le\ee^{-c''m^{c_1}} .
\]
Undoing the replacement costs
$O(\exp(-n^{\kappa_{\rm anc}}))$. It suffices to take
$0<c_2<c_1$ with $\delta_{\rm anc}c_2<\kappa_{\rm anc}$.

Choose $R_{\rm obs}$ such that all normalized centered vectors on
$S$ have norm at least $3/4$ on $[-R_{\rm obs},R_{\rm obs}]$.
Uniform capture and the bound on the change of the projections
give a unit vector at each moved phase with norm at least $1/2$
on this interval and residual at most $\ee^{-m^{c_2}}$.
The shifted box is precisely at phase $y_{j_0}$ with center
$j-j_0$ since $q_j-q_{j_0}=j-j_0$.
On each side of that center take a cut in the outer quarter by
Lemma~\ref{lem:cuts}, with witnessing length $m^{c_3}$ for
$0<c_3<c_2/2$ sufficiently small that the required intervals fit.
The inhomogeneous term in the true equation has norm bounded by
$\ee^{-m^{c_2}}+\cst\ee^{-c m^2}$. The resolvent on each witnessing
interval has norm at most $\ee^{o(m^{c_3})}$ and exponentially small
central-to-end entries. Thus on each cut bond the sum of the
two absolute entries is at most
\[
 \cst\ee^{-cm^{c_3}}+\ee^{o(m^{c_3})}
    (\ee^{-m^{c_2}}+\cst\ee^{-c m^2})\le\ee^{-c'm^{c_3}}.
\]
Cutting and extending by zero adds at most twice this bound to the
residual, giving $\le\ee^{-m^{c_{\rm anc}}}$ for $0<c_{\rm anc}<c_3$,
while retaining the same observation mass.
All supports fit in the middle half of a common box of length
comparable to $n$, with a sufficiently large fixed comparison
constant. Project the cut vectors into its window of width
$\exp(-n^{\zeta_{\rm anc}})$ about $E$, where
$0<\zeta_{\rm anc}<\delta_{\rm anc}c_{\rm anc}/2$ is also smaller
than $\kappa_{\rm anc}$. Writing $N\asymp n$ for the length of the common box, we have
$\exp(-n^{\zeta_{\rm anc}})\le
  \exp(-N^{\zeta_{\rm anc}/2})$ for all large $n$.
Thus the middle trace bound for the latter window also bounds
the trace for the window used here.
Write $Q$ for the projection, $A_j$ for the interval of radius
$R_{\rm obs}$ about $j-j_0$ and $v_j$ for the cut vector of norm at most one.
The spectral theorem gives
\[
 \|(1-Q)v_j\|\le \ee^{n^{\zeta_{\rm anc}}-m^{c_{\rm anc}}}=o(1),
 \qquad \tr(\1_{A_j} Q)\ge\|\1_{A_j}Qv_j\|^2\ge (1/2-o(1))^2.
\]
The centers are distinct integers. Hence the class size is at most
$5\sum_j\tr(\1_{A_j}Q)\le 5(2R_{\rm obs}+1)\tr(\1_{\rm middle}Q)$
for large $n$, bounded by Proposition~\ref{prop:line-trace}.
This proves the asserted multiplicity.
\end{proof}

For full rank use the original function, the identity projection
and $W_j=Y_j$ with no mass loss or shift. Thus in every rank we
have a bounded list of models depending only on the indicated visible
variables. The profile in each model has a nonzero gradient and
a nonsingular tangential Hessian at the transverse representatives
by Proposition~\ref{prop:shapes}. The lower bounds can be chosen
uniformly by compact subdivision and persist near those representatives
by the uniform derivative bounds.

\subsection{Mixed differences of lifted translates}

We give a counting lemma that permits both scalar and vector data.
Throughout this subsection $P(q,p)=q\omega-p$. The output projection
$\mathcal L$ is the orthogonal projection to the complement of a
saturated kernel, including the identity for kernel zero.
Orthonormal coordinates may be used
in the image. For $Z\in\Z^{\mathfrak d+1}$ with $\|Z\|_\infty\le\cst_1 n$, one has
\begin{equation}\label{geo:proj-arith}
 \mathcal L(PZ)=0\quad\hbox{or}\quad
 |\mathcal L(PZ)|\ge c_{\mathcal L,\cst_1,\omega} n^{-\tau}.
\end{equation}
For the projection with a nonzero kernel, adjoin the fixed integer
generators of that kernel under $P$ and take the minors of the
resulting image columns. Each minor is affine integral in $\omega$
with coefficients $O(n)$ since terms with repeated copies of
$\omega$ vanish. If the projection is nonzero, some minor is nonzero.
The Diophantine bound, or integrality for a constant minor, yields
\eqref{geo:proj-arith} by division by the fixed volume of the
generator images. The identity case follows by testing individual
coordinates.

For a bounded convex polyhedron $\mathcal P$ in a fixed bounded lift
region with a bounded number of faces and $\cst_0>0$ fixed, one has
\begin{equation}\label{eq:geo-poly}
 \#\{(q,p)\in\Z^{\mathfrak d+1}:|q|\le \cst_0n,\ P(q,p)\in\mathcal P\}
  =(2\lfloor \cst_0n\rfloor+1)\Leb(\mathcal P)
       +O(n^{1-\xi_{\rm pol}})
\end{equation}
for some $\xi_{\rm pol}>0$. Indeed let
$\xi>0$ be a box discrepancy exponent and choose a mesh of side
comparable with $n^{-\xi/(\mathfrak d+2)}$ in each of the boundedly
many intersected fundamental domains. For side length $h$ there are
$O(h^{-\mathfrak d})$ cubes in total and $O(h^{1-\mathfrak d})$ meet
the boundary since the number of faces is bounded. The normalized
error after summing over cubes is at most
\[
 \cst\big(h^{-\mathfrak d}n^{-\xi}+h^{1-\mathfrak d}h^{\mathfrak d}\big)
 \le\cst'\big(n^{-2\xi/(\mathfrak d+2)}+n^{-\xi/(\mathfrak d+2)}\big).
\]
This proves \eqref{eq:geo-poly} with $\xi_{\rm pol}=\xi/(\mathfrak d+2)$.
The implied constant is independent of the orientations of the faces.

Choose the powers in the following order.
\begin{align}
 c_{\rm ph}&=\frac{\min(1,\xi_{\rm pol})}{100(\mathfrak d+1)},\qquad
 \beta_{\rm ph}=c_{\rm ph}/4,
 \notag\\
 k&\ge2,\quad k(c_{\rm ph}-\beta_{\rm ph})>\tau+2,\notag\\
 D_{\rm ph}&>kc_{\rm ph}+2\tau+6,\qquad
 0<\sigma<\min\{\beta_{\rm ph},c_{\rm ph}/(4k2^k)\}.
 \label{eq:geo-powers}
\end{align}
Here $k$ is an integer. The mesh for the mixed differences is
$\delta=n^{-c_{\rm ph}}$.

\begin{lemma}\label{geo:cubes}
Let $\mathcal A_0\subset[-\cst_0 n,\cst_0 n]\cap\Z$ and assign to each
$q\in\mathcal A_0$ one lift $w_q=P(q,p_q)$ in a fixed bounded region.
In each cube of the $\delta$-mesh meeting these lifts suppose that
$\Phi$ is smooth on a neighborhood of their convex hull in that cube.
It takes values in the image of $\mathcal L$ and may depend on the
cube. At every such lift $w$ let
$n^{-\beta_{\rm ph}}\le\lambda(w)\le \cst_2$. Assume
\[
 \|D^k\Phi(w)\|\ge c_k\lambda(w)^{-k},\qquad
 \|D^i\Phi(w')\|\le\cst_i\lambda(w)^{-i}
 \quad(i=k,k+1)
\]
for every $w'$ in the same convex hull. Assume also
\begin{equation}\label{geo:cube-values}
 \Phi(w_q)=u_*+\mathcal L(PZ_q)+O(n^{-D_{\rm ph}+\tau+1})
\end{equation}
with a common offset $u_*$ per cube and $Z_q\in\Z^{\mathfrak d+1}$ whose pairwise
differences within the cube satisfy $\|Z_q-Z_{q'}\|_\infty=O(n)$. All constants are
uniform in $n$ and the cube, with $c_k>0$. Then
$|\mathcal A_0|=O(n^{1-\sigma})$.
\end{lemma}

\begin{proof}
Suppose $|\mathcal A_0|>n^{1-\sigma}$. Some cube contains the
images of a set $\mathcal A$ of at least $c n^{-\sigma}M_{\rm ph}$
indices, where $M_{\rm ph}=n\delta^{\mathfrak d}$. Each increment
$h\in\mathcal D=\mathcal A-\mathcal A$ has a unique lift $d(h)$
of norm at most $2\sqrt{\mathfrak d}\delta$ among these differences,
since distinct choices would differ by a nonzero integer vector
of norm $<1$. Thus by \eqref{eq:geo-poly},
$|\mathcal D|\le\cst(n\delta^{\mathfrak d}+n^{1-\xi_{\rm pol}})
\le\cst' M_{\rm ph}$. Count the
tuples $(q,h_1,\ldots,h_i)$ such that
$q+\sum_{j\in I}h_j\in\mathcal A$ for every
$I\subset\{1,\ldots,i\}$ and denote this count by $N_i$.
For fixed increments having $b_*$ valid origins, the number of
extensions obtained by choosing two such origins and taking their
difference as the new increment is $b_*^2$. Cauchy--Schwarz yields
\begin{equation}\label{geo:cubelow}
 N_{i+1}\ge N_i^2/(\cst M_{\rm ph})^i,\qquad
 N_k\ge c_k' n^{-\sigma 2^k}M_{\rm ph}^{k+1}
\end{equation}
by induction on $i\ge 0$ starting from $N_0=|\mathcal A|$. To see the powers explicitly, at $i=0$ there is one empty tuple of increments, so $N_1=|\mathcal A|^2$. Each subsequent step squares the density factor $n^{-\sigma 2^i}$ and changes the exponent of $M_{\rm ph}$ from $i+1$ to $2(i+1)-i=i+2$.

For each tuple at order $k$ the lifted vertices are
$w+\sum_{j\in I}d(h_j)$ with $w=w_q$ by uniqueness of the increments.
Write $d_i=d(h_i)$ and $\Delta_d\Phi(w)=\Phi(w+d)-\Phi(w)$.
Successive integration gives
\[
 \Delta_{d_1}\cdots\Delta_{d_k}\Phi(w)=
 \int_{[0,1]^k}D^k\Phi\Big(w+\sum_i t_i d_i\Big)[d_1,\ldots,d_k]\dd t .
\]
The arguments are convex combinations of the vertices with weights
$\prod_{i\in I}t_i\prod_{i\notin I}(1-t_i)$. Hence, using $\delta=n^{-c_{\rm ph}}$ and $k(c_{\rm ph}-\beta_{\rm ph})>\tau+2$ from \eqref{eq:geo-powers},
\[
 \big|\Delta_{d(h_1)}\cdots\Delta_{d(h_k)}\Phi(w)\big|
 \le\cst_k\delta^k n^{k\beta_{\rm ph}}
 =\cst_k n^{-k(c_{\rm ph}-\beta_{\rm ph})}=o(n^{-\tau}).
\]
In the alternating sum from \eqref{geo:cube-values} the offset $u_*$ cancels. The integer sum has maximum norm $O_k(n)$ by pairing vertices, and the $2^k$ remainder terms sum to $O_k(n^{-D_{\rm ph}+\tau+1})=o(n^{-\tau})$ since $D_{\rm ph}>2\tau+1$ by \eqref{eq:geo-powers}. Thus \eqref{geo:proj-arith} forces the projected lattice contribution to vanish.
Replacing the integrand by its value at $w$ costs at most
$\cst_k\lambda(w)^{-k-1}\delta^{k+1}$. Thus
\begin{align*}
 T_w&=\lambda(w)^k D^k\Phi(w),\\
 |T_w[d(h_1)/\delta,\ldots,d(h_k)/\delta]|
 &\le\cst_k\big(n^{-D_{\rm ph}+\tau+1}\delta^{-k}
                    +\delta n^{\beta_{\rm ph}}\big)
 \le n^{-c_{\rm ph}/2}.
\end{align*}
Choose one scalar component of $T_w$ with a coefficient bounded
away from zero. This choice may depend on $w$.

For a scalar $k$-linear form with such a coefficient and $0<s<1$,
the number of increment tuples in $\mathcal D^k$ for which its
modulus on the normalized increments is at most $s$ is bounded by
\[
 \cst_k M_{\rm ph}^k\big(s^{1/k}
                        +n^{-\xi_{\rm pol}}\delta^{-\mathfrak d}\big).
\]
For one variable use \eqref{eq:geo-poly} on a slab intersected with
the increment cube. For $k>1$ choose a coefficient of the last
variable whose own $(k-1)$-linear form has a coefficient bounded
away from zero. By induction on the degree $k$, tuples with that form of modulus
at most $s^{(k-1)/k}$ cost the asserted bound after allowing all
$\cst M_{\rm ph}$ choices of the final variable. Otherwise the last
normalized variable lies in a slab of width $O(s/s^{(k-1)/k})=O(s^{1/k})$. Applying
\eqref{eq:geo-poly} in the unscaled variables gives at most
$\cst(M_{\rm ph}s^{1/k}+n^{1-\xi_{\rm pol}})$ choices in that slab.
There are $O(M_{\rm ph})$ origins by the cube case. Taking
$s=n^{-c_{\rm ph}/2}$ gives
\[
 \frac{N_k}{M_{\rm ph}^{k+1}}\le
 \cst_k\big(n^{-c_{\rm ph}/(2k)}
      +n^{-\xi_{\rm pol}+\mathfrak d c_{\rm ph}}\big)
 =o(n^{-\sigma2^k})
\]
contradicting \eqref{geo:cubelow} by \eqref{eq:geo-powers}.
\end{proof}

\begin{remark}
One may sum this bound over a uniformly bounded number of lists.
Each list must use one lift per index and one common function and
offset on each mesh cube, as required in Lemma~\ref{geo:cubes}.
The powers in \eqref{eq:geo-powers} do not depend on the chart or
the projection.
\end{remark}

\subsection{Separation in the visible spaces}

Use the powers in \eqref{eq:geo-powers}. Fix an auxiliary piece
with larger relative speed from Proposition~\ref{geo:selection}.
By Lemma~\ref{geo:anchor} and the source replacement, it suffices
to study model contacts
\begin{equation}\label{geo:reduced-contact}
 g_{\rm vis}\big(\pi_{\mathrm a}(W_j+\theta)\big)=F_{\mathrm s}(\theta),
 \qquad \theta=rt d_z .
\end{equation}
Here $g_{\rm vis}$ denotes a single smooth profile on $V_{\mathrm a}$, with
uniform bounds for each fixed derivative and for the matrix inverse of
the tangential Hessian at its transverse representatives. The
index $j$ now denotes the shifted index of \eqref{geo:shifted}
or the original index for full rank. The effective indices lie in
an interval of length $O(n)$. They have bounded multiplicity
for the original labeling. After subdivision we use bounded lifts
$W_j=y_0+j\omega-p_j$ with integer $p_j$, unique for a given $j$
within a subchart. All subdivisions cost a bounded factor uniformly
in the anchor choices. Every representative has the same jet as the
original label on the piece.

For either visible space the projected lifts satisfy
\begin{equation}\label{geo:lift-gap}
 |\pi_{\mathrm s}(W_j-W_l)|\ge c n^{-\tau},
 \qquad |\pi_{\mathrm a}(W_j-W_l)|\ge c n^{-\tau}
 \qquad(j\ne l)
\end{equation}
on sufficiently small charts. To prove this for one space write
$U$ for the kernel, of dimension $u$. The integral vectors $Z$
with $PZ\in U$ lie in the rational span of $u$ fixed generators.
Indeed any $u+1$ independent integer columns have independent
images since $u+1\le\mathfrak d$ and the minors are integer affine
forms in $\omega$. To see that some minor is a nonzero polynomial,
expand the image minors in $\omega$. Their constant and linear
coefficients include up to sign all minors of order $u+1$ of
the original columns. Since $P$ is injective on the real span
of the chosen generators, its image of the integral lattice there
is discrete. Take chart diameters below every applicable shortest
nonzero length and below $1/10$. Distinct indices then have
nonzero projection differences, since $P$ has no nonzero integer
kernel. In addition $|p_j-p_l|\le |j-l|\,|\omega|+O(1)$.
Formula \eqref{geo:proj-arith} proves \eqref{geo:lift-gap}.
In each chart $q=l-j$ also determines the entire difference lift
$W_l-W_j$ by the diameter bound.

At a good offset of Lemma~\ref{geo:offset} consider two model
contacts in the test range with $|\psi_j-\psi_l|\le8n^{-A}$.
All finite precision and order requirements in the following
comparisons are imposed before the choice of $A$.

\paragraph{A source gradient outside the auxiliary visible space.}
In case \textup{(i)} choose a unit $e\in U_{\mathrm a}$ with
$a\cdot e\ne0$. The displacement graph from Lemma~\ref{geo:pull}
obeys
\[
 g_{\rm vis}(\pi_{\mathrm a}W_j+u)
     = F_{\mathrm s}\big(u+\mathcal W_j(u)e\big),\qquad
 u\in V_{\mathrm a}\subset e^\perp .
\]
By \eqref{geo:pull-bound} the values and first derivatives of $g_{\rm vis}$
at the two projected lifts differ by $O(n^{-D_{\rm ph}})$. The differential
of the map $u\mapsto (g_{\rm vis}(u),\nabla g_{\rm vis}(u))$ has a uniform lower
singular value bound at each transverse representative. Indeed
a vector in its kernel is tangent to the level and annihilated
by its nonsingular tangential Hessian. Subdivide into small
convex neighborhoods so that the differential varies by less
than half that lower bound, using the uniform derivative estimates.
For this map $H$ on such a neighborhood, with lower bound $\gamma$
at $u_0$, integration gives
\[
 |H(u)-H(v)|\ge |DH(u_0)(u-v)|
  -\sup\|DH-DH(u_0)\|\,|u-v|\ge \gamma |u-v|/2 .
\]
Thus $|\pi_{\mathrm a}(W_j-W_l)|=O(n^{-D_{\rm ph}})$,
contradicting \eqref{geo:lift-gap} for distinct indices.

\paragraph{The same visible space.}
In case \textup{(ii)} denote the common space by $V$ and its projection
by $\pi$. Let $\theta_j=r\psi_j d_z$ and
$\tau_{j,i}=r^{-1}\partial_{z_i}\theta_j$ for
$1\le i\le\mathfrak d-1$. The $\tau_{j,i}$ together with $d_z$ have
determinant of modulus $|\psi_j|^{\mathfrak d-1}$. These columns
$\tau_{j,i}$ span the tangent hyperplane to \eqref{geo:reduced-contact}
at $\theta_j$ with a uniformly bounded condition number.
Because both sides depend only on $\pi\theta$, this hyperplane
is the orthogonal sum of $V^\perp$ and the corresponding tangent
space in $V$. Hence the projections $\pi\tau_{j,i}$ span the latter
space with a uniformly bounded right inverse. In fact for each
vector there one may first solve in the full tangent hyperplane
and then project. This includes $\dim V=1$, where the projected
space is zero.

Take $B_2>\tau+2$ in \eqref{geo:near}. The displacement differences
are $O(rn^{-B_2})$ and the corresponding normalized first derivatives
differ by $O(n^{-B_2})$. With $u_j=\pi(W_j+\theta_j)$, differentiation
of \eqref{geo:reduced-contact} and division by $r$ give
\[
 \partial_{\pi\tau_{j,i}}g_{\rm vis}(u_j)
   =DF_{\mathrm s}(\theta_j)\tau_{j,i}.
\]
Subtract the identity for $l$ and use the bounded derivatives. The
error in replacing $\tau_{l,i}$ by $\tau_{j,i}$ is also $O(n^{-B_2})$.
Thus the values at $u_j,u_l$ differ by $O(n^{-B_2})$ for the map
\[
 u\longmapsto
 \left(g_{\rm vis}(u),\big(\partial_{\pi\tau_{j,i}}g_{\rm vis}(u)\big)_{i=1}^{\mathfrak d-1}\right).
\]
Its derivative at the first argument has least singular value
bounded below by regularity \eqref{geo:rank} and the uniform
right inverse just proved. Indeed the two gradients and the
auxiliary Hessian at the displaced arguments are within $O(r)$
of those in \eqref{geo:rank}, with the gradient difference bounded
away from zero by the relative speed. Integration on a small
convex enlargement gives $|\pi(W_j-W_l)|=O(n^{-B_2})$, again
excluding distinct indices by \eqref{geo:lift-gap}.

\subsection{Strict inclusion of visible spaces}

We now analyze case \textup{(iii)}. Let
$s_{\mathrm a}=\dim V_{\mathrm a}$, $s_{\mathrm s}=\dim V_{\mathrm s}$
and $\widehat a=a/|a|$. Choose a unit vector
$e\in V_{\mathrm a}\cap V_{\mathrm s}^\perp$ for which $|b\cdot e|$
is bounded below on the piece, shrinking the pieces as needed.
Use the orthogonal decompositions
\[
 V_{\mathrm s}=\R \widehat a\oplus T,\qquad
 V_{\mathrm a}=V_0\oplus\R e,\qquad
 V_0=V_{\mathrm s}\oplus W .
\]
Thus $T=V_{\mathrm s}\cap a^\perp$ and
$\dim W=s_{\mathrm a}-s_{\mathrm s}-1$. Write
$\pi_{\mathrm a}W_j=X_j+v_j e$ with $X_j\in V_0$.
In a sufficiently small chart the implicit function theorem yields
smooth graphs
\[
 g_{\rm vis}(X+Q_{\rm a}(X)e)=E,\qquad
 C(t_{\rm s})=t_{\rm s}+\chi(t_{\rm s})\widehat a,\qquad F_{\mathrm s}(C(t_{\rm s}))=E
 \quad(t_{\rm s}\in T).
\]
Here $\chi(0)=0$ and $D\chi(0)=0$. The Hessians $D^2 Q_{\rm a}$ and
$D^2\chi(0)$ are nonsingular by Proposition~\ref{prop:shapes}.
Indeed for $Y(X)=X+Q_{\rm a}(X)e$ the graph identity gives
\[
 D^2Q_{\rm a}(X)[u,v]
 =-\frac{D^2g_{\rm vis}(Y(X))[DY(X)u,DY(X)v]}
         {\partial_e g_{\rm vis}(Y(X))},
 \qquad D^2\chi(0)=-|a|^{-1}D_T^2 F_{\mathrm s}(0).
\]
Here $DY(X)$ maps $V_0$ isomorphically onto the tangent space.
All needed derivative
and inverse bounds hold on fixed enlargements uniformly for the
anchor choices by compactness. When $s_{\mathrm s}=1$ the graph
$C$ consists of the point zero and all derivative tests in $T$
are empty.

\paragraph{Translating the contact equations.}
Use Lemma~\ref{geo:pull} in direction $e$, since $F_{\mathrm s}$
is independent of the $e$ coordinate and $\partial_e g_{\rm vis}$ is bounded
away from zero. The implicit displacement surface satisfies
\[
 \mathcal W_j(C(t_{\rm s})+w)=Q_{\rm a}(X_j+C(t_{\rm s})+w)-v_j,\qquad w\in W
\]
near $(t_{\rm s},w)=(0,0)$, because the source energy on these displacements
is $E$. For $j\ne l$ let $\ell=W_l-W_j$,
$\Delta X=X_l-X_j$, $\Delta v=v_l-v_j$ and define on $V_0$
\[
 R_\ell(X)=Q_{\rm a}(X+\Delta X)-Q_{\rm a}(X)-\Delta v,\qquad
 \lambda=|\Delta X|\ge c n^{-\tau}
\]
using \eqref{geo:lift-gap} for $V_{\mathrm s}$. Consequently for
any prescribed fixed integer $m_0\ge2$ the tested pairs satisfy
\begin{equation}\label{geo:restriction}
 \big\|D_{(t_{\rm s},w)}^i[R_\ell(X_j+C(t_{\rm s})+w)]\big|_{(0,0)}\big\|
   \le n^{-D_{\rm ph}},\qquad 0\le i\le m_0 .
\end{equation}
We used \eqref{geo:pull-bound} at precision $D_{\rm ph}+1$ to absorb the
fixed derivatives of $C$. 

Subdivide so that $\nabla Q_{\rm a}$ is lower Lipschitz on the convex
enlargement, by comparing $D^2Q_{\rm a}$ to its value at the chart center.
In fact for each fixed $i\ge1$
\[
 D^iR_\ell(X)=\int_0^1 D^{i+1}Q_{\rm a}(X+t\Delta X)[\Delta X,\cdot]\dd t,
\]
so $\|D^iR_\ell\|\le\cst_i\lambda$ and the first derivative has
norm at least $c\lambda$ by the lower Lipschitz estimate.
Write $D_T$ and $D_W$ for derivatives restricted to the indicated
subspaces, identifying a differential with its gradient.
At $X_j$, \eqref{geo:restriction} yields
\begin{align*}
 |R_\ell|+\|D_{T\oplus W}R_\ell\|&\le 2n^{-D_{\rm ph}},&
 |\partial_{\widehat a}R_\ell|&\ge c'\lambda,\\
 D^2_T R_\ell&=-(\partial_{\widehat a}R_\ell)D^2\chi(0)+O(n^{-D_{\rm ph}}),&
 D_WD_{T\oplus W} R_\ell&=O(n^{-D_{\rm ph}}).
\end{align*}
The identity for $D_T^2 R_\ell$ supplies all
$s_{\mathrm s}-1$ missing directions in the following test.
For
\begin{equation}\label{geo:map}
 B_\ell(X)=\lambda^{-1}\big(R_\ell(X),D_T R_\ell(X)\big)
 \in\R\oplus T
\end{equation}
the $V_{\mathrm s}$ differential at $X_j$ has a uniform lower
singular value bound. In the frame $(\widehat a,T)$ its top row has
first entry bounded away from zero and other entries
$O(n^{-D_{\rm ph}+\tau})$, the lower square block is uniformly invertible
and the full matrix is bounded. All positive derivatives of
$B_\ell$ of fixed order are bounded independently of $\lambda$.
Moreover
\begin{equation}\label{geo:pure-W}
 \|D_W^i B_\ell(X_j)\|\le \cst n^{-D_{\rm ph}+\tau}
                  \quad(0\le i\le m_0-1).
\end{equation}
Indeed one differentiation of $C$ at zero in any $T$ direction is
the identity, so pure $W$ derivatives and those with one additional
$T$ derivative are controlled by \eqref{geo:restriction}.

\paragraph{Multiplicity for one index difference.}
Fix $q=l-j$. It determines $\ell$ in our small chart.
If $W=0$ two tested starting points would be at distance
$O(n^{-D_{\rm ph}+\tau})$ by \eqref{geo:pure-W} at order zero and
integration of the $V_{\mathrm s}$ derivative on a sufficiently
small convex enlargement. The projected gap \eqref{geo:lift-gap}
excludes distinct starting indices since $D_{\rm ph}>2\tau+1$.
When $W\ne0$ choose
\[
 \delta_{\rm mult}=\frac{c_{\rm ph}}{4\mathfrak d},\qquad
 \delta_{\rm mult}m_0>\tau+2 .
\]
Cover the initial $X$ chart by $O(n^{(s_{\mathrm a}-1)\delta_{\rm mult}})$
cubes of side $n^{-\delta_{\rm mult}}$ in orthogonal coordinates
adapted to $V_{\mathrm s}\oplus W$. If $X_j=u+w$ and
$X_{j'}=u'+w'$ are tested starts in the same cube, Taylor expansion
in $W$ using \eqref{geo:pure-W} yields
\[
 |B_\ell(u+w')|\le\cst_{m_0}
    \big(n^{-D_{\rm ph}+\tau}+n^{-\delta_{\rm mult}m_0}\big).
\]
On this cube the $V_{\mathrm s}$ derivative is within $o(1)$ of
its value at $X_j$. Integrating on the $V_{\mathrm s}$ segment inside
the enlarged chart yields
\[
 c|u-u'|\le |B_\ell(u+w')-B_\ell(u'+w')|
 \le \cst_{m_0}'(n^{-D_{\rm ph}+\tau}+n^{-\delta_{\rm mult}m_0})
 =o(n^{-\tau}).
\]
Thus \eqref{geo:lift-gap} forces $j=j'$.
Hence the number of tested pairs for a given $q$ is at most
$\cst n^{c_{\rm ph}/4}$ when $W\ne0$.

\paragraph{Distinct differences when $W\ne0$.}
Let $T_0=T\oplus W$, a space of dimension $s_{\mathrm a}-2$.
In the $2(s_{\mathrm a}-1)$ coordinates $(X,X')$ consider
\[
 D_{T_0}Q_{\rm a}(X')=D_{T_0}Q_{\rm a}(X),\qquad
 \Psi(X,X')=(X'-X,Q_{\rm a}(X')-Q_{\rm a}(X)).
\]
The equation has full row rank in the $X'$ variables by the
invertible Hessian. On boundedly many enlarged charts solve for
$s_{\mathrm a}-2$ such variables by uniform implicit functions
with bounded derivatives. The manifold has dimension $s_{\mathrm a}$,
equal to the dimension of the target of $\Psi$. Each tested pair
can be moved by $O(n^{-D_{\rm ph}})$ in the solved variables onto this
manifold, by the first derivative test in \eqref{geo:restriction}
and the uniform inverse bound. Its image under $\Psi$ then differs
from $(\Delta X,\Delta v)$ by $O(n^{-D_{\rm ph}})$.

The parametrized map has least singular value $O(n^{-D_{\rm ph}})$ at
every such moved point. Indeed for any unit $w\in W$ and the defining
difference $F(X,X')=D_{T_0}Q_{\rm a}(X')-D_{T_0}Q_{\rm a}(X)$, at
the tested pair $(X_j,X_l)$,
\[
 DF(w,w)=D_wD_{T_0}R_\ell(X_j),\qquad
 D\Psi(w,w)=(0,D_wR_\ell(X_j)).
\]
Both are $O(n^{-D_{\rm ph}})$ by the mixed and first derivative
tests, also at the moved point by bounded third derivatives.
Correcting the solved coordinates by $O(n^{-D_{\rm ph}})$ via
the fixed invertible minor of $DF$ gives a tangent vector with
free-coordinate norm at least one, since the $X$ component remains
unchanged.

Use parameter cubes of side $\delta=n^{-c_{\rm ph}}$.
Taylor expansion around a moved point in each occupied cube places
all corresponding $(\Delta X,\Delta v)$ in a rotated box with
$s_{\mathrm a}-1$ side lengths $O(\delta)$ and one side length
$O(\delta^2)$. For the last direction use a left singular vector
for the least singular value. Both $n^{-D_{\rm ph}}\delta$ and the image
error $O(n^{-D_{\rm ph}})$ are absorbed in the quadratic remainder.
Taking the product with a fixed bounded box in $U_{\mathrm a}$
covers the full lifts $\ell$ in the ambient space. The number
of parameter cubes is $O(\delta^{-s_{\mathrm a}})$, and the volume
of each covering box is $O(\delta^{s_{\mathrm a}-1}\delta^2)$.
Hence \eqref{eq:geo-poly} gives at most
\[
 \cst\delta^{-s_{\mathrm a}}
 \big(n\delta^{s_{\mathrm a}+1}+n^{1-\xi_{\rm pol}}\big)
 =O\big(n^{1-c_{\rm ph}}+n^{1-\xi_{\rm pol}+s_{\mathrm a}c_{\rm ph}}\big)
 =O(n^{1-c_{\rm ph}})
\]
distinct differences. Including the bound on starting points
per difference gives $O(n^{1-3c_{\rm ph}/4})$ pairs.

\paragraph{Distinct differences when $W=0$.}
Here $V_0=V_{\mathrm s}$. We have at most one pair per $q$ in
each subchart. Differences with $\lambda<n^{-\beta_{\rm ph}}$
give $O(n^{1-\beta_{\rm ph}})$ pairs by \eqref{eq:geo-poly}
on a slab containing the small projected differences. For the
others write
\[
 \Delta X=\alpha H(\zeta),\qquad b_0=\Delta v/\alpha,
\]
where $\alpha$ is a coordinate of largest modulus and $H(\zeta)$
has entry one in this position and entries $\zeta$ in the others.
Use a fixed coordinate choice and sign on each of finitely many
cones. We have $|\alpha|\asymp\lambda$, bounded $\zeta$ and bounded
$b_0$ by the value test in \eqref{geo:restriction}. Let
\[
 \mathcal R(X,\alpha,\zeta)=
 \int_0^1 \nabla Q_{\rm a}(X+\theta\alpha H(\zeta))\cdot H(\zeta)\dd\theta .
\]
The equations for $X$ are
\begin{equation}\label{geo:ratio}
 \mathcal R(X,\alpha,\zeta)=b_0,\qquad
 D_T\mathcal R(X,\alpha,\zeta)=0 .
\end{equation}
At $X_j$ the residual is $O(n^{-D_{\rm ph}+\tau})$ and the $X$ differential
is uniformly invertible by \eqref{geo:map}, since the two residuals
together equal $(\lambda/\alpha) B_\ell(X_j)$. The integral
formula has uniform derivative bounds even at $\alpha=0$.

On finitely many parameter rectangles the implicit function theorem
therefore provides smooth inverses $\mathcal B$ such that
\[
 \Phi(\ell)=\mathcal B(\alpha,\zeta,b_0)
      =X_j+O(n^{-D_{\rm ph}+\tau}),\qquad
 |\partial_{b_0}\mathcal B|\ge c>0.
\]
For uniformity include the anchor as an additional parameter in
$Q_{\rm a}$, using $g_{\rm vis}(u)=G(u+t_i)$ and the uniform vertical derivative bound
in the implicit definition of $Q_{\rm a}$. The compact closures of the
enlarged charts give a compact set of exact solutions of
\eqref{geo:ratio} with least singular value at least half the
tested lower bound, including possible solutions at $\alpha=0$.
Cover it by the interiors of finitely many smaller implicit charts.
By compactness the approximate tuples are in this cover for
large $n$ and the inverse-function bounds control their distance to the
exact solutions. With $A$ the $X$ differential of the left side
of \eqref{geo:ratio}, we have
$A\partial_{b_0}\mathcal B=(1,0)$, so
$|\partial_{b_0}\mathcal B|\ge1/\|A\|\ge c>0$.

On each resulting list $\Phi$ depends on $\ell$ through
$\pi_{\mathrm a}\ell$ alone. In a mesh cube of side $n^{-c_{\rm ph}}$
the moduli of $\alpha$ are comparable on the convex hull of the
listed lifts since $c_{\rm ph}>\beta_{\rm ph}$. Throughout the
hull $(\zeta,b_0)$ remain in the chosen rectangle by convex
averaging of ratios with common denominator sign. In fact for
weights $t_i\ge0$ summing to one, the ratios have weights
$t_i\alpha_i/\sum_l t_l\alpha_l\ge0$ summing to one.
Each differentiation of a ratio of linear forms costs at most
one further power of $|\alpha|^{-1}$ by the quotient rule, so
$\|D^i\Phi\|\le\cst_i|\alpha|^{-i}$ on the hull.
Evaluate $D^k\Phi$ on $k-1$ copies of $H(\zeta)+b_0 e$ and one
copy of $e$. Variation along the first direction changes only
$\alpha$ and differentiation along $e$ yields the factor
$1/\alpha$ in the $b_0$ derivative. By Leibniz's rule, since $\partial_\alpha^m(\alpha^{-1})=(-1)^m m!\,\alpha^{-m-1}$ and $\partial_\alpha^{k-1-m}\partial_{b_0}\mathcal B=O(1)$, the result is
\[
 \begin{aligned}
 \partial_\alpha^{k-1}
   \left(\frac{\partial_{b_0}\mathcal B(\alpha,\zeta,b_0)}{\alpha}\right)
 &=\sum_{m=0}^{k-1}\binom{k-1}{m}(-1)^m m!\,\alpha^{-m-1}
    \partial_\alpha^{k-1-m}\partial_{b_0}\mathcal B(\alpha,\zeta,b_0)\\
 &=\frac{(-1)^{k-1}(k-1)!\,\partial_{b_0}\mathcal B(\alpha,\zeta,b_0)}
         {\alpha^k}+O(|\alpha|^{1-k}).
 \end{aligned}
\]
A further fixed subdivision of the physical charts, retaining
the inverse-function bounds on the original enlargements, ensures a lower
bound $c_k|\alpha|^{-k}$ in norm. Indeed only pairs within
each final subchart need to be compared, so $|\alpha|$ can
be made arbitrarily small.

The output $X_j=\pi_{\mathrm s}W_j$ equals
$\pi_{\mathrm s}y_0+\pi_{\mathrm s}P(j,p_j)$. The integer
differences of starting lifts have maximum norm $O(n)$ by the
bounded lifts and the effective index range. Thus
Lemma~\ref{geo:cubes} applies to the full difference lifts
$\ell=P(q,p_l-p_j)$ with $\mathcal L=\pi_{\mathrm s}$ and
$\lambda=|\Delta X|$. Summing over the bounded list of charts
shows that the number of pairs in this case is $O(n^{1-\sigma})$.

\subsection{A uniform contact bound}

\begin{prop}\label{geo:occupancy}
Fix a typical source and a finite collection of larger-speed compact
pieces of Proposition~\ref{geo:selection} with the uniform estimates
of Lemmas~\ref{geo:uniform} and~\ref{geo:anchor} where applicable.
Let $0<a_-\le a_+<\sigma$ and $n^{-a_+}\le r\le n^{-a_-}$
with $\sigma$ from \eqref{eq:geo-powers}. For every prescribed
$\zeta>0$ and each sufficiently large $n$ one can retain compact
subsets of these pieces with total omitted $\pi_E$-mass at most
$\zeta$ before selecting the offsets. Consider contacts
\eqref{geo:contact} with lifts within a fixed multiple of $r$
of the retained subsets.

For every sufficiently large fixed $A$, outside a set of offsets
of measure $o(1)$, one can discard $o(nr)$ indices so that every
interval of length $n^{-A}$ in the test range contains contacts
for a bounded number of distinct remaining indices. The assertion
persists for contacts perturbed by $o(n^{-A})$ in the scan time.
For each prescribed sample the exceptional measure bound is
uniform in the base phase, the starting index and the aperture
in the given range. The exceptional set itself may depend on that
sample. One can use a single good offset for any prescribed polynomial
list of such samples by increasing $A$ in terms of the list exponent,
with the discard and multiplicity bounds applied per sample.
\end{prop}

\begin{proof}
For the pieces of less than full rank retain the covered compact
sets of Lemma~\ref{geo:anchor}, distributing the loss budget $\zeta$
among them. Retain the full-rank pieces in full. The anchors, shifts
and model assignments can all be chosen before selecting the offset.
Apply Lemma~\ref{geo:offset} to the pairs of model root functions
in each final subchart over all samples. The number of pairs is
polynomial in $n$. Use sufficiently large order and precision
for the applications of Lemma~\ref{geo:pull} and the tangential
tests before choosing $A$. Both replacements in
\eqref{geo:reduced-contact} cost $o(n^{-A})$ in time by Taylor
estimates with fixed orders chosen after $A$. All model functions
are independent of these Taylor orders. The margin in
\eqref{geo:near} absorbs the errors and the indicated perturbations.

Cases \textup{(i)} and \textup{(ii)} of Proposition~\ref{geo:selection}
already exclude distinct effective indices in one short interval
in a given subchart. For case \textup{(iii)} discard the endpoints
of all pairs satisfying \eqref{geo:restriction} in their respective
subcharts. The bounds just proved for $W=0$ and $W\ne0$ give
at most $\cst n^{1-\sigma}$ pairs by \eqref{eq:geo-powers}, since $\sigma<\beta_{\rm ph}$.
Each endpoint has at most $C$ original preimages by
Lemma~\ref{geo:anchor}. Thus the relative discard per sample is at most
\[
 \frac{2C\cst n^{1-\sigma}}{nr}\le 2C\cst n^{a_+-\sigma}=o(1).
\]
Each subchart now contributes at most one effective index per test
interval. Summing its bounded multiplicity over the bounded number
of profiles and subcharts proves the assertion, with constants allowed
to depend on $\zeta$ and the compact data.
\end{proof}

\section{From the centered eigenfunctions to the signed count}\label{sec:regular}

Proposition~\ref{geo:occupancy} counts distinct translates, while \eqref{eq:count-grid} counts labels with spectral weights. Several labels can correspond to a single translate. We compare their total weight with the mass of a centered eigenfunction at the observation site and use the normalization of that eigenfunction when summing over sites.

\paragraph{Scale hierarchy guide.}
Use the notation of Proposition~\ref{prop:count-flow} and the sector of
Proposition~\ref{geo:selection}. We may decrease the upper exponent of
$\ell_{\mathrm b}$ and take
\[
 n^{-A}\ll r\le r^{1/2}\le \ell_{\mathrm b}^{-B},\qquad
 n^{-a_+}\le r\le n^{-a_-},\qquad n^{-\xi}=o(r^{\mathfrak d}).
\]
The mesh $n^{-A}$ is in the normalized scan parameter $t$. The physical
aperture $r$ lies well inside the holomorphic radius $\ell_{\mathrm b}^{-B}$ of
Lemma~\ref{geo:uniform}. The last condition allows counting visits to a strip
of thickness $r$ by the box discrepancy bound. Take $a_+$
as in Proposition~\ref{geo:occupancy} and Section~\ref{sec:count},
with $\mathfrak d a_+<\xi$ as required above.
For $B\delta_+<a_-/2$ and $A>a_+$ we have
\[
 \ell_{\mathrm b}^B r^{1/2}\le n^{B\delta_+-a_-/2},\quad
 n^{-\xi}r^{-\mathfrak d}\le n^{\mathfrak d a_+-\xi},\quad
 n^{-A}/r\le n^{a_+-A},
\]
all tending to zero uniformly in the aperture.

Fix a typical source $(x,E)$ of Proposition~\ref{geo:charts}, allowing the
integer shift from its center. Use the weighted formula for general
tests in the proof of \eqref{geo:center}, intersecting the centered
conclusions for countably many shifts. Let $f$
denote its extension, $a=\nabla f(x)$ and $d_z=d+\mathsf{B}z$ the scan
vectors. Write $\theta(t)=rt d_z$. Suppose each analytic reference
$f_0$ in the count satisfies, on a fixed enlargement of
$[c_-,c_+]\subset(0,1/2)$,
\begin{equation}\label{regular:ref}
 \sup_t |f_0(t)-f(x+\theta(t))|=o(r n^{-A}),\qquad
 \sup_t |f_0'(t)-r\nabla f(x+\theta(t))\cdot d_z|=o(r).
\end{equation}
In particular, \eqref{regular:ref} applies to the initial ordered branches
given by Proposition~\ref{prop:match-start} if $p_0^{\cst_{\rm ini}}r\le
r^{1/2}$ and their energy errors at zero are smaller than
$\ee^{-p_0^\alpha}$ for some fixed $\alpha>0$. Indeed the derivatives
at the source through any fixed order agree to stretched exponential
accuracy. Here we use the scale restrictions of
Section~\ref{sec:count}, in particular
$p_0\ge\ell_{\mathrm b}^{1-\xi/2}\ge n^{\delta_-(1-\xi/2)}$.
For every fixed $a_1>0$ and $A$,
\[
 n^A r^{-1}\ee^{-p_0^{a_1}}
 \le\exp\big((A+a_+)\log n-n^{a_1\delta_-(1-\xi/2)}\big)=o(1).
\]
For Taylor order $P$ the remainder for the finite branch
is $O_P((\cst p_0^{\cst_{\rm ini}}r)^{P+1})$ by Cauchy's inequality,
while that of the smooth extension is $O_P(r^{P+1})$.
Choose $P$ with $a_-(P-1)/2>A+1$. Dividing the finite Taylor remainder by the target error yields
\[
 \frac{O_P(r^{(P+1)/2})}{r n^{-A}}
       =O_P(n^{A-a_-(P-1)/2})=o(1).
\]
For $q=\cst p_0^{\cst_{\rm ini}}r\le1/2$, enlarging $\cst$ for the
fixed interval, the differentiated tail in $t$ is bounded by a constant times
\[
 \sum_{j>P}j q^j=q^{P+1}\frac{P+1-Pq}{(1-q)^2}=O_P(r^{(P+1)/2}).
\]
Thus $A$ can be increased after the scale exponents have been fixed.

\begin{prop}\label{prop:regular-grid}
Assume the hypotheses of Proposition~\ref{prop:count-flow}. For each grid exponent $A$ under consideration require \eqref{regular:ref} with that same $A$. Fix $\eta>0$. There is a sector $|z|\le z_0$
with $a\cdot d_z\ge a\cdot d/2>0$ such that, for all sufficiently
large fixed $A$, outside a set of offsets of Lebesgue measure $o(1)$ the grid
of Proposition~\ref{prop:count-flow} satisfies
\begin{equation}\label{regular:grid}
 \big(N(t_+)-N(t_-)\big)_+\le\cst_*+e_W,\qquad
 \sum_W e_W\le\eta nr,\qquad e_W\ge0
\end{equation}
on its complete cells $W=[t_-,t_+]\subset[c_-,c_+]$.
The constant $\cst_*$ is independent of $n$ and of the physical
origin. The angular offset $z$ can be chosen simultaneously for any prescribed
polynomial list of intervals and apertures obeying the hypotheses
uniformly, with the corresponding grids and error sums understood
separately. Fix the polynomial exponent of the list before choosing
$A$. In particular the bounds in \eqref{regular:ref} are required
uniformly over the list. The exceptional set may depend on the list.
\end{prop}

\begin{proof}
Apply Proposition~\ref{prop:count-flow} with error allowance
$\eta/3$ and fix the resulting relative speed threshold $\e>0$.
Use $H$ as in \eqref{eq:count-contacts}. The constants can be taken
uniform for bounded scan vectors and the common reference bounds.
It suffices to estimate the central weights $w_{ji}(0)$ of the
contact labels. Define
\[
 \mathcal R=\{(j,i):j\text{ undeleted},\
                     |\lambda_{ji}(0)-E|\le Hr\}.
\]
Summing \eqref{eq:count-central} over at most $K+1$ components yields
\begin{equation}\label{regular:upper}
 \sum_{(j,i)\in\mathcal R}w_{ji}(0)\le(2H D_E+o(1))nr .
\end{equation}
Indeed the component lengths $d_i$ satisfy $\sum_i d_i\le n$ and
$\sum_i(d_i^{1-\xi}+1)/(nr)\le(K+1)(n^{-\xi}+n^{-1})n^{a_+}=o(1)$.
The coefficient
$2H D_E$ is important because we obtain a lower bound with almost
this same coefficient from the true centered labels at the single energy $E$.

\smallskip
\noindent\emph{Disjoint compact sections.}
Take $0<\zeta<\min(1,H,D_E)$, to be fixed in terms of $\eta$.
By Propositions~\ref{geo:charts} and~\ref{geo:selection} choose the
sector and finitely many disjoint compact pieces $S_\alpha$ at $E$
of total $\pi_E$-mass at least $D_E-\zeta$. Use the estimates of
Lemma~\ref{geo:uniform} on these pieces and the subdivision of
Proposition~\ref{geo:occupancy} on the pieces with larger relative
speed. Keep also the pieces with relative speed at most $3\e/4$.
These are needed to account for the full upper bound
\eqref{regular:upper}. Each section lies in a small lift chart with
smooth extension $G_\alpha$ and can be written as
\[
 S_\alpha=\{(u,q_\alpha(u)):u\in S'_\alpha\},\qquad
 G_\alpha(u,q_\alpha(u))=E,
\]
after permuting coordinates. Here $S'_\alpha$ is compact,
$q_\alpha$ is smooth on an open rectangle containing it and
$|\partial_{\mathfrak d} G_\alpha|$ is bounded below on the chart. These
restrictions are available by compact exhaustion and local subdivision.

Choose an integer $R_{\rm off}$ large enough that
$\sum_{|b_0|\le R_{\rm off}}|u_y(b_0)|^2\ge1-\zeta$
on all these pieces, using compactness of the normalized centered
eigenfunctions $u_y$ in $\ell^2$. The finitely many sets
\[
 S_\alpha+b_0\omega,\qquad |b_0|\le R_{\rm off},
\]
are pairwise disjoint on the phase torus. In fact
$y+b_0\omega=y'+b_0'\omega$ would give two eigenvectors at the same
energy in a single translated operator, with designated centers
$-b_0$ and $-b_0'$. Simplicity and the choice of the leftmost center
force $b_0=b_0'$ and then $y=y'$. Compactness now yields a fixed
positive separation between distinct translated sets. This use of
simplicity precedes thickening the sections.

\smallskip
\noindent\emph{Lower bounds by thickening at fixed energy.}
For each $n$ take the compact subsets $S_{\alpha,n}\subset S_\alpha$
from Proposition~\ref{geo:occupancy}, retaining the full smaller-speed
pieces. The additional total loss of $\pi_E$-mass is at most $\zeta$.
In each chart take all half-open mesh cubes $I$ of side $r$
whose closures meet the projection of $S_{\alpha,n}$. Pick
$y_I=(u_I,q_\alpha(u_I))$ in $S_{\alpha,n}$ with
$u_I\in\overline I$. Define
\[
 T_I=\{(u,v):u\in I,\ |G_\alpha(u,v)-E|\le(H-\zeta)r\}
\]
within the graph chart. For $(u,v)\in T_I$ the vertical derivative bound gives
\[
 |v-q_\alpha(u_I)|\le
 \frac{(H-\zeta)r}{\inf|\partial_{\mathfrak d}G_\alpha|}
      +\|\nabla q_\alpha\|_\infty\sqrt{\mathfrak d}\,r=O_\alpha(r).
\]
Thus the translated strips
$T_I+b_0\omega$ from distinct pairs $(\alpha,b_0)$ are disjoint.
Within a pair the half-open convention gives disjointness.

Here we omit sites within $\ell_{\mathrm b}$ of either end of a
component, including equality. There are at most
$2(K+1)(\ell_{\mathrm b}+1)$ such sites. Every remaining short box
has two artificial ends, with both signs among the pretested
profiles.
Let $Y_j=x+j\omega$ as in Section~\ref{sec:count}. At an interior
site with $Y_j\in T_I+b_0\omega$, lift
$z_j=Y_{j-b_0}-y_I$ in the chart. The short box at $j$ is the
radius-$\ell_{\mathrm b}$ box about $b_0$ based at $y_I$ with additional phase
$z_j$. Use the actual choice of the two signs for this site.
Let $\mathcal I_j$ be the indices in the window
$E\pm\ee^{-\ell_{\mathrm b}^{c_1}}$ of Lemma~\ref{geo:uniform} at $y_I$,
before adding $z_j$. Write $Q$ for the projection on this window,
extended by zero. Since $\|(1-Q)u_{y_I}\|=o(1)$,
\[
 |u_{y_I}(b_0)|\le|\langle Q\delta_{b_0},u_{y_I}\rangle|+o(1)
 \le \langle Q\delta_{b_0},\delta_{b_0}\rangle^{1/2}+o(1).
\]
On the segment of length $O_\alpha(r)$ the remaining holomorphic radius
is at least $\ell_{\mathrm b}^{-B}/2$. Cauchy's inequality for the
bounded projections $\Pi_i$ therefore gives
\[
 \sum_{i\in\mathcal I_j}\|\Pi_i(z_j)-\Pi_i(0)\|
 \le \cst(2\ell_{\mathrm b}+1)\ell_{\mathrm b}^B r=o(1),
\]
taking the initial hierarchy with $B+2$ in place of $B$ if needed. Hence
\begin{equation}\label{regular:site}
 \sum_{i\in\mathcal I_j}w_{ji}(0)\ge |u_{y_I}(b_0)|^2-o(1).
\end{equation}
For each selected index the Taylor expansion at $y_I$ with argument
$z_j+\theta(t)$ yields
\begin{align}
 \lambda_{ji}(\theta(t))
   &=G_\alpha(Y_{j-b_0}+\theta(t))+o(r n^{-A}),\label{regular:model}\\
 \nabla\lambda_{ji}(\theta(t))
   &=\nabla G_\alpha(Y_{j-b_0}+\theta(t))+o(1).\notag
\end{align}
Indeed Lemma~\ref{geo:uniform} compares all coefficients through
the fixed order $P$ above. The tails are bounded as for
\eqref{regular:ref}, using $\ell_{\mathrm b}^B r\le r^{1/2}$.
The derivative estimate uses the differentiated tail in phase,
which costs an additional factor $O_P(r^{-1})$. Thus the phase derivative error is $O_P(r^{(P-1)/2})=o(1)$ before including the stretched exponential coefficient errors. The value estimate in \eqref{regular:model}
at $t=0$ places all selected labels in $\mathcal R$, since the strip
leaves the margin $\zeta r$ in energy. Use $\mathcal I_j=\varnothing$
for sites not covered and sites within $\ell_{\mathrm b}$ of an end or a deletion.

We justify summation of \eqref{regular:site} by an orbit count.
Let $v_\alpha(u,s)$ be the vertical inverse of $G_\alpha$, and put
$J_\alpha(u,s)=|\partial_{\mathfrak d}G_\alpha(u,v_\alpha(u,s))|^{-1}$.
The change of variables $(u,v)\mapsto(u,G_\alpha(u,v))$ gives
\[
\begin{aligned}
 \Leb(T_I)&=\int_I\int_{|s-E|\le(H-\zeta)r} J_\alpha(u,s)\,\dd s\,\dd u\\
 &=2(H-\zeta)r\int_I J_\alpha(u,E)\,\dd u
       +O_\alpha(|I|r^2),
\end{aligned}
\]
since $|J_\alpha(u,s)-J_\alpha(u,E)|\le\cst_\alpha |s-E|$.
On $S'_\alpha$, implicit differentiation gives
\[
 \frac{\sqrt{1+|\nabla q_\alpha|^2}}{|\nabla G_\alpha|}
 =\frac{\sqrt{1+|\nabla_u G_\alpha|^2/|\partial_{\mathfrak d}G_\alpha|^2}}
 {|\nabla G_\alpha|}=J_\alpha(u,E),
\]
the graph density of $\pi_E$ in Proposition~\ref{geo:charts}. The selected mesh union
contains the projection of $S_{\alpha,n}$ and lies in the closed
$\sqrt{\mathfrak d}\,r$-neighborhood of $S'_\alpha$. Integrate over the retained
subset for a lower bound. Uniform continuity of the weights on
the original compact section yields
\[
 \sum_I |u_{y_I}(b_0)|^2\Leb(T_I)
 \ge 2(H-\zeta)r\int_{S_{\alpha,n}}|u_y(b_0)|^2\dd\pi_E(y)-o(r).
\]
Indeed, with $\omega_\alpha$ a modulus of continuity of the squared
coordinates on the original compact piece, the error is at most
$\cst_\alpha r^{1-\mathfrak d}(r^{\mathfrak d+1}
+r^{\mathfrak d}\omega_\alpha(\cst_\alpha r))=o(r)$,
uniformly in the retained subsets.
For a fixed $0<h<1$ approximate each translated strip from inside
and outside by boxes of side $hr$, splitting at torus seams when
necessary. Its diameter is $O_\alpha(r)$ and its boundary consists
of a bounded number of uniformly Lipschitz surface patches of area $O_\alpha(r^{\mathfrak d-1})$.
Thus the volume error is $O_\alpha(hr^{\mathfrak d})$ with $O_\alpha(h^{-\mathfrak d})$
boxes. By the box discrepancy estimate summed over $O_\alpha(r^{1-\mathfrak d})$
mesh cubes, replacing volumes by normalized visit counts makes
a total error
\[
 O_\alpha\big(hr+h^{-\mathfrak d}n^{-\xi}r^{1-\mathfrak d}\big).
\]
Consequently the upper limit of the error divided by $r$ is
$O_\alpha(h)$ for every $h>0$. This proves the required $o(r)$
estimate by letting $h$ decrease to zero. It is uniform in the
starting phase. In particular the number of hits is $O(nr)$, so the
individual errors in \eqref{regular:site} sum to $o(nr)$.
Omitting the end sites costs at most $2(K+1)(\ell_{\mathrm b}+1)$
since the weights at a site sum to one, and
$\ell_{\mathrm b}/(nr)\le n^{\delta_++a_+-1}=o(1)$. The
argument needs no quantitative discrepancy bound for an arbitrary
compact subset of a level surface.

Summing over the finitely many pieces and offsets now yields
\[
 \sum_j\sum_{i\in\mathcal I_j}w_{ji}(0)
 \ge 2(H-\zeta)(1-\zeta)(D_E-2\zeta)nr-o(nr).
\]
By \eqref{regular:upper}, the weight of labels of $\mathcal R$ outside the selected lists is at most $\cst_{H,E}\zeta nr+o(nr)$, since expanding and using $0<\zeta<\min(1,H,D_E)$ (so $2\zeta^3<2H\zeta^2$) gives
\[
 HD_E-(H-\zeta)(1-\zeta)(D_E-2\zeta)
 =\zeta\big((1+H)D_E+2H\big)-\zeta^2(2H+D_E+2)+2\zeta^3
 \le\zeta\big((1+H)D_E+2H\big).
\]
Fix $\zeta$ sufficiently small that the deficit is at most $\eta nr/3$
for large $n$.

This estimate uses the whole central window for the upper
comparison. For any subsequent selection of labels with multipliers
in $[0,1]$, the cost of omitting unselected central mass is at most
the same total deficit. Each summand is nonnegative and the
weight used here is at zero.
\smallskip
\noindent\emph{Counting selected contacts.}
For a selected label satisfying \eqref{eq:count-contacts},
put $g_j(t)=f(x+\theta(t))-G_\alpha(Y_{j-b_0}+\theta(t))$.
By \eqref{regular:model} and \eqref{regular:ref},
\[
 |g_j(t_{ji})|=o(rn^{-A}),\qquad
 g_j'(t)\ge(\e-o(1))r\ge 7\e r/8 .
\]
This excludes the pieces with relative speed at most $3\e/4$.
On the fixed enlargement, for $h=2|g_j(t_{ji})|/(\e r)=o(n^{-A})$
we obtain $g_j(t_{ji}-h)\le0\le g_j(t_{ji}+h)$ by integration.
The unique zero is the contact \eqref{geo:contact} with index $j-b_0$.

Apply Proposition~\ref{geo:occupancy} to all the finitely many
pieces and offsets. The excluded $o(nr)$ indices cost $o(nr)$ in
central weight since $\sum_i w_{ji}(0)=1$ for each site and the
number of offsets is fixed. In each cell the remaining model
indices have bounded multiplicity. For each $b_0$ a model index
determines the site $j$, whose entire list contributes at most one.
This bounds the remaining weight per cell by a fixed constant.
The estimates hold for any translation of the grid since occupancy
was established for all intervals of the given length. As the
families $\mathcal A_W$ are disjoint, each discarded label is charged
once at most. Including the errors of \eqref{eq:count-grid} gives
$\sum_W e_W\le\eta nr/3+\eta nr/3+o(nr)\le\eta nr$,
proving \eqref{regular:grid}. Simultaneous offset selection
for a polynomial list follows from Proposition~\ref{geo:occupancy}.
\end{proof}

\begin{cor}\label{cor:regular-separated}
Fix $0<c_-<c_+<1/2$ independently of $n$.
Under the hypotheses of Proposition~\ref{prop:regular-grid},
suppose that $\lambda$ avoids the spectrum of $B(t)$ on the
closed retained set and is extended as in Section~\ref{sec:count}.
For each sufficiently small fixed $\eta>0$ use the sector of
Proposition~\ref{prop:regular-grid} and take $A$ sufficiently large
and fixed as in that proposition. For every offset in this sector
outside its exceptional set, there are $\gtrsim nr$ distinct ordered
indices of $B(t)$ whose levels intersect the extended $\lambda$
in $[c_-,c_+]$ outside the retained set. The intersection times
can be chosen mutually at distance at least $n^{-A}$.
\end{cor}
\begin{proof}
Use a grid satisfying \eqref{regular:grid} for this offset and take
its first and last grid points $t_1,t_2$ in the test interval.
At either point, \eqref{regular:ref} and the extension bound give
$\lambda(t_i)=E+rt_i(a\cdot d_z)+O(r^2)+o(rn^{-A})+O(\ee^{-c_0p_0})$.
By Lemma~\ref{lem:discrepancy} and differentiation at $E$,
\[
\begin{aligned}
 N(t_i)&=nN_\nu(\lambda(t_i))+O(n^{1-\xi}+1)
        =nN_\nu(E)+nrD_E t_i(a\cdot d_z)+o(nr),\\
 N(t_2)-N(t_1)&=nrD_E(a\cdot d_z)(c_+-c_-)+o(nr)\ge c_{\rm net}nr ,
\end{aligned}
\]
since $n^{1-\xi}=o(nr)$ (as $a_+<\xi$), $|t_2-t_1-(c_+-c_-)|\le 2n^{-A}=o(1)$, strict counting changes the count by at most one by simplicity, and $a\cdot d_z\ge a\cdot d/2$ gives $D_E(a\cdot d_z)(c_+-c_-)\ge 2c_{\rm net}$ for $c_{\rm net}=D_E(a\cdot d)(c_+-c_-)/4$. The lower bound for $a\cdot d_z$ allows $c_{\rm net}$ to be chosen before
$\eta$. Take $\eta<c_{\rm net}/4$. Assign each integer rank above the
initial count through the final count to the first cell whose
right count reaches or exceeds it. For such a rank $i$, denoting the
ordered levels by $\mu_i$, we have
\[
 N(t_-)<i\le N(t_+)
 \quad\Longrightarrow\quad
 \mu_i(t_-)-\lambda(t_-)\ge0>\mu_i(t_+)-\lambda(t_+).
\]
Continuity yields an intersection, possibly at the left endpoint.
Let $\mathcal W$ consist of the cells to which at least one rank is assigned. Then
\[
 c_{\rm net} nr\le\sum_{W\in\mathcal W}(N(t_+)-N(t_-))_+
       \le\cst_*|\mathcal W|+\eta nr
\]
by \eqref{regular:grid}. Retain the more populated parity of grid cells in $\mathcal W$ and one assigned index per retained cell. There are at least $(c_{\rm net}-\eta)nr/(2\cst_*)$ such cells. Even if an intersection is at a grid endpoint, the intervening cell gives separation $n^{-A}$. Spectral avoidance places all these intersections outside the closed retained set.
\end{proof}

\section{Exclusion of distant approximate eigenvectors}\label{sec:sharp}

\paragraph{Scale hierarchy guide.}
In the auxiliary geometric and spectral-window estimates of this section, the box lengths and window scales satisfy
\[
 1\ll m\ll n\ll N,\qquad r=n^{-\rho_0}\ll 1,\qquad h=\ee^{-D}\ll r,
\]
where $m$ is the local anchor radius, $n$ is the contact and crossing comparison scale, $N$ is the enclosing dyadic box length, $r$ is the phase-scan aperture and $h$ is the spectral window width. The finite-dimensional cluster estimates in the final subsection of this section use a separate asymptotic length $m\to\infty$ with $q\asymp m$. All power exponents are conservative choices taken to absorb polynomial losses.

Proposition~\ref{prop:cap-power} gives a stretched exponential
bound at a typical spectral pair. To identify the precise rate in
\eqref{eq:exact-rate}, we will exclude a second approximate
eigenvector far from the origin. The residual below includes
both bonds out of the support.

\begin{prop}[Exclusion of a distant trial]\label{prop:remote}
For $\rho$-almost every $(x,E)$ over $P_+$ and every $\alpha>0$,
for all sufficiently large integers $R$ there is no unit vector
supported on either $[R,2R]$ or $[-2R,-R]$ with
$\|(H_x-E)u\|\le\exp(-R^\alpha)$.
\end{prop}

Here is the structure of the proof. Such a trial and an eigenvector
at the origin give two distinct levels with very close energies.
By matching their translated germs in a much larger interval we
make them agree to high accuracy on a complex circle about a
distant crossing. The phase translation is small but nonzero.
It moves the times of the crossings of other levels by amounts
determined by their velocities. At the last of these times the
two lists of velocities are incompatible. Two facts are important.
\begin{enumerate}[\upshape (i)]
\item At equal limiting spatial positions the auxiliary velocities
agree. At opposite limiting positions they satisfy a different
identity. This uses the arithmetic of the fixed rotation.
\item A whole cluster can enter a small disc at once. We use a
Laurent coefficient when only one of the two restrictions sees
the nearest cluster. In visible dimension one we also use the
order of the real eigenvalues, by a comparison of the two
characteristic polynomials.
\end{enumerate}
We first give the geometric and matrix arguments, then construct
the circle and prove the proposition. We write $L=L(E)$.
The contradiction argument is carried out in the three subsequent sections.
The constants for dimension one will be fixed here, before choosing
the length multiplier in that argument.

\subsection{The geometry at a common energy}

\begin{cor}[The visible space at a fixed energy]\label{cor:common-visible}
For $\nu$-almost every $E$ in the band there is a single visible
space $V_E^{\rm vis}$ for $\pi_E$-almost every centered label.
\end{cor}
\begin{proof}
We first extend \eqref{eq:barycenter} to every fixed deficient rank,
including saturated kernels. Here and in this paragraph take
\emph{source} to mean a spectral pair of that rank. This is again
a condition on the jet. By saturation it suffices to fix one
of the countably many possible kernels $U$ of that rank and to
restrict the sources throughout to this kernel. We detail the scope
of the argument.
One can use the same countable frame caps and the same transverse
coordinates as in Section~\ref{sec:angular-setup}. The transport in
Proposition~\ref{prop:source} uses the kernel only through
\eqref{flat:mixed}, invertibility of the selected transverse matrix
and the return test \eqref{eq:source-overlap}. For this fixed $U$ the latter test always succeeds for large
$R$. In fact, let $k=\dim U$ and adjoin any test column $Z$
with $PZ\notin U$ to $k$ fixed independent integer generators.
By \eqref{flat:wedge}, for the height and image bounds in
\eqref{eq:source-overlap},
\[
 \Delta_U(Z)\ge c_U\exp(-20\tau R^\beta)(1+X)^{-k\tau}
                    > 2\exp(-X^{D_{\rm sep}}).
\]
Indeed $X\asymp R^\beta$ and
$20\tau R^\beta+k\tau\log(1+X)+\log(2/c_U)=o(X^{D_{\rm sep}})$.
For the remaining columns \eqref{flat:height} gives
$|q(Z)|\le C_U |PZ|=O_U(1+X)<\exp(X^\zeta)$.
Thus the same margins hold and the finite menu of
Lemma~\ref{lem:sparse} can be left unchanged for the target
tests. We spell out the two uses of target labels. For the incoming
comparison, at each fixed draw the source maps for a fixed site
are translations, since $\Pi_U$ depends only on $U$ in this chart.
If $C$ is the original compact set of jets, keep
$\mathcal A=F^{-1}(C)$ even when uniform starting thresholds
are imposed on a smaller set. Here $\mathcal A_R=\mathcal A$
for all sufficiently large $R$. The incoming domination of
Proposition~\ref{prop:source} and its uniform comparison of every
fixed jet coordinate give, in the product metric there,
\[
 \mu_{\rm in}(\mathcal A^c)
  \le(1+o(1))(F_\#\rho)
    \{J':0<\dist(J',C)\le\delta_R\}=o(1),\qquad \delta_R\to0,
\]
for the retained incoming law $\mu_{\rm in}$. Continuity from
above applies since the jet law is finite. This step imposes
no a priori rank restriction on the receiving labels.

The incidence
estimate of Lemma~\ref{lem:incidences} uses the same return test and
Lemma~\ref{lem:capentropy}, which covers every rank stratum.
Lemma~\ref{lem:markermass} uses a separate draw of a crossing
label from the entire conditional law. Its marginal is
$\sigma_E(\mathcal A_E)\dd\rho(y,E)$, where
$\mathcal A_E=\{x:(x,E)\in\mathcal A\}$. As in
Proposition~\ref{prop:endpoint}, first restrict to
$\sigma_E(\T^{\mathfrak d})\le D_\sigma<\infty$.
The marginal is then bounded by $D_\sigma\dd\rho(y,E)$.
This includes all target ranks. Exhaust by integer $D_\sigma$
after obtaining the almost everywhere statement.
Thus the upper count, lower count and matching of
Propositions~\ref{prop:upper}, \ref{prop:lower} and~\ref{prop:mirror}
apply on these compact pieces. In the reflection lower bound
the velocity conditions are $|h\cdot p_i|\ge c_0/2$ and
$h\cdot g_s=0$, together with the interior weight of the input.
Here is the contradiction in this setting, with the notation of
\eqref{eq:clipped-current}. If $\mathcal B>D_{\rm tr}V_E(h)+\epsilon_1$
on a positive mass of sources with this $V$, use the compact
restriction of that test and choose $d_0$ with
$4d_0\sup\mathcal B<\epsilon_1/4$. As above, arrange the losses in
the lower comparison to be less than $\epsilon_1/4$.
Along the selected experiments,
\begin{align*}
 2D_{\rm tr}V_E(h)+\epsilon_1
 &\le (1-2d_0)(2\mathcal B-\epsilon_1/4)-o(1)\\
 &\le R_+(\Phi_{g_s})+R_-(\Phi_{g_s})
 \le 2D_{\rm tr}Z_-+o(1).
\end{align*}
Indeed the last comparison charges $2D_{\rm tr}+o(1)$ per
matched unit by odd clipping and $2D_{\rm tr}$ per unused
output unit. Since $\limsup(Z_--V_E(h))\le0$, this excludes the
gap. For $V_E(h)=0$ the clipped integral is already zero.
Let $c_0\downarrow0$ first, using the integrable bound
$2D_{\rm tr}|h\cdot p|$ for fixed $D_{\rm tr}$. Subtracting
$D_{\rm tr}V_E(h)$ gives, for $s=|h\cdot p|$,
\[
 \int_{s>0}s\,\operatorname{clip}_{[-D_{\rm tr},D_{\rm tr}]}
       \left(\frac{v_0\cdot(p-g)}s\right)\dd\sigma_E\le0.
\]
The integrand has modulus at most $|p-g|$ and tends to
$v_0\cdot(p-g)$ as $D_{\rm tr}\uparrow\infty$.
Dominated convergence for both signs of each coordinate therefore
gives zero integral of $p-g$ over $\{s>0\}$. Along the normalized directions of
$(1,a,\ldots,a^{k-1})$ in the frame of $U$ for distinct rational
$a$, every $p\notin V$ is detected eventually by the polynomial
root bound. A final dominated limit gives
\[
 \int_{\{p\notin V\}}(p-g)\,\dd\sigma_E=0
\]
at almost every such source, where $V$ is its visible space.
The nonsaturation and minimal rank hypotheses in
Lemma~\ref{lem:transverse} enter the saturation argument through
its application after \eqref{eq:barycenter}. We stop before that
application.

This identity transfers to the centered law by \eqref{geo:center},
since the entire jet is translation invariant. More precisely,
\eqref{geo:center} identifies the joint laws of the energy and
jet, so their conditional jet measures relative to Lebesgue
measure in energy agree almost everywhere by disintegration.
One may first use indicators of a countable generating algebra of
cylinders in the energy and jet coordinates. Uniqueness of finite
measures then gives equality for all jet tests on the same energy
set. The two conditional measures on the phase coordinate itself
need not coincide.
Fix such an energy after imposing the countable conull requirements
above. By saturation
there are only countably many possible visible spaces. Choose one
of minimal dimension among the positive-mass spaces at this energy,
denoted $V$. Lemma~\ref{lem:collinear} gives, on a single conull
set, the implication
\[
 p\in V\quad\Longrightarrow\quad
 \operatorname{span}\{(F_{\alpha+e_j})_{j=1}^{\mathfrak d}:
                       \alpha\in\mathbb N_0^{\mathfrak d}\}\subseteq V .
\]
Here $p$ and the rows refer to the same auxiliary label.
The implication is a jet condition for each fixed $V$ and all
the saturated possibilities form a countable list. One can also
see it directly by applying Lemma~\ref{jet:relative} to
$u\cdot\nabla\lambda_i$ for an orthonormal basis of $V^\perp$.
If $p\in V$, these quantities on the reference branch at length
$m$ are $O(\ee^{-m^s/8})$ by \eqref{jet:many}. Cauchy's inequalities
for each fixed derivative lose only a power of $m$, so every
limiting row is perpendicular to $u$. Minimality now gives equality
for almost every label with $p\in V$.
If $V$ is the whole space we are done.
Otherwise, if $\pi_E\{p\notin V\}>0$, the barycenter identity
\eqref{eq:barycenter} just obtained for this case forces
all velocities inside $V$ to have a common value $g_*$. Indeed,
writing $m_{\rm out}=\pi_E\{p\notin V\}$ gives
\[
 m_{\rm out}g_*=\int_{p\notin V}p\,\dd\pi_E,\qquad
 \pi_E(\text{all labels})\,g_*=\int p\,\dd\pi_E=0 .
\]
Indeed the contribution from $p\in V$ is
$(D_E-m_{\rm out})g_*$, and \eqref{geo:mean} gives zero for
the sum. Since $D_E>0$ we get $g_*=0$ on a positive-mass set,
contradicting nonvanishing.
Thus almost every label has visible space $V$.
\end{proof}

\paragraph{A degenerate example.}
Let $v(x)=\varphi(k\cdot x)$ for $0\ne k\in\Z^{\mathfrak d}$ and a
nonconstant real analytic $\varphi$ on the circle. Every standard
finite branch is constant along $k^\perp$, since this is true of
every diagonal entry, also after the Fourier truncation. All limiting
rows are therefore multiples of $k$. Nonvanishing of the first
derivative gives exactly $V=\R k$ at typical pairs. The kernel is
saturated using columns $(0,p)$ with $p\in\Z^{\mathfrak d}$ and $k\cdot p=0$ and the integral
over velocities outside $V$ vanishes. This example explains why
the final positivity step for nonsaturated sources is omitted here.
The rank-one argument below works for every one-dimensional
visible space, whether or not $v$ has this special form.

\begin{lemma}[Arithmetic at a reflected pair]\label{reflect:local}
Let $\pi$ be orthogonal projection onto a visible space $V$ of
dimension $r\ge1$ with saturated complement. Write
$\delta=n^{-a}$ with $0<a_-\le a\le a_+$ and
$r a_+<\xi_{\rm pol}/4$. There are finite $A$ and $M$ with the
following property. Consider distinct $|j|\le Cn$ and integers
$k=k(j)$ with $|j+k|=o(n)$ uniformly. Suppose both lifts
$P(j,p_j), P(k,p'_j)$ are bounded and
\[
 x_j=\pi P(j,p_j),\qquad
 \pi P(k,p'_j)=F(x_j)+O(n^{-A}).
\]
Here $F$ is a common function with uniform $C^{M+1}$ bounds on a
fixed neighborhood of the inputs and may depend on $n$.
If the inputs lie in a cube of side $\delta$ in $V$, there are
$o(n\delta^r)$ indices with $\|DF(x_j)+I_V\|>n^{-1}$.
Consequently if the inputs lie instead in a $C\delta$ neighborhood
of finitely many uniformly regular compact hypersurface charts in
$V$, the corresponding bound is $o(n\delta)$.
The same estimates allow fixed bounded shifts of either projected
lift, absorbed into $F$.
\end{lemma}

\begin{proof}
A Lipschitz graph over a bounded set in $\R^{r-1}$ meets
$O(\delta^{1-r})$ grid cubes after thickening by $C\delta$,
since each base cube requires only $O(1)$ vertical intervals.
The uniform cube estimate thus gives $O(\delta^{1-r})o(n\delta^r)=o(n\delta)$.
Argue on a subsequence on which a chosen cube contains at least
$\varepsilon N_0$ offending indices for some $\varepsilon>0$,
where $N_0=n\delta^r$. All constants below may depend on
$\varepsilon$.

\emph{Affine maps.}
First suppose at least $\varepsilon' N_0$ indices in the cube
satisfy, for integer columns $Z'_j$ with heights $o(n)$ and
bounded images,
\begin{equation}\label{reflect:local-aff}
  \pi P Z'_j=B_0 x_j+u_0+O(n^{-B}),\qquad \|B_0\|\le C .
\end{equation}
Here $\varepsilon'>0$ is any fixed number. We show
$\|B_0\|=O(n^{-B}/\delta)$ for every sufficiently large $B$.

Quotient $\Z^{\mathfrak d+1}$ by its intersection with
$\ker(\pi P)$. This subgroup is primitive, of rank $\mathfrak d-r$
by saturation. Identify the quotient with $\Z^R$, $R=r+1$,
write $H$ for the quotient map and its real extension and
let $L H=\pi P$. Then $e=H(1,\omega)\ne0$, $\ker L=\R e$ and
\begin{equation}\label{reflect:local-dc}
 |\ell\cdot e|\ge c_1|\ell|^{-\tau},\qquad
 |L\ell|\ge c_1|\ell|^{-\tau}\qquad(0\ne\ell\in\Z^R).
\end{equation}
For the first inequality apply \eqref{eq:dc} to $H^t\ell$,
including the constant case. For the second lift $\ell$ by a
fixed integral right inverse of $H$ and use \eqref{geo:proj-arith}.
Set $Z_j=H(j,p_j)=je+O(1)$ and $W_j=H Z'_j$.

Choose a linear functional $t$ with $t(e)=1$ and put
$D z=(t(z)/n,Lz/\delta)$. The points $D Z_j$ lie in a translate
of a bounded box. They contain $R+1$ vertices of a simplex
whose difference matrix has inverse norm $O_{\varepsilon'}(1)$.
Indeed, for any fixed small $s>0$ a slab of width $s$ contains
at most $C s N_0+o_s(N_0)$ of these points, uniformly in its
unit normal and center. To see this, replace $t(Z_j)/n$ by $j/n$
up to $O(1/n)$ and divide the height range into $O(1/s)$ intervals
of normalized length comparable with $s$. Enlarge the slab by
$O(s)$ on each piece. Apply the grid estimate of
\eqref{eq:geo-poly} on each corresponding consecutive index
interval to the bounded lift region intersected with the cube
and the enlarged slab. The total volume after summing with the
height lengths is $O(s\delta^r)$, by integration in the scaled
coordinates $(j/n,\pi P/\delta)$ with the remaining coordinates
bounded. In fact one scaled coordinate of the unit normal has
modulus at least $R^{-1/2}$, so the corresponding slices have
length $O(\sqrt R\,s)$. The relative discrepancy is
$O_s(n^{1-\xi_{\rm pol}}/N_0)=O_s(n^{ra_+-\xi_{\rm pol}})=o_s(1)$.
Each index interval uses a translated initial phase in the same
discrepancy inequality, so the height partition costs only a
constant for fixed $s$. The normalization is legitimate since
$Le=0$ and the first inequality in \eqref{reflect:local-dc}
ensures $e\ne0$.
Choose $s$ small in terms of $\varepsilon'$ and successively
pick vertices away from the preceding affine span. If $M_0$ is the
matrix of scaled edges from the first vertex, the successive
altitudes give $|\det M_0|\ge s^R$, so
$\|M_0^{-1}\|\le C_R\|M_0\|^{R-1}s^{-R}=O_{\varepsilon'}(1)$.

Define $W=B_1 Z+u_1$ by exact affine interpolation on the simplex.
For each other input the affine relation with the simplex,
cleared by the integer determinant, has coefficients $O(n^R)$.
The same integer combination of the $W_j$ has norm $O(n^{R+1})$
and $L$-image $O(n^{R-B})$ by \eqref{reflect:local-aff}.
For a nonzero combination \eqref{reflect:local-dc} would give
$c n^{-(R+1)\tau}\le C n^{R-B}$, impossible for $B>R+(R+1)\tau$.
All inputs therefore satisfy $W_j=B_1 Z_j+u_1$.

The lattice $\Lambda$ generated by the differences of the $Z_j$
has bounded index. Indeed their convex hull has volume $O(n\delta^r)$
by the scaled cylinder and contains at least $c_{\varepsilon'} N_0$
distinct input points since $Z_j=je+O(1)$. Triangulate the hull
using all those points as vertices, inserting points successively
by subdivision along the minimal face containing each one. There
are at least the number of vertices divided by $R+1$ simplices
of dimension $R$, each of volume at least
$[\Z^R:\Lambda]/R!$. Thus
Since $Dz=(t(z)/n,Lz/\delta)$ scales one direction by $n^{-1}$ and $r$ directions by $\delta^{-1}$ on $R=r+1$ dimensions, $|\det D|^{-1}\asymp n\delta^r$ and
\[
 \frac{c_{\varepsilon'}N_0}{R+1}\frac{[\Z^R:\Lambda]}{R!}
 \le\operatorname{vol}(\operatorname{conv}\{Z_j\})
 \le C|\det D|^{-1}\le C' n\delta^r ,
\]
so $[\Z^R:\Lambda]\le C'(R+1)R!/c_{\varepsilon'}$ after canceling $N_0=n\delta^r$.
The index is a common denominator of $B_1$
since $B_1\Lambda\subset\Z^R$.

The first row of $D B_1 D^{-1}$ is $o(1)$ by the heights of
the outputs and the simplex-volume lower bound. The lower rows equal
$(0,B_0)+O(n^{-B}/\delta)$ by \eqref{reflect:local-aff}.
Thus $\det B_1=o(1)$ and bounded denominators give $\det B_1=0$.
Since $\|D\|=O(1/\delta)$ and $\|D^{-1}\|=O(n)$, the cleared
matrix has entries $O(n/\delta)=O(n^2)$. Minors give a nonzero
left null row $\ell\in\Z^R$ of size $O(n^{2R})$.
Write $B_1e=\alpha e+w$ with $t(w)=0$. As $De=(1/n,0)$
and $L$ is invertible on $\ker t$ onto $V$,
\[
 |w|\le C|LB_1e|\le C\delta\,\frac{n^{-B}}{n\delta},\qquad
 |\alpha|=\frac{|\ell\cdot w|}{|\ell\cdot e|}
 \le C|\ell|^{1+\tau}|w|,
\]
using \eqref{reflect:local-dc}. Hence
$|B_1e|=O(n^{-B-1+2R(1+\tau)})$. Applying the first inequality
of \eqref{reflect:local-dc} to each cleared row now gives
$B_1=0$ for large $B$. This proves the affine assertion with
a threshold $B_*$ depending only on $R,\tau$.
For example $B_*=10(R+1)(1+\tau)$ suffices, since the upper
bound for each cleared row applied to $e$ is then $o(n^{-2\tau})$.

\emph{Interpolation in the increments.}
Write $\Phi=F+I_V$ and $Y_j=(j+k,p_j+p'_j)$, so
$\pi P Y_j=\Phi(x_j)+O(n^{-A})$ and $q(Y_j)=o(n)$.
Choose the fixed integers $k_0\ge3,A,M$ with
\[
  k_0a_->\tau+1,\qquad A>B_*+\tau+5 k_0+20,
  \qquad M>k_0+(A+2)/a_- .
\]
Let $\mathcal A$ be the offending indices in the cube and
$\mathcal D=\mathcal A-\mathcal A$. Every $h\in\mathcal D$
has a unique projected difference $\delta u(h)$ formed by
$x_{j+h}-x_j$. Indeed any two lifts at the same increment differ
by a bounded integer vector, whose projection is either zero
or bounded away from zero. The projected differences are
$O(\delta)$. By \eqref{eq:geo-poly},
$|\mathcal D|\le C N_0$. A valid $l$-tuple with origin $j$ has
$j+\sum_{i\in S}h_i\in\mathcal A$ for every subset
$S\subset\{1,\ldots,l\}$. By the Cauchy--Schwarz induction
of \eqref{geo:cubelow}, using $|\mathcal A|\ge\varepsilon N_0$,
there are at least $c_l N_0^{l+1}$ valid tuples with origin
for each $l\le k_0$.
Explicitly, let $A_{\bf h}$ be the possible origins at fixed
increments and $C_l=\sum_{{\bf h}\in\mathcal D^l}|A_{\bf h}|$.
Two ordered origins give the next increment by subtraction,
including zero. Thus $C_0=|\mathcal A|$ and
\[
 C_{l+1}=\sum_{\bf h}|A_{\bf h}|^2\ge C_l^2/|\mathcal D|^l .
\]
Each fixed tuple has at most $|\mathcal A|\le|\mathcal D|$
origins. This also gives the required lower bound for the number
of distinct increment tuples.

For any polynomial of degree at most $M$ in $l$ vector variables,
a bound by $\epsilon$ on
$(u(h_1),\ldots,u(h_l))$ for at least $c_l' N_0^l$ tuples of
distinct choices in $\mathcal D^l$ bounds every coefficient by
$O(\epsilon)$. Indeed any fixed cube of side $s>0$ in $V$
receives at most $C s^r N_0+o_s(N_0)$ increments, by applying
\eqref{eq:geo-poly} in the bounded lift region with projected
restrictions of width $s\delta$. Hence the selected empirical
measures, normalized by $N_0^l$, have positive limiting mass
on a subsequence and every weak limit has bounded density by
the product cube bound. If the coefficient assertion failed,
divide by the maximum coefficient and pass to a nonzero
polynomial limit on the bounded input box. Its zero set would
carry that positive absolutely continuous measure, impossible
by Fubini and univariate root counting. This also proves the
vector version by components.

\emph{Elimination of nonlinear terms.}
The alternating sum of $\Phi(x_j)$ over a valid $k_0$-tuple
can be written, with $v_i=\delta u(h_i)$, as
\[
 \int_{[0,1]^{k_0}} D^{k_0}\Phi\Big(x_j+\sum_i t_iv_i\Big)
       [v_1,\ldots,v_{k_0}]\,\dd t=O(\delta^{k_0}).
\]
The corresponding alternating sum of $\pi P Y_j$ has modulus
$O(n^{-k_0a_-}+n^{-A})=o(n^{-\tau})$ and comes from a column
of height $O(n)$ with bounded image. By \eqref{geo:proj-arith}
it vanishes. Thus the integral is
$O(n^{-A})$. Choose an origin $j_0$ admitting at least
$c N_0^{k_0}$ valid tuples and expand $\Phi$ at $x_{j_0}$
through degree $M$ in $z=(x-x_{j_0})/\delta$. The error
on the bounded box is $O(\delta^{M+1})=O(n^{-(M+1)a_-})=O(n^{-A})$.
The $k_0$-fold mixed
difference of this Taylor polynomial at zero is polynomial
in the normalized increments. Its coefficients are
$O(n^{-A})$ by the interpolation just proved. For a multi-index $\alpha$ of degree at least
$k_0$, write $\alpha=\sum_{i=1}^{k_0}\alpha_i$ with $|\alpha_i|\ge1$.
In the mixed difference of $z^\alpha$ only the full sum contributes
to $\prod_i u(h_i)^{\alpha_i}$, with coefficient
$\alpha!/\prod_i\alpha_i!$. No other Taylor monomial contributes
to that coefficient. We have proved
\[
 \pi P Y_j=Q((x_j-x_{j_0})/\delta)+O(n^{-A})
 \qquad(j\in\mathcal A),
\]
where $Q$ is the Taylor polynomial through degree $k_0-1$.

Suppose this assertion holds at degree $m\ge2$. Fix $l=m-1$
increments admitting at least $c' N_0$ valid origins, with
$c'>0$ sufficiently small. If $M_l$ tuples meet this threshold, then
\[
 c_l N_0^{l+1}\le C_l\le c'N_0|\mathcal D|^l+M_l|\mathcal A|
 \le c'C^l N_0^{l+1}+CM_l N_0 ,
\]
so $M_l\ge c''N_0^l$ for $c'C^l<c_l/2$. The $l$-fold difference of $Q$
at these origins is affine in $x_j$ with linear part
\[
 \delta^{-1} D^m Q[u(h_1),\ldots,u(h_l),\,\cdot\,].
\]
Its norm is bounded since $D^m Q=O(\delta^m)$.
The corresponding differences of $Y_j$ have bounded images
and heights $o(n)$. The affine assertion bounds the linear part
by $O(n^{-A}/\delta)$. Interpolation in the increments now
bounds the degree-$m$ coefficients by $O(n^{-A})$, so they
can be removed with this precision. Continue to degree one
and apply the affine assertion to the first-order Taylor
polynomial. It gives
$\|D\Phi(x_{j_0})\|=O(n^{-A}/\delta)<n^{-1}$, contrary to
the choice of $\mathcal A$.
\end{proof}

\begin{prop}[Uniform multiplicity in visible dimension one]
\label{reflect:rankone}
Fix a typical energy $E$ with a common one-dimensional visible
space $V$, write $U=V^\perp$ and let $\pi$ project to $V$.
There is $K(E)<\infty$ independent of the compact exhaustion
with the following property. Use any fixed finite disjoint
collection of compact centered sections at $E$ as in
Proposition~\ref{geo:charts}, whose points all have this
visible space and satisfy the uniform estimates of
Lemma~\ref{geo:uniform} and the growing-order estimates of
Lemma~\ref{geo:anchor}. Require the usual uniform starting
thresholds for Propositions~\ref{prop:line-cover}
and~\ref{prop:line-trace}. All these requirements permit
exhaustion up to a conditional null set.

Let $n^{-a_+}\le r\le n^{-a_-}$ with $0<a_-\le a_+$.
Use any fixed finite number of integer intervals on a common
orbit, with their union of diameter at most $C n^B$, $B\ge1$ fixed.
At each physical center $j$ use a lift $Y_j$ of $y_0+j\omega$
within $C r$ of a point $y_j$ on one of the sections, in its
chosen bounded lift chart. A contact is a time $t_j$ in a bounded
scan range satisfying
\begin{equation}\label{reflect:rank-contact}
 \big|G_j(Y_j+rt_jd_z)-f_0(t_j)\big|\le C r n^{-A},
\end{equation}
where $G_j$ is the section extension, $|d_z|\le C$ and $f_0$
is a common function of Lipschitz constant at most $C r$.
For $A>B\tau+2$ and all sufficiently large $n$, each interval
of times of length $C n^{-A}$ contains contacts for at most
$K(E)$ distinct physical centers. There is no exclusion of offsets
or times in this assertion. The starting size may depend on the
sections and the fixed parameters. A fixed finite list of unrelated
orbit origins can instead be treated by adding the bounds for
those origins.
\end{prop}

\begin{proof}
\emph{Uniform counting constants.}
Fix a standard coordinate column $B_1$ with $|\pi B_1|\ge
1/\sqrt{\mathfrak d}$. Take $J=E$, $D=g\cdot B_1$.
Use an exhaustion whose plateaus contain successively the regions
$|D|\ge 1/j$ on each compact energy band, up to the common upper
bound for $|D|$. Any finite collection of compact pieces on which
$D\ne0$ is covered by one such plateau. The coordinate column can
also be chosen on the common good set since there are only
$\mathfrak d$ choices.
For the countable family of cutoffs $0\le\chi\le1$ exhausting
the nonzero $D$'s on the band in Proposition~\ref{jet:density}, set
\[
 R_l^\chi=\sum_{m\ge l,\ m\ {\rm dyadic}}|p_m^\chi-p_{2m}^\chi|.
\]
By summability the tails are integrable and decrease to zero
almost everywhere. Moreover $p_m^\chi\le p^\chi+R_l^\chi$
almost everywhere for dyadic $m\ge l$ and $p^\chi$ is bounded
by the density of $\nu$ there. Take simultaneous Lebesgue points
of the countably many tails and of the density of $\nu$, using
Corollary~\ref{jet:dos}. At this $E$, for each cutoff first choose
$l$ with $R_l^\chi(E)\le1/2$. Writing $D_\nu(t)$ here for the density
of $\nu$ on the band, we have for every dyadic $m\ge l$
\[
 \frac1{2u}\int_{E-u}^{E+u}p_m^\chi(t)\dd t
 \le\frac1{2u}\int_{E-u}^{E+u}(D_\nu(t)+R_l^\chi(t))\dd t
 =D_E+R_l^\chi(E)+o(1).
\]
In particular,
\begin{equation}\label{reflect:rank-density}
 \int_{E-u}^{E+u}p_m^\chi(t)\dd t\le2(D_E+2)u
\end{equation}
for every sufficiently small $u>0$ and all dyadic $m\ge l$.
Both thresholds, but not the coefficient, may depend on the cutoff.

In \eqref{eq:line-density} only radii tending to zero are needed,
so \eqref{reflect:rank-density} gives a common $\cst_*$.
In Lemma~\ref{lem:line-budget}, $\cst_1$ depends only on the
upper bound for $|D|$, which is at most $\|\nabla v\|_\infty$.
The cutoff margin is used only to put the counted indices on
the plateau for large $N$. The exceptional term is $o(|Y|)$
and the remaining bound is the displayed volume estimate at
the end of that proof. Thus $\cst_2$ is uniform after increasing
the starting threshold. The small $T$ in \eqref{eq:line-cells}
is fixed once for $U$. In particular the bound
$48\cst_2/T^{\mathfrak d-1}+N^{-2}$ in
Proposition~\ref{prop:line-trace} is uniform. Denote a common
upper bound for the centered middle trace by $K_1(E)$.
In the last counting inequality of Proposition~\ref{prop:line-cover}
the lower volume uses only the fixed frame Jacobian, $T$ and the
factor $1/2$ in Lemma~\ref{lem:line-propagate}. Consequently the
number of representatives is at most $K_2(E)$ uniformly.
Take all original lifts in a common bounded region. The same
count in Proposition~\ref{prop:line-labels} bounds the number
of full jets at $E$ by $K_3(E)$, independently of the plateau.
Indeed any finite list of good points lies on one plateau and
the orders distinguishing its different jets affect only the
thresholds. All uniform assertions concern a fixed finite choice
of compact sections at a time.
More explicitly, in the volume comparison let $Q$ be the fixed
cell in the flat coordinates and call its half-width $T_{\rm cell}$
to distinguish it from the long-interval multiplier. If $N_{\rm rep}$
disjoint images are counted at scale $N$ and radius $\varrho$,
the comparison has the form
\[
 c N_{\rm rep}N |Q|\varrho
      \le 4N\cst_*(\cst_1+1)\varrho .
\]
Here $c>0$ depends on the fixed Jacobian and propagation fraction.
A small value of $|D|$ can shrink the admissible $\varrho$ but
does not enter this bound after cancellation. Lifts may be
normalized by integral translations when setting up the charts.
For example, using a common lower constant $c$ in the two volume
comparisons, we can use
\[
 K_1=1+48\cst_2/T_{\rm cell}^{\mathfrak d-1},\qquad
 K_2=K_3=1+\frac{4\cst_*(\cst_1+1)}{c|Q|}.
\]
For $K_3$ one counts phase--index pairs. Even when images overlap
in phase, a shared index would approximate both prescribed jets in
the finitely many distinguishing derivatives. Taking the scale
after fixing a finite sample makes this impossible. If more than
$K_3$ jets occurred, such a finite sample alone would violate the
bound. Neither the sample nor a later interval multiplier is used
to set the constants.

\emph{Classes of contacts.}
Apply Proposition~\ref{prop:line-cover} to the union of the sections
at a dyadic length comparable with $\sqrt n$.
Assign points to covering representatives and refine by equality
of the full jet. In each of at most $K_2(E)K_3(E)$ classes one has
\[
  |\pi(y_j-y_*-PZ_j)|\le\exp(-n^\kappa),\qquad
  |Z_j|\le C\sqrt n,\qquad |PZ_j|\le C
\]
with a common representative $y_*$ and some $\kappa>0$.
Within the given interval of times, choose one contact for each
distinct index. Set $\Delta_j=Y_j-y_j$. For $j,l$ in the same
class we claim
\begin{equation}\label{reflect:rank-flat}
 |\pi(\Delta_j-\Delta_l)|\le 2\exp(-n^\kappa).
\end{equation}
Indeed expand each $G_j$ at $y_j$ through a fixed order $P_0$
with $(P_0+1)a_->B\tau+2$. By equality of jets and
\eqref{flat:mixed} this is one polynomial of a single scalar
argument in $V$, with nonzero linear coefficient. Its derivative
is bounded away from zero on the $O(r)$ range for large $n$,
uniformly on the prescribed pieces. Put $s_i=\pi(\Delta_i+rt_i d_z)$.
The mean value theorem for the common polynomial gives
\[
\begin{aligned}
 c|s_j-s_l|&\le 2Crn^{-A}+Cr|t_j-t_l|+O(r^{P_0+1}),\\
 |\pi(\Delta_j-\Delta_l)|&\le |s_j-s_l|+Cr|t_j-t_l|
 \le C'(r n^{-A}+r^{P_0+1})=o(n^{-B\tau}).
\end{aligned}
\]
On the other hand the same projected difference is an image under
$\pi P$ of an integer column of height $O(n^B)$ and bounded image,
up to $2\exp(-n^\kappa)$. This follows by subtracting the two
representative equations and using $Y_j-Y_l=(j-l)\omega-p_{jl}$
for an integer vector $p_{jl}$. The main image must vanish by
\eqref{flat:exact}, proving \eqref{reflect:rank-flat}.

\emph{Disjoint observation intervals.}
Choose an integer $R_0$ so that each centered unit eigenfunction
on the chosen compact pieces has norm at least $3/4$ on
$[-R_0,R_0]$. The sets obtained from these pieces by translating
by $b\omega$, $|b|\le2R_0$, are disjoint for distinct pairs of
piece and shift. Indeed a coincidence would give two eigenfunctions
at one phase and energy. Simplicity and the leftmost-center
convention force the same shift and hence the same piece.
By compactness these finitely many translated sets have a
positive separation before thickening. Thus different physical
centers represented here are more than $2R_0$ apart for large $n$
and any one center belongs to just one piece.

Fix a class and one index $j_0$ in it. At $y_j$ make the displacement
\[
 \theta_j=\Delta_j-\Delta_{j_0},\qquad
 y_j+\theta_j=y_{j_0}+(j-j_0)\omega\pmod{\Z^{\mathfrak d}} .
\]
It has size $O(r)$ and its visible component satisfies
\eqref{reflect:rank-flat}. Choose a common dyadic radius
$m\asymp n^\epsilon$ for the box $[-m,m]$ with $\epsilon>0$ sufficiently small.
For clarity we give the transfer of the observation mass.
In the centered Dirichlet box at $y_j$ with Fourier degree $m^2$,
take the ordered levels within $\exp(-m^{c_1})$ of $E$.
Here $c_1$ denotes the rational proximity exponent imposed in
Lemma~\ref{geo:anchor}, fixed on the pieces before choosing $m$.
It can be taken separately on each piece. In the choices below
take $c_3$ smaller than the minimum of this finite list and $C$
large enough for all pieces. For the projection
$P_m$ onto this list the smaller exponent gives a larger window
than in Lemma~\ref{geo:uniform}. Indeed its cut vector $u_m$
satisfies
\[
 \|(1-P_m)u_m\|\le \ee^{m^{c_1}}
             \|(H^{(m)}-E)u_m\|=o(1),
\]
where $H^{(m)}$ is this truncated Dirichlet operator. The cut vector
differs in norm by $o(1)$ from the centered eigenfunction after
extension by zero. The sum of the norm changes of the individual
projections under $\theta_j$ is $O(m^{C+1}r)=o(1)$ by the common
holomorphic radius and Cauchy's estimate, choosing $\epsilon$
after $C$. Every such level at the moved phase is within
$\exp(-m^{c_2})$ of $E$ for some $c_2>0$.
Indeed first displace only by $(1-\pi)\theta_j$. The Taylor
comparison \eqref{jet:many} through $\lfloor m^{c_3}\rfloor$
orders, for small $c_3>0$, gives a stretched exponentially small
error because each positive-order limiting coefficient in that
direction vanishes. The sum of coefficient errors is bounded by
their common bound times $\exp(C|\theta_j|)$ and the Taylor tail by
$C(C m^C r)^{\lfloor m^{c_3}\rfloor}$ on decreasing $\epsilon$.
Restore the visible displacement by the real eigenvalue Lipschitz
bound and \eqref{reflect:rank-flat}. These uniform estimates allow
a decrease of $c_2$.
For the order of choices, take $0<c_3<c_1$ so that
$m^{c_3}\le c m^{c_1}/\log m$ eventually, then choose
$\epsilon$ with $\epsilon(C+1)<a_-/2$ and $\epsilon c_3<\kappa$.
The initial proximity is stronger than the proximity test in
\eqref{jet:many} with exponent $c_1$. For any fixed $0<c_2<c_3$
we have $m^{c_2}=o(n^\kappa)$ and, for $n$ large,
\[
 \ee^{m^{c_2}}(C m^C r)^{\lfloor m^{c_3}\rfloor}
 \le\exp\big(m^{c_2}-(a_-/2)\lfloor m^{c_3}\rfloor\log n\big)=o(1).
\]
The initial and coefficient errors are also $o(\exp(-m^{c_2}))$.

Project the centered vector onto the moved list and normalize.
The resulting vector has norm at least $1/2$ in the observation
interval and residual at most $\exp(-m^{c_2})$ in the finite box.
The replacement by the true sampling costs $O(\exp(-c m^2))$.
Cut inside the two exterior quarters using Lemma~\ref{lem:cuts}
with witnessing lengths comparable to $m^t$, choosing $0<t<c_2/2$
and $t A_{\rm cut}<1$, where $A_{\rm cut}$ is the power required
for the search interval in that lemma. The cut entries are
$O(\exp(-c m^t)+\exp(C m^t-m^{c_2}))$.
Write $\chi$ for the restriction between the cuts and $w$ for the
normalized vector on the moved list. Each cut bond $(i,i+1)$
contributes $|w(i)|^2+|w(i+1)|^2$ to $\|[H,\chi]w\|^2$,
where $H$ is the true operator at the moved phase. Since
$\|\chi w\|\ge1/2$, the normalized zero extension has residual
\[
 \frac{\|(H-E)\chi w\|}{\|\chi w\|}
 \le 2\big(\|\chi(H-E)w\|+\|[H,\chi]w\|\big)
 \le C(\ee^{-cm^t}+\ee^{Cm^t-m^{c_2}})\le\ee^{-m^{c_4}}
\]
for $0<c_4<t$, retaining observation norm at least $1/2$.
At $y_{j_0}$ this trial is translated to center $j-j_0$.

All these trials fit in the middle half of a centered dyadic box
of length $N\asymp n^{B+1}$. Project to the window of radius
$\exp(-N^\zeta)$ about $E$ for its standard Fourier truncation,
with $(B+1)\zeta<\epsilon c_4/2$. The spectral theorem bounds
the norm change by
\[
 \ee^{N^\zeta}(\ee^{-m^{c_4}}+C\ee^{-cN^2})=o(1),
 \qquad N^\zeta/m^{c_4}=O(n^{(B+1)\zeta-\epsilon c_4}).
\]
Hence the trace on each
observation interval is at least $1/9$, since the projected
trial has norm at most one and observation norm at least $1/3$.
Indeed, if $\Pi$ is the spectral projection, $P_I$ the projection
onto an observation interval and $w$ its unit trial, then
\[
 \tr(P_I\Pi P_I)=\|P_I\Pi\|_{\rm HS}^2
              \ge\|P_I\Pi w\|^2\ge 1/9 .
\]
Only the observation intervals have to be disjoint. Summing and
using the middle trace bound at $y_{j_0}$ gives at most $9K_1(E)$
centers in this class.
We may take $K(E)=9K_1(E)K_2(E)K_3(E)$, independently of
$R_0$, the number of pieces and the number of intervals.
\end{proof}

\begin{remark}[Weights at one physical center]\label{reflect:rank-weight}
In the proof of Proposition~\ref{prop:regular-grid}, use the
entire fixed compact sections in dimension one. The total
exceptional weight may still be made $\le\eta nr$ as there,
with per-cell retained weight at most $K(E)$, independently of
$\eta$. Indeed cap the total selected weight of each site $j$
in \eqref{regular:site} by $|u_{y_I}(b_0)|^2$, reducing its
individual weights proportionally if necessary. The lower bound
\eqref{regular:site} still holds. Its summation and
\eqref{regular:upper} charge all discarded and excess weight by
$C_{H,E}\zeta nr+o(nr)$. With the physical center $j-b_0$
fixed, its lift belongs to a unique strip by the disjoint charts
and the half-open convention. All offsets therefore use the same
representative $y_I$ and their capped weights sum to at most
$\sum_{b_0}|u_{y_I}(b_0)|^2=1$. Equation~\eqref{regular:model}
puts the selected contacts in \eqref{reflect:rank-contact}.
The proposition gives the asserted bound. The same proof on a
union of a fixed number of disjoint intervals uses the total
length for the error, summing their endpoint errors. A request
for a smaller error changes only the exhaustion and the starting
threshold.
For this use fix a single system of charts, strips and
representatives for the entire union, including sites whose
offsets come from different intervals.
\end{remark}

\begin{cor}[Contacts on equal or opposite sides]\label{reflect:contacts}
Use finitely many larger-speed compact pieces as in
Proposition~\ref{geo:selection}, with a common visible space $V$
as in Corollary~\ref{cor:common-visible}. Require the uniform
estimates of Lemma~\ref{geo:uniform} and, in deficient rank, the
uniform hypotheses of Lemma~\ref{geo:anchor}. In dimension one
include the common starting thresholds in
Proposition~\ref{reflect:rankone}. The uniform estimates of Lemmas~\ref{geo:uniform} and \ref{geo:anchor} (together with those of Proposition~\ref{reflect:rankone} in dimension one) are imposed
in the compact exhaustion before the comparison. Use indices
$|j|,|k|\le Cn$ in two lists of lifts as in \eqref{geo:contact}.
The base phases of the two lists may differ. The reference,
displacement and aperture $r$ are common. Write $a$ for the source
velocity, $b_1,b_2$ for the velocities at the two representatives
and
\[
 \lambda=\frac{(b_2-a)\cdot d}{(b_1-a)\cdot d}.
\]
Take the sector sufficiently small that both relative speeds along
$d$ and $d_z$ stay bounded away from zero. Use the aperture bounds
of Proposition~\ref{geo:occupancy} with
$\mathfrak d a_+<\xi_{\rm pol}/4$.

After arbitrarily small fixed loss of conditional mass as in
Lemma~\ref{geo:anchor}, for sufficiently large fixed $A$ one
can choose offsets outside a set of measure $o(1)$ with the
following properties. In visible dimension one the already
chosen compact pieces require no further loss of mass. Test pairs with normalized contact times within
$C n^{-A}$ of each other, allowing $o(n^{-A})$ perturbations.
For either $\sigma\in\{1,-1\}$ and $|k-\sigma j|=o(n)$ uniformly,
apart from $o(nr)$ distinct first indices we have
\begin{equation}\label{reflect:velocity}
 |b_2-a-\lambda(b_1-a)|+|\sigma b_2-\lambda b_1|
       \le C'(r+n^{-1}).
\end{equation}
The same exceptional bound holds for distinct cells of a grid of
mesh $n^{-A}$ meeting the tested pairs, including any fixed
multiple of this mesh as a tolerance. In particular,
\begin{enumerate}[\upshape (i)]
\item On the same side, $\sigma=1$, we have $b_2=b_1+O(r+n^{-1})$
in every visible dimension.
\item On opposite sides, $\sigma=-1$, there are only $o(nr)$
first indices and cells if $\dim V\ge2$ and $b_1$ is uniformly
separated from $\R a$. This separation can be imposed at an
arbitrarily small additional loss of conditional mass. The same
exceptional bound holds in dimension one when $b_1$ has sign
opposite to $a$ and the relative speeds have opposite signs.
\end{enumerate}
Equivalently, with $|k-\sigma j|\le\kappa n$, the number of
exceptional cells divided by $nr$ satisfies
\[
  \lim_{\kappa\downarrow0}\limsup_{n\to\infty}
      \frac{\#\{\text{exceptional cells}\}}{nr}=0
\]
for each fixed choice of the compact pieces. This double limit
holds also for the number of distinct exceptional first indices. All these statements
are uniform for the chosen good offsets.
\end{cor}

\begin{proof}
For full rank use the original lifts, with $V=\R^{\mathfrak d}$
and no index shifts. In deficient rank, for the reduction
\eqref{geo:reduced-contact} use
Lemma~\ref{geo:anchor} with the cover in
\eqref{geo:anchor-pair} taken at dyadic length comparable to
$\sqrt n$ instead of $n$. Then $|Z_j|=O(\sqrt n)$ there and
$\kappa_{\rm anc}$ is replaced by a smaller positive constant.
The multiplicity proof uses the same final box of length comparable
to $n$ with $\zeta_{\rm anc}$ chosen below the reduced exponent.
Thus the shifted indices still satisfy $|k-\sigma j|=o(n)$ and
have bounded multiplicity. There are only boundedly many pairs
of profiles after these reductions.

Indeed a cover error $\exp(-N^{a_2})$ with $N\asymp\sqrt n$
is at most $\exp(-n^{\kappa'})$ for $0<\kappa'<a_2/2$ at large $n$.
The two subtracted height corrections in the reflected relation
cost $O(\sqrt n)$ in total. The initial covering scale and the
final trace scale serve different purposes.
In visible dimension one the list $J$ in Lemma~\ref{geo:anchor}
is just $E$. There is only one fiber. Use the entire fixed
compact pieces in Propositions~\ref{prop:line-cover}
and~\ref{prop:line-labels}, refine the covering classes by
equality of the jet and select a representative of each class.
Subtracting its shift as in \eqref{geo:anchor-pair} gives the
same conclusion without sampling heights or discarding any
part of these pieces. The Taylor comparison and multiplicity
proof of Lemma~\ref{geo:anchor} still apply. In particular the
number of profiles is uniformly bounded across the compact
exhaustion by the counting argument in
Proposition~\ref{reflect:rankone}. For any fixed projected lift
in one class all corresponding original indices have coincident
model times when they are tested and the same proposition
bounds their multiplicity since the original times differ by
$o(n^{-A})$. Each list is treated at its own base phase.

For a projected auxiliary profile $G_i$ write $X$ for the projected
lift. For the fixed direction $d\in V$ of the sector solve
\[
 G_i(X+u+w_i(X,u)d)=F_{\rm s}(u+w_i(X,u)d),
 \qquad u\in V\cap d^\perp .
\]
These are physical coordinates. The implicit functions and all
required derivatives are bounded uniformly near the compact pieces
by the relative speed bound. Set
\[
  Q_i(X)=\big(w_i(X,0),D_u w_i(X,0)\big).
\]
Its differential is uniformly invertible. Indeed, put $w=w_i(X,0)$,
$\widetilde b_i=\nabla G_i(X+wd)$ and
$\widetilde a=\nabla F_{\rm s}(wd)$ in $V$. Then
\begin{equation}\label{reflect:dw}
 D_X w_i(X,0)=-\frac{\widetilde b_i^t}
                         {(\widetilde b_i-\widetilde a)\cdot d}.
\end{equation}
For $\eta\in\ker DQ_i$ the first component gives
$\widetilde b_i\cdot\eta=0$. For $u\in V\cap d^\perp$ write
$T_i u=u+(D_u w_i(X,0)u)d$. Differentiating first in $u$ and
then in the direction $\eta$ gives
\[
 (\widetilde b_i-\widetilde a)\cdot T_i u=0,\qquad
 \langle D^2G_i(X+wd)\eta,T_i u\rangle=0,
\]
since $D_Xw_i\,\eta=D_X(D_u w_i)[\eta]=0$.
Projection onto $d^\perp$ recovers $u$, so the image of $T_i$
is $V\cap(\widetilde b_i-\widetilde a)^\perp$.
This gives injectivity by \eqref{geo:rank},
with a uniform lower bound on smaller neighborhoods by compactness.
After a bounded subdivision each local inverse branch has uniform
derivative bounds through every prescribed fixed order.
When $\dim V=1$ the tangential space is zero. In the coordinate
along $d$, $Q_i=w_i(\,\cdot\,,0)$ and its derivative is
$-\widetilde b_i/(\widetilde b_i-\widetilde a)$, bounded away
from zero on the pieces under consideration.

We explain the order of the offset comparison in deficient rank.
Extend the reduced profiles constantly along $V^\perp$. At the
source this changes the values on the $O(r)$ neighborhood by
$O_P(r^{P+1})$ for every fixed $P$, by Taylor expansion at the
source and flatness of the jet. For the auxiliary profiles use
\eqref{geo:anchor-model} with the prescribed accuracy. A value
error $O_P(r^{P+1})$ costs $O_P(r^P)$ in normalized time by
transversality. Choose the orders to make all such errors
$o(n^{-A})$. Apply Lemmas~\ref{geo:offset} and~\ref{geo:pull}
with $e=d$ in the full offset domain and only then restrict
the resulting graph jets to $V\cap d^\perp$. This avoids any
need to intersect a good set of offsets with a prescribed slice.
A fixed factor in the matching tolerance can be absorbed by using
$A-1$ as the input exponent and increasing $A$ initially.
Compare the full lists of profiles before imposing a condition
on $k-\sigma j$, so the offset selection is independent
of that condition. For any fixed $D$ chosen before the grid
exponent $A$, we obtain $Q_2(X_k)=Q_1(X_j)+O(n^{-D})$.
In dimension one there is a direct check of this step. Since
$\mathsf{B}z\perp d$ and $V=\R d$, one has $\pi d_z=d$.
The reduced contact times are exactly $w_i(X,0)/r$, independently
of the offset. Hence the near coincidence of times alone gives
$|Q_2(X_k)-Q_1(X_j)|=O(r n^{-A})$ after the Taylor comparisons.
No assertion about the measure of offsets is needed for this
one-dimensional comparison.
With the subdivision chosen inside slightly larger inverse charts,
\[
 X_k=F(X_j)+O(n^{-D}),\qquad F=Q_2^{-1}\circ Q_1 .
\]
The functions $F$ have uniform bounds on the required neighborhoods.
The points $X_j$ lie within $O(r)$ of uniformly regular level
hypersurface charts of the first projected profile by
Lemma~\ref{geo:anchor} and the lower gradient bound.
Apply Lemma~\ref{reflect:local} with $\delta=r$ and $D$ sufficiently
large to the output index $-\sigma k$ and the map $-\sigma F$,
absorbing bounded translations from the two base phases.
Thus $DF(X_j)=\sigma I_V+O(n^{-1})$ except for $o(nr)$ indices.
If a first index admits several second indices failing the
derivative bound for the given profile pair, select just one of
them before applying that lemma. The argument does not require a
measurable selection.

Use \eqref{reflect:dw} at $X_j$ and $F(X_j)$.
The values and $u$-derivatives of the two implicit functions agree,
so $\widetilde a$ is common and the two relative gradients are
proportional. With
$\widetilde\lambda=((\widetilde b_2-\widetilde a)\cdot d)/
((\widetilde b_1-\widetilde a)\cdot d)$ this gives
\[
 \widetilde b_2-\widetilde a
   =\widetilde\lambda(\widetilde b_1-\widetilde a),\qquad
 DF(X_j)^t\widetilde b_2=\widetilde\lambda\widetilde b_1 .
\]
The velocities and ratio differ from the representative quantities
by $O(r)$, proving \eqref{reflect:velocity}. On the same side
subtraction gives $|(1-\lambda)a|\le C(r+n^{-1})$ and $a\ne0$.
On opposite sides $2\lambda b_1=(\lambda-1)a+O(r+n^{-1})$
with $|\lambda|$ bounded above and away from zero. This excludes
uniform separation from $\R a$, which costs arbitrarily little
conditional mass for $\dim V\ge2$ by angular absolute continuity.
When $\lambda<0$ the coefficient $(\lambda-1)/(2\lambda)$ exceeds
$1/2$, excluding the indicated opposite signs in dimension one.
More explicitly, in the scalar coordinates along $d$, the same
differentiation gives
\[
 1-\frac{a}{b_2}=\sigma\left(1-\frac{a}{b_1}\right)
                      +O(r+n^{-1}).
\]
Indeed $DF=Q_1'/Q_2'=\sigma+O(n^{-1})$ and the denominators
are bounded away from zero on the chosen pieces. Thus reflection
gives $1/b_1+1/b_2=2/a+O(r+n^{-1})$.

For each first index and fixed profile the unique transversal contact
can contribute to at most $2+\lceil 2C\rceil$ cells, since the
admissible times lie in an interval of length $2Cn^{-A}$ after
enlarging $C$ for the perturbations. This proves the cell bound.
If the double limit failed, one could take
$\kappa_i\downarrow0$ and $n_i\to\infty$ with the offending
proportion bounded below, contradicting the assertion already
proved on this sequence, since $|k-\sigma j|=o(n_i)$ including
the $O(\sqrt{n_i})$ index corrections.
\end{proof}

\subsection{Spectral windows and comparison of roots}
\begin{lemma}[Local moments for a spectral window]\label{lem:local-moments}
Let $H$ be a real restriction of the present family to an interval of $O(n)$
sites with bounded real endpoint shifts. For each site $j$ use the
short matrix $H_j$ on the intersection with $[j-p,j+p]$, retaining
the physical endpoints and using arbitrary bounded real shifts on
artificial ends. Write $B$ for a uniformly bounded real diagonal
matrix and $B_j$ for its restriction. Fix a real $w$ in our compact
positive-exponent interval. Let $h=\ee^{-D}$, with
\[
 \log n=o(D),\qquad l^{1-\xi}=o(D),\qquad D=o(l),
 \qquad l^A=o(p),
\]
where $A,\xi$ are as in Lemma~\ref{lem:cuts} and put
$F(u)=h^2/((u-w)^2+h^2)$.
All constants in the first comparison below are uniform for $w$
in the compact interval, by the uniformity of the cut estimates.
For every fixed word in $F(H)$ and $B$, its $j$-th diagonal entry
differs from that of the corresponding word in $F(H_j),B_j$ by
$O(\ee^{-c l})$. This holds for the true sampling and for a common
Fourier cutoff of degree at least $p^2$.

Suppose additionally that $\spec H$ misses
$\{u:h\ee^{-d}\le|u-w|\le h\ee^d\}$, where $d/\log n\to\infty$.
Set $P=\1_{[w-h,w+h]}(H)$. Denote the ordered short levels, their
diagonal projection entries at $j$ and the expectations of $B_j$
on their unit eigenvectors by $\lambda_{ji},w_{ji},b_{ji}$,
respectively. Suppose for every site the off-diagonal entries of
$B_j$ in the eigenbasis between levels in
$[w-\sqrt h,w+\sqrt h]$ have modulus at most $n^{C}\sqrt h$.
Then for every fixed integer $k\ge0$,
\begin{equation}\label{eq:local-moments}
 \tr_{\operatorname{ran}P}((PBP)^k)
    =\sum_{j,i} w_{ji}F(\lambda_{ji}) b_{ji}^k+o(1).
\end{equation}
At an exceptional set of sites the off-diagonal hypothesis may
be omitted if
\[
 \sum_{j\ {\rm exceptional}}\sum_{|\lambda_{ji}-w|\le\sqrt h}
 w_{ji}=o(1).
\]
\end{lemma}

\begin{proof}
Use
\[
 F(H)=\frac{h}{2\ci}\big((H-w-\ci h)^{-1}-(H-w+\ci h)^{-1}\big).
\]
For a fixed number of factors, choose that many successive disjoint
strips of lengths comparable to $p$ on the way to each artificial
end. In each strip choose a cut by Lemma~\ref{lem:cuts} at $w$.
Both imaginary perturbations and the Fourier error are admissible, since
\[
 (\ee^{-D}+C\ee^{-cp^2})\ee^{l^{1-\xi}}
 =\ee^{-D+o(D)}+O(\ee^{-cp^2+o(p^2)})=o(1).
\]
The choices can be nested increasingly away
from $j$. A side with a physical endpoint uses that endpoint at
every step.

Act on a unit vector supported between the preceding cuts, starting
with $e_j$. At the new cut bonds the resolvent output satisfies
the homogeneous equation on the witnessing intervals and has
norm at most $h^{-1}$. Thus both entries at every new bond are
$O(\ee^{-c l}h^{-1})$. Write $R,\widetilde R$ for the
resolvents of $H,\widetilde H$ before and after deleting these
bonds. For the input $u$ the vector $(H-\widetilde H)Ru$ is
supported at the cut bonds. The resolvent identity therefore gives
\[
 h\|(\widetilde R-R)u\|
 \le h\|\widetilde R\|\|(H-\widetilde H)Ru\|
 \le C\ee^{-cl}h^{-1}=C\ee^{-cl+D}\le C\ee^{-cl/2}.
\]
For both $H$ and $H_j$ the decoupled operation sends the vector
to the same vector supported between the new cuts. Since $F$
and every decoupled version have norm at most one and the diagonal
factor preserves support, induction on the word proves the first
assertion.

At a spectral point with $x=|u-w|/h$ either $x<\ee^{-d}$
or $x>\ee^d$. In the first case $1-F(u)\le x^2$. In the second
$F(u)\le x^{-2}$. Thus $\|F(H)-P\|\le\ee^{-2d}$ and
$\tr(F(H)-F(H)^2)\le Cn\ee^{-2d}$.
The comparison for $F$ and $F^2$ yields
\[
 \sum_{j,i}w_{ji} F(\lambda_{ji})(1-F(\lambda_{ji}))
   =\tr(F(H)-F(H)^2)+O(n\ee^{-c l})=o(1).
\]
For $k=0$ apply the trace comparison directly to $F$.
Otherwise apply it to $(F B F)^k$. Telescoping the $2k$ filter
factors gives
\[
 |\tr((F(H)BF(H))^k)-\tr((PBP)^k)|
 \le Cn\,(2k)\|B\|^k\ee^{-2d}.
\]
At the exceptional sites the diagonal entry of this word is
bounded in modulus by $C_k\|F(H_j)e_j\|^2$ and the corresponding
right side by $C_k\langle e_j,F(H_j)e_j\rangle$.
Both sums are $o(1)$ by the exceptional weight hypothesis
and the bound $O(nh)$ outside the window.
In each remaining short box let $Q_j$ select the $\sqrt h$ window.
Since $\|(1-Q_j)F(H_j)\|\le h^2/(h+h^2)\le h$, inserting $Q_j$
at all filters costs $O_k(h)$ in norm. In the eigenbasis write $R_j$
for the off-diagonal part of $Q_jB_jQ_j$. Then
\[
 \|R_j\|\le\|R_j\|_{\rm HS}\le(\operatorname{rank}Q_j)n^C\sqrt h
 \le C' n^{C+1}\sqrt h,\quad
 n^{C+2}\sqrt h=\exp((C+2)\log n-D/2)=o(1).
\]
Thus keeping only the diagonal costs $o(1)$ after summation.
The resulting contribution is
$\sum_{j,i}w_{ji} F(\lambda_{ji})^{2k} b_{ji}^k$ up to $o(1)$.
Use $0\le t-t^{2k}\le(2k-1)t(1-t)$ on $[0,1]$ and the
preceding trace estimate to prove \eqref{eq:local-moments}.
In particular, writing $W_{\rm exc}$ for the exceptional weight
above, the total error for fixed $k\ge1$ is
\[
 O_k\big(n\ee^{-cl}+n\ee^{-2d}+nh+
                n^{C+2}\sqrt h+W_{\rm exc}\big)=o(1).
\]
\end{proof}

\begin{remark}
For a directional derivative $B_j=\partial H_j$ the off-diagonal
condition follows on all regular short profiles. Indeed for
distinct normalized real eigenvectors $u_i,u_s$ differentiating
the eigenprojection equation gives
\[
 \langle u_i,B_j u_s\rangle
   =(\lambda_{js}-\lambda_{ji})\langle u_i,(\partial\Pi_s)u_s\rangle.
\]
For two levels in the window this gives
$|\langle u_i,B_j u_s\rangle|\le 2\sqrt h\,\|\partial\Pi_s\|$,
with the derivative polynomially bounded by Cauchy's estimate.
If the short weighted velocities receiving mass in
\eqref{eq:local-moments} approach a fixed finite set $S$, up to
total weight $o(1)$ and $\tr P$ is bounded, every eigenvalue of
the compression approaches $S$. Indeed, for nonempty $S$ let
$p(u)=\prod_{b\in S}(u-b)^2$. The formula for $k=0$ bounds
the total weight by $O(1)$. For each compressed eigenvalue $\mu$,
\[
 \dist(\mu,S)^{2|S|}\le p(\mu)
 \le\tr_{\operatorname{ran}P}p(PBP)
 =\sum_{j,i}w_{ji}F(\lambda_{ji})p(b_{ji})+o(1)=o(1),
\]
by uniform continuity on the bounded velocity range.
For $S=\varnothing$ the total weight is $o(1)$, forcing $P=0$.
\end{remark}

\begin{lemma}[Comparison across a real cluster]\label{lem:common-root}
Let $M_1(z),M_2(z)$ be real holomorphic symmetric matrices on
$|z|<2$, of sizes $k_1,k_2\le K$ independent of $z$.
Here real means real-valued on the real axis. Suppose, as $n\to\infty$,
\[
 M_i(z)=z\,\operatorname{diag}(0,d_{i,1},\ldots,d_{i,k_i-1})+o(1)
 \quad (|z|<2),
 \qquad c\le |d_{i,j}|\le C,
\]
with real slopes and with uniform errors in operator norm.
Suppose further that all gaps within each matrix on the real
interval $[-1/2,1/2]$ are at least $\ee^{-C_0n}$, where $C_0>0$.
For $1/2\le|z|\le1$ let $\lambda_i(z)$ be the unique eigenvalue
near zero. If
\begin{equation}\label{eq:cr-match}
 \sup_{|z|=1}|\lambda_1(z)-\lambda_2(z)|\le\ee^{-Qn},
 \qquad Q>10(C_0+1)(K+1)^4 ,
\end{equation}
then on every subsequence along which the two noncentral slope
lists stay a positive distance apart, each matrix eventually
has equally many positive and negative noncentral slopes.
The distance between lists is the least absolute difference,
taken as infinity if either list is empty.
In particular, if one list is nonempty and of one strict sign,
there must be an asymptotically common noncentral slope.
\end{lemma}

\begin{proof}
Suppose along a subsequence the two lists stay a fixed positive
distance apart. Write $D=k_1k_2$ and pass to constant sizes.
Put $d_{i,0}=0$ and
\[
 R(z,h)=\det\big(M_1(z)\otimes I_{k_2}
             -I_{k_1}\otimes M_2(z)-hI_D\big),
 \qquad F(z)=\partial_h R(z,0).
\]
The determinant is the product of the $D$ cross differences of
eigenvalues minus $h$, with multiplicities, by triangularization.
On $|z|=1$ one difference is bounded by \eqref{eq:cr-match}
and each of the others by $\|M_1(z)\|+\|M_2(z)\|\le C'$.
Thus the product is bounded by $(C')^{D-1}\ee^{-Qn}$ there,
and the maximum principle yields
\[
  |R(z,0)|\le C_K\ee^{-Qn}\qquad (|z|\le1).
\]
The derivative is a polynomial in the entries, so substituting
the two model matrices costs $o(1)$ uniformly on the closed disc.
At $h=0$ only differentiation of the central factor $-h$ contributes.
Disjointness of the lists gives
\[
 F(z)=c_n z^{D-1}+o(1),\qquad
 c_n=-\prod_{(i,j)\ne(0,0)}(d_{1,i}-d_{2,j}),
 \qquad |c_n|\ge c_*>0 .
\]
For $r=1/4$ and $r=1$, once $n$ is large,
\[
 \sup_{|z|=r}|F(z)-c_nz^{D-1}|<c_* r^{D-1}
 \le\inf_{|z|=r}|c_nz^{D-1}|.
\]
By Rouch\'e's theorem the $D-1$ zeros $\zeta_j$ in the unit disc, counted with multiplicity, all lie in $|z|<1/4$. The quotient $F(z)/\prod_{j=1}^{D-1}(z-\zeta_j)$ has removable singularities at each $\zeta_j$ and extends holomorphically with no zeros in $|z|\le1$. On $|z|=1$, $|F(z)|\ge|c_n|-o(1)\ge c_*/2$ and $|z-\zeta_j|\le1+|\zeta_j|<5/4$, so
\[
 \left|\frac{F(z)}{\prod_{j=1}^{D-1}(z-\zeta_j)}\right|
 \ge\frac{c_*}{2}\Big(\frac45\Big)^{D-1}\qquad(|z|=1),
\]
and hence throughout $|z|\le1$ by the minimum modulus principle.

Write $s=\ee^{-(C_0+1)n}$. Join $-1/2$ to $1/2$ by two vertical
segments and the horizontal segment at height $y\in[s,2s]$. Since
\[
 \left|[s,2s]\cap\bigcup_{j=1}^{D-1}
    \left(\Im\zeta_j-\frac{s}{4D},\Im\zeta_j+\frac{s}{4D}\right)\right|
 \le (D-1)\frac{s}{2D}<\frac{s}{2},
\]
we can choose $y$ outside the union. Then $|z-\zeta_j|\ge
|y-\Im\zeta_j|\ge s/(4D)$ on the horizontal segment and
$|z-\zeta_j|\ge1/2-|\zeta_j|>1/4$ on both vertical segments. Thus
\[
 |F(z)|\ge c'_*\prod_{j=1}^{D-1}|z-\zeta_j|
      \ge c'_*\left(\frac{s}{4D}\right)^{D-1}\qquad(z\in\Gamma).
\]
For $D=1$ the union is empty and the product is one.
In particular $Q/(2D)>(C_0+1)(D-1)$ since $D\le K^2$.
The eigenvalues of each matrix on $\Gamma$ can be labelled
continuously by their increasing real indices at $\Re z$.
Indeed Cauchy's estimate on circles of radius $1/2$ along the
vertical displacement gives
$\|M_i(z)-M_i(\Re z)\|\le4s\sup_{|w|<2}\|M_i(w)\|$.
For each real eigenvalue of $M_i(\Re z)$, the circle of radius $\ee^{-C_0n}/3$ stays at distance at least $\ee^{-C_0n}/3$ from $\spec M_i(\Re z)$ by the real gap $\ee^{-C_0n}$. Self-adjointness gives $\|(wI-M_i(\Re z))^{-1}\|\le 3\ee^{C_0n}$, and since $s=\ee^{-(C_0+1)n}$ and $|\Im z|\le2s$,
\[
 \|(wI-M_i(\Re z))^{-1}(M_i(z)-M_i(\Re z))\|
 \le 3\ee^{C_0n}\cdot C's=3C'\ee^{-n}<1
\]
for large $n$.
The linear homotopy therefore preserves the count of one in each disc.
Continuity of the ordered real eigenvalues and uniqueness in
each disc give the stated continuous labels.

Set $\tau_n=\exp(-Qn/(2D))$. On $\Gamma$ some cross difference
has modulus strictly below $\tau_n$, since
$|R(z,0)|\le C_K\ee^{-Qn}<\tau_n^D$. If two moduli were at most $\tau_n$, every term in the product-rule expansion of $\partial_h R(z,0)$ would contain at least one such factor, giving
\[
 |F(z)|\le D(C')^{D-2}\tau_n
 =D(C')^{D-2}\ee^{-Qn/(2D)}
 =o\big((s/(4D))^{D-1}\big),
\]
since $D\le K^2$ and \eqref{eq:cr-match} imply $Q/(2D)-(C_0+1)(D-1)>4(C_0+1)(K+1)^2>0$, contrary to the lower bound on $\Gamma$.
Thus the unique pair of indices is locally constant and hence
constant along $\Gamma$. At each real endpoint the pair must
be the two central roots by the model estimates and the separation
of all noncentral slopes across the two matrices.
The central index for matrix $i$ at $-1/2$ is one plus its
number of positive slopes. At $1/2$ it is one plus its number
of negative slopes. Their equality proves the assertion for
each list.
\end{proof}

\subsection{A signed invariant of a cluster of levels}
\label{sec:residue}
We establish two finite-dimensional estimates below, one for the central Laurent coefficient of a holomorphic symmetric matrix family and one for spectral truncation and real separation. Throughout both estimates the transpose is the bilinear transpose also for complex parameters.
A real holomorphic matrix is one taking real values on the real axis.

\begin{lemma}[The central Laurent coefficient]\label{lem:residue}
Consider a sequence of real holomorphic symmetric matrices $M(z)$
of bounded size on $|z|<2$, of the form
\begin{equation}\label{eq:res-model}
 M(z)=\begin{pmatrix}0&0\\0&zD\end{pmatrix}+o(1),
 \qquad \|D\|\le C,\qquad \epsilon D\succeq cI,
 \qquad \epsilon\in\{-1,1\},
\end{equation}
where $D$ is real symmetric, $c>0$ is fixed and the error is
uniform in operator norm. On $1/2\le|z|\le3/2$ denote the unique
root near zero by $\lambda(z)$ and set
\[
 m_0=\frac1{2\pi\ci}\int_{|z|=1}\lambda(z)\dd z.
\]
There is a real holomorphic orthogonal change of coordinates
$Q=I+o(1)$ on $|z|<3/2$ such that
\begin{equation}\label{eq:res-constant}
 Q^t M Q=\begin{pmatrix}a(z)&b^t\\ b&H(z)\end{pmatrix},
 \qquad b\text{ constant},\qquad
 m_0=-b^tD^{-1}b+o(\|b\|^2).
\end{equation}
In particular $-\epsilon m_0\ge c'\|b\|^2$.
If the lower block is nonempty, there is a real $z\in(-1/2,1/2)$
and a unit $v$ in that block at which $Qe_1$ and $Q(0,v)^t$
are orthonormal trials with residuals at most $\|b\|$ at $a(z)$.
Here $e_1$ is the standard basis vector of the central one-dimensional block and $(0,v)^t$ denotes the
vector with central component zero and lower block $v$.
A scalar $M$ with empty lower block has $m_0=0$.
\end{lemma}

\begin{proof}
For an empty lower block take $Q=I$. Then $\lambda=M$ is
holomorphic and $m_0=0$ by Cauchy's theorem. Assume henceforth
that the lower block is nonempty.
On the annulus the model spectrum outside zero has modulus at
least $c/2$. Its resolvent on $|w|=c/4$ has norm at most $4/c$
by orthogonal diagonalization of $D$. The $o(1)$ perturbation
therefore preserves a rank-one Riesz projection on this circle.
For a column $X$ of bounded holomorphic functions on $|z|<3/2$ put
\[
 Q(X)=\exp\begin{pmatrix}0&-X^t\\ X&0\end{pmatrix},
 \qquad B(M,X)=(Q(X)^tM Q(X))_{21},
\]
where the subscript denotes the lower left block.
Apply the implicit function theorem in the supremum norm to
\[
 \mathcal F(M,X)(z)=\frac{B(M,X)(z)-B(M,X)(0)}{z}.
\]
The numerator has a removable zero after subtraction and the
difference quotient is bounded as an operator on bounded
holomorphic functions by the maximum principle.
Indeed $\|(G-G(0))/z\|_\infty\le(4/3)\|G\|_\infty$ by taking
circles of radii increasing to $3/2$.
For the model in \eqref{eq:res-model}, write $M_0=\operatorname{diag}(0,zD)$ and
$S(Y)=\left(\begin{smallmatrix}0&-Y^t\\Y&0\end{smallmatrix}\right)$. Then $Q^tQ=I$ and
\[
 \partial_X B(M_0,0)[Y]=(M_0S(Y)-S(Y)M_0)_{21}=zDY,\qquad
 \partial_X\mathcal F(M_0,0)[Y]=DY .
\]
The inverse has norm at most $1/c$.
The admissible model matrices of each size form a compact set,
so the solutions exist uniformly with $X=o(1)$ and they are real
by local uniqueness. This proves the constant-column assertion.

On $|z|=1$, put $R=H-\lambda I-zD=o(1)$. The resolvent identity gives
\[
 \|(H-\lambda I)^{-1}-z^{-1}D^{-1}\|
 \le\frac{\|R\|}{c(c-\|R\|)}=o(1).
\]
Thus the Schur complement gives
\[
 \lambda=a-b^t(H-\lambda I)^{-1}b
         =a-z^{-1}b^tD^{-1}b+o(\|b\|^2)
\]
uniformly, including the exact identity when $b=0$. Integration
proves the formula and sign, using $\epsilon D^{-1}\succeq C^{-1}I$.
The moment is real by conjugation symmetry.
On $[-1/2,1/2]$, $J(z)=H(z)-a(z)I=zD+o(1)$ and
$J'(z)=D+o(1)$ by Cauchy's estimate with radius $1/2$.
For large members of the sequence,
\[
 \pm\epsilon J(\pm1/2)\succeq(c/4)I,\qquad
 \epsilon(J(t)-J(s))=\int_s^t\epsilon J'(x)\dd x
 \succeq(c/2)(t-s)I\quad(s<t).
\]
Each ordered eigenvalue of $\epsilon J$ thus crosses zero once by
the variational principle. At a crossing take a real unit $v$ in
the kernel. In the coordinates of \eqref{eq:res-constant},
\[
 (Q^tMQ-aI)e_1=\binom0b,\qquad
 (Q^tMQ-aI)\binom0v=\binom{b^tv}0,
\]
both of norm at most $\|b\|$.
\end{proof}

\begin{cor}[Comparison of signs]\label{cor:res-sign}
Suppose two such models have opposite signs, or one has an empty
lower block. If the difference of the central roots on the unit
circle equals a holomorphic function on the closed disc up to
uniform error $\varepsilon_*$, then the sum of squared norms of
their constant columns is $O(\varepsilon_*)$.
\end{cor}
\begin{proof}
Subtracting the holomorphic term under the integral, the sign
condition gives
\[
 c'(\|b_1\|^2+\|b_2\|^2)\le |m_{0,1}|+|m_{0,2}|
 =|m_{0,1}-m_{0,2}|\le\frac{2\pi\varepsilon_*}{2\pi}.
\]
\end{proof}

\begin{lemma}[Truncation and real separation]\label{lem:res-truncate}
Let $m\to\infty$, $q\asymp m$ and $L=L(E)>0$.
Suppose a complex symmetric Jacobi matrix with unit off-diagonals
has a solution $u$ at $\lambda$ with $u^tu=1$ and
$\|u\|\le C$. Restrict it to an interior interval of radius $q$,
allowing bounded changes of the two end diagonals and denote
the resulting matrix by $H$ and restricted vector by $w$.
Suppose the discarded norm and the two retained endpoint entries
are at most $\exp(-Lq+o(m))$.
If $H$ has a simple eigenvalue $\lambda_q$ with spectral projection
$P$ and the complementary resolvent at $\lambda$, composed with
$I-P$, has norm at most $\exp(o(m))$, then
\begin{equation}\label{eq:res-quad}
 |\lambda_q-\lambda|\le\exp(-2Lq+o(m)).
\end{equation}

Conversely let $H$ be a real Jacobi restriction from the manuscript
of radius $q$ at any real phase and let $w_*$ be real with
$|w_*-E|=o(1)$, where $E$ is regular for $\nu$.
If two real unit vectors $u_1,u_2$ have residuals at most
$\exp(-Lq+o(m))$ at $w_*$, then
\begin{equation}\label{eq:res-minor}
 |u_1(i)u_2(j)-u_2(i)u_1(j)|
       \le\exp\big(-L(q-|i-j|)+o(m)\big)
\end{equation}
uniformly in the two sites. Both assertions permit the common Fourier
cutoff with degree at least the square of the full interval length.
\end{lemma}

\begin{proof}
Let $[a,b']$ be the retained interval and $\gamma_a,\gamma_{b'}$
the diagonal changes. For $f=(H-\lambda)w$ the only sources are
\[
 f(a)=\gamma_aw(a)-u(a-1),\qquad
 f(b')=\gamma_{b'}w(b')-u(b'+1).
\]
Thus $\|f\|\le\exp(-Lq+o(m))$ and
$|w^tf|\le(|w(a)|+|w(b')|)\|f\|\le\exp(-2Lq+o(m))$.
The complementary resolvent gives
$\|(I-P)w\|\le\exp(o(m))\|f\|$. Since $P^t=P$,
\[
 |1-w^tPw|\le\|u_{[a,b']^c}\|^2+\|(I-P)w\|^2=o(1).
\]
Consequently
\[
 w^tf=(\lambda_q-\lambda) w^t P w
          +((I-P)w)^tf,\qquad w^tP w=1+o(1).
\]
This proves \eqref{eq:res-quad}.

For the real assertion let $f_s=(H-w_*)u_s$,
$\eta=\max_s\|f_s\|$ and $M(i,j)=u_1(i)u_2(j)-u_2(i)u_1(j)$.
With zero exterior entries the common diagonal, including each
end change, cancels. The discrete Wronskian identity gives
\[
\begin{aligned}
 M(j,j+1)-M(j-1,j)&=u_1(j)f_2(j)-u_2(j)f_1(j),\\
 |M(j,j+1)|&\le\sum_{s=1}^2\|u_s\|\|f_{3-s}\|\le2\eta .
\end{aligned}
\]
For fixed $i$, $M(i,i)=0$ and
$((H-w_*)M(i,\cdot))(j)=u_1(i)f_2(j)-u_2(i)f_1(j)$
has modulus at most $2\eta$. Every transfer on a subinterval of length $h\le 2q+1$
has norm at most $\exp(hL+o(m))$ by the four determinant entries
and Lemma~\ref{lem:clip}, since the logarithmic error is at most
$C(m|w_*-E|+m^{1-\xi}+1)=o(m)$.
The same bound applies in reverse by unimodularity.
For $s=|j-i|\ge1$, variation of constants thus gives
\[
 |M(i,j)|\le 2\eta\sum_{h=0}^{s-1}\exp(hL+o(m))
 \le C(1+m)\eta\exp\big(L|i-j|+o(m)\big).
\]
The error here is independent of $\eta$. This gives
\eqref{eq:res-minor} and also permits use of the actual real
level spacing as $\eta$.
\end{proof}

\begin{remark}\label{rem:res-use}
If the unit disc represents a physical energy scale $h$ with
$|\log h|=o(m)$, division and multiplication by $h$ preserve
each exponential error up to the indicated $o(m)$.
Suppose both restricted central roots satisfy
\eqref{eq:res-quad} relative to full roots whose difference,
modulo a function holomorphic on the closed disc, is at most
$\exp(-2Lq+o(m))$ on its boundary. Suppose also that the restricted
models satisfy the sign hypothesis of Corollary~\ref{cor:res-sign},
that at least one lower block is nonempty and that the real
models lift isometrically to invariant subspaces of the restrictions.
The corollary bounds both constant columns by $\exp(-Lq+o(m))$.
Lemma~\ref{lem:residue} on a nonempty side then gives two real
orthonormal trials at the same energy with this residual bound.
Under the real hypotheses of Lemma~\ref{lem:res-truncate},
\eqref{eq:res-minor} excludes them if a minor at distance
$\le q-\delta m$ is at least $\exp(-o(m))$ for fixed $\delta>0$.
Two scalar models alone would give no such pair of trials.
\end{remark}

\section{Two translated levels on a long interval}\label{sec:twolines}

In this section we begin the proof of Proposition~\ref{prop:remote} by constructing two exponentially close translated levels on a long interval from a hypothetical distant approximate eigenvector.

\paragraph{Scale hierarchy guide.}
Starting from a hypothetical distant trial at scale $R$ with residual $\le\exp(-R^\alpha)$, the scale selection in this section orders the spatial lengths as
\[
1\ll R_0\ll s=R_0^2\ll m=p_0\ll R^\alpha\ll R\ll D\ll h\ll n<p\ll M,
\]
with scan aperture $r=n^{-\rho_0}$. Here $R_0$ and $s$ control the inner cut and clipping depth, $m=p_0$ is the short-box anchor scale, $D$ and $h$ govern the intermediate germ-matching box, $n$ is the long-interval crossing scale, $p$ is the enlarged comparison radius and $M$ is the outer reference box. For fixed $T>4$ we use $T\le p/n<2T$, so only a constant separates $n$ and $p$.

\noindent\emph{Proof of Proposition~\ref{prop:remote}.}
Suppose the stated simultaneous conclusion fails on a set of positive
$\rho$-measure. At each $R$ and on each prescribed support the
smallest residual for a unit vector is the least singular value
of the matrix from the support into its one-site enlargement on
both sides. It is continuous in $(x,E)$. Failures infinitely often
at a fixed power are therefore measurable. A trial at any positive
power is also a trial at any smaller positive power. By countable
union we can fix a rational $0<\alpha<1/4$, a sign and a compact
band with a positive measure set of failures infinitely often.
Indeed, if $s_R^\pm$ denote the least singular values of the
residual maps on the two respective supports, the
failure set is
\[
 \bigcup_{\alpha\in\mathbb Q\cap(0,1/4)}\ \bigcup_{\pm}\
 \bigcap_{R_1\ge1}\ \bigcup_{R\ge R_1}\{s_R^\pm\le\ee^{-R^\alpha}\},
\]
with $R,R_1$ integral.
Take a typical spectral pair $(x,E)$ there and a sequence of
failures with $R\to\infty$.
We impose the conull conclusions of the previous sections, including
the simultaneous profile estimates, regularity of $E$, the centered
chart of the source and Corollary~\ref{cor:common-visible}.
By Corollary~\ref{jet:dos} the exceptional energies in
Proposition~\ref{prop:count-flow} also have zero $\nu$-measure.
By Proposition~\ref{prop:cap-power}, for almost every $x$ the
measure $\mu_x^0$ on $P_+$ is carried by its atoms. With
$A_x=\{E:\mu_x^0(\{E\})>0\}$ the graph is measurable by taking
decreasing intervals about $E$, and
\[
 \rho\{(x,E): E\in P_+\setminus A_x\}
 =\int\mu_x^0(P_+\setminus A_x)\dd x=0 .
\]
Take a unit eigenvector $u$
with $u(0)\ne0$. The solution $u/u(0)$ is bounded, so the same
proposition with $\delta_0=1/4$ gives
\[
             |u(j)|\le C_u\ee^{-|j|^{3/4}}\qquad(j\in\Z).
\]
The source may be a translate of a centered label. Write $a=g(x,E)$, $V=V_E^{\rm vis}$,
fix the direction $d$ in Proposition~\ref{geo:selection} and use its
sector $d_z$, reserving the option to narrow it. In particular
$a\cdot d_z\ge a\cdot d/2>0$.
All selections of powers can be made from countable lists.
The symbols for lengths in this section are local.

\subsection{Choice of the scales}

Use a positive discrepancy exponent $\xi$ small enough for
Sections~\ref{sec:growth}, \ref{sec:frames} and~\ref{sec:count}.
Take $\xi<\xi_{\rm cut}$ already at this step. Choose
$0<\rho_0<\xi/10$ so small that $r=n^{-\rho_0}$ satisfies the
aperture restrictions of
Sections~\ref{sec:count} and~\ref{sec:regular} and
Corollary~\ref{reflect:contacts}, with strict power margins
for the range from $a_-=\rho_0/2$ to $a_+=2\rho_0$, also
after changing $n$ by any fixed factor. In particular
$n^{-\xi}=o(r^{\mathfrak d})$. For example, with $\sigma_{\rm geo}$
denoting the $\sigma$ of \eqref{eq:geo-powers}, take
\[
  2\rho_0<\min\{\xi/4,\xi/\mathfrak d,
                  \sigma_{\rm geo},\xi_{\rm pol}/(4\mathfrak d)\}.
\]
The exponent for matching terminal germs is chosen separately.
Neither exponent depends on the later requested mesh accuracy.
We will use lengths
\begin{equation}\label{eq:rate-scales}
 R_0\ll s=R_0^2\ll m=p_0\ll R^\alpha\ll R\ll D
          \ll h\ll n\ll M ,
 \qquad n\asymp h^{A_1}.
\end{equation}
Throughout this section powers in $\ll$ are strict.
$D$ bounds the positions of a central collection of cores, $h$ is a
dyadic radius enclosing them and $n$ is the scale on which we
look for new intersections. We impose
\begin{equation}\label{eq:rate-gaps}
 D\ll h^{\xi/10},\qquad h^{C_{\rm loc}+30}n^{-\rho_0/2}\ll1,
 \qquad h^{30}\ll n^\xi .
\end{equation}
Here $C_{\rm loc}$ is a fixed exponent allowing holomorphy and
Cauchy bounds for the single central interval of radius $h+O(D)$
and its gaps. To explain why this does not depend on $A_1$, assign
one pair of end changes per integer length, shared by all
placements and whenever the profile is reused. Use the simultaneous
choice in Lemma~\ref{lem:frame-real}, with independent draws for
artificial tail ends. These choices work by the marginal estimates
there and the joint measurability argument after
Proposition~\ref{prop:match-start}. At lengths in $[2h,3h]$
there are $O(h)$ profiles. A marked level is within $\ee^{-11s}$
of $E$, with $s$ a fixed positive power of $h$ up to constants.
Apply that proposition at $h$ with the common cutoff of degree
$M^2$. Thus every ordered
projection has norm at most two and the gaps preserve their
moduli within a factor two on a ball of radius $h^{-C_{\rm loc}}$,
increasing $C_{\rm loc}$ if needed. We allow this exponent also for
bounds on first derivatives of the projections and second derivatives
of the levels on a smaller ball. In fact on half the radius
$R_h$ initially obtained, the projection bound gives
$|\partial\lambda|\le2\|\partial H\|$ and Cauchy's estimate
gives $\|\partial\Pi\|+|\partial^2\lambda|\le C/R_h$ for
coordinate derivatives.

Here are details of the simultaneous choice. For the last two
inequalities in \eqref{eq:rate-gaps} fix
\[
 A_1>\max\{2(C_{\rm loc}+30)/\rho_0,30/\xi\},
\]
so that $h^{C_{\rm loc}+30}n^{-\rho_0/2}\asymp
h^{C_{\rm loc}+30-A_1\rho_0/2}$ and $h^{30}n^{-\xi}\asymp h^{30-A_1\xi}$.
In the trial construction of
Section~\ref{sec:islands} use $R$ for $N$, with $\eta_0$ small and
the exponent denoted there by $D$ large. Choose these so that
$m^4\ll R^\alpha$, $s\le m^{\xi/10}$ and
\begin{equation}\label{eq:rate-short}
 s\ll m^{\beta_0\xi/20},\qquad
 l=\lfloor m^{t_0}\rfloor,\qquad
 t_0(1-\xi_{\rm cut})<\beta_0<t_0,\qquad A_{\rm cut}t_0<1.
\end{equation}
The symbols $A_{\rm cut},\xi_{\rm cut}$ are the constants of
Lemma~\ref{lem:cuts}. First choose $t_0,\beta_0$, then the large
exponent in $m\asymp R_0^{D_{\rm old}}$, then the small $\eta_0$.
The inequalities involving $B_1,B_2$ in Section~\ref{sec:count}
and the uniform analytic radius in Lemma~\ref{geo:uniform} are imposed
with $\ell_{\mathrm b}=m$ by further reducing $\eta_0$.
The power of $m$ relative to $n$ ranges over a finite set with a
positive minimum. The Taylor orders used to approximate a scan to
a prescribed polynomial accuracy are chosen after these powers.
As in \eqref{regular:ref}, the bound on the analytic radius, rather
than the Taylor order, fixes the required separation of powers.
Explicitly, $R_0\asymp R^\lambda$ with $0<\lambda\le\eta_0$
in a finite list. In addition to the earlier requirements take
$D_{\rm old}>40/(\beta_0\xi)$ and $4D_{\rm old}\eta_0<\alpha$.
Indeed
\[
 s m^{-\beta_0\xi/20}\asymp R_0^{2-D_{\rm old}\beta_0\xi/20},
 \qquad m^4/R^\alpha\le C R^{4D_{\rm old}\eta_0-\alpha},
\]
both with negative exponents. Since $h,n>R^2$, write
$\theta=D_{\rm old}\eta_0/2$ so that $m=O(\min(h,n)^\theta)$.
Further decreasing $\eta_0$ ensures, for $0<\chi<\xi/10$ in the exterior partition,
\[
 m^3(r+n^{-\xi}+h^{-\xi})=o(1),\qquad
 h n^{3\chi}m^2=o(nr).
\]
In fact the first expression is
$O(n^{3\theta-\rho_0}+n^{3\theta-\xi}+h^{3\theta-\xi})$, and
\[
 \frac{h n^{3\chi}m^2}{nr}
 \le C n^{\xi/30+3\chi+2\theta+\rho_0-1}=o(1).
\]
Also $D^2\ll h^{\xi/5}\ll h^{\xi/4}$ independently of these decreases.

The integer $K$ of Section~\ref{sec:islands} is independent of the
power in $M$. Prepare $K+1$ disjoint closed ranges $[D,n^2]$ of
powers of $R$ satisfying \eqref{eq:rate-scales}--\eqref{eq:rate-gaps},
by choosing $D$ first in each range, beginning above $R^2$, then
$h$ sufficiently large, then $n\asymp h^{A_1}$. Take $M$ a dyadic
rounding of a fixed power so large that $M\gg n^2$ and the germ
error in Corollary~\ref{cor:match-terminal} is at most
$\ee^{-n^3}$ even for the largest choice. This follows from
\eqref{eq:match-germ} and $|\Lambda_P|\asymp_K M$,
since we may impose $M^{\sigma/200}/n^3\to\infty$ for the
fixed matching exponent $\sigma$. The choice of $M$ does not change $K$ or $A_1$.

The trial selection through the choice of $P$ in
Section~\ref{sec:islands} uses only the solution at the origin,
not the lower bound at $j_N$. It applies here. Use its cores,
trials and dyadic unions, passing to fixed choices of the finitely
many indices. At most $K$ ranges can contain a center modulus,
so choose an empty range $[D,n^2]$ and pass to a subsequence.
For $h\le p\le Cn$ with $C$ fixed, the inner centers are at
distances at most $2D<2p$ from one another and at least
$n^2-D>2p+1$ from every outer center. Thus at each such dyadic
radius the component containing zero is
\[
 I_p=[c_{\min}-p,c_{\max}+p],
\]
where $c_{\min},c_{\max}$ are the extreme centers with $|c_a|<D$.
All other components are disjoint from it. Use the sampling
$v^{[M]}$ and the simultaneous end choices throughout.

\subsection{An exponentially small translation}

At the center $x$, Lemma~\ref{lem:frame-real} shows that the
marked levels of $H_{I_h}$ are within $\ee^{-11s}$ of $E$ and
the other levels are at distance at least $2\ee^{-s}$. Every
unit marked vector has mass $1-o(1)$ in $[-2D,2D]$. In particular
any two distinct marked levels have separation at least $\ee^{-C D}$.
Indeed the adjacent Wronskians are bounded by their energy difference
by summation from the boundary. Propagating as in the proof of
Lemma~\ref{lem:frame-real} costs $\ee^{O(D)}$ on $J=[-2D,2D]$.
For the two orthonormal columns of $U$ the exterior mass bound
gives $U_J^t U_J=I+o(1)$. Hence by Cauchy--Binet,
\[
 1-o(1)=\sum_{i<j\in J}|\det U_{\{i,j\}}|^2
 \le \binom{|J|}{2}\ee^{O(D)}|\lambda-\lambda'|^2 ,
\]
where $\lambda,\lambda'$ are their two energies.
This yields a minor of modulus at least $c/D$ and the asserted gap.

Two distinct marked levels $\lambda^h_1,\lambda^h_2$ are within
$\ee^{-R^\alpha/2}$ of $E$. Indeed, set $l_R=\lfloor R/2\rfloor$
and truncate $u$ to $[-l_R,l_R]$. The norm tends to one and
only the two cut bonds contribute to the full residual.
The four entries of the residual are bounded by $C_u\ee^{-cR^{3/4}}$.
The normalized truncation and the distant trial are orthogonal
and supported in the interior of $I_h$. On their span the norm
of $H_{I_h}-E$ is bounded by
\[
 C_u\big(\ee^{-cR^{3/4}}+\ee^{-R^\alpha}+\ee^{-cM^2}\big)
                  <\ee^{-R^\alpha/2},
\]
where the last summand accounts for Fourier truncation and
$0<\alpha<1/4$. For this two-dimensional span $S$, the
min--max principle gives
\[
 \lambda_2((H_{I_h}-E)^2)
 \le\max_{\substack{v\in S\\\|v\|=1}}\|(H_{I_h}-E)v\|^2
 <\ee^{-R^\alpha}.
\]
Both levels are marked since $s\ll R^\alpha$.
Write $\Delta=|\lambda^h_1(x)-\lambda^h_2(x)|$.
Fix the terminal labels \emph{before} taking a limit of translation
directions. Use Proposition~\ref{prop:frames} at the real center,
with auxiliary aperture $m^{-\cst_{\rm st}-4}$ and a small fixed
depth coefficient. The barrier bound there is
\[
 O\big(m^{-\cst_{\rm st}-4}\log M+(1+s)m^{-\xi}
             +m^{-1}\log M\big)=o(1).
\]
Fix a dyadic radius $p^\dagger\in[n^{3/2},2n^{3/2}]$.
Through $p^\dagger$ the central component stays separate by the
empty range $[D,n^2]$. At each doubling from $h$ through
$p^\dagger$ match the ordered marked lists on this component.
From $p^\dagger$ to $P$ match the full ordered marked lists at
each step, breaking ties by a fixed order of the component labels.
The matrices are real symmetric at $x$, so Weyl's inequality and
\eqref{eq:frame-step} bound the change in each matched value at
a doubling from $p'$ by $\ee^{-b_{\rm fr}p'/3}$. This works on
the central component alone until $p^\dagger$ by the support
property of the frames. Denote the two resulting terminal levels
by $\lambda_i^P$ and the corresponding intermediate ones by
$\lambda_i^p$, $i=1,2$. In particular
\[
 |\lambda_i^p(x)-\lambda_i^P(x)|
 \le \sum_{\ell\ge0}\ee^{-b_{\rm fr}2^\ell p/3}
 \le\frac{\ee^{-b_{\rm fr}p/3}}{1-\ee^{-b_{\rm fr}p/3}}
 \le\ee^{-cp}\qquad(h\le p\le p^\dagger,\ p\text{ dyadic}).
\]
The matching preserves multiplicity throughout. At $p=h$ the
error is $o(\Delta)$, so the terminal gap is $(1+o(1))\Delta$.
These choices do not depend on the later constant $T$.

Use the two terminal displacements of Corollary~\ref{cor:match-terminal}
and write $v_* = v_2-v_1$, $\delta=|v_*|$. They are in $V$ by
Proposition~\ref{prop:match-coherent} and
\begin{equation}\label{eq:rate-shift}
 \ee^{-C D}\le c\Delta\le\delta\le M^C\Delta
                  \le\ee^{-R^\alpha/3}.
\end{equation}
Indeed evaluation of the common germ on the two translated
arguments along a real segment gives
$(1-o(1))\Delta\le C\delta+2\ee^{-n^3}$ by its bounded first
derivative. The error divided by $\Delta$ is at most
$2\ee^{CD-n^3}=o(1)$. At the other end,
$\log(M^C\Delta)\le C\log M+\log 2-R^\alpha/2\le-R^\alpha/3$.
On passing to a subsequence put $e=\lim v_*/\delta$, a unit vector
of $V$. Write $y(t)=x+rt d_z$ and set
\[
 f(t)=\lambda_1^h(y(t)),\qquad
 f_2(t)=\lambda_2^h(y(t)+v_*).
\]
Uniformly on $|t|\le3$ we have
\begin{equation}\label{eq:rate-compare}
 f_2(t)-f(t)=o(\delta),\qquad
 f'(t)/r=a\cdot d_z+o(s^{-2}),\qquad
 f(t)=f_{\rm s}(x+rt d_z)+o(rn^{-A})
\end{equation}
for each fixed $A$ in the last estimate on the real segment.
Here $f_{\rm s}$ is the smooth source chart. For the first estimate
the value at zero is $O(\ee^{-c h})$ by terminal matching and
relative comparison of terminal and $h$-levels on the tiny ball,
which contains the translations. The derivative in physical phase
of the difference is $O(h^{C_{\rm loc}+2}(\Delta+\delta))$ by
Cauchy's inequality for the gap and the second derivative bound.
In fact, compare the two gradients first at the same argument
using relative stability of the level gap, then move the second
argument by $v_*$. Thus
\[
 \sup_{|t|\le3}\frac{|f_2(t)-f(t)|}{\delta}
 \le C\ee^{-ch+CD}
    +Crh^{C_{\rm loc}+2}(1+\Delta/\delta)=o(1)
\]
by \eqref{eq:rate-gaps} and \eqref{eq:rate-shift}. This uses the
lower bound for the translation before normalizing by its length.
For the other two estimates use the fixed jet comparison at $x$
from Proposition~\ref{prop:match-start}. The difference at $x$ is stretched
exponentially small in $h$, so all fixed derivatives agree to
that precision after a decrease of the power. Expand through a
fixed order $k$ with $(k+1)\rho_0/2>A+\rho_0+1$.
The analytic remainder is $O_k((C h^{C_{\rm loc}}r)^{k+1})$
and the smooth remainder is $O_k(r^{k+1})$. In particular,
\[
 \frac{(C h^{C_{\rm loc}}r)^{k+1}+r^{k+1}}{rn^{-A}}
 \le C_k n^{A+\rho_0-(k+1)\rho_0/2}=o(1).
\]
For the derivative, with some $\gamma>0$, the error in units of $r$
is $O(\ee^{-h^\gamma}+h^{C_{\rm loc}}r)=o(s^{-2})$ by
$h^{C_{\rm loc}+30}r^{1/2}=o(1)$ and $s\le m^{\xi/10}$.

\subsection{Comparison away from small discs}\label{sec:extendpair}

For any fixed $T>4$ take a dyadic $p$ with $Tn\le p<2Tn$
and the interval $I_p$. Write $H_1(t)$ and $H_2(t)$ for its two
matrices at $y(t)$ and $y(t)+v_*$. There is a constant $c_*>0$
independent of $T$ such that, for $|t|\le1/2$ outside a polynomial
number of discs of radius at most $\exp(-h^{\xi/4})$, there are
simple roots $\lambda_i(t)$ of $H_i(t)$ satisfying
\begin{align}
 |\lambda_1(t)-\lambda_2(t)|&\le\ee^{-c_* T n},\label{eq:rate-match}\\
 |\lambda_1(t)-f(t)|+|\lambda_2(t)-f_2(t)|&\le\ee^{-c h}.\label{eq:rate-match-approx}
\end{align}
Their projections have bounded norm and are within $\ee^{-c h}$
of the corresponding $h$-projections extended by zero.
The bounds include all complex points of the indicated region.

We give details since a loss in the radius here would affect the
subsequent choice of a circle. Use unit directions $d_z/|d_z|$ and phase parameter $rt|d_z|$
when applying the frame estimates. On both lines start the construction
of Proposition~\ref{prop:frames} at $h$ with the marked projection
of the central component and use just that component up to $p$.
Use a small fixed depth coefficient and an outer aperture
$r'=n^{-\rho_0/2}$. The initial choice
$A_1>2(C_{\rm loc}+30)/\rho_0$ in \eqref{eq:rate-gaps} already provides the margin for $r'$.
In the initialization use the sum of the selected ordered
projections at $h$ in the displayed formula for $B_{p_0}$ in that
proof. It differs from the real projection by $O_K(h^{C_{\rm loc}+2}
r')=o(1)$ by the single-interval estimates. The starting energy
bound holds by bounded derivatives. The tests and graph equation thereafter use only the marked
space. We do not use an observation matrix for the restarted
frames. All estimates involving deletion of observation sites
come from the original frames initialized at $m$. The real gap and tail hypotheses of Lemma~\ref{lem:frame-tests}
hold on this component by Lemma~\ref{lem:frame-real}. The small
disc argument of Proposition~\ref{prop:frames} uses the same list
of ordered comparisons, including component sublists. This proves
\eqref{eq:frame-step} and the barrier assertions starting at $h$.
The marked rank of each component equals its number of cores.
The trials give these lower bounds, whose sum equals the total
marked rank. In particular the initial effective matrix
$B_h^t H_{I_h} B_h$ may have several levels. The orthonormalization
of the projected frame need not diagonalize it. We use its
spectral expansion instead.
In the marked component at $h$ the gaps are at least $\ee^{-CD}$
throughout the complex aperture, increasing $C$ if necessary.
Write $\Pi_i^h$ for each initial simple projection. In the frame
the corresponding projection is $B_h^t\Pi_i^h B_h$, of norm at
most eight since $\|B_h\|\le2$ and $\|\Pi_i^h\|\le2$. The spectral
expansion thus bounds the initial effective resolvent on a circle
of radius $\ee^{-2CD}$ about each such root by $O_K(\ee^{2CD})$.
By \eqref{eq:frame-step} the increments sum to $O(\ee^{-ch})$.
For the initial and final effective resolvents $R_h,R_p$ on
one such circle the Neumann series and the resolvent identity give
\[
 \|R_p\|\le 2\|R_h\|,\qquad
 \|R_p-R_h\|\le C_K\ee^{4CD-ch},
\]
since $\ee^{2CD-ch}=o(1)$. The change in Riesz projection is thus
at most $\ee^{-2CD}\sup\|R_p-R_h\|\le C_K\ee^{2CD-ch}$.
Returning to the spatial frames costs a
further $O(\ee^{-ch})$, after decreasing $c$ if necessary.
The same contours, or the trace of the matrix times each projection,
give the eigenvalue estimates. This constructs holomorphic simple
roots on the retained domain using only gaps within this component.
The circles here are contours for the effective matrix on the
transported component. An eigenvalue belonging to a different
component need not stay outside any of these circles. Invariance
of the transported range intertwines its effective matrix with
the interval operator on that range. To verify simplicity for the
whole interval, let $B$ be the resulting frame. Since $B^tB=I$,
the space splits as $\operatorname{ran} B\oplus\ker B^t$
and both summands are invariant by transpose symmetry.
An eigenvalue shared by the two restrictions would give two
independent eigenvectors, impossible for a single interval with
unit hopping by the left endpoint recurrence. Thus an algebraically
simple effective root is simple in the full interval. Its projection
is $B\Pi_{\rm eff}B^t$ for the corresponding effective projection
$\Pi_{\rm eff}$.

On the tiny ball of radius $n^{-B}$, for fixed sufficiently large
$B$, these individual roots differ from the corresponding chosen
terminal branches on their respective lines by $O(\ee^{-c p})$.
Indeed $p<p^\dagger$ eventually for each fixed $T$. Before
restriction to the lines, take the two ordered germs of $I_p$
through $\lambda_i^p(x)$. By the matching just fixed and the
$\ee^{-CD}$ separation at $h$, these give the roots selected by
the contours at $x$. The ambient tiny ball lies in the initial
domain of continuation for the marked space, so the germs give
the selected roots there by uniqueness. On the second line we
evaluate the second germ at the shifted argument. By Lemma~\ref{jet:relative} for the simultaneous list,
the differences $\lambda_i^p-\lambda_i^P$ at a common phase have
modulus at most $2\ee^{-cp}$ there. We use a slightly smaller ball
so that $y$ and $y+v_*$ both lie in the original one. In the two
terminal comparisons the arguments of the common germ coincide,
since $y+v_*-v_2=y-v_1$. Thus the difference of the two selected
roots on the tiny ball is at most $4\ee^{-cp}+2\ee^{-n^3}$.
All lists through $M$ have fixed polynomial complexity, so $B$
is independent of fixed $T$.

Use the same physical complex coordinate $z=rt|d_z|$ on both
lines, pulling each obstacle back to this coordinate. Execute
the tests for the second line on the remaining open set of the
first. All removed sets are then excluded for the difference of
the two holomorphic roots. In particular the inner and outer
radii used for this difference are $n^{-B}$ and $r'$ on a
single disc.
The sum of the two capped barriers, capped again at one, has value
at zero bounded by
\[
 C\big(r'\log n+(1+s)h^{-\xi}+h^{-1}\log n\big)
                  \le h^{-2\xi/3}
\]
by Section~\ref{sec:frames}. Indeed $\log n=O(\log h)$,
$r'\le h^{-30}$ and $(1+s)h^{-\xi}=O(h^{-9\xi/10})$.
We take $\xi<1/4$ and the initial power gaps with slack.
Apply Lemma~\ref{lem:frame-green}(ii) on
the outer aperture to the root difference divided by a fixed
bound. At the final aperture the fraction of the exponent retained
is bounded below by a positive constant depending only on $B,\rho_0$.
Indeed for $|t|\le1/2$ the quotient of logarithms is bounded
below, for large $n$, by
\[
 \frac{\log(r'/r)}{\log(r'/n^{-B})}
             \ge\frac{\rho_0}{2B}
\]
in physical line coordinates, since $|d_z|\le2$.
This gives \eqref{eq:rate-match} and \eqref{eq:rate-match-approx} at barrier values below $1/400$.
More precisely, decrease the $c$ in the tiny-ball error if
necessary so the initial negative log bound is at least $cp/2$
for all large $n$ at each fixed $T$. The factor $1/2$ in the
Green comparison and the displayed fraction allow any
$0<c_*<c\rho_0/(16B)$, using $p\ge Tn$. The exponent $B$ here
is the tiny-ball exponent fixed before $T$.
Finally repeat the proof of Lemma~\ref{lem:cap-cover} on the outer
disc, with auxiliary radius $\exp(-2h^{\xi/4})$ in unit coordinates.
There are $O_K(\log n)$ tests. The bound for each Harnack step
is now $O((1+h^{\xi/4})h^{-2\xi/3})$, with sum
$O_K(h^{-5\xi/12}\log n)=o(1)$. The total shrinkage tends
to zero. Since $|d_z|\ge1$, in the $t$ variable the radii are at most
\[
 (r'/r)\ee^{-2h^{\xi/4}}
 =\exp\big((\rho_0/2)\log n-2h^{\xi/4}\big)\le\ee^{-h^{\xi/4}} .
\]
Their number is polynomial by the raw center
bounds. This proves the comparison.

\section{Selecting a crossing and resolving its velocities}
\label{sec:resolve}

\paragraph{Scale hierarchy guide.}
For a fixed factor $T>10$ chosen independently of $n$, the exterior block partition of $I_p$ ($Tn\le p<2Tn$) uses scales
\[
 1\ll m\ll b\asymp n^{1-\chi}\ll n<p<2Tn,\qquad \delta\ll r=n^{-\rho_0}\ll 1,
\]
where $m$ is the short-list radius, $b$ is the exterior block length with $0<\chi<\xi/10$, $n$ is the central crossing length, $r$ is the scan aperture and $\delta$ is the exponentially small phase displacement between the two translated levels.

We detail the selection before working at displacement $\delta$.
The important distinction is between an estimate on the total
weight lost in a scan and a bound on the entire spectral space at
one selected time. We use the former to get the latter, including
the velocities of any additional levels at that time.

\subsection{Intervals and the real crossing}

Keep $T$ fixed. The order of this choice is as follows.
In visible dimension one, Proposition~\ref{reflect:rankone}
already supplies $K(E)$ independently of the number of compact
pieces and of the fixed length factor on a single orbit. The
exterior blocks lie on just one orbit and can be covered by the
two original exterior intervals. Reserve
$K_0=\lceil K(E)\rceil+2$ as an upper bound to be verified.
The choice of $T$ specified at the start of the next section
uses only this bound, $K,L$ and $c_*$ in dimension one, and only
$L$ and $c_*$ in higher dimension. The remaining constants for the
exterior partition can depend on this fixed $T$.

Partition $I_p$ into $I_h$ and exterior blocks of lengths
in $[n^{1-\chi}/2,2n^{1-\chi}]$, using a small fixed
$0<\chi<\xi/10$. Round $n$ to an integer and put cuts exactly at
the bonds $(n-1,n)$ and $(2n,2n+1)$. Each resulting exterior
segment has length at least $n/2$ for large $n$, by $T>10$
and $h+D=o(n)$. Divide a segment of length $a'$ into
$k=\lceil a'/n^{1-\chi}\rceil$ consecutive blocks of lengths
differing by at most one. Since $a'\ge n/2$,
\[
 \frac{n^{1-\chi}}{1+2n^{-\chi}}\le\frac{a'}{k}\le n^{1-\chi},\qquad
 k\le1+a'n^{\chi-1}=O_T(n^\chi).
\]
Rounding down or up gives the required lengths. In particular
$[n,2n]$ is a union of whole blocks.
At $x$ the compression of $H_{I_p}$ obtained by deleting the
original observation sites in the central component has gap
$\ee^{-21s/20}$ at $E$ by Corollary~\ref{cor:frame-bridge}
(or its proof on this component). All deleted sites are in
$[-2D,2D]$. On every exterior block use the sign choices of
Section~\ref{sec:count} at artificial ends, retaining physical
end changes. Choose signs also on the single interval $[n,2n]$
when used without its interior cuts. The resolvent bound preceding
\eqref{count:det} gives a gap $\ge\ee^{-5s}$ at $E$.
Keep $H_{I_h}$ as before. We also allow the intervals from the
leftmost to the rightmost block boundaries of any central union
of consecutive blocks containing $I_h$. On each joined interval
other than $I_h$ retain inherited physical end changes. At its
new artificial ends choose signs directly by applying the resolvent norm
bound to the restriction of the full matrix with the observation
sites deleted. The exponent cost is $4(21/20)s+O(1)<5s$.
A discrepancy from the individual block signs is an end diagonal
perturbation covered by the cut estimates below. Only polynomial
lists are involved.
All signs are fixed for both phase lines.

For $[n,2n]$ use Proposition~\ref{prop:regular-grid} with no
deletions, short radius $m$, depth $6s$, $p_0=m$ and
$\lambda=f_0=f$ on the full scan. The gap at $E$ is at least
$\ee^{-5s}$. We have $6s\le m^{\xi/8}$ and
$|f(0)-E|\le\ee^{-R^\alpha/2}\le\ee^{-60s}$.
Equation~\eqref{eq:rate-compare} gives \eqref{regular:ref} on the
real segment at the required fixed accuracy and
$f'(t)/r-f'(0)/r=o((6s)^{-2})$. On a fixed interval strictly inside
$(0,1/2)$ the net increase of the count below $f$ is at least
$c_1 nr$ by the counting discrepancy and differentiation at $E$.
This lower coefficient can be chosen uniformly on the sector.
Fix $0<\eta<c_1/4$. Use error allowance $\eta/2$ at length $n+1$,
so the error sum is at most $\eta nr$. As in the proof of
Corollary~\ref{cor:regular-separated}, by taking the first and last
complete grid endpoints, assigning the new ranks to cells and
selecting a parity, we obtain at least
\begin{equation}\label{eq:many-choices}
 c_2 nr \quad\text{real times } t_* \text{ separated by }n^{-A_0},
 \qquad f(t_*)\in\spec H_{[n,2n]}(y(t_*)).
\end{equation}
Here $A_0$ is a sufficiently large fixed grid exponent, local
to this argument. One can absorb the change from $n+1$ to $n$
in the separation by increasing $A_0$ by one.
No prior avoidance set is required for this part of the corollary.
Fix the compact choices for this application once. More explicitly, let $\cst_*$ be the
bound in \eqref{regular:grid} for this first construction. The
number of cells receiving at least one new rank is at least
$(c_1-\eta)nr/\cst_*$, where $\eta<c_1/4$ denotes the budget for
the sum of cell errors. Thus we may fix $c_2=c_1/(4(1+\cst_*))$
after taking one parity. The positive
constant $c_2$ is independent of $T$, of further restrictions of
the sector and of all subsequent precisions $A\ge A_0$. In
particular we always choose candidates from this fixed mesh
for the current offset. Only the accuracy $o(n^{-A})$ of the
contact models and the mesh used to compare them need vary.
The choices may depend on the source. In using this assertion and the contact comparisons below,
take an offset good for their finite combined lists. Each excluded
set has measure $o(1)$ on the fixed smaller sector.
Indeed at each fixed precision only a finite number of
exceptional offset sets of measure $o(1)$ occur, including the
one for the initial mesh. Their union has measure $o(1)$ in a
sector of fixed positive measure. We choose the common offset
there first, then a translated grid for the initial count.
The finer grids may use their own translations. At the next
precision all of these choices can be made anew.

\paragraph{Control near the fixed cuts.}
At all but $o(nr)$ of the times in \eqref{eq:many-choices}, every
unit eigenvector of the joined interval, the full interval,
the separate blocks (including $I_h$), or $[n,2n]$, at energy
within $\ee^{-m^2}$ of $f(t_*)$, has entries
$\le\ee^{-c h}$ at and next to any cut being opened or closed
in that matrix, including any endpoint where only the end shift
changes. This holds at both base phases $y(t_*)$ and
$y(t_*)+v_*$. We justify the assertion, including the boundary
conditions. At a boundary being changed take a strip of
$\lfloor h/8\rfloor$ sites on the side present in the matrix.
At an internal bond take the two strips together, retaining the
bond. These choices miss $[-2D,2D]$ and meet no other cut.
In particular a strip lying in a joined matrix is a restriction
of its compression off the observation sites. Retain all shifts
at shared ends.

For explicit gap accounting let a parent have distance at least
$\ee^{-a's}$ from $E$ at $x$. If $A$ denotes its restriction
to a subinterval minus $E$ and $S$ inserts the coordinates at
the newly exposed ends, zero extension gives
\[
 \|Av\|^2+\|S^*v\|^2\ge\ee^{-2a's}\|v\|^2.
\]
Each removed bond contributes exactly the square of the adjacent
entry. The sign interpolation preceding \eqref{count:det} therefore
gives a child with inverse norm at most $C\ee^{4a's}$ at $E$.
No choice is needed at inherited ends. Use the original deleted
gap also for $I_h$. For $m'=\lfloor m^{\beta_0/2}\rfloor$
and all large sizes we may use the following
exponents in the gap lower bounds $\ee^{-a's}$.
\[
\begin{array}{c|ccc}
 &\text{parent}&\text{first restriction}&\text{test box}\\ \hline
 \text{cut} &5 &21\ \text{(strip)} &85\ \text{(radius }m\text{)}\\
 \text{exceptional site}&6 &25\ \text{(radius }m\text{)}
                                  &101\ \text{(radius }m'\text{)}
\end{array}
\]
Indeed $C\ee^{4a's}\le\ee^{(4a'+1)s}$ once $s\ge\log C$,
and iterating $a'\mapsto4a'+1$ gives $5,21,85$ and $6,25,101$.
The first column weakens the available bounds if necessary. In
the second row the parent is an exterior block. The first restriction
there is precisely the short matrix used for the weights. Choose
all signs at $x$ and keep them fixed. In particular they do not
depend on which candidate time is tested.

\paragraph{The two local uses of the short determinant test.}
We give the estimates with the original scan parameter $n$.
The parents here are the strips just constructed and, below, the
short boxes at exceptional sites. Their lengths do not have to
satisfy the aperture condition for a long interval in
Proposition~\ref{prop:count-flow}. Only the following local argument
is required. Write $b$ for the test radius, either $m$ or
$m'=\lfloor m^{\beta_0/2}\rfloor$, respectively. At a tested site
$j$ intersect $[j-b,j+b]$ with its parent. Preserve inherited
boundary conditions and use the fixed signs at new ends. Thus
the gap of the test matrix at $E$ and zero displacement is at
least $\ee^{-101s}$ in both applications.
We test on the unshifted line. By \eqref{eq:rate-short} and
the two-level construction,
\begin{align*}
 &\log n=o(s),\quad s=o(b^{\xi/8}),\quad
     r b^\xi=o(1),\quad \log(2/r)=O(\log b),\\
 &|f(0)-E|\le\ee^{-R^\alpha/2}=o(\ee^{-C''s})
          \quad\text{for every fixed } C''>0 .
\end{align*}
In the smaller box, for instance,
$s/(m')^{\xi/8}=O(s m^{-\beta_0\xi/16})=o(m^{-\beta_0\xi/80})$.
Both radii are fixed positive powers of $n$ up to constants along
the chosen subsequence.
Also $|f(t)-E|=O(r)$ on $|t|\le3$ by \eqref{eq:rate-compare}.
For the test matrix $B_j(t)$ of length $q\le2b+1$, write
$D_j(t)=\det(B_j(t)-f(t))$ and $Q_b=b^{1-3\xi/4}$.
For the eigenvalues $\mu_i$ of $B_j(0)$, put
$z_i=(f(0)-E)/(\mu_i-E)$. Since $\max_i|z_i|\le\ee^{101s}|f(0)-E|<1/2$,
\[
 \left|\log|D_j(0)|-\sum_i\log|\mu_i-E|\right|
 \le 2\sum_i|z_i|\le 2q\ee^{101s}|f(0)-E|=o(b\ee^{-s}).
\]
Clipping at depth $103s$ is inactive on this spectrum and increases
the integral in \eqref{eq:thouless}. Its variation is $O(1+s)$.
On the disc the ordered singular values increase over those at
$(x,E)$ by at most $Cr$, since $\|B_j(t)-B_j(0)\|+|f(t)-E|\le Cr$.
Integration by parts for the clipped test and the upper test
$\log(|y-E|+Cr)$ of \eqref{count:det} thus gives
\begin{align*}
 qL-\log|D_j(0)|&\le C_E\big((1+s)b^{1-\xi}+b\ee^{-s}\big),\\
 \sup_{|t|\le 3}\log|D_j(t)|-qL
    &\le C_E(b^{1-\xi}+br)\log(2/r).
\end{align*}
Both errors are $O(Q_b)$, since
\[
\begin{aligned}
 \frac{(1+s)b^{1-\xi}+b\ee^{-s}}{Q_b}
 &=(1+s)b^{-\xi/4}+b^{3\xi/4}\ee^{-s}=o(1),\\
 \frac{(b^{1-\xi}+br)\log(2/r)}{Q_b}
 &=O(b^{-\xi/4}\log b).
\end{aligned}
\]
The first bound uses the gap to make
clipping inactive and the second holds on every subinterval with
its own length, also with $f(t)$ replaced by any energy within
$2\ee^{-3d_b}$ of it, where $d_b=b^{1-\xi/2}$. This follows
since the joint change in phase and energy from $(x,E)$ is
$O(r)$, using $\log n=O(\log b)$. The Jensen and Blaschke
argument for \eqref{count:test} covers failures of the lower
bound $qL-d_b$ for the logarithm by $O(Q_b)$ intervals of length
$O(\exp(-c b^{\xi/4}))$. Each meets at most one candidate time by separation, since
$n^{A_0}\exp(-c b^{\xi/4})=\exp(A_0\log n-c b^{\xi/4})=o(1)$.
Away from them the energy derivative, a sum of $q$ products of
complementary determinants, is bounded in modulus by
$q\exp((q-1)L+O(Q_b))$ within $2\ee^{-3d_b}$ of $f(t)$.
Integrating this bound, the change in determinant divided by
$\exp(qL-d_b)$ is at most
$2q\exp(-2d_b-L+O(Q_b))=o(1)$, since $Q_b/d_b=b^{-\xi/4}$.
Thus the modulus of the determinant stays at least
$\tfrac12\exp(qL-d_b)$. For an artificial endpoint $k$ one has $|k-j|=b$, so the
numerator in Cramer's rule has total determinant length $q-b-1$.
For every such energy, Cramer's rule bounds the Green-matrix entry from $j$ to $k$ by
\[
 2\exp\big(-(b+1)L+d_b+O(Q_b)\big)\le\ee^{-cb}
\]
in modulus, by the complementary minors. Inherited ends produce
no boundary source.

Use $b=m$ at every site in each strip. We can discard
$O_T(n^{3\chi}h m^2)=o(nr)$ times so that the tests pass
everywhere in the strips. Indeed there are $O_T(n^{2\chi})$
joined intervals and $O_T(n^\chi)$ cuts per interval, hence
\[
 \#\{\text{discarded times}\}\le C_T n^{2\chi} n^\chi h Q_m
 \le C_T n^{3\chi}h m^2
\]
by the $O(h)$ sites per strip and separation of the times. If a strip
had a level within $\ee^{-3m^{1-\xi/2}}$ of $f(t_*)$, choose
a site of maximum modulus of its eigenvector. Restriction to
the passed box there expresses the maximum in modulus as at
most $4\ee^{-cm}$ times itself by the Green-matrix entry estimate,
a contradiction.
Write $H_{\rm strip}$ for the strip matrix with these boundary
conditions. For each fixed $C_1$ and real $\Delta y,w$ satisfying
$|\Delta y|+|w-f(t_*)|\le C_1\ee^{-m^2}$, Weyl's inequality gives
\begin{align*}
 \dist\big(w,\spec H_{\rm strip}(y(t_*)+\Delta y)\big)
 &\ge \ee^{-3d_m}-C_2\ee^{-m^2}\\
 &\ge\tfrac12\ee^{-3d_m}\ge\ee^{-4m}.
\end{align*}
The derivative of the sampling is bounded uniformly in the common
Fourier cutoff. This estimate includes the second line by
\eqref{eq:rate-shift}. It will also cover the real motion of order
$\delta$ on either line. We make no assertion about the gap of
the entire joined matrix near a crossing.

For clarity, throughout the proof an interval $J$ of length
$O(H)$ with a real gap $\ee^{-S}$ about $w$, $|w-E|=O(r)$,
has
\begin{equation}\label{eq:rate-det}
 \log|\det(H_J-w)|=L|J|+o(H)
\end{equation}
if $\log H\ll S$, $(1+S)H^{-\xi}=o(1)$ and $(1+S)r=o(1)$.
Indeed put $g(y)=\log\max\{|w-y|,\ee^{-2S}\}$ and
$u=|w-E|+\ee^{-2S}$. By the upper density bound, for small $u$,
\[
\begin{aligned}
 \int_{|y-E|\le2u}|g(y)-\log|y-E||\dd\nu(y)
 &\le (2S+|\log(2u)|)\nu([E-2u,E+2u])\\
 &\quad+\int_0^\infty \nu([E-2u\ee^{-t},E+2u\ee^{-t}])\dd t\\
 &\le C_E u(1+S+|\log u|).
\end{aligned}
\]
On each ring $2^j u<|y-E|\le2^{j+1}u$, $j\ge1$, the bound
$C2^{-j}$ for the integrand costs at most $C_E u$ after integration.
Only $O(1+|\log u|)$ rings meet the bounded spectral range.
Since the real gap makes clipping inactive, the discrepancy and
the Thouless formula bound the error divided by $H$ by
\[
 C_E\big((1+S)H^{-\xi}+u(1+S+|\log u|)\big)=o(1).
\]
The estimate holds with bounded end changes by
interlacing. Complementary determinant upper bounds follow from
Lemma~\ref{lem:clip}. With $H=h$ and $S=4m$ all errors are $o(h)$.
Cramer's rule on the strips, using the equation with forcing only
at the artificial ends, proves the asserted cut bounds.
Indeed for a cut site $i$ and an artificial strip end $k$,
the complementary determinants have total length
$|J|-1-|i-k|$, with $|i-k|\ge h/8-O(1)$. The Green entry is at
most $\exp(-L|i-k|+o(h))$. Each nonzero source from restricting
a unit eigenvector is bounded by two, since it consists of an
omitted neighbor and a unit shift times the endpoint value.
Thus the cut entry has modulus at most
$4\exp(-L(h/8-O(1))+o(h))\le\ee^{-ch}$ for $0<c<L/8$.
This argument is applied
anew at the displaced real phase and energy. Norm continuity alone
would not give the required accuracy.
Opening or closing any of the specified sets of bonds, including
a change of end diagonals, now costs $O_T(n\ee^{-ch})$ in residual.
It works in both directions between a joined matrix and the block
sum, since the estimates were made with the end data of each
matrix separately.

\subsection{Accounting for every nearby exterior level}\label{sec:budgetall}

Use only the unshifted line for this accounting. Let $J$ run over
the exterior blocks and at each of their sites use the short
lists and weights of Section~\ref{sec:count}, at radius $m$ and
with depth $6s$. Put $D_0=m^{\beta_0}$ and
\[
 \mathcal B(t_*)=\{(j,i):\
    |\lambda_{ji}(rt_*d_z)-f(t_*)|\le\ee^{-D_0/4}\}.
\]
We record the following consequences of the short-list and weight estimates from Section~\ref{sec:count}.
Given any fixed $\epsilon_1>0$, after excluding $o(nr)$ of the
separated candidate times, the exceptional sites in
$\mathcal B(t_*)$ have negligible total weight at $t_*$.
Write $\mathcal B_{\rm reg}(t_*)$ for the remaining, regular
part of $\mathcal B(t_*)$. On this part one may retain weights $0\le w'_{ji}\le w_{ji}(0)$
so that
\begin{equation}\label{eq:rate-w}
 \sum_{t_*}\sum_{\mathcal B_{\rm reg}(t_*)}
        (w_{ji}(0)-w'_{ji})\le\epsilon_1 nr .
\end{equation}
A retained term is assigned to a centered compact section and a
physical center $j-b_0$ with $|b_0|\le R_{\rm off}$ as in
\eqref{regular:model}. Its model contact is within $o(n^{-A})$
of $t_*$ and its velocity at $t_*$ differs by $o(1)$ from the
representative velocity $b$ on that section. The total retained
weight at one physical center is at most one. The number of such
centers per time is bounded independently of $n$ and by $K(E)$
in visible dimension one. We can require
\begin{equation}\label{eq:rate-sep}
 |(b-a)\cdot d_z|\ge c,\qquad |b\cdot e|\ge c,
 \qquad \dist(b,\R a)\ge c\quad\text{if }\dim V\ge2 ,
\end{equation}
with $c>0$ allowed to depend on the fixed loss. Here the last
condition alone is restricted to dimension at least two.

Here are the details extending the previous counting arguments to
the full list, including levels that give no net count change.
Over the partition the interior profiles are still just the four
sign choices. The orbit bounds in \eqref{count:active} apply
before partitioning and there are $O_T(n^\chi m)$ extra boundary
sites. Write $N_{\rm ext}$ for the number of exterior sites.
For any fixed $H$ as in the count and $s^{-2}\le w\le1$, summing
\eqref{count:thin} gives
\[
 \sum_{j\ {\rm exterior}}\ \sum_{|\lambda_{ji}(0)-E|\le Hwr}
 w_{ji}(0)
 \le (2H D_E+o(1))N_{\rm ext}wr
       +O_T(n^{1-\xi+\chi}+n\ee^{-cm}).
\]
Only the two additive errors on the right are claimed to be
$o(nr/s)$ uniformly in $w$. No rate of convergence of the
density averages at $E$ is assumed. We charge $O(s)$ repetitions
of the main term only for $w=s^{-2}$, at cost $O_T(nr/s)$.
For \eqref{count:thin} one may choose the two bracketing
energies simultaneously for the whole list of $O_T(nm)$ short
levels, replacing the avoidance distance there by
$wr/(C_T n m^2)$ with $C_T$ sufficiently large. Indeed if
there are at most $C'_Tnm$ short levels, their excluded intervals
have total length at most
$2C'_Tnm\cdot wr/(C_Tnm^2)<wr/m$.
Since $w\ge s^{-2}$, the logarithmic cost is bounded by
$\log(C_Tnm^2s^2/r)=O_T(\log n)$.
Apply the projection comparison in each block at these same
energies. The error sum uses at most
$O_T(n^\chi)$ terms each bounded by $O_T(n^{1-\xi})$ and
$s n^{-\xi+\chi+\rho_0}=o(1)$. All new boundary sites are
charged in full. No new exceptional energy set is selected by
the partition.

Call the boundary sites and the sites failing the interior
analyticity test exceptional and denote their set by $\mathcal X$.
An inactive site cannot contribute to $\mathcal B(t_*)$, by the real
Lipschitz bound and $\ee^{-D_0/4}=o(r)$. At each active site in
$\mathcal X$ use the second box of radius
$m'=\lfloor m^{\beta_0/2}\rfloor$ about the same site inside the
short box. Use the signs chosen at zero with the gap bounds above,
retaining inherited data. The inequality $s\ll(m')^{\xi/10}$
already follows from \eqref{eq:rate-short}.
Use the local test above with $b=m'$ at that one site, imposing
only its inverse-entry estimate. This step makes no assertion of
a gap for the entire parent at the selected time.
There are at most $O((m')^2)$ excluded times per site. By \eqref{count:active} the total, including boundary sites, is
\[
 O_T\big((nr\,m^{-20}+n^\chi m)(m')^2\big)=o(nr).
\]
In fact the ratio to $nr$ is at most
$C_T(m^{-20+\beta_0}+n^{\chi+\rho_0-1}m^{1+\beta_0})=o(1)$
by the choice of powers for $m$.
At every exterior site $j$ let $H_j$ denote the first short matrix
at the chosen time. Write $L_{ji}(t)=\lambda_{ji}(rtd_z)$ and
$W_{ji}(t)=w_{ji}(rtd_z)$ for its ordered levels and weights
along the scan and set $w_*=f(t_*)$. At a remaining time, for
a unit eigenvector $\psi_{ji}$ with $(j,i)\in\mathcal B(t_*)$
and $j\in\mathcal X$,
\[
 |L_{ji}(t_*)-w_*|\le\ee^{-D_0/4}
                   \le\ee^{-3d_{m'}},\qquad
 |\psi_{ji}(j)|\le4\ee^{-cm'} .
\]
Indeed $D_0\asymp(m')^2$. At the actual eigenvalue, restriction
to the second box produces at most two sources of size at most
two, both at artificial ends. Apply the Green-matrix entry estimate
there. Squaring and summing, uniformly at each remaining time,
gives
\[
 \sum_{j\in\mathcal X}\sum_{i:(j,i)\in\mathcal B(t_*)}
       W_{ji}(t_*)\le C_T n m\ee^{-2cm'}=o(1).
\]
There are at most $2m+1$ levels per site and $\log n=o(m')$.
No comparison of the weights at zero and at $t_*$ has been used
at exceptional sites.

For $0<\eta\le\ee^{-D_0/2}$ define
$F_\eta(u)=\eta^2/((u-w_*)^2+\eta^2)$.
Off the list $\mathcal B(t_*)$ this is at most
$\eta^2\ee^{D_0/2}$. Since the weights at each site sum to one,
\begin{align*}
 \sum_{j\in\mathcal X}\|F_\eta(H_j)e_j\|^2
 &\le\sum_{j\in\mathcal X}\langle e_j,F_\eta(H_j)e_j\rangle\\
 &\le C_T\big(nm\ee^{-2cm'}+n\eta^2\ee^{D_0/2}\big)=o(1).
\end{align*}
Here $e_j$ is the coordinate vector at $j$. In particular the
same sum of absolute diagonal entries is $o(1)$ for
$F_\eta(H_j) C_j F_\eta(H_j)$ with any uniformly bounded $C_j$.
In \eqref{eq:rate-w} we therefore use regular sites only.

At a regular site use \eqref{count:smooth}. The difference
$L_{ji}-f$ is holomorphic and uniformly bounded on $|t|\le2$
since $r m^{B_1+20}=o(1)$. Its modulus at zero is at least
$\tfrac12\ee^{-25s}$ by the signed gap of the first short matrix.
On the real scan,
\[
 \sup_t |(L_{ji}-f)'(t)-(L_{ji}-f)'(0)|
       \le C r^2m^{B_1}+o(rs^{-2})=o(rs^{-2}).
\]
For a hit with initial normalized speed within $2(6s)^{-2}$
of $f'(0)/r$, integration gives
\[
 |\lambda_{ji}(0)-E|\le
 \ee^{-D_0/4}+|f(0)-E|+|t_*|\sup|(L_{ji}-f)'|
 \le C r s^{-2}.
\]
By Jensen and the
Blaschke argument of \eqref{count:test}, the sublevel set of
$L_{ji}-f$ at
$\ee^{-D_0/4}$ is covered by $O(s)$ intervals of length
$O(\exp(-cD_0/s))$. Each catches at most one candidate time,
since $D_0/s\gg m^{\beta_0(1-\xi/20)}\gg\log n$.
Charge these repetitions before assigning any retained weights.
For the initial weights, \eqref{count:thin} at width parameter
$s^{-2}$ gives the total repeated cost
\[
 O_T\big(s(nr s^{-2}+n^{1-\xi+\chi})\big)=o(nr).
\]
For every remaining label the relative derivative has constant
sign and modulus at least $crs^{-2}$. Thus two sublevel times satisfy
\[
 crs^{-2}|t_1-t_2|\le|(L_{ji}-f)(t_1)-(L_{ji}-f)(t_2)|
 \le2\ee^{-D_0/4},
\]
so $|t_1-t_2|=o(n^{-A})$ for fixed $A\ge A_0$ and at most one
candidate occurs. Those with normalized speed within $2\epsilon$
of $f'(0)/r$ cost $O_T(\epsilon nr)+o(nr)$ by the same thin
window estimate. This includes both signs. Choose $\epsilon$
sufficiently small for the assigned loss. The aggregate cost
of replacing regular weights at the chosen times by the initial
ones is $o(nr)$ by \eqref{count:smooth}, \eqref{count:active}
and the factor $O(s)$ for possible repetitions. At a single time
this replacement costs $o(1)$ on the list if one restricts to
a bounded number of sites, but we will use the aggregate bound
and discard times with excessive replacement error.
Indeed the active interior count times the maximal repetition
and weight error gives $O_T(nr\,m^4 s r m^{B_1})=o(nr)$.
The extra boundary sites may all be included in the exceptional-site weight estimate for $\mathcal B(t_*)$.

Use the thickened sections and all offsets of the proof of
Proposition~\ref{prop:regular-grid}. In choosing the sections impose
the uniform hypotheses of Corollary~\ref{reflect:contacts}. To see
the order of the choices, first fix the required loss $\zeta>0$.
On the given energy fiber enumerate the countably many eventual
estimates and bound the starting threshold of estimate $j$ by a
finite integer, losing at most $2^{-j-2}\zeta$ in $\pi_E$-mass
for $j\ge1$. The total cost is at most
$\zeta\sum_{j\ge1}2^{-j-2}=\zeta/4$.
Each threshold is finite almost everywhere by the
simultaneous conull assertions before disintegration. Use inner
regularity and finite subdivision within the remaining allowance.
The bounds for the rank-one multiplicity are independent of
these integers. Only the minimum admissible size of $n$ changes. The lower sum
\eqref{regular:site} and upper sum \eqref{regular:upper} hold
over the exterior sites with their actual total length in place of
$n$ in the main terms. Indeed the same orbit computation loses
only $O_T(h+n^\chi m)=o(nr)$ sites at the center and the cuts
and the summed discrepancy was bounded above. Cap the selected
weight at each site by $|u_{y_I}(b_0)|^2$ as in
Remark~\ref{reflect:rank-weight}, also in higher rank. Write
$\mathcal R$ for the exterior labels with
$|\lambda_{ji}(0)-E|\le Hr$, using the fixed large $H$ from
\eqref{regular:upper} to include all possible hits. Write
$\widehat w_{ji}$ for the capped weight, zero for unselected
labels. The upper and lower sums just compared give
\[
 \Gamma=\sum_{(j,i)\in\mathcal R}
             (w_{ji}(0)-\widehat w_{ji})\le C_T\zeta nr+o(nr).
\]
Each summand is nonnegative. On the labels with at most one
hit, summing this deficit over candidate times therefore costs
at most $\Gamma$. Repeated hits were charged separately above.
By Corollary~\ref{cor:common-visible}, angular
absolute continuity and $e\in V$, the exclusions needed in
\eqref{eq:rate-sep} other than the relative speed cost arbitrarily
little conditional mass. For $\dim V=1$ use nonvanishing in place
of angular absolute continuity. Retain the small relative speed
pieces when forming the lower sum, as in \eqref{regular:site}.
Make the representative choices in \eqref{regular:site}
simultaneously for all blocks, so a center shared by offsets
in different blocks still costs at most one.
For a selected label with larger relative speed,
\eqref{regular:model} and \eqref{eq:rate-compare} give a model
contact within $o(n^{-A})$ by transversality. Indeed its
distance from $t_*$ is bounded by
$(\ee^{-D_0/4}+o(rn^{-A}))/(cr)=o(n^{-A})$. The weight left
on the omitted indices of Proposition~\ref{geo:occupancy} is
$o(nr)$ by the cap per center. Set $w'_{ji}=\widehat w_{ji}$ for
the surviving transversal labels and $w'_{ji}=0$ for the rest.
This proves \eqref{eq:rate-w}
and the asserted bound per time. In dimension one use
Proposition~\ref{reflect:rankone} for that bound. Apply it once
to the entire set of physical centers in an enclosing interval
of diameter $O_T(n)$ with the common reference $f_0=f$.
Indeed $f$ has Lipschitz constant $O(r)$ and
\eqref{regular:model} at a hit gives \eqref{reflect:rank-contact}
with $t_j=t_*$, since $\ee^{-D_0/4}=o(rn^{-A})$. Thus
we can use $B=1$ and $A>\tau+2$.

\paragraph{Retained mass at the actual time.}
The assigned $w'_{ji}$ is capped at time zero. At a regular hit set
\begin{align*}
 \widetilde w_{ji}(t_*)&=\min\{W_{ji}(t_*),w'_{ji}\},\\
 0\le W_{ji}(t_*)-\widetilde w_{ji}(t_*)
 &\le w_{ji}(0)-w'_{ji}+|W_{ji}(t_*)-w_{ji}(0)|.
\end{align*}
Take $\widetilde w=0$ on exceptional hits. This reduction
preserves the representatives, the cap per center and the
separation tests. Put
\[
 \mathcal L(t_*)=\sum_{\mathcal B_{\rm reg}(t_*)}
  \big(w_{ji}(0)-w'_{ji}+|W_{ji}(t_*)-w_{ji}(0)|\big).
\]
Then $\sum_{t_*}\mathcal L(t_*)\le(\epsilon_1+o(1))nr$.
For arbitrary $0\le a_{ji}\le1$ on $\mathcal B(t_*)$,
\[
 0\le\sum_{\mathcal B(t_*)}a_{ji}(W_{ji}-\widetilde w_{ji})
 \le \mathcal L(t_*)+
 \sum_{\substack{(j,i)\in\mathcal B(t_*)\\j\in\mathcal X}}W_{ji}
 \le \mathcal L(t_*)+C_T nm\ee^{-2cm'},
\]
where the weights are evaluated at $t_*$. Taking the factors zero outside a subset gives the same bound
simultaneously for every block and for a filter width chosen
after observing the levels.

\subsection{One time and its complete local spectral subspaces}
\label{sec:onet}

We explain the use of fixed and decreasing errors in selecting
$t_*$. First make a fixed coarse choice with
$\sum_{t_*}\mathcal L(t_*)<c_2 nr/1000$. Then
\[
 \#\{t_*:\mathcal L(t_*)\ge1/20\}\le20\sum_{t_*}\mathcal L(t_*)<c_2nr/50.
\]
We may also arrange that no
coarse retained center at the chosen time lies in $|j|\le c_3 n$
for some fixed $c_3>0$. Indeed such centers are visits within
$O(r)$ of the finitely many compact hypersurface pieces, so
there are $O(c_3 nr)+o(nr)$ possible indices by the strip
count used with \eqref{regular:site} or by the same box grid.
Each gives only a bounded number of candidate times by
transversality and separation. Choose $c_3$ after the pieces
so that this exclusion costs less than $c_2nr/8$.

Impose also a finer choice with
$\sum_{t_*}\mathcal L_{\rm fine}(t_*)<c_2\varepsilon nr/4$.
Discarding all times with $\mathcal L_{\rm fine}(t_*)\ge\varepsilon$
costs fewer than $c_2 nr/4$ candidates. Use
Corollary~\ref{reflect:contacts} for the union of coarse and
fine profiles, taking the anchor subsets with the requisite
small losses before choosing the offset. Specifically intersect
the anchor sets retained for the two line covers of lengths
comparable with $n$ and $\sqrt n$ before choosing the representatives
$y_I$, budgeting the two losses separately. Only the length of
the cover changes. In both cases use the same $r=n^{-\rho_0}$
and the same final scale $n$ for multiplicity, as in the proof of
Corollary~\ref{reflect:contacts}. The strip lower sums are uniform
over these retained compact subsets. For comparisons among
the coarse profiles keep their original fixed choices. One can
use their original reduced profiles against all the fine ones,
since the proof tests pairs of profiles from arbitrary finite
lists. At each fixed refinement impose the same-side conclusion
for center differences $\le 10 n^{1-\chi}$, at cost $o(nr)$
candidate times. Among the coarse profiles we can also require
that the velocity relations \eqref{reflect:velocity} hold in the
limit whenever two participating indices have $j/n$ and $k/n$
tending to equal or opposite values. More precisely, require
the relations for $|k-\sigma j|\le\kappa n$ outside fewer than
$c_2 nr/8$ candidate times, taking a sufficiently small fixed
$\kappa>0$ by the double-limit conclusion. The constants for
these coarse comparisons are fixed. The same offset selection
works on any smaller fixed sector, with the original good-offset
exceptions intersected with it. The coarse tests use a fixed
finite precision and remain valid on increasing $A$.
Here apply the double limit to distinct first indices, before
counting times. Each coarse index has boundedly many transversal
model roots. Approximate the same coarse profiles to
$o(n^{-A})$ in time at the finer exponent, by increasing the
fixed Taylor order. Each root meets at most one separated
candidate time. This keeps $\kappa$ independent of the finer grid.

In particular one may take the exponents in the order
$A_0\le A_{\rm coarse}\le A_{\rm fine}$. The first is for
\eqref{eq:many-choices}, the second for the coarse pairs and the
last for the mixed pairs. The two systems of compact pieces need
only be disjoint within each separate construction. Their two
caps are never added together. The losses as fractions of $c_2nr$
are bounded by $1/50$ for the coarse weights, $1/8$ near the
origin, $1/4$ for the fine weights and $1/8$ for the coarse pair
test. These leave room for the remaining $o(nr)$ exclusions.
In particular the sum of these four fractions is $13/25$.
After a further exclusion of $1/8$ of the original lower bound,
a fraction $71/200$ of that bound still remains.
Consequently we can take a subsequence with $\varepsilon\downarrow0$,
choosing the candidate, offset and grids anew at each step.
At each fixed stage first let $n$ be sufficiently large for that
stage, in particular so that the same-side errors within a block
are $o(1)$, the short approximations have error $o(1)$ and the
exceptional proportions not already budgeted are below $c_2/8$.
The comparison exponents can increase only in this diagonal selection.
All exponential estimates used in selecting times hold against
each fixed polynomial mesh. In what follows $d_z$ may tend to
a vector $d_\infty$ in the closed sector, after restriction to a
subsequence. All coarse inequalities have fixed strict margins.

At each refinement keep the finite lists of integer observation offsets $b_0$
fixed before taking $n$ large. Their maximum absolute size can be
made smaller than $\min\{m/10,n^{1-\chi}\}$ at that stage,
as required in Lemma~\ref{geo:uniform}. The exceptional
angular offset estimates are used on a fixed sector at each stage. There
is no requirement that a single offset work at all scales or that
the convergence be uniform on arbitrarily shrinking sectors.

We give the two uses of Lemma~\ref{lem:local-moments}
separately. The parent matrices are the exterior blocks at
$y(t_*)$, with $w=w_*$ in a fixed compact positive-exponent
neighborhood of $E$. In the notation of the lemma use $p=m$,
not the secondary radius $m'$. At either depth
$D_{\rm f}=D_0/2$ or $2D_0\le D_{\rm f}\le3D_0$,
\eqref{eq:rate-short} gives
\[
 \log n+l^{1-\xi_{\rm cut}}=o(D_{\rm f}),\qquad
 D_{\rm f}=o(l),\qquad l^{A_{\rm cut}}=o(m).
\]
Indeed the ratios are bounded, respectively, by constants times
\[
 m^{-\beta_0}\log n+m^{t_0(1-\xi_{\rm cut})-\beta_0},\qquad
 m^{\beta_0-t_0},\qquad m^{t_0 A_{\rm cut}-1}.
\]
The short matrices have precisely the same inherited data as
the blocks. The comparison errors on all sites together are
$O_T(n\ee^{-cl})$.

First let $\eta_0'=\ee^{-D_0/2}$ and let $N_0$ count exterior
eigenvalues within $\ee^{-D_0}$ of $w_*$. The gap-free diagonal
comparison and positivity give
\begin{align*}
 (1+\ee^{-D_0})^{-1}N_0
 &\le \sum_J\tr F_{\eta_0'}(H_J)\\
 &=\sum_{j,i} W_{ji}(t_*)F_{\eta_0'}(L_{ji}(t_*))+o(1).
\end{align*}
Here $F_{\eta_0'}(w)\ge(1+\ee^{-D_0})^{-1}$ in the counted window.
Let $M_*$ be the number of coarse retained centers at $t_*$.
The cap per center, the coarse loss and the bound off $\mathcal B(t_*)$
give
\[
 N_0\le(1+\ee^{-D_0})
 \big(M_*+1/20+O_T(nm\ee^{-2cm'}+n\ee^{-D_0/2})+o(1)\big).
\]
In visible dimension one $M_*\le K(E)$, giving the reserved
bound $K_0=\lceil K(E)\rceil+2$ independently of $T$.
In higher dimension use a fixed bound $K_0$ depending on the
coarse choices. Choose $D'\in[2D_0,3D_0]$ outside the closed
intervals of radius $D_0/(4K_0+4)$ about the finite logarithmic
depths $-\log|w-w_*|$ in the counted window. Equality $w=w_*$
imposes no restriction. Only the at most $K_0$ levels already counted can interfere. Each excludes an interval of length $2D_0/(4K_0+4)$, so the total excluded length in $[2D_0,3D_0]$ is at most
\[
 K_0\cdot\frac{2D_0}{4K_0+4}=\frac{K_0}{2K_0+2}D_0<\frac{D_0}{2}<D_0,
\]
leaving an available choice of $D'$. Thus this gap is chosen after the rank bound, which used no gap.
In each exterior block $J$ let $P_J$ be the projection onto
$|w-w_*|\le\ee^{-D'}$.

For the second application put $\eta=\ee^{-D'}$ and
$d_{\rm gap}=D_0/(4K_0+4)$. Then $d_{\rm gap}/\log n\to\infty$
and the closed annulus of Lemma~\ref{lem:local-moments} is empty in
every block. In particular $\|F_\eta(H_J)-P_J\|\le\ee^{-2d_{\rm gap}}$.
The exceptional-site condition of that lemma concerns the
$\sqrt\eta$ window, not just the $\eta$ window. Here
\[
 \sqrt\eta\le\ee^{-D_0}<\ee^{-D_0/4},\qquad
 \sum_{j\in\mathcal X}\ \sum_{|L_{ji}(t_*)-w_*|\le\sqrt\eta}
         W_{ji}(t_*)\le C_Tnm\ee^{-2cm'} .
\]
For a bounded real direction $\theta$ and
$B=\partial_\theta H_J-c'I$ with $|c'|=O(1)$,
the off-diagonal matrix element between distinct regular short
levels in this window is at most $2C m^{B_1}\sqrt\eta$.
This follows from the differentiated projection identity after
\eqref{eq:local-moments} and Cauchy's estimate for the projection
on the original radius-$m$ box. End changes are constant and the
scalar part has zero off-diagonal entries. The errors at orders
zero and two, summed in absolute value over the blocks, are bounded by
\[
 C_T\left(n\ee^{-cl}+n\ee^{-2d_{\rm gap}}+n\eta
              +n^{C+2}\sqrt\eta+nm\ee^{-2cm'}\right)=o(1).
\]
This is the sitewise estimate in the proof of the lemma, with
the total number of sites $O_T(n)$ and the same power bound for
all regular boxes. In particular the comparison holds on blocks
chosen after the rank estimate.

Every nonzero $P_J$ has at least one coarse retained center in
that block up to an offset of bounded size. Indeed the local
filter trace at radius $\ee^{-D'}$ gives $\tr P_J$ up to $o(1)$
and the total coarse weight loss at $t_*$ is at most $1/20+o(1)$.
A nonzero rank contributes at least one to the block trace,
so at least one positive retained weight must be present. By
\eqref{eq:many-choices} and the cut bounds, some such block lies
in $[n,2n]$ with an eigenvalue within $\ee^{-c h}$ of $w_*$.
To see this, cut the unit eigenvector on $[n,2n]$ at all the
block boundaries, retaining its direct sum of norm one. The
residual bounds the distance to the spectrum of this direct sum, so
\[
 \min_{J\subset[n,2n]}\dist(w_*,\spec H_J)
 \le C_T n\ee^{-ch}\le\ee^{-ch/2}<\ee^{-D'}
\]
since $\log n+D'\le\log n+3m^{\beta_0}=o(h)$.

Pass to fixed ranks and limiting positions $x_J=\lim j_J/n$ of
the nonzero blocks, using any site $j_J\in J$. We now use a
subscript $J$ for a block along this subsequence. The number of
such blocks is bounded. For a coarse representative in each
block let $b_J$ be its limiting velocity. The same-side comparison
between the fine and coarse models gives, for every fixed real
direction $\theta$,
\begin{equation}\label{eq:rate-vel}
 \left\|P_J\,\partial_\theta H_J\,P_J
                 -(b_J\cdot\theta)P_J\right\|=o(1)
\end{equation}
at $y(t_*)$. Indeed apply Lemma~\ref{lem:local-moments} to this
diagonal derivative minus $b_J\cdot\theta$, at $k=2$.
The positive trace at order zero took care of every nonzero
block, including blocks with no net count change.
At a fine retained hit in $J$ the physical center differs from
the chosen coarse center by at most the block length plus the
two offset bounds, hence by at most $10n^{1-\chi}$. The
same-side comparison and Hellmann--Feynman therefore give
\[
 \sup_{\substack{j\in J,\ (j,i)\in\mathcal B(t_*)\\
                 \widetilde w_{ji}^{\rm fine}(t_*)>0}}
 |\partial_\theta\lambda_{ji}(rt_*d_z)-b_J\cdot\theta|=o(1),
\]
where an empty list contributes zero. For the other portion of
the actual weights on the list, the bound is
$\mathcal L_{\rm fine}(t_*)+O_T(nm\ee^{-2cm'})\le\varepsilon+o(1)$.
More explicitly, write $B=\partial_\theta H_J-(b_J\cdot\theta)I$
and $\eta=\ee^{-D'}$. If $\epsilon_{\rm vel}$ bounds the retained
velocity errors in the chosen direction, the trace identity gives
\[
 \|P_J B P_J\|_{\rm HS}^2
 \le \epsilon_{\rm vel}^2\big(\tr P_J+o(1)\big)
      +C_\theta\varepsilon+o(1).
\]
Indeed the order-two sum is the sum of
$W_{ji}(t_*)F_\eta(L_{ji}(t_*))$ times the squared directional
velocity error. Its retained part is bounded using the order-zero
identity and $\widetilde w^{\rm fine}\le W$. On the uncovered
part use $0\le F_\eta\le1$ and the uniform derivative bound.
Outside the
short list the sum is $O(n\exp(-2D'+D_0/2))$.
Since $\epsilon_{\rm vel}\to0$ and $\tr P_J\le K_0$,
the squared Hilbert--Schmidt norm tends to zero. If $R_J(\theta)$
denotes $P_J(\partial_\theta H_J-b_J\cdot\theta)P_J$, linearity gives
\[
 \|R_J(\theta)\|\le\sum_i|\theta_i|\|R_J(e_i)\|_{\rm HS}
 \le|\theta|\Big(\sum_i\|R_J(e_i)\|_{\rm HS}^2\Big)^{1/2}=o(1)
\]
uniformly for bounded directions. The finer exhaustion allows
the speed margins to remain those of the fixed coarse choice.

We have obtained
\begin{align}
 &|x_J|\ge c_3,\qquad (b_J-a)\cdot d_\infty\ne0,\qquad
                        b_J\cdot e\ne0,\notag\\
 &x_J=x_{J'}\ \Longrightarrow\ b_J=b_{J'},\notag\\
 &x_J=-x_{J'}\ \Longrightarrow\
   b_{J'}-a=\lambda(b_J-a),\quad -b_{J'}=\lambda b_J,\quad
   \lambda\ne0 .\label{eq:rate-geometry}
\end{align}
These are the coarse comparisons. In particular opposite positions
are impossible for $\dim V\ge2$. For $\dim V=1$ orient $V$ by $a$
and use scalar coordinates $a>0,b_J$ temporarily. Opposite positions
would require
\begin{equation}\label{eq:rate-reciprocal}
                1/b_J+1/b_{J'}=2/a .
\end{equation}
Indeed $b_{J'}=-\lambda b_J$ and
$2\lambda b_J=(\lambda-1)a$, so the reciprocal sum is
$(\lambda-1)/(\lambda b_J)=2/a$. All the geometric assertions concern the full finite list of
nonzero exterior projections, not just the branch inducing the
chosen count change.

\section{Comparing the last crossings}\label{sec:comparelast}

\paragraph{Scale hierarchy guide.}
At the selected crossing time $t_*$, the comparison between the two translated phase lines operates across
\[
1\ll h\ll n<Tn\le p<2Tn,\qquad \ee^{-2L\gamma n}\ll \sigma\ll \delta\ll r .
\]
Here $T$ is fixed, $h$ is the inner reference radius and $p$ is the
full comparison radius. For a spatial cut at distance $\gamma n+o(n)$
with fixed $\gamma>0$, the finer circle has physical radius
$\sigma=o(\delta)$ with $|\log\sigma|=o(n)$, where $\delta$ is the
phase displacement. Thus $\ee^{-2L\gamma n}/\sigma=\ee^{-2L\gamma n+o(n)}$.

All limits refer to the subsequences just constructed. Here is
the choice of $T$ made before the construction.
For $\dim V\ge2$ take $T>10$ with $c_*T>20(L+1)$ in
\eqref{eq:rate-match}. For $\dim V=1$ use the bound $K_0$
independent of $T$ and choose
\[
 B=K+K_0+2,\quad C_0=20(L+1),\quad
 F>4,\quad FL>20(C_0+1)(B+1)^4 .
\]
Set $U=3(4F)^{K_0}$ and take
$T>10FU$ with $c_*T>10(L+1)FU$.
In higher dimension we use $B=K+K_0+2$ only after choosing $T$.
Only boundedness of $B$ is needed there.

\subsection{The scale of the translation}

Index the two phase lines by $k=0,1$, with matrix $H_{1+k}(t)$,
phase $y(t)+kv_*$ and reference level $f_{1+k}(t)$, where $f_1=f$.
For the finitely many eigenvalues $\mu_\ell$ in the spaces $P_J$
at $t_*$ on line zero, pass to limits in the extended real line
of $(\mu_\ell-w_*)/\delta$. Keep the finite limits $c_\ell$.
For the block in $[n,2n]$ furnished by the cut estimate,
\[
 \frac{|\mu_\ell-w_*|}{\delta}\le\exp(-ch+CD)=o(1)
\]
by \eqref{eq:rate-shift}, so $c_\ell=0$ for some $1\le x_J\le2$.
Define
\[
 d_J=(b_J-a)\cdot d_\infty,\qquad
 u_{\ell,0}=-c_\ell/d_J,\qquad
 u_{\ell,1}=u_{\ell,0}-(b_J\cdot e)/d_J .
\]
Both $d_J$ and the difference of the two times are nonzero.

In the coordinate $u=(t-t_*)r/\delta$, the exterior levels in
a bounded multiple of $\delta$ about the corresponding reference,
after subtraction of that reference and division by $\delta$,
are described on bounded real sets by
\begin{equation}\label{eq:motion}
                  d_J(u-u_{\ell,k})+o(1).
\end{equation}
In particular each listed zero gives an actual real equality
with the reference at $u=u_{\ell,k}+o(1)$. To justify this even
for multiple limiting roots, take the Riesz space continuing
$P_J$. Its separating gap divided by $\delta$ tends to infinity by
\eqref{eq:rate-short}, \eqref{eq:rate-shift} and the choice of $D'$.
In an orthonormal moving frame the first variation of the
compressed matrix is the compressed derivative at the initial
point. The Taylor error is $O(\delta^2/g)$ if the separating
circle has radius comparable with its distance $g$ to the
spectrum. Here we may take $g=\ee^{-D'}$.
Indeed for a real initial frame $W$ and continuing projection
$P(z)$, use
\[
W(z)=P(z)W\big(W^tP(z)W\big)^{-1/2}.
\]
Indeed $P^t=P=P^2$ gives $W(z)^tW(z)=I$, and differentiating
$P^2=P$ at zero gives $P P' P=0$. Hence
$W'(0)=P'(0)W$ and $W^tW'(0)=0$. If $A(z)$ is the block matrix,
invariance of $\operatorname{ran}W$ implies
\[
 (W(z)^t A(z) W(z))'|_{z=0}=W^tA'(0)W .
\]
On a phase ball of radius $c g$, the resolvent on the circle
is $O(g^{-1})$ by the real gap and the Neumann series, so
$\|P(z)-P(0)\|=O(|z|/g)$ in this physical coordinate.
Taking $c$ small bounds the frame. The contour integral for
$(A(z)-w_*I)P(z)$ costs $O(g\cdot g\cdot g^{-1})=O(g)$.
Cauchy's estimate therefore bounds the compression remainder
for $|z|\le cg/2$ by $C g\sum_{j\ge2}(|z|/(cg))^j=O(|z|^2/g)$.
For bounded real $u$ the change from the initial phase of a
block is $\delta(u d_z+k v_*/\delta)$ and
$\delta/g\le\exp(-R^\alpha/3+3D_0)=o(1)$.
In the initial eigenbasis of $P_J$, the continued compression
$\mathcal H_{J,k}$ and the reference at $t=t_*+\delta u/r$ satisfy
\begin{align*}
 \mathcal H_{J,k}
 &=\operatorname{diag}(\mu_\ell)
       +\delta\big(b_J\cdot(u d_\infty+k e)\big)I+o(\delta),\\
 f_{1+k}(t)&=w_*+\delta u\,a\cdot d_\infty+o(\delta).
\end{align*}
Here the diagonal includes all indices of $P_J$. The first line
uses \eqref{eq:rate-vel} and the error $O(\delta^2/g)$.
In the second, the shift is already incorporated in $f_2$ and
\eqref{eq:rate-compare} gives $f_2-f=o(\delta)$. In particular no
term $k a\cdot e$ is subtracted from the exterior displacement.
Levels outside $P_J$ start at distance at least $g$ from $w_*$,
whereas both real levels and the reference move by $O(\delta)$.
Among the inside levels, an initial distance divided by $\delta$
tending to infinity also tends to infinity after the change,
uniformly on bounded $u$ intervals. For the remaining ordered
indices Weyl's inequality gives \eqref{eq:motion}, since
$c_\ell+ud_J+k b_J\cdot e=d_J(u-u_{\ell,k})$.
For fixed $\varepsilon>0$ the two scaled differences at
$u_{\ell,k}\pm\varepsilon$ are $\pm d_J\varepsilon+o(1)$,
of opposite signs. Continuity of the ordered levels gives a zero
between them. A nearest zero therefore converges to $u_{\ell,k}$
even when several limiting zeros coincide.

\subsection{Selecting a time and a spatial cutoff}

We choose a limiting time $u_0$, a distinguished occurrence
$(\ell,k)$ there and a fixed number $\gamma$ for truncation at
distance $q=\gamma n+o(n)$. The cut on either side is taken at
a block boundary nearest that distance. By construction
$\gamma<T/2$. Consider just the occurrences at $u_0$ with
$|x_J|<\gamma$. No finite-limit block has $|x_J|=\gamma$.
There will be two possible configurations.

\begin{enumerate}[\upshape (I)]
\item One line alone has occurrences. All are at one signed
position $x_0$, $0<|x_0|<\gamma$ and have the same $d_J$.
Distinguish any of them.
\item The second line has at least one occurrence and its
$d_J$ are all strictly negative. The two lists of slopes are
disjoint. All positions in both lists satisfy $|x_J|\le m_0$
for a constant $3\le m_0\le U$ and $\gamma=F m_0$.
Distinguish an occurrence on the second line.
\end{enumerate}

In higher dimension of $V$, keep first the smallest absolute
position in the finite list, of size at most two. It has just
one sign and just one velocity by \eqref{eq:rate-geometry}.
All the displacements $u_{\ell,1}-u_{\ell,0}$ in that group are
equal and nonzero. Thus the two maxima differ by the same
nonzero displacement, and only one line occurs at the larger
maximum. Choose $\gamma<3$ just above the absolute
position and below any larger one. This gives (I).

For $\dim V=1$ use the scalar coordinates of
\eqref{eq:rate-reciprocal}, so $d_\infty$ has positive projection
on the oriented line. Among
\[
 [m_0,2Fm_0],\qquad m_0=3(4F)^j,\quad 0\le j\le K_0,
\]
one interval contains no absolute position from the list,
since $2Fm_0<4Fm_0$ separates successive intervals and there
are at most $K_0$ positions for $K_0+1$ intervals.
Keep all $|x_J|<m_0$, including the occurrence in
$[1,2]$. Maximize $e u_{\ell,k}$ among their endpoint times,
where $e=\pm1$ in the chosen coordinates. At that time $u_0$,
any occurrence on the second line has
\[
                 -b_J/(b_J-a)>0,\qquad 0<b_J<a .
\]
Every occurrence on the first line has $b_J<0$ or $b_J>a$.
Indeed put $d_\parallel=a\cdot d_\infty/|a|>0$, using the
original vector $a$ in this definition. For each retained pair
\[
 e(u_{\ell,1}-u_{\ell,0})=-\frac{b_J}{(b_J-a)d_\parallel}.
\]
It must be positive for an occurrence on the second line and
negative for one on the first, since the other endpoint is
also among the candidates. The second slopes are in
$(-a d_\parallel,0)$, while the first are in
$(-\infty,-a d_\parallel)\cup(0,\infty)$.
Thus if the second line occurs we have (II). Otherwise take the
smallest absolute position among those occurring at $u_0$.
It cannot have both signs, since both reciprocals would then
be strictly smaller than $1/a$ in \eqref{eq:rate-reciprocal}.
The velocities on this side agree. Choose $\gamma<m_0$ just
above this absolute position and below any larger one at $u_0$,
avoiding all absolute positions in the finite list. This is (I).

\subsection{A finer circle with an actual crossing}\label{sec:micro}

Choose $t_c=t_*+(\delta/r)(u_0+o(1))$ at an actual equality
for the distinguished occurrence by \eqref{eq:motion}.
At each real phase at $t_c$, compare the full interval or its
joined truncation with the direct sum of its blocks including
$I_h$. At distance at most $3\ee^{-S}$ from $w_*$,
where $S=m^3$, the direct sum has at most $B$ levels.
For the exterior this follows by the bound at $t_*$ and
$O(\delta)$ perturbation, since $3\ee^{-S}+O(\delta)<\ee^{-D_0}$.
For $I_h$ use the gap estimates
on the aperture. At $x$ all unmarked levels are at
distance at least $\ee^{-s}$ from the chosen central level and
all pairwise gaps in this interval preserve their moduli within
a factor two by the single-interval comparison of
Section~\ref{sec:twolines}. In particular unmarked levels remain
at least $\ee^{-s}/2$ from the designated one on the real scan.
The other marked central levels stay at least $\ee^{-C D}$
from $f_{1+k}(t_c)$. They may be included in the rank bound
at depth $S$.

Write $A_{\rm dir}$ for one of the real direct sums and
$A_{\rm join}$ for the corresponding joined matrix on the same
sites. We use the estimates in both directions, first for the
full interval and then for the truncation. Since
\[
 r|t_c-t_*|+|v_*|+|f_{1+k}(t_c)-w_*|=O(\delta),\qquad
 \delta\ll\ee^{-2S}\ll\ee^{-m^2},
\]
all levels in the $3\ee^{-S}$ window are covered by the displaced
strip estimate. In each direction the unit eigenvectors there
can be chosen with residual at most $\rho_{\rm cut}=C_T n\ee^{-ch}$
at their own eigenvalues for the other matrix. For a direct sum
take an orthonormal eigenbasis supported on individual blocks,
even at repeated levels. Each joined eigenvector within $2\ee^{-S}$
of $w_*$ therefore has projection of norm at most
$\rho_{\rm cut}\ee^S$ outside the direct $3\ee^{-S}$ window.
With $P_{\rm dir}$ the latter projection and $\phi_i$ the
orthonormal joined eigenvectors in the smaller window,
\[
 \left\|(I-P_{\rm dir})\sum_i c_i\phi_i\right\|
 \le \|c\|_2\Big(\sum_i\|(I-P_{\rm dir})\phi_i\|^2\Big)^{1/2}
 \le C_T\|c\|_2\sqrt n\,\rho_{\rm cut}\ee^S=o(\|c\|_2),
\]
since $S+\log n=o(h)$. Projection into that window is injective, proving the
joined rank bound $B$. This argument uses small residuals on
spectral vectors, with no smallness assumption on
$\|A_{\rm join}-A_{\rm dir}\|$.

For both direct sums on both lines select a common $\sigma$
by requiring
\begin{equation}\label{eq:micro-gap}
 D^2\le-\log\sigma\le2D^2,\qquad
 |w-f_{1+k}(t_c)|\notin[\sigma\ee^{-c_B D^2},\sigma\ee^{c_B D^2}]
\end{equation}
for every direct level $w$ on the indicated line. A nonzero
distance whose negative logarithm can obstruct this choice is
already within the $3\ee^{-S}$ window, since $S=o(D^2)$ and
$|f_{1+k}(t_c)-w_*|=O(\delta)$. Zero distance forbids no depth.
There are at most $4B$ relevant depths. In
$[5D^2/4,7D^2/4]$ remove the closed intervals of radius
$2c_B D^2$ about them. For $0<c_B<1/(64(B+1))$ the removed
length is at most $16B c_B D^2<D^2/4$. Write an admissible
depth as $-\log\sigma_0$. Every $\sigma$ in
$[\sigma_0,11\sigma_0/10]$ satisfies \eqref{eq:micro-gap}
for large $n$, since $|\log(\sigma/\sigma_0)|\le\log(11/10)<c_BD^2$.

Freeze the chosen scan vector, now denoted $\widehat d$.
Use $z$ for a complex variable in $t=t_c+\sigma z/r$.
The forbidden discs of Section~\ref{sec:extendpair} project
under $t\mapsto |t-t_c|$ to intervals of total length at most
\[
 n^C\exp(-h^{\xi/4})=o(\sigma_0/r)
\]
since $r n^C\exp(-h^{\xi/4})/\sigma_0\le
\exp(C\log n+2D^2-h^{\xi/4})=o(1)$. The available radial
interval has length $\sigma_0/(10r)$, so choose $\sigma$
in that range with $|z|=1$ avoiding the discs. With that $\sigma$ fixed, choose
a second circle $|z|=R_{\rm out}$ with $5/2\le R_{\rm out}\le3$
avoiding the same discs. Both lie in $|t|<1/2$ since $t_*$
ranges over a fixed compact subinterval of $(0,1/2)$ and
$(\delta+\sigma)/r=o(1)$. On the outer circle,
\eqref{eq:rate-match} and \eqref{eq:rate-match-approx} give
$|f_2-f|\le\ee^{-ch}+\ee^{-c_*Tn}$ by the triangle inequality.
Only the two reference functions need to be holomorphic across
the enclosed discs. The maximum principle applied to their
difference yields
\[
 \sup_{|z|\le2}\frac{|f_2(t)-f(t)|}{\sigma}
 \le\ee^{2D^2}\big(\ee^{-ch}+\ee^{-c_*Tn}\big)=o(1).
\]
This does not propagate the exponentially precise comparison
of the full roots through the forbidden discs. We use that
comparison on the inner circle alone.
The direct levels at distance less than $\sigma\ee^{-c_B D^2}$
from $f_{1+k}(t_c)$ consist of the designated central level and
a sublist of the exterior occurrences in \eqref{eq:motion} at $u_0$.
Indeed $\sigma\ee^{c_B D^2}=o(\ee^{-C D})$ for every fixed $C$,
hence also $o(\delta)$. Other central levels are excluded by their
own separation. Every included exterior level has zero limiting
normalized distance at $u_0$. The distinguished level is present
in both direct lists on its line by the actual equality and the
choice of the spatial cutoff.
Pass to a further subsequence on which the included indices
in all four finite lists are fixed. In particular removal of
some occurrences at this finer scale preserves the distinguished
one and all slope restrictions on the remaining lists.

Put $g_1=\sigma\ee^{c_B D^2/2}$ and $w_{\rm c}=f_{1+k}(t_c)$
for the line in question. Every direct eigenvalue has distance
from $w_{\rm c}$ either below $\sigma\ee^{-c_B D^2}$ or above
$\sigma\ee^{c_B D^2}$. In particular the annulus
$[g_1/2,3g_1/2]$ of distances is empty. No joined level has
distance in $[3g_1/4,5g_1/4]$, since such a unit eigenvector
would have residual at least $g_1/4$ for the direct matrix,
contrary to $\rho_{\rm cut}=o(g_1)$. Each joined level inside
$g_1$ is within $\rho_{\rm cut}$ of a direct level inside
$g_1$, hence within $o(\sigma)$ of $w_{\rm c}$.

Let $P,Q$ now denote the direct and joined projections inside
this circle at the real center. The distance from each inside
level to the opposite outside spectrum is at least $g_1/4$.
Applying the spectral theorem to the preceding two eigenbases gives
\[
 \|P-Q\|\le\|(I-Q)P\|+\|(I-P)Q\|
       \le C_T\sqrt n\,\rho_{\rm cut}/g_1
       \le\ee^{-c'h}=o(\sigma).
\]
Here each basis vector has leakage at most $4\rho_{\rm cut}/g_1$
and $\log(\sqrt n\,\rho_{\rm cut}/g_1)\le -ch+O_T(\log n+D^2)$.
Since $\|P-Q\|<1$, each projection is injective on the range of
the other and their ranks agree. For the real direct eigenframe $W$,
\[
 \|W^tQW-I\|\le\|Q-P\|,\qquad
 \|QW(W^tQW)^{-1/2}-W\|\le C\|Q-P\|
\]
by the power series at $I$. This gives the joined frame uniformly
in the four comparisons using only the gap of the whole cluster.
The compressed phase derivative in direction
$\widehat d$ is diagonal up to $o(1)$, with entries $a\cdot d_\infty$
and $b_J\cdot d_\infty$. For the exterior entries use
\eqref{eq:rate-vel} and continuation of $P_J$ by $O(\delta/g)$.
The end changes are fixed, so the derivative is the same
diagonal operator for the direct and joined matrices.
For the second central entry use Cauchy's estimate on
$f_2-f=o(\delta)$ from \eqref{eq:rate-compare}, giving a
physical slope error $o(\delta/r)=o(1)$. Continue the joined
frame by the transpose-orthonormal formula used for
\eqref{eq:motion}. On the circle of spectral radius $g_1$ a
real-center inverse bound $4/g_1$ persists up to a fixed factor
on a physical phase disc of radius $c g_1$, by a Neumann series.
In fact the perturbation for $|z|\le2$ has norm $O(\sigma)$, so
the resolvent changes by $O(\sigma/g_1^2)$ and the projection and
frame by $O(\sigma/g_1)$. The compression
minus $w_{\rm c}I$ is $O(g_1)$ on the phase disc. Thus the
Taylor remainder divided by $\sigma$ is
$O(\sigma/g_1)=O(\ee^{-c_BD^2/2})=o(1)$. Subtracting the respective scalar
$f_{1+k}(t)$ and dividing by $\sigma$, we obtain real holomorphic
symmetric matrices
\begin{equation}\label{eq:micro-model}
 M_{1+k}(z)=z\,\operatorname{diag}(0,d_{J_1},\ldots,d_{J_b})+o(1).
\end{equation}
Here the list is for the interval under consideration, with
multiplicities and the Taylor error for the reference follows
from its polynomial derivative bounds.
On $|z|=1$ the full central root is the one from
\eqref{eq:rate-match-approx} by its distance to the reference.
The corresponding simple root in the truncation is denoted in
original units by $\lambda_{1+k,q}$. The central rank-one projections and the projections onto whole
clusters have bounded norm. The other individual roots need no
separation on the complex circle.

We verify the complementary inverse bound for both matrices at
the \emph{full} central root $\lambda$. For a matrix $A$ and a
positively oriented circle $\Gamma$ in its resolvent set put
\[
 \mathcal R_\Gamma(\lambda)
   =\frac{1}{2\pi\ci}\int_\Gamma
                  \frac{(wI-A)^{-1}}{w-\lambda}\dd w
                 \qquad(\lambda\ \text{inside }\Gamma).
\]
This vanishes on the inside spectral subspace and is
$(\lambda I-A)^{-1}$ on the outside subspace. Indeed on the
inside subspace one can move the contour to infinity, where
the integrand is $O(|w|^{-2})$. On the outside subspace apply
Cauchy's formula. The identity still holds when $\lambda$ equals
an inside eigenvalue.

On the complex scan circle $|z|=1$ we have
$|\lambda-w_{\rm c}|=O(\sigma)$, so the spectral circle of radius
$g_1$ about $w_{\rm c}$ gives
\[
 \|\mathcal R_\Gamma(\lambda)\|
 \le \frac{g_1}{g_1-|\lambda-w_{\rm c}|}
       \sup_{w\in\Gamma}\|(wI-A)^{-1}\|\le C/g_1 .
\]
Inside the cluster use the scaled model \eqref{eq:micro-model}.
Choose a fixed radius $a'>0$ less than one third of all the
nonzero $|d_J|$ in the finite lists. On $|w|=a'$ the model
resolvent is bounded by comparison with the diagonal matrix,
even if some of its noncentral diagonal entries coincide.
The evaluation point $(\lambda-f_{1+k}(t))/\sigma=o(1)$ is
inside this circle for both models on the given line. The same
integral now gives $O(1)$ in scaled units on the noncentral part
of the cluster. The frame and its transpose are bounded, so the
total complementary inverse in original units has norm at most
\[
 C(g_1^{-1}+\sigma^{-1})=O(\sigma^{-1})=\exp(o(n)).
\]
This covers equality of the two roots being compared under
spatial truncation.

\subsection{The full loss at a spatial cut}

We prove on this circle that
\begin{equation}\label{eq:joined-prec}
     |\lambda_{i,q}-\lambda_i|\le\ee^{-2L\gamma n+o(n)}
                      \qquad(i=1,2).
\end{equation}
We give the Schur-complement resolvent argument in detail. Write $A=H_i(t)-\lambda_i$
and let $u$ span its kernel, with $u^tu=1$. Place the central
column of $W$ first. On $|z|=1$, the resolvent identity on
$|w|=a'$ for \eqref{eq:micro-model} gives the scaled central
projection $e_1e_1^t+o(1)$. The continued joined frame is
$W+O(\ee^{-c'h}+\sigma/g_1)$. Returning to the physical space,
\[
 uu^t=(We_1)(We_1)^t+o(1),\qquad
 \|u\|^2=\|uu^t\|=1+o(1).
\]
Since $We_1$ is supported on $I_h$,
\[
 \|u_{I_h^c}\|\|u\|=\|\1_{I_h^c}uu^t\|=o(1),\qquad
 \max_{j\in I_h}|u(j)|\ge\frac{\|u_{I_h}\|}{\sqrt{|I_h|}}
 \ge c h^{-1/2}.
\]
Choose a maximizing site $j_0$. This site may depend
on the point of the circle. All bounds below are uniform in it.
Deleting this coordinate makes $A$ invertible on the remaining
coordinates with inverse bound $\ee^{o(n)}$. Indeed for data $b$
vanishing at $j_0$, solve
\[
 A v=b-e_{j_0}\,u^tb/u(j_0)
\]
with the complementary resolvent, then subtract $v(j_0)u/u(j_0)$.
The right side has transpose pairing $u^tb-u(j_0)u^tb/u(j_0)=0$
with $u$. Writing $v_0=v-v(j_0)u/u(j_0)$, we have
\[
 \|v_0\|\le(1+\|u\|/|u(j_0)|)\|v\|
 \le \frac C\sigma(1+C\sqrt h)^2\|b\|.
\]
Since $v_0(j_0)=0$, restriction gives a right inverse of norm
at most $Ch/\sigma=\ee^{o(n)}$. The matrix is square
and its two diagonal blocks inherit this inverse bound.

For either of the two resulting intervals $I$, we claim
\[
               \log|\det A_I|\ge L|I|-o(n).
\]
At the corresponding real phase at $t_c$, with spectral parameter
$w_*$, at most $B+1$ singular values of the deleted matrix are
below $\ee^{-2S}$ by interlacing and the real count above.
For the real singular values $s_j^{\rm re}$ on the interval
$I$ the estimate before removal of clipping in \eqref{eq:rate-det}
gives
\[
 \left|\sum_j\log\max(s_j^{\rm re},\ee^{-2S})-L|I|\right|
 \le C_T\big((1+S)n^{1-\xi}
    +n(1+S)(r+\ee^{-2S})\big)=o(n).
\]
Here $|w_*-E|=O(r)$ and $S=m^3$. In that integral estimate
$u=|w_*-E|+\ee^{-2S}$ satisfies $|\log u|\le2S$ for large $n$.
This argument requires neither a gap for the deleted matrix
nor a displacement below the clipping radius. The complex perturbation,
including that of the spectral parameter, is $O(\delta)$, so
each singular value changes by $O(\delta)$. The clipping function
on $[0,\infty)$ has Lipschitz constant $\ee^{2S}$, so the total
change is bounded by
\[
 C_Tn\delta\ee^{2S}\le C_T\exp(\log n-R^\alpha/3+2m^3)=o(1)
\]
by $m^4\ll R^\alpha$ and $\log n=o(m)$. Any clipped singular value
therefore had real value at most $2\ee^{-2S}$.
There are at most $B+1$ of these by the same interlacing bound,
and each complex singular value is at least $\sigma/(Ch)$.
The total cost of restoring the logarithms is at most
$(B+1)\log(Ch/\sigma)=O_B(\log h+D^2)=o(n)$, proving the claim.

On either side of $j_0$ the only forcing comes from $u(j_0)$.
Let $I_j$ be the portion of $I$ strictly beyond $j$ away from
$j_0$. Its length is $|I|-|j-j_0|$. Cramer's rule and
Lemma~\ref{lem:clip} give
\[
 |u(j)|=|u(j_0)|\,\frac{|\det A_{I_j}|}{|\det A_I|}
 \le C\exp\big(L(|I_j|-|I|)+o(n)\big)
 =\ee^{-L|j-j_0|+o(n)} .
\]
At either retained endpoint and beyond,
$|j-j_0|\ge\gamma n-o(n)$ since $|j_0|\le h+D=o(n)$.
The discarded norm costs at most an additional factor
$C_T\sqrt n=\ee^{o(n)}$, giving $\ee^{-L\gamma n+o(n)}$
for both bounds. Let $w$ be the
restricted vector, $P$ the truncated central projection and
$b=(H_{i,q}-\lambda_i)w$ for the joined truncation $H_{i,q}$.
Only the two endpoints contribute. Hence
\[
 \|b\|+\|(I-P)w\|\le\ee^{-L\gamma n+o(n)},\qquad
 |w^tb|\le\ee^{-2L\gamma n+o(n)} .
\]
For the first bound use the complementary inverse at $\lambda_i$.
For the second use the small retained entries as well as the
small residual. Since $P^t=P$ and $w^tPw=1+o(1)$,
\[
 (\lambda_{i,q}-\lambda_i)w^tPw
      =w^tb-((I-P)w)^tb .
\]
This is the quadratic estimate of Lemma~\ref{lem:res-truncate}
with the two endpoint distances $\gamma n+o(n)$, proving
\eqref{eq:joined-prec}.

\subsection{Incompatibility of the two lists}

In the two truncated models use the same scalar reference $f$
by adding $(f_2-f)I/\sigma$ to the second. By the outer-circle
estimate this is $o(1)$ on $|z|\le2$. The $o(\delta)$ bound
of \eqref{eq:rate-compare} alone would not suffice, since
$\sigma=o(\delta)$. The scalar shift preserves all within-model
real gaps. Thus \eqref{eq:micro-model} is unchanged and by
\eqref{eq:joined-prec}, \eqref{eq:rate-match} and $|\log\sigma|=o(n)$
the two central roots $\lambda^{\rm sc}_1,\lambda^{\rm sc}_2$
in these scaled truncations satisfy on $|z|=1$
\begin{align}
 |\lambda^{\rm sc}_1-\lambda^{\rm sc}_2|
 &\le \sigma^{-1}\big(2\ee^{-2L\gamma n+o(n)}+\ee^{-c_*Tn}\big)\notag\\*
 &\le \ee^{-2L\gamma n+o(n)} .\label{eq:last-prec}
\end{align}
Indeed $c_*T>2L\gamma$ by the choice of $T$, using $\gamma<3$
in higher dimension and $\gamma\le FU$ in dimension one.
The use of a common scalar is important for comparing real indices.

In case (I) one truncated model has no noncentral entries.
The other has at least the distinguished one and all the slopes
there agree. By Corollary~\ref{cor:res-sign} and
Lemma~\ref{lem:residue} we obtain two orthonormal real trials
at a common real parameter and energy, with residuals bounded by
$\ee^{-L\gamma n+o(n)}$ after returning to the physical matrix.
The real frame is an isometry onto an exact invariant subspace,
so lifting the trials adds no residual. Multiplication by
$\sigma$ just restores the energy units.
The energy is $E+o(1)$. By the frame estimates and $Q=I+o(1)$
in that lemma, the first trial has squared mass $1-o(1)$ on $I_h$,
the second has squared mass $1-o(1)$ on the blocks at
$x_0 n+o(n)$. Write $u,v$ for these trials, $A=I_h$ and $B_0$
for the union of the indicated blocks. By disjointness,
\[
 \|u_{B_0}\|^2+\|v_A\|^2
 \le (1-\|u_A\|^2)+(1-\|v_{B_0}\|^2)=o(1).
\]
For $M_{ij}=u_i v_j-u_j v_i$ we have
\[
\begin{aligned}
 \sum_{i\in A,\ j\in B_0}|M_{ij}|^2
 &=\|u_A\|^2\|v_{B_0}\|^2+\|u_{B_0}\|^2\|v_A\|^2\\
 &\quad-2\langle u_A,v_A\rangle\langle u_{B_0},v_{B_0}\rangle
 =1-o(1),
\end{aligned}
\]
since the cross term has modulus at most
$2\|v_A\|\|u_{B_0}\|\le\|v_A\|^2+\|u_{B_0}\|^2=o(1)$.
The row separation is $|x_0|n+o(n)$, so \eqref{eq:res-minor} gives
\[
 \frac cn\le\left(\frac{1-o(1)}{|A||B_0|}\right)^{1/2}
 \le \max_{i\in A,\ j\in B_0}|M_{ij}|
 \le\exp(-L(\gamma-|x_0|)n+o(n)),
\]
impossible since $\gamma>|x_0|$ and $|A||B_0|=O_T(n^2)$.

In case (II) all unit vectors of either real cluster have mass
$1-o(1)$ in $[-2m_0 n,2m_0 n]$ for real $z\in[-1/2,1/2]$ by the
same frame estimate. Let $U$ consist of two real orthonormal eigenvectors of the same cluster, and denote this interval by $I=[-2m_0 n,2m_0 n]$. Since $U^tU=I_2$ and each column has mass $o(1)$ on $I^c$, we have $\|U_{I^c}^tU_{I^c}\|\le\|U_{I^c}\|_{\rm HS}^2=o(1)$, whence both eigenvalues of $U_I^tU_I=I_2-U_{I^c}^tU_{I^c}$ are $1-o(1)$. By the Cauchy--Binet formula,
\[
 1-o(1)=\det(I_2-U_{I^c}^tU_{I^c})
 =\det(U_I^tU_I)=\sum_{\substack{i<j\\i,j\in I}}|\det U_{\{i,j\}}|^2
 \le\binom{|I|}{2}\max_{\substack{i<j\\i,j\in I}}|\det U_{\{i,j\}}|^2 .
\]
Since $|I|=4m_0 n+1$ gives $\binom{|I|}{2}\le C_{m_0}n^2$, some $2\times2$ minor has modulus at least $\big((1-o(1))/\binom{|I|}{2}\big)^{1/2}\ge c/n$, with row separation at most $4m_0 n$. Take the first eigenvalue as common energy
in the arbitrary-residual estimate in the proof of
Lemma~\ref{lem:res-truncate}. The two residual norms are zero
and the physical gap $\Delta'$. As the error in that estimate
is independent of $\Delta'$, the minor is bounded by
\[
                \Delta'\exp(4Lm_0n+o(n)).
\]
Consequently the scaled gap satisfies
\[
 \Delta'/\sigma\ge\Delta'\ge(c/n)\ee^{-4Lm_0n-o(n)}
 \ge\ee^{-C_0m_0n},
\]
since $C_0>4L$. Apply Lemma~\ref{lem:common-root} with length $m_0 n$,
size bound $B$ and $Q=LF>10(C_0+1)(B+1)^4$. Indeed, with
$\gamma=Fm_0$ the bound in \eqref{eq:last-prec} is
$\ee^{-2LFm_0 n+o(n)}\le\ee^{-LFm_0 n}$.
The second list is nonempty of strictly negative sign, whereas
the two fixed limiting lists are disjoint. This is impossible.

Both cases give a contradiction, which proves
Proposition~\ref{prop:remote} for the fixed rational $\alpha$.
Intersect over those rationals. For any $\alpha'>0$ take one
such $\alpha<\alpha'$ and use $\ee^{-R^{\alpha'}}\le\ee^{-R^\alpha}$
for $R\ge1$. The events in the proposition are measurable
since a minimum residual on a fixed support is a least singular
value of a finite rectangular matrix. All remaining choices
after fixing a typical pair were deterministic existence
arguments. In particular no averaging over the energy of the
selected level was used.\hfill\qedsymbol

\section{The two tails of an eigenfunction}\label{sec:ratetail}

In this final section we combine Corollary~\ref{jet:dos}, Proposition~\ref{prop:cap-power} and Proposition~\ref{prop:remote} with finite-interval determinant bounds to establish \eqref{eq:exact-rate} and complete the proof of Theorem~\ref{thm:main}.

\paragraph{Scale hierarchy guide.}
With $\beta=1/(10(\mathfrak d+\tau+1))$, $b=\beta/(8\mathfrak d^2)$, $0<\kappa<b$ and $\beta_1=b-\kappa$, the tail argument at distance $N$ uses
\[
1\ll \lfloor\sqrt{N}\rfloor\le s_j\le 2N,\qquad
 l=\lfloor s_j^t\rfloor,\qquad D_N=4N^{\beta_1},
\]
where $s_j$ is the absolute position of a maximum on the tail
interval $J_N$ of length $\asymp N$. With $A$ the strip length exponent in the cut estimate
and $0<t<\min(\beta_1,1/A)$, the cut scale satisfies
$l^A=o(s_j)$ and $l=o(N^{\beta_1})$. The depth $D_N$ is used for
logarithmic clipping in the determinant bound.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Corollary~\ref{jet:dos} gives absolute continuity of $\nu|_{P_+}$
and Proposition~\ref{prop:cap-power} gives pure point spectrum on
$P_+$ for a full measure set $X_{\rm pp}$ of phases. It remains
to establish \eqref{eq:exact-rate} on a common full measure subset
of $X_{\rm pp}$.

By absolute continuity, $\nu$-almost every energy in $P_+$ is
regular. Fix a pair as in Proposition~\ref{prop:remote} at such
an energy in the compact exhaustion. Write $L=L(E)>0$ and fix
$\kappa$ as above, using the original exponents $\beta,b$ of
Section~\ref{sec:growth}.
For all large $N$ consider
\[
 J_N=[\lfloor\sqrt N\rfloor,2N]\quad\text{or}\quad
 J_N=[-2N,-\lfloor\sqrt N\rfloor].
\]
No unit vector supported on $J_N$ has full residual
$\le\ee^{-N^{\beta_1}}$ at $E$. Otherwise let $v_1$ be such a
unit vector, extended by zero, and take $j$ maximizing $|v_1(j)|$.
For $s_j=|j|$ use $l,t$ as above. On each side of $j$ the strip
at distances between $s_j/8$ and $s_j/4$ contains at least
$s_j/8-1\ge\lceil l^A\rceil$ sites for large $N$.
Apply Lemma~\ref{lem:cuts} with
$\|(H_x-E)v_1\|_\infty\le\ee^{-N^{\beta_1}}$. Since
$l\le(2N)^t=o(N^{\beta_1})$, both entries on each selected bond
are bounded by
\[
 \ee^{-cl}+\ee^{C l^{1-2\xi_{\rm cut}}-N^{\beta_1}}
                                  \le\ee^{-c'l}.
\]
For the projection $\chi$ onto the interval between the cuts,
$\|\chi v_1\|\ge |v_1(j)|\ge |J_N|^{-1/2}$.
The commutator is supported on the four sites of the cut bonds, so
\[
 \frac{\|(H_x-E)\chi v_1\|}{\|\chi v_1\|}
 \le\sqrt{2N+1}\big(\ee^{-N^{\beta_1}}+\|[H_x,\chi]v_1\|\big)
 \le C\sqrt N\,\ee^{-c'l}.
\]
The retained sites have the sign of $j$ and absolute positions
in $[3s_j/4,5s_j/4]\subset[R,2R]$ for $R=\lfloor3s_j/4\rfloor$,
since $2R\ge3s_j/2-2\ge5s_j/4$ eventually. Also
$N<(s_j+1)^2$, so
\[
 \log(C\sqrt N)-c'l+R^{t/2}
 \le O(\log(s_j+1))-c'(s_j^t-1)+s_j^{t/2}\longrightarrow-\infty .
\]
This contradicts the exclusion of distant trials with $\alpha=t/2$.

There exist end changes in $[-1,1]$ for $J_N$ giving a real
gap at least $\ee^{-D_N}$ at $E$. Average the two auxiliary
diagonal shifts independently and uniformly on $[-1,1]$.
Fix one shift and let $t$ denote the other, at $j\in\{a,b'\}$
for $J_N=[a,b']$. For an ordered simple level $\lambda_i(t)$
with normalized eigenvector $v_i(t)$, Hellmann--Feynman gives
$\lambda_i'(t)=|v_i(t;j)|^2\ge0$. Thus for $W=[E-w,E+w]$,
\[
\begin{aligned}
 \frac12\int_{-1}^1\1_W(\lambda_i(t))|v_i(t;j)|^2\dd t
 &=\frac12\int_{-1}^1\1_W(\lambda_i(t))\lambda_i'(t)\dd t\\
 &=\tfrac12|W\cap[\lambda_i(-1),\lambda_i(1)]|\le w .
\end{aligned}
\]
Averaging also in the fixed shift and summing over both ends and
all $|J_N|$ levels yields
\[
 \mathbb E\sum_{\lambda_i\in W}
       \big(|v_i(a)|^2+|v_i(b')|^2\big)\le2|J_N|w .
\]
If every choice has a level in $W$, take one choice with total
weight at most its mean and a unit eigenvector $v_0$ in the window.
At either end $j$ the removed shift $\gamma_j$ and the exterior
bond contribute $(1+|\gamma_j|^2)|v_0(j)|^2\le2|v_0(j)|^2$
to the squared norm of the correction. The zero extension satisfies
\[
 \|(H_x-E)v_0\|
 \le w+\sqrt{2\big(|v_0(a)|^2+|v_0(b')|^2\big)}
 \le w+2\sqrt{|J_N|w}.
\]
For $w=\ee^{-D_N}$ this contradicts the residual bound, since
\[
 \frac{w+2\sqrt{|J_N|w}}{\ee^{-N^{\beta_1}}}
 \le \ee^{-3N^{\beta_1}}+2\sqrt{2N+1}\,\ee^{-N^{\beta_1}}\longrightarrow0.
\]

We keep track of the powers in the real determinant bounds.
For the true sampling the proof of Lemma~\ref{lem:discrepancy}
gives normalized counting error $O(m^{-b})$ at length $m$.
Indeed its short length and mesh are $l=\lfloor m^b\rfloor$
and $Q=\lceil m^{\beta/(2\mathfrak d)}\rceil$ and
\[
 l^{-1}+l/m+l^{2\mathfrak d}/Q+Q^{\mathfrak d}m^{-\beta}
 =O(m^{-b}+m^{-\beta/(4\mathfrak d)}+m^{-\beta/2})=O(m^{-b}).
\]
For $g_N(y)=\log\max(|E-y|,\ee^{-D_N})$ the clipping error is
$g_N(y)-\log|E-y|=(-D_N-\log|E-y|)_+$. By \eqref{eq:thouless},
Tonelli's theorem and the finite upper density at $E$,
\[
\begin{aligned}
 0\le\int g_N\,\dd\nu-L
 &=\int_{D_N}^\infty \nu\big((E-\ee^{-t},E+\ee^{-t})\big)\dd t\\
 &\le C_E\int_{D_N}^\infty\ee^{-t}\dd t=C_E\ee^{-D_N}.
\end{aligned}
\]
Since $\|H_x\|\le2+\|v\|_\infty$ and the two end changes have
combined norm at most two, fix $R>|E|+4+\|v\|_\infty$.
Then $I_R=[E-R,E+R]$ contains all the finite spectra and
$\operatorname{supp}\nu$ in its interior.
The function $g_N$ is absolutely continuous on $I_R$ and
\[
 g_N'(y)=
 \begin{cases}
 0,&|y-E|<\ee^{-D_N},\\
 (y-E)^{-1},&|y-E|>\ee^{-D_N}
 \end{cases}
 \qquad\text{a.e.}
\]
In particular the two monotone pieces contribute equally, giving
\[
 \operatorname{Var}_{I_R}(g_N)
 =\int_{I_R}|g_N'(y)|\dd y
 =2\int_{\ee^{-D_N}}^R\frac{\dd s}{s}=2(D_N+\log R).
\]
For a restriction of length $1\le m\le2N+2$ with the allowed end
changes put $F_m(y)=m^{-1}\#\{i:\lambda_i\le y\}$. Both $F_m$ and
$N_\nu$ vanish at the left endpoint and equal one at the right.
Integration by parts and the true-sampling estimate above give
\[
\begin{aligned}
 \left|\sum_i g_N(\lambda_i)-m\int g_N\,\dd\nu\right|
 &=m\left|\int_{I_R}(F_m-N_\nu)g_N'\,\dd y\right|\\
 &\le m\|F_m-N_\nu\|_\infty\operatorname{Var}_{I_R}(g_N)
 \le C_E(1+D_N)m^{1-b}.
\end{aligned}
\]
Since $\beta_1=b-\kappa>0$,
\[
\begin{aligned}
 m\ee^{-D_N}&\le(2N+2)\ee^{-4N^{\beta_1}}=o(N^{1-\kappa}),\\
 (1+D_N)m^{1-b}&\le(1+4N^{b-\kappa})(2N+2)^{1-b}
 \le C N^{1-\kappa}.
\end{aligned}
\]
Consequently
\begin{equation}\label{eq:tail-count}
 \left|\sum_i g_N(\lambda_i)-m L\right|
 \le C_E\big(m\ee^{-D_N}+(1+D_N)m^{1-b}\big)
 \le C_{E,\kappa} N^{1-\kappa}.
\end{equation}
The constant covers the bounded lengths as well. For every
nonempty such interval $I$,
\[
 \log|D_I(x,E)|=\sum_i\log|E-\lambda_i|\le\sum_i g_N(\lambda_i),
\]
with $\log0=-\infty$. Thus the clipped estimate gives an upper
bound for every $I$. On the chosen $J_N$ the gap
$\min_i|E-\lambda_i|\ge\ee^{-D_N}$ gives equality, hence also
the lower bound $|J_N|L-C_{E,\kappa}N^{1-\kappa}$.
We use $D_\varnothing=1$ separately.
For a bounded solution $u$ and $J_N=[a,b']$, the chosen end
changes $\gamma_a,\gamma_{b'}$ give
\[
 (E-H_{J_N})u|_{J_N}
 =(u(a-1)-\gamma_a u(a))\delta_a
 +(u(b'+1)-\gamma_{b'}u(b'))\delta_{b'} .
\]
Each coefficient has modulus at most $2\|u\|_\infty$.
For $|j|=N$ and $i=j,j-1$, $\min(i-a,b'-i)\ge
\min(N-1-\lfloor\sqrt N\rfloor,N-1)$ on the corresponding ray.
With $G=(E-H_{J_N})^{-1}$, Cramer's rule gives
\[
 |G(i,a)|=\frac{|D_{[i+1,b']}(x,E)|}{|D_{J_N}(x,E)|},\qquad
 |G(i,b')|=\frac{|D_{[a,i-1]}(x,E)|}{|D_{J_N}(x,E)|}.
\]
Each numerator inherits its original end change, if present.
The length differences are
$(b'-i)-|J_N|=-(i-a+1)$ and $(i-a)-|J_N|=-(b'-i+1)$.
By \eqref{eq:tail-count} the two upper bounds for the numerators
and the lower bound for the denominator therefore give
\[
 |G(i,k)|\le\exp\big(-(|i-k|+1)L+C_{E,\kappa}N^{1-\kappa}\big)
 \quad(k=a,b').
\]
Using $|u(i)|\le2\|u\|_\infty(|G(i,a)|+|G(i,b')|)$ in the two rows gives
\[
 \|U_u(j)\|\le C\|u\|_\infty
       \exp\big(-NL+C_{E,\kappa}(N^{1/2}+N^{1-\kappa})\big).
\]
For the reverse bound, let $s_1\ge s_2>0$ be the singular values of $T_N$.
Then $s_1s_2=|\det T_N|=1$, whence
$\|T_N^{-1}\|=s_2^{-1}=s_1=\|T_N\|$. For $N\ge2$ the recurrence gives
\[
 T_N(x,E)=
 \begin{pmatrix}
 D_{[0,N-1]}(x,E)&-D_{[1,N-1]}(x,E)\\
 D_{[0,N-2]}(x,E)&-D_{[1,N-2]}(x,E)
 \end{pmatrix},
\]
where all four determinants use Dirichlet ends. Uniformly in
the initial phase, \eqref{eq:tail-count} and $L>0$ give
\[
 \|T_N\|\le\|T_N\|_{\rm HS}
 \le 2\max_{i,k}|(T_N)_{ik}|
 \le 2\exp\big(NL+C_{E,\kappa}N^{1-\kappa}\big).
\]
In the two directions use
\[
 U_u(N)=T_N(x,E)U_u(0),\qquad
 U_u(0)=T_N(x-N\omega,E)U_u(-N).
\]
Taking norms, with the inverse transfer on the positive ray, gives
\[
 \|U_u(0)\|\le
 \begin{cases}
 \|T_N(x,E)^{-1}\|\,\|U_u(N)\|,& j=N,\\
 \|T_N(x-N\omega,E)\|\,\|U_u(-N)\|,& j=-N .
 \end{cases}
\]
On either ray we obtain
\[
 \|U_u(j)\|\ge\tfrac12\|U_u(0)\|
             \exp(-NL-C_{E,\kappa} N^{1-\kappa}).
\]
The recurrence prevents a zero pair for a nonzero solution.
Taking logarithms and using $N^{1/2}\le N^{1-\kappa}$ proves
\eqref{eq:exact-rate}, absorbing finitely many small indices into
the constant. For either sign $\epsilon$,
\[
 \frac{\log|u(\epsilon N)|}{N}\le
 \frac{\log\|U_u(\epsilon N)\|}{N}=-L+O(N^{-\kappa}).
\]
Choose $i_N\in\{\epsilon N,\epsilon N-1\}$ with the larger
absolute entry. Then $|i_N|/N\to1$ and
\[
 \frac{\log|u(i_N)|}{|i_N|}
 \ge \frac{\log\|U_u(\epsilon N)\|-\tfrac12\log2}{|i_N|}
 \longrightarrow -L .
\]
This gives the reverse scalar limsup even if other
entries vanish.

Finally, let $\mathcal G$ be the set of spectral pairs over $P_+$
where the energy is regular and Proposition~\ref{prop:remote}
holds. With $\mathcal G_x=\{E:(x,E)\in\mathcal G\}$,
\[
 \int\mu_x^0(P_+\setminus\mathcal G_x)\dd x
 =\rho\big((\T^{\mathfrak d}\times P_+)\setminus\mathcal G\big)=0 .
\]
Let $X_0$ be the full measure set on which the integrand vanishes. Put
\[
 X_{v,\omega}=X_{\rm pp}\cap\bigcap_{k\in\Z}(X_0-k\omega).
\]
Its complement has measure at most
$|X_{\rm pp}^c|+\sum_{k\in\Z}|X_0^c-k\omega|=0$
by translation invariance. Given $x\in X_{v,\omega}$ and a nonzero
eigenfunction $u$ at $E\in P_+$, choose $j_0$ with $u(j_0)\ne0$.
The spectral projection onto $E$ contains $u/\|u\|$ in its
range. Hence
\[
 \mu_{x+j_0\omega}^0(\{E\})=\mu_x^{j_0}(\{E\})
              \ge |u(j_0)|^2/\|u\|^2>0 .
\]
Since $x+j_0\omega\in X_0$, the positive atom forces
$(x+j_0\omega,E)\in\mathcal G$. By covariance the estimate for
$S_{j_0}u$ at that phase, evaluated at $j-j_0$, reads
\[
 \log\frac{\|U_u(j)\|}{\|U_u(j_0)\|}
 =-L|j-j_0|+O\big((1+|j-j_0|)^{1-\kappa}\big).
\]
Now $\big||j-j_0|-|j|\big|\le|j_0|$ and
$1+|j-j_0|\le(1+|j_0|)(1+|j|)$. Adding the fixed finite number
$\log(\|U_u(j_0)\|/\|U_u(0)\|)$ thus preserves the error of order $(1+|j|)^{1-\kappa}$. Proposition~\ref{prop:remote} holds on
$\mathcal G$ for every $\alpha>0$, so the choice $\alpha=t/2$
for each $\kappa$ requires no further exceptional set. The same
$X_{v,\omega}$ works for all the required eigenpairs and exponents.
\end{proof}

\end{document}